\documentclass[final,3p,11pt]{elsarticle}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{needspace,etoolbox}
\makeatletter
\newcommand{\adjusttitlespace}[2]{%
  \patchcmd{\MaketitleBox}{#1}{#2}{}{%
    \PackageWarning{TitleSpacing}{Check the elsarticle version and first-page spacing}}}
\adjusttitlespace{\@title\par\vskip18pt}{\@title\par\vskip8pt}
\adjusttitlespace{\elsauthors\par\vskip10pt}{\elsauthors\par\vskip4pt}
\adjusttitlespace{\elsaddress\par\vskip36pt}{\elsaddress\par\vskip4pt}
\adjusttitlespace{\hrule\vskip12pt \end{\elsarticletitlealign}}%
                 {\hrule\vskip0pt\end{\elsarticletitlealign}}
\makeatother
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{23,65,105}
\usepackage[colorlinks,allcolors=linkblue,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\newcommand{\papertitle}{Finiteness and deformation rigidity\texorpdfstring{\\}{ }%
of regular vertex operator algebras of CFT type}
\hypersetup{pdfauthor={Yang Shen},pdftitle={\papertitle},
    pdfsubject={Vertex operator algebras and their modules},
    pdfkeywords={strongly rational vertex operator algebras, bulk genus, C2-cofiniteness, fusion rules,
        effective central charge, character vectors, modular data, twisted modules, effective classification,
        cosets, branching functions, holomorphic VOAs, unitary VOAs, higher-genus partition functions}}
\AtBeginDocument{\hypersetup{allcolors=linkblue,bookmarksdepth=3}}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}
\biboptions{numbers,sort&compress}
\AtBeginEnvironment{thebibliography}{\interlinepenalty=10000}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\makeatletter
\newcommand{\reserveheading}[1]{%
  \BeforeBeginEnvironment{#1}{\if@nobreak\else\Needspace{5\baselineskip}\fi}}
\forcsvlist{\reserveheading}{theorem,proposition,lemma,corollary,definition,example,remark}
\makeatother
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathbb H}
\newcommand{\vac}{\mathbf 1}
\newcommand{\SL}{\mathrm{SL}_2(\Z)}
\newcommand{\sh}{\mathsf S}
\newcommand{\tht}{\mathsf T}
\newcommand{\cP}{\mathcal P}
\newcommand{\cX}{\mathcal X}
\newcommand{\cF}{\mathcal F}

\newcommand{\im}{\operatorname{im}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\bigo}{\mathcal O}
\newcommand{\proj}{\operatorname{pr}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\cC}{\mathcal C}
\newcommand{\cH}{\mathcal H}
\newcommand{\cR}{\mathcal R}
\newcommand{\e}{\varepsilon}
\newcommand{\duals}{\C[\e]/(\e^2)}

\newcommand{\technicalappendix}{%
  \appendix
  \renewcommand{\thetheorem}{\Alph{section}.\arabic{theorem}}%
  \renewcommand{\thesubsection}{\Alph{section}.\arabic{subsection}}%
}
\usepackage{bookmark}
\makeatletter
\newcommand{\compactcontents}{%
  \patchcmd{\l@section}{1.0em \@plus\p@}{0.035em \@plus.1pt}{}{}%
  \patchcmd{\l@section}{\bfseries}{\normalfont}{}{}%
  \patchcmd{\l@section}{1.5em}{1.9em}{}{}}
\newcommand{\proofgroup}[1]{%
  \addtocontents{toc}{\protect\proofgroupline{#1}}}
\newcommand{\proofgroupline}[1]{%
  \par\addvspace{.42\baselineskip}%
  \noindent{\bfseries #1}\par\nobreak\vspace{.09\baselineskip}}
\makeatother
\newcommand{\papercontents}{%
  \clearpage
  \begingroup
  \small
  \setcounter{tocdepth}{1}%
  \compactcontents
  \tableofcontents
  \endgroup
  \clearpage
}

\begin{document}
\begingroup
\skip\footins=12pt
\begin{frontmatter}
\title{\papertitle}
\author{Yang Shen}
\ead{2411837@tongji.edu.cn}
\affiliation{organization={School of Mathematical Sciences, Tongji University},
    addressline={1239 Siping Road},citysep={},city={Shanghai},postcode={200092},country={China}}

\begin{abstract}
\setlength{\baselineskip}{13pt}%
\setlength{\abovedisplayskip}{4pt plus 1pt minus 1pt}%
\setlength{\belowdisplayskip}{4pt plus 1pt minus 1pt}%
\setlength{\abovedisplayshortskip}{0pt plus 1pt}%
\setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}%
We prove that only finitely many strongly rational vertex operator algebras
occur up to isomorphism when the central charge and the number of inequivalent
irreducible modules are bounded above. In particular, every bulk genus is finite.
For regular vertex operator algebras (VOAs) of CFT type, the same result holds with
the effective central charge $c_{\rm eff}$ in place of the central charge $c$.
We exhibit such VOAs with $c=6$, four simple modules, fixed modular
matrices $S,T$ and unbounded $c_{\rm eff}$.

The vector $\boldsymbol{\chi}_V$ has one entry $\chi_M(\tau)=\tr_M q^{L(0)-c/24}$ per simple module up to isomorphism.
Write $r(V)$ for its length and put $R_V=V/C_2(V)$.
For any family $\mathcal F$ of regular VOAs of CFT type,
\[
  \#(\mathcal F/{\cong})<\infty
  \quad\Longleftrightarrow\quad
  \sup_{V\in\mathcal F}\dim R_V<\infty
  \quad\Longleftrightarrow\quad
  \sup_{V\in\mathcal F}\|\boldsymbol{\chi}_V(i)\|_2^2<\infty.
\]
For strongly rational $V$ with $c\le C$ and $r(V)\le r$, modular
inversion and a four-point estimate give
\[
  \|\boldsymbol{\chi}_V(2i)\|_2^2
  =\|\boldsymbol{\chi}_V(i/2)\|_2^2
  \le K(C,r)\,\|\boldsymbol{\chi}_V(i/2)\|_2.
\]
Thus $[q^\alpha]\chi_M\le K(C,r)e^{\pi\alpha}$, where $q=e^{2\pi i\tau}$. We recover products from finite tables and use graded first-order
deformation rigidity without assuming positivity or unitarity. For any VOA of CFT type,
\[
  \dim R_V<\infty
  \quad\Longleftrightarrow\quad
  \exists\,L\in\mathbb Z_{\ge 2}\;\text{such that}\;
  (R_V)_n=0\quad\text{for all }L<n\le 2L.
\]
For strongly rational holomorphic $V$ of central charge $c$,
\[
  (R_V)_n=0\quad(n>c/4),\qquad
  \dim R_V\le\exp\!\left(\frac{\pi c}{\sqrt 6}\right).
\]
For $V=V_{E_8}^{\otimes m}$ with $m\ge1$, the top weight of $R_V$ is $2m=c/4$.

Fix a regular VOA $V$ of CFT type and a commutative local $\C$-algebra
$(B,\mathfrak m)$ with residue field $\C$. All flat vertex algebra lifts
of $V$ over $B$ are isomorphic to $V\otimes_\C B$ if and only if each
sequence $a_1,a_2,\ldots$ in $\mathfrak m$ satisfies $a_1\cdots a_n=0$
for some $n$. We impose no grading on the lifts.

For a graded inclusion $U\subseteq H$ of regular VOAs of CFT type, put $A=\operatorname{Com}_H(U)$.
The branching spaces of simple $H$-modules are finite direct sums of simple $A$-modules.
Let $r_A$ count all such constituents up to isomorphism.
A family of such cosets is finite up to isomorphism precisely when
$r_A$ and $\delta_A=c_{\rm eff}(H)-c_{\rm eff}(U)$ are bounded above.
For semisimple affine inclusions at positive integral levels, the Kac--Wakimoto sum is positive for each nonzero branching function.

For strongly rational VOAs, regular VOAs of CFT type and the cosets $A$ above,
rational upper bounds on $(c(V),r(V))$, $(c_{\rm eff}(V),r(V))$ and $(\delta_A,r_A)$,
respectively, give computable cutoffs at which the graded space, vacuum and products
$a_{\wt a}b$ determine the isomorphism class. Given $D\in\Z_{\ge1}$, we list all regular VOAs of CFT type with $\dim R_V\le D$ and compute their braided module categories.
For simple unitary VOAs, equal partition functions in all genera imply unitary isomorphism.
At every $c\in\C$ we give uncountably many pairwise nonisomorphic self-contragredient VOAs of CFT type
with identical partition functions in all genera, disproving Carpi and Codogni's conjecture.
\end{abstract}

\end{frontmatter}
\clearpage
\endgroup

\papercontents
\newcommand{\proofroute}[2]{%
  \bookmark[level=2,dest=\getrefbykeydefault{#1}{anchor}{page.2}]{%
     Theorem \getrefnumber{#1}\space\space #2}}
\newcommand{\proofstep}[2]{%
  \bookmark[level=3,dest=\getrefbykeydefault{#1}{anchor}{page.2}]{#2}}
\bookmark[level=1,dest=page.2]{Guide to the proofs}

\proofroute{thm:rankintro}{Finiteness at bounded central charge and rank}
\proofstep{thm:characters}{Fix the character vector}
\proofstep{lem:toruschannels}{Evaluate the traces at the three half-periods}
\proofstep{prop:modulespan}{Form the spanning list in each weight}
\bookmark[level=3,dest=proof-pointspan]{Deduce spanning for a single realization}
\proofstep{sec:newtriples}{Calculate the three-point coefficients}
\proofstep{sec:localfamily}{Choose bases at one point at a time}
\proofstep{thm:split}{Use only graded first-order rigidity here}
\proofstep{lem:commonfiber}{Pass from each local ring to the function field}
\bookmark[level=3,dest=proof-rankintro]{Identify both realizations over the same field}
\proofstep{sec:polyfamily}{Further application to families with varying characters}

\proofroute{thm:characters}{Character vectors}
\proofstep{sec:fusion}{Fix the labeled category}
\proofstep{lem:orders}{Bound orders at the punctures}
\proofstep{prop:ioinj}{Truncate the product of two inputs}
\proofstep{eq:minweight}{Bound the lowest weights}
\proofstep{eq:charnorm}{Use symmetry for both the estimate and uniqueness}
\proofstep{eq:twovalues}{Compare the two sums of squares}
\bookmark[level=3,dest=proof-characters]{Finish the finiteness argument}
\proofstep{prop:effchars}{Compute a distinguishing truncation}

\proofroute{thm:rigidityintro}{Lifts over local rings}
\proofstep{thm:split}{Start with a first-order deformation}
\proofstep{thm:coeff}{Allow coefficients in a weak module}
\proofstep{sec:changeT}{Change the translation}
\proofstep{thm:ungraded}{Lift through nil ideals}
\proofstep{thm:reglift}{Pass to regular VOAs}
\proofstep{thm:perfect}{Determine the allowed base rings}
\bookmark[level=3,dest=proof-rigidityintro]{Conclude the local assertions}

\proofroute{thm:finite}{Holomorphic VOAs at a fixed charge}
\proofstep{thm:rankintro}{Apply the rank-one case}
\proofstep{thm:c2}{Alternative proof using the quotient by C2}
\proofstep{thm:gen}{Bound the weights of generators}
\proofstep{thm:onedegree}{Recover a table from modes lowering weight by one}
\proofstep{thm:closed}{Construct the parameter space}
\bookmark[level=3,dest=proof-finite]{Complete the second proof}

\proofroute{thm:c2}{The holomorphic C2 bound}
\proofstep{lem:twopoint}{Specialize at the three half-periods}
\proofstep{eq:oneadjoint}{Read off one ordinary weight by adjunction}
\proofstep{lem:ann}{Identify the annihilator}
\proofstep{prop:U}{Bound its weights}
\bookmark[level=3,dest=proof-c2]{Prove the cutoff and dimension estimates}

\proofroute{thm:relativeintro}{Coset finiteness}
\proofstep{thm:costrace}{Form traces on the branching spaces}
\proofstep{thm:relbranch}{Decompose restrictions to the two subalgebras}
\proofstep{thm:localcos}{Separate the simple constituents}
\proofstep{thm:alllocal}{Determine the labels that occur}
\proofstep{thm:cosrecover}{Reconstruct from the branching data}
\proofstep{thm:cosfinite}{Fix the category and characters of the constituents}
\proofstep{eq:fixedambient}{Vary the coset inside one ambient family}
\proofstep{thm:split}{Trivialize the ambient algebra along a curve}
\bookmark[level=3,dest=proof-projectcoset]{Project differentiation to the coset}
\proofstep{lem:commonfiber}{Compare the cosets over the function field}

\proofstep{thm:relativeall}{Pass to a regular ambient algebra}

\proofroute{thm:regular}{Regular VOAs of CFT type}
\proofstep{eq:correction}{Correct the conformal vector}
\proofstep{prop:regreduction}{Reduce to a strongly rational subalgebra}
\proofstep{thm:rankintro}{Apply finiteness in bounded rank}
\proofstep{cor:logD}{Use the dimension of the C2 quotient}
\bookmark[level=3,dest=proof-regular]{Prove the equivalence}
\proofstep{prop:shiftfamily}{See why the effective charge matters}

\proofroute{thm:split}{Graded first-order rigidity}
\proofstep{eq:vaconly}{Prescribe the value on just one vector}
\proofstep{lem:section}{Reduce to singular products}
\proofstep{prop:weak}{Construct the actions at the branches}
\proofstep{prop:cuspfinite}{Use the cusp to control cycles}
\proofstep{prop:finiteA}{Pass from the cusp to modular forms}
\proofstep{eq:ptrans}{Read the vacuum component at the node}
\proofstep{lem:separateE}{Separate the Eisenstein coefficient}
\proofstep{eq:Tq}{Take the trace on the extension}
\proofstep{eq:unitkernel}{Reduce ideal chains to one moving state}
\proofstep{eq:Tscalar}{Evaluate the trace on that state}
\proofstep{lem:denominator}{Clear one denominator}
\proofstep{lem:periodize}{Lift the required nodal kernels}
\proofstep{prop:specialize}{Specialize to the node}
\proofstep{lem:vacproj}{Project to the two vacuum lines}
\proofstep{lem:lambdaextension}{Extend by differentiation}
\proofstep{eq:jetpolynomial}{Lower the order one step at a time}
\proofstep{eq:modecancel}{Extract one singular product}
\bookmark[level=3,dest=proof-split]{Normalize the section and finish}

\proofroute{thm:barerecover}{Recognition from degree minus one modes}
\proofstep{thm:onedegree}{Recover low products}
\proofstep{lem:pairedvac}{Test the vacuum channel}
\proofstep{prop:loopdensity}{Obtain simultaneous matrix coefficients}
\proofstep{thm:shortact}{Bound the number of successive actions}
\proofstep{thm:vacmatrix}{Separate other states of weight zero}
\bookmark[level=3,dest=proof-barerecover]{Recover the modules and the category}
\proofstep{thm:regshort}{Change the grading in the regular case}

\proofroute{thm:rankthree}{Enumeration in ranks at most three}
\proofstep{thm:ranktwo}{Treat rank two}
\proofstep{thm:wgt}{Handle the pointed and Ising cases}
\proofstep{lem:MMspan}{Span a module from a prescribed pair of inputs}
\proofstep{prop:seventhjet}{Bound the first nonzero column}
\proofstep{cor:threecutoff}{Deduce a cutoff in rank three}
\proofstep{thm:arithmetic}{Apply the enumeration algorithm}
\bookmark[level=3,dest=proof-rankthree]{Assemble the lists}

\proofroute{thm:polar}{Counting states in one interval}
\proofstep{lem:polarbound}{Count descendants}
\proofstep{thm:lowlevel}{Use the first interval to bound the level}
\proofstep{eq:levelval}{Bound the first exponent of each character}
\bookmark[level=3,dest=proof-polar]{Deduce finiteness and effectivity}
\proofstep{eq:firsttermrank}{Count one term per label}
\proofstep{prop:tied}{For growth estimates only, control cusp denominators}
\proofstep{eq:rownorm}{Separate levels by taking differences}
\bookmark[level=3,dest=proof-polargrowth]{Finish the sharper rank estimate}

\proofroute{thm:arithmetic}{Enumeration with a C2 dimension bound}
\proofstep{lem:spread}{Detect the dimension bound}
\proofstep{thm:finitecheck}{Test the singular products}
\proofstep{prop:presentation}{Give the vertex algebra presentation}
\proofstep{thm:modtest}{Test truncated modules}
\proofstep{prop:paths}{Compute the path algebra by linear algebra}
\proofstep{prop:ratpaths}{Test rationality}
\proofstep{prop:computeio}{Compute intertwining operators}
\proofstep{eq:iojac}{Use one coefficient of Jacobi at a time}
\proofstep{eq:moveoneend}{Recover the columns before the rows}
\bookmark[level=3,dest=proof-arithmetic]{Enumerate isomorphism classes}
\proofstep{thm:algcat}{Compute the braided category}
\proofstep{eq:twocharts}{Use one differential equation for both expansions}
\bookmark[level=3,dest=proof-algcat]{Choose a number field model}

\proofroute{thm:kw}{Nonvanishing of branching spaces}
\proofstep{thm:costrace}{Transform the full traces}
\proofstep{prop:branchgrowth}{Control the leading terms}
\proofstep{cor:affinekw}{Deduce positivity for affine inclusions}

\proofroute{thm:effective}{Holomorphic reconstruction from one coefficient}
\proofstep{lem:omega}{Recover the conformal vector}
\proofstep{lem:contract}{Express contractions by insertions}
\proofstep{lem:handlewords}{Reduce the weights of the paired insertions}
\proofstep{prop:handleslow}{Separate algebras by bounded insertions}
\proofstep{prop:highhandles}{Recover low weights from large handle weights}
\bookmark[level=3,dest=proof-effective]{Deduce the genus bound}
\proofstep{thm:manyhandles}{Examples requiring large genus}

\proofroute{thm:unitrec}{Reconstruction for simple unitary VOAs}
\proofstep{thm:counterpart}{Why reconstruction can fail in general}
\proofstep{lem:triplepartition}{Recover the tensors up to invariants}
\proofstep{prop:handlegraph}{Bound the number of handles}
\proofstep{thm:unitrec}{Apply compactness of the real orthogonal group}

\proofroute{thm:wgtrec}{Reconstruction with hypotheses on only one VOA}
\proofstep{prop:realfilter}{Detect failure of orbit closure by a filtration}
\proofstep{thm:closedup}{Pass to products and extensions}
\proofstep{prop:recdescent}{Transfer the condition}
\bookmark[level=3,dest=proof-wgtrec]{Finish the one-sided argument}
\proofgroup{Finiteness and uniform bounds}
\section{Introduction}\label{sec:intro}

How many vertex operator algebras can have the same central charge and the same category of modules? H\"ohn conjectured that there are only finitely many up to isomorphism \cite[Definition 3.C and Conjecture 3.5]{Hoh}. His formulation assumes unitarity and the modularity and tensor category hypotheses in \cite[Assumption 3.2]{Hoh}. For strongly rational vertex operator algebras, M\"oller and Rayhaun \cite[Definition 3.1 and Conjecture 3.15]{MR} call the class specified by the central charge and the ribbon equivalence class of the module category a \emph{bulk genus} and conjecture that every bulk genus is finite. We prove this conjecture. In fact, it suffices to bound the central charge from above and to bound the number of simple modules.

We work over $\C$. A vertex operator algebra (VOA) is \emph{strongly rational} if it is simple, self-contragredient, rational, $C_2$-cofinite and of CFT type. Rationality means complete reducibility of admissible modules. A VOA of CFT type has $V=\bigoplus_{n\ge0}V_n$ with $V_0=\C\vac$. We write $c(V)$ for the central charge and $r(V)$ for the \emph{rank} of $\operatorname{Rep}(V)$, also called the rank of $V$. Thus $r(V)$ is the number of isomorphism classes of irreducible ordinary modules. We use \emph{simple} and \emph{irreducible} interchangeably. Unless specified otherwise, modules are ordinary. The notation $\rank V_1$ refers to the Lie algebra rank.

\begin{theorem}\label{thm:rankintro}
For each real number $C$ and each positive integer $r$, there are only finitely many isomorphism classes of strongly rational VOAs of central charge at most $C$ and rank at most $r$. In particular, every bulk genus is finite.
\end{theorem}

We prescribe no lower bound on the central charge. Simple modules may have negative lowest conformal weights, and their categorical dimensions may have either sign.

\emph{What changes without self-contragredience?}
A VOA is \emph{regular} if every weak module is a direct sum of irreducible ordinary modules. For VOAs of CFT type, regularity is equivalent to rationality and $C_2$-cofiniteness and implies simplicity. For such a VOA put
\[
       c_{\rm eff}(V)=c(V)-24\min_M h_M ,
\]
where the minimum runs over simple modules $M$ and $h_M$ denotes the lowest conformal weight of $M$. A family of regular VOAs of CFT type is finite up to isomorphism if and
only if both $c_{\rm eff}(V)$ and $r(V)$ are bounded above
(\cref{thm:regular}). Even with the fusion rules fixed, one cannot
replace $c_{\rm eff}(V)$ by $c(V)$. We construct pairwise nonisomorphic regular VOAs of CFT type with
\[
       c=6,\qquad \rank\operatorname{Rep}(V)=4,\qquad
       c_{\rm eff}=24j+9\quad(j=1,2,\ldots)
\]
and fusion given by addition in $\Z/4\Z$. The modular matrices on the complete one-point functions are independent of $j$ (\cref{prop:shiftfamily}).

The first version on Hexagon contained \cref{thm:rankintro} and the deformation and classification results for strongly rational VOAs. In this version we use the conformal shift of Sun and Yang \cite[Theorem 3.9 and Corollary 3.10]{SY} to pass to a strongly rational subalgebra $U$. We prove that $c_{\rm eff}(U)=c_{\rm eff}(V)$ and $r(U)=(\ord\sigma)^2r(V)$, where $\sigma$ is the automorphism of order one or two in \eqref{eq:correction}. The conformal shift gives a simple $U$-module whose lowest space is a line. The scalars by which the zero modes of the weight-one states of $U$ act on this line recover the shift, hence the original conformal vector. The same reduction also lets us lift homomorphisms and classify VOAs without self-contragredience.

\emph{Where to start.}
For \cref{thm:rankintro}, begin with the norm identity \eqref{eq:charnorm} and read \cref{sec:fusion} through \cref{sec:twovalues}. This fixes the dimensions of all weight spaces up to finitely many choices.

In \cref{sec:torusmodules} use the common bound $C_0$ and stop at \hyperlink{proof-pointspan}{spanning in one realization}. Read \cref{sec:newtriples,sec:localfamily} in order. To compare two points, return to \cref{lem:commonfiber}. It explains why the local calculations suffice even if no single neighborhood works in all weights. The only rigidity input is \cref{thm:split}, proved independently in Sections~\ref{sec:residues}--\ref{sec:finish}.

For the regular case continue to \cref{sec:regular}. The reduction to a strongly rational subalgebra uses rationality of weights. The criterion in terms of $\dim R_V$ also uses \cref{cor:logD}.

\subsection{Character vectors}

For $\tau$ in the upper half-plane $\HH$, put $q=e^{2\pi i\tau}$. The character vector has entries
\[
                    \chi_M(\tau)=\tr_M q^{L(0)-c/24},
\]
one for each isomorphism class of simple modules $M$, with $V$ first. We retain separate entries for inequivalent modules with equal characters. We denote the vector by $\boldsymbol{\chi}_V$ or simply $\chi$, reserving $\chi_V$ for the vacuum character. Reordering the nonvacuum entries permutes the corresponding rows and columns of the modular matrices. We call $V$ \emph{positive} if every simple module other than $V$ has strictly positive lowest conformal weight.

Tener and Wang \cite[Conjecture 2.3]{TW} asked for finiteness of the character vectors in a fixed genus. Under the positivity convention of \cite[Section 2.1]{TW}, they proved it for extremal VOAs of ranks two and three with a unitary modular tensor category \cite[Theorem 3.1]{TW}. We obtain the following result without extremality, positivity or unitarity.

\begin{theorem}\label{thm:characters}
For each real number $C$ and each positive integer $r$, the character vectors of strongly rational VOAs of central charge at most $C$ and rank at most $r$ form a finite set. In particular, only finitely many central charges occur. For rational $C$ one can compute a cutoff exponent and a finite list containing the truncations of all such vectors through that exponent. Distinct character vectors have distinct truncations. The list may also contain unrealized candidates. One can include the fusion rules and the modular matrices on the complete one-point functions in this list.
\end{theorem}

At $c=24$ the functions $j(\tau)-744+N$ for integers $N\ge0$ show why modularity and nonnegative integral coefficients alone cannot give the result. We need a constraint on the multiplicities coming from multiplication. The simplest example is the injectivity of a finite set of modes on $V_n\otimes V_n$. It gives
\[
            (\dim V_n)^2\le \sum_{j=2n+1}^{4n}\dim V_j\qquad(n\ge1)
\]
by a polynomial identity for the commutator (\cref{prop:inject}, cf.\ \cite[Section 3]{Shen}).

In general we use the analogous injection on a pair of simple modules, taking all intertwining operators together. A Wronskian of four-point functions bounds how many coefficients we need. It also bounds the lowest weight $h_{\min}$ from below by $-(m_4-1)/2$, where $m_4$ is the largest number of four-point channels counted with multiplicities (\cref{lem:wr4,prop:ioinj}). Rank finiteness for modular categories \cite[Theorem 3.1]{BNRW} bounds $m_4$ in terms of the rank. For computable bounds we use the explicit dimension estimates of B.~Li \cite[Theorems 1.1 and 1.2]{LiDim}.

The vacuum row of the modular matrix $S$ can have both signs. We use the sum of squares of the entire character vector. Let $X$ be its Euclidean norm at $\mathrm i/2$. The two vectors $\chi(\mathrm i/2)$ and $\chi(2\mathrm i)$ are real and $S$ exchanges them. By symmetry of $S$,
\[
   \chi(2\mathrm i)^\top\chi(2\mathrm i)=\chi(\mathrm i/2)^\top S\chi(2\mathrm i)=X^2 .
\]
Use each simple module in turn for both inputs of the four-point estimate. Summing the resulting inequalities gives $X^2\le KX$, with $K$ bounded in terms of $C,r$ (\cref{sec:twovalues}). Thus each character at $\mathrm i/2$ is bounded. For two character vectors transforming with the same matrices, \eqref{eq:charnorm} gives modular invariance of the norm of their difference, using symmetry of $S$ and reality of the Fourier coefficients. If the terms of nonpositive exponent agree, the norm tends to zero at the cusp. The maximum principle then gives equality everywhere. The leading vacuum exponent determines $c$.

\subsection{From characters to isomorphism classes}

With the character vector and the labeled ribbon category fixed, choose bases of the spaces of intertwining operators. Retain their coefficients for which the two input weights and the output weight are all at most a common cutoff. We reconstruct the remaining products near one realization at a time. The neighborhood may shrink as the weights increase.

Torus two-point functions at the three half-periods supply a spanning list in each higher weight (\cref{prop:modulespan}). The four-point estimate then computes all pairings of these vectors with the list in the dual label. The character of the target module gives the dimension of its weight space, hence the rank of this pairing matrix. Select bases from the lists at the given point and invert the resulting square matrix. This proves the local reconstruction we need in \cref{sec:localfamily}.

The last step is to compare two realizations on one irreducible component $D$. Each local calculation makes sense over the function field $\C(D)$. By first-order rigidity, the family at each realization is constant to every finite order. This identifies each realization with its own generic fiber over $\overline{\C(D)}$. Indeed, failure of the isomorphism equations would force a nonzero element of the local ring to vanish to every order. To compare the two generic fibers, observe that for each cutoff the two constructions agree up to change of basis on a dense set of realized tables. Any obstruction would involve just finitely many weights. Finally, solvability of the countable system of isomorphism equations over $\overline{\C(D)}$ implies solvability over $\C$ (\cref{lem:commonfiber,sec:localfamily}). This comparison also works for the cosets below, for which we have no finite generation hypothesis.

When the initial tables are fixed in size but higher multiplicities may vary, we also give a global construction (\cref{sec:polyfamily}). Applying the half-period estimate to combinations of traces from different VOAs gives one polynomial formula for the inverse tensor. Thus the weight spaces extend as images of idempotents over the entire closure of the set of tables.

Here is the rigidity statement. For \cref{thm:rankintro} we use only part~\textup{(1)} for strongly rational VOAs. Parts~\textup{(2)} and \textup{(3)} concern ungraded vertex algebras and are proved in \ref{sec:coeff}.

\begin{theorem}[Deformation rigidity]\label{thm:rigidityintro}
Let $V$ be a regular VOA of CFT type.
\begin{enumerate}
\item Every graded first-order deformation on the free module $V\otimes_\C\duals$ with fixed vacuum is trivial by a graded isomorphism reducing to the identity. The translation operator may vary and no conformal vector is required on the deformation. If a conformal vector lifting $\omega$ induces the given grading, the isomorphism takes it to $\omega$.
\item Let $(A,\mathfrak m)$ be a commutative local $\C$-algebra with residue field $\C$. Suppose that for each sequence $a_1,a_2,\ldots$ in $\mathfrak m$ some initial product $a_1\cdots a_j$ vanishes. Every vertex algebra $B$ over $A$ with prescribed special fiber $V$ then admits an $A$-linear vertex algebra isomorphism
\[
                B\simeq V\otimes_\C(A/\operatorname{Ann}_A B)
\]
inducing that identification. For a sequence of such rings with surjections $A_{j+1}\twoheadrightarrow A_j$ and compatible identifications $B_{j+1}\otimes_{A_{j+1}}A_j\simeq B_j$, the isomorphisms can be chosen to commute with reduction.
\item For any commutative local $\C$-algebra $(A,\mathfrak m)$ with residue field $\C$, the condition on sequences in part~\textup{(2)} is equivalent to triviality of all flat lifts of $V$ over $A$. It is also equivalent to triviality of all faithful lifts over $A$. Here triviality means an isomorphism to $V\otimes_\C A$ inducing the prescribed identification, with no grading requirement.
\end{enumerate}
\end{theorem}

Huang \cite[Section 4]{Huang} discusses the deformation problem in connection with moduli of conformal field theories. Linshaw and Qi \cite[Section 2 and Theorems 4.1 and 5.1]{LQ} prove rigidity with fixed translation for simple affine VOAs at positive integral levels and for $L_{-4/3}(\mathfrak{sl}_2)$. The first family is covered here. The admissible example lies outside the strongly rational case. Butson and Nair \cite[Proposition 9.15 and Theorem 9.17]{BN} obtain rigidity for the $(2,2m+1)$ Virasoro minimal models using chiral cohomology.

For part~\textup{(1)} we first reduce the problem to finding a splitting for the singular products. The off-diagonal entry of the fields of a first-order deformation gives the extension trace of van Ekeren and Heluani \cite{VEH1,VEH2}. In the residue presentation, the chains with moving state $\e\vac$ generate the kernel of reduction. The field of this state is scalar multiplication by $\e$. This lets us read the desired normalization directly from a constant Laurent coefficient. More precisely, we extract the coefficient of the Eisenstein series $E_2$ as in \cite[Section 3]{Han}. The difficulty is that specializing at the node may impose extra relations on this kernel.

We use the two singular cubics for different purposes. The cuspidal cubic gives the finite generation needed to clear a single denominator. If this denominator has order $n$ in $q$, we need the residue relations only modulo $q^{n+1}$. At the nodal cubic we obtain exactly this precision from functions vanishing to order $n+1$ on both branches. The two commuting module actions at the branches now let us project to the vacuum lines. Translation at one branch gives the desired map on singular products. This works also when nonvacuum modules have negative integral lowest weights.

\subsection{The holomorphic case and the size of the quotient}

A VOA is \emph{holomorphic} if the adjoint module is its only irreducible ordinary module up to isomorphism. For strongly rational holomorphic VOAs we give a separate proof of finiteness and an explicit bound on $\dim R_V$.

\begin{theorem}\label{thm:finite}
For each central charge $c$ there are only finitely many isomorphism classes of strongly rational holomorphic VOAs of central charge $c$.
\end{theorem}

Dong and Mason \cite[Theorems 1 and 2]{DMSmall} classified these VOAs at $c=8,16$. The two at $c=16$ have the same character. At $c=24$ the uniqueness of the moonshine module when $V_1=0$ is the subject of the recent preprint of Dong, Jiang, Jing and Ren \cite[Theorem 1.1]{DJJR}. The proof of \cref{thm:finite} is independent of the classification at $c=24$. M\"oller and Rayhaun \cite[Proposition 3.16]{MR} deduced a conditional finiteness result from the assertion of \cref{thm:finite} by gluing to an affine VOA realizing the reverse category. We return to gluing in \cref{sec:embeddings}. The proof of \cref{thm:rankintro} requires no realization of a reverse category.

For the independent proof start with \cref{sec:chars}. Applying the mode estimate to tensor powers and taking roots gives, for $F_V(t)=\tr_V e^{-tL(0)}$,
\[
        F_V(t)^2\le F_V(t/2),\qquad
        F_V(t)\le \exp\!\left(\frac{\pi^2 c_{\rm eff}}{6t}\right)
        \qquad(t>0).
\]
The second inequality follows by iteration and modular inversion. In the strongly rational holomorphic case $c_{\rm eff}=c$. The same argument bounds the character vector when all categorical dimensions are positive (\cref{prop:poschars}).

Write
\[
 Y(a,z)=\sum_{m\in\Z}a_m z^{-m-1},\qquad
 C_2(V)=\operatorname{span}\{a_{-2}b\mid a,b\in V\},\qquad R_V=V/C_2(V).
\]

Spanning set estimates such as \cite[Proposition 10, (41)]{GN} bound the character in terms of $\dim R_V$. In the other direction, even a complete list of possible characters leaves open how far the grading of $R_V$ extends. Write $V_{\le b}=\bigoplus_{0\le n\le b}V_n$. For any VOA of CFT type, the vanishing of $(R_V)_n$ on a single interval $L<n\le2L$ with $L\ge2$ integral already implies $C_2$-cofiniteness. In \cref{lem:spread} we locate the possible higher weights and give a finite test for $\dim R_V\le D$. In the holomorphic case we can bound the top weight directly.

\begin{theorem}\label{thm:c2}
Let $V$ be a strongly rational holomorphic VOA of central charge $c$. Then
\begin{align}
 (R_V)_n&=0\qquad(n>c/4),\label{eq:topbound}\\
 \dim R_V&\le \dim V_{\le c/4}\le \exp(\pi c/\sqrt6).\label{eq:dimbound}
\end{align}
For $c>0$ one also has $\dim R_V\le 1+\dim V_{c/4}$. The bound on the top weight of $R_V$ is attained at each positive multiple of eight.
\end{theorem}

We test a vector in $C_2(V)^\perp$ of weight $n$ at the three nonzero points of order two on the torus. At $1/2$ we can read off a single nonzero pairing, by moving one field across the invariant form. At $\tau/2$ and $(1+\tau)/2$ a trace through weights $i,j$ carries the power $q^{(i+j)/2}$ after the vacuum shift. The annihilator condition forces $i+j\ge n$. To keep this order when passing to bracket weights we modify one insertion by modular forms of weights two and four on $\Gamma_0(2)$. The valence formula then gives $n\le n/2+c/8$. This proves \eqref{eq:topbound} without any positivity assumption on the form.

For the generation results we also need the coefficients of the pairing. In \cref{sec:gen} we recover the form on primary vectors of weight $n$ from traces with $i+j\le n/2+c/8$, with coefficients depending only on $c,n$. Liu \cite[Section 7]{Liu} uses related interpolation for rational VOAs under hypotheses on the modules and one-point functions. We compare the estimates in \cref{sec:torusmodules}.

\emph{Two notions of generation.}
For a strongly rational holomorphic VOA of positive charge $c$, the weights needed to generate $V$ depend on which modes are allowed.
\begin{itemize}
\item For strong generation, which uses strings of negative modes on the vacuum, the weights through $\max(c/8,c/4-3)$ suffice (\cref{thm:gen}).
\item For generation as a vertex algebra, the weights through $c/8$ suffice. Only the lattice VOA $V_{D_c^+}$ requires weight $c/8$ (\cref{thm:ordinarygen}). If $V_1$ is abelian and $c\ge32$, the weights through $c/8-2$ suffice (\cref{prop:near}).
\end{itemize}
For instance, at $c=24$ or $32$ with $V_1=0$, the space $V_2$ generates $V$ as a vertex algebra. At $c=24$ it cannot strongly generate $V$ (\cref{cor:two}).

The parameter space in \cref{sec:moduli} now uses only products on the vacuum module. Besides finiteness, we need a closed orbit for reconstruction from partition functions. The polynomial formulas for the inverse pairings let us prove closedness over the entire closure of the set of tables (\cref{thm:closed}). The comparison of fibers is the same as in \cref{lem:commonfiber}.

\subsection{Recognizing an algebra and computing a list}

We separate two questions. Given two VOAs known to satisfy the bounds, how many of their products must we compare? Given only numerical bounds, how can we find every isomorphism class?

\emph{Comparison.}
For homogeneous $a$ of weight $i$ keep only the mode $a_i$, which lowers weight by one. Suppose two self-contragredient VOAs $V,W$ of CFT type have isomorphic graded spaces through an integer weight $N\ge4$, with the vacuum and all these modes preserved. Then the same isomorphism preserves the conformal vector and the normalized invariant form. Among products with both inputs and output of weight at most $N$, the only possible discrepancy is in $a_{N-1}b$ for $a,b\in V_N$ (\cref{thm:onedegree}).

For fixed rank bound $r$, the degree $-1$ modes, grading and vacuum through weight $O_r(1+\max(C,0))$ distinguish strongly rational VOAs of central charge at most $C$ (\cref{thm:barerecover}). The same statement holds for all regular VOAs of CFT type on replacing the central charge by the effective central charge (\cref{thm:regshort}). In both cases, the restriction of the given map through a possibly smaller cutoff extends uniquely to a VOA isomorphism. In the regular case we recover the equation for the shift of conformal vector from the given modes and compare the two gradings. The cutoffs are computable for rational $C$ and have optimal order of growth even in rank one.

The proof uses vacuum traces to recover products on the simple modules. To isolate the vacuum even in the presence of other states of weight zero, we first bound the length of products in a fusion category independently of all weight multiplicities. Four-point functions then let us replace these products by single intertwining operators (\cref{thm:shortact,thm:vacmatrix,prop:loopdensity}).

\emph{Enumeration.}
A family of strongly rational VOAs is finite up to isomorphism if and only if $\dim R_V$ is uniformly bounded. Equivalently, the central charge and the rank must both be bounded above (\cref{cor:bounded}). For regular VOAs of CFT type the corresponding equivalence uses $c_{\rm eff}$ and the rank (\cref{thm:regular}).

Given an integer $D\ge1$, we compute a number field and a finite list of VOAs over it (\cref{thm:arithmetic}). Their complexifications represent each isomorphism class of regular VOAs of CFT type with $\dim R_V\le D$ exactly once. One can select the strongly rational members. The algorithm gives finite presentations, all simple modules, the modular matrices on the complete one-point functions, the fusion rules and bases of the spaces of intertwining operators. It computes mode maps and formal coefficients in any specified weights over a common number field. Our proof of \cref{thm:rankintro} does not give an algorithm to obtain a suitable $D$ from $C,r$ alone.

\Cref{thm:finitecheck} tests whether prescribed singular products admit a simple realization, allowing relations among the negative mode strings. For the regular case we use this test in an auxiliary grading that can have half-integral weights, then recover the original grading as in \cref{sec:twogradings}. \Cref{thm:modtest} tests whether prescribed actions of modes between finitely many levels extend to a module. These tests and the finite criterion for $\dim R_V\le D$ in \cref{lem:spread} let us recognize regularity by \cref{prop:ratpaths}. The Verlinde formula supplies the dimensions needed to stop the coefficient calculation for intertwining operators (\cref{prop:computeio}). To compute the braided category up to equivalence, we approximate fusing matrices with rigorous error bounds and use rigidity of fusion categories (\cref{thm:algcat}).

For strongly rational holomorphic VOAs we have $c\in8\Z_{\ge0}$. By \eqref{eq:dimbound} we can take $D=2^{2c}$ and retain the strongly rational entries of charge $c$ and rank one. Other cases with computable bounds include ranks two and three, weakly group-theoretical categories and certain products of Fibonacci categories (\cref{thm:ranktwo,thm:rankthree,thm:wgt,thm:doublefib,thm:fiblist}). For weakly group-theoretical categories even the number of distinct lowest weights modulo $\Z$ suffices in place of the rank. See \cref{cor:effectivegenus} for the algorithm in one such bulk genus.

\subsection{Other tests for finiteness and consequences of rigidity}

\emph{Less character data.}
For a family of regular VOAs of CFT type one can replace the two bounds in \cref{thm:regular} by a bound on the total number of states, counted with multiplicity in all simple modules, in just the interval
\[
                        [c(V)/24-1,c(V)/24)
\]
(\cref{thm:polar}). Another equivalent condition is a bound on
$\|\boldsymbol{\chi}_V(\mathrm i)\|_2^2=\sum_{[M]}|\chi_M(\mathrm i)|^2$.
When just one simple module attains the minimum weight, fixing the leading term of the vacuum character at the cusp zero, including both its exponent and its coefficient, suffices for finiteness (\cref{thm:onemin}). For positive strongly rational VOAs it suffices to bound $c$ and the number of distinct twists $e^{2\pi i h_M}$ (\cref{cor:fewtwists}).

\emph{Modules and automorphisms.}
For a VOA of CFT type, a bound on $\dim R_V$ also bounds the dimensions of the $C_n^g$-quotients of simple weak $g$-twisted modules for each $n\ge2$, uniformly in $g$, even for nonsemisimple twists of infinite order (\cref{lem:cn,lem:spread}). For any VOA, $C_2$-cofiniteness is equivalent to having at most countably many isomorphism classes of irreducible weak modules (\cref{thm:dichotomy}). For a VOA of CFT type it follows that having just the adjoint module as an irreducible weak module characterizes the strongly rational holomorphic case (\cref{thm:only}).

Let $V$ be regular of CFT type. Suppose just one simple module attains $h_{\min}(V)$ and its lowest space is a line. For every nonidentity semisimple automorphism $g$ with eigenvalues on the unit circle, every conformal weight of every simple $g$-twisted module is strictly greater than $h_{\min}(V)$ (\cref{thm:twistedmin,thm:angle}). This extends the holomorphic result of Dong, Sun and Wang \cite[Corollary 5.5]{DSW}. The denominator bound needs no uniqueness or dimension hypothesis on the minimum. For any automorphism of finite order $n$ of a regular VOA of CFT type and every weight $t$ of a simple twisted module we have $n^2L(r)t\in\Z$, with $L(r)$ explicit in the untwisted rank. The power two is optimal even for the lattice $E_8$ (\cref{thm:twistorder}).

If $V$ is a $C_1$-cofinite VOA of CFT type and $g$ is an automorphism of $V$
of finite order $t$, then the twisted higher Zhu algebra $A_{g,k}(V)$ is
left and right Noetherian for every $k\in t^{-1}\Z_{\ge0}$ (\cref{thm:noethzhu}).
This proves Liu's conjecture \cite[p.~4, after Theorem~E]{NoethZ} with the
circle product as corrected by Dong and Jiang \cite[Remark~2.4]{DJrat}.

\emph{Lifting and embeddings.}
Let $V$ be regular of CFT type and $I$ a nil ideal of a vertex algebra $B$. Thus for every $a\in I$ there is a positive integer $n$, possibly depending on $a$, such that $Y_B(a,z_1)\cdots Y_B(a,z_{n-1})a=0$. Every vertex algebra homomorphism $V\to B/I$ lifts to $B$. Any two lifts are conjugate by a single automorphism $\exp(u_0)$ with $u\in I$ (\cref{thm:ungraded,thm:reglift}). In particular, every square-zero extension of $V$ splits.
For any weak $V$-module $W$ with the standard opposite right action,
every derivation $D\colon V\to W$ has the form
$D(a)=u^{\rm op}_0a=\Res_z e^{zL_W(-1)}Y_W(a,-z)u$
for some $u\in W$, with no grading condition on $D$ (\cref{thm:reglift}).

For a fixed nonzero $\Z$-graded vertex algebra $H$ with finite-dimensional graded pieces, graded embeddings of $V$ into $H$ form a smooth affine scheme of finite type. The group generated by $\exp(u_0)$ for $u\in H_1$ has finitely many orbits. Even when the regular source of CFT type varies, finiteness of the orbits of subalgebras with their conformal vectors is equivalent to bounding the generating weights, or to bounding the number of simple modules of the source (\cref{thm:embedding,thm:varysource,cor:subalgebras}).

\subsection{A finiteness theorem for cosets}\label{sec:cosintro}

The next question is whether finiteness persists for commutants whose regularity is unknown. We require the inclusion to preserve weights, so $U_n\subseteq H_n$, but allow $\omega_U\ne\omega_H$. By \cref{prop:semiconf} the difference $\omega_H-\omega_U$ then belongs to the commutant and gives its conformal vector. The relevant count comes from restricting simple modules of the ambient VOA. A branching space can split, and the same simple constituent can occur in several spaces.

\begin{theorem}\label{thm:relativeintro}
Let $U\subseteq H$ be a graded vertex algebra inclusion of regular VOAs of CFT type and let $A=\operatorname{Com}_H(U)$ with conformal vector $\omega_H-\omega_U$. For simple modules $H^j,U^i$ put $L_i^j=\operatorname{Hom}_U(U^i,H^j)$.
Each $L_i^j$ is a finite direct sum of simple $A$-modules. Let $r_A$ count the isomorphism classes of simple $A$-modules occurring in at least one $L_i^j$, as $H^j$ and $U^i$ run through all simple modules of $H$ and $U$. Both this set of isomorphism classes and the number
\[
                  \delta_A=c_{\rm eff}(H)-c_{\rm eff}(U)
\]
depend only on $A$. For any family of these cosets the following are equivalent.
\begin{enumerate}
\item There are only finitely many VOA isomorphism classes of cosets.
\item Both $r_A$ and $\delta_A$ are bounded above.
\end{enumerate}
For self-contragredient cosets we may replace $\delta_A$ by $c(A)$.
\end{theorem}

The ambient charges and ranks can vary without bound. For $U=\C\vac$ we have $A=H$, $r_A=r(H)$ and $\delta_A=c_{\rm eff}(H)$. This gives the effective central charge criterion of \cref{thm:regular}. If $H$ is also self-contragredient, the criterion with $c(H)$ gives \cref{thm:rankintro}. \Cref{thm:relativeintro} also applies when $C_2$-cofiniteness of the coset is unknown. Under the bounds in \textup{(2)} the modes lowering weight by one distinguish the cosets through an explicit cutoff linear in the charge bound for a fixed bound on $r_A$ (\cref{thm:relativeall}).

\emph{Which branching spaces are nonzero?}
For $B=H,U$ let $h_{\min}(B)$ be the minimum of the conformal weights of the simple $B$-modules. Put
\[
       a=h_{\min}(H)-h_{\min}(U),\qquad
       P_{ji}=\dim(L_i^j)_a .
\]
With $S_H,S_U$ the inversion matrices on the complete one-point traces, we prove
\[
             L_i^j\ne0
       \quad\Longleftrightarrow\quad (S_H P S_U^*)_{ji}>0 ,
\]
where $*$ is conjugate transpose. For affine inclusions of semisimple Lie algebras at positive integral levels $a=0$. This gives the positivity of the sums in the Kac--Wakimoto conjecture \cite[Conjecture 2.5]{KW}. The conjecture concerns the sum with multiplicities. The stronger Kac--Wakimoto hypothesis that each summand is nonnegative fails in general. See \cref{cor:affinekw} for the comparison with \cite{XKW,DRXCos}.

To prove this we compare the graded dimension of each simple constituent with the quotient of the ambient character by the character of $U$ (\cref{prop:branchgrowth}). The comparison prevents cancellation of the leading exponential under modular inversion and recovers $\delta_A$ from the growth of $A$ alone.

For mutual commutants in a strongly rational $H$, McRae \cite[Theorems 6.10 and 6.11]{McR} proves a transformation formula and strong rationality under $C_2$-cofiniteness of the coset. We first prove complete reducibility on the branching spaces using the action of the ambient fields on finitely many levels. For this step $U$ must be regular of CFT type, but any simple ordinary module of any ambient VOA of CFT type can be used (\cref{thm:relbranch}\textup{(1)}). For strongly rational $H$, the kernel of coset translation, taken in all the branching spaces, is an algebra object in the product of the two known categories. Its local modules separate the simple constituents. Comparing two expansions of a torus two-point function shows that every local label occurs (\cref{thm:localcos,thm:alllocal}).

This supplies a finite list of simple modules and spaces of intertwining operators intrinsic to the coset (\cref{thm:cosrecover}). At each realized table we vary the coset fields in one inclusion $U\subseteq H$. Along any formal curve through this table, first-order rigidity makes the ambient VOA constant. Projecting differentiation to the coset then gives constant products in suitable bases. These curves suffice to compare the cosets over the function field as in the proof of \cref{thm:rankintro} (\cref{thm:cosfinite}). A simultaneous change of conformal vectors gives the general case (\cref{thm:relativeall}). The argument does not require the list to exhaust all simple $A$-modules. For conditions implying regularity, including $r_A\le3$, see \cref{cor:lowbranch,thm:solvcoset,thm:twocoset}.

\subsection{Reconstruction from partition functions}
Carpi and Codogni \cite[Conjecture 1.3 and Question 9.4]{CC} asked about reconstruction from partition functions for self-dual VOAs of CFT type. For simple unitary VOAs they recover a distinguished subalgebra and the module over it \cite[Theorem 12.19]{CC}. They also prove reconstruction when comparing a simple unitary VOA with a holomorphic lattice VOA or with a holomorphic VOA of charge $24$ with nonzero weight-one space \cite[Theorems 13.9 and 14.2]{CC}.

In the generality of their conjecture the answer is negative. We construct uncountably many pairwise nonisomorphic self-contragredient VOAs of CFT type at any given central charge with identical partition functions at every genus (\cref{thm:counterpart}). In an affine family the metric Lie algebra of currents degenerates to an abelian Lie algebra while the invariant form remains nondegenerate in every weight.

For two simple unitary VOAs we prove reconstruction up to unitary isomorphism, without rationality or any bound on generators (\cref{thm:unitrec}). The paired insertions give all orthogonal invariants of the triples of modes through any fixed weight, and real orthogonal orbits are compact.

In the paired sewing convention of \cite[Definition 3.2]{CC}, the exponent of each $q_i$ is the weight on the corresponding handle. Among strongly rational holomorphic VOAs of charge $c$, the single rational function of the $2g$ insertion points
\[
 [q_1^m\cdots q_g^m]Z_{V,g},\qquad
 m\ge\max(1,c/8-1),\qquad g\ge 2^{\,7^c},
\]
determines $V$ up to isomorphism (\cref{thm:effective}). A sufficient finite list of scalar Laurent coefficients can be computed from $c,m,g$. One genus works simultaneously for every allowed $m$. In the first version the bound grew linearly with $m$. For large $m$ we now recover the conformal vector from at most $\lceil c/24\rceil$ pairs of weight $m$ using the different growth rates of modular traces (\cref{prop:highhandles}). If $c\ge32$ and $V_1=0$, we can take $m\ge c/8-2$. In particular $m=2$ suffices at $c=24$, and also at $c=32$ when $V_1=0$.

The order of growth of the cutoff on individual handle weights is necessary. For arbitrarily large $c$ there are distinct holomorphic lattice VOAs whose coefficients agree at every genus when all handle weights are below $c/16-O(c^{3/4})$ (\cref{thm:manyhandles}). For a comparison of one strongly rational VOA with an arbitrary self-contragredient VOA of CFT type, see the hypotheses of \cref{thm:wgtrec,cor:closedcurrent}.


\section{Finite sets of modes and character bounds}\label{sec:chars}

For a strongly rational holomorphic VOA the dimensions through weight $\lfloor c/24\rfloor$ determine the character. Thus the character is unique at $c=8,16$ and depends only on $\dim V_1$ at $c=24,32,40$ \cite[Lemma 2.1]{DMSmall}, \cite[Lemma 5]{AMM}. Reductivity and the rank bound for $V_1$ \cite[Theorems 1 and 2]{DMRank} already give character finiteness in these cases. At $c=48$ one must also control $\dim V_2$. For genus-two constraints on low weights see Keller, Mathys and Zadeh \cite[Section 5]{KMZ}.

\subsection{An injective truncation}

For a simple VOA $V$ and an irreducible module $M$, injectivity of the full field map
$V\otimes M\to M((z))$ is a basic tool in quantum Galois theory
\cite[Lemma 3.1]{DMG}, \cite[Proposition 2.6 and Theorem 2.14]{LiND}.
On finite-dimensional subspaces one can retain a finite interval of coefficients, as in \cite[p.~3]{HMT} and \cite[(2.8) and Lemma 2.2]{DMC}.
We need a choice uniform in the algebra, the module and the dimensions of the subspaces.
We use the polynomial dependence of a commutator on the mode index, as in \cite[(3.1) and Section 3]{Shen}. Here the top coefficient gives a contraction with an arbitrary functional on a whole weight space.

Write $(\ ,\ )$ for a nondegenerate invariant bilinear form on a VOA of CFT type, normalized by $(\vac,\vac)=1$. It is symmetric and pairs different weights orthogonally. We use
\begin{equation}\label{eq:adjoint}
 (Y(a,z)b,u)=
 (b,Y(e^{zL(1)}(-z^{-2})^{L(0)}a,z^{-1})u).
\end{equation}
In particular $L(k)^*=L(-k)$. For $a,u\in V_r$, put $b=\vac$ in \eqref{eq:adjoint} and take the constant coefficient of $z$. Since all the terms on the right then pair the vacuum with a vector of weight zero,
\begin{equation}\label{eq:contract}
 (a,u)\vac=(-1)^r\sum_{i=0}^{r}\frac1{i!}(L(1)^ia)_{2r-i-1}u .
\end{equation}

\begin{proposition}\label[proposition]{prop:inject}
Let $V$ be a VOA of CFT type with a nondegenerate invariant bilinear form.
Let $M=\bigoplus_{s\ge0}M(s)$ be a $\Z_{\ge0}$-graded weak $V$-module, with $u_m$ of degree $\wt u-m-1$.
For $r\ge1$, $s\ge0$ and any set $D$ of $2r$ distinct integers greater than $s-r$, the map
\[
 V_r\otimes M(s)\longrightarrow\bigoplus_{d\in D} M(r+s+d),
 \qquad u\otimes v\longmapsto (u_{-d-1}v)_{d\in D}
\]
is injective. In particular, when the graded pieces are finite-dimensional,
\begin{equation}\label{eq:quadratic}
 \dim V_r\dim M(s)\le\sum_{j=2s+1}^{2s+2r}\dim M(j).
\end{equation}
\end{proposition}

\begin{proof}
Let $\sum_\ell u^\ell\otimes v^\ell$ be in the kernel. Fix $a\in V_r$, $0\le i\le r$ and set $b=L(1)^ia$, $p=2r-i$. For each $d\in D$ take $m=p-1+d$. Then $m\ge r-i+s$, so $b_mM(s)=0$. Moreover $b_kV_r=0$ for $k\ge p$. Hence
\[
 0=\sum_\ell [b_m,u^\ell_{-d-1}]v^\ell
   =\sum_{k=0}^{p-1}\binom{m}{k}
       \sum_\ell(b_ku^\ell)_{p-2-k}v^\ell .
\]
The final mode index is independent of $d$. The right side is a polynomial in $m$ of degree at most $p-1<2r$ with values in $M(s)$. Its $2r$ distinct zeros force its coefficient of $m^{p-1}$ to vanish, including when $p=1$. Thus
\[
 \sum_\ell (b_{p-1}u^\ell)_{-1} v^\ell=0 .
\]
Sum over $i$ with coefficients $(-1)^r/i!$ and apply \eqref{eq:contract}. We obtain
$\sum_\ell(a,u^\ell)v^\ell=0$ for all $a\in V_r$. Nondegeneracy on $V_r$ proves injectivity. Taking $D=\{s-r+1,\ldots,s+r\}$ gives \eqref{eq:quadratic}.
\end{proof}

\begin{remark}\label[remark]{rem:endpoint}
For $M=V$ and $s=r$ the upper endpoint $4r$ of this consecutive truncation cannot be decreased in general. In the holomorphic lattice VOA for $E_8^{\oplus r}$ take $\alpha$ with one root in each summand. Then $e^\alpha$ has weight $r$ and the lattice vertex operator formula \cite[(3.26)]{Dong} gives
\[
 Y(e^\alpha,z)e^\alpha=\varepsilon(\alpha,\alpha)z^{2r}
             \big(e^{2\alpha}+O(z)\big),\qquad \varepsilon(\alpha,\alpha)\ne0 .
\]
The tensor $e^\alpha\otimes e^\alpha$ is missed by all coefficients with $1\le d<2r$. This concerns injectivity of the truncation. It leaves open possible improvements of the numerical bound.
\end{remark}

\subsection{An estimate valid at every temperature}

For a module graded as in \cref{prop:inject} write $F_M(t)=\sum_{s\ge0}\dim M(s)e^{-ts}$. If the conformal weights of an ordinary module lie in $h+\Z_{\ge0}$ with $h$ its lowest weight, we use $M(s)=M_{h+s}$. In particular this applies to a simple ordinary module. The comparison in the proof of \cite[Theorem 7.3]{Shen} uses permutation twists to compare $F_A(t)^k$ and $F_A(t/k)$ up to constants as $t\downarrow0$, where $A$ is the faithful quotient associated to a $C_2$-cofinite irreducible twisted module. For $k=2$ the following one-sided inequality has constant one and holds on the whole positive axis.

\begin{proposition}\label[proposition]{prop:thermal}
Under the hypotheses of \cref{prop:inject}, suppose $F_V(t)$ and $F_M(t)$ are finite for every $t>0$. Then
\begin{equation}\label{eq:modulethermal}
 F_V(t)F_M(t)\le F_M(t/2)\qquad(t>0).
\end{equation}
In particular $F_V(t)^2\le F_V(t/2)$.
\end{proposition}

\begin{proof}
Fix $t>0$. On $V^{\otimes N},M^{\otimes N}$ use the total grading and the product form on the VOA. This form is invariant and nondegenerate. For each pair of total levels $r,s$ we have
\[
 e^{-t(r+s)}\dim(V^{\otimes N})_r\,\dim(M^{\otimes N})(s)
                                      \le F_M(t/2)^N .
\]
Indeed the output levels in \eqref{eq:quadratic} are at most $2(r+s)$, so each of those output states has weight factor at least $e^{-t(r+s)}$. For $r=0$ use just the output level $s$.

Now retain levels $0,\ldots,L$ in each input factor and denote the corresponding partial sums by $F_{V,\le L}$ and $F_{M,\le L}$. Each total level lies between $0$ and $NL$. Grouping the terms by the two totals and applying the bound above gives
\begin{equation}\label{eq:finitepowers}
  \big(F_{V,\le L}(t)F_{M,\le L}(t)\big)^N
         \le (NL+1)^2 F_M(t/2)^N .
\end{equation}
For fixed $L$ the factor $(NL+1)^{2/N}$ tends to one. Take $N$th roots, let $N\to\infty$ and then let $L\to\infty$.
\end{proof}

We next relate two positivity assumptions. Categorical dimensions always refer to the ribbon structure of the module category given by the VOA.

\begin{lemma}\label[lemma]{lem:positive}
Let $V$ be strongly rational, with simple modules $M^0=V,M^1,\ldots,M^{d-1}$. If $V$ is positive, all simple objects have positive categorical dimension. If all these dimensions are positive, then the vacuum row of $S$ is strictly positive and all simple modules have nonnegative lowest conformal weight.
\end{lemma}

\begin{proof}
Let $h$ be the minimum of the lowest weights $h_j$ of the $M^j$, and put $p_j=\dim M^j_h$. We use the modular representation on trace functions, with matrices $S,T$ for inversion and translation \cite{Zhu,DLM,DLN}. The weights and central charge are rational. The traces converge on $\HH$, and
\begin{equation}\label{eq:sasym}
 \lim_{s\downarrow0}e^{-\pi^2(c-24h)/(6s)}\chi_{M^j}(is/(2\pi))
   =\lim_{s\downarrow0}\sum_a S_{ja} e^{-4\pi^2 (h_a-h)/s} F_{M^a}(4\pi^2/s)
   =(Sp)_j .
\end{equation}
Thus $Sp$ is nonzero and entrywise nonnegative. By \cite[Theorems 3.4, 3.9 and 3.10]{DLN}, $S$ is symmetric, the vacuum column is proportional to the categorical dimensions, which are all nonzero, and $S^2$ is charge conjugation.

For positive $V$, $p$ is the first basis vector. Hence $S_{j0}>0$ for all $j$ and $S_{j0}/S_{00}>0$, proving the first assertion. Conversely, if the categorical dimensions are positive, the proportionality scalar is positive by the vacuum component of $S\chi(i)=\chi(i)$, as in \cite[Proposition 3.5]{MR}. It follows that $p_0=(S^2p)_0>0$, so $h=0$. This last argument allows nonvacuum simple modules of lowest weight zero.
\end{proof}

\begin{corollary}\label[corollary]{cor:thermal}
Let $V$ be a strongly rational VOA of central charge $c$ and let $c_{\rm eff}=c-24h_{\min}$, where $h_{\min}$ is the smallest lowest weight of a simple module. Then $c_{\rm eff}\ge0$ and
\begin{equation}\label{eq:thermal}
 F_V(t)\le e^{\pi^2c_{\rm eff}/(6t)} \quad(t>0),\qquad
 \dim V_{\le n}\le e^{2\pi\sqrt{c_{\rm eff}n/6}}\quad(n\in\Z_{\ge0}).
\end{equation}
If $c_{\rm eff}=0$, then $V=\C\vac$. If the simple modules all have positive categorical dimension, $c_{\rm eff}=c$.
\end{corollary}

\begin{proof}
By \eqref{eq:sasym} and $\chi_V(is/(2\pi))=e^{cs/24}F_V(s)$,
\[
 0\le\limsup_{s\downarrow0}s\log F_V(s)\le \pi^2c_{\rm eff}/6 .
\]
For this bound it suffices that the limit in \eqref{eq:sasym} is finite. By \cref{prop:thermal}, $t\log F_V(t)\le (t/2)\log F_V(t/2)$. Iterating and using the upper limit at zero proves the first estimate. For $c_{\rm eff}=0$ it forces $F_V=1$. For $n,c_{\rm eff}>0$ take $t=\pi\sqrt{c_{\rm eff}/(6n)}$ in $\dim V_{\le n}\le e^{nt}F_V(t)$. The case $n=0$ follows from CFT type, and the last assertion from \cref{lem:positive}.
\end{proof}

\subsection{A common norm and the positive case}\label{sec:positivechars}

\emph{An observation for both proofs.}
Let $f$ be a character vector or the difference of two character vectors with the same matrices $S,T$. Its Fourier coefficients are real, so $\overline{f(\tau)}=f(-\bar\tau)$. By symmetry of $S$ \cite[Theorem 3.4(i)]{DLN},
\begin{equation}\label{eq:charnorm}
 \|f(-1/\tau)\|^2
   =f(\tau)^\top S f(1/\bar\tau)
   =f(\tau)^\top f(-\bar\tau)=\|f(\tau)\|^2 .
\end{equation}
Translation preserves the norm since $T$ is diagonal with entries of absolute value one. If $f$ tends to zero at infinity, the invariant function $\|f\|^2$ attains its maximum in $\HH$ by restriction to a fundamental domain. It is subharmonic, being a sum of squared absolute values of holomorphic functions. The maximum principle gives $f=0$.

We will use this twice in \cref{sec:twovalues}, first for $f=\chi$ and then for a difference. For the holomorphic case it already suffices to combine the uniqueness argument with the vacuum row estimate below.

\begin{proposition}\label[proposition]{prop:poschars}
Fix a central charge $c$ and a positive integer $r$. Among strongly rational VOAs of central charge $c$ and rank at most $r$ whose simple modules all have positive categorical dimension, there are only finitely many character vectors. This applies in particular to positive strongly rational VOAs and to strongly rational holomorphic VOAs.
\end{proposition}

\begin{proof}
By rank finiteness \cite[Theorem 3.1]{BNRW}, only finitely many modular categories occur, up to equivalence. Once a category and a labeling of its simple objects are chosen, $S$ is determined up to sign and $T$ is the twist matrix times $e^{-2\pi i c/24}$ \cite[Theorem 3.10]{DLN}. There are therefore only finitely many representations to consider. We use the matrices on the full list of irreducible modules throughout, allowing linear relations between their characters.

Fix such a representation. By \cref{lem:positive,cor:thermal},
\[
 0<S_{0j}\chi_{M^j}(i)\le\sum_a S_{0a}\chi_{M^a}(i)
      =\chi_V(i)=e^{\pi c/12}F_V(2\pi)\le e^{\pi c/6}.
\]
An exponent $\lambda\le0$ in the $j$th component belongs to $[-c/24,0]$ and satisfies $e^{2\pi i\lambda}=T_{jj}$. Its coefficient is a nonnegative integer at most $e^{2\pi\lambda+\pi c/6}/S_{0j}$. There are finitely many choices for all these coefficients together.

Agreement at these exponents makes the difference tend to zero at infinity, so \eqref{eq:charnorm} and the maximum principle give equality.
\end{proof}

\begin{remark}\label[remark]{rem:tw}
If one starts with a rational, $C_2$-cofinite VOA of CFT type as in \cite[Section 2.1]{TW}, simplicity follows by decomposing the adjoint module into irreducible modules. Its one-dimensional degree-zero subspace lies in a single summand and generates the VOA. Its contragredient is then irreducible with lowest weight zero, so positivity implies self-contragredience.
\end{remark}

For a strongly rational holomorphic VOA the scalar multiplier $\rho_c$ satisfies
\begin{equation}\label{eq:mult}
 \rho_c(S)=1,\qquad \rho_c(T)=e^{-2\pi i c/24},\qquad \rho_c^3=1.
\end{equation}
Indeed the first equality follows by evaluating at $i$ and the third from $(ST)^3=S^2$ in $\SL$. In particular $c\in8\Z_{\ge0}$, as in \cite[Lemma 2.4 and Corollary 2.5]{FM}. Writing $\cX_c$ for the set of characters in this case, \eqref{eq:thermal} gives
\[
 |\cX_c|\le
 \prod_{j=1}^{\lfloor c/24\rfloor}
 \left(1+\left\lfloor e^{2\pi\sqrt{cj/6}}\right\rfloor\right).
\]
Indeed the exponents through zero correspond to $0\le j\le\lfloor c/24\rfloor$, and the vacuum coefficient is fixed.


\section{Character finiteness from four-point functions}\label{sec:fusion}

We now prove \cref{thm:characters} without the sign condition of \cref{prop:poschars}. In general the vacuum character need not transform under inversion into a positive linear combination of the simple characters. We will use the intertwining operators between all the simple modules. A four-point estimate bounds the lowest weights and compares a product of two weight multiplicities with a sum of multiplicities. We sum this inequality at one point of the imaginary axis, chosen so that modular inversion gives the same trace on both sides. The estimate will also serve as a reconstruction lemma in \cref{sec:othergenera}.

\subsection{Channels for a four-point function}

Let $M^i$ be the simple modules of a strongly rational VOA, with $M^0=V$, and write $i^\vee$ for the label of the contragredient. We use $M^i_t$ for the space of \emph{conformal weight} $t$, so $M^i_{h_i+s}=M^i(s)$ is the space at level $s$ above the lowest weight $h_i$. Put
\[
 \mathcal I_{ij}^p=I\binom{M^p}{M^i\ M^j},\qquad
 N_{ij}^p=\dim\mathcal I_{ij}^p,\qquad
 m_4=\max_{i,j,l,s}\sum_p N_{ij}^p N_{pl}^s,\qquad
 h_{\min}=\min_i h_i .
\]
Here $I$ is the space of intertwining operators. For $\mathcal Y\in\mathcal I_{ij}^p$ and homogeneous $a,b$ of weights $A,B$, write
\begin{equation}\label{eq:weightout}
 \mathcal Y(a,z)b=\sum_t z^{t-A-B}\mathcal Y_t(a,b),
                 \qquad \mathcal Y_t(a,b)\in M^p_t .
\end{equation}
The index in $\mathcal Y_t(a,b)$ specifies the output weight.

We describe the analytic input and the choices of bases. The module category is modular by \cite[Theorem 4.6]{HRig}. We choose bases of the $\mathcal I_{ij}^p$, using the given module operators for $\mathcal I_{0j}^j$ and their opposite operators for $\mathcal I_{j0}^j$. For VOAs with equivalent ribbon categories and the same labeling, we can make these choices with the same fusing and braiding matrices. Indeed, identify $\mathcal I_{ij}^p$ with $\operatorname{Hom}(M^i\boxtimes M^j,M^p)$ at $1$, and transport bases of these morphism spaces by a tensor equivalence respecting the labeling. By the characterizations of the associativity and commutativity isomorphisms in \cite[Sections 1 and 2]{HRig}, transport along the positive real axis gives the fusing matrices, and the prescribed half-turn gives the exchange maps. In particular the skew-symmetry maps
\begin{equation}\label{eq:skewio}
 \Omega(\mathcal Y)(b,z)a=e^{zL(-1)}\mathcal Y(a,e^{\pi i}z)b
\end{equation}
are fixed in these bases. The opposite half-turn differs by the scalar from \eqref{eq:weightout}, fixed by the twists. We take real logarithms on the positive real axis and continue all powers along the indicated paths.

Let $\vac^*$ denote the linear functional taking the coefficient of the vacuum. For each $i$ the chosen basis vector $\mathcal B_i\in\mathcal I_{i\,i^\vee}^{0}$ defines a nondegenerate contragredient pairing $(\ ,\ )_i$ between $M^i$ and $M^{i^\vee}$ by
\begin{equation}\label{eq:pairingio}
 \vac^*\mathcal B_i(a,z)b=
 \big(e^{z^{-1}L(-1)}e^{zL(1)}e^{\pi i L(0)} z^{-2L(0)}a,b\big)_i .
\end{equation}
Indeed this is the standard intertwining operator to $V'\simeq V$, up to a nonzero scalar absorbed in the pairing \cite[(4.53)--(4.55)]{LiReg}. We use the two ordered pairings separately. No symmetry assumption on a self-contragredient simple module is needed. In weight $A$, for $a,b$ of that same weight, we have the inverse formula
\begin{equation}\label{eq:pairinverse}
 (a,b)_i=e^{-\pi i A}\sum_{j\ge0}\frac1{j!}
                    \vac^*\mathcal B_i(L(1)^j a,1)b .
\end{equation}
In fact $e^{\pi i L(0)}e^{L(1)}a=e^{\pi i A}e^{-L(1)}a$, and only the degree-zero term of $e^{L(-1)}a$ relative to $A$ pairs with $b$.

We will rotate three inputs while keeping the numerical channel changes fixed. In particular a transpose will not require additional choices of bases.

\begin{lemma}\label[lemma]{lem:fixedtranspose}
Use the above choices and put $D=e^{L(1)}e^{\pi i L(0)}$. For $\mathcal Y\in\mathcal I_{ij}^p$ there is an operator $\mathcal Y^\sharp\in\mathcal I_{i\,p^\vee}^{j^\vee}$ with
\begin{equation}\label{eq:fixedtranspose}
       (v,\mathcal Y(a,1)b)_{p^\vee}
             =(\mathcal Y^\sharp(Da,1)v,b)_{j^\vee}.
\end{equation}
The matrix of $\sharp$ is the same for all realizations. So is the scalar comparing $(\ ,\ )_i$ with the transpose of $(\ ,\ )_{i^\vee}$.
\end{lemma}

\begin{proof}
The scalar exists by Schur's lemma. Compare the vacuum coefficients of $\Omega(\mathcal B_i)$ and $\mathcal B_{i^\vee}$ on lowest vectors using \eqref{eq:pairingio}. The exchange factor $e^{-2\pi i h_i}$ is fixed by the twist.

Move the insertion paired with the output to infinity. For $x>0$ write
\[
  E=L(1),\qquad D_x=e^{xE}e^{\pi i L(0)}x^{-2L(0)},\qquad D_1=D .
\]
Fuse the insertions at $x$ and $1$ for $1<x<2$. This defines $\mathcal H\in\mathcal I_{p^\vee\,i}^{j^\vee}$ by the fixed fusing matrix,
\[
 \vac^*\mathcal B_{p^\vee}(u,x)\mathcal Y(a,1)b
    =\vac^*\mathcal B_{j^\vee}(\mathcal H(u,x-1)a,1)b .
\]
To apply \eqref{eq:pairingio} on the right we need just the coordinate change
\begin{equation}\label{eq:mobrotate}
 D\mathcal H(u,x-1)=
    \mathcal H\big(D_xu,e^{\pi i}(1-1/x)\big)D .
\end{equation}
Indeed conjugation by $e^{-tE}$ sends the point $z$ to $z/(1+tz)$ and the state $u$ to $e^{-t(1+tz)E}(1+tz)^{-2L(0)}u$, as follows by differentiating and using the $E$-commutator. Set $t=1$, $z=x-1$ and act by $e^{\pi i L(0)}$.

Now choose $u=D_x^{-1}v$. By \eqref{eq:pairingio} the fusing identity becomes
\[
 \big(e^{L(-1)/x}v,\mathcal Y(a,1)b\big)_{p^\vee}
   =\big(\mathcal H(v,e^{\pi i}(1-1/x))Da,e^E b\big)_{j^\vee}.
\]
The left side is a convergent power series in $1/x$ for $|x|>1$ by product convergence. The right side is a finite sum of powers of $1-1/x$ with the indicated branch. Continue along $x>1$ and let $x\to\infty$. Transposing $e^E$ and using \eqref{eq:skewio} gives \eqref{eq:fixedtranspose} with $\mathcal Y^\sharp=\Omega(\mathcal H)$.
\end{proof}

\emph{Rotating all three slots.}
We record the cyclic version, which will serve both for reconstruction and for transposing a truncated action. Put $E=L(1)$. For $I\in\mathcal I_{ij}^p$ let $J$ be the exchange with the negative half-turn,
\[
        J(u,z)b=e^{zL(-1)}I(b,e^{-\pi i}z)u ,
       \qquad \mathcal R I=J^\sharp\in\mathcal I_{j\,p^\vee}^{i^\vee}.
\]
For homogeneous $\lambda\in M^{p^\vee}$, $b\in M^i$, $u\in M^j$ we have
\begin{equation}\label{eq:rotatetest}
   (\lambda,I(b,1)u)_{p^\vee}
       = e^{\pi i(\wt\lambda-\wt b)}
           \big((\mathcal R I)(e^E u,1)e^{-E}\lambda,b\big)_{i^\vee}.
\end{equation}
Indeed $I(b,1)u=e^{L(-1)}J(u,e^{\pi i})b$. Move the exponential to $\lambda$ and use \eqref{eq:weightout}. The term $E^j\lambda$ acquires the extra sign $(-1)^j$, giving
\[
    e^{\pi i(\wt\lambda-\wt b-\wt u)}(e^{-E}\lambda,J(u,1)b)_{p^\vee}.
\]
Apply \eqref{eq:fixedtranspose} and use $Du=e^{\pi i\wt u}e^E u$. The changes on the three vectors are separately invertible on every weight truncation, since the phase splits between two slots and $E$ lowers weight. The channel change $\mathcal R$ is fixed and invertible, by nondegeneracy of the pairings and equality of the fusion multiplicities by rigidity.

Consider four homogeneous inputs $a,b,u,v$ of weights $A,B,C,D$ in simple modules with $v$ in the dual of the output module. For fixed labels take the vector of functions
\begin{equation}\label{eq:modulefour}
 F(z)=\Big(\big(v,\mathcal Y(a,1)\mathcal Z(b,z)u\big)\Big)_{\mathcal Y,\mathcal Z}
\end{equation}
over all basis choices compatible with the three input labels and the output. The pairing in this notation has its first argument in the dual label, with the corresponding subscript suppressed. Each choice of intermediate module and basis elements is called a channel. There are at most $m_4$ channels. The convergence, continuation and associativity theorems for intertwining operators \cite[Theorems 3.5 and 3.7 and Remark 3.8]{HDiff}, \cite[Section 1, in particular (1.13)--(1.15)]{HVer} give the following expansions.
\begin{itemize}
 \item At $0$ use \eqref{eq:modulefour} as written, fusing $b,u$. An intermediate weight $t$ gives power $z^{t-B-C}$.
 \item Near $1$ use the iterate in which $a,b$ fuse. The term of weight $t$ has the factor $(1-z)^{t-A-B}z^{D-t-C}$.
 \item At $\infty$ exchange the order, placing $b$ at $z$ on the outside. Scale both coordinates by $z^{-1}$, so the result has a common factor $z^{D-A-B-C}$ and $a$ is at $z^{-1}$. Thus $a,u$ fuse, with power $(1/z)^{t+B-D}$ including the common factor.
\end{itemize}
At each of these three points all channels in the corresponding basis are used. The matrices changing the bases are constant. The loops around $0,1$ act by the diagonal power multipliers in the respective bases, and generate monodromy. Thus for fixed labels, weights and the above choices of fusing and braiding matrices, these same continuation rules hold on the complex linear span of the vectors \eqref{eq:modulefour}, even from different VOAs. We will need this last uniformity in reconstructing families.

\subsection{Orders on the sphere and at the cusps}\label{sec:orderlemma}

Two order estimates enter the proof of \cref{thm:rankintro}, first at three punctures of the sphere and then at the cusps of $\Gamma_0(2)$. Both follow from the same Wronskian argument, cf.\ \cite[Sections 2 and 3]{MM}. The bases at different points can be chosen independently. Thus to bound one function we can include it in the basis just at the point of interest. The final, unitary case of the lemma is used to improve the numerical cutoffs.

\begin{lemma}\label[lemma]{lem:orders}
Let $\mathcal L$ be an $m$-dimensional space of holomorphic functions, $m>0$.
\begin{enumerate}
\item On the sphere with $b$ punctures including $\infty$, allow multivalued functions and assume $\mathcal L$ is stable under continuation. Assume also that at each puncture $P$ the functions are meromorphic in a finite root of a local parameter. For any basis at $P$ let $\nu_{P,j}$ be its orders in the local parameter itself. Then
\begin{equation}\label{eq:sphereorders}
               \sum_{P,j}\nu_{P,j}\le (b-2)\binom m2 .
\end{equation}
\item On $\HH$, suppose $\mathcal L$ is stable under the slash action of rational weight $k$ for a finite-index subgroup $\Gamma\subseteq\SL$. For each $\gamma\in\Gamma\backslash\SL$ choose a basis of $\mathcal L|_k\gamma$. Assume the expansions at infinity are Laurent series in a finite root of $q$ with polynomial coefficients in $\tau$ of bounded degree. Let $\nu_{\gamma,j}$ be the resulting orders in $q$. Then
\begin{equation}\label{eq:cusporders}
             \sum_{\gamma,j}\nu_{\gamma,j}
                   \le [\SL:\Gamma]\,\frac{m(k+m-1)}{12}.
\end{equation}
\end{enumerate}

If the continuation or slash matrices on $\mathcal L$ are bounded, let $\alpha_P$ or $\alpha_\gamma$ be lower bounds for all the orders at the indicated place. Then
\begin{equation}\label{eq:unitorder}
          \sum_P\alpha_P\le0,\qquad
          \sum_\gamma\alpha_\gamma\le [\SL:\Gamma]\, k/12 ,
\end{equation}
respectively. On the sphere if all $\alpha_P=0$, the functions are constant.
\end{lemma}

\begin{proof}
The Wronskian of a basis is nonzero by analytic linear independence. A change of basis multiplies it by a constant.

On the sphere the determinant multipliers of the local loops are roots of unity. The loops generate the fundamental group, so a power of the Wronskian is meromorphic on the sphere. Its only possible poles are at the punctures. In the Wronskian itself the derivatives in $z$ cost at most $\binom m2$ in order at each finite point and gain at least $\binom m2$ at infinity. Summing gives \eqref{eq:sphereorders}.

On $\HH$ the Wronskian has weight $\kappa=m(k+m-1)$. Indeed in differentiating slash transforms the lower derivatives only add earlier rows, and the diagonal factors have weights $k,k+2,\ldots,k+2m-2$. Multiply the Wronskians of the transformed bases over the cosets. The product transforms on $\SL$ with weight $[\SL:\Gamma]\kappa$ up to constants. Take a power making the weight even integral, then a further power killing the character since $\SL$ has finite abelianization. The result is meromorphic at infinity, since periodicity excludes nonconstant polynomials in the expansion. Derivatives in $\tau$ do not decrease the $q$-order. The valence formula gives \eqref{eq:cusporders}.

For \eqref{eq:unitorder} write $F$ for a column of basis functions. Use a Hermitian norm invariant under the matrices, obtained by averaging over their compact closure, including phases for the choices of powers. On the sphere take the norm of
\[
                    F(z)\prod_{P\ne\infty}(z-P)^{-\alpha_P}.
\]
It is single-valued, subharmonic and bounded near the finite punctures. If the sum of the bounds were positive it would tend to zero at infinity, contradicting the maximum principle. If all bounds are zero the norm is constant, hence the components are constant by taking the Laplacian of the squared norm.

In the modular case put $d=[\SL:\Gamma]$. The function
\[
          |\Delta(\tau)|^{-dk/12}\prod_{\gamma\in\Gamma\backslash\SL}
                                  \|(F|_k\gamma)(\tau)\|
\]
is invariant under $\SL$. It is subharmonic, since it is the norm of $\Delta^{-dk/12}\bigotimes_\gamma (F|_k\gamma)$ with any local choice of the power. A strict failure of the second inequality makes it tend to zero at the cusp, even with the allowed polynomial factors. The maximum principle again gives a contradiction.
\end{proof}

When the coefficients in an expansion are constant and the powers lie in one translate of $\delta\Z$ with $\delta>0$, elimination gives a basis with distinct leading powers. A lower bound $\alpha$ on all orders then gives a lower bound $m\alpha+\delta\binom m2$ on their sum. We will also use this within a group of channels of the same exponent modulo $\Z$.

For each nonempty system of channels let $d$ count the channels, including multiplicities, before evaluating on states. Let $e_P$ be the order on this channel space of the local monodromy at $P=0,1,\infty$ modulo scalars. By the three expansions, $e_P$ is the least common multiple of the denominators of the differences of the intermediate weights at $P$. Write $N_\theta$ for the least common multiple of the orders of the simple twists and set
\begin{equation}\label{eq:channelcost}
  \eta=\frac{d-1}{2}\max\left(0,1-\sum_P 1/e_P\right),\qquad
  \eta_4=\max\eta\le\frac{m_4-1}{2}\max(0,1-3/N_\theta),
\end{equation}
where the maximum is over all four external labels. In taking it one may use $\eta=0$ on every unitarizable system, that is, one with monodromy preserving a positive definite Hermitian form.

\begin{lemma}\label[lemma]{lem:wr4}
For fixed labels and weights as above let $F$ be any vector in the linear span of the columns \eqref{eq:modulefour}. Suppose in the three expansions in their respective channel bases the terms of intermediate weights $t<b_0,t<b_1,t<b_\infty$ vanish, respectively. If $F\ne0$, then
\begin{equation}\label{eq:riemann}
 b_0+b_1+b_\infty\le A+B+C+D+\eta .
\end{equation}
Consequently if the reverse strict inequality holds, the terms below the three cutoffs determine $F$ linearly throughout the span.
\end{lemma}

\begin{proof}
The orders of the components at the three points are bounded below by
\[
    \alpha_0=b_0-B-C,\qquad
    \alpha_1=b_1-A-B,\qquad
    \alpha_\infty=b_\infty+B-D .
\]
In the unitary case the component span has bounded monodromy, so \eqref{eq:unitorder} gives $\sum_P\alpha_P\le0$.

In general let $m\le d$ be the dimension of the scalar span of the components. At $P$ all powers lie in one translate of $e_P^{-1}\Z$. Thus \eqref{eq:sphereorders} with three punctures gives
\[
               \sum_P\left(m\alpha_P+\frac1{e_P}\binom m2\right)
                       \le \binom m2 .
\]

This proves \eqref{eq:riemann}. The final assertion follows by injectivity of the linear map taking the indicated coefficients. For a fixed VOA this is a finite list since the weights belong to finitely many translates of $\Z_{\ge0}$.
\end{proof}

\subsection{An injective truncation for two simple modules}

Use the unshifted trace
\[
                      Q_i(t)=\tr_{M^i}e^{-tL(0)} \qquad(t>0).
\]
For two simple labels $i,j$ use the four-point channels of \eqref{eq:modulefour} with labels $i^\vee,i,j,j^\vee$. Put
\[
 \begin{aligned}
    m_{ij}&=\sum_p(N_{ij}^p)^2,\\
    a_{ij}&=\min\{h_p\mid N_{i^\vee i}^p N_{jj^\vee}^p>0\},&
    b_{ij}&=\min\{h_p\mid N_{i^\vee j}^p>0\}.
 \end{aligned}
\]
In particular $m_4=\max_i m_{ii}$. Indeed Cauchy--Schwarz after using duality gives $m_4=\max_{i,j} m_{ij}$, and changing the pairing gives $m_{ij}=\sum_p N_{i^\vee i}^p N_{jj^\vee}^p\le\sqrt{m_{ii}m_{jj}}$. Also $a_{ij},b_{ij}$ are the least intermediate weights at one and infinity respectively. Use $\eta_{ij}$ for their constant in \eqref{eq:channelcost}.

\begin{proposition}\label[proposition]{prop:ioinj}
Let $M^i,M^j$ be simple modules of a strongly rational VOA. Put $E_{ij}=\eta_{ij}-a_{ij}-b_{ij}$. For any weights $u,v$, the map
\begin{equation}\label{eq:singleio}
 M^i_u\otimes M^j_v\longrightarrow
       \bigoplus_{p,\mathcal Y} M^p_{\le 2u+2v+E_{ij}}
\end{equation}
given by the indicated components of $b\otimes w\mapsto\mathcal Y(b,1)w$ for a basis of each $\mathcal I_{ij}^p$ is injective. In particular, if $h_i=h_{\min}$ then
\begin{equation}\label{eq:minweight}
                h_{\min}\ge-\eta_{ii}\ge-\eta_4\ge-(m_4-1)/2 .
\end{equation}
\end{proposition}

\begin{proof}
For a kernel element $\sum_\lambda b_\lambda\otimes u_\lambda$, sum the columns \eqref{eq:modulefour} over $\lambda$ with these inner inputs. Take $a\in M^{i^\vee}_A$ with $A\le u$ and $w\in M^{j^\vee}_v$ as the outside vectors. The three intermediate weights are bounded below by
\[
      2u+2v+E_{ij},\qquad a_{ij},\qquad b_{ij}
\]
with strict inequality at zero. Since the bounds sum to $2u+2v+\eta_{ij}$, the column vanishes by \cref{lem:wr4}. At one take the vacuum channel and its coefficient of intermediate weight zero. This gives
\[
          \sum_\lambda \vac^*\mathcal B_{i^\vee}(a,1)b_\lambda\,
                    (w,u_\lambda)=0 .
\]
For $a_0\in M^{i^\vee}_u$ substitute $a=L(1)^\ell a_0$ for every $\ell\ge0$. By \eqref{eq:pairinverse} we get $\sum_\lambda(a_0,b_\lambda)(w,u_\lambda)=0$ for all $a_0,w$, proving injectivity.

Choose $i$ with $h_i=h_{\min}$ and take $j=i$, $u=v=h_{\min}$. The source is nonzero. The cutoff is at most $2h_{\min}+\eta_{ii}$, since $a_{ii},b_{ii}\ge h_{\min}$. It must be at least $h_{\min}$, giving \eqref{eq:minweight}. In the Yang--Lee model the nonvacuum label has weight $-1/5$, two channels and all three $e_P=5$, giving equality in the first inequality.
\end{proof}

For later comparisons, fix the labeled ribbon category. The twists fix the fractional parts of the intermediate weights, and \eqref{eq:minweight} bounds them from below uniformly in the realization. Thus for any three fixed cutoffs the coefficient map in \cref{lem:wr4} uses a common finite list of weights. A missing weight contributes zero.

\subsection{Two values of the character vector}\label{sec:twovalues}

Write $\chi_i=\chi_{M^i}$ and $X=\|\chi(\mathrm i/2)\|$. By \eqref{eq:charnorm},
\begin{equation}\label{eq:twovalues}
                 \sum_i\chi_i(2\mathrm i)^2=X^2 .
\end{equation}
We will bound this same sum by a constant times $X$. Only the case of two copies of a single weight space in \eqref{eq:singleio} is needed.

\emph{One label at a time.}
Use $M^i_u$ for both inputs and put $\alpha=u-c/24$. The source has dimension $(\dim M^i_u)^2$. Every output exponent is at most
\[
                  4u+E_{ii}-c/24=4\alpha+E_{ii}+c/8 .
\]
In $M^p$ the total multiplicity through exponent $b$ is at most $e^{\pi b}\chi_p(\mathrm i/2)$. Hence injectivity gives
\[
      \left(e^{-2\pi\alpha}\dim M^i_u\right)^2
           \le e^{\pi(E_{ii}+c/8)}\sum_p N_{ii}^p\chi_p(\mathrm i/2).
\]
The right side is independent of $u$. Take square roots, multiply by $e^{-2\pi\alpha}$ and sum over $\alpha\in h_i-c/24+\Z_{\ge0}$. On the left we get $\chi_i(2\mathrm i)$, on the right just a geometric sum times a constant. Squaring gives
\begin{equation}\label{eq:normfusion}
 \chi_i(2\mathrm i)^2
      \le \frac{e^{\pi(E_{ii}-4h_i+7c/24)}}{(1-e^{-2\pi})^2}
                      \sum_p N_{ii}^p\chi_p(\mathrm i/2).
\end{equation}
Here $E_{ii}-4h_i\le\eta_4-6h_{\min}\le7\eta_4$ by \eqref{eq:minweight}. The sum on the right is at most $\sqrt{m_{ii}}\,X$ by Cauchy--Schwarz.

\emph{Summing over the labels.}
Put $f_i=\operatorname{FPdim}M^i$ and $F=\sum_i f_i^2$. Rigidity gives $N_{ij}^p f_i\le f_j f_p$. Multiply by $N_{ij}^p$ and use $\sum_p N_{ij}^p f_p=f_i f_j$ to obtain
\begin{equation}\label{eq:fpchannels}
          m_{ij}\le \min(f_i^2,f_j^2),\qquad
          m_4\le F,\qquad \sum_j m_{ij}\le F .
\end{equation}
Indeed $m_4=\max_i m_{ii}$ as shown before \cref{prop:ioinj}, and the last bound follows by summing $m_{ij}\le f_j^2$.

Now $\sum_i\sqrt{m_{ii}}\le\sum_i f_i\le F$. Summing \eqref{eq:normfusion} and using \eqref{eq:twovalues} gives
\[
           X^2\le KX,\qquad
           K=\frac{F\,e^{7\pi(\eta_4+c/24)}}{(1-e^{-2\pi})^2}.
\]
Since $X>0$, this bounds $X$ itself. In particular each individual coefficient satisfies
\begin{equation}\label{eq:twovaluebound}
    \dim M^p_s\,e^{-\pi(s-c/24)}
                   \le\chi_p(\mathrm i/2)\le X\le K .
\end{equation}
For the uniform constant $K(C,r)$ in the abstract, one may use the formula for $K$ with $c,F,\eta_4$ replaced by $C,D(r),(D(r)-1)/2$, respectively, by \cref{prop:effchars} below.
\begin{proof}[\hypertarget{proof-characters}{Proof} of the finiteness assertion in \cref{thm:characters}]
By rank finiteness \cite[Theorem 3.1]{BNRW} we may fix the labeled modular category. In particular $F$ and $m_4$ are fixed. There are only finitely many choices for $S,T$ even though $c$ may vary. Indeed $S$ is fixed up to sign and $T$ is the twist matrix times a scalar \cite[Theorem 3.10]{DLN}. The relation $(ST)^3=S^2$ fixes the cube of that scalar once $S$ is chosen.

Fix $S,T$. The constant $K$ is bounded above in terms of $F,m_4,C$ by \eqref{eq:channelcost}. If a term $a q^\lambda$ with $\lambda\le0$ occurs in component $p$, then
\[
          1\le a\le a e^{-\pi\lambda}\le K,\qquad
          e^{2\pi i\lambda}=T_{pp}.
\]
Thus the same bound controls both the positive integer $a$ and $-\lambda$. The phase restricts $\lambda$ to a single coset of $\Z$, leaving only finitely many possibilities.

If two vectors agree on all these terms, their difference tends to zero at infinity. Apply \eqref{eq:charnorm} to this difference. By the maximum principle the vectors agree identically. Finally the leading vacuum exponent gives $-c/24$.
\end{proof}

For the proof of \cref{thm:rankintro} one can now go directly to \cref{sec:othergenera}. The rest of this section gives computable bounds without having to list the modular categories. The sharper trace estimates at arbitrary temperatures in \cref{sec:fusiontemp} will be needed only for later applications.

\subsection{The number of distinct twists}\label{sec:twists}

A bound on the number of distinct conformal weights modulo integers gives a uniform congruence subgroup. We give the numerical bounds explicitly. The argument applies even without a bound on the rank. For the role of dimension bounds in enumeration at bounded rank see \cite[Algorithm 4.1 and Remark 4.2]{BNRW} and \cite[Theorem 1.1]{LiDim}.

\begin{lemma}\label[lemma]{lem:twistlevel}
For a strongly rational VOA of rank $r$, let the positive integer $b$ bound the number of distinct eigenvalues of the genus-one matrix $T$. Let $s(n)$ count squares in $(\Z/n\Z)^\times$. Put
\[
    L=L(b)=\operatorname{lcm}\{p^a\le8b\mid p\text{ prime},\ a\ge1,\ s(p^a)\le b\}.
\]
Then $\ord(T)$ divides $L$, the genus-one representation is defined over $\Q(e^{2\pi i/L})$ in the simple basis and its kernel contains $\Gamma(L)$. Each exponent in the characters has reduced denominator at most $30b^2$.

Put $A=c_{\rm eff}/24$ and $d=\min(r,b^3)$. The translates of any one simple character span a space of dimension at most $d$. We have
\begin{equation}\label{eq:twistspread}
    h_{\max}-h_{\min}\le A+J(d,A),\qquad -24J(d,A)\le c\le c_{\rm eff},
\end{equation}
where $J(m,A)=(m-1)(A+m/12)$. For two such VOAs we may use common upper bounds on $A,d$. Any simple characters of the two VOAs agreeing through exponent $J(2d,A)$ agree identically.
\end{lemma}

\begin{proof}
Use the Galois symmetry and congruence theorem \cite[Theorems II and 3.10]{DLN}. For each eigenvalue of order $m$, its powers by squares of units modulo $m$ all occur, since units lift along reduction to a divisor. Thus $s(m)\le b$. For each prime power $p^a$ exactly dividing $\ord(T)$ some $m$ is divisible by $p^a$, giving $s(p^a)\le b$. On odd prime powers $s(p^a)=p^{a-1}(p-1)/2$, and $s(2^a)=\max(1,2^{a-3})$. Thus $p^a\le8b$. The multiplicative function $m/s(m)^2$ is at most one on prime powers except possibly at $2,3,5$, where the respective upper bounds are $8,3,5/4$. This also gives $m\le30b^2$.

Write $U(x),L_-(y)$ for the upper and lower unipotent matrices with off-diagonal entries $x,y$. Every element of $\mathrm{SL}_2(\Z/L\Z)$ is a product
\begin{equation}\label{eq:fourunip}
                    U(t)L_-(z)U(y)L_-(x).
\end{equation}
Indeed left multiplication by $U(-t)$ can make the upper right entry $y$ a unit. Choose $t$ prime by prime using primitivity of the second column. In $L_-(z)U(y)L_-(x)$ the diagonal entries are $1+yx,1+zy$. These determine $x,z$ since $y$ is a unit, and the determinant fixes the remaining entry.

Each unipotent subgroup spans a space of operators of dimension at most $b$, by diagonalizability of $T$ and conjugacy. The first factor in \eqref{eq:fourunip} acts on the row selecting a character by a scalar. This proves the bound $b^3$, and the bound $r$ is immediate.

In general let $g$ be a nonzero modular function for a congruence subgroup, holomorphic on $\HH$, whose translates span a space of dimension at most $m$ and have order in $q$ at least $-A$. Then
\begin{equation}\label{eq:levelval}
                              \ord_\infty g\le J(m,A).
\end{equation}
Indeed choose a basis of this span starting with $g$, of size $l\le m$. Apply \eqref{eq:cusporders} to that space for the full group in weight zero. The other $l-1$ orders are at least $-A$, giving $\ord_\infty g\le J(l,A)$.

Apply \eqref{eq:levelval} to each character and use $h_{\min}\le0=h_0$ to get \eqref{eq:twistspread}. A difference of characters has translates of dimension at most $2d$. This gives the last assertion.
\end{proof}


\subsection{Effective bounds in terms of rank}

To estimate the change from $c$ to $c_{\rm eff}$ we need a particular row of $S$.
Write $o$ for the unique label with all $S_{io}/S_{0o}>0$. It exists and is unique since the columns of ratios give the characters of the fusion algebra by the Verlinde formula \cite[Theorem 3.4]{DLN}, and the Frobenius--Perron dimension is the unique positive character \cite[Proposition 3.3.6(3)]{EGNO}. This is the minimal primary of Gannon \cite[Definition 3 and Fact 2]{Gannon}. 

By symmetry $S_{op}=S_{0o}f_p$. In particular $S_{0o}>0$, since
\[
          \chi_{M^o}(2i)=S_{0o}\sum_p f_p\chi_{M^p}(i/2)
\]
and all the character values here are strictly positive. Also $o^\vee=o$ by uniqueness of the positive dimension character and $S_{i,o^\vee}=S_{i^\vee,o}$. Thus $1=(S^2)_{oo}=S_{0o}^2 F$. In particular $S_{0o}=1/\sqrt F$.

\begin{lemma}\label[lemma]{lem:minprimary}
For a strongly rational VOA let $p_j$ be the dimension of the space of minimum weight $h_{\min}$ in the simple module $M^j$. Then $Sp$ is strictly positive in every entry, $S_{0o}>0$ and $p_o>0$.
\end{lemma}

\begin{proof}
By \cite[Corollary 7.4]{Shen} with the identity automorphism, the simple characters have the same leading exponential at high temperature and strictly positive leading coefficients. Since at least one component of \eqref{eq:sasym} is nonzero, it follows that $(Sp)_i>0$ for all $i$. For $p_o>0$ it suffices that $Sp$ is nonzero and entrywise nonnegative, as in \cite[Lemma 3.4]{GJ}. Indeed $S_{0o}>0$ as just seen and
\[
 p_o=p_{o^\vee}=(S^2p)_o=S_{0o}\sum_i \frac{S_{io}}{S_{0o}}(Sp)_i .
\]
The sum is positive.
\end{proof}

Write $F=\operatorname{FPdim}\operatorname{Rep}(V)=\sum_i f_i^2$. To pass from qualitative to effective bounds we use Bowen Li's dimension theorem \cite[Theorems 1.1(i) and 1.2(i)]{LiDim}. For $r\ge2$ put
\[
           D(r)=\exp(90\cdot 2^r r^7),\qquad D_0(r)=\exp(90r^8),
\]
and set $D(1)=D_0(1)=1$. The smaller bound applies to the centralizer of the largest weakly integral fusion subcategory. We only need that centralizer to control the change from central charge to effective central charge.

\begin{proposition}\label[proposition]{prop:effchars}
Let $V$ be strongly rational of rank $r$. Then
\begin{equation}\label{eq:licost}
     m_4\le F\le D(r),\qquad
     0\le c_{\rm eff}-c\le 12(D_0(r)-1).
\end{equation}
Given rational upper bounds on $c$ and $r$, one can compute a finite list of truncations containing and distinguishing all the possible character vectors. The list may include the modular matrices $S,T$ on the full traces and the fusion rules. These are enclosing lists, with no assertion that every entry is realized.
\end{proposition}

\begin{proof}
By \eqref{eq:fpchannels} and Li's theorem, $m_4\le F\le D(r)$. By \cref{lem:minprimary} the label $o$ attains the minimum weight, even if there are ties.

Let $\mathcal E$ be the largest weakly integral fusion subcategory. By \cite[Propositions 3.5 and 3.6]{LiDim}, tensoring the simples of $\mathcal E$ with $M^o$ gives pairwise inequivalent simples. Dualizing the input of a dimension character leaves this positive character unchanged, so Li's label $z$ agrees with $o$ in either convention. Add the squares of the resulting dimensions and use the centralizer formula \cite[Theorem 3.14]{DGNO} to get
\[
             f_o^2\le F/\operatorname{FPdim}\mathcal E
                   =\operatorname{FPdim}(\mathcal E')\le D_0(r).
\]
For $r=1$ both dimension bounds are immediate. Apply \eqref{eq:minweight} with $i=o$ and use $\eta_{oo}\le(m_{oo}-1)/2$. This proves \eqref{eq:licost}.

Take integral upper bounds, still writing $r$ for that on the rank. Choose a nonnegative rational upper bound $24A$ on $c_{\rm eff}$ by \eqref{eq:licost}. For the coefficient at exponent $\alpha$ use $K e^{\pi\alpha}$ from \eqref{eq:twovaluebound}, with $F\le D(r)$, $\eta_4\le(D(r)-1)/2$ and $c/24\le A$. This gives computable integer majorants throughout any prescribed finite interval.

By \cref{lem:twistlevel} it suffices to keep the powers from $-A$ through $J(2r,A)$ with reduced denominator at most $30r^2$. The same estimates and \eqref{eq:twistspread} bound the dimension at any specified level relative to a module's lowest weight. For expansions at another cusp one can use \cref{lem:cuspcompute} below with level $L(r)$ and $m=\lceil A\rceil$, starting with a longer interval as in \cref{thm:spectrum}.

Enumerate the integral fusion tables allowed by \eqref{eq:fpchannels}, keeping only commutative based rings with the prescribed unit. Their distinct complex dimension characters are obtained by simultaneous diagonalization. Indeed the multiplication matrices of dual labels are transposes, so the matrices are commuting and normal. Assign the characters to columns in all possible orders to get the ratios $S_{ij}/S_{0j}$. By symmetry the first column of these ratios gives $S_{0j}/S_{00}$ for all $j$. The relation $S^2=$ charge conjugation fixes the remaining common factor up to sign. The possible $T$ are read from the leading exponents. Discard a trial if a required denominator vanishes or the matrix relations have no solution. These operations use only algebraic numbers and retain every realized table and pair of matrices.
\end{proof}

This proves the effective assertion of \cref{thm:characters}.

\section{Finiteness for strongly rational VOAs}\label{sec:othergenera}

By \cref{thm:characters} and rank finiteness \cite[Theorem 3.1]{BNRW}, we may fix the labeled ribbon category and all the characters. This fixes the sizes of the multiplication tables in any finite range of weights.

For \cref{thm:rankintro} it suffices to prove spanning and choose bases in one realization at a time. We complete this argument in \cref{sec:localfamily}. In \cref{sec:polyfamily} we go on to recover all products on the closure of the set of tables, even without fixing the higher multiplicities. Both arguments use exactly the same calculation of three-point coefficients in \cref{sec:newtriples}.

\subsection{Comparing two fibers on the same component}

Passing to the function field lets us compare all weights at once. We first explain the argument for a family on a variety. In \cref{sec:localfamily,sec:cosfinite} the families are constructed one local ring at a time, so we also explain how to compare two such constructions.

\begin{lemma}\label[lemma]{lem:commonfiber}
Let $Z$ be a complex variety with a family of VOAs whose homogeneous pieces are finite rank vector bundles. Let $X$ be a set of complex points. For $x\in X$ put $R=\bigo_{Z,x}$ and let $\mathfrak m$ be its maximal ideal. Suppose the family over each $R/\mathfrak m^j$, $j\ge1$, is isomorphic to the constant family with fiber $V(x)$. Then points of $X$ on the same irreducible component give isomorphic VOAs. In particular there are only finitely many isomorphism classes on $X$.

The hypothesis at $x$ holds whenever $V(x)$ is strongly rational.

The same conclusion holds for the special fibers of any collection of local families on a reduced irreducible component $D$, allowing several families at one point. Each family is defined over some $R_x=\bigo_{D,x}$ with $x\in X\cap D$ and is free of finite rank in each weight. Write $V(x)$ for its special fiber. We require two conditions.
\begin{enumerate}
\item The family becomes isomorphic to the constant family with fiber $V(x)$ over each of a collection of $R_x$-algebras $A_\nu$ with $\bigcap_\nu\ker(R_x\to A_\nu)=0$.
\item For any two of these local families and each finite weight cutoff, the two truncated tables are defined and isomorphic at every point of some Zariski dense set of complex points of $D$. The dense set may depend on the cutoff.
\end{enumerate}
Here the tables use bases over the local rings and include the vacuum, conformal vector and all products with inputs and output through the cutoff.
\end{lemma}

\begin{proof}
\emph{Verify the hypothesis by first-order rigidity.}
Let $V=V(x)$ be strongly rational. We use \cref{thm:split}, proved independently in \cref{sec:finish}. Suppose we have trivialized the family modulo $\mathfrak m^j$. Lift the graded bases giving this trivialization modulo $\mathfrak m^{j+1}$, keeping the vacuum fixed. All differences from the constant products and conformal vector now have coefficients in
\[
                          J=\mathfrak m^j/\mathfrak m^{j+1}.
\]
Since $J^2=0$, each coordinate in a basis of $J$ gives a graded first-order deformation of $V$ with a conformal vector inducing the grading. Trivialize each by a change of basis equal to the identity to order zero. Adding the corrections with their coefficients in $J$ trivializes the family modulo $\mathfrak m^{j+1}$, again because all cross terms vanish. This proves the assertion by induction from the special fiber.

\emph{A finite obstruction to isomorphism.}
In homogeneous bases take one matrix and its inverse in each weight. The two inverse identities and preservation of the vacuum, the conformal vector and each mode product are polynomial equations in countably many entries. Each equation uses only finitely many entries.

Over an uncountable field $F$ these equations have a solution in $\overline F$ unless their ideal contains $1$. Indeed, every nonzero commutative $F$-algebra generated by at most countably many elements admits an $F$-algebra homomorphism to $\overline F$. Take a maximal ideal. Its residue field $L$ has at most countable dimension over $F$, since the monomials in the generators span. If $t\in L$ were transcendental, the elements
\[
                        (t-a)^{-1}\qquad(a\in F)
\]
would be linearly independent over $F$. In a finite relation, clear denominators and evaluate the polynomial identity at each pole. Thus $L/F$ is algebraic. Apply this to the polynomial ring modulo the isomorphism equations.

\emph{Compare with the generic fiber.}
Fix $D$ and put $K=\C(D)$. For $x\in X\cap D$ write $P_i=0$ for the equations over $R_x$ identifying the local family with $V(x)$. If there were no isomorphism over $\overline K$, we could express $1$ as a finite combination of the $P_i$ over $K$. Clearing denominators would give
\[
               0\ne f=\sum_{i\in I} Q_i P_i\in R_x ,
\]
where $I$ is finite and the $Q_i$ are polynomials over $R_x$. By \textup{(1)} a solution over each $A_\nu$ makes $f$ zero there, which is impossible.

\emph{Compare the two generic fibers.}
Take two local families based at $x,y\in X\cap D$. If they were not isomorphic over $\overline K$, an identity expressing $1$ in their isomorphism ideal would involve only finitely many weights. Choose a cutoff containing them and specialize the identity at a point of the dense set in \textup{(2)}, avoiding the finitely many denominators. An isomorphism of the specialized tables gives $1=0$.

Thus the two special fibers become isomorphic over $\overline K$. Their isomorphism equations over $\C$ generate a proper ideal, so the same argument with $F=\C$ gives an isomorphism over $\C$.

For a global family restrict to $D$. The assumed trivializations pass to the quotients of $R_x$ by the powers of its maximal ideal. These quotients satisfy \textup{(1)} by the Krull intersection theorem \cite[Tag 00IP]{Stacks}. Condition \textup{(2)} holds since each finite list of local bases extends over a common nonempty open set. There are only finitely many components.
\end{proof}

\subsection{Spanning the simple modules in high weights}\label{sec:torusmodules}

Place the two states of the target weight at a half-period of a torus. In the horizontal direction the leading vacuum coefficient contains their pairing. In the two other directions each Fourier exponent measures the sum of two intermediate weights. The cusp bound in \cref{lem:orders} will therefore recover the pairing from products of low weights.

For \cref{thm:rankintro} use the single bound
\[
                C_0=c/8-h_{\min}+(m_{1,2}-1)/4
\]
in place of $C(l)$ and $C_*$ in \eqref{eq:m12}. Only the values of one ordered list of two-point traces at the three nonzero half-periods are needed. One may skip \cref{lem:unitaction,lem:tracecompact} and stop after the \hyperlink{proof-pointspan}{spanning argument}. To obtain the smaller cutoffs and the formula for the inverse tensor we will also follow a single row under arbitrary modular transformations.

\begin{lemma}\label[lemma]{lem:unitaction}
Let $\mathcal D\subset\operatorname{Rep}(V)$ be a unitarizable fusion subcategory, meaning tensor equivalent to a unitary fusion category. One may choose inner products on the fusion spaces for its left action on $\operatorname{Rep}(V)$ so that the changes of channel for two successive insertions from $\mathcal D$, including their exchange, are unitary. In particular in \eqref{eq:channelcost} one may take $\eta=0$ if any two external labels belong to $\mathcal D$.
\end{lemma}

\begin{proof}
Use a unitary realization of $\mathcal D$. Its braiding is unitary by \cite[Theorem 3.2]{GalUni}. Regard $\operatorname{Rep}(V)$ as a semisimple left module category for $\mathcal D$. By Carpi, Gaudio, Giorgetti and Hillier \cite[Corollary 3.8]{CGGH} it has a unitary module realization, applying their result on each indecomposable summand. The left action case follows also from that of right actions by reversing the tensor product.

For a simple output take the inner product of $f,g$ to be the scalar $fg^*$. Products of orthonormal basis morphisms through all intermediate labels then form an orthonormal basis for either bracketing. The module associator and the braiding on the two insertions act unitarily. For the last assertion place the two labels at $1,z$ by a permutation. The two generators of monodromy are diagonal phases in bases related by this unitary change of bracketing. Permuting the marked points conjugates the action and may multiply it by phases from the coordinate powers. Equivalently use the skew and contragredient isomorphisms and the three local loops of \eqref{eq:modulefour}.
\end{proof}

Write $\mathcal D_i$ for the fusion subcategory generated by $M^i$. The lemma applies if $\mathcal D_i$ is weakly group-theoretical, in particular for simple currents. Indeed every weakly group-theoretical fusion category over $\C$ is unitarizable by Galindo, Rowell and Ruan \cite[Corollary 8.9]{FLoc}.

For an insertion from $M^i$ set $m(i)=\sum_{j,p}N_{ij}^p N_{i^\vee p}^j$ and let $e(i)$ be the least positive integer for which the numbers $e(i)(h_j+h_p)$ are congruent modulo $\Z$ for all pairs with $N_{ij}^p>0$. Thus $e(i)$ divides the twist order $N_\theta$. Put
\begin{equation}\label{eq:m12}
 \begin{aligned}
 m_{1,2}&=\max_i m(i),\qquad C_*=\max_i C(i),\\
 C(i)&=\frac c8-h_{\min}+
 \begin{cases}
     0 &\text{if $\mathcal D_i$ is unitarizable},\\
     \dfrac{m(i)-1}4\max(0,1-2/N_\theta-2/e(i))&\text{otherwise}.
 \end{cases}
 \end{aligned}
\end{equation}

\begin{proposition}\label[proposition]{prop:modulespan}
Let $V$ be strongly rational and let the $C(l)$ be given by \eqref{eq:m12}. For every simple module $M^l$ and every weight $k$, the space $M^l_k$ is spanned by
\begin{enumerate}
 \item $L(-p)u$ for $p\ge1$ and $u\in M^l_{k-p}$,
 \item the vectors
 \[
 \mathcal Y_k(a,b),\qquad
 a\in M^i_s,\quad b\in M^j_t,\quad s+t\le k/2+C(l) ,
 \]
 for all labels $i,j$ and a basis of each $\mathcal I_{ij}^l$.
\end{enumerate}
In particular, both inputs in \textup{(2)} have weight $<k$ if $k>2(C(l)-h_{\min})$.

Fix the labeled ribbon category, transported bases, $c$ and $h_{\min}$. Denote by $\Omega_{l,k}\in M^l_k\otimes M^{l^\vee}_k$ the inverse tensor for the pairing, in the convention
\[
  \Omega_{l,k}=\sum_\alpha u_\alpha\otimes v_\alpha
      \quad\Longrightarrow\quad
  (w,v)_l=\sum_\alpha(w,v_\alpha)_l(u_\alpha,v)_l .
\]
If $k>2(C(l)-h_{\min})$, this tensor is a fixed linear combination of the following tensors, common to all realizations.
\begin{enumerate}
\item Apply products of negative Virasoro modes to both legs of an inverse tensor at a strictly lower weight, raising each to $k$.
\item Take two inverse tensors at weights $s,t$ with $s+t\le k/2+C(l)$. Use one leg of each as inputs of an intertwining product and the two remaining legs for another product. In each output use a homogeneous component and possibly negative Virasoro modes to reach weight $k$.
\end{enumerate}
In the second construction both outputs before application of Virasoro modes have weights at most $k$.
\end{proposition}

For the comparison with earlier half-period estimates, Liu \cite[Lemmas 7.3--7.5]{Liu} uses the three half-periods, derivatives there and a modular Wronskian for two insertions from a tensor power of the VOA. The vanishing hypothesis in \cite[Lemma 7.4]{Liu} concerns levels with sum below half the total insertion weight minus a constant. Here the two insertions can belong to a simple module and its contragredient. We detect their pairing in one channel and use the half-period values alone. For equal weights $k$ the resulting threshold on the sum of the intermediate conformal weights is $k/2+C(l)$ for the target label $l$.

\subsubsection{Two-point traces of intertwining operators}

Fix $v\in M^i_k$, $w\in M^{i^\vee}_k$. Use the change of coordinates of Huang \cite[(1.3)--(1.4)]{HTor},
\[
 \mathcal U(y)=y^{L(0)}(2\pi i)^{L(0)}
          \exp\left(-\sum_{j\ge1}A_j L(j)\right),\qquad
 \exp\left(\sum_{j\ge1}A_j x^{j+1}\partial_x\right)x
                   =\frac{\log(1+2\pi i x)}{2\pi i}.
\]
For $y=e^{2\pi iz}$ and $|q|<|y|<1$ let $\mathcal F(v,w)$ be the span of the traces
\begin{equation}\label{eq:torusio}
 \tr_{M^j}\!\left(
    \mathcal Y(\mathcal U(1)w,1)
    \mathcal Z(\mathcal U(y)v,y) q^{L(0)-c/24}\right),
 \qquad
 \mathcal Z\in\mathcal I_{ij}^p,\quad
 \mathcal Y\in\mathcal I_{i^\vee p}^j ,
\end{equation}
using all labels $p,j$. These functions have preferred branches given by the ordered expansions with $\log y=2\pi iz$. We recall precisely the continuation properties we use.

\begin{lemma}\label[lemma]{lem:toruschannels}
With the above notation the dimension of $\mathcal F(v,w)$ is at most $m(i)\le m_{1,2}$. The traces continue to multivalued holomorphic functions for $\tau\in\HH$ and $z\notin\Z+\Z\tau$. The span is stable under continuation around loops and under translation of $z$ by $1$ or $\tau$. For $\gamma=\left(\begin{smallmatrix}a&b\\ l&d\end{smallmatrix}\right)\in\SL$ it is stable under
\[
       F(z,\tau)\longmapsto (l\tau+d)^{-2k}
              F\big(z/(l\tau+d),\gamma\tau\big)
\]
with any continued branch. At the three nonzero half-periods even the spans of the \emph{ordered} traces suffice. In the order $1/2,\tau/2,(\tau+1)/2$, the weight-$2k$ actions of $\sh,\tht$ permute these spans by $(1\ 2)$ and $(2\ 3)$, respectively. At $1/2$ take the boundary value from the ordered strip.
\end{lemma}

\begin{proof}
We keep track of the matrices on the list of traces, even if some entries are dependent for particular inputs. For use in \cref{lem:costorus}, allow $v,w$ of weights $A,B$ in this calculation, replacing $2k$ by $A+B$.

\emph{The ordered list.}
There are $m(i)$ entries after taking bases. Use convergence and continuation from \cite[Theorems 4.1 and 7.2]{HTor}. Start with multiplicative coordinates $x,xy$, $1>|x|>|xy|>|q|$. Through weights $s,t$ in $M^j,M^p$ the factor from the coordinates and trace is
\begin{equation}\label{eq:qst}
 x^{s-t}(xy)^{t-s}q^{s-c/24}
          =y^{t-s}q^{s-c/24}.
\end{equation}
This permits setting $x=1$. At fixed $\tau$ a shift $z\mapsto z+1$ acts by a phase in each channel. The same holds at fixed $z$ for $\tau\mapsto\tau+1$ since $s$ has fixed residue modulo $\Z$. This proves the assertion for $\tht$.

\emph{Changing the modulus.}
Near $z=0$ fuse the two inputs first. To fix the branch, start with $x,y$ real and $0<|q|<xy<x<1$, with $y$ close to one. Here $z$ is positive imaginary and we take $\arg(-z)=-\pi/2$. In the iterate at $xy$ the coordinate change is
\[
 \mathcal I\big(\mathcal U(x)w,x(1-y)\big)\mathcal U(xy)v
                =\mathcal U(xy)\mathcal I(w,-z)v .
\]
Indeed, applying $(xy)^{-L(0)}$ and using $L(0)$-conjugation reduces the identity to
\[
  \mathcal I\big(\mathcal U(1/y)w,1/y-1\big)\mathcal U(1)v
       =\mathcal U(1)\mathcal I(w,-z)v ,
\]
which is \cite[(1.4)--(1.5), (1.16)]{HTor} with $e^{-2\pi iz}=1/y$ and $2\pi i(-z)>0$. Thus the change from the fused list to the ordered list uses the ordinary fusing matrix $\mathsf F$ with the positive real choices in \cref{sec:fusion}. By genus-one associativity \cite[Theorem 4.3]{HTor} we obtain one-point traces on the coefficients of $\mathcal I(w,-z)v$, with all intermediate labels $X$ and bases of inner and outer intertwining operators. The position of the resulting one-point trace is immaterial.

Write $\xi=l\tau+d$ and take compatible logarithms near the collision. For a coefficient of weight $h$ in $X$ we have
\[
       \xi^{-A-B}(-z/\xi)^{h-A-B}
                    =\xi^{-h}(-z)^{h-A-B}.
\]
The factor on the right is exactly the one needed for the one-point transformation after \cite[(2.4)]{HVer}. Denote its matrix for $X$ by $\rho_X(\gamma)$. For the column $\mathbf Z$ of ordered traces we therefore have
\begin{equation}\label{eq:fusetorus}
 \xi^{-A-B}\mathbf Z(z/\xi,\gamma\tau)=
       \mathsf F
       \left(\bigoplus_X \id\otimes\rho_X(\gamma)\right)
       \mathsf F^{-1}\mathbf Z(z,\tau),
\end{equation}
with the identity on the inner channels. This proves the modular rule locally, with matrices independent of the two input states. It also identifies which part we need to compare different realizations.

\emph{Inversion at the three half-periods.}
Put $\tau'=-1/\tau$. In the open parallelogram
\[
            z=\alpha+\beta\tau,\qquad -1<\alpha<0,\quad 0<\beta<1 ,
\]
both $z$ and $z/\tau=\beta-\alpha\tau'$ lie in their ordered strips. For $\gamma=\sh$ we may therefore continue \eqref{eq:fusetorus} throughout this parallelogram without a change of order. Near zero the arguments of $-z$ and $-z/\tau$ are both in $(-\pi,0)$. Take the following values, using limits from inside at the first two.
\[
 \begin{array}{c|ccc}
   z & -1/2 & \tau/2 & (\tau-1)/2\\[1pt]
   z/\tau & \tau'/2 & 1/2 & (\tau'+1)/2
 \end{array}
\]
There is no collision at the boundary points. Shifting a representative by $1$ preserves the ordered span. Since the matrix in \eqref{eq:fusetorus} is invertible, this proves the assertion for $\sh$. For \cref{thm:rankintro} one can now go to the \hyperlink{proof-orderpair}{order test}.

\emph{Continuing to other branches.}
Write $z=\alpha+\beta\tau$ with real $\alpha,\beta$. To pass from $0<\beta<1$ to $-1<\beta<0$, first cross just to the right of zero. In the fused expansion this is a half-turn followed by skew symmetry. Fusing back gives the exchanged products, as in \cite[Theorem 4.2]{HTor}. Cycle the trace between each pair of finite weight spaces. The factor is now
\[
          y^{t-s}q^{t-c/24}=(qy)^{t-s}q^{s-c/24},
\]
so we have the ordered list at $z+\tau$. The crossing matrix is invertible, and the same rule works over the whole interval $0<\alpha<1$ by homotopy. Other intervals follow by integer translation.

Each strip $n<\beta<n+1$ over $\HH$ is simply connected. A path avoiding the lattice can be perturbed to cross finitely many strip boundaries transversally. Applying the crossing rule or its inverse gives continuation along any such path, also for loops and for changes by periods. This extends the local modular rule to all branches.
\end{proof}

\begin{lemma}\label[lemma]{lem:tracecompact}
Suppose $\mathcal D_i$ is unitarizable. The group of continuations on $\mathcal F(v,w)$ along the punctured torus, including translations by periods, has compact closure.
\end{lemma}

\begin{proof}
In \eqref{eq:torusio} take the bases of \cref{lem:unitaction} for the two operators, using the same basis at every occurrence of a triple. The trace labels $j,p$ may lie outside $\mathcal D_i$. The exchange at a strip boundary in \cref{lem:toruschannels} is unitary at fixed $j$ by the lemma. The cyclic permutation of the trace simply reindexes the two basis morphisms, interchanging the roles of the two intermediate labels. Horizontal translation is diagonal with entries of modulus one by \eqref{eq:qst}.

Thus all continuation matrices on the formal list are unitary in these bases, and uniformly bounded in any fixed bases. The span of functions is a quotient by the invariant space of relations. Use the quotient metric.
\end{proof}

\subsubsection{Orders at the two cusps}

\begin{proof}[Proof of \cref{prop:modulespan}]
\emph{\hypertarget{proof-orderpair}{The order test.}}
Put $i=l^\vee$. Let $\mathcal T$ be the ordered list \eqref{eq:torusio} for a single pair $v,w$. Write $F$ for the entry at $z=1/2$ with trace label zero. There is just one such channel, since the tensor product with the unit has multiplicity one. We will recover the coefficient of $q^{-c/24}$ in $F$ from the other two positions.

For a matrix $\gamma\in\SL$ with bottom row $(r,d)$, \cref{lem:toruschannels} gives a constant row $b_\gamma$ such that
\begin{equation}\label{eq:vacuumorbit}
 (F|_{2k}\gamma)(\tau)=b_\gamma\mathcal T(z_\gamma,\tau),\qquad
 z_\gamma=\begin{cases}
  1/2 & r\text{ even},\\
  \tau/2 & r\text{ odd},\ d\text{ even},\\
  (\tau+1)/2 & r,d\text{ odd}.
 \end{cases}
\end{equation}

Indeed the two permutations in that lemma are the actions on the three nonzero rows modulo two, starting with $(0,1)$. Thus
\[
         \mathcal L=\operatorname{span}\{F|_{2k}\gamma:
                                      \gamma\in\Gamma_0(2)\}
\]
has dimension at most $m(i)$, the length of the list.

Use a threshold $B$, first $C_0$ and later $C(l)$. In each channel consider the summands in \eqref{eq:qst} through weights $s,t$, retaining the matrix coefficients and dropping the monomial $y^{t-s}q^{s-c/24}$. Suppose these coefficients vanish whenever
\begin{equation}\label{eq:torusvan}
                         s+t\le k/2+B .
\end{equation}
We claim that $F=0$. Suppose otherwise.

At each vertical half-period $z=\tau/2,(\tau+1)/2$, the power in \eqref{eq:qst} is $q^{(s+t)/2-c/24}$ up to a constant. Thus every entry at either vertical half-period has order strictly greater than
\begin{equation}\label{eq:vertical}
                   k/4+B/2-c/24 .
\end{equation}
The expansion converges by the ordered trace theorem, with only finitely many pairs at each order. We assign order $+\infty$ to zero.

At $z=1/2$ every function has order at least $h_{\min}-c/24$. To justify this at the boundary of the ordered domain, continue $y$ along the segment from $-1/2$ to $-1$ in a simply connected neighborhood avoiding $0,1$. For all sufficiently small $|q|$ it avoids every $q^n$. On a fixed finite root cover of the punctured $q$-disk clearing the exponents in \eqref{eq:qst}, each trace has a single-valued continuation over this product neighborhood. Indeed, the ordered expansion gives trivial monodromy in $q$ on the cover for $y$ in an open disk about $-1/2$. This proves triviality on germs for a generator of the fundamental group of the product. The Laurent coefficients in the root variable are holomorphic in $y$ by Cauchy's formula. The coefficients below the asserted order vanish on the part with $|y|<1$, hence throughout. This suffices for the ordered list. For other branches use the crossing rule of \cref{lem:toruschannels}.

Since $F\ne0$ we have $1\le m=\dim\mathcal L\le m(i)$. By \eqref{eq:vacuumorbit} the spaces $\mathcal L$, $\mathcal L|_{2k}\sh$ and $\mathcal L|_{2k}\sh\tht$ satisfy the horizontal and the two vertical bounds, respectively. These account for the three cosets of $\Gamma_0(2)$. Their minimum orders have sum strictly greater than
\[
                      k/2+h_{\min}+B-c/8 .
\]
For $B=C_0$, take a basis in each of the three spaces. The sum of all $3m$ orders is then strictly greater than
\[
                 m(2k+m_{1,2}-1)/4\ge \kappa/4,\qquad
                        \kappa=m(2k+m-1).
\]
This contradicts \eqref{eq:cusporders}. In particular the horizontal vacuum coefficient vanishes.

\emph{\hypertarget{proof-pointspan}{Spanning in one realization.}}
For one pair of inputs the vacuum coefficient before setting $y=-1$ is
\[
                 \vac^*\mathcal B_l(\mathcal U(1)w,1-y)\mathcal U(y)v .
\]
This follows by creation and translation. Use \eqref{eq:pairingio} and transfer the translation exponential to the second input. The result is
\[
     (2\pi i)^{2k}e^{\pi i k} y^k(1-y)^{-2k}(w,v)_l
           +\sum_\nu b_\nu(y)(D_\nu w,E_\nu v)_l ,
\]
where each $D_\nu,E_\nu$ is a product of positive Virasoro modes and both inputs have the same strictly lower weight. The first coefficient at $-1$ is nonzero.

Use $C_0$ in the second list of the proposition. If the two lists fail to span $M^l_k$, take a nonzero $v\in M^{l^\vee}_k$ annihilating them. Then $L(p)v=0$ for $p>0$, so the remaining pairings vanish. Take $w$ with $(w,v)_l\ne0$. But every matrix entry of the insertion of $v$ through weights $s,t$ in \eqref{eq:torusvan} is zero. Indeed $\mathcal U(y)$ acts on $v$ by a scalar, and \eqref{eq:rotatetest} pairs $v$ with products of inputs whose weights sum to at most $s+t$. The order estimate therefore makes the vacuum coefficient zero, a contradiction. This proves spanning with $C_0$ in every weight. For \cref{thm:rankintro} continue at \cref{sec:newtriples}.

\emph{One row common to all realizations.}
Keep $k$, the labeled category, the transported bases, $c$ and $h_{\min}$ fixed. We may replace $\mathcal T$ by any finite linear combination of lists, even from different realizations. Use the same coefficients in each channel and zeros for missing weights. The order test applies once we check that $b_\gamma$ in \eqref{eq:vacuumorbit} can be taken independent of the realization.

The crossing matrices are common to all realizations. They use only exchanges, cyclic permutations and the phases in \eqref{eq:qst} fixed by the twists. For the modular transformation of this row we need only the block $X=V$ of \eqref{eq:fusetorus}. Indeed in the trace on $V$ the outer intertwining operator in the fused list has type $\binom{V}{X\,V}$, forcing $X=V$. Both the ordered and the fused channel with trace label zero are unique. On this block the one-point matrix is the ordinary modular matrix $\rho(\gamma)$, common to all realizations. The category fixes $S$ up to scalar by \cite[Theorem 3.10]{DLN}, the twists and $c$ fix the modular matrix $T$, and $(ST)^3=S^2$ fixes the scalar. Thus we may transform this row on any linear combination of lists without identifying the other one-point matrices.

For $\gamma$ as in \eqref{eq:vacuumorbit} put $\xi=r\tau+d$ and follow the segment $z=s\xi$ for $0<s\le1/2$. It meets no lattice point since $\gcd(r,d)=1$. On the left of \eqref{eq:fusetorus} we have $z/\xi=s$. Use the boundary branch from the ordered strip, so the entry with trace label zero ends at $F|_{2k}\gamma$. On the right the endpoint $\xi/2$ differs from $z_\gamma$ by a period. Continuing back to the prescribed branches of the ordered list proves \eqref{eq:vacuumorbit}.

In particular $\dim\mathcal L\le m(i)$. When $\mathcal D_i$ is unitarizable the coefficients in \eqref{eq:vacuumorbit} are bounded independently of $\gamma$ by \cref{lem:tracecompact} and finiteness of the image of $\rho$ \cite[Theorem II(i)]{DLN}. Hence the slash matrices on $\mathcal L$ are bounded. Choose a basis from the orbit, whose translates are still in that bounded set up to phases.

\emph{The smaller cutoff.}
Now use $B=C(l)$ in \eqref{eq:torusvan} and again suppose $F\ne0$. If $\mathcal D_i$ is unitarizable, the three minimum orders have sum strictly greater than $k/2$, contradicting \eqref{eq:unitorder} by boundedness of the slash matrices.

In the remaining case use the gaps between distinct powers. The horizontal powers lie in $-c/24+N_\theta^{-1}\Z$. At either vertical half-period the corresponding spacing is at least $1/(2e(i))$, since $s+t\in h_j+h_p+\Z$ for $N_{ij}^p>0$. In each space take a basis with distinct leading powers. With $i=l^\vee$ we have $m(i)=m(l)$, $e(i)=e(l)$ by duality. Using \eqref{eq:vertical}, the sum of the orders is strictly greater than
\[
 m\left(h_{\min}+\frac k2+C(l)-\frac c8\right)
            +\binom m2\left(\frac1{N_\theta}+\frac1{e(l)}\right).
\]
With the second choice in \eqref{eq:m12} the displayed expression is at least $\kappa/4$ since $m\le m(i)$, giving the required contradiction.

We have proved the order test for $C(l)$, so the same annihilator argument gives the asserted spanning bound.

\emph{The inverse tensor for all realizations.}
Now take $k>2(C(l)-h_{\min})$. On the space of linear combinations of lists, the map taking the horizontal vacuum coefficient vanishes on the kernel of the map recording the entries in \eqref{eq:torusvan}. It therefore factors through these finitely many entries by one linear form, independent of the realization. The weights used belong to the residue classes specified by the twists with common lower bound $h_{\min}$. Each lower pairing above is a contraction against a tensor of type \textup{(1)}, by transposition of Virasoro modes.

\emph{Moving the two high weights to the outside.}
Insert the inverse tensors at weights $s,t$ to contract the matrices in a trace summand. For instance a factor involving $v$ has the form $(b,\mathcal Z(v,1)u)$, with $u,b$ of weights $s,t$. By \eqref{eq:rotatetest} this pairs $v$ with a product on $e^{L(1)}u$ and $e^{-L(1)}b$, up to the fixed phase. Do the same for $w$, using \cref{lem:fixedtranspose} to reverse pairings when necessary. The positive Virasoro modes in $\mathcal U(1)$ acting on $v,w$ transpose to negative modes on the two outputs. Each relevant exponential truncates after projection to weight $k$.

\emph{Removing the lowerings on the inputs.}
It remains to check the stated form of construction \textup{(2)}, since both legs of a lower inverse tensor may now carry powers of $E=L(1)$. Suppress its label, write $T=L(-1)$ and set $\Omega_r=0$ in missing weights. For $p,q\ge0$ we have
\begin{equation}\label{eq:lowerlegs}
 \begin{aligned}
  (E^p\otimes E^q)\Omega_s
     &=(1\otimes E^q T^p)\Omega_{s-p}\\
     &\in\sum_{j=0}^{\min(p,q)}
           \C\,(T^{q-j}\otimes T^{p-j})\Omega_{s-p-q+j}.
 \end{aligned}
\end{equation}
The equality moves $E^p$ across the pairing. Commute the $E$'s to the right using $[E,T]=2L(0)$. Each commutator removes one operator of each kind and contributes a scalar on the indicated weight. Moving the remaining $E^{q-j}$ back to the first leg gives the second line.

Finally translation in either input is removed by the derivative and commutator formulas. For inputs of weights $A,B$ these read
\[
 \begin{aligned}
 \mathcal Y_r(Ta,b)&=(r-A-B)\mathcal Y_r(a,b),\\
 \mathcal Y_r(a,Tb)&=T\mathcal Y_{r-1}(a,b)-(r-A-B)\mathcal Y_r(a,b).
 \end{aligned}
\]
Each application removes one input translation and never increases the weight needed from the product. Thus the inverse tensors used still satisfy \eqref{eq:torusvan}, and only raising operators on the outputs remain. Solving for $(w,v)_l$ now gives precisely the asserted formula for $\Omega_{l,k}$ by nondegeneracy.
\end{proof}

\subsection{The three-point coefficients in a new weight}\label{sec:newtriples}

Fix the labeled ribbon category as in \cref{sec:fusion}. We calculate one weight at a time. Use $C_*$ and $\eta_4$ of \eqref{eq:m12} and \eqref{eq:channelcost}. Take
\[
                        N\ge\max\{2,\,2(C_*+\eta_4)\}.
\]
For $k>N$ we have
\begin{equation}\label{eq:generalthresh}
  k/2+C_*-h_{\min}<k,\qquad
                     2k+k/2+C_*+\eta_4<3k ,
\end{equation}
where the first inequality uses \eqref{eq:minweight}. Choose bases in each weight $\le N$ of each simple module, identifying the vacuum with $1\in\C$. Keep these graded spaces, the conformal vector, and all the tensors
\[
                 \mathcal Y_t(a,b),\qquad
        \wt a,\wt b,t\le N ,
\]
using the transported bases of intertwining operators of \cref{sec:fusion}. The central charge is read off from $\omega_3\omega$ and the minimum weight occurs in these spaces. Thus for the fixed category the right side of the cutoff condition is determined by the retained data. One can always use the larger bound in \cref{cor:numericalrecover} without testing unitarizability.

For $k\le N$ take the given bases. The initial pairings are given by \eqref{eq:pairinverse}, since all the necessary actions of $L(1)$ occur in the table. The twists specify the residue classes of the higher weights. Work in steps of $1/N_\theta$, allowing zero spaces.

For $k>N$ take lists in each label formed by the spanning rule of \cref{prop:modulespan}, using the lower lists as inputs. They are finite by \eqref{eq:generalthresh}. Assume we know all inverse pairings in weights below $k$ and all products with inputs and output in those weights, expressed on the lower lists.

\emph{Recovering three-point coefficients.}
We compute all triples
\[
                    (v,\mathcal Y(a,1)b)
\]
on the lists. Once the inverse tensors through a weight are known, contraction with them gives the products through that weight. It also gives the pairings by taking the vacuum as first input to the module action.

Count the entries of weight $k$ in a triple and proceed in the order $1,2,3$. The first step already gives $L(p)$, $p>0$, on the new lists in terms of lower ones. Indeed testing $L(p)b$ against a lower list uses the triple with $\omega,b$ as inputs and just $b$ of weight $k$, since $k>2$. Contract with the lower inverse tensor. Thus whenever two or three entries have weight $k$ we may lower any one of them.

\emph{Choose which entry to expand.}
Use the first applicable rule.
\begin{enumerate}
\item If $b$ has weight $k$, keep it in place.
\item If $a$ has weight $k$, exchange $a,b$ by \eqref{eq:skewio}. The translation transfers to $v$ as an exponential of $L(1)$. If $v$ also has weight $k$, its lowerings are already known from the first step.
\item If only $v$ has weight $k$, transpose by \eqref{eq:fixedtranspose} and reverse the pairing by \cref{lem:fixedtranspose}. This puts $v$ in the last slot and acts by $e^{L(1)}e^{\pi iL(0)}$ only on the lower vector $a$.
\end{enumerate}
Thus at most one exchange or transposition suffices. In particular the case of one new entry never requires lowering that entry beforehand.

\emph{Remove the last entry of weight $k$.}
Write the reordered triple again as $(v,\mathcal Y(a,1)b)$. If $b=L(-p)b_0$ with $p>0$, move $L(-p)$ onto $v$ as $L(p)$ and use
\begin{equation}\label{eq:Lpio}
 [L(j),\mathcal Y(a,z)]
       =\sum_{i\ge0}\binom{j+1}i z^{j+1-i}\mathcal Y(L(i-1)a,z)
\end{equation}
with $j=-p$. The $i=0$ field is a derivative evaluated by \eqref{eq:weightout}. All other first inputs have weight at most $\wt a$. Every triple now has fewer entries of weight $k$.

Otherwise $b=\mathcal Z_k(a_1,a_2)$ with $\wt a_1+\wt a_2\le k/2+C_*$. Use \eqref{eq:modulefour} on $a,a_1,a_2,v$ in that order. In all three expansions the terms with intermediate weight $t<k$ are known. Indeed each is a contraction against a lower inverse tensor of two triples, each having fewer weight-$k$ inputs. By \eqref{eq:generalthresh} and \cref{lem:wr4} these three sets of coefficients determine the entire vector linearly. Use the term of intermediate weight $k$ at zero in the indicated channel. For clarity, let $P$ collect the three lists of lower coefficients and let $Q$ extract the desired coefficient at zero. On the span of these columns over all realizations, $\ker P\subseteq\ker Q$. Thus $Q$ factors through $\im P$, and its factor extends to a linear form on the whole finite coordinate space. This proves polynomial recovery of all triples by induction. The argument provides existence of the linear forms. It does not require an algorithm to compute them from the category.

The calculation uses inverse tensors only in weights below $k$. It gives the matrix of pairings in weight $k$ itself. In the next two subsections we use this matrix in different ways to continue the induction.

\subsection{Two points with the same characters}\label{sec:localfamily}

\begin{proof}[Proof of \cref{thm:rankintro}]
Fix one of the finitely many choices of labeled category and character vector. Use $C_0$ of \cref{sec:torusmodules} in place of $C_*$ throughout this argument, taking $N\ge\max\{2,2C_0+m_4-1\}$. Then \eqref{eq:generalthresh} holds with this replacement even with $\eta_4=(m_4-1)/2$. Take the reduced closure of the set of realized tables through $N$ in the affine space of their entries. Include the initial inverse pairing matrices. On each irreducible component $D$ the realized tables are dense, as one sees by removing the other components.

Work at one realized point $z$ of $D$ with local ring $R_z=\bigo_{D,z}$. In weight $k>N$ the calculation in \cref{sec:newtriples} gives the pairings of each list with the list for its dual label over $R_z$. At $z$ these lists span the two spaces, of dimension $d$ given by the character. Select a basis from each list at $z$. For a self-dual label select just one basis and use it in both slots.

Let the two bases be $a_1,\ldots,a_d$ and $b_1,\ldots,b_d$, and put $G_{ij}=(a_j,b_i)$. For any product $u$ with output in the first space we have
\[
           u=\sum_j x_j a_j,\qquad
           Gx=\big((u,b_i)\big)_{i=1}^d .
\]
Both $G$ and the column on the right have just been computed. Since $\det G$ is nonzero at $z$, $G^{-1}$ exists over $R_z$ and also supplies the inverse pairing for the next step. Empty spaces require no choice.

Through any fixed weight we invert only finitely many determinants. On the open neighborhood of $z$ where these formulas are regular and the determinants nonzero, the same lists give bases at every realized table, since the dimensions are fixed. Thus the formulas give the actual products there. Each mode identity on fixed homogeneous inputs involves only finitely many weights by truncation, so it holds over $R_z$ by density. This constructs a VOA over $R_z$ on the vacuum label.

\emph{\hypertarget{proof-rankintro}{Comparing the two local families.}}
Take any two realizations on $D$, possibly at the same point. Write $V_x,V_y$ for the VOAs and $\mathcal V_x,\mathcal V_y$ for the families over the respective local rings. After extending scalars to $\overline{\C(D)}$ we have
\[
             V_x \simeq \mathcal V_x \simeq \mathcal V_y \simeq V_y .
\]
For the outer isomorphisms, strong rationality gives trivializations modulo each power of the respective maximal ideal. The comparison with the generic fiber in the proof of \cref{lem:commonfiber} applies by Krull intersection. For the middle one, fix a weight cutoff. On the intersection of the two open neighborhoods the calculations give the actual products at every realized table, in possibly different bases. Such tables are dense in $D$. This is condition \textup{(2)} of the lemma. A finite obstruction to the middle isomorphism would use only one cutoff, so the open set need not work for all weights at once.

The isomorphism equations for $V_x,V_y$ therefore have a solution over $\C$, as in the last step of the lemma. This gives at most one isomorphism class per component. The number of components is finite, and a bulk genus fixes the central charge and the rank.
\end{proof}

\subsection{Polynomial reconstruction on the closure}\label{sec:polyfamily}

We now allow the higher weight multiplicities to vary. We use the full inverse tensor formula of \cref{prop:modulespan} to avoid the choice of bases. To turn such lists into vector bundles we use the following elementary observation. It will also apply to the holomorphic construction in \cref{sec:moduli}.

\begin{lemma}\label[lemma]{lem:listbundle}
Let $X$ be dense in a reduced affine variety $Z$. For each $x\in X$ suppose we have a space $U_x$ with lists $a_1,\ldots,a_m$ in $U_x$ and $b_1,\ldots,b_n$ in $U_x^*$ such that
\begin{equation}\label{eq:reproduce}
               u=\sum_{i,j} c_{ij}\, b_j(u)\,a_i
                         \qquad(u\in U_x).
\end{equation}
Suppose the $c_{ij}$ and $b_j(a_i)$ are regular functions on $Z$. Then these spaces with their lists extend to a vector bundle on $Z$, the image of a regular idempotent on the trivial bundle of rank $m$. For spaces presented in this way, a multilinear product on $X$ extends whenever its values on the input lists paired against the output dual list are regular on $Z$.
\end{lemma}

\begin{proof}
On $X$ let $p$ send the standard basis to the $a_i$ and let $s(u)$ have coordinates $\sum_j c_{ij} b_j(u)$. Then $ps=\id$, so $sp$ is a projection with image isomorphic to $U_x$. Its entries are regular on $Z$. Idempotence extends by density, so the image is a direct summand of the trivial bundle, of locally constant rank given by the trace. The lists extend by projecting the standard basis and restricting the rows $(b_j(a_i))_i$. For a product apply $s$ to its output on the input lists and restrict to the images of the input projections. This gives a map into the output image by density.
\end{proof}

We return to the cutoff of \cref{sec:newtriples}.

\begin{lemma}\label[lemma]{lem:recoverall}
For strongly rational VOAs fix the labeled ribbon category and the transported bases of intertwining operators. For $N\ge\max\{2,2(C_*+\eta_4)\}$ the data of \cref{sec:newtriples} through $N$ determine the VOA, all its simple modules and the chosen intertwining operators up to isomorphism, including the dimensions in every higher weight.

Fix also the graded spaces through $N$ and $c$. Include the inverse pairing matrices in those weights as redundant coordinates. Let $X'$ be the set of realized tables with arbitrary choices of graded bases fixing the vacuum, and let $Z'$ be its reduced Zariski closure. Over all of $Z'$ the reconstruction gives a family of VOAs, modules with perfect contragredient pairings and intertwining operators. Each weight space is the image of a polynomial idempotent on a fixed finite-dimensional space. All coefficients of the products on these images are given by polynomial maps. Thus the character vector is constant on each connected component. We make no assertion of rationality or simplicity of the labeled modules on the boundary.
\end{lemma}

\begin{proof}
Use the lists and three-point coefficients of \cref{sec:newtriples}. Suppose we have already expressed the inverse tensors and products in lower weights as polynomial combinations on the lists. Then both legs in the formula for $\Omega_{l,k}$ are list expressions. Indeed a product of weight $<k$ followed by negative Virasoro modes is first evaluated on the lower lists and then raised one mode at a time. A product of weight $k$ itself occurs on the new list. Thus $\Omega_{l,k}$ is a polynomial tensor on the formal lists before computing any pairing in weight $k$. No basis selection in high weights is necessary.

Taking the vacuum as input gives the pairing matrix on the list by the same three-point calculation. We can therefore contract with $\Omega_{l,k}$ to recover all products in weight $k$ on the lists. This completes the polynomial induction.

\emph{Passing to the closure.}
Apply \cref{lem:listbundle} to each list, using the list of the dual label as covectors and $\Omega_{l,k}$ in \eqref{eq:reproduce}. The original spaces and operations are identified with these images by evaluation. Thus two realizations of the same initial data are isomorphic. The pairings remain perfect by the inverse identities and ranks are locally constant. The vacuum, translation, grading, Virasoro and Jacobi identities extend by density. In each Jacobi identity, after the indices and homogeneous inputs are fixed, the sums truncate by the common lower weight bound. The same argument gives the identities for the modules and intertwining operators, including the derivative rule.
\end{proof}

\begin{corollary}\label[corollary]{cor:numericalrecover}
Let $V$ be strongly rational with central charge at most $C$ and rank at most $r$. Given the labeled ribbon category, a sufficient cutoff for all the products in \cref{lem:recoverall} is
\begin{equation}\label{eq:numericalrecover}
                N=\max\{2,C/4+5(D(r)-1)/2\}.
\end{equation}
For an individual category one can replace $D(r)$ by its Frobenius--Perron dimension. For rational $C$ the sizes of the tables have computable upper bounds depending only on $C,r$.
\end{corollary}

\begin{proof}
By \eqref{eq:fpchannels} both $m_4$ and every $m(i)$ are at most $F$. Hence $-h_{\min}\le\eta_4\le(F-1)/2$ by \eqref{eq:minweight}, and $C_*\le c/8+3(F-1)/4$ by \eqref{eq:m12}. Thus \eqref{eq:numericalrecover} gives $N\ge2(C_*+\eta_4)$. For the sizes round up using an integer majorant for $D(r)$ and apply \cref{prop:effchars}.
\end{proof}

\begin{corollary}\label[corollary]{cor:pointedrecover}
Let $V$ be strongly rational. If $\operatorname{Rep}(V)$ is unitarizable as a fusion category, in particular if it is weakly group-theoretical, or if $N_\theta\le3$, weights through $\max(2,c/4)$ suffice in \cref{lem:recoverall}. Thus the labeled ribbon category and the products in these weights recover all the modules and intertwining operators without prescribing their characters. The simple modules of lowest weight at most $c/4$ generate the module category under fusion and taking summands.
\end{corollary}

\begin{proof}
In the first case the associators and braidings are unitary by \cite[Theorem 3.2]{GalUni}, and every fusion subcategory inherits unitarizability. In both cases $\eta_4=0$, so $h_{\min}=0$ by \eqref{eq:minweight} and $C_*=c/8$ by \eqref{eq:m12}, using $e(i)\mid N_\theta$ in the second case. This proves the first assertion. For the second take a label outside the generated subcategory of least possible weight $k$. No vector of the form $L(-p)u$ with $p>0$ can contribute to this lowest space, since $u$ would have weight below $k$ in the same module. By \cref{prop:modulespan} this space is therefore spanned by products from strictly lower weights. Both input labels already belong to the subcategory, a contradiction. The generating threshold is attained for $L_1(\mathfrak{sl}_2)$ with $c=1$ and nonvacuum weight $1/4$.
\end{proof}

\section{Uniform bounds on module quotients}\label{sec:quotients}

We first prove a bound for all twists of one $C_2$-cofinite VOA of CFT type. It depends only on the dimension and top weight of $R_V$. The finiteness theorem then gives uniformity immediately. We will also give a proof independent of rigidity, since it explains how to test $C_2$-cofiniteness from finitely many products.

\begin{theorem}\label{thm:rankc2}
Fix a real number $C$ and integers $r\ge1$, $n\ge2$. There exists an integer $b=b(C,r,n)$ such that for every strongly rational VOA $V$ of central charge at most $C$ and rank at most $r$ and every simple $V$-module $M$ of lowest conformal weight $h$,
\[
 (M/C_n(M))_{h+j}=0\qquad(j>b),\qquad
 C_n(M)=\operatorname{span}\{a_{-n}u\mid a\in V,\ u\in M\}.
\]
The Hilbert series of these quotients range over a finite set. In particular their dimensions are uniformly bounded.

For all automorphisms $g$ of all such $V$, one can take the same $b$ for the real levels of the generalized weights in $M/C_n^g(M)$ for every simple weak $g$-twisted module. Moreover
\[
     \sum_{M\in\mathcal S_g}m_M\dim\big(M/C_n^g(M)\big)
\]
is uniformly bounded. Here $\mathcal S_g$ represents the simple weak $g$-twisted modules, the real level is measured from the minimum real part of a weight of $M$, and $m_M$ is the total dimension at real level zero. In $C_n^g(M)$ we take the span of all $a_p v$ with $\Re p<1-n$, using the logarithm-free modes defined in \cref{sec:gaps}. The assertion on Hilbert series concerns untwisted modules.
\end{theorem}

\subsection{Spanning sets for arbitrary twists}\label{sec:gaps}

We use the same finite set of states for all simple modules of a given twist. The indices may be complex and their real parts may be dense modulo $\Z$. We will arrange a gap of at least one between consecutive real parts in each spanning word.

We use weak $g$-twisted modules in the sense of \cite[Definition 4.1]{BakTw}, with no grading assumed. For any VOA automorphism $g$, write
\[
 g=\sigma e^{-2\pi i\mathcal N},\qquad
 V^\alpha=\ker(\sigma-e^{-2\pi i\alpha}),\qquad 0\le\Re\alpha<1 .
\]
Here $\sigma$ is semisimple and $\mathcal N$ is a commuting locally nilpotent derivation. The decomposition can be taken in each weight, since products multiply the generalized eigenvalues. We write $a_p$ for the mode $a_{(p+\mathcal N)}$ of \cite[Definition 5.1 and (5.2)]{BakTw}. Thus, for $a\in V^\alpha$,
\[
 Y^g(a,z)=\sum_{p\in\alpha+\Z}(e^{-(\log z)\mathcal N}a)_p z^{-p-1},\qquad
 [L(0),a_p]=d(a,p)a_p-(\mathcal Na)_p ,
\]
where $d(a,p)=\wt a-p-1$ for homogeneous $a$. In particular all mode indices on a module are understood to be allowed for the indicated state. On $V$ itself we retain the untwisted notation. For $n\in\Z$ we use \cite[Theorem 5.2]{BakTw},
\begin{equation}\label{eq:logborch}
\begin{aligned}
 &\sum_{i\ge0}(-1)^i\binom ni
 \big(a_{p+n-i}b_{q+i}-(-1)^n b_{q+n-i}a_{p+i}\big)\\
 &\hspace{35mm}=\sum_{j\ge0}
 \left(\left(\binom{p+\mathcal N}{j}a\right)_{n+j}b\right)_{p+q-j}.
\end{aligned}
\end{equation}
The sums are finite on each vector. The commutator above follows by taking $a=\omega$, $p=1$ and $n=0$, using $(Tb)_q=-((q+\mathcal N)b)_{q-1}$.

\emph{Reducing two modes to one.}
We record the finite sum that will be used below for untwisted weak modules and for finite-order twists. In the untwisted case it works for any vertex algebra. Take $e$ in the index coset of $a$ so large that $a_{e+i}v=0$ for $i\ge0$. Then
\begin{equation}\label{eq:singlemode}
 a_p b_q v
 =\sum_{j\ge0}\binom{p-e}j
       \sum_{i\ge0}\binom ei (a_{p-e-j+i}b)_{e+q+j-i}v .
\end{equation}
Here the inner sum is taken first. To verify the formula put $P_j=a_{p-j}b_{q+j}v$. By \eqref{eq:logborch} with $\mathcal N=0$ and indices $e,q+j,p-e-j$ in place of $p,q,n$, the inner sum is
\[
           \sum_{l\ge0}(-1)^l\binom{p-e-j}l P_{j+l}.
\]
It is zero for $j$ above the truncation bound for $b_qv$. The coefficient of $P_k$ after summation is $\binom{p-e}k\sum_{j=0}^k(-1)^{k-j}\binom kj$, giving \eqref{eq:singlemode}. In particular the single modes on $v$ span the submodule generated by $v$, since this span is stable and contains $v$.

We will use the following consequence several times. In a complete one-point function the state inserted in the trace is allowed to vary.

\begin{lemma}\label[lemma]{lem:traceweight}
Let $M^i$ be finitely many pairwise inequivalent simple ordinary modules for a VOA $V$. For any finite set of pairs $(i,h)$ one can prescribe an endomorphism of each $M^i_h$ independently and realize all of them by the zero mode $o(v)$ of a single $v\in V$. Here $o$ is extended linearly over the homogeneous components of $v$. In particular the complete one-point functions are linearly independent as formal traces.
\end{lemma}

\begin{proof}
For each $i$ take bases of the selected weight spaces. Put all the vectors in a single tuple, one copy of $M^i$ per vector. This tuple generates the direct sum. Otherwise there would be a nonzero map to a simple summand killing the tuple, since the sum is semisimple. By Schur's lemma this gives a dependence among the chosen vectors of one module.

Thus single modes applied to the tuple span the direct sum by \eqref{eq:singlemode}. Project each entry back to its original weight. This keeps exactly the zero modes, proving the assertion by linearity. To test a relation of traces, choose any weight present in one of the modules. Its coefficient separates the labels present there by taking the trace of a rank-one projection in just one of them.
\end{proof}

For $n\ge1$ let $C_n^g(M)$ be the span of the $a_p v$ with $\Re p<1-n$, where $a$ has positive weight for $n=1$. Equivalently use just $p=\alpha-n$ for each $\alpha$, by translation and invertibility of $p+\mathcal N$ for $\Re p<0$. Compare \cite[Definition 2.1]{Tan} with $g$ replaced by $g^{-1}$. Tan \cite[Proposition 2.12, Remark 2.13 and Theorem 2.14]{Tan} proves cofiniteness for finitely generated weak modules of $C_2$-cofinite VOAs of CFT type for arbitrary automorphisms.

\emph{Sorting modes.}
Assume $V$ is of CFT type. The same calculation will apply to arbitrary twists here, to negative strings in \cref{sec:firstgap} and to paths between levels in \cref{sec:noethpaths}. Suppose homogeneous $\sigma$-eigenvectors of positive weight generate the commutative algebra $R_V$ through weight $m$. Call these vectors letters. On a fixed module vector, any string of modes of total state weight at most $m$ is a sum of strings of letter modes with no increase in that total, in any prescribed order on the modes.

To see this, remove vacuum factors and induct on total state weight. Replace each state modulo $C_2(V)$ by products of letters with index $-1$, matching weights and $\sigma$-eigenvalues. For the $C_2$ terms too we can take homogeneous $\sigma$-eigenvectors by projecting to the indicated eigenspace. To expand a mode of $a_{-s}b$ use \eqref{eq:logborch} with $n=-s$ and $p+q$ equal to the desired index. On the right the terms with $j>0$ have smaller weight. The two-mode terms on the left have total state weight
\begin{equation}\label{eq:modeweightdrop}
             \wt a+\wt b=\wt(a_{-s}b)-(s-1).
\end{equation}
For $s=2$ induction therefore applies to every term. With $s=1$ repeat on the factors of the chosen products until only letters remain. All expansions terminate on each vector by truncation. Finally exchange adjacent modes using $n=0$. The commutator terms have smaller weight sum, and the exchange reduces the number of inversions. Every operation preserves total complex mode degree.

We refine the spanning arguments of Miyamoto \cite[Lemma 2.4]{Miy} and Yamauchi \cite[Lemma 3.3]{Yam}. For finite-order twists see \cite[Lemma 6.3 and Remark 7.2]{Shen} and \cite[Proposition 5.1 and Corollary 5.2]{HS} for strict orderings of indices or mode degrees. Here we obtain the same gap for either ordering and every twist.

\begin{lemma}\label[lemma]{lem:gaps}
Let $V$ be a $C_2$-cofinite VOA of CFT type and $g$ any automorphism. Take homogeneous $\sigma$-eigenvectors $X$ lifting a basis of the positive part of $R_V$. In a weak $g$-twisted module, the submodule generated by any $u$ is spanned by
\[
           a^1_{p_1}\cdots a^k_{p_k}u,\qquad a^i\in X,\qquad
                   \Re(p_{i+1}-p_i)\ge1 ,
\]
including $u$. Alternatively, writing $d_i=d(a^i,p_i)$, one can impose $\Re(d_i-d_{i+1})\ge1$ instead. Both reductions preserve the total complex degree $\sum_i d_i$.
\end{lemma}

\begin{proof}
Apply the sorting argument above with $m$ the weight sum of the given word. We impose the gaps by induction first on that sum and then on length.

Order $s_i=\Re p_i$ in the first case and $s_i=-\Re d_i$ in the second in nondecreasing order. In a surviving word $s_k$ is bounded above by truncation on $u$ for the finite set $X$. For two consecutive modes $a_p b_q$ with numbers $s,t$ and $0\le t-s<1$, take $n=-1$ in \eqref{eq:logborch} to get
\begin{equation}\label{eq:smallgap}
 a_p b_q=\sum_{j\ge0}
 \left(\left(\binom{p+1+\mathcal N}j a\right)_{j-1}b\right)_{p+q+1-j}
 -\sum_{j\ge1}\big(a_{p-j}b_{q+j}+b_{q-j}a_{p+j}\big).
\end{equation}
For $j=0$ write $a_{-1}b$ as a linear combination of letters modulo $C_2(V)$, in its own weight and $\sigma$-eigenspace. Each letter shortens the word. The $C_2$-terms decrease the weight sum by \eqref{eq:modeweightdrop}, as do all terms with $j>0$ in the first sum. In the second the pair becomes $(s-j,t+j)$ or $(t-j,s+j)$. The sum of the two numbers is unchanged, while their distance increases strictly from $t-s<1$ to $2j\pm(t-s)>1$. Thus $\sum_i s_i^2$ increases even after sorting again.

At fixed length and weight sum, $\sum_i s_i$ is fixed by the total degree. The upper bound on $s_k$ therefore bounds every entry from both sides. Since $X$ is finite the entries lie in finitely many translates of $\Z$, so only finitely many lists can occur. The strict increase proves termination.
\end{proof}

For a generalized $L(0)$-eigenspace we write $M_{[\lambda]}$. If the minimum $h_M$ of the real parts of the weights exists, call $\Re\lambda-h_M$ the \emph{real level} and put
\[
       D_M=\bigoplus_{\Re\lambda=h_M}M_{[\lambda]},\qquad m_M=\dim D_M .
\]
Write $\mathcal S_g$ for representatives of the simple weak $g$-twisted modules and $R_V^\alpha$ for the $\sigma$-eigenspace in $R_V$ with the same convention as for $V$.

\begin{theorem}\label{thm:twbottom}
Let $V$ be a $C_2$-cofinite VOA of CFT type and $g$ any automorphism. Then $L(0)$ acts locally finitely on every weak $g$-twisted module. Every finitely generated weak $g$-twisted module $M$ has finite length and satisfies
\[
             \sum_{\Re\lambda\le x}\dim M_{[\lambda]}<\infty
                      \qquad (x\in\mathbb R).
\]
Moreover
\begin{equation}\label{eq:twbottom}
         \sum_{M\in\mathcal S_g}m_M^2
              \le\sum_{\Re\alpha=0}\dim R_V^\alpha\le\dim R_V .
\end{equation}
\end{theorem}

\begin{proof}
On any generator $u$ the words of real degree at most $x$ span a finite-dimensional space. Indeed in the second ordering of \cref{lem:gaps}, $\Re d_i\ge k-i-A$ for a constant $A$ depending on $u,X$. Thus $\binom k2-kA\le x$, bounding the length, then all the degrees, with finitely many possibilities for each. In particular all $L(0)^j u$ lie in a finite-dimensional space. We may now take generalized eigenvectors as generators. The commutator with $L(0)$ shows that a mode shifts generalized weights by its degree. This proves the stated finiteness in half-planes.

Take any finite list of inequivalent simple modules and form the tuple $u$ of bases of their $D_M$ in the sum of $m_M$ copies of each $M$. It generates this direct sum. Indeed every endomorphism of $M$ is scalar by taking an eigenvalue on $D_M$, and any proper submodule of the sum is killed by a nonzero map to one simple summand. On $u$ such a map would give a nontrivial dependence in a basis.

Project the words on this tuple to the sum of the bottom spaces. In the degree ordering the last real degree must be nonnegative, so only the empty word and single modes of real degree zero contribute. The latter use exactly one possible index per letter with $\Re\alpha=0$. The dimension to be spanned is the sum of $m_M^2$ over the chosen list. The empty word accounts for the vacuum class in $R_V^0$. Counting the single modes gives \eqref{eq:twbottom}, first for every finite list and hence for all simple modules since each $m_M\ge1$.

Finally every nonzero subquotient contains a nonzero cyclic submodule, which has a simple quotient by maximality since proper submodules omit its generator. Thus some weight with real part among the finitely many $h_M$ occurs in the subquotient. The sum of the dimensions at those real parts is finite on the original finitely generated module and additive in exact sequences by local finiteness. This bounds the length.
\end{proof}

\begin{corollary}\label[corollary]{lem:cn}
Let $V$ be a $C_2$-cofinite VOA of CFT type, $g$ any automorphism, $D=\dim R_V$ and $(R_V)_j=0$ for $j>B$, where $B$ is a nonnegative integer. With $X$ as in \cref{lem:gaps} put
\[
       C_n^g(X,M)=\sum_{a\in X}\ \sum_{\Re p<1-n}a_p M
                   \qquad(n\ge1).
\]
For every integer $n\ge1$ we have
\begin{align}
 M_{[\lambda]}&\subseteq C_n^g(X,M)
       \quad\left(M\in\mathcal S_g,\ \Re\lambda-h_M>\binom{B+n-1}{2}\right),\notag\\
 \sum_{M\in\mathcal S_g}m_M\dim\big(M/C_n^g(X,M)\big)
 &\le D^{n-1}\prod_{s=1}^B\left(1+\sum_{j=s}^B\dim(R_V)_j\right)
 \le D^{B+n-1}.\label{eq:cn}
\end{align}
These bounds hold in particular for $C_n^g(M)$, which is stable under $L(0)$. For $V$ itself with $g=1$ the level and dimension bounds on its own quotient can be replaced by $(n-1)B+\binom{n-1}{2}$ and $D^{n-1}$, respectively. For $t>0$ put $F_M(t)=\sum_\lambda e^{-t(\Re\lambda-h_M)}\dim M_{[\lambda]}$. Then
\begin{equation}\label{eq:twprod}
             \sum_{M\in\mathcal S_g}m_M F_M(t)
                \le\prod_{k\ge0}\big(1+(D-1)e^{-kt}\big).
\end{equation}
The same upper bound holds for $F_V(t)$.
\end{corollary}

\begin{proof}
Use the generating tuple in the proof of \cref{thm:twbottom} with all the simple modules. Each surviving word in the degree ordering has nonnegative real degrees at distance at least one, and all its components have the same real level. For \eqref{eq:twprod} use the integer parts of these degrees as positions. Each position $k$ may be omitted or occupied by any of $D-1$ letters, and the occupied position together with its letter determines the mode index. Indeed the allowed degrees for a given letter lie in one coset of $\Z$. A mode in position $k$ contributes a factor of at most $e^{-kt}$. This proves the convergent product bound.

Modulo the indicated spaces we may further require $\Re p_i\ge1-n$ for \emph{every} mode. Indeed move an offending mode to the left. It then gives zero in the quotient and the commutators have smaller weight sum, to which the same induction applies. Thus $0\le\Re d_i\le B+n-2$. Separation bounds their sum by $\binom{B+n-1}{2}$. At position $k$ only states of weight at least $k+2-n$ can occur. The positions $0,\ldots,n-2$ each allow all $D-1$ letters, while the threshold increases from $1$ to $B$ at the remaining positions. This gives \eqref{eq:cn}, counting omissions as before. For the full space $C_n^g(M)$ stability follows from the commutator with $L(0)$.

For $V$ start at $\vac$. This proves the same product estimate, while for its quotient the index ordering only uses positions $1-n,\ldots,-1$ by creation, as in \cite[Proposition 8]{GN}. A mode at position $p$ contributes at most $B-1-p$ to the weight.
\end{proof}

\begin{proof}[Proof of \cref{thm:rankc2}]
By \cref{thm:rankintro} the list of $V$ up to isomorphism is finite. We may assume it is nonempty. Take the largest dimension and the largest top weight of their $C_2$-algebras. Substitution in \cref{lem:cn} gives both bounds for all $g$, including the identity. There are only finitely many untwisted simple modules up to isomorphism over this finite list of VOAs, giving the assertion on Hilbert series.
\end{proof}

\subsection{Bounds on the lowest weights without rationality}\label{sec:logbounds}

Can one deduce a bound on all weights in $R_V$ by looking at only a finite interval? We will pass to a subalgebra generated in that interval. To control the first possible discrepancy between this subalgebra and $V$, we need an upper bound for lowest weights without any rationality assumption.

We recall the scalar consequences of modular invariance that we need, with the hypotheses made explicit. Let $V$ be a $C_2$-cofinite VOA of CFT type, possibly nonsimple. Write $M^1,\ldots,M^r$ for the simple modules, $h_i$ for their lowest weights, and $\chi_i$ for their ordinary characters. We continue to write $c_{\rm eff}(V)=c-24\min_i h_i$ in this generality. Indices in this subsection start at $1$, since $V$ itself need not be simple. Finiteness of the list follows from Zhu's correspondence and the surjection $R_V\to\operatorname{gr} A(V)$.

\begin{lemma}\label[lemma]{lem:poltr}
Let $V$ be a $C_2$-cofinite VOA of CFT type, with simple modules of lowest weights $h_i$ and characters $\chi_i$. The span of all $\chi_i(\gamma\tau)$ with $\gamma\in\SL$ has dimension at most $\dim R_V$. The numbers $c,h_i$ are rational. Moreover
\begin{equation}\label{eq:poltr}
            \chi_i(\gamma\tau)=\sum_{j=1}^r P_{ij,\gamma}(\tau)\chi_j(\tau)
                    \qquad(P_{ij,\gamma}\in\C[\tau]).
\end{equation}
\end{lemma}

\begin{proof}
The last two conclusions are the scalar trace results stated in \cite[Theorem 5.8, Proposition 5.9 and Corollary 5.10]{Miy}. To include finite-dimensional simple modules, we prove rationality directly and use Huang's modular invariance theorem for \eqref{eq:poltr}. The introduction to \cite{HLog} discusses the extra condition in the earlier pseudo-trace argument.

\emph{Dimension.}
Use the space of one-point functions of \cite[Definition 5.1]{Miy}, equivalently that of \cite[Section 5]{DLM} for the two identity automorphisms. In (C3) and (C4) we use the Eisenstein series in those references, with constant term $-B_{2j}/(2j)!$ in weight $2j$. The space is stable under the modular action and contains the ordinary traces \cite[Theorems 5.4 and 8.1]{DLM}.

For $S$ in this space the functions $S(v,\tau)$ on homogeneous lifts of a basis of $R_V$ determine all the others by linear combinations over $\C[E_4,E_6]$. Indeed the relation in condition (C3) with first term $a[-2]b$ has highest ordinary weight term $a_{-2}b$ for homogeneous $a,b$. All other terms have smaller weight, so induction applies.

Condition (C4) now gives a first-order linear differential system for the functions on the lifts, with coefficients holomorphic on $\HH$ and at $q=0$ when the derivative is $q\,d/dq$. By uniqueness for this system, evaluation on the lifts at any one point of $\HH$ embeds the space of one-point functions into $\C^{\dim R_V}$. The linear map $S\mapsto S(\vac,\cdot)$ on this space has all modular translates of the characters in its image, giving the dimension bound. Every translate has an expansion in finitely many powers $q^\lambda$ times convergent power series with polynomial dependence on $\log q$ by regular singularity, cf.\ \cite[Theorem 6.5]{DLM}.

\emph{Rationality.}
We use the conjugation argument of \cite[proof of Theorem 11.3]{DLM}. Fix $\lambda=h_i-c/24$ and $\sigma\in\Aut(\C)$. Conjugate the structure coefficients of $V$ and $M^i$ in homogeneous bases. This preserves the algebraic identities, the dimensions by level and $C_2$-cofiniteness. Let $f$ and $g$ denote the original and conjugate characters, respectively, evaluated at $-1/\tau$. Since their series have the same coefficients by level,
\[
              g(\tau)=e^{a/\tau} f(\tau),\qquad
              a=-2\pi i(\sigma\lambda-\lambda).
\]
By the dimension bound applied to the two VOAs, the integral translates of $f$ and $g$ span a finite-dimensional space. A basis generates a field of meromorphic functions of finite transcendence degree over $\C$. This field contains all the ratios
\[
            \frac{g(\tau+n)}{f(\tau+n)}=e^{a/(\tau+n)}
                                  \qquad(n\in\Z).
\]
For $a\ne0$ these functions are algebraically independent. Indeed choose a polynomial relation involving as few of them as possible. For one index $n$ write it as a polynomial in $e^{a/(\tau+n)}$. Its leading coefficient is not identically zero by minimality. All coefficients are holomorphic near $-n$ since the other exponentials have their singularities elsewhere. Continue the identity off the finitely many exceptional points and set $\tau=-n+a/t$ for real $t\to+\infty$. Dividing by the highest power of $e^t$ makes the leading coefficient $O(e^{-t})$, impossible for a nonzero holomorphic germ.

Thus $\sigma\lambda=\lambda$ for every $\sigma$, so $\lambda\in\Q$. Applying this first to the simple quotient of $V$, of lowest weight zero, gives $c\in\Q$ and hence $h_i\in\Q$ for every $i$.

\emph{Polynomial coefficients.}
To see \eqref{eq:poltr}, apply \cite[Theorem 5.5]{HLog} with a single insertion from $V$. Its hypotheses here are $C_2$-cofiniteness and the absence of negative weights in $V$. Specialize the insertion to $\vac$, which has weight zero and is fixed by the geometric change of coordinates. The translates are sums of shifted pseudo-traces over grading-restricted generalized modules $W$. Each $W$ carries a commuting right action of a finite-dimensional algebra $P$ and is projective as a right $P$-module. An intertwining operator with first input in $V$, evaluated on $\vac$, gives a constant $V$-endomorphism $A$ by the derivative and commutator identities. It is $P$-linear by compatibility. Writing $N$ for the nilpotent part of $L(0)$ on $W$, the operators traced on $W_{[\mu]}$ after removing $q^{\mu-c/24}$ are
\[
                       A\exp(2\pi i\tau N).
\]
Here $N$ commutes with the $V$-action by the grading rule and is nilpotent by finite length. We explain why each such pseudo-trace has the polynomial form claimed.

The category of grading-restricted generalized modules is finite abelian \cite[Theorem 3.24 and Proposition 4.1]{HProj}. Let $P_j$ be the projective cover of $M^j$. As a functor to finite-dimensional vector spaces the generalized weight space has a natural isomorphism
\begin{equation}\label{eq:weightfun}
              W_{[\mu]}\simeq\bigoplus_j
           \operatorname{Hom}_V(P_j,W)^{\oplus\dim M^j_\mu}.
\end{equation}
Here is a direct construction. For each $j$ lift a basis of $M^j_\mu$ to vectors $u_{j,l}\in(P_j)_{[\mu]}$, using exactness of the generalized weight space functor. Map the right side of \eqref{eq:weightfun} to the left by
\[
                 (f_{j,l})_{j,l}\longmapsto\sum_{j,l} f_{j,l}(u_{j,l}).
\]
On a simple $M^k$ this is the chosen basis isomorphism, since the only maps from the covers are multiples of $P_k\to M^k$. Both functors are exact by the weight decomposition and projectivity of the $P_j$. Induction on length gives the isomorphism for all $W$.

By naturality, \eqref{eq:weightfun} respects $P,A,N$, acting by postcomposition on the right. Each $\operatorname{Hom}_V(P_j,W)$ is projective over $P$, since for $\mu=h_j$ it is a direct summand of $W_{[\mu]}$, itself a direct summand of $W$ as a right $P$-module. The pseudo-trace for a symmetric form on $P$ is invariant under isomorphism and additive on block sums by its projective coordinate formula \cite[Section 2.1]{HLog}. Thus the coefficient is a sum of $\dim M^j_\mu$ times polynomials independent of $\mu$. Summing gives \eqref{eq:poltr}.
\end{proof}

\begin{proposition}\label[proposition]{prop:hd}
Let $V$ be a $C_2$-cofinite VOA of CFT type, possibly nonsimple, with $\dim R_V\le D$ for a positive integer $D$. Let $h_{\min},h_{\max}$ be the extreme lowest weights of its simple modules. Then
\begin{equation}\label{eq:hd}
 h_{\min}\le0\le h_{\max},\qquad
 h_{\max}-h_{\min}\le
 \frac{D(D-1)}{12}+\frac{D(c-24h_{\min})}{24}
 \le\frac{5D(D-1)}{48}.
\end{equation}
\end{proposition}

\begin{proof}
We first prove $0\le c-24h_{\min}\le(D-1)/2$, using \cref{lem:poltr} and the argument of \cite[Corollary 5.11]{Miy} for the upper bound. Nonnegativity follows since otherwise \eqref{eq:poltr} for inversion would make every $\chi_i(iy)$ tend to zero as $y\downarrow0$. The lowest term of $\chi_i(iy)$ alone tends to the positive integer $\dim M^i_{h_i}$. In at least one $\chi_i(-1/\tau)$ the coefficient polynomial of $q^{h_{\min}-c/24}$ is nonzero. Otherwise a second inversion using \eqref{eq:poltr} would make this term disappear from every $\chi_j$, since powers of $\tau$ cannot offset exponential decay along the imaginary axis. Consequently for this $i$,
\begin{equation}\label{eq:minasym}
 \lim_{t\downarrow0}t\log F_{M^i}(t)=\frac{\pi^2}{6}(c-24h_{\min}),\qquad
 F_{M^i}(t)=\tr_{M^i}e^{-t(L(0)-h_i)} .
\end{equation}
By \eqref{eq:twprod} and $1+(D-1)x\le(1+x)^{D-1}$ for $x\ge0$, the limit is at most $(D-1)\int_0^\infty\log(1+e^{-x})\,dx=(D-1)\pi^2/12$. The spanning proof of \eqref{eq:twprod} uses only $C_2$-cofiniteness.

Take a basis of the span in \cref{lem:poltr} containing the ordinary character of a module of lowest weight $h_{\max}$. Its size $m$ is at most $D$. Use \eqref{eq:cusporders} in weight zero, allowing the polynomial coefficients in \eqref{eq:poltr}. The other $m-1$ basis functions have orders at least $h_{\min}-c/24$, so
\[
   h_{\max}-h_{\min}+m(h_{\min}-c/24)\le m(m-1)/12 .
\]
Substitution gives \eqref{eq:hd}.
\end{proof}

\begin{corollary}\label[corollary]{cor:logD}
For a nontrivial $C_2$-cofinite VOA $V$ of CFT type and central charge $c$, with $D=\dim R_V$ and minimum conformal weight $h_{\min}$ among simple modules,
\[
 c-24h_{\min}
 \le \frac6{\pi^2}\int_0^\infty\log(1+(D-1)e^{-x})\,dx
 <1+\frac{3}{\pi^2}\log^2(D-1).
\]
\end{corollary}

\begin{proof}
We use the argument of \cite[Proposition 15]{GN}, where the product \cite[(41)]{GN} gives the bound $(D-1)/2$. Here $D\ge2$, since the first positive weight of $V$ survives in $R_V$. Use the module in \eqref{eq:minasym}. On the right of \eqref{eq:twprod} the corresponding limit is the displayed integral by Riemann summation. For $a=\log(D-1)$ the integral equals
\[
 \frac{a^2}2+\int_0^a\log(1+e^{-x})\,dx+\int_0^\infty\log(1+e^{-x})\,dx
 <\frac{a^2}2+\frac{\pi^2}6,
\]
since the last integral is $\sum_{m\ge1}(-1)^{m-1}/m^2=\pi^2/12$.
\end{proof}

\subsection{Equivalent boundedness conditions}

We can now express the two numerical bounds by one dimension bound.

\begin{corollary}\label[corollary]{cor:bounded}
For a family of strongly rational VOAs, the following conditions are equivalent.
\begin{enumerate}
\item The family contains only finitely many isomorphism classes.
\item The central charges are bounded above and the ranks are bounded.
\item The dimensions of the $C_2$-algebras are bounded.
\end{enumerate}
\end{corollary}

\begin{proof}
The first condition implies the third by $C_2$-cofiniteness. The third implies the second since
\[
 \rank\operatorname{Rep}(V)\le\dim A(V)\le\dim R_V,
 \qquad c\le c-24h_{\min}.
\]
Indeed the first inequality follows from Zhu's correspondence, the second from the weight filtration used above, and \cref{cor:logD} bounds the last expression for nontrivial $V$.

The second condition implies the first by \cref{thm:rankintro}.
\end{proof}

\subsection{The first possible weight after a gap}\label{sec:firstgap}

We use the following observation twice. If $W$ is a $C_2$-cofinite conformal subalgebra that agrees with $V$ for many initial weights, then the first new weight in $V/W$ is a lowest weight for $W$. Thus \cref{prop:hd} bounds how long we must wait for a new state. The key is to choose $W$ so that the observed gap alone proves its $C_2$-cofiniteness.

We record a mode ordering argument for use both here and in finite presentations. A negative string uses strictly negative mode indices, and may be empty.

\begin{lemma}\label[lemma]{lem:negativewords}
\leavevmode
\begin{enumerate}
\item In a VOA $V$ of CFT type, suppose the classes of homogeneous letters of positive weight generate $R_V$ as an algebra through weight $m$. Their negative strings on the vacuum span $V$ through weight $m$.
\item In any vertex algebra, assign the letters positive integral or half-integral weights. Suppose each singular product $a_j b$, $j\ge0$, is a sum of negative strings on the vacuum of total letter weight strictly less than $\wt a+\wt b$. Then the subalgebra generated by the letters is spanned by their negative strings. On any weak module one may also order the modes in a word with all modes of negative degree on the right, using the assigned degrees.
\end{enumerate}
\end{lemma}

\begin{proof}
The iterate identity
\begin{equation}\label{eq:iterate}
 (d_p u)_l x
   =\sum_{j\ge0}(-1)^j\binom pj
       \big(d_{p-j}u_{l+j}x-(-1)^p u_{p+l-j}d_jx\big)
\end{equation}
expands modes of words into strings on each vector, with sums finite by truncation. In \textup{(1)} apply the sorting argument before \cref{lem:gaps} to $v=v_{-1}\vac$ with $\wt v\le m$. Move nonnegative modes to the right, where they kill the vacuum.

In \textup{(2)} sort the letter modes directly. Each exchange reduces the number of inversions. For the commutator terms expand the singular products by hypothesis and use \eqref{eq:iterate}. Their total letter weight drops by at least $1/2$, so induction on it permits either ordering.
\end{proof}

For each integer $D\ge1$ put
\begin{equation}\label{eq:BD}
\begin{aligned}
 H_D&=\left\lceil 5D(D-1)/48\right\rceil,\qquad
 b_D=\max(2,\lceil H_D/2\rceil),\\
 B_D&=\min\left\{2^{D-1},\ \lfloor 4(1.565)^D\rfloor\right\}.
\end{aligned}
\end{equation}
Here $2D\le B_{D+1}\le 2B_D$ and $H_D\le2B_D$. Indeed for the upper comparison use $(2-1.565)\,4(1.565)^D>2$ to allow for rounding. For the lower comparisons check $D\le6$ directly and then use consecutive ratios.

\begin{theorem}\label{lem:spread}
A VOA $V$ of CFT type is $C_2$-cofinite if and only if for some integer $L\ge2$,
\begin{equation}\label{eq:finitegap}
                        (R_V)_n=0\qquad(L<n\le2L).
\end{equation}
More generally, let $b,L$ be integers with $2\le b\le L$ and put $M=L+b$. Suppose that through weight $L$ the algebra $R_V$ is generated by its subspace of weights at most $b$, and that $(R_V)_n=0$ for $L<n\le M$. Put $d=\dim(R_V)_{\le L}$.
\begin{enumerate}
\item The subalgebra $W$ generated by $V_{\le b}$ is strongly generated through $b$, and $W=V$ through weight $M$. We have $R_W=(R_V)_{\le L}$ via the inclusion, with no higher weights.
\item From the products through $M$ one can form a $d$ by $d$ matrix $Z$ as below. Write
\begin{equation}\label{eq:resonantset}
 S=\{j\in\Z\mid M<j\le H_d,\ \det(jI-Z)=0\}.
\end{equation}
The length of $V/W$ as a $W$-module is at most $\sum_{j\in S}\dim(V_j/W_j)$. In particular $V=W$ if and only if $(R_V)_j=0$ for all $j\in S$. Moreover
\begin{align*}
 \dim R_V&\le d+d^{L+1}\sum_{j\in S}\dim(V_j/W_j),\\
 \{n>L\mid(R_V)_n\ne0\}
       &\subseteq\bigcup_{j\in S}\left[j,j+\tbinom{L+1}2\right].
\end{align*}
\end{enumerate}
In particular, under \eqref{eq:finitegap} with $\dim(R_V)_{\le L}\le D$ and $L\ge b_D$ we have $V=W$ for $b=L$, so $(R_V)_n=0$ for $n>L$. Independently of any gap assumption, for every VOA $V$ of CFT type and integer $D\ge1$,
\begin{equation}\label{eq:dimensiontest}
          \dim R_V\le D\quad\Longleftrightarrow\quad
                   \dim(R_V)_{\le B_{D+1}}\le D .
\end{equation}
If these equivalent bounds hold, $(R_V)_n=0$ for $n>B_D$.
\end{theorem}

\begin{proof}
Use homogeneous bases of the positive weights through $b$ as letters. Their images generate $R_V$ through weight $L$ by hypothesis and through weight $M$ by the gap assumption. Hence their negative strings span $V$ through $M$ by \cref{lem:negativewords}\textup{(1)}. Since $M\ge2b$, this includes all singular products of letters. Part~\textup{(2)} of that lemma now gives strong generation of $W$. It agrees with $V$ through $M$, hence so do $C_2$ and its quotient. In a monomial in $R_W$ the first partial product of weight greater than $L$ has weight at most $L+b$ and therefore vanishes. This proves \textup{(1)}.

Choose homogeneous lifts $x_1,\ldots,x_d$ of a basis of $R_W$. Reduce $\omega*x_i$ in Zhu's product modulo circle products to a linear combination $\sum_j Z_{ji}x_j$. This uses only weights through $L+2\le M$. Indeed at each weight one reduces modulo $C_2$ and replaces $a_{-2}u$ by $a\circ u$ up to lower weights. The map $\C^d\to A(W)$ taking the standard basis to the classes of the $x_i$ is onto and intertwines $Z$ with multiplication by $[\omega]$. The reduction need not be unique. For every choice of $Z$ its spectrum contains that of multiplication by $[\omega]$ on $A(W)$, which is all that is needed.

Since $\omega\in W$, every nonzero $W$-subquotient of $V/W$ has a first weight $j>M$. Its space of weight $j$ is an $A(W)$-module with $[\omega]$ acting by $j$, as in \cite[Theorem 2]{DZ}. A simple factor gives a simple $W$-module of lowest weight $j$. Thus $j\le H_d$ by \cref{prop:hd} and $j$ is an eigenvalue of $Z$, since the characteristic polynomial annihilates $[\omega]$. Additivity of the dimensions in $S$ bounds the length. If $V/W\ne0$, at its first weight $j$ we have $C_2(V)_j=C_2(W)_j=W_j$, since the inputs to a product of index $-2$ have lower weight. Thus $(R_V)_j\ne0$. The converse follows from \textup{(1)}.

Taking the quotient of a $W$-module by the span of the $a_{-2}u$ for $a\in W$ is right exact in each weight. On a simple factor of $V/W$ with first weight $j$, the quotient has dimension at most $d^{L+1}$ and is supported in $[j,j+\binom{L+1}2]$ by \cref{lem:cn} with $n=2$. On $W$ it is $R_W$ and on $V$ it surjects onto $R_V$. This proves \textup{(2)} and sufficiency of the gap. Necessity follows from finite dimensionality. When $b=L\ge b_D$ and $d\le D$, we have $M\ge H_d$, so $S$ is empty. For a variant using only ordinary one-point functions see \cref{rem:alternative}.

\emph{The dimension test.}
It is enough to bound the weight of the $j$th basis vector whenever it exists, independently of the length of the list. We may assume $V$ nontrivial. Write $r_1=0,r_2,r_3,\ldots$ for the weights of a homogeneous basis of $R_V$ in nondecreasing order, with multiplicities, stopping if the list ends. We have $r_2\le2$, since $V_1\ne0$ or $\omega$ survives in weight two. We claim
\begin{equation}\label{eq:jumpdouble}
                   r_{j+1}\le\max(2r_j,4,H_j)\quad(j\ge2).
\end{equation}
Indeed if $r_{j+1}>2L$ for $L=\max(2,r_j)$, the gap holds with $\dim(R_V)_{\le L}=j$. By the argument for \textup{(2)}, $r_{j+1}$ is the first weight of $V/W$ and is at most $H_j$. In particular $r_j\le2^{j-1}$ by induction, since $H_j\le 2^j$.

This already proves the test through weight $2^D$. For the smaller cutoff, \cref{prop:sharpsteps} gives $r_j\le4(1.565)^j$, using only \eqref{eq:jumpdouble} from this proof. Hence $r_j\le B_j$. If $\dim R_V>D$, the $(D+1)$st vector occurs by weight $B_{D+1}$. Otherwise all weights are at most $B_D$.
\end{proof}

\begin{proof}[Proof of \cref{thm:rankc2} independent of rigidity]
Fix a category and character vector as in \cref{lem:recoverall}. On the set $X'$ of realized tables consider
\[
        X'_D=\{x\in X'\mid \dim R_{V(x)}\le D\},\qquad D=1,2,\ldots .
\]
These are open in $X'$. Indeed, by \eqref{eq:jumpdouble} it suffices to count the quotient through weight $2^D$. In that finite range its dimension is the corank of the direct sum of the $(-2)$-product maps, which are regular by \cref{lem:recoverall}. This argument does not require the smaller cutoff of \ref{app:sharpsteps}.

Every realized VOA is $C_2$-cofinite. Thus the increasing open sets $X'_D$ cover $X'$ and must stabilize since $X'$ is Noetherian. We obtain a bound on the dimension, hence also on the top weight by \eqref{eq:jumpdouble}. Take maxima over the finitely many choices of category and character vector. Apply \cref{lem:cn} with these bounds for all twists. In the untwisted case \cref{thm:characters} bounds the dimensions through the resulting level, so only finitely many Hilbert series occur.
\end{proof}

\section{Finiteness for regular VOAs of CFT type}\label{sec:regular}

We now drop self-contragredience. Recall that a VOA is regular if every weak module is a direct sum of irreducible ordinary modules. For a VOA of CFT type this is equivalent to rationality and $C_2$-cofiniteness \cite[Theorem 4.5]{ABD}, \cite[Proposition 2.14]{SY}. Simplicity follows by decomposing the adjoint module, as in \cref{rem:tw}. In this section $r(V)$ denotes the number of simple modules and
\[
                   c_{\rm eff}(V)=c(V)-24\min_M h_M
\]
uses their lowest conformal weights. These numbers are rational by \cref{lem:poltr}.

\begin{theorem}\label{thm:regular}
For a family of regular VOAs of CFT type the following conditions are equivalent.
\begin{enumerate}
\item There are only finitely many isomorphism classes in the family.
\item Both $c_{\rm eff}(V)$ and $r(V)$ are bounded above.
\item The dimensions of $V/C_2(V)$ are bounded.
\end{enumerate}
\end{theorem}

By \cref{thm:polar} we may also replace \textup{(2)} by a bound on the squared norm of the character vector at $\mathrm i$. The use of $c_{\rm eff}$ in \textup{(2)} is essential. In \cref{prop:shiftfamily} we give infinitely many examples at one central charge and one rank. We first explain how to recover the original conformal vector when the effective central charge and the rank are bounded.

\subsection{A change of conformal vector}

Let $V$ be regular of CFT type, with conformal vector $\omega$ and translation $T$. Choose $a\in V_1$ such that
\[
                   2a_1 x=L(1)x\qquad(x\in V_1).
\]
The existence of such an $a$ follows from Wang and Yang \cite[Proposition 6.6]{WY} as in Sun and Yang \cite[Proposition 3.2]{SY}. Put
\begin{equation}\label{eq:correction}
 \Omega=\omega+Ta,\qquad H=\Omega_1=L(0)-a_0,\qquad
 \sigma=e^{2\pi i a_0},\qquad U=V^\sigma .
\end{equation}
We use \cite[Theorem 3.9 and Corollary 3.10]{SY}. The operator $a_0$ is semisimple on $V$ with spectrum in $\tfrac12\Z$, and $\sigma$ is a VOA automorphism of order at most two. The pair $(U,\Omega)$ is strongly rational. The $H$-weights on $V$ are nonnegative half-integers with finite multiplicities. Only the vacuum line has weight zero, every other weight is at least one, and
\begin{equation}\label{eq:newone}
                 U_1^\Omega=\ker(H-1)=V_1\cap\ker a_0 .
\end{equation}
In particular $a\in U_1^\Omega$, and $\Omega_0=T$. Throughout this section the conformal vector of $U$ is $\Omega$ unless indicated otherwise.

\begin{proposition}\label[proposition]{prop:regreduction}
With the hypotheses and notation of \eqref{eq:correction}, one has
\[
             c_{\rm eff}(U)=c_{\rm eff}(V),\qquad
             r(U)=(\ord\sigma)^2 r(V).
\]
If $\sigma\ne1$, then $V=U\oplus J$ where $J$ is an order-two simple current of $U$ with weights in $\tfrac12+\Z$. In either case $\omega+2Ta$ is also a conformal vector of CFT type on $V$. Its grading has the same multiplicities as the original one.
\end{proposition}

\begin{proof}
\emph{The product of two vectors in the other eigenspace.}
Suppose $\sigma\ne1$. By \cite[Theorem 4.4]{DMG} its $(-1)$-eigenspace $J$ is irreducible for the fixed-point algebra. Irreducibility concerns the modes and is unchanged on replacing $\omega$ by $\Omega$. It is ordinary by the properties of $H$, with half-odd-integral weights. We regard $V$ with $\Omega$ as a half-integrally graded vertex algebra with the usual, unsigned locality. Its products give an associative commutative algebra in $\operatorname{Rep}(U)$ by \cite[Theorem 3.13]{CKL}, taking all parities even. Indeed $\Omega_0=T$ gives the derivative identity, all powers in the products are integral, and the twist on the extension squares to the identity.

The product gives a nonzero morphism $m:J\boxtimes J\to U$, since otherwise $J$ would be an ideal of $V$. Thus $J$ is self-dual and $m$ can be used as evaluation. Suppress the associator and unit maps. Associativity on three copies of $J$ gives
\[
                      m\boxtimes\id_J=\id_J\boxtimes m .
\]
Tensor this equality on the right by $\id_J$ and precompose with $\id_{J\boxtimes J}\boxtimes b$, where $b:U\to J\boxtimes J$ is the corresponding coevaluation. The two sides give $bm$ and $\id_{J\boxtimes J}$ by the duality identity. Hence $J\boxtimes J\simeq U$.

\emph{Counting the simple modules.}
Continue to assume $\sigma\ne1$. For every simple $U$-module $X$, the spectrum of $a_0$ is in one coset of $\Z$. In fact an eigenvector on the lowest space generates $X$, and modes of $U$ change its eigenvalue by integers. In particular $a_0$ acts semisimply. The commutator with an intertwining operator is
\[
           [a_0,\mathcal Y(j,z)]=\mathcal Y(a_0 j,z).
\]
Consequently the coset for $J\boxtimes X$ differs from that for $X$ by $1/2$. Tensoring by $J$ permutes the simples without fixed points.

Let $\mu_X$ be the scalar of double braiding on $J\boxtimes X$. By the hexagon identities $\mu_X^2=1$, and $\mu_{J\boxtimes X}=\mu_X$ since the double braiding of $J$ with itself is trivial. The eigenvalues of the fusion matrix $N_J$ are $S_{JX}/S_{0X}=\dim_{\mathcal C}(J)\mu_X$, by the Verlinde and ribbon trace formulas, with $\mathcal C=\operatorname{Rep}(U)$. Here $\dim_{\mathcal C}(J)=\pm1$. As $\tr N_J=0$, exactly half the labels have $\mu_X=1$.

To count modules, use the local module correspondence \cite[Theorems 3.14--3.15]{CKL} for $A=U\oplus J$. A simple $V$-module $M$ belongs to the required category on restriction. Indeed it is a sum of simple $U$-modules by regularity for $\Omega$. Each multiplicity is finite because $\omega\in U$. For a constituent $X$ choose a nonzero eigenvector $x$ of $\omega_1$ in $X$. Such a vector exists since $\omega_1$ is diagonalizable on $M$ and preserves $X$. Evaluation at $x$ embeds $\operatorname{Hom}_U(X,M)$ into a single finite-dimensional weight space of $M$, since $x$ generates $X$. Conversely a local module has integral powers and is a weak module for the original $V$, hence ordinary if simple.

For clarity, the free $A$-module on $X$ has underlying object
\[
                          X\oplus(J\boxtimes X).
\]
It is simple since the summands are inequivalent and the $J$-action interchanges them by isomorphisms. It is local exactly for $\mu_X=1$. Every simple local module is obtained this way, since any constituent $X$ gives a nonzero map from the free module by adjunction. Thus each two-element orbit in the local half gives precisely one simple module, as in \cite[Proposition 4.5]{CKM}. This proves $r(U)=4r(V)$. For $\sigma=1$ the weak modules are unchanged and both VOAs are regular, so $r(U)=r(V)$.

\emph{Comparing the growth of the characters.}
We will use the leading coefficient as well as the exponential rate. For a regular VOA $A$ of CFT type write $S_A$ for inversion on its complete one-point functions and $p_M=\dim M_{h_{\min}(A)}$ for each simple module $M$. Then
\begin{equation}\label{eq:effgrowth}
  \lim_{t\downarrow0}e^{-\pi^2 c_{\rm eff}(A)/(6t)}
           \chi_M(it/(2\pi))=(S_Ap)_M>0 .
\end{equation}
Indeed, inversion gives the equality as in \eqref{eq:sasym}, using \cite[Corollary 1.3]{WY} for modular invariance. At least one limit is nonzero since $S_A$ is invertible and $p\ne0$. By \cite[Corollary 7.4]{Shen} the ratio of any two simple characters on this axis has a finite strictly positive limit. Thus all the limits in \eqref{eq:effgrowth} are positive.

Write $a_1a=\kappa\vac$. Relative to $\Omega$ the state $a$ is primary of weight one. Since $\omega=\Omega-Ta$, one has $c(V)=c(U)-12\kappa$, so $\kappa$ is rational. Li's operator \cite[(2.4) and Proposition 2.1]{LiPseudo} on $U$ is
\[
          \Delta(a,z)=z^{a_0}
             \exp\!\left(\sum_{m\ge1}\frac{(-1)^{m-1}}m a_m z^{-m}\right).
\]
The integral spectrum on $U$ gives untwisted modules. On each of the summands $X=U,J$ that occurs in $V$, replacing $Y_X(u,z)$ by $Y_X(\Delta(a,z)u,z)$ gives a simple $U$-module, since the inverse replacement uses $-a$. It is ordinary by regularity. As
\[
         \Delta(a,z)\Omega=\Omega+z^{-1}a+\tfrac12\kappa z^{-2}\vac ,
\]
the character of the resulting module is
\[
    \tr_X q^{H+a_0+\kappa/2-c(U)/24}
       =\tr_X q^{L(0)-c(V)/24}.
\]
Summing over the summands present gives the vacuum character $\chi_V$. By \eqref{eq:effgrowth} the exponential rate on the left is $\pi^2 c_{\rm eff}(U)/6$, with no cancellation, and that on the right is $\pi^2 c_{\rm eff}(V)/6$.

Finally the conformal shift $\Omega+Ta$ has grading $H-a_0$. Both $U$ and, when present, $J$ are self-contragredient as $U$-modules. In the contragredient pairing $H$ is self-adjoint and $a_0$ is skew-adjoint. Thus $H-a_0$ and $H+a_0=L(0)$ have the same multiplicities, already on each $H$-eigenspace. This proves the CFT assertion. The Virasoro relations for both shifts follow from $[\Omega_{i+1},a_j]=-j a_{i+j}$ and $[a_i,a_j]=i\kappa\delta_{i+j,0}$.
\end{proof}

\begin{proof}[\hypertarget{proof-regular}{Proof} of \cref{thm:regular}]
Condition \textup{(1)} implies \textup{(3)}. Conversely, under \textup{(3)}, Zhu's correspondence and $\dim A(V)\le\dim R_V$ bound $r(V)$, and \cref{cor:logD} bounds $c_{\rm eff}(V)$, treating the vacuum algebra separately. This gives \textup{(2)}.

Under \textup{(2)}, \cref{prop:regreduction} bounds $r(U)$ and $c(U)\le c_{\rm eff}(V)$. By \cref{thm:rankintro} only finitely many $(U,\Omega)$ occur. Fix one of them. If $J$ is present, there are finitely many choices for it. The $U$-module structure and skew symmetry fix both mixed products. The remaining product belongs to the one-dimensional intertwining space of type $\binom{U}{J\,J}$, and rescaling $J$ absorbs any nonzero scalar. This determines the vertex algebra with its specified $\Omega$ up to finitely many choices.

It remains to recover $\omega=\Omega-Ta$. The shifted simple $U$-module $U^{(a)}$ in the preceding proof has grading $L(0)+\kappa/2$ on $U$. Its lowest space is therefore the vacuum line. For $x\in U_1^\Omega$, we have $a_0x=0$ by \eqref{eq:newone}. Thus $\Delta(a,z)x=x+z^{-1}a_1x$ and the action of $x_0$ on this line gives $a_1x$ in vacuum coordinates. The bilinear form $(u,x)\mapsto u_1x$ on $U_1^\Omega$, with $\C\vac$ identified with $\C$, is nondegenerate by invariance of the form of $U$. The functional just obtained therefore determines $a$ uniquely. There are only finitely many choices for this functional, one for each possible isomorphism class of $U^{(a)}$. This proves \textup{(1)}.
\end{proof}


\proofgroup{Holomorphic VOAs}
\section{Two-point functions and the \texorpdfstring{$C_2$}{C2}-algebra}\label{sec:halfperiod}

We now turn to strongly rational holomorphic VOAs. In this case we can bound the top weight of $R_V$ directly in terms of $c$. We need the bound also for limits of families of VOAs. In such a limit it will be easy to check modular identities coefficient by coefficient, whereas $C_2$-cofiniteness and rationality require proof. We therefore isolate the precise modular input.

For $a\in V_d$ put $o(a)=a_{d-1}$ and extend linearly. Use Zhu's square-bracket convention of \cite[(2.16)--(2.20)]{DLM},
\[
 Y[a,x]=Y(e^{xL(0)}a,e^x-1)=\sum_{m\in\Z}a[m]x^{-m-1},
 \quad Y[\omega-(c/24)\vac,x]=\sum_{m\in\Z}L[m]x^{-m-2}.
\]
In particular
\begin{equation}\label{eq:bracketweight}
 L[0]=L(0)+\sum_{m\ge1}\frac{(-1)^{m-1}}{m(m+1)}L(m).
\end{equation}
In the square-bracket convention $V_{[k]}$ denotes the eigenspace of $L[0]$ of eigenvalue $k$. This use of brackets is distinct from the generalized $L(0)$-weight spaces $M_{[\lambda]}$ in \cref{sec:gaps}. For a VOA of CFT type we consider the following condition.
\begin{quote}
\textup{(M)} For every $k\ge0$ and every $a\in V_{[k]}$, the trace
$Z_V(a,\tau)=\tr_V o(a) q^{L(0)-c/24}$ converges on $\HH$ and satisfies
\begin{equation}\label{eq:scalarmod}
 Z_V(a,-1/\tau)=\tau^k Z_V(a,\tau).
\end{equation}
\end{quote}
Translation acts by $e^{-2\pi i c/24}$ by the integral grading. Condition \textup{(M)} for the vacuum implies \eqref{eq:mult}, so that $c\in 8\Z$. Taking $\tau=is/(2\pi)$ in the vacuum identity gives
\[
 F_V(s)=\exp\!\left(\frac{\pi^2c}{6s}-\frac{cs}{24}\right)F_V(4\pi^2/s).
\]
As $s\downarrow0$ the factor $F_V(4\pi^2/s)$ tends to one and $F_V(s)\ge1$. Thus $c\ge0$, with $V=\C\vac$ if $c=0$.

\begin{theorem}\label{thm:converse}
A simple VOA of CFT type is strongly rational and holomorphic if and only if it satisfies \textup{(M)}.
\end{theorem}

Wang and Yang \cite[Main Theorems 1.2 and 6.22]{WY} deduce rationality for a simple $C_2$-cofinite VOA if the full vacuum trace transforms into a linear combination of full simple traces. We start with the scalar law \textup{(M)}. The main step is to deduce $C_2$-cofiniteness itself, with the weight bound \eqref{eq:topbound}. The scalar law will then determine the entire vacuum row.

The forward implication is Zhu's modular invariance theorem \cite[Theorem 5.3.2]{Zhu}, \cite[(11.5)]{DLM}. For the converse, first observe that traces of odd bracket weight vanish, by applying \eqref{eq:scalarmod} twice. For $a\in V_1$, the vector $a+\tfrac12L(1)a$ has bracket weight one by \eqref{eq:bracketweight}. Since $o(a)\vac=0$, its vanishing trace gives $L(1)a=0$ from the vacuum coefficient. Li's theorem \cite[Theorem 3.1]{LiForm} now gives a nondegenerate invariant form when $V$ is simple. We will prove $C_2$-cofiniteness before completing the argument for rationality in \cref{sec:rat}.

\subsection{The three nonzero half-periods}

The two weights in a trace control its order at a vertical half-period. The horizontal half-period will test whether the trace is nonzero. We use ordinary weights to compute the coefficients and bracket weights to transform the trace. For related interpolation at these points see \cite[Section 7, especially Lemmas 7.2--7.4]{Liu}.

Write $P_n=\{v\in V_n\mid L(m)v=0\text{ for }m>0\}$ for the space of Virasoro primary vectors. For $v\in V_r,w\in V_e$ put
\begin{equation}\label{eq:Aij}
 A_{ij}(v,w)=\tr_{V_i}\!\left(w_{e-1+j-i} v_{r-1+i-j}\right)
 \qquad(i,j\ge0)
\end{equation}
and extend bilinearly.

The first operator to act sends $V_i$ into $V_j$. The next lemma is the two-point case of Zhu's transformation law \cite[Theorem 5.3.2 and the following comment]{Zhu}, \cite[Theorem 1]{AK}. We include its derivation from \textup{(M)} to avoid any prior cofiniteness assumption and to specify the expansion at the horizontal half-period.

\begin{lemma}\label[lemma]{lem:twopoint}
Let $V$ be a VOA of CFT type satisfying \textup{(M)} and admitting a nondegenerate invariant form. Take $v,w\in V$. For $y=e^{2\pi iz}$ and $|q|<|y|<1$, the two-point trace is
\begin{align}
 H(v,w;z,\tau)
   &=\tr_V Y(w,1)Y(y^{L(0)}v,y)q^{L(0)-c/24}\notag\\
   &=q^{-c/24}\sum_{i,j\ge0} A_{ij}(v,w) q^i y^{j-i}.\label{eq:H}
\end{align}
It continues to an elliptic function of $z$ with periods $1,\tau$, holomorphic in $(z,\tau)$ away from $z\in\Z+\Z\tau$. For $v\in V_{[p]}$, $w\in V_{[s]}$ and $\gamma=\left(\begin{smallmatrix}a&b\\ l&d\end{smallmatrix}\right)\in\SL$ it satisfies
\begin{equation}\label{eq:twotrans}
 H(v,w;z/(l\tau+d),\gamma\tau)
       =\rho_c(\gamma)(l\tau+d)^{p+s}H(v,w;z,\tau).
\end{equation}
For arbitrary $v,w$ the horizontal half-period gives
\begin{equation}\label{eq:horiz}
 q^{c/24}H(v,w;1/2,\tau)=(Jv,Jw)+O(q),\qquad
 J=2^{-L(0)}e^{-L(1)/2}.
\end{equation}
In particular for $v,w\in P_n$ the constant is $4^{-n}(v,w)$.
\end{lemma}

\begin{proof}
For convergence and continuation take ordinary components $v\in V_r,w\in V_e$. Work first with formal series in $q$, retaining the common shift $q^{-c/24}$ in the notation. Put
\[
 B_m=\tr_V w_{e-1+m}v_{r-1-m}q^{L(0)-c/24},\qquad
 p(X)=\sum_{a=0}^{r+e-1}\binom{e-1+X}{a} Z_V(w_a v,\tau).
\]

The commutator formula and cyclicity between the two finite-dimensional weight spaces give
\[
 (1-q^m)B_m=p(m)\qquad(m\in\Z).
\]
Indeed the trace in reverse order is $q^m B_m$. In particular $p(0)=0$. For $m>0$, the expansions for $B_m$ and $B_{-m}$ now give
\begin{equation}\label{eq:hseries}
 H=B_0+\sum_{m>0}p(m)y^m+
          \sum_{m>0}\frac{q^m}{1-q^m}\big(p(m)y^m-p(-m)y^{-m}\big).
\end{equation}
The middle term represents the rational function $p(y\partial_y)(y/(1-y))$, whose continuation equals $-\sum_{m>0}p(-m)y^{-m}$ for $|y|>1$, since $p(0)=0$. The last sum converges normally for $|q|<|y|<|q|^{-1}$, by \textup{(M)} and polynomial growth in $m$ on compact sets.

To determine $B_0$, put $x=2\pi iz$. The expansion at $x=0$ is
\begin{equation}\label{eq:ope}
 H=\sum_{k\in\Z} Z_V(v[k]w,\tau)x^{-k-1}.
\end{equation}
At this stage the equality holds coefficientwise in $q$. Indeed, at each weight the trace is a finite sum of matrix coefficients. Commutativity continues the product to the order with $v$ on the left, and associativity at $y=1$ gives $Y(Y(y^{L(0)}v,y-1)w,1)$, whose trace is \eqref{eq:ope}. These are the genus-zero rationality and associativity identities for a VOA \cite[Chapter 3]{LL}. Taking the constant term in $x$ expresses $B_0$ as $Z_V(v[-1]w,\tau)$ minus the constant terms of the two sums in \eqref{eq:hseries}, with the middle sum continued as above. Hence $q^{c/24}B_0$ converges for $|q|<1$. Normal convergence near $y=1$ after the polar part is removed justifies the same coefficient comparison for every $k$. On the initial annulus, absolute convergence in \eqref{eq:H} follows by expanding \eqref{eq:hseries} there, using the absolute convergence of the finitely many one-point series on smaller $q$-disks.

For $1<|y|<|q|^{-1}$ the continued series in \eqref{eq:hseries} equals the original series with $y$ replaced by $qy$. This proves ellipticity and gives the stated continuation. We now use linearity to take inputs of bracket weights $p,s$. Each nonzero $v[k]w$ has bracket weight $p+s-k-1$. Comparing the Laurent coefficients in \eqref{eq:ope} under \textup{(M)} and translation proves \eqref{eq:twotrans} near zero, hence everywhere.

The term of weight zero in the trace continues to the vacuum coefficient of the iterate at $y=1$. For $v\in V_r$ and arbitrary $w$, \eqref{eq:adjoint} and creation give
\begin{equation}\label{eq:oneadjoint}
 \begin{aligned}
 {}[q^0]\big(q^{c/24} H(v,w;z,\tau)\big)
    &= y^r(\vac,Y(v,y-1)w)\\
    &=\left(\frac{-y}{(y-1)^2}\right)^r
      \big(e^{L(-1)/(y-1)}e^{(y-1)L(1)}v,w\big).
 \end{aligned}
\end{equation}
The pairing uses only finitely many translates. By \eqref{eq:hseries} we may evaluate at $y=-1$ after removing the shift, also at $q=0$. Summing over $r$ gives
\[
 \big(e^{-L(-1)/2}e^{-2L(1)}4^{-L(0)}v,w\big)
 =\big(4^{-L(0)}e^{-L(1)/2}v,e^{-L(1)/2}w\big)
 =(Jv,Jw),
\]
where $[L(0),L(1)]=-L(1)$. This proves \eqref{eq:horiz}. The vacuum computation itself uses only the VOA identities and the invariant form.
\end{proof}

\subsection{The dual of the \texorpdfstring{$C_2$}{C2}-algebra}

Let $U=C_2(V)^\perp$ in $V$ for the normalized invariant form, so $U_n$ is dual to $(R_V)_n$ in each weight. The following formula is the untwisted adjoint case of the argument of \cite[(2.7)--(2.8)]{Shen}.
\begin{lemma}\label[lemma]{lem:ann}
For a VOA $V$ of CFT type with a nondegenerate invariant form,
\begin{equation}\label{eq:ann}
 U=\{x\in V\mid a_m x=0\text{ for }a\in V_d,\ m\ge2d,\ d\ge0\}.
\end{equation}
In particular $L(1)U=0$, $L(m)U=0$ for $m\ge3$, and $L(2)U\subset U$.
\end{lemma}

\begin{proof}
By translation $C_2(V)$ is spanned by $a_{-s}b$ for $s\ge2$. By \eqref{eq:adjoint} the adjoint of $a_{-s}$ is
\[
 (-1)^d\sum_{i=0}^d \frac1{i!}(L(1)^ia)_{2d+s-2-i}.
\]
For $i>0$ the index is at least $2(d-i)$ and the state has lower weight. Induction on $d$ gives \eqref{eq:ann} in both directions. Translation gives $L(-1)V\subset C_2(V)$, and \eqref{eq:ann} with $a=\omega$ gives the assertion for $m\ge3$. Finally $L(-2)=\omega_{-1}$ preserves $C_2(V)$, since the latter is stable under $(-1)$-products by the commutator formula. Take adjoints to obtain the assertion for $L(2)$.
\end{proof}


\begin{proposition}\label[proposition]{prop:U}
Let $V$ be a VOA of CFT type satisfying \textup{(M)} and admitting a nondegenerate invariant form. Then $U_n=C_2(V)^\perp\cap V_n=0$ for $n>c/4$. In particular $V$ is $C_2$-cofinite.
\end{proposition}

\begin{proof}
Take $0\ne x\in U_n$. We will construct a modular form $f$ of weight $k=2n+c/2$ on $\Gamma_0(2)$ with
\[
 [q^0]f\ne0,\qquad f|_k\sh=O(t^n),\qquad t=q^{1/2}.
\]
Indeed the three right cosets give the nonzero full modular form $f(f|_k\sh)(f|_k\sh\tht)$ of weight $3k$. Its order in $q$ is at least $n$ since translation replaces $t$ by $-t$. Valence then gives $n\le k/4=n/2+c/8$, as required.

First, for $a\in V_i$ and $u\in U_m$, skew symmetry and \eqref{eq:ann} give
\[
 Y(u,z)a=e^{zL(-1)}Y(a,-z)u\in z^{-2i}V[[z]] .
\]
A term of weight $j$ has power $j-i-m$. Thus
\begin{equation}\label{eq:triangular}
 \proj_j Y(u,z)V_i=0\qquad(i+j<m).
\end{equation}
In \eqref{eq:H} with $z=\tau/2$, the monomial $q^i y^{j-i}$ becomes $t^{i+j}$. An insertion of $x$ therefore gives the required order. We must keep that order when passing to bracket weights.

Put
\[
 s=\max\{j\mid L(2)^j x\ne0\},\qquad x_j=L(2)^j x,\qquad h=n-2s.
\]
Choose $w\in V_h$ with $(x_s,w)\ne0$. By \eqref{eq:bracketweight} it has a unique lift $\widehat w\in V_{[h]}$ with top component $w$, since $L[0]-h$ is triangular and invertible in weights below $h$. By \cref{lem:ann} each $x_j$ belongs to $U_{n-2j}$ and is killed by $L(1)$. Hence $Jx_j=2^{2j-n}x_j$, whereas $J\widehat w$ has top component $2^{-h}w$. The horizontal test \eqref{eq:horiz} therefore reads
\[
 (Jx_j,J\widehat w)=
 \begin{cases}
  0 & j<s,\\
  4^{-h}(x_s,w) & j=s .
 \end{cases}
\]
For $s=0$ the pair $x,\widehat w$ already gives a nonzero horizontal coefficient and $x$ has bracket weight $n$. In general the coefficient of $x_s$ must have a nonzero constant at infinity, and the coefficient of $x_j$ must make up the loss of $2j$ powers of $t$ in \eqref{eq:triangular} at the other cusp.

On $U$, \eqref{eq:bracketweight} reduces to $L[0]=L(0)-L(2)/6$. Consequently
\[
 L[0]e^{-L(2)/12}u=e^{-L(2)/12}L(0)u\qquad(u\in U)
\]
by $[L(0),L(2)]=-2L(2)$. With $E_j$ the normalized Eisenstein series, the transformation law of $E_2$ gives
\begin{equation}\label{eq:leveltwoA}
 A_2=2E_2(2\tau)-E_2(\tau)\in M_2(\Gamma_0(2)),\qquad
 A_2|_2\sh=\tfrac12 E_2(\tau/2)-E_2(\tau).
\end{equation}
Take a form $B_4$ of weight four on the same group, to be chosen below, and put
\[
 X(\tau)=\sum_{j=0}^s\frac{A_2^{s-j}B_4^j}{j!}\,e^{-L(2)/12}x_j.
\]

Each state in this sum has bracket weight $n-2j$ and scalar coefficient of modular weight $2s+2j$. Hence
\[
 f(\tau)=\eta(\tau)^c H(X(\tau),\widehat w;1/2,\tau)
\]
transforms on $\Gamma_0(2)$ with weight $n+2s+h+c/2=k$ by \eqref{eq:twotrans}. Indeed this group fixes $1/2$ modulo periods and $\eta^c$ cancels the multiplier. The transform $f|_k\sh$ uses the point $\tau/2$ and replaces $A_2,B_4$ in $X$ by $A_2|_2\sh,B_4|_4\sh$. For the two cusp expansions we collect terms by ordinary weight, using the binomial identity
\begin{equation}\label{eq:modify}
 X(\tau)=\sum_{j=0}^s\frac{A_2^{s-j}(B_4-A_2/12)^j}{j!}L(2)^j x .
\end{equation}

Write $A_2'=A_2|_2\sh=-1/2+O(t)$. After inversion we apply the same binomial identity to the transformed $A_2$ and $B_4$ separately, since $B_4-A_2/12$ mixes weights. We need $B_4|_4\sh-A_2'/12=O(t^2)$. Completing the square at $A_2'=-1/2$ gives the choice
\[
 B_4=-\frac{4A_2^2+E_4}{48},\qquad
 B_4|_4\sh-\tfrac1{12}A_2'
 =-\frac{(2A_2'+1)^2+E_4-1}{48}=O(t^2).
\]
At $\tau/2$ the coefficient of $x_j$ in the transformed insertion is therefore $O(t^{2j})$. After cancelling the character shift a trace through weights $a,b$ contributes at $t^{a+b}$, and $a+b\ge n-2j$ by \eqref{eq:triangular}. Thus $f|_k\sh=O(t^n)$. At infinity $A_2=1+O(q)$ and $B_4-A_2/12=-3/16+O(q)$. The horizontal test gives
\[
 f(\tau)=\frac{(-3/16)^s}{s!\,4^h}(x_s,w)+O(q).
\]
This verifies holomorphy at both cusps and the two required conditions.
\end{proof}

\begin{proof}[\hypertarget{proof-c2}{Proof} of \cref{thm:c2}]
The duality of $U_n$ and $(R_V)_n$ gives \eqref{eq:topbound}. Writing $b=c/4$, we have
\[
 \dim R_V\le \dim V_{\le b}
       \le \inf_{t>0} e^{bt} F_V(t)\le e^{\pi c/\sqrt6}
\]
by \eqref{eq:thermal}.

To subtract the translates in $C_2(V)$, write $T=L(-1)$ and $E=L(1)$. We record the calculation since we will use it also on modules. Given a nonzero vector $v$ of weight $h$, let $j$ be largest with $E^jv\ne0$. Commuting $T$ to the left using $[E,T]=2L(0)$ gives
\begin{equation}\label{eq:lastlowering}
 E^j(ET)v=T E^{j+1}v+(j+1)(2h-j)E^jv=(j+1)(2h-j)E^jv .
\end{equation}
On $V_h$ with $h>0$ we have $j\le h$, so $ET$ is injective and hence invertible. In particular $T$ is injective there, and $TV\subset C_2(V)$. Subtracting the dimensions of $L(-1)V_{h}$ for $1\le h<b$ gives the additional estimate $\dim R_V\le 1+\dim V_b$ for $c>0$.

The classes of $V_{\le b}$ span $R_V$. Homogeneous lifts of algebra generators of $R_V$ strongly generate $V$ \cite[Theorem 4.11]{LiFil}. Indeed a state of weight greater than $b$ is a sum of $a_{-2}u$ with $a,u$ of smaller weights. Induction gives spanning by iterated negative products, and the cited theorem allows one to take strings of individual generators.

Finally in the holomorphic lattice VOA $V_{E_8}$ the weight-two part of $C_2$ is $L(-1)V_1$. Since $\dim V_2=4124$ and $\dim V_1=248$, we have $\dim(R_V)_2=4124-248=3876$ at $c/4=2$. Thus $\dim R_V=1+248+3876=4125=1+\dim V_2$, as also calculated in \cite[Section IV.3]{GG}. \hypertarget{proof-c2tensor}{For any two VOAs} $V,W$,
\[
 C_2(V\otimes W)=C_2(V)\otimes W+V\otimes C_2(W).
\]
Indeed in a $(-2)$-product the two mode indices sum to $-3$, and the reverse inclusion follows by using a vacuum in one factor. Thus tensor powers give equality in the top-weight bound at every positive multiple of eight.
\end{proof}


\subsection{Rationality from scalar modularity}\label{sec:rat}

\begin{proof}[Completion of the proof of \cref{thm:converse}]
We have proved self-contragredience and, by \cref{prop:U}, $C_2$-cofiniteness. To apply \cite[Main Theorem 6.22]{WY}, we compare the two conventions for inversion. The comparison will also apply to cosets.

For an ordinary module $W$ write $Z_W(v,\tau)=\tr_W o(v)q^{L(0)-c/24}$ and put $F_W(a,\tau)=Z_W(\mathcal U(1)a,\tau)$ with $\mathcal U$ as in \cref{sec:torusmodules}. The operator $\mathcal U(1)$ takes ordinary weight $k$ onto bracket weight $k$. Indeed
\[
 \mathcal U(1)Y(\omega,x)\mathcal U(1)^{-1}
        =Y[\mathcal U(1)\omega,2\pi i x]
\]
by \cite[(1.5)]{HTor}. Here $\mathcal U(1)\omega$ is $(2\pi i)^2\omega$ plus a multiple of $\vac$, since $L(1)\omega=0$. The vacuum contributes nothing to $x^{-2}$, so comparison gives $\mathcal U(1)L(0)=L[0]\mathcal U(1)$. Thus for $a\in V_k$ and $v=\mathcal U(1)a$ the conventions of \cite[Definitions 2.27 and 2.28]{WY} give
\begin{equation}\label{eq:geomslash}
 (S F_W)(a,\tau)=(-\tau)^{-k} Z_W(v,-1/\tau)
                  =(Z_W(v)|_k\sh^{-1})(\tau).
\end{equation}

By \textup{(M)} and the vanishing of the odd traces, $S F_V=F_V$ for all insertions. The cited theorem of Wang and Yang gives rationality, so $V$ is strongly rational. In our coordinates \textup{(M)} says the vacuum row of $S$ is $(1,0,\ldots,0)$, since the full simple traces are independent \cite[Theorem 8.7]{DLM}. Every entry in that row is nonzero by \cite[Theorems 3.4, 3.9 and 3.10]{DLN}. The row therefore has length one.
\end{proof}


\subsection{How many irreducible weak modules are there?}\label{sec:weak}

We give a second characterization of the VOAs of \cref{thm:finite}, this time using only modules. First consider the number of irreducible weak modules, without any rationality assumption. We allow a finite-order twist since the argument is the same once an ordinary module is available. We use the convention that the modes of an eigenvector of eigenvalue $e^{-2\pi i\alpha}$ have indices in $\alpha+\Z$. Thus in applying \cite{Shen,HS}, which use the opposite sign in the exponent, we replace the twisting automorphism there by its inverse.

\begin{theorem}\label{thm:dichotomy}
Let $V$ be a VOA. Take $g=1$, or suppose that $V$ is simple and $g$ is a finite-order automorphism for which there exists an irreducible ordinary $g$-twisted module.
\begin{enumerate}
\item If $V$ is $C_2$-cofinite, there are only finitely many irreducible weak $g$-twisted modules up to isomorphism, and all are ordinary.
\item Otherwise, for all but countably many $\lambda\in\C$ there is an irreducible weak $g$-twisted module generated by an $L(0)$-eigenvector of eigenvalue $\lambda$. As $\lambda$ varies, these modules give exactly $|\C|$ isomorphism classes, even if we count only those on which $L(0)$ is diagonalizable.
\end{enumerate}
\end{theorem}

\begin{proof}
In the cofinite case ordinariness follows from \cite[Theorem 1.2]{Shen} applied to the quotient by the annihilator, which is again $C_2$-cofinite. See also \cite[Corollary 5.7]{ABD} in the untwisted case of CFT type. Finiteness follows from \cite[Theorem 3.4 and Proposition 3.6]{DLM}.

Suppose $V$ is not $C_2$-cofinite. We first find a vector $w$ in a weak $g$-twisted module for which
\[
                         p(L(0))w\ne0\qquad(0\ne p\in\C[t]).
\]
Use $M=V$ if $g=1$. In the twisted case take $M$ to be the contragredient of the assumed irreducible ordinary module. It is irreducible ordinary for $g^{-1}$ by contragredient duality, so $M$ is not $C_2$-cofinite by \cite[Corollary 1.3]{Shen}. In either case $C_2^{g^{-1}}(M)$ is the span of $a_j u$ with $a\in V$, $u\in M$ and allowed indices $j<-1$. Its quotient has infinitely many nonzero weight spaces. Choose an algebraic linear functional $w$ on this quotient which is nonzero in infinitely many weights.

As in the proof of \cite[Theorem 2.7]{Miy}, this functional belongs to the weak module of lower-truncated functionals on $M$. For both twists this follows from \cite[Lemma 3.1]{HS}. Indeed the transpose formula for the mode of index $p$ of a state of weight $d$ involves only modes of $M$ with indices $2d-j-p-2$, $j\ge0$, all below $-1$ for $p$ sufficiently large. Since $L(0)$ acts by transposition, the infinite support gives the required property.

We now apply the construction in the proof of \cite[Lemma 6.6]{Shen}, retaining the exceptional set of eigenvalues. Compare also the argument in \cite[Corollary 15.5]{DJJR}. For each degree $d\in(\ord g)^{-1}\Z$ let $P_d$ be the span of all words of modes of total degree $d$ applied to $w$, including $w$ at degree zero. Form the \emph{external} direct sum $P=\bigoplus_d P_d$ with modes shifting the degree as prescribed. It is a weak module by homogeneity of the identities in modes. It is generated by the copy of $w$ in degree zero and has countable dimension. The operator $D=L(0)-d$ on $P_d$ commutes with the modes.

For each $\lambda$ with $P=(D-\lambda)P$, choose $w_\lambda\in P$ with $(D-\lambda)w_\lambda=w$. All these vectors are linearly independent. In fact a finite dependence $\sum_i a_i w_{\lambda_i}=0$ with distinct parameters, multiplied by $\prod_i(D-\lambda_i)$, gives
\[
             \sum_i a_i\prod_{j\ne i}(D-\lambda_j)w=0 .
\]
Since $D=L(0)$ in degree zero, the polynomial vanishes identically. Evaluating at each $\lambda_i$ proves independence. Thus only countably many parameters are excluded. For every other parameter take an irreducible quotient of the nonzero cyclic module $P/(D-\lambda)P$. Such a quotient exists by maximality, since all proper submodules omit the generator. The surviving generator is an eigenvector of weight $\lambda$, so words on it are eigenvectors as well.

Each such module has weights in one translate of $(\ord g)^{-1}\Z$. Each class therefore accounts for only countably many values of $\lambda$, so the construction gives at least $|\C|$ distinct classes. There are at most $|\C|$ since any irreducible weak module is cyclic and its action in a countable basis is specified by countably many complex coefficients.
\end{proof}

In particular $C_2$-cofiniteness is equivalent to having at most countably many isomorphism classes of irreducible weak modules, even if we count only those with diagonalizable $L(0)$. The grading here need not have a lower bound or finite multiplicities. The implication to cofiniteness in \cite[Theorem 2.7]{Miy} assumes the generalized eigenspace decomposition for \emph{all} weak modules of a nonnegatively graded VOA.

\subsection{Extensions of the adjoint module}\label{sec:vacext}

We next need to exclude self-extensions of the adjoint module. We compute the extensions with arbitrary coefficients, since the formula will be useful for embeddings as well. Let $M$ be a weak $V$-module, put $T_M=L_M(-1)$, and use the opposite field
\[
 Y^{\rm op}(u,z)a=e^{zT_M}Y_M(a,-z)u
          =\sum_{j\in\Z}(u^{\rm op}_j a)z^{-j-1}
     \qquad(u\in M,\ a\in V).
\]
Write $K(M)=\{u\in M\mid u^{\rm op}_0 V=0\}$. For a module $E$ we have
\begin{equation}\label{eq:vactrans}
                \ker T_E=\{f(\vac)\mid f\in\operatorname{Hom}_V(V,E)\}.
\end{equation}
Indeed if $T_E b=0$, descending from high modes by $[a_{j+1},T_E]=(j+1)a_j$ gives $a_j b=0$ for $j\ge0$. The iterate formula then gives $(a_i v)_{-1}b=a_i v_{-1}b$, so $v\mapsto v_{-1}b$ is a homomorphism. In particular $L_E(0)$ kills $\ker T_E$.

\begin{proposition}\label[proposition]{prop:vacext}
For every VOA $V$ and every weak module $M$ there is a natural isomorphism
\begin{equation}\label{eq:vacext}
 \operatorname{Ext}^1_{\rm weak}(V,M)
       \ \simeq\ K(M)/(T_M M+\ker T_M).
\end{equation}
If $M$ is ordinary, the right side is $(K(M)\cap M_1)/T_M M_0$, where the indices denote conformal weights.
\end{proposition}

\begin{proof}
The denominator is contained in $K(M)$ by translation and \eqref{eq:vactrans}. Given an extension $0\to M\to E\to V\to0$, lift $\vac$ to $b\in E$. Send the extension to the class of $u=T_E b\in M$. It lies in $K(M)$ because
\[
              Y^{\rm op}(T_E b,z)a=\partial_z(e^{zT_E}Y_E(a,-z)b).
\]
The class is independent of the lift and is natural in $M$. Taking the pair of lifts in a pullback and adding their images in the kernel shows additivity for the Baer sum. Also
\[
              (L_M(0)-1)u=T_M L_E(0)b\in T_M M .
\]
Thus if $u\in T_M M+\ker T_M$, its class modulo $T_M M$ is killed by both $L_M(0)$ and $L_M(0)-1$, so $u\in T_M M$. After changing the lift we have $T_E b=0$, giving a splitting by \eqref{eq:vactrans}. This proves injectivity.

For surjectivity fix $u\in K(M)$. Form the split square-zero vertex algebra $B=V\oplus M$ with the products on $V\times M$ and $M\times V$ given by $Y_M$ and $Y^{\rm op}$. This is the formula of \cite[(3.2)]{HuangCoh} with $\Psi=0$. It works for weak modules as well. Indeed creation and translation hold directly, and the Jacobi identity with one module input is the module Jacobi identity, also in the other orders by skew symmetry. Equivalently, for locality of $Y_B(a,x)$ with $Y_B(u,z)$ on $V$, conjugate by $e^{-zT_M}$ and apply weak associativity at $x-z,-z$ with clearing power $(x-z)^l$ for $a_j u=0$ when $j\ge l$. Two module inputs give zero.

We have $u_0=0$ on $B$. Use Li's pseudo-endomorphism construction \cite[Propositions 3.11 and 3.15]{LiPseudo} with
\[
 D(z)=\sum_{j\ge1}\frac{(-1)^{j-1}}{j}z^{-j}u_j,\qquad
 \Delta(z)=1+D(z).
\]
The commutator formula gives $[D(z),Y_B(a,x)]=Y_B(D(z+x)a,x)$, by expanding the derivatives of $\log z$ and using $u_0=0$. Each $D(z)a$ is a polynomial in $z^{-1}$ with coefficients in $M$. Since $M$ is square-zero,
\[
 \Delta(z)Y_B(a,x)b
     =Y_B(\Delta(z+x)a,x)\Delta(z)b,\qquad \Delta(z)\vac=\vac .
\]
Consequently $Y'(a,z)=Y_B(\Delta(z)a,z)$ for $a\in V$ gives a weak $V$-module on $B$, inducing the usual actions on $M$ and $B/M$. To compute the translation of the lift $\vac$, let
\[
        v=\Res_z Y'(\omega,z)\vac
                 =\Res_z e^{zT_M}D(z)\omega .
\]
The choice of $D$ amounts to integrating the polar part of $-Y_B(u,-z)$, which has zero residue. Thus integration by parts and skew symmetry give
\begin{equation}\label{eq:vacparts}
 T_M v=-\Res_z e^{zT_M}D'(z)\omega
       =\Res_z e^{zT_M}Y_B(u,-z)\omega
       =\Res_z Y_M(\omega,z)u=T_M u .
\end{equation}
So $v-u\in\ker T_M$, proving surjectivity. The calculation with $L_M(0)-1$ in the injectivity argument now shows that $L_M(0)$ acts as one on the entire quotient. For ordinary $M$ take its weight-one part, using $\ker T_M\subseteq M_0$.
\end{proof}

\emph{\hypertarget{proof-shiftker}{Changing the translation.}}
We will use the following identity in \ref{sec:nodevanishing} and~\ref{sec:coeff}. Let $V$ be regular of CFT type and $M$ any weak module. If $T_*=T_M+N$ with $N$ a $V$-module endomorphism, then
\[
 \left\{u\in M\ \middle|\ \Res_z e^{zT_*}Y_M(a,-z)u=0
                 \text{ for all }a\in V\right\}=T_*M+\ker T_M .
\]
The inclusion from right to left follows by differentiation and \eqref{eq:vactrans}. Conversely, take the highest conformal weight component $u_k$ of a nonzero vector on the left. In $e^{zT_*}=e^{zT_M}e^{zN}$ each use of $N$ in place of $T_M$ lowers the weight shift by one. Thus the term of shift $k-1$ in the residue is exactly $(u_k)^{\rm op}_0 a$ with the original translation. It vanishes for all homogeneous $a$. Regularity makes \eqref{eq:vacext} zero, so $u_k=T_M v+u'$ with $v$ of weight $k-1$ and $u'\in\ker T_M$. Subtract $T_*v+u'$ and repeat. This terminates since the weights are bounded below and lie in finitely many translates of $\Z$.

\begin{lemma}\label[lemma]{lem:injectzero}
Let $V$ be a $C_2$-cofinite VOA of CFT type with a nondegenerate invariant form. The map $V_1\to\End V$, $u\mapsto u_0$, is injective.
\end{lemma}

\begin{proof}
For strongly rational $V$ this is the injectivity assertion in \cite[Theorem 1.1]{Han}. Suppose $u_0=0$. Then $[u_1,Y(a,z)]=Y(u_1a,z)$, so $u_1$ preserves $C_2(V)$. For $b\in V_1$ the operator $b_{-1}$ induces multiplication by the class of $b$ on $R_V$. Since $L(1)V_1=0$, \eqref{eq:contract} gives
\[
                 [u_1,b_{-1}]=(u_1b)_{-1}=-(u,b)\id .
\]
Take the trace on the nonzero finite-dimensional space $R_V$. A commutator has trace zero, so $(u,b)=0$ for all $b\in V_1$. Hence $u=0$.
\end{proof}

\begin{theorem}\label{thm:only}
For a VOA $V$ of CFT type the following conditions are equivalent.
\begin{enumerate}
\item $V$ is strongly rational and holomorphic.
\item $V$ is the only irreducible weak $V$-module up to isomorphism.
\item $V$ is $C_2$-cofinite and is the only irreducible ordinary $V$-module up to isomorphism.
\item $V$ is simple and satisfies \textup{(M)}.
\end{enumerate}
\end{theorem}

\begin{proof}
The equivalence of (1) and (4) is \cref{thm:converse}. Regularity \cite[Theorem 4.5]{ABD} gives (1) $\Rightarrow$ (2), and \cref{thm:dichotomy} gives (2) $\Rightarrow$ (3). Under (3), $V$ is simple and its contragredient is irreducible ordinary, hence isomorphic to $V$. It has a nondegenerate invariant form. By \cref{prop:vacext,lem:injectzero} every weak self-extension of $V$ splits. Indeed $TV_0=0$ and $K(V)\cap V_1=0$. By \cref{thm:twbottom} with $g=1$, each cyclic weak module has finite length. Its simple factors are ordinary by \cref{thm:dichotomy}, hence all isomorphic to $V$. Induction on length gives complete reducibility. Since every weak module is the sum of its cyclic submodules, this proves (1).
\end{proof}

There is also a way to obtain (4) $\Rightarrow$ (3) directly from McRae's results. After \cref{prop:U} we have a strongly finite VOA with $SF_V=F_V$ by \eqref{eq:geomslash}. All grading-restricted generalized modules are rigid by \cite[Corollary 5.10]{McR}. For each simple $W$, apply \cite[Theorem 5.2, (5.5)]{McR} to this one-term expansion. The open Hopf link $h_{W,V}$ acts on $V$ by a scalar, so $S F_W$ is a multiple of $F_V$. Inverting and using \cite[Theorem 8.7]{DLM} gives $W\simeq V$. Thus the proof via (3) also gives \cref{thm:converse} independently of \cite{WY}.

The argument for (3) $\Rightarrow$ (1) applies at all central charges and allows arbitrary $V_1$. At $c=24$ with $V_1=0$, Dong, Jiang, Jing and Ren give a regularity argument in \cite[Corollary 15.5]{DJJR} and also deduce CFT type there. Our statement assumes CFT type throughout. Thus for VOAs of CFT type satisfying (2), the holomorphic conclusions of \cref{prop:poschars,thm:c2,thm:finite} hold without separate cofiniteness or semisimplicity hypotheses.

\begin{corollary}\label[corollary]{cor:onekernel}
Let $V$ be simple, self-contragredient, $C_2$-cofinite and of CFT type. Then $V$ is rational if and only if
\begin{equation}\label{eq:onekernel}
       \{u\in M_1\mid u^{\rm op}_0 V=0\}=T_M M_0
\end{equation}
for each irreducible ordinary module $M\not\simeq V$. In particular, $V$ is rational if no such module contains a vector of weight one.
\end{corollary}

\begin{proof}
Necessity follows from regularity and \cref{prop:vacext}. Conversely \eqref{eq:onekernel} holds also for $M=V$ by \cref{lem:injectzero}. In the finite abelian category of grading-restricted generalized modules, \cref{prop:vacext} gives $\operatorname{Ext}^1(V,M)=0$ for all simples $M$. Induction on length shows that $V$ is projective.

By \cite[Theorem 4.5]{McRP} this category is rigid. Tensoring is exact by adjunction, so for each $X$ the functor
\[
              \operatorname{Hom}(X,-)\simeq
              \operatorname{Hom}(V,-\boxtimes X^*)
\]
is exact. Thus every object is projective. Semisimplicity extends to weak modules by taking cyclic submodules as above.
\end{proof}

Here rigidity can also be deduced from projectivity of $V$ using Etingof and Penneys \cite[Theorem 1.1]{EP}. It suffices to treat indecomposable $X\ne0$, since each object has finite length and finite direct sums of rigid objects are rigid. The nonzero evaluation $X'\boxtimes X\to V$ splits by projectivity \cite[Sections 2.3 and 3]{McR}. For fixed $X$, let $b$ bound the lengths of $X\boxtimes S$ for simple $S$. By right exactness, $X^{\boxtimes n}$ has length at most $b^n$ and hence endomorphism algebra of dimension at most $b^{2n}$, by induction on length in each variable. This is less than $n!$ for large $n$, giving the second hypothesis of the cited theorem.

For this test it suffices to use any set of vertex algebra generators in place of $V$ in \eqref{eq:onekernel}. Indeed $u^{\rm op}_0$ is a derivation into $M$ by the commutator formula in the split extension. A finite set exists by $C_2$-cofiniteness. Thus the test uses only finitely many linear maps once the simple modules are available.


\section{Generators in low weights}\label{sec:gen}

For strongly rational holomorphic VOAs the top weight of $R_V$ is at most $c/4$. For $c>0$ its algebra generators can be taken in strictly smaller weights. We obtain a bound for strong generation, retaining explicit expressions for the primary pairings for use in \cref{sec:moduli}. We then prove a sharp bound for generation as a vertex algebra by using the full two-point function in \cref{thm:ordinarygen}.

\begin{theorem}\label{thm:gen}
Let $V$ be a strongly rational holomorphic VOA of positive central charge $c$. Set
\begin{equation}\label{eq:gen}
 g=\begin{cases}
       c/8 & c=8,16,24,\\
       c/4-3 & c\ge32 .
    \end{cases}
\end{equation}
Then $V_{\le g}$ strongly generates $V$. If $c\ge32$ and $V_1=0$, one can replace $g$ by $c/4-4$.
\end{theorem}

Here strong generation means spanning by strings of negative modes of the generators applied to $\vac$. Generation as a vertex algebra allows modes of arbitrary index. In particular $V_2$ can generate without strongly generating, as in \cref{cor:two}.

\subsection{The form on primary vectors}

We record the Virasoro decomposition in a form that will also give projections independent of the VOA. For a partition $\alpha=(a_1,\ldots,a_s)$ with $a_1\ge\cdots\ge a_s\ge1$, put $D_\alpha=L(-a_1)\cdots L(-a_s)$ and $|\alpha|=\sum a_i$. Write $\mathcal I_h(m)$ for the partitions of $m$, omitting parts equal to one when $h=0$. The empty partition gives the identity.

\begin{lemma}\label[lemma]{lem:vir}
Let $V$ be a VOA of CFT type with a nondegenerate invariant form and integral central charge $c\ge2$. The form on each $P_k$ is nondegenerate and
\begin{equation}\label{eq:virsum}
 V_k=\bigoplus_{0\le h\le k}\ \bigoplus_{\alpha\in\mathcal I_h(k-h)} D_\alpha P_h.
\end{equation}
Summands with different $h$ are mutually orthogonal. The orthogonal projection $\Pi_k:V_k\to P_k$ is a linear combination of products of Virasoro operators depending only on $c,k$. In particular the dimensions of the $P_k$ are determined by the character.
\end{lemma}

\begin{proof}
For $u,v\in P_h$ the relations give
\[
 (D_\alpha u,D_\beta v)=G_{h,m}(\alpha,\beta)(u,v),
 \qquad \alpha,\beta\in\mathcal I_h(m),
\]
with a matrix determined by $c,h,m$. We recall a direct verification of its invertibility in the range used here. In the rank-$c$ Heisenberg Fock space take a real momentum $\mu$ with $\mu\cdot\mu=2h$. Write $x_j$ for the $c$ creation variables of frequency $j>0$. Positive modes act by $j\partial_{x_j}$ and the usual free boson Virasoro operators are
\[
 L(-a)=\mu\cdot x_a+\frac12\sum_{j=1}^{a-1}x_j\cdot x_{a-j}
             +\sum_{j>0} j x_{a+j}\cdot\partial_{x_j}\qquad(a\ge1).
\]
The constant vector has highest weight $h$, and $L(a)$ is adjoint to $L(-a)$ for the positive definite real oscillator form (see \cite[Chapter 6]{LL} for the Heisenberg construction).
The leading terms by total polynomial degree of $D_\alpha 1$ are the corresponding monomials in
\[
 \mu\cdot x_1\quad(h>0),\qquad
 Q_a=\tfrac12\sum_{j=1}^{a-1}x_j\cdot x_{a-j}\quad(a\ge2).
\]
Here $L(-1)$ acts first whenever it occurs. These polynomials are algebraically independent. For $h>0$, the gradients of $\mu\cdot x_1$ and $Q_2$ are independent at $x_1$ not parallel to $\mu$. For $h=0$ choose $x_1\ne0$. For $a\ge3$ the new variable $x_{a-1}$ enters $Q_a$ with nonzero gradient $x_1$ and occurs in none of the earlier polynomials. Thus the leading monomials of a given degree are linearly independent, and descending in degree proves independence of the $D_\alpha 1$. Their real Gram matrix is $G_{h,m}$, proving invertibility.

Now proceed by induction on $k$ starting with $P_0=V_0$. For different $h$ the indicated descendants are orthogonal, by moving positive modes to the right and using primarity. The summands with $h<k$ are independent and have nondegenerate sum by the matrices just considered and induction. They span $\sum_{a=1}^k L(-a)V_{k-a}$ by the Virasoro relations and $L(-1)\vac=0$. The orthogonal complement is exactly $P_k$. Its projection is
\begin{equation}\label{eq:projection}
 \Pi_k=1-\sum_{h<k}\ \sum_{\alpha,\beta\in\mathcal I_h(k-h)}
 (G_{h,k-h}^{-1})_{\alpha\beta}D_\alpha \Pi_h D_\beta^* .
\end{equation}
Indeed, pairing the sum with any $D_\gamma v$ for $v\in P_h$ cancels the Gram matrix of that block. This also gives the required recursion starting with $\Pi_0=1$.
\end{proof}

\subsection{Recovering the primary pairing}

The bound in \cref{prop:U} used only the order at a cusp. We now keep the individual coefficients. This gives a universal formula for the form on $P_n$ in terms of \eqref{eq:Aij} and makes it possible to remove the terms involving the vacuum.

\begin{proposition}\label[proposition]{prop:metric}
Fix $c\in 8\Z_{\ge0}$ and an integer $n\ge1$. There are rational constants $\lambda^{c,n}_{ij}$, computable from $c,n$ and depending on $i,j$ only through $i+j$, such that
\begin{equation}\label{eq:metric}
 (v,w)=\sum_{\substack{i,j\ge0\\ i+j\le n/2+c/8}}
          \lambda^{c,n}_{ij} A_{ij}(v,w)
\end{equation}
for all $v,w\in P_n$ whenever $V$ is a VOA of CFT type of central charge $c$ satisfying \textup{(M)} and admitting a nondegenerate invariant form.
\end{proposition}

\begin{proof}
Let $k=2n+c/2$ and $D=\lfloor k/4\rfloor$. Multiply $H$ by $\eta^c$ to cancel its multiplier and specialize $z$ to
\[
 \tfrac12,\qquad \tfrac{\tau}{2},\qquad \tfrac{\tau+1}{2},
\]
respectively. The three functions are permuted transitively by the weight-$k$ slash action of $\SL$, by \eqref{eq:twotrans} and ellipticity. The first, denoted by $f$, is invariant under $\Gamma_0(2)$, the stabilizer of the horizontal half-period. The other two are $f|_k\sh$ and $f|_k\sh\tht$, where $\sh\tau=-1/\tau$ and $\tht\tau=\tau+1$. Their expansions are
\[
 \prod_{l\ge1}(1-q^l)^c
       \sum_{i,j\ge0}(\pm1)^{j-i} A_{ij}(v,w)q^{(i+j)/2}
\]
by \eqref{eq:H}. All three are holomorphic at infinity, so $f\in M_k(\Gamma_0(2))$. Its constant term is $4^{-n}(v,w)$ by \eqref{eq:horiz}.

We use a basis triangular at the second cusp. By \eqref{eq:cusporders} for the line spanned by any nonzero form in $M_k(\Gamma_0(2))$, the sum of the three orders is at most $k/4$. In particular the first $D+1$ coefficients at infinity determine the form, so the dimension is at most $D+1$.

Using $A_2$ from \eqref{eq:leveltwoA} put
\[
 C_4=(4A_2^2-E_4)/3,\qquad
 W_{k,j}=A_2^{k/2-2j} C_4^j \quad(0\le j\le D).
\]
Then $A_2=1+24q+\cdots$, $C_4=1-16q+\cdots$, and $C_4|_4\sh=16t+O(t^2)$ for $t=q^{1/2}$. In particular
\begin{equation}\label{eq:cuspstairs}
 \begin{aligned}
 W_{k,j}|_k\sh&=(-1/2)^{k/2-2j}16^j t^j+O(t^{j+1}),\\
 W_{k,j}&=1+(12k-64j)q+O(q^2).
 \end{aligned}
\end{equation}
The distinct orders in $t$ prove that these $D+1$ forms are a basis. The first line recovers the coordinates of $f$ in this basis successively from $[t^j](f|_k\sh)$ for $0\le j\le D$. The second line gives the constant term of $f$ by adding the coordinates. All series used have rational coefficients. Multiplying the resulting constant by $4^n$ gives \eqref{eq:metric}, since $k/4=n/2+c/8$.
\end{proof}

\begin{example}\label[example]{ex:trace}
Take a strongly rational holomorphic VOA of charge $24$ with $V_1=0$, and let $v,w\in P_2$. For $n=2$ the calculation in \cref{prop:metric} gives $D=4$ and
\[
 \lambda_{ij}^{24,2}=
 \begin{cases}
 -15/256 & i+j=2,\\
 -1/512 & i+j=3,\\
 1/4096 & i+j=4.
 \end{cases}
\]
For example these numbers can be obtained by expanding the five basis elements $W_{16,j}$ after $\sh$ through $q^2$. The terms with $i+j<2$ vanish. By \eqref{eq:oneadjoint} and cyclicity, $A_{0j}=A_{j0}=\binom{j+1}{3}(v,w)$ for $j\ge2$. Thus
\[
 (v,w)=\left(-\frac{30}{256}-\frac{8}{512}+\frac{20}{4096}\right)(v,w)
               +\frac1{4096}\tr_{V_2}(w_1 v_1).
\]
Thus $\tr_{V_2}(w_1v_1)=4620(v,w)$. The inputs are primary, and the trace is over all of $V_2$. This recovers the corresponding term in Norton's trace formula for the moonshine module \cite[Corollary 4.1]{Matsuo}. See also \cite[(3.8)--(3.9)]{DMSmall}.
\end{example}

\subsection{Removing the vacuum terms}

For a finite-dimensional space with nondegenerate symmetric form we write its inverse form as a tensor $\sum e\otimes e^\vee$ using any basis and its dual. Denote the tensors for $V_k$ and $P_k$ by $\Omega_k$ and $\Omega_k^P$, respectively. A sum indexed by $\Omega_k$ runs over such pairs. In particular
\[
 x=\sum_{\Omega_k}(x,e)e^\vee \qquad(x\in V_k).
\]

For homogeneous $a\in V_i,t\in V_j$ put
\begin{equation}\label{eq:Bstate}
 B_n(a,t)=(-1)^i\,\proj_n Y(e^{-L(1)}a,-1)e^{L(1)}t \ \in V_n ,
\end{equation}
where $\proj_n$ takes weight $n$. The notation for substitution in this formula always means projection to the indicated weight, so it uses only finitely many modes. Skew symmetry and \eqref{eq:adjoint} give
\begin{align}
 (t,v_{n+i-j-1}a)
  &=(t,Y(v,1)a)=(e^{L(1)}t,Y(a,-1)v)\notag\\
  &=(B_n(a,t),v) \qquad(v\in V_n).\label{eq:transpose}
\end{align}
With the same convention, $Y(v,1)$ is used only between fixed weights.

For $v,w\in P_n$ the adjoint formula and cyclicity give $A_{ij}(v,w)=A_{ji}(v,w)$, and expanding the trace using \eqref{eq:transpose} gives
\begin{equation}\label{eq:tracerep}
 A_{ij}(v,w)=\sum_{\Omega_i,\Omega_j}
      (B_n(a,t^\vee),v)(B_n(t,a^\vee),w),
\end{equation}
where $a\otimes a^\vee$ and $t\otimes t^\vee$ run through $\Omega_i$ and $\Omega_j$. For $i,j>0$ and $i+j\le n$, the two $B_n$ in this formula involve only negative products of states of positive weights less than $n$, since $L(1)V_1=0$.

\begin{lemma}\label[lemma]{lem:lowmetric}
Let $V$ be strongly rational and holomorphic of positive charge $c$, and put $b=c/4$. For $n\ge 2$ with $n\ge b-1$, the form on $P_n$ is a linear combination of the $A_{ij}$ with $i,j\ge1$ and $i+j\le n$. The coefficients are rational and computable from $c,n$.
\end{lemma}

\begin{proof}
The vacuum computation of \cref{lem:twopoint} gives
\begin{equation}\label{eq:vaclegs}
 A_{0j}=0\quad(j<n),\qquad
 A_{0j}=(-1)^n\binom{j+n-1}{2n-1}(\ ,\ )\quad(j\ge n)
\end{equation}
on $P_n$. If $n>b$, this removes all vacuum terms in \eqref{eq:metric}. For $n=b,b-1$ we have $D=\lfloor n/2+c/8\rfloor=n$, so it suffices to show that
$2(-1)^n\lambda_{0n}^{c,n}\ne1$.

Only $W_{k,n}$ in \eqref{eq:cuspstairs} is needed for the contribution of $[t^n]$ to the horizontal constant. Here $k=2n+c/2$, and the Euler product has constant one. Hence
\[
 \lambda_{0n}^{c,n}=\frac{4^n}{(-1/2)^{k/2-2n}16^n}
 =\begin{cases}
   4^{-n} & n=b,\\
   -2\cdot 4^{-n} & n=b-1 .
 \end{cases}
\]
The required inequality holds for $n\ge2$. Dividing by $1-2(-1)^n\lambda_{0n}^{c,n}$ proves the lemma.
\end{proof}

\subsection{The coefficient of \texorpdfstring{$q$}{q} at the other cusp}

There is one more unknown in the next two cases. Suppose $k=4n+4$ or $4n+6$. If $F\in M_k(\Gamma_0(2))$ has constant $X$ and $F|_k\sh=Yt^n+O(t^{n+1})$, then only $W_{k,n}$ and $W_{k,n+1}$ occur. By \eqref{eq:cuspstairs} the first has coefficient $B=Y/((-1/2)^{k/2-2n}16^n)$ and the second has coefficient $X-B$. Thus
\begin{equation}\label{eq:twocoeff}
                   [q]F=(12k-64(n+1))X+64B .
\end{equation}
We will use this calculation modulo the trace terms already available from lower weights. It works in any finite-dimensional coefficient space.

\begin{lemma}\label[lemma]{lem:evenmetric}
Let $V$ be strongly rational and holomorphic of charge $c=4n+8$, with $n\ge4$ even. Write $I_n$ for the form on $P_n$ and $\mathcal L_n$ for the span of the $A_{ij}$ with $i,j\ge1$ and $i+j\le n$. Then
\begin{equation}\label{eq:dyadic}
 \left(\dim V_1-12n+8-\frac{512(4n^2-n+1)}{4^n}\right)I_n\in\mathcal L_n .
\end{equation}
The coefficients expressing this form in $\mathcal L_n$ are rational and computable from $n$.
\end{lemma}

\begin{proof}
All functions in the proof take values in bilinear forms on $P_n$. In congruences we work modulo $\mathcal L_n$. Put $\partial=y\partial_y$ and consider the two forms
\[
 F_j(\tau)=4^n\eta(\tau)^c
          \big(\partial^j H\big)(1/2,\tau),\qquad j=0,2 .
\]
The half-period here is the additive coordinate $z=1/2$, so $y=-1$. These have weights $4n+4+j$ on $\Gamma_0(2)$ by \eqref{eq:twotrans}. By the vacuum formula of \cref{lem:twopoint}, their constant terms are $I_n,-nI_n/2$. At the other cusp, in $t=q^{1/2}$, their expansions are
\[
 F_j|_{4n+4+j}\sh
       \equiv 2\cdot4^n n^j I_n t^n+O(t^{n+1})
\]
by \eqref{eq:vaclegs}. Indeed every trace term $A_{ab}$ with $a,b>0$ and $a+b\le n$ vanishes modulo $\mathcal L_n$. The two remaining pairs $(0,n)$ and $(n,0)$ have the same multiplier $n^j$ under the even derivatives used here.

The two values of $B$ in \eqref{eq:twocoeff} are $\alpha I_n,\beta I_n$ with $\alpha=8/4^n$ and $\beta=-16n^2/4^n$. Consequently
\begin{align}
 [q]F_0 &\equiv (-16n-16+64\alpha) I_n,\notag\\
 [q]F_2 &\equiv \big((-n/2)(-16n+8)+64\beta\big) I_n .\label{eq:qfirst}
\end{align}

To read off the character coefficient, let
\[
              P(y)=y^{-n}(1-y)^{2n}[q]\big(\eta^c H\big).
\]
This is a symmetric Laurent polynomial in $y,y^{-1}$. Indeed each fixed $q$-coefficient is rational with no poles on $\C^\times$ except possibly at $1$, of order at most $2n$, and invariance under $y\mapsto y^{-1}$ follows from \eqref{eq:twotrans} with $-\id$. At zero the coefficient before multiplication is
\[
 \sum_{j\ge0} A_{1j} y^{j-1}-c\sum_{j\ge0} A_{0j}y^j
                          \equiv O(y^{n-1}).
\]
Thus $P(y)\equiv P_0+P_1(y+y^{-1})$, so
\[
 P(1)\equiv P(-1)-2(\partial^2 P)(-1)
       =(1-n)[q]F_0-2[q]F_2 .
\]
For the last equality, $y^{-n}(1-y)^{2n}$ has value $4^n$, first derivative zero and second derivative $(n/2)4^n$ at $-1$ with respect to $\partial$. At $1$, the leading pole in \eqref{eq:ope} gives $P(1)=(\dim V_1-c)I_n$. Substitution of \eqref{eq:qfirst} now gives \eqref{eq:dyadic}.

To recover the coefficients in $\mathcal L_n$, first subtract the terms $W_{k,j}$ for $j<n$ by the triangular rule \eqref{eq:cuspstairs}, then use \eqref{eq:twocoeff} on the remainder. In $P$ the coefficients below power $-1$ are explicit linear combinations of the $A_{1j}$ and determine those above power one by symmetry. This gives a rational calculation throughout.
\end{proof}

\begin{lemma}\label[lemma]{lem:oddmetric}
Let $V$ be strongly rational and holomorphic with $V_1=0$ and $c=4n+12$, where $n\ge5$ is odd. Then $I_n\in\mathcal L_n$ in the notation of \cref{lem:evenmetric}, with rational coefficients computable from $n$.
\end{lemma}

\begin{proof}
Here $F_0=4^n\eta^c H(1/2,\tau)$ has weight $4n+6$ and constant $I_n$. At the other cusp it starts modulo $\mathcal L_n$ with $-2\cdot4^n I_n t^n$ by \eqref{eq:vaclegs}. Thus $B=(16/4^n)I_n$ in \eqref{eq:twocoeff} and
\[
                   [q]F_0\equiv(-16n+8+1024/4^n)I_n.
\]

On the other hand, $V_1=0$ gives $[q]F_0=-cI_n$ directly from the trace. Thus $(12n-20-1024/4^n)I_n\equiv0$. The scalar is positive, and the coefficients are computed by the same linear system as before.
\end{proof}

\subsection{The weight bounds for generators}

\begin{proposition}\label[proposition]{prop:recurrence}
For a strongly rational holomorphic VOA of positive charge $c$, set $g$ as in \eqref{eq:gen}, or $g=c/4-4$ if $c\ge32$ and $V_1=0$. For every $n>g$ the form on $P_n$ admits an expression
\begin{equation}\label{eq:pairrec}
 (v,w)=\sum_\nu r_\nu(U_\nu,v)(W_\nu,w)\qquad(v,w\in P_n)
\end{equation}
with the following properties.
\begin{enumerate}
\item The index $\nu$ runs over finitely many choices of operations and over pairs of summands of two inverse forms $\Omega_i,\Omega_j$ with $1\le i,j<n$ and $i+j\le n$. From one entry of each form we obtain $U_\nu$, and from the other entries $W_\nu$, by applying powers of $L(1),L(-1)$ and taking one negative product. The product inputs have positive weights less than $n$. The intermediate weights do not exceed $n$.
\item The coefficients $r_\nu\in\Q$ and the operations are computable from $n,c,\dim V_1$, independently of the VOA and the bases in the inverse forms.
\end{enumerate}
\end{proposition}

\begin{proof}
For $n\ge c/4-1$, use \cref{lem:lowmetric} and \eqref{eq:tracerep}. For $n=c/4-3$ with $c\ge32$ and $V_1=0$ use \cref{lem:oddmetric}. In the remaining case $n=c/4-2\ge4$ apply \cref{lem:evenmetric}. For $n\ge6$ the scalar in \eqref{eq:dyadic} is nonzero since $4n^2-n+1$ is odd and $4^n>512$.

For $n=4$ we have $c=24$, and vanishing of that scalar would give $\dim V_1=162$. Then $V_1$ would be semisimple, and for each simple factor the ratio of dual Coxeter number to level would be $(162-24)/24=23/4$ by \cite[Theorem 3, Corollary 2.3 and (3.5)--(3.6)]{DMSmall}. Each level is a positive integer by \cite[Theorem 3.1]{DMInt}. This would force a dual Coxeter number divisible by $23$, whereas all simple Lie algebras of dimension at most $162$ have dual Coxeter number at most $18$, by the classification. Thus the scalar is nonzero.
\end{proof}

\begin{proof}[Proof of \cref{thm:gen}]
Write $V_+=\bigoplus_{i>0}V_i$. A vector of weight $n>2$ orthogonal to
\[
 C_2(V)+\operatorname{span}\{a_{-1}u\mid a,u\in V_+\}
\]
is primary by \cref{lem:ann}, since also $L(-2)V_{n-2}=\omega_{-1}V_{n-2}$ is in this subspace. If $n>g$, all the $U_\nu$ in \eqref{eq:pairrec} lie in that subspace. Thus the vector vanishes by nondegeneracy on $P_n$. This shows that the commutative algebra $R_V$ is generated by the images of $V_{\le g}$ for $c\ge16$. It gives strong generation by \cite[Theorem 4.11]{LiFil}. At $c=8$ the VOA is the $E_8$ lattice VOA by \cite[Theorem 1]{DMSmall}, strongly generated in weight one as an affine VOA.
\end{proof}

\subsection{A coefficient bound for Jacobi forms}

For strong generation we used the triangular region $i,j>0$, $i+j\le n$ in the traces $A_{ij}$. For generation as a vertex algebra the two inputs may have \emph{any} weights below $n$, since the product may use any mode. To exploit the whole square $i,j<n$ we keep the elliptic variable. After clearing poles, missing the products from this square imposes the vanishing conditions \eqref{eq:gap} below. First we determine which Jacobi forms can satisfy them.

For a positive multiple $l$ of eight put
\[
 D_l=\{x\in\Z^l\mid \textstyle\sum x_i\in2\Z\},\qquad
 s_l=(1/2,\ldots,1/2),\qquad D_l^+=D_l\cup(s_l+D_l).
\]
This is an even unimodular overlattice of the root lattice $D_l$. For $n\ge1$ define
\begin{equation}\label{eq:spinortheta}
 \Theta_n(z,\tau)=\sum_{x\in D_{8n}^+}q^{(x,x)/2}y^{(x,s_{8n})},
                  \qquad y=e^{2\pi iz}.
\end{equation}
It is a Jacobi form of weight $4n$ and index $n$, by the lattice theta transformation.

\begin{lemma}\label[lemma]{lem:thetagap}
Let $\Phi(z,\tau)=\sum_{a\ge0,\,b\in\Z} c(a,b)q^a y^b$ be a nonzero weak Jacobi form for the full Jacobi group with trivial character, of even weight $k$ and index $n\in\Z_{>0}$. Suppose
\begin{equation}\label{eq:gap}
                   c(a,-r)=0\qquad(0\le a<r\le n).
\end{equation}
Then $k\ge4n$. At weight $4n$ the form is $c(0,0)\Theta_n$. More generally, write $\mathbf h$ and $\mathbf f$ for the vectors of even theta coefficients of $\Phi$ and $\Theta_n$, respectively. Then there is a unique expansion
\begin{equation}\label{eq:gapbasis}
          \mathbf h=\sum_{j=0}^n g_j\mathcal D^j\mathbf f,
        \qquad g_j\in M_{k-4n-2j}(\SL),
\end{equation}
where $\mathcal D$ is the modular derivative, starting in weight $4n-1/2$. Conversely all such choices give forms satisfying \eqref{eq:gap}.
\end{lemma}

\begin{proof}
For $r$ modulo $2n$ put
\[
 \theta_r(z,\tau)=\sum_{j\equiv r\ (2n)}q^{j^2/(4n)}y^j,\qquad
 \Phi=\sum_{r\bmod 2n} h_r(\tau)\theta_r(z,\tau).
\]
The elliptic law gives this expansion with $h_r=q^{-r^2/(4n)}[y^r]\Phi$ and $h_{-r}=h_r$ by evenness. Use $\mathbf h=(h_r)_{0\le r\le n}$, and define $f_r,\mathbf f$ in the same way. These column vectors transform in weights $k-1/2,4n-1/2$ with the same matrices, by the theta transformation \cite{EZ}. The gap condition is exactly
\[
       \ord_q h_r\ge b_r:=r-\frac{r^2}{4n}
                          \qquad(0\le r\le n).
\]
We will use that $\mathbf f$ attains all these orders simultaneously. For $x\in D_{8n}$ one has $(x,x)/2\ge|(x,s_{8n})|$ since $x_i^2\ge |x_i|$ in each coordinate. On the other coset $(x,x)/2\ge n$. The vector with $2r$ entries one and all others zero gives a positive contribution for $a=b=r$. This proves $\ord_q f_r=b_r$.

Write $\mathcal D_w=q\,d/dq-wE_2/12$, increasing $w$ by two after each application. The columns $\mathcal D^j\mathbf f$ transform by the same matrices with weights $4n-1/2+2j$. Their determinant $W$ for $0\le j\le n$ is nonzero and has order $\sum_r b_r$, since the leading determinant is the product of the leading coefficients times the Vandermonde in the strictly increasing $b_r$. Its weight is
\[
       (n+1)(5n-1/2)=12\sum_{r=0}^n b_r .
\]
A positive power of $W$ is an ordinary modular form of level one. Indeed the determinant multipliers on the two generators are roots of unity, by the Fourier and diagonal matrices for the theta series. The valence formula gives no zeros on $\HH$.

Cramer's rule now gives \eqref{eq:gapbasis}. The coefficient $g_j$ has the stated transformation law because the determinant multipliers cancel. It is holomorphic on $\HH$ by nonvanishing of $W$, and also at infinity since the $r$th entry of the replacement column has order at least $b_r$. Conversely the resulting theta vector has these order bounds and the requisite transformation law, so the corresponding sum against the $\theta_r$ is a weak Jacobi form with the gap. This proves the expansion. The weight bound and equality statement follow since negative weights give no holomorphic forms and $f_0$ has constant term one.
\end{proof}

\subsection{What the square of lower weights determines}

We compute once the three cases needed below. The first gives the generating bound, the second detects equality, and the third computes the action of the current Casimir. The same calculation supplies the uniform coefficients needed for partition functions in \cref{lem:handlewords}.

\begin{lemma}\label[lemma]{lem:squareforms}
Let $V$ be strongly rational and holomorphic of positive charge $c$, put $d=\dim V_1$ and take $n\ge3$. Write $I_n$ for the form on $P_n$ and work modulo
\begin{equation}\label{eq:squaregap}
                  \mathcal T_n=\operatorname{span}\{A_{ij}:1\le i,j<n\}.
\end{equation}
Then
\begin{equation}\label{eq:squarethree}
 \begin{array}{ll}
 c<8n & I_n\equiv0,\\[2pt]
 c=8n & (d-c(2c-1))I_n\equiv0,\\[2pt]
 c=8(n+1) &\displaystyle (-1)^n A_{1n}\equiv
       \frac{(n-1)d+64n^2-252n+248}{2(2n-1)} I_n .
 \end{array}
\end{equation}
In each line the coefficients expressing the difference in $\mathcal T_n$ can be computed over $\Q$ from $c,n$ and the character.
\end{lemma}

\begin{proof}
We regard the two-point functions as bilinear forms on $P_n$. For $y=e^{2\pi iz}$ set
\[
 E(z,\tau)=(y^{-1/2}-y^{1/2})
      \prod_{m\ge1}\frac{(1-q^m y)(1-q^m/y)}{(1-q^m)^2},\qquad
 \Phi(z,\tau)=(-1)^n\eta^c E(z,\tau)^{2n} H(v,w;z,\tau).
\]
By the Jacobi triple product, $E$ is the odd theta function divided by $\eta^3$ up to a constant. Its square has weight $-2$ and index one with trivial multiplier. Thus \cref{lem:twopoint} gives weight $c/2$ and index $n$ for $\Phi$. The possible poles of $H$ at the period lattice have order at most $2n$ by \eqref{eq:ope}, so $\Phi$ is holomorphic there. At $z=0$ the leading terms of $E$ and $H$ are $-2\pi iz$ and $(-1)^n(2\pi iz)^{-2n}I_n\chi_V$, respectively. Hence
\begin{equation}\label{eq:thetavac}
                \Phi(0,\tau)=I_n\eta(\tau)^c\chi_V(\tau).
\end{equation}

Use $u=q/y$ and $y$ as independent variables in the ordered region. By \eqref{eq:H},
\[
 y^n\Phi=(-1)^n(1-y)^{2n}
    \prod_{m\ge1}(1-q^m)^{c-4n}(1-q^m y)^{2n}(1-q^m/y)^{2n}
            \sum_{i,j\ge0} A_{ij}(v,w)u^i y^j .
\]
All factors have only nonnegative powers of $u,y$, proving the weak Fourier condition. For $0\le a<r\le n$, the coefficient of $q^a y^{-r}$ in $\Phi$ is that of $u^a y^{n+a-r}$ in $y^n\Phi$. Both indices are below $n$. Since $A_{0j}=A_{j0}=0$ for $j<n$ by \eqref{eq:vaclegs}, these coefficients belong to $\mathcal T_n$.

Thus \cref{lem:thetagap} applies modulo $\mathcal T_n$, by taking scalar components. If $c<8n$ then $\Phi\equiv0$, so $I_n\equiv0$ by \eqref{eq:thetavac}. Put $R=\binom{8n}{2}$. Since $n\ge3$ the spinor coset has no roots, and counting the roots in $D_{8n}$ gives
\[
                   [q]\Theta_n=R(2+y+y^{-1}).
\]
If $c=8n$ then $\Phi\equiv I_n\Theta_n$. Hence $(d-c)I_n\equiv4R I_n$ by evaluation at $z=0$. This proves the second line.

\emph{The next weight.}
Let $c=8(n+1)$. In weight $4n+4$ only $j=0,2$ occur in \eqref{eq:gapbasis}, since $M_4=\C E_4$, $M_2=0$ and $M_0=\C$. Use the two columns in that expansion directly. Alongside $E_4\Theta_n$ take the Jacobi form $\Xi_n$ whose theta coefficients are
\[
        \mathcal L\mathbf f=
             \left(\mathcal D_{w+2}\mathcal D_w
                         -\frac{w(w+2)}{144}E_4\right)\mathbf f,
                    \qquad w=4n-\tfrac12 .
\]
The subtraction kills the constant term. To compute the next coefficient use $E_2=1-24q+\cdots$ and $E_4=1+240q+\cdots$, so
\[
   \mathcal L q^x=q^x\left(
       x\left(x-\frac{w+1}{6}\right)
           +2(w+1)(2x-w)q+O(q^2)\right).
\]
In the theta expansion of $\Theta_n$, the terms contributing through $q$ are $1+2R q$ in $f_0$ and $R q^{1-1/(4n)}$ in $f_1=f_{-1}$. Restoring the theta factors gives
\[
   [q]\Xi_n=-\frac{(4n-1)(8n-3)(8n-1)}{12n}
               \big(2n+(n-1)(y+y^{-1})\big).
\]
Thus $\Xi_n$ is nonzero. Comparing constant terms gives, for some bilinear form $b$ modulo $\mathcal T_n$,
\begin{equation}\label{eq:nearform}
 \Phi\equiv I_n E_4\Theta_n+b\Xi_n,\qquad
        \frac{[q y]\Xi_n}{[q]\Xi_n(0,\tau)}
            =\frac{n-1}{2(2n-1)} .
\end{equation}

The ordered expansion gives
\[
                  [q y^{-1}]\Phi\equiv -2n I_n+(-1)^n A_{1n}.
\]
Indeed the first term comes from $(1-q/y)^{2n}$ acting on the vacuum term, and only $j=n$ remains from the trace on $V_1$. In \eqref{eq:nearform} eliminate $b$ by using $[q]\Phi(0,\tau)=(d-c)I_n$. Since the coefficients at $y$ and $y^{-1}$ agree, this gives
\[
    (-1)^n A_{1n}\equiv
        \left(2n+R+\frac{n-1}{2(2n-1)}(d-c-240-4R)\right)I_n ,
\]
which is the third line of \eqref{eq:squarethree}.

\emph{Computing the coefficients.}
For the linear computation one may use the ring of weak Jacobi forms \cite[Theorem 9.3]{EZ}. In the present weights one can also obtain a rational basis directly. Use $E$ above and $D=E^2P(2\pi iz)$ with $P$ from \eqref{eq:KP}. This is a weak Jacobi form of weight zero and index one with $D(0,\tau)=1$, since $P$ is the Weierstrass function for the logarithmic periods. Subtract $\Phi(0,\tau)D^n$ and divide by $E^2$. Evenness and the elliptic law give removability at every zero of $E$, and expansion at generic $z$ gives no negative powers of $q$. Repeating with the new index $n-1$ gives a basis using $E^2,D$ and monomials in $E_4,E_6$. Their series are rational by the products and \eqref{eq:k}--\eqref{eq:KP}. On this basis use Gaussian elimination to express each functional which vanishes under \eqref{eq:gap} as a linear combination of the gap coefficients. In this calculation we use just $[q^0]$ and $[q]$ at $z=0$, and in the last case $[qy^{-1}]$ as well. The ordered expansion then gives rational coefficients on the $A_{ij}$, common to all the stated VOAs.
\end{proof}

\subsection{The sharp bound for generation as a vertex algebra}

\begin{theorem}\label{thm:ordinarygen}
Let $V$ be a strongly rational holomorphic VOA of positive charge $c$. Then $V_{\le c/8}$ generates $V$ as a vertex algebra. The subspace $V_{<c/8}$ generates $V$ if and only if $V\not\simeq V_{D_c^+}$. In particular the bound is attained at every positive multiple of eight.
\end{theorem}

\begin{proof}
Suppose $n\ge3$ and the subalgebra generated by $V_{<n}$ misses some of $V_n$. Choose $0\ne v\in V_n$ orthogonal to its weight-$n$ part. It is primary because the subalgebra contains all $L(-j)V_{n-j}$ for $j>0$. Take $w\in P_n$ with $(v,w)=1$ by \cref{lem:vir}. Every form in $\mathcal T_n$ vanishes on $(v,w)$ by \eqref{eq:tracerep}, since $B_n(a,t^\vee)$ belongs to the subalgebra for $i,j<n$. The first two lines of \eqref{eq:squarethree} give
\[
          n\le c/8,\qquad n=c/8\ \Longrightarrow\ \dim V_1=c(2c-1).
\]
Thus for $c\ge24$ we have generation through $c/8$ by induction. We show that in this range $\dim V_1=c(2c-1)$ forces the lattice example.

By \cite[Theorems 1 and 2]{DMRank}, $V_1$ is reductive of rank at most $c$. For a simple Lie algebra of rank $r\le c-1$, the ratio of its dimension to its rank is at most $2c-1$, with equality only for $B_{c-1},C_{c-1}$. Indeed for the classical types the ratios are $r+2,2r+1,2r+1,2r-1$, and the exceptional ratios are at most $31$. If all simple factors had rank at most $c-1$, equality would require total rank $c$ with every factor of rank $c-1$ and no center, which is impossible. In rank $c$ only $D_c$ has the required dimension. Consequently $V$ is a unimodular lattice VOA by \cite[Corollary 4]{DMRank}, and its root lattice is $D_c$. The two even unimodular overlattices are interchanged by a coordinate sign change. Indeed one adjoins an order-two coset in $D_c^*/D_c$, and of the three nonzero cosets only the two spinor cosets have even norm. Hence $V\simeq V_{D_c^+}$. Conversely the spinor coset has minimum squared norm $c/4$, so all states of weight less than $c/8$ lie in the proper vertex subalgebra $V_{D_c}$.

For $c=8,16$ use \cite[Theorems 1 and 2]{DMSmall}. At $8$ the only algebra is $V_{D_8^+}=V_{E_8}$ and at $16$ the two are $V_{E_8}^{\otimes 2}$ and $V_{D_{16}^+}$. The $E_8$ factors are generated in weight one. The spinor minimum again gives the lower bound at $16$, and generation through weight two follows from \cref{thm:gen}.
\end{proof}

\subsection{The weight just below the bound}\label{sec:neargap}

The derivative expansion also tests whether one can omit the weight $c/8-1$ when generating $V$ from low weights. We use the current form $\langle a,b\rangle\vac=a_1b$ on $V_1$, so $\langle a,b\rangle=-(a,b)$ for the normalized invariant form of the VOA. Write
\[
                       C=\sum_i (a^i)_0(a_i)_0
\]
for the Casimir operator with respect to the current form, where the two bases are dual for $\langle\ ,\ \rangle$.

\begin{proposition}\label[proposition]{prop:near}
Let $V$ be strongly rational and holomorphic of charge $c=8(n+1)$ with $n\ge3$. Let $C$ be the Casimir for the current form as above. Write $d=\dim V_1$ and let $U$ be the vertex subalgebra generated by $V_{<n}$. Put
\[
 X_n=\{v\in V_n\mid\proj_j Y(v,z)V_i=0\text{ for }i,j<n\}.
\]
On $X_n$, which contains $U_n^\perp$ in $V_n$, one has
\begin{equation}\label{eq:nearcas}
             C=\frac{(n-1)d+64n^2-252n+248}{2(2n-1)}\,\id .
\end{equation}
If $X_n\ne0$, in particular if $U_n\ne V_n$, then $V_1$ is nonabelian and
\begin{equation}\label{eq:neardim}
                         d\ge96n^2-504n+504 .
\end{equation}
In particular, if $V_1$ is abelian, including $V_1=0$, then $V_{\le c/8-2}$ generates $V$ as a vertex algebra. For $c=32$ and $V_1=0$ this means that $V_2$ generates $V$.
\end{proposition}

\begin{proof}
By \eqref{eq:transpose}, $X_n$ is the orthogonal complement in $V_n$ of the span of the $B_n(a,t)$ with $a,t$ of weights less than $n$. These span exactly the projections to weight $n$ of all products of two such states. Indeed the exponentials in \eqref{eq:Bstate} are invertible on $V_{<n}$, as is the weight sign. Thus $U_n^\perp\subseteq X_n$, and each $v\in X_n$ is primary by testing against $L(-j)V_{n-j}$ for $j>0$. For $v\in X_n$ and $w\in P_n$, every $A_{ij}$ with $i,j<n$ vanishes by definition. Use the last line of \eqref{eq:squarethree} on $(v,w)$. It remains to identify its left side with $(Cv,w)$.

Every $a\in V_1$ satisfies $a_jv=0$ for $j\ge1$, since $a_j^*=-a_{-j}$ and $a_{-j}V_{n-j}$ is in the span to which $X_n$ is orthogonal. Hence $v_0a=-a_0v$ by skew symmetry. Moreover $a_0v$ is primary. Thus with dual bases for the current form,
\[
 (-1)^n A_{1n}(v,w)
   =-\sum_i(v_0a_i,w_0a^i)
   =-\sum_i((a_i)_0v,(a^i)_0w)=(Cv,w).
\]
Here the first minus sign converts the inverse form to that for $(\ ,\ )$. In the second equality the translated terms in $w_0a^i$ are orthogonal to primaries. Since $Cv$ is primary, nondegeneracy on $P_n$ proves \eqref{eq:nearcas}.

We record the upper estimate for this Casimir. In any nonzero $V_1$-submodule of $V_n$ annihilated by the positive current modes choose a highest weight vector of Cartan weight $\mu$. The Cartan action is semisimple by \cite[Proposition 2.14]{MR}. Let $\lambda_i$ be the corresponding dominant weights for the simple ideals $\mathfrak g_i$ of $V_1$, with positive integer levels $k_i$. With long roots of squared length two, $(\lambda_i,\theta_i)\le k_i$ for the highest roots $\theta_i$ by integrability \cite[Theorem 3.1]{DMInt}. The Casimir eigenvalue is
\begin{equation}\label{eq:chargecas}
          \|\mu\|^2+\sum_i (2\rho_i,\lambda_i)/k_i,\qquad
          \|\mu\|^2\le 2n .
\end{equation}
Indeed the Cartan norm uses the inverse current form, accounting for the central directions and $(\lambda_i,\lambda_i)/k_i$. The remaining terms use the half sums $\rho_i$ of positive roots. For the norm inequality use the lattice and Heisenberg commutant decomposition of \cite[Proposition 2.14]{MR}. The lattice part has weight at least $\|\mu\|^2/2$ and the other part belongs to a simple current of a strongly rational VOA, hence has nonnegative weight by \cite[Theorem 3]{DSW}.

For each simple factor of rank $r$ one has
\[
              (2\rho,\lambda)/k\le
              \max_j\frac{m_j}{b_j}\le\frac{\dim\mathfrak g+r}{4},
              \qquad 2\rho=\sum m_j\alpha_j,\quad
              \theta=\sum b_j\alpha_j
\]
in the simple roots. The first inequality uses dominance. The maxima for the classical root systems (taking $D_r$ for $r\ge4$) are
\[
\begin{array}{c|cccc}
 &A_r&B_r&C_r&D_r\\ \hline
 \max m_j/b_j&\lfloor(r+1)^2/4\rfloor&
 \max(2r-1,r^2/2)&r(r+1)/2&r(r-1)/2
\end{array}
\]
and $10/3,11,16,27,46$ for $G_2,F_4,E_6,E_7,E_8$. They follow by solving $\sum_j m_j\langle\alpha_j,\alpha_i^\vee\rangle=2$ for each $i$ and dividing by the highest root coefficients. For instance in $D_r$ the coefficients are $j(2r-j-1)$ for $1\le j\le r-2$ and $r(r-1)/2$ at the two spinor nodes. The denominators are two except at the three end nodes.

Assume $X_n\ne0$. Apply \eqref{eq:chargecas} on $X_n$, which is stable under the zero modes of $V_1$ since these act by graded derivations. For abelian $V_1$ the eigenvalue is at most $2n$, whereas the scalar in \eqref{eq:nearcas} is greater than $2n$ for $n\ge3$. In general, $\rank V_1\le c$ by \cite{DMRank}, so the scalar is at most $2n+(d+c)/4$. Rearranging gives \eqref{eq:neardim}. Thus if $V_1$ is abelian, $X_n=0$, so $U_n=V_n$. Since $V$ is then different from $V_{D_c^+}$, \cref{thm:ordinarygen} shows that $V_{\le n}$ generates $V$. It follows that $U=V$.
\end{proof}


\begin{corollary}\label[corollary]{cor:two}
If $V$ is strongly rational and holomorphic of central charge $24$ with $V_1=0$, then $V_2$ generates $V$ as a vertex algebra and does not strongly generate it.
\end{corollary}

\begin{proof}
Since $(V_{D_{24}^+})_1\ne0$, generation follows from \cref{thm:ordinarygen}. Here $\dim V_2=196884$ and $\dim V_3=21493760$ by the character. In weight three the negative mode strings in $V_2$ span only $L(-1)V_2$.
\end{proof}

For the moonshine module, generation by $V_2$ is classical, see \cite[p.~2]{DGL}. The corollary applies without identifying the algebra $(V_2,\cdot)$, $a\cdot u=a_1u$, with the Griess algebra. See \cite[Theorem 1]{DGL} for the corresponding uniqueness criterion and \cite[Theorem 1.1]{DJJR} for uniqueness without this hypothesis.

\section{An affine parameter space}\label{sec:moduli}

Fix $c\in8\Z_{>0}$ and a character $\chi$ realized by a strongly rational holomorphic VOA of charge $c$. Put
\[
 g\ \text{as in \eqref{eq:gen}},\qquad N=\max(2,g),\qquad \chi=q^{-c/24}\sum_{k\ge0}d_k q^k .
\]
We record the conformal vector and trilinear forms through $N$. The choice $N\ge2$ includes $\omega$ even when weight one suffices for strong generation. We must control the spaces of states in every weight in terms of these data, including under infinitesimal changes of the tensors.

For $0\le k\le N$ fix $E_k=\C^{d_k}$ with the standard symmetric bilinear form. Identify $E_0$ with $\C\vac$. Choose orthonormal bases, that is, isometries $E_k\to V_k$ sending $\vac$ to the vacuum for $k=0$. In these bases we record the conformal vector in $E_2$ and the forms
\begin{equation}\label{eq:triple}
 C_{ijk}(a,u,t)=(t,a_{i+j-k-1}u),\qquad
 a\in E_i,\quad u\in E_j,\quad t\in E_k,\qquad 0\le i,j,k\le N .
\end{equation}
We suppress the isometries in all evaluations. Write
\[
 \mathcal A=E_2\oplus\bigoplus_{0\le i,j,k\le N}
              (E_i\otimes E_j\otimes E_k)^*,\qquad
 G=\prod_{k=1}^N\mathrm O(E_k).
\]
Let $X\subset\mathcal A$ consist of all the data just described for all such VOAs with character $\chi$ and all choices of orthonormal bases. It is stable under change of basis by $G$.

\begin{theorem}\label{thm:closed}
For fixed $c\in 8\Z_{>0}$ and a realized holomorphic character $\chi$, two strongly rational holomorphic VOAs of character $\chi$, with orthonormal bases through weight $N$, give the same point of $X$ precisely when there is an isomorphism preserving the chosen bases. Over the Zariski closure $\overline X$ there is a family of VOAs realizing the given tensors, with a vector bundle of rank $d_k$ in each weight and a nondegenerate invariant form. In fact $X=\overline X$.
\end{theorem}

\subsection{Recovering states and inverse forms}

We use words formed from the vacuum, the conformal vector and the basis vectors of the $E_i$ by taking modes repeatedly, with any parenthesization. A word of negative weight is set to zero, as is any word containing one. All sums of words below are finite. A polynomial expression in words means a linear combination of words with polynomial coefficients on $\mathcal A$. Only its values on $X$ are prescribed at first.

\begin{lemma}\label[lemma]{lem:casimir}
For any strongly rational holomorphic VOA of positive charge $c$, let $g$ be as in \eqref{eq:gen}. Then for $n>g$
\begin{equation}\label{eq:primarycas}
 \Omega_n^P=\sum_\nu r_\nu\,\Pi_n U_\nu\otimes\Pi_n W_\nu
\end{equation}
with the notation of \cref{prop:recurrence}. Every $\Omega_k$ is a polynomial expression in pairs of words, uniform over $X$.
\end{lemma}

\begin{proof}
Pair the right side of \eqref{eq:primarycas} with $v\otimes w\in P_n\otimes P_n$. By \eqref{eq:pairrec} the value is $(v,w)$, proving the identity by nondegeneracy. To recover the whole inverse form, \cref{lem:vir} gives
\begin{equation}\label{eq:fullcas}
 \Omega_k=\Omega_k^P+\sum_{h<k}\ 
 \sum_{\alpha,\beta\in\mathcal I_h(k-h)}
 (G_{h,k-h}^{-1})_{\alpha\beta}
 (D_\alpha\otimes D_\beta)\Omega_h^P .
\end{equation}
For $k\le N$ we write $\Omega_k$ in the chosen orthonormal basis and apply $\Pi_k\otimes\Pi_k$ to get $\Omega_k^P$. For $k>N$ use \eqref{eq:primarycas} and then \eqref{eq:fullcas}. By \cref{prop:recurrence} the former uses only $\Omega_i,\Omega_j$ with $i,j<k$. Thus both recursions use only already constructed tensors, and \eqref{eq:projection} expresses all projections by Virasoro operators.
\end{proof}


\subsection{Recovering products by the Jacobi identity}\label{sec:jacobicut}

A product of two states in the initial table can have weight above the cutoff, even for a singular mode. We want its matrix coefficients against a spanning list. This is the same problem of three possible intermediate weights as in \cref{lem:wr4}. Here all the fields are vertex operators, so a single mode identity gives the required coefficient.

\begin{lemma}\label[lemma]{lem:four}
In a VOA of CFT type let $x,a,b$ be homogeneous of weights $d,i,j$. Consider the following three types of products with prescribed final weight $t$,
\[
      x_m(a_n b),\qquad (x_m a)_n b,\qquad a_m(x_n b).
\]
In each type call the weight of the product in parentheses the intermediate weight. Fix integer cutoffs $q_{ab},q_{xa},q_{xb}$ for the three types respectively. If
\begin{equation}\label{eq:lowerorder}
                    q_{ab}+q_{xa}+q_{xb}>d+i+j+t ,
\end{equation}
each product at its cutoff is an integral linear combination of products strictly below their respective cutoffs. The coefficients depend only on the weights and cutoffs. The same formulas apply after pairing the output with any linear functional on $V_t$.
\end{lemma}

\begin{proof}
Use the mode Jacobi identity
\begin{equation}\label{eq:lowerfour}
\begin{aligned}
 \sum_{\ell\ge0}\binom r\ell (x_{p+\ell}a)_{r+s-\ell}b
   =\sum_{\ell\ge0}(-1)^\ell\binom p\ell
   \big(&x_{r+p-\ell}(a_{s+\ell}b)\\[-2pt]
     &{}-(-1)^p a_{s+p-\ell}(x_{r+\ell}b)\big).
\end{aligned}
\end{equation}
Write $h_{ab},h_{xa},h_{xb}$ for the three intermediate weights at $\ell=0$, in the order of the statement. They are
\[
             i+j-s-1,\qquad d+i-p-1,\qquad d+j-r-1 .
\]
Thus we may prescribe them independently. The final weight is $t=d+i+j-p-r-s-2$ exactly when
\[
              h_{ab}+h_{xa}+h_{xb}=d+i+j+t-1 .
\]
By \eqref{eq:lowerorder} the sum of the cutoffs exceeds this by at least two. Keep the desired intermediate weight at its cutoff and distribute the excess between the other two, lowering each by at least one. The desired term has coefficient $\pm1$. All remaining terms lie strictly below their cutoffs since the intermediate weights decrease by $\ell$ in each sum. Lower truncation makes the sums finite.
\end{proof}

We apply the lemma first to compute polynomial pairings in families and then to compare two individual VOAs from their singular products.

\begin{lemma}\label[lemma]{lem:scalars}
For any two fixed words $u,v$ in the chosen basis vectors, the vacuum and the conformal vector, their pairing $(u,v)$ on $X$ is the restriction of a polynomial on $\mathcal A$. The polynomial is computable over $\Q$ from the weights, the words, $c$ and the dimensions through weight $N$.
\end{lemma}

\begin{proof}
In weights $k\le N$ use as lists $\mathcal S_k$ the chosen bases of $E_k$. For $k>N$ take the finite list of words given by
\begin{equation}\label{eq:spanning}
 \mathcal S_k=\big\{a_{i+j-k-1}b\mid a\in\mathcal S_i,\ b\in\mathcal S_j,\
          i,j<k,\ i+j\le k\big\}.
\end{equation}
It spans by strong generation, since a string of negative modes of weight $k>N$ starts with a generator of weight at most $N$ applied to a shorter string of lower weight. We need no independence in these lists.

Compute the triples $(v,x_m w)$ and the tensors $\Omega_k$ in the lists by induction on $k$. Through $N$ we have \eqref{eq:triple} and orthonormal bases. Knowing the triples and inverse forms through any weight gives the products there by contraction.

Fix $k>N$. As in \cref{lem:recoverall}, count the entries of weight $k$ in a triple. We first compute the triples with one or two such entries. These will give $\Omega_k$ before we need it for three entries.

\emph{One or two entries.}
Put the new entry last. Keep $w$ if possible, exchange $x,w$ by skew symmetry if $x$ has weight $k$, and use adjointness \eqref{eq:adjoint} if only $v$ has weight $k$. For one new entry this operates by $L(1)$ only on lower weights. For two new entries we may use all the lowering operators obtained in the one-entry case. Indeed for $p>0$ the coefficients of $L(p)w$ against lower lists are among those triples since $\wt\omega=2<k$.

Write $w=a_{i+j-k-1}b$ as in \eqref{eq:spanning}. Apply \cref{lem:four} to $x,a,b$ with the output paired against $v$. All three cutoffs may be taken equal to $k$, since
\[
             \wt x+i+j+\wt v<3k
\]
by $i+j\le k$ and at least one of $x,v$ having weight below $k$. Each term needed contracts two triples through some $\Omega_h$ with $h<k$. Both triples have fewer entries of weight $k$ since $a,b$ have lower weights. This proves the first two steps in order.

\emph{The inverse form.}
We now know the positive Virasoro modes on the new list. To raise to weight $k$, use $a_{-2}\vac$ for $L(-1)a$ and $\omega_{1-p}a$ for $L(-p)a$ with $p\ge2$. For $a$ on a lower list these are entries of \eqref{eq:spanning} or linear combinations thereof, after expanding $\omega$ in the given basis. Thus we can evaluate the projections \eqref{eq:projection}. In \eqref{eq:primarycas} the products use negative modes on lower weights by \cref{prop:recurrence}, and the Virasoro operators never exceed weight $k$. Consequently \eqref{eq:primarycas} and \eqref{eq:fullcas} give $\Omega_k$ in pairs of list entries.

\emph{Three entries.}
Again expand $w$ and use \cref{lem:four}, now with
\[
                  q_{ab}=k,\qquad q_{xa}=q_{xb}=k+1.
\]
The sum is $3k+2>2k+i+j$. Intermediate weight $k$ can now occur when $x$ is paired with $a$ or $b$. Each triple then has at most two entries of weight $k$, and the required $\Omega_k$ is available. This calculation works even for $i+j=k+1$, as needed in \cref{thm:onedegree}.

To pair any fixed words, take $k$ at least the largest weight of all their subwords. Expand the words from the innermost products outwards by the computed triples and inverse forms. The last pairing is itself a triple using the vacuum. Every step uses only polynomial operations and fixed rational linear maps.
\end{proof}

\subsection{Comparison from singular products}

For an individual VOA we can dispense with the polynomial expressions for the inverse forms. The maps to lower weights detect the relations among a spanning list. To calculate these maps we use \cref{lem:four} directly on vectors, without assuming self-contragredience.

\begin{theorem}\label{thm:singulartrunc}
Let $V,W$ be VOAs of CFT type. Let $V$ be simple and strongly generated through weight $N\ge2$. Suppose a graded linear isomorphism $V_{\le L}\to W_{\le L}$, $L\ge N$, preserves the vacuum and the products
\[
        a_p b\qquad(p\ge0,\quad
            \wt a,\ \wt b,\ \wt a+\wt b-p-1\le L).
\]
Then it preserves all products with inputs and output through $L$.

For extension to a VOA isomorphism assume in addition that $W$ is simple and strongly generated through $N$, or that $\dim W_k\le\dim V_k$ for all $k>L$. The extension exists and is unique in either of the following cases.
\begin{enumerate}
\item Both VOAs are self-contragredient.
\item The map preserves the conformal vector and $L\ge\lfloor(3N-1)/2\rfloor$.
\end{enumerate}
In \textup{(1)} it even suffices to preserve, besides the grading and vacuum, the modes of strictly negative degree ($p\ge\wt a$) through $L$ and the two products of degree zero
\[
              V_i\times V_i\longrightarrow V_i,\qquad
              (a,b)\longmapsto a_{i-1}b,\qquad i=2,L .
\]
No bilinear form need be specified.
\end{theorem}

\begin{proof}
Choose a homogeneous basis $S$ of the positive weights through $N$. For $k>0$ a vector in $V_k$ is determined by the maps
\begin{equation}\label{eq:lowerrows}
      x_{d+k-t-1}\colon V_k\longrightarrow V_t,\qquad
      x\in S,\quad d=\wt x,\quad 0\le t<k.
\end{equation}
Indeed a nonzero vector generates the adjoint module by simplicity. By strong generation and \eqref{eq:iterate} we need only words in modes of $S$. By \cref{lem:negativewords}\textup{(2)} we can move all modes of negative degree to the right. If these killed the vector, its cyclic submodule could never reach the vacuum.

\emph{A singular mode applied to a negative product.}
We will use one specialization of \cref{lem:four} three times. Suppose $a,b,x$ have weights $i,j,d$ at most $K$. First multiply $a,b$ to weight $q\ge i+j$, by the mode of index $i+j-q-1<0$. Multiply the result and $x$, in either order, to weight $t\le K$ by a mode of index $d+q-t-1\ge0$. For the order $x_m(a_{i+j-q-1}b)$ use \cref{lem:four} as stated. For $(a_{i+j-q-1}b)_m x$ apply it to the ordered inputs $a,b,x$. In either order assign cutoffs by the pair multiplied first, as follows.
\begin{equation}\label{eq:singularcuts}
     q_{ab}=q,\qquad q_{xa}=\min(K+1,d+i),\qquad
                      q_{xb}=\min(K+1,d+j).
\end{equation}
Without either cap, \eqref{eq:lowerorder} says exactly $t<d+q$. If a cutoff is $K+1$, it exceeds $t$, the other is at least $d$ and $q\ge i+j$. Thus we can replace the proposed product by terms in which $a,b$ multiply to weight below $q$ or one of the other two pairs multiplies by a singular mode with output through $K$.

\emph{Products through $L$.}
Induct on the output weight $k\le L$, starting with the given vacuum and singular products. To identify a negative product of weight $k$, test by \eqref{eq:lowerrows} and use \eqref{eq:singularcuts} with $q=k$, $K=L$. Each inner product is either known by induction or among the given singular products. Each outer product has output weight $t<k$. Hence all tests agree, and they are jointly injective on $V_k$.

\emph{Identifying the next space.} Suppose all products through $k-1$ agree, $k>L$. List the vectors
\[
       a_{i+j-k-1}b,\qquad i,j<k,\qquad i+j\le k,
\]
using corresponding bases. They span $V_k$ by strong generation. Form the matrix of their images under \eqref{eq:lowerrows}, using bases in each target. It is the same on both sides. Indeed use \eqref{eq:singularcuts} with $q=k$, $K=k-1$. Now every intermediate weight on the right is below $k$.

The rank is $\dim V_k$. On the other side the same argument gives rank $\dim W_k$ if $W$ is simple and strongly generated through $N$. Under the dimension assumption the rank lies between $\dim V_k$ and $\dim W_k\le\dim V_k$, so again the list spans and the tests are injective. Thus the common kernel on the lists identifies the two spaces and matches all the maps \eqref{eq:lowerrows}.

\emph{Products of two letters.} For $a,b\in S$ and output $k$, apply the tests \eqref{eq:lowerrows} using all three cutoffs equal to $k$ in \cref{lem:four}. In \textup{(2)} we have
\[
             d+i+j+t\le3N+k-1<3k.
\]
In \textup{(1)} keep only the tests with $d+t\le k$. These still separate points on $V_k$. Indeed the negative strings span, and a string of weight $k$ begins with $y_{-s}$, $y\in S$, $s\ge1$, on a state of weight $t\le k-\wt y$. Its pairing with a vector of weight $k$ uses, by \eqref{eq:adjoint}, the modes of $L(1)^l y$ from weight $k$ to $t$. These are among the retained tests by linearity, with a vacuum term necessarily zero. Now $d+i+j+t\le k+2N<3k$. This proves agreement of the products in both cases.

\emph{All remaining products.}
For inputs and output through $k$, induct on the sum $m$ of the input weights. We already have the cases $m\le k$ by the lists and the vacuum rules, and all pairs of letters. If $m>k$, the desired mode is singular. Split an input of weight $q>N$ into negative products of weights $i,j<q$ with $i+j\le q$. Let $d$ be the weight of the other input. Apply \eqref{eq:singularcuts} with $K=k$.

Each first multiplication now has input sum below $m=d+q$. If $a,b$ multiply first, the outer sum is also below $d+q$ since their output has weight below $q$. If $x,a$ multiply first, their output has weight below $d+i$ and the outer sum is below $d+i+j\le m$. The same holds for $x,b$. Thus both products in every term are known, even when the original inputs and output all have weight $k$.

This proves extension whenever the singular products and the conformal vector are preserved. Uniqueness follows from generation. It remains to check the reduced data in \textup{(1)}.

The conformal vector is characterized among $x\in V_2$ by $x_1|_{V_2}=2\id$ and $x_2 V_1=0$. Indeed $L(1)V_1=0$ by adjointness. If $y=x-\omega$, skew symmetry gives $0=y_1\omega=2y-TL(1)y$. Thus $y=Tu$ with $u\in V_1$, and $0=y_2|_{V_1}=-2u_1|_{V_1}$ forces $u=0$ by nondegeneracy. Hence the map preserves $\omega$ and $L(1)=\omega_2$. The normalized forms in positive weights through $L$ are now determined by \eqref{eq:contract}. Every mode of strictly positive degree through the cutoff is then determined by its adjoint. Indeed for $a$ of positive weight $i$ and $p<i-1$,
\[
             (u,a_p b)=(-1)^i\sum_{l=0}^i
                     \frac{((L(1)^l a)_{2i-p-l-2}u,b)}{l!}
\]
by \eqref{eq:adjoint}. The modes on the right have strictly negative degree. This includes the recovery of translation through weight $L$.

It remains to recover the degree-zero modes. On weights less than $L$ use
\[
              i a_{i-1}=[L(1),a_{i-2}]-(L(1)a)_{i-2} .
\]
This is an induction on $i$, starting with the known vacuum action. Neither composition in the commutator exceeds the cutoff. On $b\in V_L$ the product is supplied for $i=L$. For $i<L$ use skew symmetry
\[
 a_{i-1} b=\sum_{l\ge0}\frac{(-1)^{i+l}}{l!}
                         T^l b_{i-1+l}a.
\]
The reversed modes of degree zero here act below weight $L$, and the others have already been determined. We have recovered the full table through $L$ and the conformal vector, as required.
\end{proof}

\begin{proposition}\label[proposition]{prop:generalrecon}
Let $V,W$ be VOAs of CFT type with nondegenerate invariant forms, and suppose $V$ is strongly generated through weight $N\ge2$. Assume either that $W$ is strongly generated through $N$ or that $\dim W_k\le\dim V_k$ for all $k>N$. A graded linear isomorphism $V_{\le N}\to W_{\le N}$ preserving the invariant forms, the vacuum, the conformal vector and all the three-point tensors \eqref{eq:triple} through weight $N$ extends uniquely to a VOA isomorphism.
\end{proposition}

\begin{proof}
A nondegenerate invariant form implies simplicity here. Indeed any proper ideal has zero vacuum component and so is orthogonal to the whole VOA by \eqref{eq:contract}. Nondegeneracy also recovers the products through $N$ from the given tensors. Apply \cref{thm:singulartrunc}\textup{(1)} with $L=N$.
\end{proof}

For a family, the independent columns selected in \cref{thm:singulartrunc} may depend on the point. The primary pairing formula supplies polynomial inverse forms uniformly over $X$.


\subsection{One mode for each state}\label{sec:onedegree}

How much of the multiplication is needed to compare two truncations? We can replace the full table through $L$ by just one mode for each state through $L+1$. We describe precisely where a discrepancy can occur in the last weight itself. We need neither a generation hypothesis nor the character for this comparison.

For a VOA $V$ of CFT type put
\[
 D_N(V)=\operatorname{span}\{a_{-s}b\in V_N:
      s\ge0,\ a,b\text{ homogeneous of weights }<N\},
 \qquad G_N(V)=V_N/D_N(V).
\]
In addition to the negative products we have divided out the products $a_0b$ of states of lower weights. Thus $G_N(V)$ is the weight-$N$ part of the Poisson algebra $R_V$ modulo products and brackets of positive classes of lower weights. It is a $V_1$-module by the zero-mode action.

\begin{theorem}\label{thm:onedegree}
Let $V,W$ be self-contragredient VOAs of CFT type and $N\ge4$ an integer. Suppose a graded linear isomorphism through weight $N$ preserves the vacuum and the products
\begin{equation}\label{eq:onedegree}
            V_i\times V_j\longrightarrow V_{j-1},\qquad
             (a,b)\longmapsto a_i b,\qquad 1\le i,j\le N .
\end{equation}
Then it preserves the conformal vector, the normalized invariant form and every product with inputs and output through $N$ except possibly $(V_N)_{N-1}V_N$. After identifying the spaces, the difference
\begin{equation}\label{eq:lastcubic}
                  (a_{N-1}b,v)_V-(a_{N-1}b,v)_W
                       \qquad(a,b,v\in V_N)
\end{equation}
descends to a $V_1$-invariant trilinear form on $G_N(V)$, symmetric for even $N$ and alternating for odd $N$. Here each product is taken in the indicated VOA.

In particular the table through $N-1$ is determined. If $V$ is strongly generated through $N$ and either $W$ is too or $\dim W_j\le\dim V_j$ for $j>N$, the given isomorphism extends uniquely to a VOA isomorphism whenever \eqref{eq:lastcubic} is zero. This is automatic if the indicated space of invariant forms is zero, in particular if $G_N(V)=0$ or if $N$ is odd and $\dim G_N(V)\le2$.
\end{theorem}

\begin{proof}
Identify the given spaces and products. We may suppose the VOAs nontrivial since a nontrivial VOA has $\omega\ne0$.

\emph{Translation and the conformal vector.}
For $r\ge1$ a state $u\in V_r$ is determined by $u_r$ on weights through $r+1$. Indeed if this operator is zero then
\[
       0=u_rT^{r-1}\omega
          \equiv r!\,u_1\omega\equiv r!\,r u\pmod{TV_{r-1}} .
\]
The first congruence uses $[T,u_p]=-p u_{p-1}$ and the second uses skew symmetry. Thus $u=Tv$. If $r=1$ we are done. Otherwise $u_r=-r v_{r-1}$ and induction applies. Consequently $(Ta)_{i+1}=-(i+1)a_i$ identifies $T$ on weights through $N-2$. For $x\in V_2$ it follows that $x_1=-[T,x_2]/2$ on $V_2$ is known. As in \cref{thm:singulartrunc}, $x_1|_{V_2}=2\id$ and $x_2 V_1=0$ characterize $\omega$. Thus $L(1)$ is known throughout.

Put $Q_i=V_i\cap\ker L(1)$. In either VOA we have the orthogonal decomposition
\[
                   V_i=\bigoplus_{j=1}^i T^{i-j}Q_j\qquad (i\ge1).
\]
For $i>1$ subtract $T(L(1)T)^{-1}L(1)v$ from $v\in V_i$, using \eqref{eq:lastlowering}. This gives $V_i=Q_i\oplus TV_{i-1}$. Iterate down to $Q_1=V_1$. Distinct summands are orthogonal by moving $T$ to the opposite side as $L(1)$ and using $L(1)T^s a=s(2j+s-1)T^{s-1}a$ for $a\in Q_j$.

\emph{Translation at the upper boundary.}
For $b\in V_{N-1}$ let $z$ be the difference between the two values of $Tb$. In both VOAs $(Tb)_N=-N b_{N-1}$, and the right side is one of the given modes. Thus $z_N$ kills $V_{\le N}$. Also $z\in Q_N$ by $[L(1),T]=2L(0)$, since $T$ is already known on $L(1)b$. The preceding test for $z$ would use weight $N+1$. Take the adjoint in $V$ instead. By \eqref{eq:adjoint} the adjoint of $z_N\colon V_N\to V_{N-1}$ is $(-1)^N z_{N-2}$. Hence
\[
       0=z_{N-2}T^{N-3}\omega
          \equiv (N-2)!\,N z\pmod{TV_{N-1}} .
\]
The direct sum gives $z=0$. We now know $T$ through $V_{N-1}\to V_N$.

\emph{Singular products with output strictly between $0$ and $N$.}
Take positive input weights $i,j\le N$ and output weight $0<k<N$. Write $p=i+j-k-1$ and suppose $p\ge0$. We recover $a_p b$ by induction on $i+j$. At each sum take $i\ge j$ first. This order gives exactly the range we need,
\begin{equation}\label{eq:singularband}
                     0\le p\le 2i-2 .
\end{equation}
Starting with the given $a_i$, move in either direction.
\begin{itemize}
\item For $p<i$ use $[T,a_s]=-s a_{s-1}$. The largest input weight needed is $j+i-p=k+1\le N$.
\item For $p>i$ use
\[
 [L(1),a_s]-(L(1)a)_s=(2i-2-s)a_{s+1},
                         \qquad i\le s<p .
\]
The coefficient never vanishes by \eqref{eq:singularband}. The term with $L(1)a$ has smaller input sum. Every mode in the commutator lowers weight, and its positive outputs stay below $N$.
\end{itemize}
For $i<j$ use skew symmetry. The reversed products with positive output have just been found and any vacuum term is killed by a positive power of $T$.

\emph{One functional determines the form.}
Put $\ell_V(x)=(\omega,x)_V$ for $x\in V_2$ and similarly for $W$. Both functionals vanish on $TV_1$. Neither vanishes identically on $Q_2$, since $\omega$ is nonzero and $V_2=Q_2\oplus TV_1$ has a nondegenerate form. This holds even when $c=0$. For $a,b\in Q_i$, $2\le i\le N$, we have
\begin{equation}\label{eq:onefunctional}
        i(a,b)_V=(a_1\omega,b)_V=(-1)^i\ell_V(a_{2i-3}b).
\end{equation}
The first equality uses skew symmetry modulo $TV_{i-1}$, the second adjointness. The product on the right is known since it is singular of output weight two. Thus it remains to determine $\ell_V$. We will also use the converse observation in weight four. A vector $z\in Q_4$ is determined by $z_5|_{Q_4}$, since $z_5 Q_4=0$ implies $(z,Q_4)_V=0$.

\emph{The square of the conformal vector.}
Put $u=\omega_{-1}\omega$. This negative product is not part of the given data. We first recover $u$ using its mode $u_5$, then read off $\ell_V$ using $u_3$. The maps $u_5\colon Q_4\to V_2$ and $u_3\colon Q_2\to V_2$ use only the singular products already recovered.

We have $L(1)u=3T\omega$. For $x\in Q_4$ we have $2L(4)x=[L(3),L(1)]x=0$ since $L(1)V_1=0$. Thus \eqref{eq:iterate} gives
\[
 \begin{aligned}
    u_5 x
       &=\big(L(3)T+L(2)L(0)+L(0)L(2)+T L(3)\big)x\\
       &=10L(2)x+2T L(3)x .
 \end{aligned}
\]
Here $L(2)$ and $L(3)$ take $V_4$ into $V_2$ and $V_1$, respectively, so the right side uses only known operators. Consequently the two candidates for $u$ differ by a vector $z\in Q_4$ with $z_5 Q_4=0$. Hence they agree.

For $y\in Q_2$ the same iterate formula now gives
\begin{equation}\label{eq:fourcalibration}
 u_3 y=\big(L(1)T+L(0)^2+2L(-2)L(2)\big)y
          =8y+2\ell_V(y)\omega .
\end{equation}
Since $\omega\ne0$, this determines $\ell_V$ on $Q_2$ even if $(\omega,\omega)_V=0$. We obtain $\ell_W=\ell_V$ and hence equality of the forms on all $Q_i$ for $i\ge2$ by \eqref{eq:onefunctional}. In weight one use $a_1 b$. The orthogonal decomposition and adjointness of $T,L(1)$ give agreement throughout.

\emph{Completing the table.}
For $a\in V_i$, $b\in V_j$ we obtain all vacuum outputs from
\[
        (\vac,a_{i+j-1}b)=(-1)^i(b,e^T e^{L(1)}a).
\]
Only the weight-$j$ projection is needed. This completes the strictly lowering modes, so their adjoints give the strictly raising ones by \eqref{eq:adjoint}. Degree-zero actions below $N$ are known. For $a\in V_i$ with $i<N$ acting in degree zero on $V_N$, use skew symmetry as at the end of \cref{thm:singulartrunc}.

\emph{The last trilinear form.}
Skew symmetry shows that exchanging $a,b$ in \eqref{eq:lastcubic} multiplies the difference by $(-1)^N$. The terms with positive powers of $T$ involve only known products. By adjointness, exchanging $b,v$ has the same effect since every term involving $L(1)^l a$ with $l>0$ is known. All products defining $D_N(V)$ are common. It remains to check vanishing on this subspace in one slot.

Write $b=y_{-s}u$ with $s\ge0$ and input weights $i,j<N$, so $i+j=N+1-s$. Use the last case of the calculation in \cref{lem:scalars}. More explicitly apply \cref{lem:four} to $a,y,u$ with $q_{yu}=N$, $q_{ay}=q_{au}=N+1$, and pair the output with $v$. We have $3N+2>2N+i+j$ even for $s=0$. Every term used is a contraction of two triples each having a slot below $N$. Hence the terms agree for $V,W$ and so does the requested triple.

For $x\in V_1$ the operator $x_0$ is a derivation and is skew-adjoint by $L(1)x=0$. Its action agrees throughout the truncation, so both trilinear forms are invariant. The extension assertion follows from \cref{thm:singulartrunc}\textup{(1)}.
\end{proof}

\begin{example}\label[example]{ex:lastcubic}
The lower bound four is necessary to recover the form. In the simple Virasoro VOAs at $c=1/2$ and $7/10$ the positive weights through three have just the two basis vectors $\omega,T\omega$. Here $\omega_2=L(1)$ and $(T\omega)_3=-3L(1)$ agree in these bases, whereas $(\omega,\omega)=c/2$.

The exception in the last weight of \cref{thm:onedegree} is needed even for a strongly rational VOA. Take the fixed points of lattice negation on $V_{\sqrt{10}\Z}$, using the standard lift. Strong rationality follows from \cite[Example 2.4]{MR} and \cite[Corollary 5.25]{CM}. The first nonzero lattice momenta have weight five. Through weight four we have just the even part of one free boson with $[h_m,h_n]=m\delta_{m+n,0}$ and $\omega=h_{-1}^2\vac/2$.

In weight four the two Virasoro descendants of the vacuum have a complementary primary line spanned by
\[
        J=\big(h_{-1}^4-2h_{-3}h_{-1}+\tfrac32 h_{-2}^2\big)\vac .
\]
Indeed $L(1)J=L(2)J=0$ by $[L(m),h_n]=-n h_{m+n}$. Change the sign of $J$ alone. This preserves \eqref{eq:onedegree} through $N=4$. In that table each product with exactly one input $J$ vanishes, since its output lies in the Virasoro module generated by $J$ and has weight below four. Products with two inputs $J$ are unchanged, and products of vacuum descendants stay in the vacuum Virasoro module. But the sign change does not preserve $J_3 J$. Directly, using $Y(h_{-r}\vac,z)=\partial_z^{r-1}h(z)/(r-1)!$ and normal ordering,
\[
        J_3 J=\big(24h_{-1}^4+384h_{-3}h_{-1}-126h_{-2}^2\big)\vac ,
        \qquad (J_3J,J)=-3240 .
\]
\end{example}

\subsection{Construction over the closure}

The lists $\mathcal S_k$ need not be bases. We will use \cref{lem:listbundle} to construct the family and then check the modular identities on every fiber.

We also need a finite-dimensional description of \textup{(M)}. For $k\ge0$ let $\mathcal L_{c,k}$ be the space of series $q^{-c/24}\sum_{j\ge0}a_j q^j$ that converge on $\HH$ and transform there with weight $k$ and multiplier $\rho_c$. Then
\begin{equation}\label{eq:eta}
 \mathcal L_{c,k}=\eta^{-c} M_{k+c/2}(\SL),
\end{equation}
by the transformation laws of the Dedekind eta function and $8\mid c$. Thus this is a finite-dimensional subspace of the space of formal series with the indicated shift, with a basis of series with rational coefficients by the description of level-one modular forms in terms of $E_4,E_6$. Membership is given by a possibly infinite set of rational linear equations, each involving just finitely many series coefficients. Indeed, choose finitely many coordinates on which the basis has full rank. They determine the linear combination, and one tests each remaining coordinate against that combination.

\begin{proof}[Proof of \cref{thm:closed}]
Use \cref{lem:listbundle} with $Z=\overline X$ in each weight $k$. The vectors are the list $\mathcal S_k$ and the covectors are given by the same list under the invariant form. Formula \eqref{eq:reproduce} is contraction with $\Omega_k$. The proof of \cref{lem:scalars} supplies its coefficients, the pairings and the triples on the lists. Thus we obtain vector bundles of ranks $d_k$ and regular maps for every mode. Evaluation identifies their fibers on $X$ with the given VOAs in the chosen bases.

All coefficient identities extend by density. For the mode Jacobi identity the three sums are finite on homogeneous inputs by the common lower weight bound. This also gives the vacuum, creation, translation, grading and Virasoro identities and invariance of the form. The form remains nondegenerate since contraction with the inverse tensor remains the identity. In the initial weights the Gram matrices remain the identity and the tensors \eqref{eq:triple} and conformal vector are exactly the given coordinates. This proves the family and uniqueness assertions.

Each fiber $V(x)$ is simple. A proper ideal has zero vacuum component and therefore pairs to zero with every state by \eqref{eq:contract}.

For each word $a$ the trace of its zero mode in each weight is regular on $\overline X$, since we may compose with the projection of \cref{lem:listbundle} and trace on the full list. The same holds for the bracket-homogeneous parts of $a$, since \eqref{eq:bracketweight} is triangular and the projection onto bracket weight $j$ on weights through $k$ is the Lagrange polynomial in $L[0]$ for $j$ among $0,\ldots,k$. For each such part the linear equations in \eqref{eq:eta} hold on $X$, hence on $\overline X$. It follows that all these series at $x$ converge and satisfy \textup{(M)}. The coordinates of the conformal vector and the forms \eqref{eq:triple} are exactly $x$, again by polynomial identities.

Finally \cref{thm:converse} implies that every $V(x)$ for $x\in\overline X$ is strongly rational and holomorphic, so $X=\overline X$.
\end{proof}

\begin{remark}\label[remark]{rem:closure}
The construction of the family up to the last paragraph uses only the polynomial identities on $X$. The finiteness proof will use the family just at points of $X$, so it is independent of the rationality criterion in \cref{sec:rat}. Closedness will enter the reconstruction from partition functions.
\end{remark}
\subsection{Holomorphic finiteness and closed orbits}

\begin{proof}[\hypertarget{proof-finite}{Proof} of \cref{thm:finite}]
For $c=0$ use \cref{cor:thermal}. For $c>0$ fix a character by \cref{prop:poschars}. Apply \cref{lem:commonfiber} to the family over $\overline X$ in \cref{thm:closed}, using only points of $X$. This proves finiteness.

For reconstruction from partition functions we also need closedness of the orbits. Use now $X=\overline X$ from \cref{thm:closed}. The points giving isomorphic VOAs form exactly one $G$-orbit, since a VOA isomorphism preserves the normalized invariant form. By \cref{lem:commonfiber}, all points on any one irreducible component of $X$ give isomorphic VOAs. Each orbit is therefore a union of irreducible components. It is open and closed in $X$ and closed in the ambient tensor space.
\end{proof}


\proofgroup{First-order deformation rigidity}
\section{First-order deformations and elliptic residues}\label{sec:residues}

We now prove the first-order rigidity theorem used in \cref{lem:commonfiber}. The argument is independent of the finiteness theorems. The proof applies to every strongly rational VOA $V$. Write $T=L(-1)$, $H=L(0)$ and $S=T+H$. In the deformation argument these letters refer to operators on states.

\subsection{The splitting problem}

Put $D=\duals$. By a graded first-order deformation of $V$ we mean a graded vertex algebra over $D$ on $V\otimes D$, with the original vacuum and grading, reducing to $V$. We allow the translation to vary and require no conformal vector on the deformation. Write $B$ for this vertex algebra viewed over $\C$, and $\pi:B\to V$ for reduction. Thus $B_0=D\vac$. We write $H$ also for its grading operator and $T_B$ for its translation, usually written $T$ when the space is clear. There is a canonical linear inclusion $\iota:V\to B$, $a\mapsto\e a$. We let $B$ act on $V$ through $\pi$, writing $Y_V(a,z)$ for $Y_V(\pi a,z)$ when $a\in B$. Then
\begin{equation}\label{eq:squarezero}
 Y_B(a,z)\iota u=\iota Y_V(\pi a,z)u,\qquad
 Y_B(\iota u,z)a=\iota Y_V(u,z)\pi a.
\end{equation}
We also use $B=V$, $\pi=\id$ when no extension is involved. For the splitting problem $V$ is also the module at the fixed insertion.

\begin{theorem}\label{thm:split}
Let $V$ be a strongly rational VOA and $B$ a graded first-order deformation of $V$ over $\duals$. Then the reduction $\pi:B\to V$ has a graded vertex algebra section. Equivalently, the deformation is trivial by a graded change of basis equal to the identity modulo $\e$. If the deformation has a conformal vector lifting $\omega$ and inducing the given grading, the section preserves this vector.
\end{theorem}

In the trivial case $V=\C\vac$ the theorem follows from the vacuum axiom. In the proof we assume $V\ne\C\vac$.

A useful form of the problem is to find a degree-preserving linear map $\delta:B\to V$ such that
\begin{align}
 \delta\iota&=\id,\notag\\
 \delta(a_j b)&=(\delta a)_j\pi b+(\pi a)_j\delta b
                     \qquad(a,b\in B,\ j\ge0).\label{eq:singder}
\end{align}
The section would then be $s(\pi a)=a-\iota\delta a$. The two identities make it well defined and ensure that its image is closed under the singular products. We first show why this suffices. This reduction uses only modes.

Only one value of $\delta$ has to be prescribed. In the presence of the product rule in \eqref{eq:singder}, the first identity there is equivalent to
\begin{equation}\label{eq:vaconly}
               \delta\mathbf e=\vac,\qquad \mathbf e=\iota\vac .
\end{equation}
To see this, recall a consequence of \eqref{eq:contract}. For each nonzero $v\in V_k$, $k>0$, there is a homogeneous $x$ with
\[
                 x_p v=\vac,\qquad p=\wt x+k-1\ge0 .
\]
Indeed choose a vector in $V_k$ pairing nontrivially with $v$ and use any nonzero summand in \eqref{eq:contract}, rescaled. Such a mode kills every weight below $k$.

Now $D_0=\delta\iota-\id$ commutes with all nonnegative modes on $V$ by \eqref{eq:squarezero}, hence with $H$. If $D_0v\ne0$ in positive weight, apply the preceding observation to get $\vac=x_p D_0v=D_0(x_pv)$, contradicting $D_0 V_0=0$.

We will follow $\mathbf e$ through the trace construction in three steps.
\begin{enumerate}
\item \emph{Control the relations.} At the cuspidal cubic, restrictions to higher orders force a certain weak module to vanish. This proves finite generation over the ring of modular forms (\cref{prop:cuspfinite,prop:finiteA}). This gives a common denominator for extending a linear map from the ideal chains (\cref{lem:denominator}).
\item \emph{Specialize the trace.} By \eqref{eq:unitkernel} the chains with moving state $\mathbf e$ generate all ideal chains. Since the field of $\mathbf e$ is scalar, \eqref{eq:Tscalar} gives the coefficient of $E_2/12$ on these generators. If $n$ is the order of the common denominator, extend $q^n$ times the resulting series and take the coefficient of $q^n$ on the lifted nodal kernels (\cref{prop:specialize}).
\item \emph{Recover the map.} Projecting to the two vacuum lines makes translation exact (\cref{lem:vacproj}). Extending this relation to kernels regular at zero gives $\delta$ by \cref{prop:transgress}. At $\mathbf e$ a single residue of $F(w)/w$ gives \eqref{eq:vaconly}.

\end{enumerate}
We prove the module identities at the cusp and the node together in \cref{sec:branches}. For \cref{thm:split} take $M=W=V$ and $\mathcal I=Y$ whenever they occur. In \cref{sec:traces} we need only the vacuum case of \eqref{eq:ptrans} and the extraction map \eqref{eq:extract}. In \cref{sec:connection,sec:nodal-der} it suffices to keep the prescription on $\mathbf e$ through both projections. After \eqref{eq:modecancel} and skew symmetry one can go straight to \cref{sec:finish}. The other insertions will be used in \ref{sec:nodevanishing} and~\ref{sec:coeff}.


\subsection{Recovering the vertex algebra from the singular products}\label{sec:split-end}

The kernel of a map satisfying \eqref{eq:singder} gives a section preserving the singular products. For the extension by $V$ we will test the defect of the $(-1)$-product by sending its value to the vacuum line. We include the general target needed for comparison and lifting.

\begin{theorem}\label{lem:section}
Let $V$ be a VOA of CFT type, $B$ a vertex algebra and $s:V\to B$ a linear map satisfying
\begin{equation}\label{eq:singlift}
             (sa)_j sb=s(a_j b)\qquad(a,b\in V,\ j\ge0).
\end{equation}
Assume that $s\vac=\vac_B$ or that $\vac$ is in the span of the products $a_jb$ for $j\ge0$. The latter condition holds for every nontrivial simple $V$. Then $s$ is a vertex algebra homomorphism in each of the following cases.
\begin{enumerate}
\item The map $s$ is surjective.
\item There is a descending sequence of ideals $I^1\supseteq I^2\supseteq\cdots$ of $B$ such that $s$ induces a vertex algebra homomorphism to $B/I^1$ and
\[
 \bigcap_{k\ge1}I^k=0,\qquad
               (I^k)_j I^k\subseteq I^{k+1}
                         \quad(k\ge1,\ j\in\Z).
\]
\end{enumerate}
No compatibility with a grading or with translation is required. In particular, on a nontrivial simple VOA of CFT type the singular products alone determine the underlying vertex algebra.
\end{theorem}

\begin{proof}
\emph{The defect on positive weights.}
Put $R(a,b)=(sa)_{-1}sb-s(a_{-1}b)$. The key identity is
\begin{equation}\label{eq:defect}
       (sx)_p R(a,b)=R(x_p a,b)+R(a,x_p b)\qquad(p\ge0).
\end{equation}
Indeed in the commutator of $(sx)_p$ with $(sa)_{-1}$ all terms with $0\le j<p$ have second index $p-1-j\ge0$ and cancel by \eqref{eq:singlift}. Only $j=p$ can contribute a defect. In particular, for $a\in V_i$, $b\in V_j$ with $i,j>0$,
\[
     (sx)_p R(a,b)=0
     \qquad\text{if}\qquad \wt x-p-1<-\max(i,j),
\]
since then $p\ge0$ and $x_p$ kills both inputs.

This already proves $R(a,b)=0$ on positive weights in the case needed for \cref{thm:split}. There $s$ is a section of a square-zero extension by $\iota V$. Its defect lies in $\iota V$ and has weight $i+j$ by \eqref{eq:defect} with $x_p=\omega_1$. If it were nonzero, \eqref{eq:contract} would give a mode of degree $-i-j$ sending it to $\iota\vac$, contrary to the vanishing just proved.

\emph{Why positive weights suffice.}
First, $s$ commutes with translation. Put $D=T_Bs-sT$. For $p\ge0$ the translation rule gives $(Da)_p sb=0$ by \eqref{eq:singlift}, and skew symmetry gives $(sa)_p Db=0$. Hence
\[
              D(a_p b)=(Da)_p sb+(sa)_p Db=0 .
\]
These products span each positive weight since $\omega_1$ acts by the weight. Our vacuum hypothesis gives $D\vac=0$ as well.

Suppose $R$ vanishes on pairs of positive weights. If $s\vac=\vac_B$ is not assumed, project the spanning condition to weight zero and choose homogeneous $x,v$ with $x_pv=\vac$, $p\ge0$, after rescaling. Both have positive weight. For a nontrivial simple $V$ such a pair always exists, since any nonzero homogeneous $v$ of positive weight generates $V$ under single modes by \eqref{eq:singlemode}. Applying \eqref{eq:defect} twice gives
\[
                  0=(sx)_p^2 R(v,v)=2R(\vac,\vac).
\]
Thus $s\vac$ is idempotent for the $(-1)$-product. In \textup{(1)}, $(s\omega)_1s=sL(0)$ and surjectivity show that $\C s\vac$ is the zero eigenspace and contains $\vac_B$. In \textup{(2)}, $w=s\vac-\vac_B\in I^1$ satisfies $w=-w_{-1}w$, so $w\in I^k$ for every $k$. In either case $s\vac=\vac_B$. This settles all $(-1)$-products, and translation gives the other negative products. This proves the reduction of \cref{thm:split} to the construction of a map satisfying \eqref{eq:singder}.

\emph{Vanishing on positive weights in general.}
We raise both inputs so that two applications of a lowering mode recover the original defect. Choose $n>\max(i,j)$ so large that
\[
             \lambda_l=2nl+c(n^3-n)/12\ne0\qquad(l=i,j).
\]
Put $a^+=L(-n)a$, $b^+=L(-n)b$. Since $L(n)a^+=\lambda_i a$ and $L(n)^2a^+=0$, and likewise for $b^+$, \eqref{eq:defect} gives
\[
             2\lambda_i\lambda_j R(a,b)
                    =((s\omega)_{n+1})^2 R(a^+,b^+).
\]
Apply \eqref{eq:singlemode} to the two modes of $s\omega$ on the fixed vector $R(a^+,b^+)$. In every term the two indices sum to $2n+2$, so the right side is a finite linear combination of
\[
          \big((s\omega)_k s\omega\big)_{2n+2-k}R(a^+,b^+).
\]
In each term a state of the form $sx$ with $x\in V_{3-k}$ contributes zero. Indeed the corresponding mode on the inputs has degree $-2n<-\max(i+n,j+n)$. Terms with $k>3$ vanish by \eqref{eq:singlift}.

In \textup{(1)} the state $(s\omega)_k s\omega$ itself belongs to $s(V_{3-k})$. Indeed surjectivity identifies the eigenspaces of $(s\omega)_1$ with the images of the weight spaces, and the commutator formula with $T_Bs=sT$ gives
\[
           [(s\omega)_1,(s\omega)_k]=(1-k)(s\omega)_k .
\]
Thus $R(a,b)=0$.

In \textup{(2)} subtract $s(\omega_k\omega)$ from the state in each term. The difference vanishes for $k\ge0$, and for $k=-1-r$, $r\ge0$, it is $R(T^r\omega,\omega)/r!$ by translation. Every defect on positive weights is therefore a sum of mode products of two such defects. They all lie in $I^1$ initially, hence in $I^{j+1}$ whenever they lie in $I^j$. Since $\bigcap_j I^j=0$, they vanish.
\end{proof}

For the specialization argument we also need a lift of $\omega$ whose zeroth mode is translation.

\begin{lemma}\label[lemma]{lem:zeromode}
Let $V$ be a nontrivial strongly rational VOA.
\begin{enumerate}
\item If $v\in V$ and $v_0=0$ on $V$, then $v\in\C\vac+TV$. In particular, a vector of weight two whose modes $0,1$ are both zero is zero.
\item If a linear map $\delta:V\to V$ of degree $d\ne0$ commutes with $T$ and satisfies
\begin{equation}\label{eq:sderV}
 \delta(a_j b)=(\delta a)_j b+a_j\delta b\qquad(j\ge0),
\end{equation}
then $\delta=v_0$ for some $v\in V_{d+1}$, with $V_{d+1}=0$ if $d+1<0$.
\item For each graded first-order deformation $B$ of $V$ as in \cref{sec:residues}, there exists $\widehat\omega\in B_2$ with
\[
 \pi\widehat\omega=\omega,\qquad
 \widehat\omega_0=T_B.
\]
Among these lifts at most one satisfies $\widehat\omega_1=H$.
\end{enumerate}
\end{lemma}

\begin{proof}
For \textup{(1)} take $v$ homogeneous of weight $h$. Weight one is \cref{lem:injectzero}. If $h>1$, skew symmetry gives
\[
                0=v_0\omega\equiv (h-1)Tv\pmod{T^2 V}.
\]
Since $\ker T$ lies in weight zero by \eqref{eq:vactrans}, we have $v\in TV$. For $h=2$ write $v=Tu$ with $u\in V_1$. Then $v_1=-u_0$, so the last assertion follows again by injectivity on $V_1$.

For \textup{(2)} apply \eqref{eq:sderV} with $a=\omega$ and $j=0,1$. We get
\[
 (\delta\omega)_0=0,\qquad
 (\delta\omega)_1=[\delta,H]=-d\,\delta .
\]
By \textup{(1)} write $\delta\omega=Tu+\beta\vac$ with $u\in V_{d+1}$. Then $(\delta\omega)_1=-u_0$, so $\delta=u_0/d$.

For \textup{(3)} take any lift $e\in B_2$ of $\omega$. The operator $T_B-e_0$ is a derivation of $B$, has image in $\iota V$ and kills $\iota V$. It therefore factors as $\iota D_1\pi$, where $D_1$ is a vertex algebra derivation of $V$ of degree one. Such a derivation commutes with translation by the vacuum formula for $T$. By \textup{(2)}, $D_1=u_0$ for some $u\in V_2$. Put $\widehat\omega=e+\iota u$. This gives the required zeroth mode by \eqref{eq:squarezero}. For uniqueness under the additional condition, apply \textup{(1)} to the difference of two lifts in $\iota V$.
\end{proof}

\begin{remark}\label[remark]{rem:noinner}
In \cref{lem:zeromode}\textup{(3)} we need innerness only for the degree-one derivation $D_1$. The proof of \cref{thm:split} does not use innerness of degree-zero derivations $D$ satisfying $D\omega=0$. We prove that result in \cref{sec:inner} for the homology calculation.
\end{remark}

\subsection{The residue relations}

We now turn to the construction of $\delta$. We need only the first two differentials of the elliptic chiral chain complex. The formulas are those of van Ekeren and Heluani \cite[Sections 7 and 10]{VEH1}, \cite[Sections 5 and 9]{VEH2}, in logarithmic coordinates without a factor of $2\pi i$. We specify the presentation in full. All finiteness and vanishing assertions below refer to this presentation.

We allow any weak $V$-module $M$ at the fixed insertion. The residue relations and the actions in \cref{sec:branches} make sense for a VOA $V$ of CFT type, a $\Z$-graded vertex algebra $B$ with graded quotient $\pi:B\to V$ and this fixed $M$. We write $B=V$ for the identity quotient, and omit $M$ in the notation when $M=V$.

Write $A=\C[E_4,E_6]$ for the ring of holomorphic modular forms of level one. Normalize each Eisenstein series to have constant coefficient one. With $w=e^x$, set
\begin{align}
 k(x)&=\frac12+\frac{w}{1-w}+
       \sum_{d\ge1}\left(\frac{q^d w}{1-q^d w}
                     -\frac{q^d/w}{1-q^d/w}\right),\label{eq:k}\\
 K(x)&=k(x)+E_2 x/12,\qquad P(x)=K'(x).\label{eq:KP}
\end{align}
Thus $k(x)=-x^{-1}-\sum_{j\ge1} B_{2j} E_{2j} x^{2j-1}/(2j)!$, with $B_{2j}$ the Bernoulli numbers. The Laurent coefficients of $K,P$ lie in $A$. The function $P$ is elliptic for the periods $2\pi i,2\pi i\tau$, as is
\[
 Z(x,y)=-K(x-y)+K(x)-K(y)
\]
in each variable. For $l\ge2$ let $P_l=(-1)^{l-2}\partial_x^{l-2}P/(l-1)!$, with principal part $x^{-l}$. Use
\begin{align*}
 \cF_1&=A\cdot 1\oplus\bigoplus_{l\ge2} A P_l(x),\\
 \cF_2&=A\big[P_l(x),P_l(y),P_l(x-y), Z(x,y)\mid l\ge2\big].
\end{align*}
\emph{Partial fractions.}
We will recognize allowed kernels by their poles. The following test works over $A$ and over rings of functions of $q$ containing $A$. In one variable an elliptic function with poles only at the origin modulo periods belongs to the indicated space if its Laurent coefficients are in the coefficient ring. Indeed its residue is zero, so subtracting multiples of the $P_l$ leaves a constant. In particular $\cF_1$ is closed under products and differentiation.

In two variables suppose an elliptic function $F$ has poles only on $x=0$, $y=0$ and $x=y$ modulo periods, with bounded pole orders. Suppose that after clearing these poles its Taylor coefficients at the origin belong to the ring. Then it has the unique finite expansion
\begin{equation}\label{eq:kernelparts}
 F=C(y)+D(y)Z(x,y)+\sum_{l\ge2}
       \big(A_l(y)P_l(x)+B_l(y)P_l(x-y)\big)
\end{equation}
with coefficients in the one-variable space. Indeed each Laurent coefficient along any of the three divisors is elliptic in the remaining variable with poles only at the origin. Its Laurent series there is over the ring by expanding the cleared factors, so the one-variable test applies. For generic $y$ the principal parts in $x$ now determine $A_l,B_l$ and $D$, since the residues at $0,y$ are opposite and $Z$ has residues $-1,1$. The remainder is constant in $x$, and its constant Laurent coefficient at $x=0$ gives $C$ by the same test. The hypotheses hold for all the displayed generators and their products.

On $B$ we use $Y[a,x]=Y_B(e^{xH}a,e^x-1)$ and $S=T_B+H$. This change of variables uses only the grading. Indeed $\partial_xY[a,x]=Y[Sa,x]$, and the iterate identity follows by substituting $z_1=e^x-1,z_2=e^y-1$ in associativity and using
\[
 Y_B(e^{xH}a,e^x-e^y)e^{yH}u=e^{yH}Y[a,x-y]u.
\]
Locality is preserved since $(e^x-e^y)/(x-y)$ is a unit. The same formulas apply to fields on $M$ via $\pi$. Write
\[
 a\{f\}b=\Res_x f(x)Y[a,x]b
\]
on $B$ or on $M$, as indicated by the second argument. Let
$\cC_1(B;M)=\cF_1\otimes_{\C} B\otimes_{\C} M$, with generator denoted by $(a,f,b)$ in the order convenient for the residue. Define
\[
 d_1(a,f,b)=(\pi a)\{f\}b\in A\otimes_{\C} M .
\]
The relations in $\cC_1(B;M)$ are

\begin{equation}\label{eq:partial}
 (Sa,f,b)+(a,f',b)
\end{equation}
and the following elements $d_2(F;a,u,b)$, for $a,u\in B$, $b\in M$, $F\in\cF_2$,
\begin{align}
 &\Res_y (a,F(x,y),Y[u,y]b)
       -\Res_x(u,F(x,y),Y[a,x]b)\notag\\
 &\hspace{25mm} -\Res_z (Y[a,z]u,F(y+z,y),b).\label{eq:d2}
\end{align}
A residue acts on the whole indicated expression. In the last term $z=x-y$, with $y$ held fixed. In the first two terms take the Laurent expansion at zero in the variable of the residue with the other point fixed. These are finite sums by lower truncation and the finite pole orders. The translation identity and the residue form of the Jacobi identity give $d_1=0$ on the relations. More explicitly, the first two terms after $d_1$ take the iterated residues in the two orders about zero. Their difference is the residue on $x=y$ with $Y[a,x-y]u$ inserted, as in the last term. This follows by expanding a finite polar denominator in the two orders and applying the component Jacobi identity. A holomorphic numerator can be Taylor expanded, with only finitely many terms contributing by lower truncation in the indicated order.

Denote the quotient by the relations by $\cC(B;M)$ and put
\[
 \cH(B;M)=\ker\big(d_1:\cC(B;M)\longrightarrow A\otimes M\big).
\]
We use the same notation with subscripts for the corresponding presentations at special values of $E_4,E_6$. A \emph{functional} on this presentation means a linear functional on chains annihilating the relations. An exact functional has the form $p\,d_1$ for a linear functional $p$ on the target. Over a field, a functional is exact precisely when it vanishes on cycles, by extension of linear functionals from a subspace.

\subsection{Two specializations}\label{sec:special}
For $\cC_1$ use the free basis $1,P_l$ of the kernel space. In a specialization we impose the relations obtained by evaluating the formulas defining them. We take the kernel of the specialized differential after imposing those relations. We do not assume that formation of this kernel commutes with specialization.

At $(E_4,E_6)=(0,0)$ we obtain the \emph{cuspidal} presentation with kernels
\[
 1,\quad x^{-l}\ (l\ge2),\qquad
 Z(x,y)=\frac1{x-y}-\frac1x+\frac1y .
\]
We use the cuspidal specialization only for $B=V$. Its products and residues use the square-bracket VOA. This VOA is isomorphic to the original VOA, by the change of coordinates for $e^x-1$ \cite{Zhu,DLM}. For example, one may use \cite[(4.2)]{McR} and rescale the variable by $2\pi i$. The fixed input becomes a weak module for this VOA. The change to bracket modes preserves finite generation, since on each vector the mode change for a homogeneous state is triangular with nonzero diagonal and truncates at large indices. In studying this presentation alone we use ordinary VOA notation for the transported products and module action. The induced map at $(0,0)$ will be written $d_{1,\mathrm{cusp}}$.

At $(E_4,E_6)=(1,1)$, equivalently $q=0$, we obtain the \emph{nodal} presentation. In multiplicative coordinates $w=e^x$, $v=e^y$ put
\[
 \phi(w)=\frac{w}{w-1},\qquad
 \gamma(w)=\frac{w}{(w-1)^2},\qquad
 J_r=\phi^{r+1}(\phi-1)\C[\phi]\quad(r\ge0),\qquad J=J_0 .
\]
Here $J_r$ consists of rational functions regular off $1$ on the sphere, vanishing to order at least $r+1$ at $0$ and at least one at $\infty$. The one-variable kernel space is $\C+J$, since $P$ specializes to $\gamma+1/12$ and successive logarithmic derivatives of $\gamma$ span $J$. The kernel $Z$ becomes
\[
 \phi(w/v)-\phi(w)+\phi(v)-\tfrac12 .
\]
For a multiplicative kernel we use the same brace notation, with $f(e^x)$ understood. At the fixed insertion $w=1$ it gives
\begin{equation}\label{eq:ordinaryres}
 a\{f\}b=\Res_{w=1} w^{m-1} f(w)Y(a,w-1)b\,dw
                  \qquad(a\in B_m).
\end{equation}
At a moving insertion $v$, the residue uses $z=\log(w/v)$ and $Y[a,z]u$. In particular the derivative on kernels is $w\partial_w$.

\begin{lemma}\label[lemma]{lem:liftkernels}
Let $F$ be a rational function of two variables. Under either of the following conditions it occurs in the indicated specialization of $\cF_2$.
\begin{enumerate}
 \item In the cuspidal case $F(x,y)$ has poles in the affine plane only at $x=0$, $y=0$ and $x=y$. Suppose $F$ vanishes to order at least two at infinity in each variable separately and also as $y\to\infty$ with $x=y+s$ for generic fixed $s$.
 \item In the nodal case $F(w,v)$ has poles on $(\C^\times)^2$ only at $w=1$, $v=1$ and $w=v$. Suppose $F$ vanishes at both zero and infinity in each variable separately, and also as $v$ tends to either end with $w=uv$ for generic fixed $u$.
\end{enumerate}
In both cases the residues of $F$ are obtained by specializing the elliptic relations. In case \textup{(2)}, if all six orders are at least $N\ge1$, then
\begin{equation}\label{eq:doubleperiod}
   \cP F(w,v)=\sum_{i,j\in\Z} F(q^i w,q^j v)
                       \equiv F(w,v)\pmod{q^N}
\end{equation}
is a lift in $\cF_2$ over the ring $\C\{q\}$ of convergent power series at zero.
\end{lemma}

\begin{proof}
\emph{The cusp.}
Use \eqref{eq:kernelparts} with $P_l(x)=x^{-l}$. The principal parts in $x$ at $0,y$ again determine $A_l,B_l,D$, since $F=O(x^{-2})$ at infinity. These coefficients are polynomials in $y^{-1}$ divisible by $y^{-2}$, by the separate order in $y$ at $x=0$ and the joint order at $x=y$. Indeed in the latter case expand at $x=y+s$. The denominator uses only $s,y,y+s$, so expansion at $y=\infty$ commutes with extracting any polar coefficient in $s$. At $x=0$ the same argument uses $x,y,x-y$. The remainder is constant in $x$ and evaluation at infinity gives $C=-D/y$ since $Z$ tends to $1/y$. This is an allowed coefficient as well.

\emph{The six orders in the nodal case.}
Include the fixed point by writing
\[
              \widetilde F(z_1,z_2,z_3)=F(z_1/z_3,z_2/z_3).
\]
The hypothesis says that $\widetilde F$ vanishes to order at least $N$ as \emph{any one} of its three arguments goes to zero or infinity with the other two fixed and generic. Varying $z_3$ gives precisely the two joint orders.

Order $q^i w,q^j v,1$ by decreasing exponents $i_+\ge i_0\ge i_-$ of $q$. Divide all three arguments by the middle one. In this order they are $s,1,1/t$, with $\ord_q s=i_+-i_0$ and $\ord_q t=i_0-i_-$. The only possible poles in the finite $(s,t)$-plane are on $s=1$, $t=1$ and $st=1$, where two arguments coincide. After clearing these poles the polynomial numerator is divisible by both $s^N$ and $t^N$. Thus, for a polynomial $H$ depending on the order,
\begin{equation}\label{eq:sixorders}
 \begin{aligned}
 F(q^i w,q^j v)&=\frac{(st)^N H(s,t)}{(1-s)^a(1-t)^b(1-st)^c},\\
 \ord_q F(q^i w,q^j v)&\ge N(i_+-i_-)
                     =N\max(|i|,|j|,|i-j|).
 \end{aligned}
\end{equation}
For instance $F=wv/((w-1)(v-1)(w-v))$ has $N=a=b=c=1$ and $H=\pm1$.

This proves the congruence. It also gives normal convergence for small $|q|$ on compact sets off the three diagonals in $(\C^\times)^2$. Indeed a ratio of order zero stays away from $1$ there and one of positive order tends uniformly to zero. Near the diagonals the same estimate holds after clearing the original poles at $w=1$, $v=1$ and $w=v$.

\emph{Why the sum is an allowed kernel.}
For fixed $0<|q|<1$ the same estimate applies off all translates of the poles. Reindexing gives ellipticity in both variables. At the origin the sum becomes holomorphic in $x,y,q$ up to $q=0$ after multiplying by powers of $x,y,x-y$ as above. Thus \eqref{eq:kernelparts} applies over $\C\{q\}$. In both cases the bounded poles permit taking Laurent coefficients before specializing.
\end{proof}


\section{Mode actions at the branches}\label{sec:branches}

In this section we construct weak modules by taking limits of restrictions. We will need a module at infinity for the cuspidal cubic and commuting actions at the two branches of the node. A mode may decrease a required order of vanishing by a fixed amount. This is why we allow the orders in a representative to increase. The functionals are algebraic linear functionals, with no condition on their support in the state spaces.

\subsection{Restrictions of functionals}

At the cusp use $B=V$ in the transported ordinary coordinates of \cref{sec:special}. At the node keep the general quotient $B\to V$ and fixed module $M$ of \cref{sec:residues}. Put
\[
 J_{r,s}=\phi^{r+1}(\phi-1)^{s+1}\C[\phi]\qquad(r,s\in\Z_{\ge0}).
\]
These are the rational functions regular off $1$ with orders at least $r+1$ at zero and $s+1$ at infinity. In particular $J_{r,0}=J_r$. Restrict the one-variable kernels to
\begin{equation}\label{eq:high}
 \begin{cases}
 x^{-r-1}\C[x^{-1}] &\text{at the cusp},\quad r\ge1,\\
 J_{r,s} &\text{at the node}.
 \end{cases}
\end{equation}
Use the translation relation and \eqref{eq:d2} with the following restricted kernels.
\begin{itemize}
 \item At the cusp require the three orders at infinity in \cref{lem:liftkernels}(1) to be at least $r+1$.
 \item At the node require the three orders at zero in \cref{lem:liftkernels}(2) to be at least $r+1$, and the three orders at infinity to be at least $s+1$.
\end{itemize}
These conditions put the three terms of \eqref{eq:d2} in the restricted space. For instance, the expansion at the diagonal respects the joint order by the denominator calculations in \cref{lem:liftkernels}. At the fixed point, expansion in one variable there preserves the separate orders in the other variable. In the cusp formulas $T$ replaces $S$ in \eqref{eq:partial}.

Write $\mathcal E_r$ and $\mathcal E_{r,s}$ for the spaces of functionals on these restricted chains killing the restricted relations, modulo exact functionals. Use the limits
\[
 \mathcal E^{\rm cusp}=\varinjlim_r\mathcal E_r,\qquad
 \mathcal E^{\rm node}=\varinjlim_{r,s}\mathcal E_{r,s}
\]
with restriction as the transition maps. We write $\mathcal E$ for the limit in use. A functional represents zero precisely when, after restriction to some higher orders in the indicated limit, it is $p\,d_1$ for a single $p\in M^*$. We do not assume injectivity of the transition maps.

We will also need the same two actions at the node with only the fixed input present. In that case the space at orders $(r,s)$ is the annihilator of the image of the restricted $d_1$,
\[
 \cR_{r,s}(M)=\{p\in M^*\mid p\,a\{f\}=0\ \text{for } a\in V,\ f\in J_{r,s}\},
 \qquad \mathcal P=\bigcup_{r,s}\cR_{r,s}(M).
\]
Here we take a union of subspaces of $M^*$, with no quotient by exact functionals. We check Jacobi for both situations together. In particular we will distinguish vanishing on cycles from vanishing on all of $M$.

For $a\in B$ and a kernel $g$ let $\mathsf L_g(a)$ act on chains by residues at the moving and fixed inputs. At the cusp $g$ is any Laurent polynomial. The formula is
\begin{equation}\label{eq:action1}
 \mathsf L_g(a)(u,f,b)
  =\sum_{i\ge0}\big(a_i u,f\,\partial^{(i)}g,b\big)
                 +(u,f,a\{g\}b),
 \qquad \partial^{(i)}=\partial_x^i/i! .
\end{equation}
At the node take rational $g$ with possible poles at $0,1,\infty$. Use the same formula with $a[i]$ and $(w\partial_w)^i/i!$ in place of $a_i$ and $\partial^{(i)}$. The term at the fixed input is given by \eqref{eq:ordinaryres}. The operation is defined on the unreduced chains, allowing the orders in \eqref{eq:high} to decrease at the branches where we take the limit. It acts on the target of $d_1$ by $a\{g\}$. On expressions in two moving inputs use the sum of the corresponding three actions, differentiating $g$ at the input on which it acts.

\begin{lemma}\label[lemma]{lem:chainact}
The residue actions $\mathsf L_g(a)$ of \eqref{eq:action1} and its nodal version commute with $d_1,d_2$ and preserve the span of the translation relations. Their transposes act on $\mathcal E^{\rm cusp}$ and $\mathcal E^{\rm node}$, respectively. If $\ell$ represents a class and $g$ belongs to the one-variable kernel space at the orders of this representative, then $\ell\,\mathsf L_g(a)$ is exact after restriction. The last assertion holds also for $g=1$ at the node when $\ell$ comes from the full nodal presentation.
\end{lemma}

\begin{proof}
We give the verification in an additive coordinate $t$, equal to the ordinary coordinate at the cusp and to the logarithmic coordinate at the node. Write $Y_*$ for the corresponding field and
$A_g(t)=\Res_z g(t+z)Y_*(a,z)$, acting on the appropriate space. The commutator formula gives
\[
 [A_g(t),Y_*(u,z)]=Y_*(A_g(t+z)u,z).
\]
For a moving point $t$ the right side is expanded at $z=0$. For the fixed point a pole of $g$ there is allowed and the identity is the mode commutator formula, using the binomial expansion at $z$. This proves commutation with $d_1$. For $d_2$ apply the same identity at the center of each of the three products in \eqref{eq:d2}. It gives the action at the first input of that product, while the term with $A_g(t)$ on the right of the field gives the action at the second input. The spectator action passes through the residue. This proves commutation with $d_2$ term by term. For translation, if $T_*$ denotes the translation operator in this coordinate, then $[T_*,A_g(t)]=-\partial_t A_g(t)$, which gives the assertion by the product rule.

Precomposition by $a\{g\}$ preserves $\mathcal P$. Indeed the commutator with a restricted action has kernels $f(w)(w\partial_w)^i g(w)/i!$. The loss of order at each end is at most the pole order of $g$ there, so if $g$ is regular at infinity we may keep $s$ fixed.

At the cusp differentiation does not increase growth at infinity, including at $x=y+z$ with $z$ fixed. At the node logarithmic differentiation does not decrease the order at either end. Thus for each $g$ the losses in the three orders at each branch are bounded independently of the states. Exact functionals are preserved by commutation with $d_1$. Finally take the product kernel $g(x)f(y)$ in \eqref{eq:d2}, with the notation interpreted multiplicatively at the node. If $g$ is in the indicated space, taking $f$ sufficiently restricted gives an allowed kernel. This yields
\begin{equation}\label{eq:actexact}
 \ell\big(\mathsf L_g(a)(u,f,b)\big)=\ell(a,g,u\{f\}b).
\end{equation}
The right side factors through $d_1$. For $g=1$ at the node the same calculation uses the relation in the full presentation.
\end{proof}

\subsection{Two successive residues}

To verify Jacobi we need a kernel in two more variables $u,v$. We first compute on chains. To pass to classes of functionals we will move the outer residue across the boundary map $d_1$. We use $w$ for the variable of the moving input of a chain $\xi$ in both cases. The fixed point is $0$ at the cusp and $1$ at the node. Let $G(u,v)$ be rational, with poles only at the fixed point in either variable, at the ends and on $u=v$. We first take the action of $a$ with kernel $G(\cdot,v)$, leaving $v$ free. This gives
\[
 \eta(v)=\mathsf L^a_u(G)\xi ,
\]
a chain with rational dependence on $v,w$. Apply the action of $b$ in $v$ to this result by taking the residues at the moving and fixed inputs. The rational coefficients of $\eta(v)$ are part of the kernel for $b$. In particular they can have a pole at $v=w$. For a summand with moving state $d$, fixed state $e$ and coefficient $R(v,w)$, the moving-point contribution to this second action is
\[
 \Res_{t_v=t_w}\big(Y_*(b,t_v-t_w)d,R(v,w),e\big)\,dt_v .
\]
Here $Y_*$ is as in \cref{lem:chainact} and $t_v,t_w$ are the additive coordinates. If $R$ has a pole of order $j$ on the diagonal, the modes in this residue start at index $-j$. The fixed-point term is the analogous residue acting on $e$. Denote the result by $\mathsf L^b_v\mathsf L^a_u(G)\xi$. The first residue at a given input is the inner one. Reversing the order gives the identity
\begin{equation}\label{eq:ordered}
 \mathsf L^a_u\mathsf L^b_v(G)\xi-
 \mathsf L^b_v\mathsf L^a_u(G)\xi
 =\mathsf L_v\left(\Res_{u=v}G(u,v)Y_*(a,t_u-t_v)b\,dt_u\right)\xi .
\end{equation}
On the right we apply the action linearly to the resulting states and kernels. The local coordinates $t_u,t_v$ are $u,v$ at the cusp and their logarithms at the node. At two distinct inputs the two local expansions commute, since the diagonal misses that pair. At a common input the only possible polar factors in local coordinates $x,y$ are $x,y,x-y$, up to units. Thus \eqref{eq:ordered} is the component Jacobi identity with the two expansions of the diagonal pole. In particular it holds also for negative powers of $u-v$. With only the fixed input, use just its residues throughout. In this case \eqref{eq:ordered} is Jacobi on $M$.

For a functional $\ell$ and the outer state $b$ abbreviate
\[
          \ell_b\Big(\sum_j h_j(v)e_j\Big)
                     =\sum_j\ell(b,h_j,e_j)
\]
when the $h_j$ are allowed one-variable kernels and $e_j\in M$. Thus \eqref{eq:actexact} says that the outer action on a product kernel can be evaluated on the boundary. We need the same rule in the presence of a diagonal pole.

\begin{lemma}\label[lemma]{lem:orderedzero}
Let $\ell$ represent a class in $\mathcal E^{\rm cusp}$ or $\mathcal E^{\rm node}$. Write $b_E$ for the required order in \eqref{eq:high} at an end $E$, so $b_\infty=r+1$ at the cusp and $b_0=r+1,\ b_\infty=s+1$ at the node.

Let $H(u,v)$ be rational with poles only at the fixed point in either variable, at the ends and on the diagonal. Suppose its order in $v$ with $u$ fixed is at least $b_E$ at every end. For chains $\xi$ at sufficiently high orders, depending on $H$ and the $b_E$ but independent of all input states,
\[
 \ell\big(\mathsf L_v^b\mathsf L_u^a(H)\xi\big)
       =\ell_b\big(a\{H(\cdot,v)\}\,d_1\xi\big).
\]
Thus the functional on chains on the left factors through $d_1$ and is exact. With only the fixed input, $p\in\cR_{r,s}(M)$ kills the ordered action on every vector of $M$, without further restriction.
\end{lemma}

\begin{proof}
For $d\in M$ the coefficients of $a\{H(\cdot,v)\}d$ belong to the required one-variable space. Indeed we extract Laurent coefficients at the fixed point in $u$. The diagonal misses the product of this point with any end in $v$, so the two expansions commute after clearing the fixed pole and factoring out the prescribed power at the end. The only remaining possible pole in $v$ is at the fixed point. This also proves the assertion for $p$ by its annihilator condition.

Now set $\eta(v)=\mathsf L_u^a(H)\xi$. For generic $v$ the commutator calculation of \cref{lem:chainact} gives
\[
                 d_1\eta(v)=a\{H(\cdot,v)\}\,d_1\xi .
\]
Here $d_1$ takes a residue in $w$ at the fixed point, away from $w=v$. Apply \eqref{eq:d2} to $b$ at $v$ and each term of $\eta(v)$ at $w$. The first residue gives $\ell_b(d_1\eta(v))$. The other two give the negative of $\ell(\mathsf L_v^b\eta(v))$, proving the formula as soon as the kernels are allowed.

To see this, write $\nu_u,\nu_v,\nu_\Delta$ for the separate and joint orders of $H$ at $E$. The joint order uses $u=v+z$ at the cusp and $u=zv$ at the node, with $z$ fixed and generic. For a term of $\xi$ with kernel $f(w)$ it suffices that
\[
                 \ord_E f\ge b_E+\max(0,-\nu_u,-\nu_\Delta).
\]
Indeed, for the residue at the fixed point, $f(w)$ multiplies a kernel in $v$ of order at least $b_E$ by the first paragraph. For the residue at $w$ it multiplies an additive-coordinate derivative of $H$ evaluated at $u=w$. Differentiation preserves all three lower bounds, acting in the joint coordinates by $\partial_z$ or $z\partial_z$. The separate order in $v$ is already sufficient, and the factor $f(w)$ supplies the two other orders. This works for every derivative at once.
\end{proof}

Consequently two kernels with the same Laurent terms of order below $b_E$ in the outer variable at each end give ordered actions differing by an exact functional after restriction. We will apply this to the two expansions of $(u-v)^n$.

\subsection{The Jacobi identity on the direct limit}

\begin{proposition}\label[proposition]{prop:weak}
The operations below define the indicated weak modules.
\begin{enumerate}
 \item At the cusp $R_p(a)\ell=\ell\,\mathsf L_{x^p}(a)$, $p\in\Z$, are the modes of a right weak $V$-module on $\mathcal E^{\rm cusp}$ in the sense of \cite[(2.12)--(2.14)]{LiReg}.
 \item At the node let $a\in B_h$, $p\in\Z$ and take a representative at orders $(r,s)$. The following left and right modes act on $\mathcal E^{\rm node}$.
 \begin{equation}\label{eq:branchnode}
 \begin{array}{c|cc}
  & g(w)\text{ at }0 & g(w)\text{ at }\infty\\ \hline
  a^{\rm left}_p\ell=-\ell\,\mathsf L_g(a)
    & w^{p+1-h}+O(w^{r+1}) & O(w^{-s-1})\\
  R_p(a)\ell=\ell\,\mathsf L_g(a)
    & O(w^{r+1}) & w^{p+1-h}+O(w^{-s-1})
 \end{array}
 \end{equation}
 They define weak $B$-modules, and the two actions on $\mathcal E^{\rm node}$ commute. For a first-order deformation as in \cref{thm:split}, these actions factor through $V$.
 \item On $\mathcal P$ use \eqref{eq:branchnode} with the fixed action $a\{g\}$ alone and the indicated signs. The two actions are commuting weak $V$-module actions, left at zero and right at infinity.
\end{enumerate}
At the cusp, and on any stable subspace at the node where the right action factors through $V$, this action gives a left weak $V$-module at infinity with modes
\begin{equation}\label{eq:rightleft}
 a_n^{\infty}=(-1)^h
         \sum_{i=0}^h\frac1{i!}R_{2h-n-2-i}(L(1)^ia)
                     \qquad(a\in V_h).
\end{equation}
\end{proposition}

\begin{proof}
\emph{Choice of kernels and truncation.}
The prescribed finite Laurent expansions are attained by multiplying monomials by rational functions which equal $1$ to arbitrarily high order at one end and vanish to arbitrarily high order at the other. Such functions are polynomials in $\phi$ by interpolation at $\phi=0,1$. A difference of two choices for $g$ in \eqref{eq:branchnode} belongs to $J_{r,s}$. Thus independence of choices and compatibility with restriction follow from \cref{lem:chainact}. On $\mathcal P$ this follows directly from the annihilator condition. For the cusp $R_p(a)\ell=0$ for $p\le-r-1$. For the node $a_p^{\rm left}\ell=0$ for $p\ge h+r$ and $R_p(a)\ell=0$ for $p\le h-s-2$. For the vacuum the moving-point action is zero. The fixed residue is $\delta_{p,-1}$ at the cusp. At the node use the residue theorem for $g(w)\,dw/w$ at $0,1,\infty$, with the respective signs in \eqref{eq:branchnode}, to get the same vacuum identity.

\emph{One diagonal residue for all branches.}
For a homogeneous state $a$ write
\[
 \mu_a(u)=\begin{cases}
       1 &\text{at the cusp},\\
       u^{1-\wt a}&\text{at the node}.
 \end{cases}
\]
Thus the mode with index $p$ uses the monomial $\mu_a(u)u^p$ at its own end $E$. At the cusp put $e=1$. At the node take a polynomial $e$ in $\phi$ equal to $1$ at $E$ and $0$ at the other end, to a precision we choose below.

For integers $p,q,n$ put
\begin{equation}\label{eq:auxG}
 G(u,v)=\mu_a(u)\mu_b(v) f(u)g(v)(u-v)^n,\qquad
       f(u)=u^p e(u),\quad g(v)=v^q e(v).
\end{equation}
The diagonal residue on the right of \eqref{eq:ordered} is
\begin{equation}\label{eq:branchdiagonal}
  \sum_{i\ge0} \mu_{a_{n+i}b}(v)\, f^{(i)}(v)g(v)\,a_{n+i}b,
              \qquad f^{(i)}=\partial_v^i f/i! ,
\end{equation}
omitting zero terms. This residue formula holds for arbitrary rational $f,g$ by expansion at a generic point of the diagonal. At the cusp this is Taylor expansion. At the node the ordinary modes reappear because for $h=\wt a$,
\[
 \mu_a(u)Y[a,\log(u/v)]\,du/u
                        =v^{-h}Y(a,(u-v)/v)\,du .
\]
The factor $v^{n+i+1-h}\mu_b(v)$ is exactly $\mu_{a_{n+i}b}(v)$. Only finitely many derivatives occur. Once the two expansions of $e$ are prescribed far enough, this gives $\binom pi$ times mode $p+q-i$ of $a_{n+i}b$ at $E$ and no contribution from the other end.

\emph{Two expansions of one kernel.}
Write $c_{ij},d_{ij}$ for the coefficients of $u^iv^j$ in the two expansions of $u^pv^q(u-v)^n$,
\[
 \begin{array}{rl}
 |v|<|u|\colon &u^{p+n}v^q(1-v/u)^n=\sum_{i,j}c_{ij}u^iv^j ,\\
 |u|<|v|\colon &(-1)^nu^pv^{q+n}(1-u/v)^n=\sum_{i,j}d_{ij}u^iv^j .
 \end{array}
\]
For $\ell\,\mathsf L_v^b\mathsf L_u^a(G)$ expand in the outer variable $v$ at $E$ with $u$ fixed. This uses $c_{ij}$ at zero and $d_{ij}$ at infinity. Leave $\mu_a(u)\mu_b(v)e(u)e(v)$ in place. Keep just the terms with
\begin{equation}\label{eq:keep}
                      \ord_E(\mu_b(v)v^j)<b_E .
\end{equation}
Indeed $j$ tends to $+\infty$ in the first expansion and to $-\infty$ in the second if the series are infinite. For the other order expand in $u$ at $E$ and use the same test with $a,u,i$ in place of $b,v,j$.

Both lists are finite before we choose $e$. Choose it to realize all these mode products and the diagonal terms. This requires only finite precision by the pole order bound of \cref{lem:chainact}. At the opposite end, if present, make both $G$ and every retained term vanish to the required order in the outer variable.

The remainder now has sufficient outer order at every end. By \cref{lem:orderedzero} its contribution is exact after restriction, or zero on the entire fixed module for $\mathcal P$. We may write the full sums of modes since each omitted term kills $\ell$ at the first step.

\emph{Read the products on the functional.}
The outer action on chains acts first on $\ell$. Write $a_i,b_j$ for the left modes at zero. Their two minus signs cancel. Thus the two rows below act on $\ell$ as indicated, with sums over $i,j$.
\begin{equation}\label{eq:expansionorder}
\begin{array}{c|cc}
      & E=0&E=\infty\\ \hline
 \mathsf L_v^b\mathsf L_u^a(G)&
       \sum c_{ij} a_i b_j &\sum d_{ij} R_i(a)R_j(b)\\[2pt]
 \mathsf L_u^a\mathsf L_v^b(G)&
       \sum d_{ij} b_j a_i &\sum c_{ij} R_j(b)R_i(a)
\end{array}
\end{equation}
Equation \eqref{eq:ordered} takes the second row minus the first. At zero the diagonal action has one minus sign by \eqref{eq:branchnode}, so \eqref{eq:branchdiagonal} gives
\[
 \sum_{l\ge0}\binom pl(a_{n+l}b)_{p+q-l}
      =\sum_{i,j}\big(c_{ij}a_i b_j-d_{ij}b_j a_i\big).
\]
This is the component Jacobi identity by the two binomial expansions. At infinity the diagonal action has positive sign. We get the same identity with every product reversed and each mode replaced by $R$, precisely the opposite Jacobi identity.

\emph{Factorization and commutation.}
For a first-order deformation the state $\iota\vac$ acts by zero at both branches. Its nonnegative bracket modes on $B$ vanish, and it acts trivially on the fixed input. By the respective iterate identities all states $(\iota\vac)_{-1}u=\iota\pi u$ act by zero. Thus both actions in this case factor through $V$. The conversion \eqref{eq:rightleft} is \cite[Proposition 2.7]{LiReg}.

For commutation at the node take $n=0$ in \eqref{eq:auxG}, using the interpolants for opposite ends in $f$ and $g$. The kernel already separates and gives the two mode products in \eqref{eq:ordered}. Each of the finitely many coefficients in \eqref{eq:branchdiagonal} now vanishes to arbitrarily high order at both ends, since at each end one factor does. Choosing the precision as above makes the diagonal action zero. Thus the two products agree.
\end{proof}

\begin{remark}
For the action at zero one may keep the order at infinity fixed and take just $\mathcal E^{(s)}=\varinjlim_r\mathcal E_{r,s}$. Indeed the chosen kernels in \eqref{eq:branchnode} for this action are regular at infinity. In \cref{lem:orderedzero} the bound on $\ord_\infty f$ allows $b_\infty$ itself when the separate order in $u$ and the joint order at infinity are nonnegative. In the proof of Jacobi at zero the zeros of $e$ at infinity ensure both conditions. Thus the same proof gives a weak module at zero and the map to $\mathcal E^{\rm node}$ respects the action.
\end{remark}

\section{Finite generation from the cuspidal cubic}\label{sec:cuspidal}

In this section $V$ is any $C_2$-cofinite VOA of CFT type and $M$ any finitely generated weak $V$-module. We allow nonsemisimple $L(0)$ on $M$. In \cite[Proposition 10.6]{VEH2} a finite generation criterion for first chiral homology is given in terms of the associated graded algebra and Poisson homology. Related results for smooth curves of arbitrary genus are formulated in \cite[Theorems 10.1 and 11.3]{Zuevsky} under hypotheses on Koszul homology. For the residue presentation of \cref{sec:residues}, we use only $C_2$-cofiniteness and the weak module at infinity.

\begin{proposition}\label[proposition]{prop:cuspfinite}
Let $V$ be a $C_2$-cofinite VOA of CFT type and $M$ a finitely generated weak $V$-module. Then $\mathcal E^{\rm cusp}=0$. The kernel and cokernel of $d_{1,\mathrm{cusp}}$ on $\cC_{\rm cusp}(V;M)$ are finite-dimensional. The same holds with the restricted relations and kernels at any fixed order $r\ge1$. For each fixed starting presentation there is a higher order at which every functional from that presentation becomes exact. The order is independent of the functional.
\end{proposition}

\begin{proof}
In the transported coordinates, grade a chain by generalized weight for the operator
\[
 D_0(a,x^{-k},b)
   =(\wt a+k-1)(a,x^{-k},b)+(a,x^{-k},L(0)b).
\]
The weight on the target is that of $L(0)$, so $d_1 D_0=L(0)d_1$. The relations are homogeneous, by scaling the variables simultaneously. For the restricted relations each homogeneous component is allowed separately. Indeed the order conditions are invariant under this scaling and the denominators are products of homogeneous linear factors.

We use \cref{thm:twbottom} with $g=1$ twice, for $M$ and for the weak module $\mathcal E^{\rm cusp}$ at infinity. On a weak module $L(0)$ acts locally finitely, and on a finitely generated one the sum of the generalized weight spaces of real part at most any given number is finite-dimensional. In fact the strictly decreasing mode degrees in a surviving word on a fixed generator are bounded below by truncation of the last letter. A bound on their sum then leaves only finitely many words. Apply this first to powers of $L(0)$ and then to generalized eigenvectors as generators. Thus all the chain gradings here have finite pieces and are bounded below in real part.

\emph{A common order for all cycles.}
Fix the full presentation or one restricted order $r$. Let $P$ be its space of chains modulo relations, $Z=\ker d_{1,\mathrm{cusp}}$ in $P$, and $P_{\ge l}$ the span of classes with pole order $k\ge l$. We claim that for some sufficiently large integer $l\ge2$ the quotient map induces an injection
\begin{equation}\label{eq:cyclequotient}
                        Z\ \lhook\joinrel\longrightarrow\ P/P_{\ge l}.
\end{equation}

Suppose $Z\cap P_{\ge l}\ne0$ for every large $l$. This intersection is stable under $D_0$, so it contains an eigenvector $z_l$ by local finiteness. Its eigenvalue $\lambda_l$ has real part at least $l-1$ plus a fixed lower bound for the real parts of weights of $M$. Pass to a subsequence with distinct eigenvalues. The $z_l$ are independent, so there is a single linear functional $\ell$ on $P$ with $\ell(z_l)=1$ for all of them.

Now restrict $\ell$ to obtain $[\ell]\in\mathcal E^{\rm cusp}$. On this weak module $L(0)=R_1(\omega)$ acts by precomposition with $D_0$. Indeed in \eqref{eq:action1} the term $(Ta,x^{1-k},b)$ is $(k-1)(a,x^{-k},b)$ by translation after increasing the order by one. By local finiteness again, there is a nonzero polynomial $p$ with $p(L(0))[\ell]=0$. Thus $\ell\,p(D_0)$ vanishes on all cycles at some sufficiently high order. Each $z_l$ for large $l$ has such a representative, since restricting the kernels leaves the map to $M$ unchanged. Hence
\[
                 0=\ell\big(p(D_0)z_l\big)=p(\lambda_l)
\]
for infinitely many distinct $\lambda_l$, a contradiction.

Every cycle in the presentation with kernels $x^{-l}\C[x^{-1}]$ maps into $Z\cap P_{\ge l}=0$. Thus every functional on $P$ becomes exact at that same order. Taking all initial orders $r$ also gives $\mathcal E^{\rm cusp}=0$.

\emph{The finite quotient.}
For each remaining allowed $k<l$ use \eqref{eq:d2} with the two kernels
\[
                  x^{-k}y^{-l},\qquad (x-y)^{-l}y^{-k}.
\]
In the full presentation $k=0$ is allowed. In the restricted one $k,l\ge r+1$ give the three required orders. For the first kernel the last two terms leave pole orders $l$ and $k+l+j$, $j\ge0$. For the second the first two leave orders $l+j$ and $k+l+j$. Modulo $P_{\ge l}$ this gives
\[
                   (a,x^{-k},u_{-l}b)=0,\qquad (a_{-l}u,y^{-k},b)=0 .
\]
Thus each of the finitely many remaining kernel powers contributes a quotient of
\[
  V/C_l(V)\otimes M/C_l(M),\qquad
 C_l(N)=\operatorname{span}\{a_{-l}u\mid a\in V,\ u\in N\}.
\]
Both factors are finite-dimensional. In the increasing index ordering of \cref{lem:gaps}, translation lets us keep only first indices greater than $-l$ modulo $C_l$, and the last index is bounded above by truncation. This proves finiteness of the kernel. The image of $d_{1,\mathrm{cusp}}$ contains $C_l(M)$, proving finiteness of the cokernel as well.
\end{proof}

\begin{proposition}\label[proposition]{prop:finiteA}
For any $C_2$-cofinite VOA $V$ of CFT type and finitely generated weak $V$-module $M$, the kernel $\cH(V;M)$ and the cokernel of $d_1$ are finitely generated over $A=\C[E_4,E_6]$. Moreover, $\cC(V;M)$ is a direct sum of a graded free $A$-module and a finitely generated graded $A$-module.
\end{proposition}

\begin{proof}
Use generalized bracket weights for the inputs and weight $l$ for $P_l$, weight one for $Z$ and the usual weights for modular forms. The degree on $\cC_1$ is the sum of the two state weights and the kernel weight minus one. The degree on a two-variable expression \eqref{eq:d2} is the analogous sum minus two. Laurent coefficients of the kernels are homogeneous with these conventions, so all relations are graded, as is $d_1$. Real parts of degrees are bounded below, with only finitely many degrees below any bound. Reduction of $\cC(V;M)$ modulo $A_+=(E_4,E_6)$ gives the cuspidal presentation by construction.

At the cusp choose homogeneous chains $\bar x_i$ whose images under the differential $\bar d$ form a basis of its image. Complete these images to a homogeneous basis of $M$ by $u_1,\ldots,u_a$. Only finitely many $u_j$ are needed by \cref{prop:cuspfinite}. Lift the $\bar x_i$ homogeneously to $x_i\in\cC(V;M)$. Then
\[
                 d_1x_i,\quad 1\otimes u_j
\]
form an $A$-basis of $A\otimes M$. Relative to the constant basis lifted from $M$ the change is triangular with diagonal one. Each correction has positive modular weight and hence lowers the state weight by at least four. The inverse therefore takes only finitely many steps on each vector.

Split off the first part of this basis. With $F=\bigoplus_j A(1\otimes u_j)$ we have
\[
        \cC(V;M)=\left(\bigoplus_i A x_i\right)\oplus d_1^{-1}(F).
\]
Indeed subtracting a unique linear combination of the $x_i$ puts the image of any chain in $F$. Modulo $A_+$ the first summand maps isomorphically onto $\operatorname{im}\bar d$, while the second maps into its chosen complement. The reduced image of the second summand lies both in $\operatorname{im}\bar d$ and in its complement, so it is zero. The second summand therefore reduces precisely to $\ker\bar d$, which is finite-dimensional by \cref{prop:cuspfinite}.

Homogeneous lifts in this summand of a basis of $\ker\bar d$ generate it by descent in degree, since $A_+$ has positive weights. It contains $\ker d_1$, which is therefore finite over the Noetherian ring $A$. The cokernel is a quotient of $F$.
\end{proof}

\begin{remark}\label[remark]{rem:splitreduction}
A cycle at the cusp lifts to a chain with image in $F$. It need not lift to a cycle. For instance multiplication by $E_4$ on $A$ has zero kernel but reduces to the zero map modulo $A_+$.
\end{remark}

For the cokernel there is a weaker hypothesis. Put $R_M=M/C_2(M)$, where $C_2(M)$ is spanned by $a_{-2}b$ for $a\in V$, $b\in M$. We use the Poisson module over $R_V$ with multiplication and bracket induced by $a_{-1}$ and $a_0$. Write
\[
       \operatorname{HP}_0(R_V,R_M)=R_M/\{R_V,R_M\}.
\]
Here and below a span is understood. In the vacuum case Shan, Yan and Zhu \cite[Propositions 3.4 and 5.2]{SYZell} identify the cuspidal and nodal coinvariants and prove finite generation over $A$ for quasi-lisse VOAs. We give the condition at the cusp with a module insertion.

\begin{proposition}\label[proposition]{prop:poissoncusp}
Let $V$ be a VOA of CFT type and $M$ a grading-restricted generalized module with real parts of weights bounded below. The cokernel of $d_1$ is finite over $A$ if and only if $\operatorname{HP}_0(R_V,R_M)$ is finite-dimensional. Its minimum number of generators in that case is the dimension of this space. Homogeneous lifts of a basis of the cuspidal fiber give homogeneous generators, using the bracket grading.

A sufficient condition is that $V$ be strongly finitely generated, that $R_M$ be finite over $R_V$, and that the reduced support of $R_M$ have finitely many symplectic leaves. In particular it suffices that $V$ be quasi-lisse and $M$ be $C_1$-cofinite in the sense that $M/\operatorname{span}\{a_{-1}b\mid a\in V_{>0},\, b\in M\}$ is finite-dimensional.
\end{proposition}

\begin{proof}
In the coordinates of \cref{sec:special} the cokernel modulo $A_+$ is exactly
\[
                  M\big/\big(C_2(M)+\operatorname{span}\{a_0 b\}\big).
\]
Indeed the kernel $1$ gives $a_0$ and all the other kernels give $a_{-l}$ for $l\ge2$. For the coordinate change take $D=\mathcal U(1)(2\pi i)^{-L(0)}$ on $V$ and $M$ in the notation of \cref{sec:torusmodules}. Then
\[
           D Y_M(a,x)D^{-1}=Y_M(e^{xL(0)}Da,e^x-1)
\]
by \cite[(1.5)]{HTor}. The same conjugation calculation works on generalized weight spaces. Indeed $D$ is the exponential of positive modes after rescaling, finite on each vector. Their commutators with the field use only the ordinary Virasoro actions on $a\in V$. Thus we may use ordinary modes here. The products on $R_M$ satisfy the Poisson module rules by applying the commutator and iterate formulas modulo modes of index $\le-2$. In particular $(a_{-1}u)_0$ acts there by $a_{-1}u_0+u_{-1}a_0$. This proves the fiber assertion. Homogeneous lifts of a basis generate the cokernel by descent in weight, since terms in $A_+$ lower the necessary state weights by at least four. Every generating set must span the fiber.

For the sufficient condition, the annihilator $I$ of $R_M$ is a Poisson ideal by the module Leibniz rule. The bracket of $I^2$ with $R_M$ vanishes by the rule in the other argument. Thus $R_M$ is a coherent Poisson module over the finite type algebra $R_V/I^2$. Its zeroth Poisson homology is unchanged, and is finite-dimensional by \cite[Theorem 1.1 and Section 3.4]{ESpoisson}. In the last case $R_M/(R_V)_{>0}R_M$ is finite-dimensional by hypothesis, so descent in weight gives the required finite generation. The support is a closed Poisson subset and hence a union of leaves.
\end{proof}


\section{Traces and restricted products at the node}\label{sec:traces}

We return to a strongly rational $V$. We first describe the functionals annihilating sufficiently restricted products. The vacuum summand in this description will turn certain functionals into states of $V$. We then extract a functional at the node from a two-point trace. This step follows the method of Han \cite[Section 3]{Han}. We give the details of the extraction, including the case of several simple modules. The conformal weights of nonvacuum modules may be negative.

\subsection{Restricted products and the regular representation}

Let $M^i$, $0\le i<d$, represent the simple modules of the strongly rational VOA $V$, with $M^0=V$. Write $h_i$ for the lowest weight, $M^i(l)$ for the space of weight $h_i+l$ and $D_i=M^i(0)$. The fixed input in the proof of \cref{thm:split} is $V$. We allow any simple module $M$ here so that the same argument will apply to module coefficients in \ref{sec:coeff}. For the spaces $\cR_{r,s}(M)$ of \cref{sec:branches} write
\[
 \cR^{(s)}(M)=\bigcup_{r\ge0}\cR_{r,s}(M),\qquad
 \cR_r=\cR_{r,0}(V),\qquad \cR=\cR^{(0)}(V).
\]

Omit $(M)$ when $M=V$. For an intertwining operator $\mathcal Y$ of type $\binom{M^j}{M\,M^i}$ put
\begin{equation}\label{eq:Qdef}
 Q_{\mathcal Y}(u,\lambda)(b)=\langle\lambda,\mathcal Y(b,1)u\rangle
   \qquad(u\in M^i,\ \lambda\in(M^j)',\ b\in M).
\end{equation}
The evaluation at $1$ uses a single mode for homogeneous entries, with $\log 1=0$. For $M=V$ we have just the module fields, and we write $Q^i$ for $Q_{Y_{M^i}}$.

For $a\in V_m$ and $F$ rational with possible poles at $0,1,\infty$ write
\begin{align}
 a(F)&=\Res_{w=1}F(w)Y_M(a,w-1)\,dw,\label{eq:ordinarykernel}\\
 a\langle F\rangle&=\sum_p [w^p]_0 F(w)\,a_p,\qquad
 a\langle F\rangle_\infty=\sum_p [w^p]_\infty F(w)\,a_p,\notag
\end{align}
using the first sum on a module vector and the second by precomposition on a restricted dual vector. Both act finitely.

Take $W=M'$ and a nonzero intertwining operator $\mathcal I$ of type $\binom{V}{M\,W}$, unique up to scale by duality. For $M=V$ take $W=V$ and $\mathcal I=Y$. Let $\vac^*$ denote the vacuum coefficient on $V$ and put $Q_u=Q_{\mathcal I}(u,\vac^*)$, so $Q_{\vac}=\vac^*$ in the vacuum case. We will use a linear map $\mathfrak p:\cR^{(s)}(M)\to W$ with $\mathfrak p Q_u=u$ and the following two properties. For $p\in\cR^{(s)}(M)$, $a\in V_m$ and $F$ regular off $1$ in the affine line with $F(w)=O(w^{m-2-s})$ at infinity,
\begin{equation}\label{eq:ptrans}
 \mathfrak p(-p\,a(F))=a\langle F\rangle\mathfrak p(p),\qquad
 \mathfrak p(-pT_M)=T_W\mathfrak p(p),
\end{equation}
where $T_M,T_W$ are the Virasoro translations.

\emph{The vacuum input.}
For \cref{thm:split} take $M=W=V$. We need \eqref{eq:ptrans} and only the normalization $\mathfrak p(\vac^*)=\vac$. These follow directly from the branch actions. Indeed $\vac^*\in\cR_{0,0}(V)$, since for $b\in V_l$ the expression
\[
        F(w)\vac^*Y(a,w-1)b,\qquad F=w^{m-1}f,\quad f\in J_{0,0},
\]
is a multiple of $F(w)(w-1)^{-m-l}$. This is regular at zero and $O(w^{-2})$ at infinity. Its residue at $1$ vanishes. At these orders the two translations are obtained from $\omega$ with multiplicative kernels $w^{-1},w$ by \cref{eq:branchnode,eq:rightleft}. The ordinary kernels are $1,w^2$, respectively, giving
\[
 L(-1)^{\rm left}\vac^*=-\vac^*T=0,\qquad
 L(-1)^\infty\vac^*=\vac^*(T+2H+L(1))=0
\]
by $L(1)V_1=0$. Thus $\vac^*$ is a vacuum vector for both actions by \eqref{eq:vactrans}.

At zero it gives an embedding of $V$ in $\bigcup_{r,s}\cR_{r,s}(V)$, which has a module retraction $p_0$ by regularity. Put $\mathfrak p=p_0\Pi^\infty$, where $\Pi^\infty$ projects onto weight zero in the vacuum isotypic summand at infinity, killing the other summands. The projection commutes with the action at zero and fixes $\vac^*$. For the first identity in \eqref{eq:ptrans}, $w^{1-m}F$ vanishes to order at least $s+1$ at infinity, so only the action at zero contributes. For the second,
\[
              -pT=L(-1)^{\rm left}p-L(1)^\infty p .
\]
The last term projects to zero since $L(1)V_1=0$ on each vacuum copy. Both precompositions preserve $\cR^{(s)}(V)$ by \cref{lem:chainact}.

\emph{The full space of matrix coefficients.}
We give the full calculation for later use with module coefficients in \ref{sec:coeff} and at the node in \ref{sec:nodevanishing}. For \cref{thm:split} one can pass directly to \cref{lem:separateE}.

\begin{lemma}\label[lemma]{lem:regular}
For a regular VOA $V$ of CFT type and a simple module $M$, let $M^i$ run over the simple modules and let $\mathcal I_{Mi}^j$ be the space of intertwining operators of type $\binom{M^j}{M\,M^i}$. For integers $r,s\ge0$ the maps \eqref{eq:Qdef} give an isomorphism
\begin{equation}\label{eq:regular}
 \bigoplus_{i,j}\mathcal I_{Mi}^j\otimes
     \bigg(\bigoplus_{k=0}^r M^i(k)\bigg)\otimes
     \bigg(\bigoplus_{l=0}^s(M^j)'(l)\bigg)
           \xrightarrow{\ \sim\ }\cR_{r,s}(M).
\end{equation}
With $S_M=L_M(-1)+L_M(0)$ we have
\begin{align}
 -Q_{\mathcal Y}(u,\lambda)\,a(F)
    &=Q_{\mathcal Y}(a\langle F\rangle u,\lambda)
          -Q_{\mathcal Y}(u,\lambda a\langle F\rangle_\infty),\label{eq:Qtranspose}\\
 -Q_{\mathcal Y}(u,\lambda)\,S_M&=(h_i+k-h_j-l)Q_{\mathcal Y}(u,\lambda)
                               \label{eq:QS}
\end{align}
for $u,\lambda$ of levels $k,l$, respectively.
\end{lemma}

\begin{proof}
This is the level truncation of Li's regular representation. Compare \cite[Theorem 4.14]{LiReg} and \cite[Proposition 3.5]{LiBim}. We give a direct proof to identify both actions in our coordinates. The main observation is that evaluation at $1$ loses no information. The weights recover the power of the variable, and the three residues in \eqref{eq:Qtranspose} recover Jacobi.

\emph{Which maps intertwine both actions?}
By \cref{prop:weak} we have commuting actions at zero and infinity on $\mathcal P=\bigcup_{r,s}\cR_{r,s}(M)$. By regularity this space is a direct sum, with multiplicities, of $M^i\otimes(M^j)'$. Indeed decompose first at zero. The commuting action at infinity on each multiplicity space is weak, since truncation on a map from $M^i$ can be checked on a single cyclic generator. Decompose again at infinity, using \eqref{eq:rightleft}.

A linear map $P:M^i\otimes(M^j)'\to\mathcal P$ intertwines both actions precisely when it satisfies \eqref{eq:Qtranspose} in place of $Q_{\mathcal Y}$. Indeed the ordinary kernel $F$ corresponds to $g=w^{1-m}F$, and the two finite Laurent expansions needed on a vector can be prescribed independently by interpolation as in \cref{prop:weak}. On the restricted dual the right modes are $\lambda\mapsto\lambda a_p$.

\emph{Recovering the variable.}
Given $P$, define on homogeneous inputs
\[
 \langle\lambda,\mathcal Y(b,z)u\rangle
       =z^e P(u,\lambda)(b),\qquad e=\wt\lambda-\wt b-\wt u .
\]
This defines a lower truncated field by the grading of $M^j$ and finite dimensionality of its weight spaces. The formula is forced for any intertwining operator by the $L(0)$ identity.

It suffices to test \eqref{eq:Qtranspose} on $F=w^p(w-1)^n$, $p,n\in\Z$, since these span the allowed rational functions. Multiply by $z^{e+p+n+1-m}$ and use the displayed definition. The result is
\begin{align*}
 &\Res_x (z+x)^p x^n
        \langle\lambda,\mathcal Y(Y_M(a,x)b,z)u\rangle\\
 &\quad=\Res_w w^p(w-z)^n
      \langle\lambda,Y_{M^j}(a,w)\mathcal Y(b,z)u\rangle\\
 &\qquad-\Res_w w^p(-z+w)^n
      \langle\lambda,\mathcal Y(b,z)Y_{M^i}(a,w)u\rangle .
\end{align*}
Expand each binomial in its second summand. For instance, the iterate term of index $i$ has powers $z^{p-i}$ from the binomial and $z^{e+n+i+1-m}$ from the field. These identities for all $p,n$ are precisely the coefficients of Jacobi. Taking $a=\omega$, $F=w$ also gives \eqref{eq:QS} and hence $P(u,\lambda)(T_M b)=eP(u,\lambda)(b)$, the derivative identity.

This calculation works in both directions. Starting from an intertwining operator, the common power cancels, giving \eqref{eq:Qtranspose}. For $F=w^{m-1}f$ with $f\in J_{r,s}$ its two end terms vanish when $k\le r$, $l\le s$. Thus $Q_{\mathcal Y}$ takes values in $\mathcal P$ and intertwines both actions. Starting from a map intertwining the actions, we have constructed its unique inverse image $\mathcal Y$.

\emph{The level bounds.}
Every element of $\cR_{r,s}(M)$ is killed by the modes at zero of degree below $-r$ and by those at infinity of degree below $-s$, by \cref{eq:branchnode,eq:rightleft}. On a simple module the common kernel of the modes of degree below $-r$ is exactly the sum of levels through $r$. Indeed a nonzero vector at level $k>r$ can be sent nontrivially to the top by a single mode of degree $-k$ by simplicity and \eqref{eq:singlemode}. This test applies to each homogeneous component separately, since a homogeneous mode shifts all weights by the same amount. Applying it in each factor gives exactly \eqref{eq:regular}.
\end{proof}

For later use, read \eqref{eq:regular} with $M=V$ as a statement about matrices. As $a$ varies over $V$, the entries of $Y_{M^i}(a,1)$ from levels $0,\ldots,r$ to levels $0,\ldots,s$ can be prescribed arbitrarily, for all $i$ at once. Indeed these finitely many entries are linearly independent functionals on $V$ by injectivity. In particular we may prescribe the diagonal blocks $o(a)$ independently on any finite set of levels. In \cref{lem:densitytwo} we will need a bound on the weights of $a$.

\emph{The projection for a general input.}
Return to strongly rational $V$ and put $W=M^\prime$ as above. In \eqref{eq:regular} project to the summand with factors $W,V'$ and evaluate $V'$ on $\vac$, using $\mathcal I$ as basis in the multiplicity space. This gives $\mathfrak p Q_u=u$. The first identity in \eqref{eq:ptrans} follows because the infinity term in \eqref{eq:Qtranspose} vanishes by the growth bound. In the second, taking $a=\omega$, $F=1$ gives the extra term $-Q_{\mathcal Y}(u,\lambda L(-1))$. This term stays in $\cR^{(s)}(M)$ and projects to zero since $T\vac=0$.

\subsection{The coefficient of \texorpdfstring{$E_2$}{E2}}

Let $A_*=A_{(E_4-1,E_6-1)}$ and use a subscript $*$ for evaluation at $(1,1)$. Fourier expansion embeds $A_*$ into $R=\C[[q]]$ by the algebraic independence of $E_4,E_6$ \cite[Proposition 4]{Zag}. Write $A_j(a)=a_{\wt a-1+j}$ on homogeneous inputs and extend linearly. For a degree-zero operator $C$ on $V$ set
\[
 \tau_q(C)=\frac{\tr_V C q^H}{\tr_V q^H},
       \qquad \varphi_q(a)=\tau_q(o(a)).
\]
The constant coefficient of $\varphi_q(a)$ is $\vac^*(a)$. Our immediate aim is to extract this number from a term $(E_2/12)\varphi_q(a)$ in a sum of traces.

\begin{lemma}\label[lemma]{lem:separateE}
Let $f_j,g_j$ be meromorphic functions on $\HH$ for finitely many nonnegative integers $j$. We use just two transformation laws of weight $j$. For some common integer $N>0$ assume that each of $h=f_j$ and $h=g_j$ satisfies
\[
       h(\tau+N)=h(\tau),\qquad
       h\left(\frac{\tau}{1+N\tau}\right)=(1+N\tau)^j h(\tau).
\]
This holds in particular for modular forms on $\Gamma(N)$. If
\[
                     \sum_j f_j+(E_2/12)\sum_j g_j=0 ,
\]
then every $f_j,g_j$ vanishes.
\end{lemma}

\begin{proof}
Fix a generic $\tau$. Evaluate at $(\tau+u)/X$ with $X=1+m(\tau+u)$, where $u\in N\Z$ and $m=\pm N$. The two signs use the second transformation and its inverse. Logarithmic differentiation of the transformation of $\Delta$ gives the extra term $mX/(2\pi i)$ below. Thus
\[
       \sum_j X^j f_j(\tau)+
          \left(X^2\frac{E_2(\tau)}{12}+\frac{mX}{2\pi i}\right)
                                      \sum_j X^j g_j(\tau)=0 .
\]
For each sign this is a polynomial identity in $X$, since $u$ varies. Subtract the two polynomials to get $\sum_j X^j g_j(\tau)=0$, then $\sum_j X^j f_j(\tau)=0$.
\end{proof}

Take $N$ clearing the denominators of all $h_i-c/24$. On the column of one-point traces of a state of bracket weight $j$, translation by $N$ acts trivially. So does its conjugate by inversion, with the weight-$j$ slash action, by \cite[Theorems 5.4 and 10.1]{DLM} for the two identity automorphisms. Concretely the second matrix in the lemma is the conjugate of translation by $-N$,
\[
       \begin{pmatrix}1&0\\N&1\end{pmatrix}=\sh\,\tht^{-N}\sh^{-1}.
\]
Thus the quotient $Z_V(a,\tau)/\chi_V(\tau)$ satisfies both laws for $a$ of bracket weight $j$, since the denominator has weight zero.

Let $\mathcal M\subset R$ be the $A_*$-span of the $\varphi_q(a)$, $a\in V$. Clearing the denominators from $A_*$ and separating the bracket weights, \cref{lem:separateE} gives a well-defined $A_*$-linear map

\begin{equation}\label{eq:extract}
 \mathfrak e_q:\mathcal M+(E_2/12)\mathcal M\longrightarrow R,\qquad
                r+(E_2/12)s\longmapsto s .
\end{equation}
Write $\mathfrak e=[q^0]\mathfrak e_q$. We will need the whole series $\mathfrak e_q$ to extend the constant term across the extra relations that can arise at $q=0$.

\emph{General traces.}
For \cref{thm:split} one can now pass to \cref{sec:connection}. We will apply \eqref{eq:extract} only to the scalar insertion in \eqref{eq:Tscalar}. The following computation gives the values at arbitrary insertions and will also be used for derivations.

For an elliptic kernel $f\in\cF_1$ let $f_j^{\rm out}$ and $f_j^{\rm in}$ denote its coefficients of $w^j$ in $1<|w|<|q|^{-1}$ and $|q|<|w|<1$, respectively. Use the same notation for $fk$. We use the trace calculation of \cite[Lemma 3.2]{Han}.

\begin{lemma}\label[lemma]{lem:extract}
Let $V$ be strongly rational. For $a,b\in V$ and $f\in\cF_1$,
\begin{align}
 \varphi_q(a\{f\}b)&=0,\label{eq:qward}\\
 U_q(a,f,b):=\sum_{j\in\Z}f_j^{\rm out}
        \tau_q(A_j(a)A_{-j}(b))
    &=-\varphi_q(a\{fK\}b)+(E_2/12)\varphi_q(a\{xf\}b).\label{eq:Uq}
\end{align}
In particular
\begin{equation}\label{eq:Ustar}
 \mathfrak e(U_q(a,f,b))=
 U(a,f_*,b):=\vac^*\Res_x x f_*(e^x)Y[a,x]b .
\end{equation}
The notation $f_*(e^x)$ uses the rational kernel in the multiplicative coordinate after specialization. 
\end{lemma}

\begin{proof}
For any rational $h(w)$ with possible poles only at $0,1,\infty$, the component Jacobi identity gives
\begin{equation}\label{eq:han}
 o(a\{h\}b)=
 \sum_{j\in\Z}\big(h_j^{\rm out}A_j(a)A_{-j}(b)
                 -h_j^{\rm in}A_{-j}(b)A_j(a)\big).
\end{equation}
By partial fractions it suffices to use $h=w^l(w-1)^s$ with $l,s\in\Z$. For such a monomial $w^l(w-1)^s$, \eqref{eq:han} is the component identity with indices $\wt a+l-1,s,\wt b-l-s-1$ in the order of \cite[(2.1)]{Shen}. Equivalently take the difference of the outside and inside expansions at $w=1$ and use associativity. The identity applies coefficientwise to $h=f$ and $h=fk$, by \eqref{eq:k} and the definitions. At fixed $q$-order and fixed level all sums are finite by truncation.

Cyclicity gives $\tau_q(A_{-j}(b)A_j(a))=q^j\tau_q(A_j(a)A_{-j}(b))$.
By ellipticity $f^{\rm in}(qw)=f^{\rm out}(w)$, and \eqref{eq:k} gives
$k^{\rm in}(qw)=k^{\rm out}(w)+1$. For positive $j$ the outside coefficients of $f$ and $fk$ are divisible by $q^j$, and for negative $j$ the rightmost $A_{-j}(b)$ kills the levels below $-j$. Thus taking the trace in \eqref{eq:han} is legitimate coefficientwise. The two choices of $h$ give \eqref{eq:qward} and
$U_q=-\varphi_q(a\{fk\}b)$, respectively. Substitution of \eqref{eq:KP} proves \eqref{eq:Uq}. The two residues on its right have coefficients in $A$, so \eqref{eq:Ustar} follows.
\end{proof}
\section{Specialization of the extension trace}\label{sec:connection}

For the splitting problem we need a functional on the chains of $B$ with prescribed values only on $(\mathbf e,f,b)$. The field of $\mathbf e$ on $B$ is multiplication by $\e$. Its off-diagonal entry is the identity. Thus in the trace of \eqref{eq:Tq} below we will only have to take a constant term of $f$ to obtain
\[
       \big(c_0(f)+(E_2/12)c_2(f)\big)\varphi_q(b)
        \ \ \xrightarrow{\ \mathfrak e_q\ }\ \ c_2(f)\varphi_q(b)
        \ \ \xrightarrow{\ [q^0]\ }\ \ c_2(f_*)\vac^*(b).
\]
Here $c_0,c_2$ are the coefficients of $1,P_2$ in the basis of $\cF_1$. The difficulty is that $\mathfrak e_q$ need not be defined on the trace of a general chain. On the kernel of reduction, generated by the ideal chains, we can apply $\mathfrak e_q$ to the trace. We extend the resulting map to all chains after multiplication by a common factor $q^n$. The coefficient of $q^n$ then recovers the desired constant term on the kernel. We also record the full prescription \eqref{eq:Ustar} on the ideal.

Write $\cC(B)_R=\cC(B)\otimes_A R$, with $R=\C[[q]]$, and similarly for other modules.

\subsection{The trace on an extension}

Following \cite[Section 9]{VEH2} we take the trace of the off-diagonal entry of the fields on an extension. We give the calculation with module coefficients so that it also applies in \ref{sec:coeff}. For \cref{thm:split} take $M=W=V$ and $\mathcal I=Y$ throughout.

Let $V$ be strongly rational, $M$ a simple module of integral lowest weight $h$, $W=M'$ and $\mathcal I$ as in \eqref{eq:ptrans}. Let $B$ be a graded square-zero extension of $V$ by $W$ with the conformal grading and translation on the ideal. Thus with $\iota:W\to B$ the inclusion we have
\begin{equation}\label{eq:coeffop}
 Y_B(a,z)\iota u=\iota Y_W(\pi a,z)u,\qquad
 Y_B(\iota u,z)a=\iota Y^{\rm op}(u,z)\pi a,\qquad
 Y^{\rm op}(u,z)d=e^{zT_W}Y_W(d,-z)u .
\end{equation}
Write $M_a^L(w)=Y_L(w^H a,w)$ on a $V$-module $L$ and $I_b(t)=\mathcal I(t^{H_M}b,t)$. Split $B$ as a graded vector space into $\iota W$ and a lift of $V$, and put
\[
 Y_B(w^{H_B}a,w)=
 \begin{pmatrix}
  M_{\pi a}^{W}(w)&\Sigma_a(w)\\
  0&M_{\pi a}^{V}(w)
 \end{pmatrix}.
\]
For the expansion $|q|<|w|<1$ use the constant Laurent coefficient
\begin{equation}\label{eq:Tq}
 \mathcal T_q(a,f,b)=\operatorname{CT}_w
       f(\log w)\,\tau_q\big(I_b(1)\Sigma_a(w)\big),
\end{equation}
where $\tau_q$ takes the normalized trace on $V$ after projection to degree zero. In particular $\Sigma_{\iota u}(w)=Y^{\rm op}(w^{H_W}u,w)$.

\begin{lemma}\label[lemma]{lem:mixtrace}
For $B,M,W,\mathcal I$ as above and any graded vector space splitting, the functional \eqref{eq:Tq} is $A$-linear on $\cC(B;M)$ with values in $R$. For $M=W=V$ it gives $\mathcal T_q(\iota a,f,b)=U_q(a,f,b)$. If $D:V\to W$ is a degree-preserving derivation, then
\begin{equation}\label{eq:traceder}
 \tau_q\big(I_{a\{f\}b}(1)D\big)
   =\operatorname{CT}_w f(\log w)\,
       \tau_q\big(I_b(1)Y^{\rm op}(w^{H_W}Da,w)\big).
\end{equation}
Identity \eqref{eq:traceder} uses only $V,M,W,\mathcal I,D$.
\end{lemma}

\begin{proof}
Translation follows from $w\partial_w\Sigma_a(w)=\Sigma_{(T_B+H_B)a}(w)$. For \eqref{eq:d2} use variables $u,v,t$ for $a,d\in B$ and $b\in M$, putting $x=\log(u/t)$, $y=\log(v/t)$. Each ordered product below denotes the constant term in $u,v,t$ of its normalized trace times $F(x,y)$, expanded with absolute values decreasing in the displayed order and the last greater than $|q|$ times the first. The common scaling degree is zero.

Indeed at $q$-degree $s$ in $F$, a monomial with exponents $j_1,j_2,j_3$ in the displayed order satisfies
\[
 j_1+j_2+j_3=0,\qquad j_1\le s,\qquad j_1+j_2\le s.
\]
In \eqref{eq:k} the degree-zero expansions use nonnegative powers of the ratio of a smaller variable to a larger one. Each reversed power $l>0$ costs at least $l$ in $q$-degree. The bounds persist under logarithmic differentiation and products, and the logarithms cancel in $Z$. In the trace on $V_L$ the intermediate weights $L+j_1$ and $L+j_1+j_2$ are at least $\min(0,h)$, leaving only finitely many triples. The two-field calculation uses just the first partial sum, and the normalization divides by a unit series.

Suppress $\pi$ and write $I=I_b(t)$. The three terms of \eqref{eq:d2}, with signs, give
\begin{align*}
 &M_d^V I\Sigma_a-I M_d^W\Sigma_a,\\
 &-M_a^V I\Sigma_d+I M_a^W\Sigma_d,\\
 &-I M_a^W\Sigma_d-I\Sigma_a M_d^V+I M_d^W\Sigma_a+I\Sigma_d M_a^V .
\end{align*}
The first two lines use the intertwining operator Jacobi identity. The third uses the off-diagonal entry of the Jacobi identity on $B$. For instance in the diagonal residue set $u=ve^z$, so that
\[
 Y_B(u^{H_B}a,u-v)v^{H_B}d=v^{H_B}Y[a,z]d,\qquad du/u=dz .
\]
At fixed $q$-degree the kernel is rational with denominators products of powers of the variables and their differences. Expand the factors involving the spectator, either outermost or innermost, in the corresponding ratios. For each spectator power only finitely many terms occur since these expansions run in one direction. The remaining terms are Laurent monomials in the adjacent variables times integral powers of their difference. Thus the differences of ordered expansions are precisely the component Jacobi identities, as in \eqref{eq:han}.

Cycling a leftmost $M_a^V(u)$ to the right replaces $u$ by $qu$ in the field, or equivalently $u$ by $q^{-1}u$ in the kernel. To see the reindexing, let $u^{j_1}$ be the kernel power of this first variable. The corresponding field mode lowers weight by $j_1$, so the new trace starts at $L+j_1$ in place of $L$. At the same time the kernel degree in $q$ changes from $s$ to $s-j_1\ge0$. The total degree is unchanged. Ellipticity gives the expansion for the new order. After cancelling the terms containing $M_d^W$ or $M_a^W$, the remaining pairs cancel by this cyclic permutation. The same cycling for two factors gives $U_q$ on the ideal in the vacuum case by \eqref{eq:Uq}. 

For any degree-preserving $D:V\to W$, apply \eqref{eq:han} with $\mathcal I$ at the fixed point and $D$ on the right. Cycling the outside product $M_a^V I D$ to the inside gives
\[
 \tau_q\big(I_{a\{f\}b}(1)D\big)
   =\operatorname{CT}_w f(\log w)\,
       \tau_q\big(I_b(1)(D M_a^V(w)-M_a^W(w)D)\big)
       \qquad(a\in V).
\]
For a derivation the difference in parentheses is $Y^{\rm op}(w^{H_W}Da,w)$, proving \eqref{eq:traceder}.

This calculation also describes the dependence on the splitting. Replacing a graded lift of $V$ by its sum with $\iota D$ adds $M_{\pi a}^W D-D M_{\pi a}^V$ to $\Sigma_a$ for $a\in B$. Thus the trace changes by $-\tau_q(I_{(\pi a)\{f\}b}(1)D)$, which factors through $d_1$. In particular its values on ideal chains are independent of the lift.
\end{proof}

\subsection{One denominator for all chains}

Take $B$ as in \cref{thm:split}, with $M=W=V$. Over $A$ put
\[
        P=\cC(B),\qquad
        K=\ker\big(\Pi:P\longrightarrow\cC(V)\big).
\]
The map is surjective. The ideal chains $(\iota a,f,b)$ generate $K$, since each relation on the target lifts by lifting the moving inputs in \eqref{eq:partial} and \eqref{eq:d2}.

\emph{One moving state suffices.}
Take a lift $\hat a\in B$ of $a$ and apply \eqref{eq:d2} to $\hat a,\mathbf e,b$ with kernel $Z(x,y)f(y)$. The first term vanishes since $\pi\mathbf e=0$. At $x=y$ the residue of $Z$ is one and $Y[\hat a,z]\mathbf e$ is regular with constant term $\iota a$. Thus
\begin{equation}\label{eq:unitkernel}
     (\iota a,f,b)=-\Res_x(\mathbf e,Z(x,y)f(y),Y[a,x]b).
\end{equation}
All generators on the right have the same moving state $\mathbf e=\e\vac$. Since $\Sigma_{\mathbf e}=\id$, their traces are
\begin{equation}\label{eq:Tscalar}
  \mathcal T_q(\mathbf e,f,b)
     =\left(c_0(f)+(E_2/12)c_2(f)\right)\varphi_q(b),\qquad
                   c_2(f)=\Res_x x f(x),
\end{equation}
where $c_0(f)$ is the coefficient of $1$ in the basis $1,P_2,P_3,\ldots$. Indeed the constant Laurent coefficient in $w$ of $P_2=k'+E_2/12$ is $E_2/12$, since $\partial_x=w\partial_w$. The same argument gives zero for $P_l$ with $l>2$, and only $P_2$ has an $x^{-2}$ term.

Hence $\mathcal T_q(K)$ lies in the domain of \eqref{eq:extract}, giving the $A$-linear map
\[
  \psi=\mathfrak e_q\mathcal T_q:K\longrightarrow R,\qquad
               \psi(\mathbf e,f,b)=c_2(f)\varphi_q(b).
\]
In particular $[q^0]\psi(\mathbf e,f,b)=c_2(f_*)\vac^*(b)$. This uses only the first assertion of \cref{lem:mixtrace}. For the full prescription, its second assertion and \cref{lem:extract} give $[q^0]\psi(\iota a,f,b)=U(a,f_*,b)$.

To extend the constant term on the special fiber we would have to check that it vanishes on the kernel of $K\to P_R/qP_R$. Keeping the series lets us extend over $A$ first.

\begin{lemma}\label[lemma]{lem:denominator}
Let $K\subset P$ be $A$-modules with $P/K$ a direct sum of a free module and a finitely generated module. Put $R'=\C[[q]]$ or $\C\{q\}$, with $A$ acting by Fourier expansion. There is an integer $n\ge0$ such that for every $R'$-module $L$ and $A$-linear map $\psi:K\to L$ there is an $R'$-linear map
\begin{equation}\label{eq:deep}
       \widetilde\psi:P\otimes_A R'\longrightarrow L,\qquad
       \widetilde\psi(x\otimes1)=q^n\psi(x)\quad(x\in K).
\end{equation}
\end{lemma}

\begin{proof}
In $P/K$ take a basis of the free summand and a maximal linearly independent subset of a finite generating list for the other summand. Lift them to $P$ and let $F$ be their span. Then $K\cap F=0$ and $P/(K+F)$ is finitely generated and torsion. Thus a single nonzero $g\in A$ satisfies
\[
                        gP\subseteq K\oplus F .
\]
Write $g(q)=q^n u(q)$ with $u$ a unit, possible since the Fourier expansion is injective. Send $p\in P$ to $u^{-1}\psi(\proj_K(gp))$ and extend scalars by linearity. This gives \eqref{eq:deep}.
\end{proof}

For example, for $K=\Delta A\subset P=A$ and $\psi(\Delta)=1$, the coefficient at zero cannot extend on the special fiber. Multiplication by $q$ suffices since $\Delta=q+O(q^2)$. In general the coefficient of $q^n$ in \eqref{eq:deep} for $L=R'$ gives the original constant term and kills $q^{n+1}P_{R'}$.

\subsection{Lifting the residue relations modulo a power of \texorpdfstring{$q$}{q}}

The order $n$ in \eqref{eq:deep} tells us how far to restrict the chains. We use the same precision for the two moving points and for their collision.

\begin{lemma}\label[lemma]{lem:periodize}
Let $N\ge1$. Every one- or two-variable kernel in the restricted nodal presentation at orders $(N-1,N-1)$ has an elliptic lift in $\cF_1$ or $\cF_2$ over either $R'$ of \cref{lem:denominator}, congruent to it modulo $q^N$ as a series of rational functions. This includes all Laurent coefficients along the divisors in \eqref{eq:d2}. In one variable use
\begin{equation}\label{eq:periodize}
                   \cP f(w)=\sum_{i\in\Z}f(q^i w).
\end{equation}
For $B,M$ as in \cref{sec:residues}, sending $(a,f,b)$ to $(a,\cP f,b)$ induces a map from the restricted nodal presentation to $\cC(B;M)_{R'}/q^N\cC(B;M)_{R'}$ compatible with $d_1$ modulo $q^N$.
\end{lemma}

\begin{proof}
For $f$ vanishing to order $N$ at both ends, each summand with $i\ne0$ starts at order $N|i|$. The series converges normally on compact sets off the poles by geometric decay. By \eqref{eq:k},
\[
                  \cP\gamma=k'(x)=P(x)-E_2/12 .
\]
Logarithmic derivatives of $\gamma$ span $J$, so $\cP f$ belongs to $\cF_1$ over $\C\{q\}$ and hence also over $\C[[q]]$.

In two variables use \eqref{eq:doubleperiod}. By \eqref{eq:sixorders} a term can contribute below degree $N$ only if all three exponents $i,j,0$ are equal.

All congruences hold coefficientwise in rational functions, so we can take Laurent coefficients along each divisor. The pole orders along the original divisors are bounded independently of the power of $q$, as is seen on the finitely many elliptic generators used. Thus extracting each residue uses only finitely many terms by lower truncation. For \eqref{eq:d2}, the resulting one-variable kernels and the periodizations of the nodal ones agree modulo $q^N$ also in the free basis $1,P_l$, since its specialization is independent by pole orders. Translation commutes with periodization by logarithmic differentiation. The single residue gives compatibility with $d_1$.
\end{proof}

\begin{proposition}\label[proposition]{prop:specialize}
Let $B$ be a graded first-order deformation of a strongly rational VOA $V$. For some $N\ge1$ there exists a functional $\ell_0$ on the restricted nodal presentation at orders $(N-1,N-1)$ with
\begin{equation}\label{eq:fullpres}
 \ell_0(\iota a,f,b)=U(a,f,b)
      \qquad(a,b\in V,\ f\in J_{N-1,N-1}).
\end{equation}
\end{proposition}

\begin{proof}
For $K\subset P=\cC(B)$ above, the quotient $\cC(V)$ has the required decomposition by \cref{prop:finiteA}. Apply \cref{lem:denominator} to $\psi=\mathfrak e_q\mathcal T_q$ and take $N=n+1$. The functional $[q^n]\widetilde\psi$ kills $q^N P_R$ and hence pulls back to the restricted nodal presentation by \cref{lem:periodize}. Since the lift of an ideal chain uses only ideal chains and $\cP f$ reduces to $f$ at $q=0$, the resulting functional has values \eqref{eq:fullpres}.
\end{proof}


\section{From a nodal functional to a derivation}\label{sec:nodal-der}

The objective in this section is to turn the restricted functional of \cref{prop:specialize} into a derivation for the nonnegative products. We first arrange that translation at zero has exact action on the functional. Once this is done we can extend the allowed orders of the test functions at zero. The translation relation determines a unique extension once a primitive for the exact action is fixed. Its error on general kernels is a single coefficient to which we apply \eqref{eq:ptrans}. All maps and functionals in this section are over $\C$.

\subsection{Projection to the two vacuum lines}

Choose a lift $\widehat\omega$ with zeroth mode $T_B$ as in \cref{lem:zeromode}\textup{(3)}. The operation $\mathsf L_{w^{-1}}(\widehat\omega)$ acts on the fixed state by translation. We want its transpose to kill a class with the prescribed values on the ideal. A nonvacuum module of lowest weight $-j$, $j\in\Z_{\ge0}$, can contribute at weight zero in level $j$. At each end we therefore project first onto the sum of the copies of $V$ and only then onto weight zero.

On a weak $V$-module let $\Pi$ project onto the weight-zero space in the $V$-isotypic summand, killing all other isotypic summands. This is natural for module maps by regularity. In particular, if a linear condition on a pair of vectors defines a submodule of a direct sum, projecting both vectors preserves that condition. We apply this observation to the prescribed values.

\begin{lemma}\label[lemma]{lem:vacproj}
Let $B$ be a graded first-order deformation of a strongly rational VOA $V$. For some $r,s\ge0$ there is a functional $\ell$ on the restricted nodal presentation at orders $(r,s)$ with
\begin{equation}\label{eq:epres}
 \ell(\iota a,f,b)=U(a,f,b)\qquad(a,b\in V,\ f\in J_{r,s})
\end{equation}
and with $\ell\,\mathsf L_{w^{-1}}(\widehat\omega)$ exact on sufficiently restricted chains, increasing only $r$ if necessary.
\end{lemma}

\begin{proof}
Consider the following subspace of $\mathcal E^{\rm node}\oplus\mathcal P$, where $\mathcal P=\bigcup_{r,s}\cR_{r,s}(V)$. A pair $([\ell],p)$ belongs to the subspace if, on all sufficiently restricted chains,
\begin{equation}\label{eq:pairedproj}
               \ell(\iota a,f,b)=p\big(a\{xf\}b\big).
\end{equation}
Here $x=\log w$ is used only in the residue at $1$. This condition is independent of representatives since exact functionals vanish on ideal chains. By \cref{prop:specialize} the pair $([\ell_0],\vac^*)$ satisfies it.

One may impose \eqref{eq:pairedproj} just at $a=\vac$ for \eqref{eq:vaconly}, or at every $a$ for the full statement. In either case the subspace is stable under both actions of \cref{prop:weak}. In the first case the condition is
\[
                \ell(\mathbf e,f,b)=c_2(f)p(b).
\]
For $d\in B$, the moving term in \eqref{eq:action1} vanishes since $Y[d,z]\mathbf e$ is regular. The fixed term simply replaces $b$ by $(\pi d)\{g\}b$ on both sides.

For general $a$, the moving terms give the commutator of $(\pi d)\{g\}$ with $a\{xf\}$ and the fixed term gives the reverse product. Thus
\[
  (\ell\,\mathsf L_g(d))(\iota a,f,b)
                =p\big((\pi d)\{g\}\,(a\{xf\}b)\big).
\]
Here $g$ is a kernel from \eqref{eq:branchnode}. The factor $x$ stays with $f$. In both cases the pole orders of $g$ bound the loss of orders independently of the states. The same kernel and sign act on both components, also after \eqref{eq:rightleft}.

As shown before \cref{lem:regular}, $\vac^*$ is a vacuum vector for both actions. Apply $\Pi$ at zero and then at infinity to the pair. The projections commute with the other action by naturality. They leave $\vac^*$ fixed, so the new class is on both vacuum lines and still satisfies \eqref{eq:epres}.

On $\mathcal E^{\rm node}$ the negative transpose of $\mathsf L_{w^{-1}}(\widehat\omega)$ is
\[
             \omega^{\rm left}_0-R_0(\omega).
\]
In fact the sum of the two interpolating kernels for mode zero differs from $w^{-1}$ by an element of $J_{r,s}$ at the orders of the representative. Now $\omega^{\rm left}_0=L(-1)$ at zero and $R_0(\omega)=\omega^\infty_2=L(1)$ at infinity by \eqref{eq:rightleft}. Both kill the resulting class. Vanishing in the direct limit gives exactness after a finite increase of both orders. Restrict the representative to the resulting order $s$ at infinity. From now on this $s$ is fixed, and any further restriction needed at zero increases only $r$.
\end{proof}

\subsection{An action on restricted functionals}

We keep the order $s$ at infinity fixed, increasing only the order at zero. For the proof of \cref{thm:split}, take $B,\ell,r,s$ from \cref{lem:vacproj} and $M=W=V$. We state the argument also for the following data, to be used in \ref{sec:nodevanishing} and~\ref{sec:coeff}.
\begin{itemize}
\item The VOA $V$ is strongly rational, $M$ is a simple module of integral lowest weight $h$, and $W=M'$. We use the notation of \cref{lem:regular} and \eqref{eq:ptrans}. For $u\in W$ write
\[
   Y^{\rm op}(u,z)b=e^{zT_W}Y_W(b,-z)u=\sum_{j\in\Z}u^{\rm op}_j b\,z^{-j-1}
                       \quad(b\in V).
\]
\item The map $\pi:B\to V$ is the identity or a graded square-zero extension by $W$ with its conformal grading and translation. We have a lift $\widehat\omega\in B_2$ of $\omega$ with $\widehat\omega_0=T_B$.
\item The functional $\ell$ is on the restricted nodal presentation at $(r,s)$, with fixed input $M$ acted on through $\pi$. Thus in \eqref{eq:d2} and $d_1$ the actions on this input use the module field. We assume $r,s\ge\max(0,-h)$ and that $\ell\,\mathsf L_{w^{-1}}(\widehat\omega)$ is exact after increasing $r$. All identities below involving $d_1$ or the action on chains use only the module Jacobi identity at the fixed point.
\end{itemize}

For $a\in B_m$ write
\[
 \alpha=a(F),\qquad F(w)=w^{m-1}f(w),
\]
where $F$ is rational with only possible finite pole at $1$ and $F(w)=O(w^{m-2-s})$ at infinity. Regard $a(F)$ as a symbol, linear in both entries for each fixed $m$. Its action on the fixed input is the residue in \eqref{eq:ordinarykernel} with state $\pi a$. We keep the symbol even if this action is zero, as happens for $a$ in the ideal. We abbreviate $(\pi a)\langle F\rangle$ to $a\langle F\rangle$ on $W$. Write $\alpha'=a(F')$ for the ordinary derivative of the kernel. Call $\alpha$ restricted to level $r$ if $f\in J_{r,s}$, equivalently $\ord_0 F\ge m+r$.

The following rules express all actions in ordinary coordinates. Write $\beta=u(G)$ and put
\begin{equation}\label{eq:currentbr}
 [\alpha,\beta]=\sum_{j\ge0}(a_j u)(F^{(j)}G),\qquad
 F^{(j)}=\frac1{j!}\partial_w^j F.
\end{equation}
The coefficient functions on the right are allowed since the state has weight $m+\wt u-j-1$ and the growth degree at infinity is at most $m+\wt u-j-4-2s$. The rule gives the commutator on the fixed input. On a chain with $\beta$ sufficiently restricted, the action in \eqref{eq:action1} becomes
\begin{equation}\label{eq:currentact}
 L_\alpha(\beta,b)=([\alpha,\beta],b)+(\beta,\alpha b).
\end{equation}
Here $(\beta,b)$ denotes the chain with the corresponding multiplicative kernel $G(w)w^{1-\wt u}$. Indeed the moving-point calculation is \eqref{eq:branchdiagonal} with $n=0$, $f=F$ and $g=G$. The ordinary form of the translation relation is
\begin{equation}\label{eq:transrel}
 ((T_Ba)(F),b)+(a(F'),b)=0
\end{equation}
when the symbols are sufficiently restricted. In fact, writing $F=w^m f$ for the first symbol, $F'=w^{m-1}(mf+w\partial_w f)$.

Take $X=\widehat\omega(1)$ separately, with $\widehat\omega=\omega$ for $B=V$. Its multiplicative kernel $w^{-1}$ preserves the order condition at infinity. On the fixed state $X$ acts by $T_M$. At the moving state $\widehat\omega_0=T_B$, so by \eqref{eq:transrel} on sufficiently restricted chains
\begin{equation}\label{eq:Xonly}
       \ell L_X(\alpha,b)=-\ell(\alpha',b)+\ell(\alpha,T_M b).
\end{equation}
Write $(dp)(\beta,b)=p(\beta b)$ for $p\in M^*$. We use equality of functionals on all chains of some common sufficiently high level. In this sense $\ker d=\cR^{(s)}(M)$ by definition. This kernel is stable under precomposition with $T_M$ and each $\alpha$, by \eqref{eq:Qtranspose}.

\subsection{Solving the translation equation}

Choose $\lambda\in M^*$ with $\ell L_X=d\lambda$. We keep this choice separate even when $X$ itself is an allowed symbol. At first we know the functional only on kernels vanishing to high order at zero. The translation equation extends it uniquely, one order at a time. The value left over at order zero will give the desired map.

\begin{lemma}\label[lemma]{lem:lambdaextension}
For a fixed choice of $\lambda$ with $\ell L_X=d\lambda$, there is a unique linear assignment $\alpha\mapsto\Lambda_\alpha\in M^*$ agreeing with $\ell(\alpha,\cdot)$ at some common sufficiently high level and satisfying
\begin{equation}\label{eq:normalizedlift}
       \lambda\alpha-\Lambda_\alpha T_M+\Lambda_{\alpha'}
                         = F(0)P_a\qquad(\alpha=a(F))
\end{equation}
for some $P_a\in M^*$. In fact $P_a\in\ker d$, and for each fixed symbol $\alpha$ we have
\begin{equation}\label{eq:lifta}
                        \ell L_\alpha=d\Lambda_\alpha .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Lowering the order at zero.}
Choose $R\ge r$ such that $\ell L_X=d\lambda$ at level $R$. Fix $a\in B_m$. Let $\mathcal F_i$ be the space of allowed kernels for weight $m$ with $\ord_0 F\ge i$. Put $N=m+R\ge0$. On $\mathcal F_N$ we must start with $\Lambda_{a(F)}=\ell(a(F),\cdot)$, taking $R$ larger if needed to compare two possible solutions. By \eqref{eq:Xonly} we have
\begin{equation}\label{eq:liftstep}
           \Lambda_{a(F')}=\Lambda_{a(F)}T_M-\lambda a(F)
                          \qquad(F\in\mathcal F_{N+1}).
\end{equation}
For every $i\ge1$ differentiation induces an isomorphism
\begin{equation}\label{eq:jetpolynomial}
     \mathcal F_i/\mathcal F_{i+1}
          \xrightarrow{\ \partial_w\ }\mathcal F_{i-1}/\mathcal F_i .
\end{equation}
Indeed both quotients record a single Taylor coefficient and differentiation multiplies it by $i$. An explicit inverse sends the class of $F\in\mathcal F_{i-1}$ to the class of
\[
                  G(w)=\frac{wF(w)}{i(1-w)} .
\]
The multiplier is bounded at infinity, so $G\in\mathcal F_i$ even when $F$ attains the growth bound there. At zero, $F-G'\in\mathcal F_i$.

Suppose $\Lambda$ is defined on $\mathcal F_i$ and \eqref{eq:liftstep} holds on $\mathcal F_{i+1}$. To make it hold on $\mathcal F_i$ we must set
\[
    \Lambda_{a(F)}=\Lambda_{a(F-G')}+\Lambda_{a(G)}T_M-\lambda a(G).
\]
Every term on the right is known. Any other choice of $G$ with the same properties differs by an element of $\mathcal F_{i+1}$, so \eqref{eq:liftstep} makes the value independent of the choice. For $F\in\mathcal F_i$ we can take $G=0$, and for $F=G'$ the formula gives \eqref{eq:liftstep}. Descending to $i=1$ gives a unique extension, linear in $a$ and $F$. For $N=0$ no step is needed. The difference between the two sides of \eqref{eq:liftstep} now vanishes on $\mathcal F_1$, so it has the form $F(0)P_a$ of \eqref{eq:normalizedlift}.

\emph{Transferring orders between two variables.}
For $\alpha=a(F)$ and $\beta=u(G)$, $u\in B_l$, form the error in the product relation
\[
 C(\alpha,\beta)=\Lambda_\alpha\beta-\Lambda_\beta\alpha-\Lambda_{[\alpha,\beta]},
\]
using exactly the representative \eqref{eq:currentbr} for the bracket. Substituting \eqref{eq:normalizedlift} gives
\begin{align}
  &C(\alpha',\beta)+C(\alpha,\beta')-C(\alpha,\beta)T_M\notag\\
  &\qquad=F(0)P_a\beta-G(0)P_u\alpha
           -G(0)\sum_{j\ge0}F^{(j)}(0)P_{a_j u} .\label{eq:transferorders}
\end{align}
Here $[T_M,\alpha]=-\alpha'$, the derivative of the bracket is the sum of the two differentiated brackets and the $\lambda$ terms cancel by the commutator formula on $M$.

We claim that
\begin{equation}\label{eq:totalvanish}
  C(\alpha,\beta)=0\quad\text{if}\quad
             \ord_0 F+\ord_0 G\ge m+l+2R .
\end{equation}
For fixed $a,u$ denote by $(i,j)$ the assertion that $C(a(F),u(G))=0$ whenever $\ord_0 F\ge i$ and $\ord_0 G\ge j$. We have $(m+R,l+R)$ by \eqref{eq:d2} with a product kernel. Indeed both symbols and every bracket term are at level $R$, since $F^{(j)}G$ has order at least $m+l+2R-j$.

Given $(i,j)$ with $i>0$, apply \eqref{eq:transferorders} at orders $(i,j+1)$. Both constant terms vanish, and so do $C(\alpha,\beta')$ and $C(\alpha,\beta)$. Thus $C(\alpha',\beta)=0$. By \eqref{eq:jetpolynomial} this gives $(i-1,j+1)$. Starting instead at orders $(i+1,j)$ for $j>0$ gives $(i+1,j-1)$. We can therefore move the initial bound to every pair of nonnegative orders with the same sum, proving \eqref{eq:totalvanish}.

Take $F(0)=1$ and $\ord_0 G\ge l+m+2R+1$. Now \eqref{eq:transferorders} reduces to $P_a\beta=0$. The required level $m+2R+1$ for $\beta$ is independent of $u$, so $P_a\in\ker d$. For fixed $\alpha$ and this same bound on $G$, both $\beta$ and every term of $[\alpha,\beta]$ are restricted to level $R$. We may therefore replace $\Lambda$ on these symbols by $\ell$. The identity $C(\alpha,\beta)=0$ gives \eqref{eq:lifta} by \eqref{eq:currentact}.
\end{proof}

\subsection{Recovering the singular products}

\begin{proposition}\label[proposition]{prop:transgress}
With the data and lifts of \cref{lem:lambdaextension}, the linear map $\delta:B\to W$ given by $\delta a=\mathfrak p P_a$ satisfies
\begin{equation}\label{eq:singular}
 \delta(a_j u)=(\delta a)^{\rm op}_j\pi u+(\pi a)_j\delta u
                 \qquad(j\ge0).
\end{equation}
Replacing $\lambda$ by $\lambda+p$ with $p\in\cR^{(s)}(M)$ adds $v^{\rm op}_0\pi$ to $\delta$, where $v=\mathfrak p p$.
\end{proposition}

\begin{proof}
\emph{A finite cancellation.}
Suppose $U_{-1}=0$, $U_i\in M^*$ vanish for large $i$, and $\Xi_i=U_{i-1}-U_iT_M$ lies in $\ker d$ for $i\ge0$. Then
\begin{equation}\label{eq:KXbr}
           \sum_{i\ge0}\Xi_i T_M^i=0,\qquad
           \sum_{i\ge0}(-T_W)^i\mathfrak p\Xi_i=0 .
\end{equation}
The first sum telescopes. Project it by \eqref{eq:ptrans} to get the second. Only the differences $\Xi_i$ need to be in the domain of the projection.

\emph{Selecting the $j$th product.}
Fix homogeneous $a,u$ and $j\ge0$. The variables $x,y$ below are independent local coordinates at zero in the two copies of the $w$-line. In \eqref{eq:transferorders} regard $C(a(F),u(G))$ as a linear function of $F(x)G(y)$. It uses only finitely many Taylor coefficients by \eqref{eq:totalvanish}. The left side uses at most one more order, and the right side also uses only finite data since each $P$ belongs to $\ker d$ and $a_l u=0$ for large $l$. We may prescribe any finite Taylor data in each variable. Take a sufficiently high power of $1-w$ as denominator and choose the numerator modulo the required power of $w$.

For $i\ge0$ use the Taylor data of
\[
   H_i(x,y)=(x-y)^j\,\frac{y^i}{i!},\qquad
          (\partial_x+\partial_y)H_i=H_{i-1},\qquad H_{-1}=0 .
\]
Put $U_i=C(H_i)$. These values vanish for large $i$, and the left side of \eqref{eq:transferorders} is $\Xi_i=U_{i-1}-U_iT_M$. Its right side belongs to $\ker d$ by stability under precomposition with the symbols. To project it we only need the restrictions to the axes,
\[
         H_i(x,0)=\delta_{i0}x^j,\qquad
         H_i(0,y)=(-1)^j y^{j+i}/i! .
\]
Thus \eqref{eq:ptrans} gives
\begin{equation}\label{eq:modecancel}
 \mathfrak p\Xi_i
   =\delta_{i0}\big((\pi a)_j\delta u-\delta(a_j u)\big)
         -\frac{(-1)^j}{i!}(\pi u)_{j+i}\delta a .
\end{equation}
Multiply by $(-T_W)^i$ and sum. The left side vanishes by \eqref{eq:KXbr}. The last terms on the right give
\[
  \sum_{i\ge0}\frac{(-1)^{j+i+1}}{i!}\,T_W^i(\pi u)_{j+i}\delta a
       =[z^{-j-1}]\,e^{zT_W}Y_W(\pi u,-z)\delta a
       =(\delta a)^{\rm op}_j\pi u .
\]
This proves \eqref{eq:singular}.

\emph{Changing the primitive.}
When we add $p$ to $\lambda$, the change $\Delta\Lambda_{a(F)}$ vanishes at high orders. Take $U_i$ to be its value on the Taylor data $F=w^i/i!$. Subtracting the two identities \eqref{eq:normalizedlift} gives
\[
 \Xi_i=U_{i-1}-U_iT_M=\delta_{i0}\Delta P_a-p\,a(F),\qquad
 \mathfrak p\Xi_i=\delta_{i0}\Delta\delta a+(\pi a)_i v/i! .
\]
Here $p\,a(F)$ depends only on finite Taylor data because $p\in\ker d$. Summing as above gives $\Delta\delta a=v^{\rm op}_0\pi a$.
\end{proof}

\subsection{The logarithmic residue}

For \cref{thm:split} only the scalar field of $\mathbf e$ occurs in this step. We evaluate its residue directly in \cref{sec:finish}. Here we give the calculation with module coefficients needed in \cref{sec:inner} and~\ref{sec:coeff}.

With $\mathcal I$ chosen just before \eqref{eq:ptrans} put
\[
 \mathcal B(u,z)b=e^{zT}\mathcal I(b,-z)u,\qquad
 \mathcal L(u,F)(b)=
       \vac^*\Res_{w=1}(\log w)F(w)\mathcal B(u,w-1)b\,dw
\]
for $u\in W_m$, $b\in M$ and $F$ allowed for weight $m$. The exponents are integral and $\log w$ is expanded at $1$. For $W=M=V$ we have $\mathcal B=Y$ and this is $U(u,w^{1-m}F,b)$ of \eqref{eq:Ustar} on restricted kernels.

\begin{corollary}\label[corollary]{cor:loglift}
With the data above the following assertions hold.
\begin{enumerate}
\item For a square-zero extension with inclusion $\iota:W\to B$, if
$\ell((\iota u)(F),\cdot)=\mathcal L(u,F)$ on all symbols of some common level, then $\delta\iota=\id_W$.
\item For $B=V$, suppose a degree-preserving linear map $D:V\to W$ and a functional $p\in M^*$ satisfy $p\,a(F)=\mathcal L(Da,F)$ on all symbols of some common level. Then $Da=v^{\rm op}_0a$ for some $v\in W_1$.
\end{enumerate}
\end{corollary}

\begin{proof}
The identity common to both assertions is
\begin{equation}\label{eq:logtranslate}
 -\mathcal L(u,F)T_M+\mathcal L(u,F')
   =-\vac^*\Res_{w=1}\frac{F(w)}{w}\mathcal B(u,w-1)\,dw=F(0)Q_u .
\end{equation}
Indeed the translation identity for $\mathcal B$ and $\vac^*T=0$ give the first equality by integration by parts. On $b\in M_l$ the vacuum coefficient of $\mathcal B(u,w-1)b$ is a constant times $(w-1)^{-m-l}$. The integrand is $O(w^{-3-s-l})$ at infinity and $l\ge h\ge-s$. Thus only the residue at zero remains. It gives the second equality by the definition of $\mathcal B$.

In \textup{(1)} the symbol $(\iota u)(F)$ acts by zero on $M$. Hence \eqref{eq:logtranslate} is exactly \eqref{eq:normalizedlift} on the ideal with lift $\mathcal L(u,F)$. Uniqueness for each state gives $P_{\iota u}=Q_u$, proving the claim.

In \textup{(2)} take $\ell=dp$. There is the lift $\lambda=pT_M$, $\Lambda_\alpha=p\alpha$ with $P_a=0$. But $\ell L_X=0$ on sufficiently restricted symbols by the hypothesis and \eqref{eq:logtranslate}, applied with $F(0)=0$ and both $F,F'$ restricted. In particular $d(pT_M)=0$ at some common level, so $pT_M\in\cR^{(s)}(M)$ and we may also take $\lambda=0$. For this choice uniqueness and \eqref{eq:logtranslate} give $\Lambda_\alpha=\mathcal L(Da,F)$ and $P_a=Q_{Da}$. The change of lift in \cref{prop:transgress} now gives $D$ as the zeroth mode of $\mathfrak p(-pT_M)$. Take its weight-one component.
\end{proof}


\section{Splitting the deformation}\label{sec:finish}

\begin{proof}[\hypertarget{proof-split}{Proof} of \cref{thm:split}]
Take $M=W=V$. By \cref{lem:vacproj,prop:transgress} we have a map $\delta a=\mathfrak pP_a$ satisfying the product rule in \eqref{eq:singder}. It remains to evaluate it on $\mathbf e=\e\vac$.

\emph{The normalization.}
The symbol $\alpha=\mathbf e(F)$ acts as zero on the fixed input. Since its multiplicative kernel is $f(w)=wF(w)$, \eqref{eq:epres} reads
\[
          \ell(\alpha,\cdot)=\left(\Res_{w=1}(\log w)F(w)\,dw\right)\vac^*
\]
on sufficiently restricted symbols. Use the right side to define $\Lambda_\alpha$ for every allowed $F$. As $\vac^*T=0$, integration by parts gives
\[
   \lambda\alpha-\Lambda_\alpha T+\Lambda_{\alpha'}
     =-\left(\Res_{w=1}\frac{F(w)}w\,dw\right)\vac^*=F(0)\vac^* .
\]
Here $F(w)=O(w^{-2-s})$ at infinity. Uniqueness in \cref{lem:lambdaextension} gives $P_{\mathbf e}=\vac^*$. Thus $\delta\mathbf e=\vac$, and \eqref{eq:vaconly} gives $\delta\iota=\id$.

\emph{The section.}
Replace $\delta$ by its degree-preserving component, projecting $\delta(B_m)$ to $V_m$ for each $m$. It still satisfies \eqref{eq:singder}, since $\iota$ preserves weights. Set $s(\pi a)=a-\iota\delta a$. This is a well-defined graded section. Its image $\ker\delta$ is closed under nonnegative products, so $s$ preserves them. The adjoint case of \cref{lem:section}\textup{(2)} makes it a vertex algebra homomorphism. Extending it $D$-linearly gives an isomorphism in each weight by reduction modulo $\e$. Thus $(s\omega)_0=T_B$ and $(s\omega)_1=H$ on $B$. Uniqueness in \cref{lem:zeromode}(3) proves the assertion on conformal vectors.
\end{proof}

\begin{corollary}\label[corollary]{cor:cohom}
Let $V$ be strongly rational. Let $W$ be a finite direct sum of copies of $V$ with its conformal grading. In the holomorphic case $W$ may be any ordinary $V$-module. Every square-zero extension of $V$ by $W$ as a grading-restricted vertex algebra splits. In particular $H^2_{1/2}(V,W)=0$ in the cohomology of Huang \cite[Theorem 1.4]{HuangCoh}.
\end{corollary}

\begin{proof}
In the holomorphic case regularity gives $W\simeq V^{\oplus r}$, with $r<\infty$ by the dimension of $W_0$. In a square-zero extension $B$ with kernel $W$, the difference $T_B|_W-L_W(-1)$ commutes with the $V$-action by the two translation formulas. It commutes in particular with $L_W(0)$ and has degree one, hence is zero. By skew symmetry each submodule in the kernel is therefore an ideal of $B$.

First take $W=V$, write $\iota$ for its inclusion and $\pi$ for the projection. Define $\e b=\iota\pi b$. The module action on the ideal and skew symmetry give \eqref{eq:squarezero}, so all products are $D$-bilinear for this action. A graded linear splitting taking vacuum to vacuum identifies $B$ with $V\otimes D$ as a graded $D$-module. Apply \cref{thm:split}.

For general $r$, quotient by the sum of all but one of the copies of $V$ in turn. The sections just constructed give a section into the fiber product of these quotients over $V$. The natural map from $B$ to that fiber product is an isomorphism, as is seen on the kernel and quotient. This proves splitting.

We spell out the implication for cohomology, also for use in \ref{sec:coeff}. Here we may use any grading-restricted $\Z$-graded coefficient module for which the corresponding graded extensions split. In \cite[Definition 2.2]{HuangTheory} take the degree operator of this grading and the prescribed translation $T_*$ of degree one, with $[T_*,Y_W(a,z)]=\partial_z Y_W(a,z)$. These operators need not be the modes of $\omega$ on $W$. By \cite[Section 3, proof of Theorem 1.4]{HuangCoh} and the normalization in \cite{HuangAdd}, take a cocycle representative $\Phi$ with $\Phi(a,\vac)=0$. Set $\Psi(a,z)b=\Phi(a,b)(z,0)$. The construction in \cite[(3.2)]{HuangCoh} gives an extension on $V\oplus W$ with translation $T\oplus T_*$, the latter equality following from the vacuum normalization. A graded section $a\mapsto(a,g(a))$ has $gT=T_*g$ and
\[
 \Psi(a,z)b=g(Y(a,z)b)-Y_W(a,z)g(b)-e^{zT_*}Y_W(b,-z)g(a).
\]
Consequently $\Phi$ is the coboundary of $a\mapsto-e^{xT_*}g(a)$. It suffices to check this at $(z,0)$ by simultaneous translation.

For clarity, the one-cochain here satisfies composability in \cite[Definition 3.5]{HuangTheory}. Inserting vacuum products into $g$ gives a finite sum over degrees after pairing with a restricted dual vector, and $gT=T_*g$ removes the auxiliary center of expansion. For insertions on the outside use
\[
 Y_W(a_1,z_1)Y_W(a_2,z_2)e^{xT_*}g(b)
 =e^{xT_*}Y_W(a_1,z_1-x)Y_W(a_2,z_2-x)g(b).
\]
After pairing, the exponential on the right is finite. The series over degrees on the left is the Taylor expansion in $x$ of the resulting rational function, convergent for $|x|<\min_i |z_i|$ at distinct $z_i$. The pairwise pole bounds follow from locality and truncation on $g(b)$. The normalization in \cite{HuangAdd} uses a cochain of the same form. Indeed the derivative identities make $\Phi_{\rm old}(\vac,\vac)$ a constant $w\in W_0$ with $T_*w=0$. The cochain is
\[
       \Phi_{\rm old}(a,\vac)(x,0)=Y_W(a,x)w=e^{xT_*}a_{-1}w .
\]
For the first equality use the cocycle equation on $(a,\vac,\vac)$ as in \cite{HuangAdd}. For the second, the derivative of the field on $w$ equals $T_*$ applied to that series. Lower truncation excludes negative powers, and the constant coefficient determines the rest. Only the passage from a normalized cocycle to an extension with the given translation is needed here.
\end{proof}

\proofgroup{Fusion, reconstruction and low ranks}
\section{Trace bounds for fusion products}\label{sec:fusiontemp}

For finiteness the values in \eqref{eq:twovalues} sufficed. In applications to fusion subcategories we need the dependence on the temperature, with no constant factor in the trace inequality. We use the tensor power argument of \cref{prop:thermal}. The difficulty is that the number of four-point channels can grow exponentially with the tensor power. The next estimate makes the loss in the order bound only linear. For unitarizable monodromy the estimate follows immediately from the maximum principle in \cref{lem:wr4}, since tensor products preserve unitarity.

\subsection{Orders for tensor powers of a monodromy representation}

For a multivalued column $F$ on the sphere punctured at $0,1,\infty$, let $\ord_P F$ be the least order of its entries at $P$. We use columns holomorphic away from the punctures with constant monodromy and Laurent series in a root of a local parameter, bounded below. Order is measured in the parameter itself. The least order is independent of the choice of constant basis.

\begin{lemma}\label[lemma]{lem:tensororder}
Let $\rho_1,\ldots,\rho_n$ be finite-dimensional representations of the fundamental group of $\mathbb P^1\setminus\{0,1,\infty\}$ whose local monodromy matrices have finite order. For $\rho_\nu$ use the number $\eta_\nu$ of \eqref{eq:channelcost}. One may replace it by the maximum of the same numbers for its irreducible subquotients, using zero for unitarizable ones. Every nonzero column $F$ as above transforming by $\bigotimes_\nu\rho_\nu$ satisfies
\begin{equation}\label{eq:tensororder}
                       \sum_{P=0,1,\infty}\ord_P F
                                   \le\sum_{\nu=1}^n\eta_\nu .
\end{equation}
\end{lemma}

\begin{proof}
If using the refinement by irreducible subquotients, filter each representation and take the induced filtration of the tensor product. Pass to the first graded piece in which $F$ has nonzero image. This can only raise its orders.

\emph{A single cover.}
Choose $N\ge3$ divisible by the orders of all the local monodromy matrices. On the smooth projective Fermat curve $X$ use the map
\[
            x^N+y^N=1,\qquad z=x^N .
\]
This is a Galois cover of degree $D=N^2$, with $N$ points of ramification index $N$ over each puncture and no other ramification. Each pulled-back representation now gives a flat bundle $E_\nu$ on all of $X$, since the local monodromies have become trivial. The deck group acts on these bundles preserving their connections.

\emph{Where the projective orders enter.}
Fix one factor of rank $m$, write $E=E_\nu$, and let $e_P$ be its projective local order at $P$. We claim that the largest slope of a subbundle of $E$ is at most $D\eta_\nu$. Here the slope is degree divided by rank. In the unitary case $E$ is semistable of degree zero by Narasimhan--Seshadri \cite{NarSes}.

In general, every step $S$ of the Harder--Narasimhan filtration is invariant under the deck group by uniqueness. At a point $Q$ over $P$ the subgroup of inertia of order $N/e_P$ acts by scalars in a flat frame, since an inertia generator acts by local monodromy or its inverse. Thus the map to the Grassmannian describing $S$ in that frame depends only on $t^{N/e_P}$ in a parameter $t$ with inertia acting by rotations. Its derivative vanishes to order at least $N/e_P-1$. In other words the second fundamental form takes values in
\[
  (E/S)\otimes K_X(-B),\qquad
  B=\sum_P\sum_{Q\mid P}(N/e_P-1)Q .
\]
Riemann--Hurwitz gives
\[
 \deg K_X(-B)=N(N-3)-N\sum_P(N/e_P-1)
                      =D\left(1-\sum_P1/e_P\right).
\]

If the drop in slope at a proper nonzero step $S$ exceeded this degree, the displayed target would have largest slope less than the smallest slope of $S$. The second fundamental form would vanish. Then $S$ would be flat, impossible since every such step has positive degree in a bundle of degree zero. Listing the slopes with multiplicities, consecutive drops are therefore at most $\max(0,\deg K_X(-B))$. Subtracting their average, which is zero, from the first slope gives the claimed bound $(m-1)\max(0,\deg K_X(-B))/2$.

\emph{The section.}
The largest slope of $\bigotimes_\nu E_\nu$ is at most the sum of the largest slopes. Indeed refine the filtrations to stable factors. By \cite[Theorem 6.1]{Nitsure}, a stable factor is the extension of a unitary flat bundle off a common point with scalar residue minus its slope. Tensoring adds these scalar residues. Each irreducible summand of the resulting unitary representation therefore extends with the same residue, giving a stable bundle of slope equal to the sum of the slopes by part~\textup{(1)} of that theorem. This bounds each graded piece of the tensor filtration.

The pullback of $F$ is a meromorphic section of this tensor product. The degree of the saturated line it spans is the sum of its orders on $X$. Over $P$ the orders sum to $D\ord_P F$, and there are no other poles. Hence
\[
                D\sum_P\ord_P F\le D\sum_\nu\eta_\nu ,
\]
as asserted.
\end{proof}

In \eqref{eq:channelcost} and throughout \cref{lem:wr4,prop:ioinj,thm:fusionthermal} one may use the smaller of the original constant and the sum in \cref{lem:tensororder} for any tensor factorization of the channel representation. In particular a Deligne product of braided categories gives such factorizations even when the VOA itself is not a tensor product. When making this choice take the maximum defining $\eta_4$ after the same improvements.

\subsection{The trace inequality and its consequences}

\begin{proposition}\label[proposition]{prop:tensorio}
For any two simple modules $M^i,M^j$ of a strongly rational VOA set $E_{ij}=\eta_{ij}-a_{ij}-b_{ij}$. For every $n\ge1$ and total weights $u,v$, the map
\begin{equation}\label{eq:ioinj}
 ((M^i)^{\otimes n})_u\otimes ((M^j)^{\otimes n})_v\longrightarrow
 \bigoplus_{\boldsymbol p,\boldsymbol{\mathcal Y}}
      \bigoplus_{l\le 2u+2v+n E_{ij}}
                     \left(\bigotimes_{\nu=1}^n M^{p_\nu}\right)_l
\end{equation}
taking the output components of all tensor products of basis operators $\mathcal Y^\nu\in\mathcal I_{ij}^{p_\nu}$ at a common coordinate $1$ is injective.
\end{proposition}

\begin{proof}
Apply \cref{prop:ioinj} with the tensor product of the channel systems. The intermediate weights at one and infinity are at least $na_{ij}$ and $nb_{ij}$, respectively. The continuation matrices for sums with fixed total external weights are the tensor products of the original ones, since weights in each label differ by integers. By \cref{lem:tensororder} the sum of the three orders of a nonzero column is at most $n\eta_{ij}$. Thus the proof of \cref{prop:ioinj} applies with these three bounds. In the last step take the vacuum channel in each factor and use the tensor product of \eqref{eq:pairinverse}, with $L(1)$ the sum over the factors.
\end{proof}

\begin{theorem}\label{thm:fusionthermal}
Let $M^i,M^j$ be simple modules of a strongly rational VOA and $Q_i(t)=\tr_{M^i} e^{-tL(0)}$. For every $t>0$,
\begin{equation}\label{eq:fusionthermal}
       Q_i(t)Q_j(t)\le
          e^{t(\eta_{ij}-a_{ij}-b_{ij})/2}
                                    \sum_p N_{ij}^p Q_p(t/2).
\end{equation}
\end{theorem}

\begin{proof}
For fixed total input weights $u,v$, every output weight $l$ in \eqref{eq:ioinj} satisfies
\[
                   e^{-t(u+v)}\le e^{ntE_{ij}/2}e^{-tl/2}.
\]
Thus the dimension of the source times $e^{-t(u+v)}$ is at most
\[
             \left(e^{tE_{ij}/2}\sum_pN_{ij}^p Q_p(t/2)\right)^n .
\]
As in \eqref{eq:finitepowers}, first keep levels $0,\ldots,L$ in each input factor. The possible totals lie in $nh_i+\{0,\ldots,nL\}$ and $nh_j+\{0,\ldots,nL\}$, whatever the signs of the lowest weights. Summing costs at most $(nL+1)^2$. Taking $n$th roots and letting first $n$ and then $L$ tend to infinity gives \eqref{eq:fusionthermal}.
\end{proof}

By \cref{lem:unitaction}, $\eta_{ij}=0$ as soon as either label belongs to a unitarizable fusion subcategory. Then also $a_{ij}=0$ by \cref{thm:unitary}, since $a_{ij}$ is taken over common summands. With $i=0$ this gives \eqref{eq:modulethermal} for simple modules. With $i=j$ a simple current it gives $Q_i(t)^2\le Q_{i^2}(t/2)$, since both other intermediate labels are the vacuum. We will use the full inequality in \cref{prop:localcoeff}.

\begin{proposition}\label[proposition]{prop:localcoeff}
Let $V$ be strongly rational, $\mathcal D\subseteq\operatorname{Rep}(V)$ a fusion subcategory, and $f_i=\operatorname{FPdim}M^i$. Put
\[
               B=\max_{i\in\mathcal D}(\eta_{ii}-2a_{ii}),
\]
taking the maximum over simple labels. For every such $i$ and $t>0$,
\begin{equation}\label{eq:localtemp}
        Q_i(t)\le f_i\exp\left(\frac{\pi^2 c_{\rm eff}}{6t}
                                                   +\frac{Bt}3\right).
\end{equation}
In particular $h_i\ge-B/3$. For every weight $s$ occurring in $M^i$ we have
\begin{equation}\label{eq:localcoeff}
      \dim M^i_s\le\dim M^i_{\le s}
                \le f_i\exp\!\left(2\pi\sqrt{c_{\rm eff}(s+B/3)/6}\right).
\end{equation}
If $\mathcal D$ is unitary up to braided equivalence, one can take $B=0$. In general, if $h$ is a lower bound on the lowest weights in $\mathcal D$ and $m$ bounds $\sum_p(N_{ii}^p)^2$ there, one can take $B=(m-1)/2-2h$.
\end{proposition}

\begin{proof}
Let $P(t)$ be the maximum of $Q_i(t)/f_i$ over these simple labels. Since $a_{ii}=b_{ii}$ and $\sum_p N_{ii}^p f_p=f_i^2$, \eqref{eq:fusionthermal} gives
\[
      P(t)^2\le e^{Bt/2}P(t/2),\qquad
      \left(e^{-Bt/3}P(t)\right)^2\le e^{-B(t/2)/3}P(t/2).
\]
The second inequality has the form used for \cref{cor:thermal}. Indeed $t\log P(t)-Bt^2/3$ can only increase on replacing $t$ by $t/2$, and its upper limit at zero is at most $\pi^2 c_{\rm eff}/6$ by \eqref{eq:sasym}. This proves \eqref{eq:localtemp}. Letting $t$ tend to infinity gives the bound on $h_i$. Minimize $e^{ts}$ times the right side of \eqref{eq:localtemp}, taking a limit at an endpoint if necessary, to obtain \eqref{eq:localcoeff}.

In a unitary braided fusion category all the monodromies are unitarizable. By \cref{thm:unitary} every nonvacuum simple of $\mathcal D$ then has positive lowest weight. Hence $a_{ii}=0$. The general choice follows from $a_{ii}\ge h$ and \eqref{eq:tensororder}.
\end{proof}

For example, with $\mathcal D$ the whole category and $h=h_{\min}$ we can use $B=(m_4-1)/2-2h$. At $s=h+x$ this gives $s+B/3=x+(m_4-1)/6+h/3\le x+(m_4-1)/6$. Thus the estimate for $\dim M^i_{\le h+x}$ in \eqref{eq:localcoeff} holds with $x+(m_4-1)/6$ in place of $s+B/3$.

\section{Reconstruction from products in the VOA alone}\label{sec:bare}

In \cref{lem:recoverall} we supplied a labeled ribbon category and the coefficients of intertwining operators. We now recover these data as well. A full table consists of the graded spaces of the VOA, the vacuum, the conformal vector and the products with both inputs and output in the indicated weights. An isomorphism of full tables respects all this structure. We use \cref{thm:onedegree} to start with fewer data.

\begin{theorem}\label{thm:barerecover}
Fix a real number $C$ and an integer $r\ge1$. Among strongly rational VOAs of central charge at most $C$ and rank at most $r$, the graded vector space, vacuum and degree $-1$ modes \eqref{eq:onedegree} of the VOA through weight
\[
                    n_0(C,r)=O_r(1+\max(C,0))
\]
determine the VOA up to isomorphism. There is a cutoff $K\le n_0$, depending only on $C,r$, with the following property. For any two VOAs in this class, every isomorphism of the indicated data through $n_0$ restricts through $K$ to a map extending uniquely to a VOA isomorphism. For rational $C$ both bounds are computable. Linear growth is necessary even for rank one.
\end{theorem}

Modular inversion of the vacuum trace will give a weighted trace on the matrix blocks of all simple modules. To recover these modules we need low-weight states whose modes span the blocks. We prove the required density statement in \cref{sec:loopdensity} using a single coefficient of the four-point function \eqref{eq:alltest}. The obstacle is that a nonvacuum module may also have vectors of weight zero.

For a positive VOA read \cref{lem:pairedvac} and the coefficient test \eqref{eq:alltest}--\eqref{eq:onetest}, then the direct case of \cref{prop:loopdensity}. One can pass from there to \cref{sec:recovertable} with $u=0$. For the general case \cref{sec:shortact,sec:internalend} supply the additional pair of states used in \cref{prop:loopdensity}. The sharper bounds in \cref{lem:densitytwo} will be used separately.

\subsection{Simultaneous matrix coefficients on simple modules}

Two density arguments will use the same coefficient of a four-point function. The first separates the vacuum by its exponent. The second, in \cref{sec:loopdensity}, uses an extra pair of insertions when exponents overlap. We give the common test first.

\begin{lemma}\label[lemma]{lem:pairedvac}
Let $M^i,M^j$ be simple modules of a strongly rational VOA. Consider the vacuum iterate at $1$,
\begin{equation}\label{eq:crossvac}
 \big(v,Y_i(\mathcal B_{j^\vee}(a',1-z)b,z)a\big),
 \qquad a\in M^i,\quad a'\in M^{j^\vee},\quad
                   b\in M^j,\quad v\in M^{i^\vee}.
\end{equation}
On expanding at zero we may choose bases
\[
        I_\alpha^k\in\mathcal I_{ji}^k,\qquad
        J_\alpha^k\in\mathcal I_{j^\vee k}^i
\]
so that the resulting sum has coefficient one on $J_\alpha^k I_\alpha^k$ for every $k,\alpha$ and zero on the other pairs. Conversely the coefficient of the vacuum channel on returning from a product $JI$ through $k$ to $1$ is a nondegenerate bilinear pairing of these two fusion spaces.
\end{lemma}

\begin{proof}
Under the adjunction
\[
  \operatorname{Hom}(j^\vee\boxtimes(j\boxtimes i),i)
                   \simeq\End(j\boxtimes i)
\]
the vacuum contraction corresponds to a nonzero scalar multiple of the identity by the duality triangle. The products through $k$ give its matrix block on the $k$-multiplicity space, with $I$ giving a row and the morphism corresponding to $J$ under rigidity giving a column. This proves the first assertion. In the other direction precompose with the coevaluation in $j^\vee\boxtimes j$ and take the trace on $i$. This picks out just the vacuum coefficient times a nonzero constant. Under adjunction it takes the categorical trace on $j\boxtimes i$, hence on each block the ordinary trace times the nonzero categorical dimension of $k$. In the bases of the first assertion $J_\beta^k I_\alpha^k$ gives a matrix unit up to a common nonzero scalar. Its trace on the multiplicity space is therefore that scalar times $\delta_{\alpha\beta}$. This gives the second assertion. In particular on each block the two tensors are inverses up to a nonzero scalar.
\end{proof}

\emph{Testing one component.}
Fix an output label $k$ and take a nonzero tensor
\[
        X=\sum I\otimes b\otimes u,\qquad
       I\in\mathcal I_{ji}^k,\quad b\in M^j_s,\quad u\in M^i_t ,
\]
in the direct sum over labels $j,i$ and weights $s,t$. Take the $I$ from fixed bases. Choose a nonzero component with labels $j_*,i_*$ and weights $s_*,t_*$, with $s_*$ maximal for these labels. For $a'\in M^{j_*^\vee}_A$, $A\le s_*$, $v\in M^{i_*^\vee}_{t_*}$ and $J\in\mathcal I_{j_*^\vee k}^{i_*}$ use
\begin{equation}\label{eq:alltest}
                 f_J(z)=\sum z^{s+t}
                       \big(v,J(a',1)I(b,z)u\big).
\end{equation}
At zero the coefficient of $z^l$ is $\big(v,J(a^\prime,1)\sum I_l(b,u)\big)$, with $I_l$ denoting projection of the product at $1$ to weight $l$. At one consider just the channel in which $a',b$ fuse through the vacuum label. Its coefficient of $(1-z)^{-A-s_*}$ is
\begin{equation}\label{eq:onetest}
       \sum c(J,I)\,\vac^*\mathcal B_{j_*^\vee}(a',1)b\,(v,u)
\end{equation}
on the chosen component, with $c(J,I)$ the pairing in \cref{lem:pairedvac}. Indeed the vacuum label forces $j=j_*$ and $i=i_*$. Maximality of $s_*$ then forces $s=s_*$ and intermediate weight zero. The pairing with $v$ forces $t=t_*$.

For some choice of $J,a',v$ this coefficient is nonzero. Varying $J$ selects any one basis element $I$ by nondegeneracy. Taking $a'=L(1)^q a_0$ for $a_0\in M^{j_*^\vee}_{s_*}$ and $q\ge0$ recovers the pairing with $a_0$ by \eqref{eq:pairinverse}. This tests the chosen tensor against all dual vectors.

\emph{Transposing the test.}
By \eqref{eq:rotatetest} the transpose of a truncated action is a truncated product. Indeed the three changes of vectors are invertible within the truncations, and $\mathcal R$ identifies $\mathcal I_{ji}^k$ with $\mathcal I_{i\,k^\vee}^{j^\vee}$.

\emph{The rank-two case.}
For use here and in \cref{sec:ranktwo}, suppose $M$ is the only simple module other than $V$, and put $\theta=e^{2\pi i h_M}$. By self-duality $M^2=V+l M$ for a nonnegative integer $l$. For $d_M=S_{M0}/S_{00}$ we have $d_M^2=1+ld_M$, $S_{MM}=-S_{00}$ by $S^2=1$, and the balancing equation below. Together they give
\begin{equation}\label{eq:ranktwist}
             l\in\{0,1\},\qquad -\theta^2=1+ld_M\theta
\end{equation}
with $\theta$ of order four or five, respectively. Indeed every conjugate of $ld_M$ has absolute value at most two. For $l\ge1$ the discriminant $l^2+4$ is not a square and the positive root for $d_M$ is greater than $l$. Thus $l=0$ or $1$. For $l=0$ we have $\theta^2=-1$. For $l=1$, substituting $d_M=-\theta-\theta^{-1}$ gives $1+\theta+\theta^2+\theta^3+\theta^4=0$.

\begin{lemma}\label[lemma]{lem:densitytwo}
Let $V$ be strongly rational with minimum weight $h=h_{\min}$. Let $I$ be a nonempty set of simple labels and put
\[
             d=\max_{i\in I}\sum_{j\in I,k}N_{j j^\vee}^k N_{i^\vee k}^{i^\vee}.
\]
For $a\ge h$ the map
\begin{equation}\label{eq:uniformdensity}
 V_{\le B(a)}\ \longrightarrow\ \bigoplus_{i\in I}\End(M^i_{\le a}),\qquad
 w\longmapsto \big(\proj_{\le a}Y_i(w,1)|_{M^i_{\le a}}\big)_{i\in I}
\end{equation}
is onto with the following cutoffs by conformal weight.
\begin{enumerate}
\item Suppose for $i,j\in I$ every nonvacuum summand $p$ of $i^\vee j$ satisfies
\begin{equation}\label{eq:separatevac}
                    h_p>0\qquad\text{or}\qquad h_p+h_i-h_j\notin\Z .
\end{equation}
Then take $B(a)=4d(a-h)+\binom d2$.
\item In particular for positive $V$ take $B(a)=4da+\binom d2$, with any $I$, including all labels.
\item If $V$ has exactly two simple modules we may take both labels and $B(a)=12(a-h)+3$.
\end{enumerate}
\end{lemma}

\begin{proof}
By duality it suffices to show injectivity of
\begin{equation}\label{eq:vacprod}
  \bigoplus_{i\in I} M^i_{\le a}\otimes (M^i)'_{\le a}
     \ \longrightarrow\ V_{\le B(a)},\qquad
       b\otimes u\longmapsto \proj_{\le B(a)}\mathcal B_i(b,1)u .
\end{equation}
This is \eqref{eq:rotatetest} for the module actions, since each $\mathcal I_{i\,i^\vee}^0$ has basis $\mathcal B_i$ up to scalar.

Assume there is a nonzero kernel tensor. In \textup{(1)} and \textup{(2)} take the largest first weight $s_*$ in it and choose a label $i$ and second weight $t_*$ giving a nonzero component there. In \textup{(3)} choose $i=M$ whenever the tensor has a nonzero component in the $M$ summand of \eqref{eq:vacprod}, and $i=0$ otherwise. Then maximize $s_*$ within label $i$ and choose $t_*$ as before. For $a'\in(M^i)'_A$, $A\le s_*$, and $v\in M^i_{t_*}$ the test \eqref{eq:alltest} becomes
\begin{equation}\label{eq:singlevac}
             f(z)=\sum_{b,u}z^{s+t}
                \big(v,Y_{(M^i)'}^{\rm op}(a',1)\mathcal B_j(b,z)u\big).
\end{equation}
Here $j$ is the label of $b$, and the opposite action takes $(M^i)'\times V$ to $(M^i)'$. At zero all powers through $B(a)$ vanish by \eqref{eq:vacprod}.

For each fixed $j$, include all the channels of \eqref{eq:modulefour} in the sum with the same multipliers $z^{s+t}$. These sums transform by constant matrices under monodromy. Indeed the two generating loops see only the labels, since within each label the weights differ by integers, and the extra multipliers have the same monodromy for fixed $j$. Thus $f$ belongs to a continuation-stable space of dimension at most $d$ by counting the channels at zero. In \textup{(3)} this is at most three by \eqref{eq:ranktwist}, one for $j=0$ and at most two for $j=M$. With $h=h_{\min}$ every branch has orders at least
\[
                   h,\qquad h-2a,\qquad h-2a
\]
at $0,1,\infty$, respectively. In particular the order bound at infinity uses $h+s-t_*-(s+t)$. If $f\ne0$, include it in a basis of this space of dimension $p\le d$. The sum of the basis orders at the three punctures minus $\binom p2$ is at most zero by \eqref{eq:sphereorders}, but strictly greater than
\[
             B(a)+(3p-1)h-4pa-\binom p2\ \ge\ -(p+1)h\ge0 .
\]
Here $a-h\ge0$ and $h\le0$. Thus $f=0$.

We now isolate \eqref{eq:onetest} at $1$. In \textup{(1)} and \textup{(2)} a contribution through label $p$ would require
\[
              h_p+n=s-s_*\le0,\qquad
              s-s_*\equiv h_j-h_i\pmod{\Z}
\]
for some integer $n\ge0$, including the Taylor orders of the regular factors. Thus \eqref{eq:separatevac} excludes every nonvacuum label.

In \textup{(3)} with $i=M$, terms with $j=0$ have integral powers, whereas $-A-s_*\equiv-2h_M$ is nonintegral by \eqref{eq:ranktwist}. For $j=M$ the nonvacuum channel misses the desired power by $h_M$ modulo $\Z$. If $i=0$ only $j=0$ occurs. In every case the coefficient is exactly \eqref{eq:onetest}, nonzero for suitable $a',v$ since the space of choices of $J$ is spanned by the opposite action. This contradicts $f=0$.
\end{proof}

\subsection{Separating the vacuum in the full matrix problem}\label{sec:loopdensity}

Return to the tensor $X$ of \eqref{eq:alltest}, with arbitrary fixed output label $k$. We want one cutoff that works for all the input labels and multiplicities at once. Put $f_i=\operatorname{FPdim}M^i$ and $F=\operatorname{FPdim}\operatorname{Rep}(V)=\sum_i f_i^2$ and take
\begin{equation}\label{eq:shortiter}
       D\ge F^3,\qquad L(a)=32D(a+D),\qquad H\ge\max(2,\max_i|h_i|).
\end{equation}
We use the following consequence of \eqref{eq:sphereorders} in the density and reconstruction arguments. Consider a function as in \cref{lem:orders}\textup{(1)} with at most five punctures and scalar continuation space of dimension $d\le D$. For $a\ge0$ suppose every branch has order at least $-3a$ at every puncture. Then a branch of order greater than $L(a)-4a$ at any one puncture forces vanishing. Indeed, include this branch in the basis at that puncture. If it were nonzero the sum of all the basis orders would be greater than
\begin{equation}\label{eq:loopcost}
              L(a)-4a-3a(5d-1)\ge3\binom d2 ,
\end{equation}
contradicting \eqref{eq:sphereorders}.

\emph{What is needed at weight zero.}
Let $\mathcal Y_{k^\vee,k}$ denote the product with one component for each simple output and each basis intertwining operator. For a number $a_*\ge H$ consider the condition
\begin{equation}\label{eq:unittensor}
 \mathbf1\ \in\
 \operatorname{span}\{\proj_{0}\mathcal Y_{k^\vee,k}(x',1)x:
        x'\in M^{k^\vee}_{\le a_*},\ x\in M^k_{\le a_*}\},
\end{equation}
where the projection keeps weight zero in \emph{all} outputs. The vector on the left is the vacuum in the component $\mathcal B_{k^\vee}$ and zero in every other component. If no nonvacuum summand of any $k^\vee\boxtimes k$ contains vectors of weight zero, dual lowest vectors suffice with $a_*=H$. We construct the required pairs in general in \cref{sec:internalend}.

\begin{theorem}\label{prop:loopdensity}
Let $V$ be strongly rational and take $D,L,H$ as in \eqref{eq:shortiter}. For positive $V$ take any $a\ge H$. In general take $a\ge a_*\ge H$ where \eqref{eq:unittensor} holds for every label. One such $a_*$ is given in \eqref{eq:unitall}. Put $B(a)=L(a)-4a$. For every simple output $M^k$ the map
\begin{equation}\label{eq:allinput}
 \bigoplus_{j,i}\mathcal I_{ji}^k\otimes M^j_{\le a}\otimes M^i_{\le a}
       \longrightarrow M^k_{\le B(a)},\qquad
 I\otimes b\otimes u\longmapsto\proj_{\le B(a)}I(b,1)u
\end{equation}
is injective. Equivalently, for each $j$ and any choice of bases of the intertwining spaces the map
\begin{equation}\label{eq:alldensity}
 \begin{aligned}
 M^j_{\le B(a)}&\longrightarrow
   \bigoplus_{i,k,\alpha}\operatorname{Hom}_{\C}
                   (M^i_{\le a},M^k_{\le a}),\\
 b&\longmapsto\big(\proj_{\le a}I_\alpha^k(b,1)|_{M^i_{\le a}}\big)_{i,k,\alpha}
 \end{aligned}
\end{equation}
is surjective, where $\alpha$ ranges over a basis of $\mathcal I_{ji}^k$ for each $i,k$. In particular \eqref{eq:uniformdensity} holds for all simples with this cutoff.
\end{theorem}

Here one fixes a single output module in \eqref{eq:allinput}, allowing cancellation across all input weights, labels and fusion multiplicities. In \cref{prop:ioinj} one uses all outputs, with the smaller cutoff used in \cref{prop:tensorio,thm:fusionthermal}.

\begin{proof}
By \eqref{eq:rotatetest} the transpose of \eqref{eq:alldensity} is \eqref{eq:allinput} with output $j^\vee$, up to the indicated invertible changes. Taking $j=0$ gives \eqref{eq:uniformdensity}. We need only prove injectivity of \eqref{eq:allinput}.

Take a nonzero kernel tensor. In \eqref{eq:alltest} choose $s_*$ maximal over all labels, then $J,a',v$ making \eqref{eq:onetest} nonzero. Write $f_{J,p}$ for the contribution to $f_J$ through label $p$ at $1$. We shall show that $f_J$ vanishes. For positive $V$ this already leads to a contradiction. In general we show in addition that its vacuum part $f_{J,0}$ vanishes separately.

\emph{The direct test.}
At zero the initial branch of $f_J$ has order greater than $B(a)$ by the kernel hypothesis, since the coefficient at $z^l$ only uses the sum of the output vectors of weight $l$. By \eqref{eq:modulefour} every branch has order at least $-3a$ at each puncture. The lower bounds are $h_{\min}$ at zero, $h_{\min}-s-A$ at one and $h_{\min}-t_*-t$ at infinity, term by term.

For fixed $j,i$ and basis element $I$, all the terms with these data start in the same channel $J,I$. The multipliers $z^{s+t}$ have common monodromy since the levels are integers. Counting all possible continuations of each such sum gives the dimension bound
\[
  \sum_{j,i}N_{ji}^k\dim\operatorname{Hom}
           (j_*^\vee\boxtimes j\boxtimes i,i_*)
  \ \le\ \frac{f_{j_*}}{f_{i_*}}\sum_{j,i}N_{ji}^k f_jf_i
  \ =\ \frac{f_{j_*}f_k}{f_{i_*}}F\ \le\ F^2 .
\]
Here $\sum_i N_{ji}^k f_i=f_j f_k$. Thus \eqref{eq:loopcost} gives $f_J=0$.

For positive $V$ the proof ends here. Indeed a contribution to $(1-z)^{-A-s_*}$ would require an intermediate weight at most $s-s_*\le0$. Only the vacuum contributes, in contradiction to \eqref{eq:onetest}.

\emph{Separating channels with the same exponent.}
If several channels can contribute to that power we will use two more fields to separate them. The multipliers we need are
\[
                   \sigma_{mp}=\frac{S_{mp}S_{00}}{S_{m0}S_{0p}} .
\]
To obtain row $m$, use \eqref{eq:unittensor} with $k=m^\vee$. Thus $x^\prime$ has label $m$ and $x$ has label $m^\vee$. For each homogeneous pair $x^\prime,x$ apply to the output of $J$ the module operator
\begin{equation}\label{eq:extraprobe}
           Y_{i_*}\big(\mathcal B_m(x',y'-y)x,y\big)
\end{equation}
initially with $y'>y$ larger than the finite positions and $y'-y$ small. The resulting function of $z$ still vanishes. Indeed, for $l\le B(a)$ the sum $\sum I_l(b,u)$ is already zero in $M^k_l$ before applying $J$ or either additional field. Thus the initial branch at zero still has order greater than $B(a)$. At either new puncture $y,y'$ the bound $-3a$ follows from the same collision estimate, since the new weights are at most $a$. The other three bounds are unchanged. In the preceding count the Hom space now has two additional source factors $m\boxtimes m^\vee$ on the left. The dimension estimate is therefore multiplied by $f_m^2\le F$, giving at most $F^3\le D$. Apply \eqref{eq:loopcost} with five punctures. Since $y,y'$ vary in an open set the vanishing persists under continuation in all positions.

For the continuation with two additional fields, we use convergence and associativity for products of intertwining operators \cite[Theorems 3.5, 3.7 and Remark 3.8]{HDiff}. More explicitly, pass to an ordered product by reassociation. Each exchange of adjacent insertions uses the four-point change of basis on the two adjacent operators of \cref{sec:fusion}. One can first make it with the other intermediate weights fixed and the remaining positions outside the exchange disk, then sum by convergence and continue. Thus continuation acts on the channels independently of the input vectors. The expansions at collisions and at infinity have rational powers, so the local determinant multipliers used for the Wronskian have finite order.

With $1,z$ close together, move $y$ once around a disk containing just these points and return. Choose the direction giving the double braiding $c_{p,m^\vee}c_{m^\vee,p}$ when the disk has label $p$. For each homogeneous pair extract the coefficient of $(y'-y)^{-\wt x'-\wt x}$ with $y$ fixed. This selects weight zero in the collision at $y$. Combine the coefficients as in \eqref{eq:unittensor} to retain precisely the vacuum, even if other labels contain weight zero.

Before the motion the additional pair also fused through the unit. Thus by naturality and the hexagons the resulting endomorphism of $p$ is the partial trace of the double braiding, normalized to give the identity without motion. It acts by the same scalar in every multiplicity slot. Write $d_j=S_{j0}/S_{00}$ for the categorical dimension. Taking the trace on $p$ gives the scalar
\[
  \frac{\operatorname{tr}_{\rm cat}(c_{p,m^\vee}c_{m^\vee,p})}
       {d_{m^\vee}d_p}
    =\frac{S_{mp}/S_{00}}{d_m d_p}=\sigma_{mp}
\]
by \cite[Theorem 3.10 and its proof]{DLN}. The dual on the moving label accounts for the dualized first argument in that trace formula. Continue the resulting identity back to the initial positions.

Applying this operation to the zero functions gives, for every $m$,
\[
                         \sum_p\sigma_{mp} f_{J,p}(z)=0 ,
\]
and the matrix $(\sigma_{mp})$ is invertible since it is obtained from $S$ by scaling rows and columns by nonzero numbers. In particular $f_{J,0}=0$, which contradicts \eqref{eq:onetest}. This proves injectivity in general.
\end{proof}

\subsection{A uniform length bound in a fusion category}\label{sec:shortact}

We need to reach every vector in a column of intertwining operators in a number of steps independent of the weight multiplicities. The problem is to pass from an action on $Q$ to the action on $Q\boxtimes X$ when $X$ is simple but need not be invertible. Two steps let us remove a copy of the unit from the second factor. By choosing which dual to tensor with first, we can arrange that these copies account for a fixed fraction of the dimension.

We use just semisimplicity of the underlying category, rigidity and Frobenius--Perron dimensions. Write $f_X=\operatorname{FPdim}X$ and $\mathbf1$ for the tensor unit. An action of $B$ on $Q$ means a morphism $B\boxtimes Q\to Q$, with no relations imposed. On $Q\boxtimes X$ it acts on the first factor. Write $BU$ for the image of the action on a subobject $U$, and $B^nU$ for the image after $n$ steps.

\begin{theorem}\label{thm:shortact}
Let $\mathcal D$ be a fusion category of Frobenius--Perron dimension at most an integer $R\ge2$. Suppose an action of $B$ on $Q\ne0$ satisfies the following conditions.
\begin{enumerate}
\item Some map $\mathbf1\to B$ acts as the identity, and $BU=Q$ for every nonzero subobject $U\subset Q$.
\item For every simple $Y$ the maps $Q\to Q\boxtimes Y$ commuting with the action are zero for $Y\ne\mathbf1$, and scalar for $Y=\mathbf1$.
\end{enumerate}
Put
\begin{equation}\label{eq:wordlength}
 J=R\lceil\log_2R\rceil,\qquad
                    n(R)=1+2R^{J+1}.
\end{equation}
Then for every simple $X$ and every nonzero $U\subset Q\boxtimes X$,
\[
                    B^{n(R)}U=Q\boxtimes X .
\]
Assuming \textup{(1)}, a sufficient condition for \textup{(2)} is that some family of maps $\mathbf1\to B$ induce endomorphisms of $Q$ with common kernel isomorphic to $\mathbf1$.
\end{theorem}

\begin{proof}
For the last assertion, a commuting map takes the common kernel to its tensor product with $Y$. Its restriction there determines it by \textup{(1)}. This gives \textup{(2)} by simplicity of the unit.

Write $q=f_Q$. For $U\subset Q\boxtimes Z$ its \emph{support} is the smallest $Z'\subseteq Z$ with $U\subseteq Q\boxtimes Z'$. It is the image of the contraction $Q^\vee\boxtimes U\to Z$. Thus full support is preserved on tensoring on the right and on projecting the second factor onto a quotient. The spaces $B^jU$ increase and have the same support as $U$.

\emph{Removing a copy of the unit.}
Suppose $U$ has full support in $Z$, and $\pi:Z\to\mathbf1$ is nonzero. Write $p=\id_Q\boxtimes\pi$. Then
\begin{equation}\label{eq:losscopy}
       p(BU)=Q,\qquad
       B^2U\cap\ker p\ \text{has full support in }\ker\pi .
\end{equation}
The first assertion follows from $p(U)\ne0$ and \textup{(1)}. For the second let $Z'$ be the indicated support. Modulo $Q\boxtimes Z'$ the inclusion of $B^2U$ factors through $p$ by a map
\[
                       Q\longrightarrow Q\boxtimes(Z/Z').
\]
It commutes with $B$, as is seen by lifting from $Q$ to $BU$ and acting once. Its image has full support since it contains the image of $U$. By \textup{(2)} the quotient $Z/Z'$ is therefore a single copy of the unit. Thus $Z'=\ker\pi$.

\emph{Removing a fixed fraction.}
For $U$ of full support in $Z\ne0$ consider the fraction of the dimension still missing after $t$ actions,
\[
        d_t(U,Z)=1-\frac{f_{B^tU}}{q f_Z}.
\]
Tensoring on the right by any nonzero object preserves this fraction. For a decomposition $Z=\mathbf1\oplus Z'$ take $U'=B^2U\cap(Q\boxtimes Z')$. By \eqref{eq:losscopy} it has full support in $Z'$, and
\begin{equation}\label{eq:actchain}
             f_Z\,d_{t+2}(U,Z)\le f_{Z'}\,d_t(U',Z').
\end{equation}
Indeed $B^{t+2}U$ projects onto $Q$ and contains $B^tU'$ in the kernel. If $Z'=0$ the right side is zero.

Choose a simple $Y$ of multiplicity $m=[Z:Y]\ge f_Z f_Y/R$. Otherwise summing after multiplication by $f_Y$ would give $f_Z<f_Z\sum_Y f_Y^2/R\le f_Z$. Tensor by $Y^\vee$ and remove the $m$ copies of the unit in $Z\boxtimes Y^\vee$ one at a time. For the remaining pair $\widetilde U,\widetilde Z$, iteration of \eqref{eq:actchain} gives
\begin{equation}\label{eq:actiongap}
  d_{t+2m}(U,Z)
       \le \frac{f_{\widetilde Z}}{f_Z f_Y}\,d_t(\widetilde U,\widetilde Z),
   \qquad \frac{f_{\widetilde Z}}{f_Z f_Y}
       =1-\frac{m}{f_Z f_Y}\le 1-\frac1R .
\end{equation}

Start with $Z=X$ simple, so every nonzero $U$ has full support. Repeat this procedure $J$ times, stopping if nothing remains. If $s$ copies have been removed so far and the current object is $Z$, the next step changes $s+f_Z$ to
\[
             s+m+f_{\widetilde Z}=s+f_Z f_Y\le R(s+f_Z).
\]
Thus the total number of copies removed is at most $R^J f_X\le R^{J+1}$. Each costs two actions. Reading \eqref{eq:actiongap} back from the last pair, where the missing fraction is at most one, gives
\[
          d_{n(R)-1}(U,X)\le (1-1/R)^J<1/R
\]
since $(1-1/R)^R<1/2$.

\emph{One last step.}
Put $t=n(R)-1$. The quotient $P=(Q\boxtimes X)/B^tU$ satisfies
\[
                       f_P<q f_X/R\le q/f_X .
\]
By adjunction the quotient map gives a map $Q\to P\boxtimes X^\vee$ with nonzero kernel $K$. Hence $K\boxtimes X\subseteq B^tU$. Acting once more gives $Q\boxtimes X$ by \textup{(1)}.
\end{proof}

\subsection{Interpolation with a fixed input}\label{sec:internalend}

We now construct the pair required by \eqref{eq:unittensor}. In fact we can prescribe the entries of any one column of intertwining operators. Use $F,D,L,H$ from \eqref{eq:shortiter}. Choose an integer $R\ge\max(2,F)$ and put
\begin{equation}\label{eq:actionsdepth}
                 e=\lceil\log_2(2n(R))\rceil ,
\end{equation}
where $n(R)$ is given by \eqref{eq:wordlength}. Superscripts $\circ e$ indicate iteration.

\begin{theorem}\label{thm:vacmatrix}
Let $V$ be strongly rational. Take $a\ge H$, a nonzero $u\in M^k_s$ and a weight $t$, with $s,t\le a$. For every simple label $j$ and any bases $(I^p_\alpha)_\alpha$ of $\mathcal I_{jk}^p$, the following map is onto.
\begin{equation}\label{eq:onecolumn}
 M^j_{\le L^{\circ e}(a)}
   \longrightarrow \bigoplus_{p,\alpha} M^p_t,\qquad
      b\longmapsto\big(\proj_t I^p_\alpha(b,1)u\big)_{p,\alpha}.
\end{equation}
\end{theorem}

\begin{proof}
There are two steps. First we reach an arbitrary column by a product of at most $2n(R)$ operators, all with input states of weight at most $a$. Then we replace adjacent pairs simultaneously. One such replacement changes the weight bound from $a_0$ to $L(a_0)$, so $e$ replacements give the asserted cutoff. We keep the fusion multiplicities in both steps by working in the opposite category.

\emph{Packaging the coefficient spaces.}
Use the opposite linear category $\mathcal D=\operatorname{Rep}(V)^{\rm op}$, with the tensor factors in the same order and with the opposite inverse associator. This is a fusion category. Write $i$ also for its simple object of label $i$ and use $\boxtimes$ for its tensor product. A tensor product with a vector space denotes a multiplicity space. Put
\[
 Q_s=\bigoplus_i M^i_s\otimes i,\qquad Q=\bigoplus_{s\le a} Q_s .
\]
Thus a vector of $M^i_s$ is a map $i\to Q_s$ in $\mathcal D$.

For $s,t\le a$ and a homogeneous $w\in M^i$ use the map
\begin{equation}\label{eq:internalletter}
        C_{ts}(w)\colon i\boxtimes Q_s\longrightarrow Q_t
\end{equation}
whose $j,k$ block is the sum over basis operators $I\in\mathcal I_{ij}^k$ of
\[
         I_t(w,-)\otimes I^* .
\]
Here $I^*\colon i\boxtimes j\to k$ in $\mathcal D$ is the inclusion $k\to i\boxtimes j$ in the original category dual to the projection $I$. In particular $I'I^*=\delta_{I',I}\id_k$ in the original category. The sum is independent of the basis, since a basis change acts on the two factors by mutually inverse matrices. A letter will mean the whole map $C_{ts}(w)$, with $s,t$ specified and all simple labels in $Q_s,Q_t$ retained.

Take one copy of each input space for each ordered pair of weights $s,t$ occurring in $Q$. For $a_0\ge a$ we get a single action
\[
 A(a_0)=\bigoplus_{s,t\le a}\ \bigoplus_i M^i_{\le a_0}\otimes i,
      \qquad \rho_{a_0}\colon A(a_0)\boxtimes Q\longrightarrow Q .
\]
On the copy indexed by $s,t$ use \eqref{eq:internalletter} from $Q_s$ to $Q_t$ and zero on all other weights. In particular $\vac$ in the $s,s$ copy acts as the weight projection. Their sum gives the identity.

\emph{Reaching a prescribed column.}
Use $B=A(a)\boxtimes A(a)$ acting by two successive letters. Since the identity is available, every single letter acts through $B$ as well.

Given a nonzero map $Y\to Q$ from a simple object, take a weight $r$ where the corresponding vector is nonzero. Use a letter from $r$ to zero with a vector of label $Y^\vee$ in weight $r$, or one of its $L(1)$-descendants. By \eqref{eq:pairinverse} some such letter has nonzero vacuum coefficient. Restricting the source $Y^\vee\boxtimes Y$ to the unit summand gives precisely the vacuum line in $Q_0$. From the vacuum a second letter reaches every vector by creation. Thus $B\boxtimes Y\to Q$ is onto.

The sum of the weight projections with $s\ne0$ and the block $C_{10}(\omega)$ have common kernel the vacuum line. Indeed $C_{10}(\omega)$ acts on $Q_0$ as $L(-1)$, with the zero map understood if $Q_1=0$. By \eqref{eq:vactrans} its kernel consists of the images of $\vac$ under module maps from $V$, so only the vacuum line survives. Apply \cref{thm:shortact} to the nonzero map
\[
      \mathbf1\longrightarrow k\boxtimes k^\vee
          \xrightarrow{u\boxtimes\id} Q\boxtimes k^\vee .
\]
It gives an epimorphism $B^{\boxtimes n(R)}\to Q\boxtimes k^\vee$. In other words, $2n(R)$ successive actions suffice, starting from $u$ with the $k^\vee$ factor carried along.

\emph{Replacing two actions by one.}
We claim that for $a_0\ge a$ there is a map
\begin{equation}\label{eq:internalproduct}
         P\colon A(a_0)\boxtimes A(a_0)\longrightarrow A(L(a_0)),
     \qquad \rho_{a_0}(\id\boxtimes \rho_{a_0})
                 =\rho_{L(a_0)}(P\boxtimes\id).
\end{equation}
By semisimplicity it suffices to find the replacement on each simple summand of each pair of letters. Incompatible intermediate weights give zero.

Take basis states $w\in M^i_\alpha,b\in M^j_\beta$ of weights through $a_0$, a simple label $x$ and a morphism $f\colon x\to i\boxtimes j$ in $\mathcal D$. It is an operator $I_f\in\mathcal I_{ij}^x$ in the original category. For fixed $s,t\le a$ consider the series in $\operatorname{Hom}_{\mathcal D}(x\boxtimes Q_s,Q_t)$
\[
   \sum_r z^{r-\beta-s}\,
       C_{tr}(w)(\id_i\boxtimes C_{rs}(b))(f\boxtimes\id_{Q_s}),
\]
with associators understood. Here $r$ ranges over all intermediate weights, extending the definition \eqref{eq:internalletter} to these blocks. Its expansion near $1$ is
\begin{equation}\label{eq:internaliterate}
        \sum_v(1-z)^{v-\alpha-\beta}z^{t-v-s}
                 C_{ts}\big((I_f)_v(w,b)\big).
\end{equation}
To see the role of the opposite category, pair the block from $l$ to $k$ with $Z\colon x\boxtimes l\to k$ in the original category. For a product through $d$ with operators $U\in\mathcal I_{jl}^d$ and $W\in\mathcal I_{id}^k$, its coefficient is the scalar on $k$ given by
\[
                Z(I_f\boxtimes\id_l)(\id_i\boxtimes U^*)W^* .
\]
This is precisely the coefficient of the product channel in the expansion of the iterate $Z(I_f\boxtimes\id_l)$, by the dual basis identity. Associativity therefore gives \eqref{eq:internaliterate}.

Apply any linear functional on the indicated Hom space killing $C_{ts}(d)$ for all $d\in M^x_{\le L(a_0)}$. By \eqref{eq:internaliterate} the initial branch of the resulting function has order greater than $L(a_0)-2a_0$ at $1$. Its scalar continuations span a space of dimension at most
\[
    \sum_{l,k}N_{xl}^k
      \dim\operatorname{Hom}(i\boxtimes j\boxtimes l,k)
        \le\sum_{l,k}N_{xl}^k f_i f_j f_l/f_k
        \le F^{5/2}\le D .
\]
Indeed for each basis element at $x,l,k$ the outside matrix coefficients are combined with the same tensor of input and dual output vectors through every continuation. We used $\sum_l f_l N_{xl}^k=f_x f_k$ and at most $F$ simple labels. Every branch has order at least $-3a_0$ at $0,1,\infty$ by \eqref{eq:modulefour} and its expansions. Hence the function vanishes by \eqref{eq:loopcost}. Taking the coefficient at zero for the chosen intermediate weight $r\le a$ shows that the composite on $f$ belongs to the span of the $C_{ts}(d)$. Choose such a $d$ by linearity. Putting its map $x\to A(L(a_0))$ in the $s,t$ copy defines $P$ on this summand and proves \eqref{eq:internalproduct}.

\emph{Reading off the column.}
Pad the $2n(R)$ letters with identities to length $2^e$. Replace adjacent pairs simultaneously, repeating $e$ times. The epimorphism constructed above thus factors through the action of a single letter on $u$,
\[
              A(L^{\circ e}(a))\longrightarrow Q\boxtimes k^\vee .
\]
This map too is onto. Apply $\operatorname{Hom}_{\mathcal D}(j,-)$ and project to weight $t$. By semisimplicity and adjunction we can prescribe any map $j\boxtimes k\to Q_t$. Only the $s,t$ copy of label $j$ in the source contributes. Its vector $b$ gives exactly the entries in \eqref{eq:onecolumn} by \eqref{eq:internalletter}.
\end{proof}

To get \eqref{eq:unittensor} take $j=k^\vee$, a nonzero lowest vector $u$ of $M^k$, and $t=0$ in \eqref{eq:onecolumn}. Prescribe $\vac$ in the vacuum component and zero in every other component. With $a=H$ in \cref{thm:vacmatrix} we obtain the required pair at
\begin{equation}\label{eq:unitall}
                          a_*=L^{\circ e}(H).
\end{equation}
This proves the asserted choice of cutoff in \cref{prop:loopdensity}.

\subsection{Recovering the module actions and the intertwiners}\label{sec:recovertable}

Here are sufficient cutoffs. Use any integer $R\ge2$ bounding the Frobenius--Perron dimensions of the two categories, for instance an integer majorant of $D(r)$ in \cref{prop:effchars}. Write $A=\max\{0,C/24+(R-1)/2\}$ and take
\[
                u=\lceil\log_2(2n(R))\rceil
\]
as in \eqref{eq:actionsdepth}. If both VOAs are positive, take $u=0$. Put
\begin{equation}\label{eq:barecut}
\begin{aligned}
 H_0&=\left\lceil\max\{R,C/4+5(R-1)/2,A+J(R,A)\}\right\rceil,\\
 L(a)&=32R^3(a+R^3),\qquad H=L^{\circ u}(H_0),\\
 K&=L^{\circ2}(H),\qquad b=L^{\circ4}(H),\qquad P=4L(b),\\
 n_0&=\left\lceil P+H+J(2R,H)+RP/6\right\rceil .
\end{aligned}
\end{equation}
The superscript denotes iteration, and $J(d,A)=(d-1)(A+d/12)$. These bounds are linear in $1+\max(C,0)$ for fixed $R,u$. Both $R$ and $u$ may be chosen in terms of $r$ alone. We make no assumption on a bound for $\dim R_V$.

To read the proof, start at the small end of the cutoffs. The weights through $H$ contain all lowest spaces. We distinguish each intertwining operator through $L(H)$ and compare four-point functions there using coefficients through $K=L(L(H))$. To recover the operators through $K$ we use vacuum channels with inputs through $L(K)$, hence module actions through $b=L(L(K))$. Finally $P$ bounds the states used in the traces recovering those actions, and $n_0$ bounds the coefficients of the traces. The proof follows this list in reverse.

The key point is that a trace with possibly negative coefficients still pairs a direct sum of matrix algebras nondegenerately when each coefficient is nonzero. The modular transform of the vacuum trace supplies just such a trace. We first bound the weights needed to replace a product of modes by single modes. We will use the same calculation and \cref{lem:pairedvac} for limits of VOA structures in \cref{sec:orbrec}.

\begin{lemma}\label[lemma]{lem:moderange}
Let $V$ be a VOA of CFT type. Suppose the modules under consideration have real conformal weights bounded below by $-H$, where $H$ is a nonnegative integer. Take a product of $l\ge1$ modes of homogeneous states $u_1,\ldots,u_l$ in the VOA, acting along a fixed sequence of weights in $[-H,b]$, for an integer $b\ge0$. On the initial weight space it is a linear combination of single modes of the same total degree. The states in these modes can be formed using products through weight
\[
                     \sum_j\wt u_j+2(l-1)(b+H).
\]
The formula is common to all the modules.
\end{lemma}

\begin{proof}
For two consecutive modes $a_p u_q$, let $t$ be the intermediate weight and $s$ the final weight. Use \eqref{eq:singlemode} with $e=\wt a+b+H$, since every entering weight is at most $b$. We have $i\le e$ because $e$ is a nonnegative integer. The entire inner sum vanishes for $j>t+H$. Indeed each term $P_{j+l}=a_{p-j-l}u_{q+j+l}v$ in the proof of \eqref{eq:singlemode} passes through weight $t-j-l<-H$. Thus the new states have weights
\[
   \wt(a_{p-e-j+i}u)=\wt u+s-t+e+j-i
                         \le\wt a+\wt u+2(b+H).
\]

Each replacement leaves the weights at the two ends unchanged. Repeating proves the lemma.
\end{proof}

\begin{proof}[\hypertarget{proof-barerecover}{Proof} of \cref{thm:barerecover}]
Identify the two tables through $n_0$, with the possible exception of the product having all three weights $n_0$. For the smaller set of modes this follows from \cref{thm:onedegree}. We will need the top space only for traces of states through $P<n_0$. Their central charges agree by $\omega_3\omega$. In each VOA the rank is at most $R$, the effective central charge is at most $24A$ and all lowest weights lie in $[-H,H]$ by \eqref{eq:minweight}, \eqref{eq:fpchannels} and \cref{lem:twistlevel}. The number $H$ suffices for \cref{lem:recoverall} by \cref{cor:numericalrecover}.

We use two estimates for any integer $a\ge H$.
\begin{enumerate}
\item Take $D=R^3$ and use $H_0$ for $H$ in \eqref{eq:shortiter}. The same numerical bounds give $H_0\ge\max(2,\max_i|h_i|)$. For positive VOAs we use the direct proof of \cref{prop:loopdensity} with $H=H_0$. Otherwise $H$ in \eqref{eq:barecut} suffices for \eqref{eq:unittensor} by \cref{thm:vacmatrix}. In either case we have surjectivity in \eqref{eq:alldensity} with $B(a)=L(a)-4a$.

\item For fixed external weights at most $a$, a scalar four-point function from either VOA is determined, even in comparison with the other VOA, by its terms through intermediate weight $L(a)$ at any one of the three punctures. Here the labels and matrices of continuation need not yet be identified. Indeed a difference of scalar functions has continuation space of dimension $p\le2R$ by \eqref{eq:fpchannels}. All orders at all punctures are at least $-3a$, and at the specified puncture the difference has order greater than $L(a)-2a$. At $1$ one uses the triangular expansion with factor $z^{D-t-C}$ in the notation of \cref{sec:fusion}. Thus \eqref{eq:loopcost} gives vanishing with $D=R^3\ge2R$. The same proof applies to a sum of channels within either system.
\end{enumerate}

\emph{Step 1. Recover all the actions through $b$.}
Let
\[
             E=\bigoplus_i\End(M^i_{\le b}),\qquad
             \ell(X)=\sum_i S_{0i}\tr(X_i).
\]
Use as generators of the vector space $E$ the blocks from weight $t$ to $s$ of the action at $1$ of states $w\in V_{\le B(b)}$, with all other blocks set to zero. These span by the first estimate. We can index them in the same way on both sides, allowing zero blocks. Use weights in $[-H,b]$ with denominators dividing the common level bound of \cref{lem:twistlevel}. For homogeneous $w$ and integral $t-s$ the block uses $w_{\wt w+t-s-1}$. The other blocks are zero.

We claim that the values of $\ell$ on products of two or three generators are the same on the two sides. Only a cycle of matching weights contributes. On its starting weight space the projections can be omitted since each mode has the specified degree. By \cref{lem:moderange} the product is a sum of zero modes of states of weights at most $3B(b)+4(b+H)\le P$, identified by the given table. Split each state into its bracket weight components. This uses only $L[0]$ on $V_{\le P}$, hence gives the same components in both tables.

For a component $w$ of bracket weight $k\le P$, the vacuum traces $Z_0(w)$ agree. In fact the table gives their coefficients through exponent $n_0-c/24$. A nonzero difference has at most $2R$ independent translates in weight $k$, with orders at least $-H$. As in \eqref{eq:levelval} its order would be at most
\[
                         J(2R,H)+2Rk/12
\]
by \eqref{eq:cusporders} for the full group. But $n_0-c/24\ge J(2R,H)+2RP/12$ by \eqref{eq:barecut}, since $H\ge c/24$. Thus $Z_0(w)|_k\sh$ agrees as well. Its coefficient at exponent $t-c/24$ is exactly the required weighted trace on the space of weight $t$.

Since every $S_{0i}\ne0$, the pairing $\ell(XY)$ on $E$ is nondegenerate. The values on pairs of generators give all linear relations, and the values on triples then give the multiplication. The resulting algebra isomorphism matches the simple matrix blocks up to permutation. On each block it is induced by an isomorphism of the underlying spaces, preserving the weights because the blocks of the vacuum give the grading projections. All modules are present since $b\ge H$. The vacuum module matches by the given identification through $b$, which intertwines the generators by definition.

The identification also matches dual labels and we can take the module isomorphisms to preserve the chosen pairings. Indeed the adjoint operation on these blocks uses the contragredient formula with $L(1)$ on the state $w$, so is preserved by the algebra isomorphism. It exchanges dual blocks. On each pair the two resulting perfect pairings differ by a scalar since the full matrix algebra acts. For two distinct dual labels choose the reverse pairing by transposition and rescale one module isomorphism. On a self-dual block rescale by a square root of the required factor. This works for an alternating pairing as well as for a symmetric one. The vacuum pairing already agrees by \eqref{eq:contract}.

\emph{Step 2. Recover the spaces of operators.}
By \eqref{eq:allinput}, for any two fixed nonzero lowest vectors $b_0\in M^j$, $a_0\in M^i$ and any output label $k$, the map
\begin{equation}\label{eq:onepairio}
           \mathcal I_{ji}^k\longrightarrow M^k_{\le L(H)},\qquad
           I\longmapsto\proj_{\le L(H)} I(b_0,1)a_0
\end{equation}
is injective. We will use it for both families of operators in \cref{lem:pairedvac}.

Put $K=L^{\circ2}(H)$. We compare the arrays of coefficients of every intertwining operator with all three weights at most $K$. First the vacuum iterates \eqref{eq:crossvac} on the two sides agree for all four weights at most $L(K)$. Their coefficients at $1$ through intermediate weight $b=L(L(K))$ agree by Step~1 and contragredience \cite[(4.54)]{LiReg}. Apply our second estimate. On expanding the continuation at zero, \cref{lem:pairedvac} therefore identifies the sums
\begin{equation}\label{eq:barepair}
                  \sum_{k,\alpha}
                  \big(v,J_\alpha^k(a',1) I_{\alpha,t}^k(u,a)\big)
\end{equation}
over all intermediate labels with a given weight $t$. Here $u$ denotes the input called $b$ in \eqref{eq:crossvac}.

It suffices to test the intermediate vector against a row and return the result to one fixed lowest vector. Fix $k$, nonzero lowest vectors $x\in M^k$ and $a'\in M^{j^\vee}$, and a functional $\lambda$ on $M^k_t$ with $t\le K$. By \eqref{eq:uniformdensity} at $K$ the map
\[
                y\longmapsto\lambda(y)x
\]
on that space, zero on the other labels, is a sum of blocks of modes $w_m$ for homogeneous $w$ of weight at most $B(K)$, with output weight $h_k$. Step~1 gives the same expression on both sides.

We can insert this map between the two operators of \eqref{eq:barepair} for $\wt u,\wt a\le K$. Indeed each summand uses only
\begin{equation}\label{eq:barecomm}
  w_m I_t(u,a)=I_{h_k}(u,w_m a)+
                     \sum_{l\ge0}\binom ml I_{h_k}(w_l u,a),
            \qquad m=\wt w+t-h_k-1 .
\end{equation}
The two changed inputs have weights at most $2K+H$ and $K+B(K)$ respectively, hence at most $L(K)$. They are known by Step~1. The sum is finite by truncation. Apply \eqref{eq:barepair} at weight $h_k$ to each pair of changed inputs on the right of \eqref{eq:barecomm}. Summing the chosen blocks cancels every other intermediate label of the original weight $t$, even if it also contains weight $h_k$. We obtain the same values
\[
                \sum_\alpha (v,J_\alpha^k(a',1)x)\,
                               \lambda(I_{\alpha,t}^k(u,a))
\]
in both VOAs, also as $\lambda,t,u,a$ vary.

By \eqref{eq:onepairio} for the $J$'s, varying $v$ through $L(H)$ prescribes all the scalar coefficients in this sum independently. Its image as an array in $\lambda,t,u,a$ is therefore exactly the space of truncated $I$'s. By \eqref{eq:onepairio} for the $I$'s, truncation through $K$ is injective. This identifies the fusion multiplicities and lets us choose matching bases of operators through $K$. Keep the given actions, their opposites and the vacuum operators, which already agree.

\emph{Step 3. Recover fusing and exchange.}
Put $a_1=L(H)$. We first check independence of the product channels as families on external inputs through $a_1$. In a relation take the coefficient at the lowest weight $h_k$ of a chosen intermediate label. Fix the second inner input at a nonzero lowest vector. By \eqref{eq:alldensity} at $H$, varying the first input through $B(H)\le a_1$ prescribes a nonzero lowest vector of $M^k$ in one chosen slot and zero in all other slots at this weight. The exponent at zero depends on the weight of this first input. Extract the coefficient for each homogeneous input first and only then take the linear combination. We are left with a relation on the outer operators. Fix their first input at a nonzero lowest vector and use \eqref{eq:onepairio} to conclude that every coefficient in that slot is zero.

In the bases of Step~2 the expansions of each product and each iterate through intermediate weight $L(a_1)=K$ agree for these external inputs. The second estimate identifies their analytic continuations along the same paths. Express each iterate in the independent product basis to see that the fusing matrices agree. Skew symmetry gives the exchange matrices, since in \eqref{eq:skewio} translation only raises weights and the operators are distinguished by \eqref{eq:onepairio}. The twists already agree by the gradings.

\emph{Step 4. Extend the identification.}
We have now supplied precisely the common bases, continuation matrices and products used in \cref{lem:recoverall}. Run its induction with starting weight $K\ge H$. This gives a VOA isomorphism agreeing with the given map through $K$.

To prove uniqueness, let an automorphism act trivially on $V_{\le K}$. It permutes the simple modules by transport. On weights through $L(H)$ it fixes the actions of all states used in \eqref{eq:uniformdensity}, since $B(L(H))\le K$. Simultaneous surjectivity forces the permutation to be trivial and the transporting maps to be scalars on these truncations. Normalize the maps to be the identity there. They act trivially on every intertwining space by \eqref{eq:onepairio}. Thus they preserve all the products of \cref{prop:modulespan}, and also the Virasoro actions. Induction from $H$ by that proposition makes them the identity everywhere. On the vacuum module the transporting map fixing the vacuum is the original automorphism.

Finally take the lattices of \cref{thm:manyhandles} with $k=\lfloor\sqrt{r'}/10\rfloor$ and charge $c=8r'$. Below \eqref{eq:heavy} all lattice vectors belong to the common full-rank sublattice given by $u=0$ in \eqref{eq:glueA}. The associated subVOA has the same conformal vector and contains all the spaces in those weights. Thus the examples have identical tables below $c/16-O(c^{3/4})$. They are holomorphic and pairwise nonisomorphic.
\end{proof}

\begin{corollary}\label[corollary]{cor:barealgo}
Under the hypotheses of \cref{thm:barerecover}, the action on weights through $K$ is faithful on $\Aut(V)$. Its image is exactly the restriction of the group of isomorphisms of the table through $n_0$ to itself.

Given rational $C$, the rank bound and such a table or the indicated degree $-1$ modes over a number field, known to come from a VOA in the stated class, one can compute a presentation of that VOA, the data of \cref{thm:arithmetic,thm:algcat} and the above image of $\Aut(V)$. No bound on $\dim R_V$ need be supplied.
\end{corollary}

\begin{proof}
The group assertion follows by existence and uniqueness. Its description uses only polynomial equations and projection, both effective over the algebraic numbers. For a presentation run \cref{thm:arithmetic} with successive positive integer bounds on $\dim R_V$. Keep the strongly rational entries satisfying the charge and rank bounds. If the input is known to come from a positive VOA and the shorter cutoff for that class is used, retain only positive VOAs by checking the lowest weights. Test isomorphism of the given data by polynomial equations, adjoining inverse matrices. A complex solution gives an algebraic one. The existence hypothesis ensures that a match occurs, and the theorem shows that the first match suffices. This procedure makes no decision about realizability of arbitrary input tables.
\end{proof}

\section{Positivity, rank two and recognition of subalgebras}\label{sec:small}

In this section we impose additional conditions on the characters or fusion rules. We first study the sign of the lowest weights. We then use two pairs of dual insertions to bound the top weight of $R_V$ in rank two and to recognize Virasoro subalgebras in higher rank.

\subsection{The vacuum character with a bound on the number of twists}

We first explain how to use \cref{lem:twistlevel} when the number of distinct twists is bounded but the number of modules is unknown. In this case \cref{cor:thermal} still controls the vacuum character if we have an upper bound for $c_{\rm eff}$.

The next observation lets us compute expansions at other cusps by linear algebra. We give the details because later we will need to determine a modular matrix even when two simple characters coincide.

\begin{lemma}\label[lemma]{lem:cuspcompute}
Let $N\ge3$, $k\in\Z_{\ge0}$, $m\in\Z_{\ge0}$ and put $\Delta=\eta^{24}$. Suppose $f$ is of weight $k$ on $\Gamma(N)$ with $\Delta^m f$ holomorphic on $\HH$ and at every cusp. Assume that the expansion of $f$ in powers of $q^{1/N}$ is given over a number field $K$ through order
\[
             \frac{\mu k}{12}+(\mu-1)m\quad\text{in }q,\qquad
             \mu=[\SL:\{\pm\id\}\Gamma(N)].
\]
Then for every $g\in\SL$ one can compute any specified coefficient of $f|_k g$ over $K(e^{2\pi i/N})$.
\end{lemma}

\begin{proof}
Write $G=\SL/(\{\pm\id\}\Gamma(N))$ and $F=\Delta^m f$, of weight $h=k+12m$. We know $F$ through order $h\mu/12$. This determines it uniquely by \eqref{eq:cusporders} applied to the line spanned by a nonzero difference, with subgroup $\{\pm\id\}\Gamma(N)$. All the other orders are nonnegative. We will recover $F$ by a finite linear system.

\emph{Two torsion points distinguish the translates.}
For $v=(a,b)\ne0$ modulo $N$ use the torsion values
\[
 A_v(\tau)=(2\pi i)^{-2}\wp\big((a\tau+b)/N,\tau\big),\qquad
 B_v(\tau)=(2\pi i)^{-3}\wp'\big((a\tau+b)/N,\tau\big)
\]
for the lattice $\Z+\Z\tau$. They have weights two and three, with slash action $v\mapsto vg$ by scaling the lattice. They are holomorphic at every cusp. Indeed for $0\le a<N$ and $x=e^{2\pi ib/N}q^{a/N}$ the partial fraction expansion, summed along the integer period first, gives
\[
 A_v=\frac1{12}+\frac{x}{(1-x)^2}
     +\sum_{l\ge1}\left(\frac{q^l x}{(1-q^l x)^2}
               +\frac{q^l/x}{(1-q^l/x)^2}-\frac{2q^l}{(1-q^l)^2}\right).
\]
Apply $x\partial_x$ before substitution for $B_v$. Thus every translate has an effective expansion over $\Q(e^{2\pi i/N})$.

Take $u=(1,0)$ and $v=(0,1)$. Write $\mathcal R$ for the rows of order $N$ in $(\Z/N\Z)^2$, taken up to sign. The values $A_r$, $r\in\mathcal R$, are distinct at every $\tau\in\HH$ because $\wp$ separates points up to sign. Moreover the only $g\in G$ fixing both $u$ and $v$ modulo sign is the identity. Indeed the determinant forces the two signs to agree since $N>2$. Put
\[
          L_r(X)=\prod_{s\in\mathcal R,\ s\ne r}(X-A_s),
                      \qquad d=|\mathcal R|-1 .
\]
For even $h$ set $J=1$ and for odd $h$ set $J=B_v$. In the latter case $J$ has no zero in $\HH$ since $v$ has order greater than two. Let $w$ be the even weight of $JF$.

\emph{Interpolation.}
Form the polynomial
\[
        P(X,Y)=\sum_{g\in G} ((JF)|_w g)\,L_{ug}(X)L_{vg}(Y).
\]
Its coefficient of $X^iY^j$ is a holomorphic level-one form of weight $w+2(2d-i-j)$, since a modular transformation acts by right multiplication on the summation index. At $(A_u,A_v)$ only the identity contributes. Hence
\[
        F=\frac{P(A_u,A_v)}{J\,L_u(A_u)L_v(A_v)} .
\]

We do not need to know any translate of $F$ to find such a formula. For $0\le i,j\le d$ use unknown linear combinations of the monomials in $E_4,E_6$ of the indicated weights as coefficients of $P$. Every trial quotient is modular on $\Gamma(N)$ and holomorphic on $\HH$. At each cusp relabel the torsion points and expand. Require all negative powers to vanish, and at infinity match the given series of $F$ through order $h\mu/12$. These are finite linear conditions since each denominator is known and nonzero as a series, so its leading power can be found.

The displayed construction gives consistency over $\C$, hence a solution over $K(e^{2\pi i/N})$ by row reduction. Every solution gives $F$ by the order bound. To compute $f|_k g$, relabel the torsion points by $g$ and divide by $\Delta^m$. For odd $h$ use the actual row $vg$ in the factor $B_{vg}$, since $B_{-r}=-B_r$.
\end{proof}

\begin{theorem}\label{thm:spectrum}
Fix a nonnegative rational number $C$ and a positive integer $b$. Among strongly rational VOAs with $c_{\rm eff}\le C$ and at most $b$ distinct lowest weights of simple modules modulo $\Z$, there are only finitely many vacuum characters. From $C,b$ one can compute a common cutoff and a finite list containing the vacuum characters truncated to this cutoff. Different vacuum characters have different truncations. Given also a rational exponent, one can compute a finite list containing all possible values of the corresponding Fourier coefficient of $\chi_V(-1/\tau)$.
\end{theorem}

\begin{proof}
The number of distinct residues is the number of distinct eigenvalues of $T$. Put $L=L(b)$ and $A=C/24$. By \cref{lem:twistlevel} it suffices to keep the powers from $-A$ through $J(2b^3,A)$ of reduced denominator at most $30b^2$. The first nonzero coefficient determines $c$. The coefficients in any bounded interval admit computable integral upper bounds by \cref{cor:thermal} and \eqref{eq:twistspread}. This proves finiteness and gives the lists for the vacuum character.

To compute a list for a Fourier coefficient after inversion, use \cref{lem:cuspcompute} with $N=L$, $k=0$ and $m=\lceil A\rceil$. The required longer truncations are bounded by the same estimates. For each, discard it if the finite linear system in that lemma is inconsistent. Otherwise choose one solution and record the desired coefficient of the resulting quotient after inversion. For a truncation coming from an actual character this calculation is exact. For the other truncations the division still makes sense as a Laurent series, and extra values in the finite list are allowed.
\end{proof}

\subsection{The vacuum character and positivity}\label{sec:positivity}

The next result uses the vacuum character alone. It allows negative nonintegral lowest weights and categorical dimensions of either sign.

\begin{corollary}\label[corollary]{cor:onechar}
Fix a vacuum character $f$. Among strongly rational VOAs for which no simple module other than the vacuum module has a vector of conformal weight zero, there are only finitely many isomorphism classes with $\chi_V=f$. In particular this holds among positive strongly rational VOAs.
\end{corollary}

\begin{proof}
We may suppose $f$ occurs. Its lowest exponent gives $c$. By hypothesis, in the expansion at infinity of $f(-1/\tau)$ the coefficient of $q^{-c/24}$ is precisely $S_{00}$. Thus $f$ determines the algebraic number
\[
                  \beta=S_{00}^{-2}=\sum_i d_i^2,
                  \qquad d_i=S_{0i}/S_{00}.
\]
Here we used symmetry and $S^2$ equal to charge conjugation. Each $d_i$ is a nonzero totally real algebraic integer. Indeed the dimension character makes $d_i$ an eigenvalue of the integral fusion matrix $N_i$. Since $d_i=d_{i^\vee}$ and $N_{i^\vee}=N_i^t$ by rigidity, $2d_i$ is an eigenvalue of the real symmetric integral matrix $N_i+N_i^t$. All its conjugates are therefore real.

In a number field containing all the $d_i$, the average of $\sigma(d_i)^2$ over all embeddings $\sigma$ is at least one. This follows from the arithmetic and geometric mean inequality and the nonzero integral norm. Summing over $i$ gives the rank bound
\[
 \rank\operatorname{Rep}(V)\le
 \frac{\operatorname{Tr}_{\Q(\beta)/\Q}(\beta)}{[\Q(\beta):\Q]},
\]
since averaging the conjugates of $\beta$ is independent of the field used. Apply \cref{thm:rankintro}.
\end{proof}

\begin{corollary}\label[corollary]{cor:fewtwists}
Fix $C\in\Q_{\ge0}$ and $b\in\Z_{>0}$. Up to isomorphism there are only finitely many strongly rational VOAs such that
\begin{enumerate}
\item $c_{\rm eff}\le C$ and at most $b$ distinct twists occur on the simple modules,
\item the vacuum module is the only simple module containing a vector of conformal weight zero.
\end{enumerate}
There are computable bounds for the rank and the fusion multiplicities and a computable finite list of truncations containing and distinguishing the character vectors. For positive strongly rational VOAs one can just bound $c$ and the number of distinct twists.
\end{corollary}

\begin{proof}
Finiteness follows from \cref{thm:spectrum,cor:onechar}. For effectivity, compute a finite list containing the possible values of $S_{00}$ by \cref{thm:spectrum}, using the possible values of $c$ given by the first term of the vacuum character. Discard zeros. Take an integer $B\ge1$ bounding the absolute values of all conjugates of the resulting numbers $\beta=S_{00}^{-2}$. The rank is at most $B$ by the trace bound above. Also $|\sigma(d_i)|\le\sqrt B$ for all embeddings, since $\sigma(\beta)=\sum_i \sigma(d_i)^2$ with real summands before squaring. Each $d_i$ has degree at most $L=L(b)$ by \cref{lem:twistlevel}. Its nonzero integral norm gives $|d_i|\ge B^{-(L-1)/2}$, whence $|S_{0i}|\ge B^{-L/2}$. The fusion matrices are unitarily diagonalized by $S$ with eigenvalues $S_{ji}/S_{0i}$ by the Verlinde formula \cite{HVer,DLN}. Thus every fusion multiplicity is at most $B^{L/2}$. Apply \cref{prop:effchars}. For positive $V$ the second condition holds and $c_{\rm eff}=c$.
\end{proof}

\subsubsection{A test on any one Galois orbit}

Recall from \cref{lem:minprimary} that $o$ denotes the label whose column gives the positive dimension character. We allow ties at the minimum weight.

A fusion category is \emph{pseudo-unitary} if its global dimension equals its Frobenius--Perron dimension. This does not specify a spherical structure. It is \emph{weakly integral} if its Frobenius--Perron dimension is an integer. For the sign and size of the categorical dimensions in this case see \cite[Remark 6.3 and Lemma 6.4]{DLN}. Write $\widehat\sigma$ for the permutation of the simple labels determined by $\sigma(S_{ij})=\pm S_{\widehat\sigma(i),j}$ with a sign depending only on $\sigma,i$, for $\sigma$ in the Galois group of the cyclotomic field of \cref{lem:twistlevel}.

We first separate the part of a possible tie that comes from a weakly integral subcategory. We formulate the argument so that it also applies when the contragredient of the vacuum is not the vacuum.

\begin{lemma}\label[lemma]{lem:integralties}
Suppose the fusion coefficients of a braided fusion category are given by the Verlinde formula for a symmetric unitary matrix $S$ with nonzero vacuum row entries. Let $p$ be a column of nonnegative integers with $Sp>0$ and $S^2p=p$. Use $O=M^o$ for the simple corresponding to the Frobenius--Perron character, $f_i=\operatorname{FPdim}M^i$ and $F=\sum_i f_i^2$. Then $S_{io}=f_i/\sqrt F$, and
\[
              p_o=\sum_i f_i(Sp)_i/\sqrt F>0 .
\]
If $p_o=1$ and $X$ is a nonunit simple with $(\operatorname{FPdim}X)^2\in\Z$, then
\begin{equation}\label{eq:integralties}
                  \sum_i [X\boxtimes O:M^i]\,p_i=0 .
\end{equation}
For $p_o=1$ there is a largest fusion subcategory $\mathcal E$ in which \eqref{eq:integralties} holds for every nonunit simple. A fusion subcategory is contained in $\mathcal E$ as soon as its adjoint subcategory is.
\end{lemma}

\begin{proof}
The column ratios give $S_{io}=f_i S_{0o}$ and unitarity gives $|S_{0o}|=1/\sqrt F$. The sign follows from
\[
            p_o=(S^2p)_o=S_{0o}\sum_i f_i(Sp)_i .
\]
The sum is strictly positive and $p_o\ge0$, so $S_{0o}>0$.

Put $P=\bigoplus_i p_i M^i$. Fusion by $P\boxtimes O^\vee$ has positive definite matrix. Indeed $N_O^{\mathsf T}=N_{O^\vee}$ and its product with $N_P$ is unitarily diagonalized by $S$ with eigenvalues
\[
                       (Sp)_j S_{oj}/|S_{0j}|^2>0 .
\]
For any fusion subcategory $\mathcal E$ take the sum $R$ of the summands of $P\boxtimes O^\vee$ in $\mathcal E$, with their multiplicities. Fusion by $R$ in $\mathcal E$ is a principal submatrix by rigidity. In particular every character of the fusion ring of $\mathcal E$ takes $R$ to a totally positive algebraic integer.

Suppose $p_o=1$. The coefficient of the unit in $P\boxtimes O^\vee$ is one. Equation \eqref{eq:integralties} for $X$ says that the coefficient of $X$ is zero. Write $A$ for the fusion matrix of $P\boxtimes O^\vee$. We use the following observation. Its entries satisfy
\[
                     A_{ii}=A_{jj}=1,\quad i\ne j
                          \quad\Longrightarrow\quad A_{ij}=0.
\]
Indeed $|A_{ij}|<1$ by positive definiteness and the entries are integral. If two fusion subcategories have the stated property, every simple $i$ of the first and $j$ of the second has diagonal entry one by rigidity. Thus every nonunit summand of $M^i\boxtimes(M^j)^\vee$ has coefficient zero. These summands and the unit exhaust the simple objects of the join by the braiding. This proves existence of the largest subcategory. If the adjoint subcategory has the property, the diagonal entries throughout the original subcategory are one, giving the last assertion by the same observation with $j=0$.

Now let $\mathcal E$ be weakly integral. Its Drinfeld center is nondegenerate and weakly integral, and the braiding gives a fully faithful tensor embedding of $\mathcal E$ into it \cite[Section 2.3]{DMNO}. Take the positive spherical structure on the center \cite[Propositions 8.23 and 8.24]{ENO1}. Let $w_j$ be the squares of the entries of its normalized vacuum row. They are positive rationals of sum one \cite[Lemma 6.4]{DLN}. The Verlinde characters of the center restrict to characters of $\mathcal E$. Writing $\lambda_j$ for their values on $R$, we obtain
\[
                 \sum_j w_j\lambda_j=[R:\mathbf1]=p_o=1 .
\]
Average over the Galois group of a splitting field. Every $\lambda_j$ has average at least one by the arithmetic and geometric mean inequality and its nonzero integral norm. Equality requires $\lambda_j=1$. Thus all the $\lambda_j$ are one and $R=\mathbf1$.

Finally $X$ as in the statement generates a weakly integral subcategory. Indeed every simple $Y$ in it is a summand of a word in $X,X^\vee$. Under a field embedding the Frobenius--Perron dimension of the word changes at most by a sign, since $f_X^2\in\Z$. Each conjugate of a summand's dimension has modulus at most that dimension by the spectral radius of its fusion matrix. Equality in the triangle inequality therefore forces every summand's dimension to acquire the same sign as the whole word. Thus $(\operatorname{FPdim}Y)^2$ is a rational algebraic integer. Apply the preceding argument to this subcategory and use rigidity to read off the multiplicity of $X$ in $R$.
\end{proof}

\begin{lemma}\label[lemma]{lem:galtest}
In \cref{lem:integralties} suppose $p_o=1$, $S$ is cyclotomic with Galois acting by signed permutations of the rows, and $O$ is a unit of the integral fusion ring. Choose any one Galois orbit $\mathcal O$ of simple labels. Then $P=\sum_i p_i[M^i]$ equals $[O]$ if and only if $p_i=0$ for each $i\ne o$ with positive coefficient in at least one of the virtual classes
\[
              [M^a][(M^a)^\vee][O^\vee]^{-1},
                        \qquad a\in\mathcal O .
\]
The unit hypothesis means $\det N_O=\pm1$. It holds in particular if $o$ is a Galois translate of a simple current.
\end{lemma}

\begin{proof}
The eigenvalues $\lambda_j=(Sp)_j/S_{oj}$ of fusion by $P[O]^{-1}$ are positive, hence totally positive algebraic integers since the matrix is integral. Its diagonal entry at $a$ is the scalar product of $P$ with the indicated virtual class in the orthonormal simple basis. The term at $o$ contributes one. Under the test the remaining terms are nonpositive. Thus
\begin{equation}\label{eq:galmean}
 \sum_j w_j\lambda_j\le1,\qquad
            w_j=\frac{1}{|\mathcal O|}\sum_{a\in\mathcal O}|S_{aj}|^2 .
\end{equation}
The weights sum to one and are rational since Galois commutes with complex conjugation. Some can vanish, but $w_o>0$. Averaging as in \cref{lem:integralties} gives $\lambda_o=1$. Since $\lambda_o=\sum_i p_i f_i/f_o$ and $p_o=1$, this proves $P=[O]$. The converse is immediate.

Finally the determinant is the product of $S_{oj}/S_{0j}$. For a simple current the numerator row has entrywise the same absolute values as the vacuum row, by the permutation fusion matrix. Taking a Galois translate permutes these absolute values by symmetry and the column signs. Thus the integral determinant has absolute value one in the asserted case.
\end{proof}

\begin{proposition}\label[proposition]{prop:weakint}
Let $V$ be strongly rational with pseudo-unitary module category. Then all its categorical dimensions of simple modules are positive and $h_{\min}=0$. Every nonvacuum simple with integral squared Frobenius--Perron dimension has strictly positive lowest weight. There is a largest fusion subcategory whose nonvacuum simples all have strictly positive lowest weights. It contains every fusion subcategory with this property on its adjoint subcategory.

Choose any one Galois orbit $\mathcal O$ of simple labels. For positivity of $V$ it is necessary and sufficient to check strict positivity just for the simples of nonintegral squared Frobenius--Perron dimension occurring in
\[
               M^a\boxtimes(M^a)^\vee,\qquad a\in\mathcal O .
\]
In particular every strongly rational VOA with weakly integral fusion rules is positive.
\end{proposition}

\begin{proof}
Write $f_i=\operatorname{FPdim} M^i$. With $d_i$ as in \cref{cor:onechar}, $|d_i|\le f_i$ by the spectral radius of the fusion matrix, hence $|d_i|=f_i$ for every $i$ by equality of the sums of squares. Comparing the norms of columns $0,o$ of $S$ gives $|S_{0o}|=|S_{00}|$. Thus $f_o=1$ and $M^o$ is a simple current. By \cref{lem:minprimary} its lowest weight is at most zero. Dong, Sun and Wang \cite[Theorem 3]{DSW} show that any nonvacuum simple current has strictly positive lowest weight. Consequently $o=0$ and $p_o=1$ by CFT type. Now \cref{lem:integralties} excludes every nonvacuum simple with integral squared Frobenius--Perron dimension from the minimum. Since $O=V$, the largest subcategory in the lemma is exactly the one asserted here. The weakly integral case follows by \cite[Propositions 8.23 and 8.24]{ENO1} and \cite[Lemma 6.4]{DLN}.

Apply \cref{lem:galtest} with $O=V$, using \cite[Theorem II]{DLN}. We have already excluded the nonvacuum simples of integral squared Frobenius--Perron dimension, so this gives exactly the stated test.
\end{proof}

\subsubsection{Unitarity of four-point monodromy}

We next give a sufficient condition on the braided category alone which uses no arithmetic hypotheses. M\"oller and Rayhaun \cite[Proposition 3.10 and the discussion preceding it]{MR} give a condition on the modular data and ask about the implications of unitarity of the category. Dong, Sun and Wang \cite[Theorem 3 and Proposition 5.2]{DSW} prove strict positivity for nonvacuum simple currents, using four-point functions with a single channel. We use all the channels with external labels of minimum weight in a fusion subcategory. The argument works even when the ambient category has simple modules of negative weight.

\begin{theorem}\label{thm:unitary}
Let $V$ be strongly rational and let $\mathcal C$ be any fusion subcategory of $\operatorname{Rep}(V)$. Write $h_{\mathcal C}$ for the minimum of the lowest conformal weights in $\mathcal C$, including that of the vacuum module. The following conditions are equivalent.
\begin{enumerate}
\item Every nonvacuum simple object of $\mathcal C$ has strictly positive lowest weight.
\item The monodromy representations on the four-point channel spaces of \cref{sec:fusion} are unitarizable whenever the four external labels belong to $\mathcal C$ and all have lowest weight $h_{\mathcal C}$.
\end{enumerate}
In particular \textup{(1)} holds if $\mathcal C$ is braided equivalent to a unitary braided fusion category or is weakly group-theoretical.
\end{theorem}

Here unitarizable means that there exists a positive definite Hermitian form preserved by continuation around $0$ and $1$ in the cross-ratio variable. We make no assumption on a Hermitian form on the VOA or its modules.

\begin{proof}
The monodromy condition holds for a unitary braided category, since the action on the morphism spaces is given by associativity and braid isomorphisms, and passing to dual spaces preserves unitarizability. It also holds under \textup{(1)}, when the only external label in question is the tensor unit.

Suppose the monodromy condition holds and put $h=h_{\mathcal C}\le0$. Take all four inputs of \eqref{eq:modulefour} of weight $h$ in $\mathcal C$. The intermediate labels belong to $\mathcal C$, so we may take all three cutoffs equal to $h$ in \cref{lem:wr4}. Some such column is nonzero by the vacuum channel at $1$, using dual pairs of nonzero pairing in \eqref{eq:pairingio}. Hence $3h\le4h$ and $h=0$. All orders are now nonnegative, so the columns are constant by \cref{lem:orders}.

We use this constancy to construct a commutative algebra in $\mathcal C$. For an object $X$ put $H(X)=X_0$, the subspace of conformal weight zero. The universal intertwining operator for $X,Y$ gives a natural map
\[
       \mu_{X,Y}:H(X)\otimes H(Y)\longrightarrow H(X\boxtimes Y)
\]
by projection to weight zero. Explicitly, composition with $H(f)$ for $f:X\boxtimes Y\to M^i$ gives the coefficient of $z^0$ in the intertwining operator corresponding to $f$. This also defines the map by semisimplicity. The vacuum is a unit by the module and creation properties. Exchange of the two inputs is compatible with the braiding by \eqref{eq:skewio}, since $e^{zL(-1)}$ does not change the weight-zero projection on nonnegatively graded outputs. To check associativity, compose the two iterated maps with all morphisms from the triple tensor product to simples, identifying the two bracketings by the associator. Pair the outputs with weight-zero vectors in the dual modules. On the interval $0<z<1$ these two evaluations are the limits of the same four-point function at $0$ and $1$. Indeed the terms of positive intermediate weight tend to zero in the respective expansions. The limits agree by constancy, proving associativity.

For simple objects in $\mathcal C$ write $p_i=\dim H(M^i)$ and put
\[
                 P=\bigoplus_i H(M^i)^*\otimes M^i .
\]
Under $H(X)=\operatorname{Hom}_{\mathcal C}(P,X)$, the maps $\mu_{X,Y}$ are induced by a coproduct $\Delta:P\to P\boxtimes P$. Namely $\Delta=\mu_{P,P}(\id_P,\id_P)$ and naturality gives $\mu_{X,Y}(f,g)=(f\boxtimes g)\Delta$. The unit of $H$ supplies a counit. Thus $P$ is a coassociative cocommutative coalgebra and $A=P^\vee$ a commutative associative algebra. The multiplicities of $A$ are $p_i$, since $p_{i^\vee}=p_i$. In particular it is connected, meaning $\dim\operatorname{Hom}_{\mathcal C}(V,A)=1$, and has trivial twist.

The pairing on $A$ given by multiplication followed by projection to the unit is nondegenerate. Indeed, dually consider $\Delta$ on the unique unit summand of $P$. Testing its component in the $i,i^\vee$ summands against $f:P\to M^i$, $g:P\to M^{i^\vee}$ and the evaluation to $V$ gives exactly the vacuum coefficient of $\mathcal B_i$ on the corresponding weight-zero vectors, up to a nonzero scalar. By \eqref{eq:pairingio} this is a perfect pairing of the two multiplicity spaces. These are all the blocks of the copairing.

\emph{Why the weight-zero algebra is semisimple.}
The algebra object $A$ is simple. An ideal containing the unit is all of $A$. Any other ideal has zero projection to the unit by semisimplicity and connectedness, contradicting nondegeneracy unless the ideal is zero. Hence $A$ is exact by \cite[Theorem 7.1]{CSZ}. Since the tensor unit is projective, all $A$-modules are projective. Thus the module category is semisimple and so is the category of $A$-bimodules by \cite[Proposition 2.7]{DMNO}.

Write $\eta,m$ for the unit and product. The corresponding extension $B$ of $V$ is nonnegatively graded by construction, using \cite[Theorem 3.2 and Remark 3.3]{HKL} allowing a larger space in weight zero. With the $(-1)$-product we have
\begin{equation}\label{eq:freezero}
           B_0=H(A)=\operatorname{Hom}(P,A)
        \simeq \operatorname{End}_{A\text{-}A}(A\boxtimes A)^{\rm op}.
\end{equation}
Indeed the free bimodule on the unit is $A\boxtimes A$. An endomorphism is determined by its value on $\eta\boxtimes\eta$, which we write as
\[
        \widetilde f=(f\boxtimes\id_A)\operatorname{coev}_P
          \qquad(f:P\longrightarrow A).
\]
The corresponding endomorphism is $T_f=(m\boxtimes m)(\id_A\boxtimes\widetilde f\boxtimes\id_A)$. For the product $f*g=m(f\boxtimes g)\Delta$ in $B_0$, dualizing $\Delta$ reverses its two factors, so
\[
        \widetilde{f*g}=(m\boxtimes m)
             (\id_A\boxtimes\widetilde g\boxtimes\id_A)\widetilde f
              =T_g\widetilde f .
\]
This gives $T_{f*g}=T_gT_f$ and proves \eqref{eq:freezero}.

\emph{Why only the vacuum remains.}
An idempotent $b\in B_0$ satisfies $Tb=2b_{-1}Tb$ by translation and skew symmetry. Indeed $b_jb=b_jTb=0$ for $j\ge0$ by the weight bound and translation. Thus the iterate formula gives $b_{-1}^2Tb=(b_{-1}b)_{-1}Tb=b_{-1}Tb$, forcing $Tb=0$. By \eqref{eq:vactrans} and connectedness, $\ker T$ in $B$ is the vacuum line.

Thus $0,\vac$ are the only idempotents of $B_0$. By semisimplicity choose a bimodule section $s$ of $m:A\boxtimes A\to A$. The nonzero idempotent $sm$ must be the identity by \eqref{eq:freezero}. Hence $m$ is an isomorphism, so $\operatorname{FPdim}A=1$ and $A=V$. This rules out every nonvacuum weight-zero summand in $\mathcal C$.

Finally, for a weakly group-theoretical braided fusion category the braid group images are finite by Green and Nikshych \cite[Theorem 7.2]{GNik}. Apply this to a direct sum of the external labels. The pure braid actions on the three input factors preserve the corresponding summands, and passage to the channel spaces and their duals preserves finiteness. Averaging gives the required invariant Hermitian forms.
\end{proof}

\subsection{Two pairs of dual labels}\label{sec:lowtrace}

The next estimate will give the second insertion for the two-point traces in ranks two and three. We will also use its equality case to recognize subalgebras from fusion rules.

Write $W^i$ for a simple module of a strongly rational VOA, with lowest weight $h_i$. In a fusion product $ij$ use $n_t(ij)=(N_{ij}^t)^2$ and put
\[
                  H(ij)=\sum_t\left(n_t(ij)h_t+\binom{n_t(ij)}2\right).
\]
All four-point functions below have the conventions of \eqref{eq:modulefour}.

\begin{lemma}\label[lemma]{lem:pairchannels}
Take the labels $j^\vee,i,i^\vee,j$ at $1,z,0,\infty$. Suppose the only common summand of $ii^\vee,jj^\vee$ with trivial twist is the unit. Suppose also that at least one of $j^\vee i,ji$ is multiplicity free with distinct twists on its summands. Then the four-point monodromy is irreducible.

Let $m$ be the number of channels, $s$ the sum of the four input weights and $b$ the sum of lower bounds on the intermediate weights in all three channel bases, with each channel counted separately. For any nonzero vector of functions in the span at these weights,
\begin{equation}\label{eq:NStotal}
                          b-ms\le\binom m2 .
\end{equation}
At equality all the bounds are attained, and the Wronskian has no zeros away from $0,1,\infty$. In computing $b$ from the lowest module weights one can use $H(j^\vee i)$ and $H(ji)$ at one and infinity respectively, including when one of these products has multiplicities.
\end{lemma}

\begin{proof}
At zero the vacuum line is an isolated eigenspace of the loop. At one or infinity we have simple spectrum by hypothesis. Between these two bases the vacuum entry on every eigenline in the second basis is nonzero in both directions. Indeed, by the duality triangles the vacuum contraction and its dual correspond, up to nonzero scalars, to the identity on the relevant tensor product and the categorical trace on its endomorphisms. Each simple projection is nonzero and has nonzero trace. For the pairing at infinity one can exchange the two inputs paired at zero first. This preserves the vacuum line and its dual, with nonzero exchange factors. Any nonzero invariant subspace contains an eigenline in the second basis, hence the vacuum line by projection and then every eigenline in the second basis.

Irreducibility gives linear independence of all the components of a nonzero vector by continuing a putative relation. Use the three channel bases in \eqref{eq:sphereorders} to obtain \eqref{eq:NStotal}. Equality leaves no room for a higher order in any entry or for a zero of the Wronskian away from the punctures. At one the channels through $t$ occur $n_t(j^\vee i)$ times, by rigidity. At infinity they occur $n_t(ji)$ times up to duality, which preserves weights. Within each such group take linear combinations with distinct leading powers. Their orders increase by at least $0,1,\ldots,n_t-1$ over the common lower bound, giving the stated contributions.
\end{proof}

\subsubsection{Detecting a tensor of fixed total weight}

We need just the product to the vacuum module, even when the two input weights vary. For the first terms of a two-point trace we need only inputs killed by $L(1)$. A change of coordinate then keeps the estimate in terms of their total weight.

\begin{lemma}\label[lemma]{lem:channelprobe}
Suppose $ii^\vee$ is multiplicity free with distinct twists on its $m$ summands. Let
\[
          0\ne B=\sum b\otimes c'\ \in
             \bigoplus_{s+t=d} (W^i_s\cap\ker L(1))
                      \otimes(W^{i^\vee}_t\cap\ker L(1)),
            \qquad b\in W^i_s,\quad c'\in W^{i^\vee}_t .
\]
For each summand $p$ in $ii^\vee$ use a basis operator $\mathcal I^p\in\mathcal I_{i\,i^\vee}^p$, with $\mathcal I^0=\mathcal B_i$. Let $l_p$ be the first weight $r$ at which
\[
                  B_r^p=\sum \mathcal I^p_r(b,c')
\]
is nonzero. All $l_p$ are finite and
\begin{equation}\label{eq:traceprobe}
                  \sum_{p\subset ii^\vee} l_p
                   \le 2md+\binom m2-H(ii^\vee)-H(ii).
\end{equation}
More generally take $j$ as in \cref{lem:pairchannels} with $jj^\vee$ multiplicity free, and let $r$ be the number of common summands of $ii^\vee,jj^\vee$. If $a\in W^{j^\vee}_A$, $v\in W^j_E$ satisfy
\begin{equation}\label{eq:leadingtranslate}
                    (v,\mathcal J^p(a,1)e^{-L(1)/2}B^p_{l_p})_j\ne0
\end{equation}
for some common summand $p$ and $\mathcal J^p\in\mathcal I_{j^\vee p}^{j^\vee}$, then
\begin{equation}\label{eq:outsideprobe}
            \sum_{p\subset ii^\vee\cap jj^\vee} l_p
                \le r(d+A+E)+\binom r2-H(j^\vee i)-H(ji).
\end{equation}
\end{lemma}

\begin{proof}
With the outside vectors $a,v$ take the sums of the channels in \eqref{eq:modulefour} for the input pair $b,c'$, multiplying each summand by
\[
                              z^d(1-z)^s .
\]
Here we use basis operators $\mathcal J^p$ for all common summands. The extra powers have the same monodromy for every term. At one and infinity the intermediate labels are the summands of $j^\vee i$ and $(ji)^\vee$, respectively. For label $t$ in those bases the orders are at least $h_t-A$ and $h_t-d-E$, respectively, by the expansions after \eqref{eq:modulefour}.

At zero the component through $p$ has order at least $l_p$, provisionally allowing $+\infty$. If $l_p$ is finite, its coefficient at this power is the left side of \eqref{eq:leadingtranslate}. In fact the $L(1)$ commutator gives
\[
         L(1)\mathcal I^p_u(b,c')
                   =(u-1+2s-d)\mathcal I^p_{u-1}(b,c').
\]
Iterating $\nu$ times shows that $L(1)^\nu B^p_{u+\nu}$ is the sum of $\mathcal I^p_u(b,c')$ with multiplier $\prod_{j=0}^{\nu-1}(u+j+2s-d)$, a polynomial in $s$ with leading coefficient $2^\nu$. Thus for the multiplier $(-1)^\nu\binom s\nu$ from $(1-z)^s$ the same sum is $(-1/2)^\nu L(1)^\nu B^p_{u+\nu}/\nu!$ plus terms involving only $L(1)^j B^p_{u+j}$ for $j<\nu$. All coefficients below $l_p$ vanish and the leading terms give the exponential in \eqref{eq:leadingtranslate}.

By \cref{lem:pairchannels} the components are independent whenever this vector of sums is nonzero. The multipliers modify the monodromy by a scalar character and so preserve irreducibility. The sum of orders at zero is at least the sum of the $l_p$ over the common summands. At the other two points the sum is at least $H(j^\vee i)+H(ji)-r(d+A+E)$. Thus \eqref{eq:sphereorders} gives \eqref{eq:outsideprobe}. Condition \eqref{eq:leadingtranslate} ensures nonvanishing.

For $j=i$ the hypotheses hold by the condition on $ii^\vee$. Choose a nonzero component of $B$ with weights $s_*,t_*$ and take $A=s_*,E=t_*$. The vector of sums is nonzero for some such $a,v$. Indeed at one the coefficient at order $-A$ in the vacuum channel pairs $a$ with $b$ and $v$ with $c'$, up to a fixed nonzero factor. The latter pairing forces $t=t_*$ and hence $s=s_*$. The first is the ordinary pairing up to a scalar by \eqref{eq:pairingio}, since $L(1)b=0$. We obtain finiteness of all $l_p$ and \eqref{eq:traceprobe}.
\end{proof}

\begin{corollary}\label[corollary]{cor:vacuumcutoff}
Let $W^i$ be a simple module of a strongly rational VOA for which $ii^\vee$ is multiplicity free with distinct twists on its $m$ summands. Put
\[
             \delta_i=4mh_i+\binom m2-2H(ii^\vee)-H(ii).
\]
Then $\delta_i$ is a nonnegative integer, and the vacuum product gives an injection
\[
      W^i_{h_i}\otimes W^{i^\vee}_{h_i}\longrightarrow V_{\le\delta_i},
        \qquad b\otimes c'\longmapsto
                           \proj_{\le\delta_i}\mathcal B_i(b,1)c'.
\]
In particular $\delta_i=0$ forces the lowest space to be a line.
\end{corollary}

\begin{proof}
With all four inputs of lowest weight, the product of the three loop determinants gives integrality by the powers after \eqref{eq:modulefour}. The binomial corrections in $H$ are integers. Apply \eqref{eq:traceprobe} with $d=2h_i$, using $l_p\ge h_p$ for $p\ne0$. For every nonzero tensor this gives $0\le l_0\le\delta_i$.
\end{proof}

\begin{corollary}\label[corollary]{cor:firsttrace}
Take $i$ as in \cref{lem:channelprobe}. Let $0\ne x\in V$ be homogeneous with $L(1)x=0$. Write $Y_i$ for the action on $W^i$ and let $d$ be the least $s+t$ with
\[
                  \proj_s Y_i(x,1)W^i_t\ne0 .
\]
There is an ordinary homogeneous $w$ of weight at most
\[
               2md+\binom m2-2H(ii^\vee)-H(ii)
\]
for which
\begin{equation}\label{eq:firsttrace}
             \sum_{s+t=d}
             \tr_{W^i_t}\big(\proj_t Y_i(w,1)\proj_s Y_i(x,1)\big)\ne0 .
\end{equation}
Any upper bound on $l_0$ valid for all the tensors in \cref{lem:channelprobe} at this $d$ will do.
\end{corollary}

\begin{proof}
The minimum exists because the annihilator of a nonzero module is an ideal. Regard the indicated components of $Y_i(x,1)$ as a tensor in the sum of $W^i_s\otimes W^{i^\vee}_t$ using the contragredient pairing. Both slots are killed by $L(1)$. Indeed the $L(1)$ commutator on the output uses components with smaller weight sum, as the term with $Tx$ is obtained by differentiation. On the input side the $T$ commutator shows that the map kills translates from weight $t-1$.

To see the precise rescaling, write the tensor as $\sum b\otimes c'$ with weights $s,t$ as in \cref{lem:channelprobe}. For $w$ of weight $P$, \cite[(4.54)]{LiReg} gives, up to a single nonzero scalar fixed by the choice of $\mathcal B_i$ and pairing,
\[
       (\mathcal B_i(b,1)c',w)
         =e^{\pi i s}\langle c',Y_i(w,-1)b\rangle
         =(-1)^P e^{\pi i t}\langle c',Y_i(w,1)b\rangle .
\]
The two exponentials of $L(1)$ act trivially, and the mode paired with $c'$ has power $t-s-P$. Apply \cref{lem:channelprobe} to $\sum e^{-\pi i t}b\otimes c'$. Pair its first nonzero vacuum output with some $w\in V_{l_0}$. The displayed formula gives \eqref{eq:firsttrace}. Finally use \eqref{eq:traceprobe} and $l_p\ge h_p$ for the stated bound.
\end{proof}

\begin{lemma}\label[lemma]{lem:fibspans}
Let $P$ be a simple module of a strongly rational VOA with $P\boxtimes P\simeq V\oplus P$ and $\theta_P\ne1$. Put $h=h_P$ and $K_P=(7h+1)/2$.
\begin{enumerate}
\item For a nonzero operator $\mathcal I$ of type $\mathcal I_{PP}^P$, every weight $u$ and $\lambda\in\C$, the space $P_u$ is spanned by the projections of $e^{\lambda T}\mathcal I(v,1)w$ with $\wt v+\wt w\le u+K_P$.
\item In \cref{lem:channelprobe} with $i=P$ one has
\[
             l_0\le \min\{4d+1-3h,\ 3d+(3h+3)/2\}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose \textup{(1)} fails for $\lambda=0$, and let $u$ be the least weight where it fails. Choose $0\ne a\in P_u$ annihilating the proposed span under the contragredient pairing. Then $a$ annihilates the weight-$u$ parts of $TP$ and $z_nP$ for $z\in V_+$ and $n<0$. Indeed expand the lower input in the proposed span. Commuting $z_n$ through $\mathcal I(v,1)$ increases the sum of the weights by at most $\wt z-n-1$ since the new first inputs are $z_j v$ with $j\ge0$. Translating a product increases the sum by one. Thus $a$ is primary, by taking adjoints of $T$ and of the modes $L(-m)=\omega_{1-m}$ for $m\ge2$. By \cref{eq:skewio,eq:fixedtranspose}, fields with input $a$ between $V$ and $P$ vanish on blocks of weight sum less than $u$. Between $P$ and $P$ they vanish through sum $u+K_P$.

Take four $P$-inputs with $a$ at the moving point, two top states at $0,1$ and a dual state of weight $u$ at infinity. Choose both pairings nonzero, so the vacuum channel as the moving point goes to infinity is nonzero. There are two channels by \cref{lem:pairchannels}. At zero and one the intermediate weights through $V,P$ are at least $u-h$ and strictly greater than $u+K_P-h$, respectively. At infinity their sum is at least $h$. Thus \eqref{eq:NStotal} gives
\[
                         4u+2K_P-3h<4u+4h+1 ,
\]
a contradiction. For any $\lambda$ the translated span contains $TP_{u-1}$ by induction, since translating a product amounts to translating its two inputs and adding. Modulo this subspace the span is unchanged.

For \textup{(2)}, \eqref{eq:traceprobe} gives $l_0+l_P\le4d+1-2h$, hence the first bound. We may also detect the first output through $P$ using outside weights summing to at most $l_P+K_P$. Indeed transpose \eqref{eq:leadingtranslate} by \cite[(7.13)]{HL2}. The change $e^{L(1)}e^{\pi iL(0)}$ on the outside input preserves each weight truncation, and the other exponential gives translation by $-1/2$ in \textup{(1)}. Now \eqref{eq:outsideprobe} gives $l_0-l_P\le2d+2K_P+1-2h$. Add the two inequalities.
\end{proof}

\subsection{An effective bound for two simple modules}\label{sec:ranktwo}

\begin{theorem}\label{thm:ranktwo}
Let $V$ be strongly rational with exactly two inequivalent simple modules. Then $\tilde c=c_{\rm eff}(V)\le c+24/5$. Put
\[
     b=\min\{\tilde c+1/5,\,3\tilde c/4+21/10\},\qquad
     B=\max\{2,\min\{(7\tilde c-23/5)/3,\,23\tilde c/12+13/10\}\}.
\]
Then
\begin{equation}\label{eq:tworanktop}
        (R_V/([\omega]))_n=0\quad(n>b),\qquad
                   (R_V)_n=0\quad(n>B).
\end{equation}
If the other module has negative lowest weight we may take $b=(\tilde c-2/5)/4$ and $B=b+2$. In all cases $V$ is strongly generated through weight $\max(2,b)$ and an upper bound on $c$ suffices for effective classification.

\end{theorem}

For $L(-22/5,0)$ we have $\tilde c=2/5$. The conformal vector survives in $R_V$ since $V_1=0$, so the cutoff two is attained.

We first give an order estimate at the horizontal half-period. It will let us bound a weight in $R_V$ directly. We pair a string under $L(2)$ with its image under the transpose of multiplication in $R_V$ to make a primary in the tensor square.

\begin{lemma}\label[lemma]{lem:horizontalgap}
Let $V$ be strongly rational, $W^i$ any simple module and $0\ne x\in C_2(V)^\perp$ homogeneous. Let $d_i(x)$ be the least $s+t$ with $\proj_sY_i(x,1)W^i_t\ne0$. No condition on the fusion product $ii^\vee$ is needed. For $z\in V_P$, $u\in W^i$ and $v\in(W^i)'$ homogeneous,
\begin{equation}\label{eq:hgap}
  \big(v,Y_i(z,1)Y_i(x,y)u\big)=0\qquad
            (\wt u+\wt v<d_i(x)-P).
\end{equation}
The same holds in the reversed order. Hence every nonzero coefficient $z_m x$ in $C_2(V)^\perp$ has $d_i(z_m x)\ge d_i(x)-P$. In a horizontal two-point trace with ordinary first insertion $x$ and second insertion of weight $P$, the order with $c/24$ added back is at least $(d_i(x)-P)/2$.
\end{lemma}

\begin{proof}
Set $n=\wt x$ and $s=\wt u$, $t=\wt v$. At zero and infinity the intermediate weights are at least $d_i(x)-s$ and $d_i(x)-t$, respectively. At one the bound is $n-P$ by \eqref{eq:triangular} and skew symmetry. There is only one channel. The scalar estimate \eqref{eq:riemann} shows that nonvanishing requires
\[
                2d_i(x)-s-t+n-P\le n+P+s+t .
\]
This proves \eqref{eq:hgap}. The argument uses only rationality of matrix coefficients of two module actions, so works also for modules before any cofiniteness assertion. Exchange and expansion at one give the other matrix statements. For the trace take $s=t$. Ordinary components of the second insertion of lower weight satisfy the same bound.
\end{proof}

\begin{proof}[Proof of \cref{thm:ranktwo}]
Let $M$ be the nonvacuum simple module, $h=h_M$ and $\theta=e^{2\pi i h}$. We use the two fusion rules and the restriction on $\theta$ in \eqref{eq:ranktwist}, with $d_M=S_{M0}/S_{00}$.

For $0\ne x\in\ker L(1)$ homogeneous in $V$, write the minimum in \cref{cor:firsttrace} on $M$ as $d(x)=2h+j(x)$, with $j(x)\in\Z_{\ge0}$. That corollary supplies an ordinary second insertion of weight at most
\begin{equation}\label{eq:twolimit}
        P_j=
        \begin{cases}
            2j+4h & (M^2=V),\\
            \min\{4j+1+5h,\,3j+\lfloor(15h+3)/2\rfloor\} & (M^2=V+M),
        \end{cases}
                 \qquad j=j(x).
\end{equation}
These bounds use \cref{lem:fibspans}\textup{(2)} in the second case. Taking $x=\vac$ gives $P_0\ge0$. Thus $h\ge1/4$ in the first case. In the second, either $h=-1/5$ or $h\ge2/5$, since for $h>0$ we have $d_M>0$ by \cref{lem:positive} and $d_M=-2\cos(2\pi h)$.

For $h=-1/5$ use \cref{thm:yanglee}\textup{(1)} below, whose proof is independent of the weight bounds here. It gives $V=L(-22/5,0)\otimes H$, with $H$ strongly rational holomorphic by the rank. The charge of $H$ is $\tilde c-2/5$. The weight-four vacuum relation in the first factor gives $[\omega_1]^2=0$ there \cite[Proposition 4.3.2]{GKvac}. By the \hyperlink{proof-c2tensor}{tensor product identity} for $C_2$ and \cref{prop:U} the top weight of $R_V$ is at most $2+c(H)/4$. Modulo $[\omega]$ one can substitute $-[\omega_H]$ for $[\omega_1]$, leaving a quotient of $R_H$. This proves both stronger estimates and implies the displayed uniform bounds since $c(H)$ is a nonnegative multiple of eight.

Assume henceforth $h>0$.

\emph{Step 1. An order estimate.}
Use the two-point traces on $V,M$, or on their pairwise tensor products with the trace vector symmetric in the two labels. For total bracket weight $k$ let $f$ be the vector at $1/2$ and $g$ the vector at $\tau/2$. We allow scalar coefficients modular on $\Gamma_0(2)$ holomorphic at both cusps, included in the weight and transformed by inversion in $g$. For $r=1,2$, respectively, we have
\[
         f|_k\sh=S^{\otimes r}g,\qquad
         f|_k\tht=T_V^{\otimes r} f
\]
by the proof of \cref{lem:twopoint} with \eqref{eq:hseries} and \eqref{eq:ope}, taking products for the tensor square. Here $T_V$ denotes the translation matrix. The span of the entries of $f$ is stable under $\Gamma_0(2)$ in weight $k$. We call an order shifted if $rc/24$ has been added back.

Suppose the vector is nonzero. The vertical component on $V^{\otimes r}$ is nonzero. Indeed the corresponding row of $(S^{-1})^{\otimes r}$ has no zero entries in symmetric coordinates, and translation separates the horizontal entries by the distinct values $1,\theta$ and, for $r=2$, $\theta^2$. For $r=1$ the same argument gives nonvanishing of both vertical components. Their shifted exponents lie in $\tfrac12\Z$ and $h+\tfrac12\Z$, respectively, so $2h\notin\Z$ gives independence. The horizontal shifted orders are at least $0,h$. Thus, if the vertical shifted orders are at least $D/2,d/2$, \eqref{eq:cusporders} for $\Gamma_0(2)$ gives
\begin{equation}\label{eq:onegaptwo}
                     D+d+h\le(k+1)/2+c/4.
\end{equation}
Indeed each vertical bound counts twice, at $\tau/2$ and $(\tau+1)/2$. With $k=0$ and both insertions the vacuum we obtain
\[
                  E=c/4+1/2-3h\ge0 .
\]
This is an integer since $\det S=-1$ and $\det(T_V)^3=-1$ by the modular relations.

\emph{Step 2. The first visible term.}
Take a nonzero vector in $C_2(V)^\perp$ of weight $n$. Let $s$ be the largest number of times we can apply $L(2)$ to it with nonzero result and denote the original vector by $x_s$. Set $x_a=L(2)^{s-a}x_s$, of weight $P+2a$, so $x_0$ is primary of weight $P=n-2s$.

There is an index $0\le\beta\le s$ with
\begin{equation}\label{eq:twolow}
                        2(s-\beta)+j(x_\beta)\le E .
\end{equation}
Indeed use $X(\tau)$ of \eqref{eq:modify} for $x_s$ and a second insertion of bracket weight $P$ whose highest ordinary component pairs nontrivially with $x_0$. The total weight is $2n$. At the horizontal half-period the vacuum coefficient is nonzero. Indeed \eqref{eq:horiz} selects just the term of weight $P$ as in \cref{prop:U}. Vertically the coefficient of $x_a$ has order at least $2(s-a)$ in $q^{1/2}$. Thus in \eqref{eq:onegaptwo} we may take $D=n$ and $d=\min_a(2(s-a)+d(x_a))$. This proves \eqref{eq:twolow}.

When $s=0$ this says $j=j(x_0)\le E$. Take the second insertion of \eqref{eq:twolimit}. Its coefficient \eqref{eq:firsttrace} makes the vertical trace nonzero. Some bracket component still gives a nonzero trace, with weight at most $P_j$. This time \eqref{eq:onegaptwo} gives
\begin{equation}\label{eq:twoquotient}
           n\le P_j+2(E-j)\le P_E.
\end{equation}
This bounds the support of $R_V/([\omega])$, whose dual is the kernel of $L(2)$ on $C_2(V)^\perp$ by \cref{lem:ann}.

\emph{Step 3. A primary in the tensor square.}
To cancel $L(2)$ we need a second string starting at the vacuum. Choose $z\in V_P$ with $(z,x_0)=1$ and put $u_a=(z_{-1})^*x_a$ for the adjoint under the invariant form. Thus $u_0=\vac$. On $C_2(V)^\perp$ this is the transpose of multiplication by $[z]$ in $R_V$. It commutes with $L(2)$ there, since the latter is the transpose of multiplication by $[\omega]$. Hence $L(2)u_a=u_{a-1}$ for $a>0$, so every $u_a$ is nonzero. The adjoint formula and \eqref{eq:ann} give
\[
          u_a=(-1)^P z_{2P-1}x_a,\qquad d(u_a)\ge d(x_a)-P
\]
by \cref{lem:horizontalgap}.

Take the least $\beta$ satisfying \eqref{eq:twolow}. Put $j=j(x_\beta)$, $d=2h+j$, $N=P+2\beta$ and
\[
               y=\sum_{a=0}^\beta(-1)^a u_a\otimes x_{\beta-a}.
\]
This is a primary of weight $N$ in $C_2(V^{\otimes2})^\perp$ by \cref{lem:ann} and the \hyperlink{proof-c2tensor}{tensor product identity} for $C_2$, since the terms under $L(2)$ cancel consecutively. On $V\otimes M$ and $M\otimes V$ the $a$-term requires sums of weights at least
\[
           2a+d(x_{\beta-a}),\qquad d(u_a)+P+2(\beta-a)
                                   \ge d(x_a)+2(\beta-a),
\]
respectively. Both bounds are at least $d$, strictly except at $a=0$ and $a=\beta$ respectively by the choice of $\beta$. Indeed, for $i<\beta$ we have $2(s-i)+j(x_i)>E\ge 2(s-\beta)+j(x_\beta)$, so $2(\beta-i)+d(x_i)>d$.

\emph{Step 4. A nonzero symmetric trace.}
Add each trace to the trace with the two module labels exchanged, keeping the insertions. We claim that with first insertion $y$ we can make the symmetric vertical trace on $V\otimes M$ nonzero using a second insertion of bracket weight
\begin{equation}\label{eq:twoprobe}
                   u\le Q_j=\max(P_j,2j+2).
\end{equation}
First work with ordinary inputs. At sum $d$ use $\vac\otimes w$ with $w$ supplied by \eqref{eq:twolimit} for $x_\beta$. The $V\otimes M$ contribution is nonzero, since only $\vac\otimes x_\beta$ contributes and both weights on $V$ are zero.

Suppose the other contribution cancels this one. It must come from $(-1)^{\beta}u_\beta\otimes x_0$ on $M\otimes V$, at weight sums $D=d-P$ and $P$ in the two factors. Since the second insertion in the first factor is the vacuum, the trace of $o(u_\beta)$ on $M_{D/2}$ is nonzero. In particular $j\ge P$.

Replace the second insertion by $\omega\otimes w'$. This kills the $V\otimes M$ contribution since $L(0)$ kills $V_0$. On $M$ at sum $D$ only the diagonal block of $Y_M(\omega,1)$ contributes. To check this, take two different weights with sum $D$, write $t$ for the smaller and $m>0$ for their difference. By cyclicity we may start the trace at $t$. Commute $L(m)$ or $L(-m)$ past $Y_M(u_\beta,1)$. The reversed product passes through weight $t-m$ and vanishes since $d(u_\beta)\ge D$. The commutator on the diagonal at $t$ uses only $Y_M(u_\beta,1)$, its derivative and, for $m\ge2$, $Y_M(L(2)u_\beta,1)$, by \cref{lem:ann}. The first two give zero since $2t=D-m<D$. For the last, $L(2)u_0=0$ and, if $\beta>0$, minimality of $\beta$ gives
\[
           d(L(2)u_\beta)=d(u_{\beta-1})\ge d(x_{\beta-1})-P>D-2\ge2t
           \qquad(m\ge2).
\]
Thus the trace at sum $D$ is multiplied by $D/2\ne0$, since $D/2$ is a weight of $M$ and $h>0$.

Choose $w'$ to give a nonzero sum on $V$ with $x_0$ at weight sum $P$. This is possible with weight at most $2P$ by \cref{cor:firsttrace} on $V$, since $d_0(x_0)=P$ by \eqref{eq:triangular} and creation. The replacement has total weight at most $2+2P\le2+2j$, giving \eqref{eq:twoprobe} also in the cancellation case. Taking a bracket component preserves nonvanishing for some $u$ as in \eqref{eq:twoprobe}.

\emph{Step 5. The two orders.}
The vertical shifted orders in the symmetric vector are at least
\[
                      N/2,\qquad d/2,\qquad 2h .
\]
The first two entries are nonzero and independent since $2h\notin\Z$. The last is nonzero by the same row argument as for the first. The horizontal entry on $V^{\otimes2}$ has shifted order at least $(N-u)/2$ by \cref{lem:horizontalgap}. If the entries span a three-dimensional space, the other horizontal orders are at least $h,2h$, giving
\[
 N+d+7h+(N-u)/2\le 3(N+u+2)/4+3c/4,
 \qquad 3N\le5u+12E-4j .
\]
If the span has dimension two, the three nonzero vertical entries cannot have disjoint exponent classes modulo $\tfrac12\Z$. Since $2h\notin\Z$, this forces $4h\in\Z$ and the fusion rule $M^2=V$. The horizontal entry on $V^{\otimes2}$ is nonzero. Otherwise the first row of $S^{\otimes2}$ would annihilate the vertical vector, impossible since the mixed entry has a different residue in $q^{1/2}$ from the other two. The other independent horizontal entry has shifted order at least $h$. Thus
\[
 N+d+h+(N-u)/2\le (N+u+1)/2+c/2,
 \qquad 2N\le 2u+4E-1+6h-2j .
\]
Since $n-N\le E-j$ by \eqref{eq:twolow}, we obtain respectively
\begin{equation}\label{eq:twopower}
        3n\le5Q_j+15E-7j,\qquad
        2n\le2Q_j+6E-1+6h-4j .
\end{equation}

\emph{Step 6. Evaluate the bounds.}
The primary bound $P_E$ in \eqref{eq:twoquotient} is $c/2+1-2h$ for $M^2=V$. For $M^2=V+M$ write $J_h=\lfloor(15h+3)/2\rfloor$. Then
\[
           P_E=\min\{c+3-7h,\,3E+J_h\}\le b .
\]
Indeed $J_h=4$ for $h=2/5$, and otherwise $h\ge3/5$. This proves the assertion modulo $[\omega]$ and gives strong generation by \cite[Theorem 4.11]{LiFil}.

For $M^2=V+M$ only the first inequality in \eqref{eq:twopower} occurs. We have $Q_j=P_j$ and the right side is increasing in $j$, so
\[
 \begin{aligned}
      3n&\le\min\{28E+5+25h,\,23E+5J_h\}\\
          &\le\min\{7c-23/5,\,23c/4+39/10\}.
 \end{aligned}
\]
For the second entry use $J_h=4$ at $h=2/5$, and $J_h\le(15h+3)/2$ for $h\ge3/5$.

In the pointed case write $q_0=\max(2,4h)$. The two bounds are $3n\le18E+5q_0$ and $2n\le6E+2q_0-1+6h$. With $c=4E-2+12h$ and $h\ge1/4$ they give both estimates on $3n$ above unless $E=0$, $h=1/4$. Here $j=0$ and $P\le1$. For $P=0$ we have $n$ even and $n\le2$. For $P=1$ cancellation was impossible since $j<P$, so $u\le P_0=1$, giving $n\le1$.

Finally $\tilde c\le c+24/5$, so \eqref{eq:thermal} bounds the dimension of $R_V$ effectively. Apply \cref{thm:arithmetic} and select the strongly rational entries with the required rank and central charge bound.
\end{proof}

\subsection{Recognizing subalgebras from a fusion rule}\label{sec:yanglee}

We now consider a simple object whose square consists of the vacuum and one more simple object. The two exponents at each puncture sharpen the order bound of \cref{lem:wr4}. At the largest possible value of the resulting integer we identify a Virasoro minimal model.

\begin{lemma}\label[lemma]{lem:squarebound}
Let $V$ be strongly rational and let $M,X$ be simple modules with
\[
            M\boxtimes M\simeq V\oplus X,\qquad X\not\simeq V .
\]
If $h_M\le0$ then $h_X\notin\Z$. Whenever $h_X\notin\Z$ the four-point monodromy with all four labels $M$ is irreducible and
\[
                       3h_X-8h_M\in\Z_{\le1}.
\]
\end{lemma}

\begin{proof}
Put $h=h_M$, $k=h_X$ and $d=S_{0M}/S_{00}$. If $k\in\Z$, the double braiding of $M$ with itself is scalar, by balancing. The same holds between any two tensor powers of $M$ by the hexagons, and hence between any two simple objects generated by $M$. The scalars are roots of unity. All the four-point monodromies for this subcategory are then unitary in any Hermitian metric, so $h>0$ by \cref{thm:unitary}.

Suppose $k\notin\Z$. Consider the channels in \eqref{eq:modulefour} through $V,X$ in that order. With four inputs of weight $h$ the lower bounds on the orders at $0,1,\infty$ are
\begin{equation}\label{eq:negorders}
              (-2h,k-2h),\qquad(-2h,k-2h),\qquad(0,k).
\end{equation}
Irreducibility follows from \cref{lem:pairchannels}. The claimed integer bound is $\delta_M=1+8h-3k\ge0$ in \cref{cor:vacuumcutoff}.

For use in the equality case we record the balancing identity
\begin{equation}\label{eq:negbalance}
           e^{-4\pi i h}+(d^2-1)e^{2\pi i(k-2h)}\in\mathbb R .
\end{equation}
Indeed the sum is $dS_{MM}/S_{0M}$ or its conjugate, and $S_{MM}/S_{0M}$ is an eigenvalue of the symmetric fusion matrix of the self-dual $M$. The categorical dimensions are real and nonzero, in particular $d^2-1=S_{0X}/S_{00}\ne0$.
\end{proof}

\emph{Testing for translates with three identical inputs.}
The following calculation will be used for the Virasoro vectors below and again for the supercurrent in \cref{sec:seventhproduct}. Take a self-dual simple module $W=W^i$ as in \cref{cor:vacuumcutoff}, with $m$ summands in its square and a lowest line $W_h=\C x$. Normalize its vacuum product by
\begin{equation}\label{eq:ylb}
       b(z)=\mathcal B(x,z)x=z^{-2h}\sum_{j\ge0} b_j z^j,\qquad
       b_0=\vac,\qquad B=b_2 .
\end{equation}
The nondegenerate pairing on the line allows this normalization. Write $T=L(-1)$. Skew symmetry gives $b_1=0$ and $2b_3=TB$ by comparing the series after removal of $z^{-2h}$ with its value at $-z$ multiplied by $e^{zT}$. The Virasoro commutator gives $L(1)B=0$ and $L(2)B=h\vac$.

Put $x$ at $1,z,0$ and test against $u\in W'_{h+r}\cap\ker L(1)$ at infinity, for a positive integer $r$. For a nonzero column the sum of the increases over the lowest intermediate weights in all three expansions is at most $\delta_i+mr$, by \eqref{eq:NStotal}. In each expansion two copies of $x$ fuse. At infinity use the reversed product, in which the insertions at $1$ and $0$ fuse first. The vacuum channel gains at least two since $b_0$ gives only translates of $x$ and $b_1=0$. Thus, if the other channels together gain at least $a$ across the three expansions,
\begin{equation}\label{eq:translatetest}
     \delta_i+mr<6+a
      \quad\Longrightarrow\quad
        \text{the entire column vanishes for every such }u .
\end{equation}
Here the gain $a$ must hold for all these $u$. In this case every coefficient of weight $h+r$ of the threefold product in any channel lies in $T W_{h+r-1}$, the annihilator of the test space. In particular
\[
                    B_{1-r}x\in T W_{h+r-1}.
\]
Indeed the outer operator on the coefficient $B$ gives $e^T Y_W(B,-1)x$ up to a nonzero factor. Pairing against $u$ removes the exponential.

\subsubsection{A Virasoro minimal model in the equality case}

Write $L(c,b)$ for the simple Virasoro highest weight module. For relatively prime integers $p,q\ge2$ put
\[
 c_{p,q}=1-\frac{6(p-q)^2}{pq},\qquad
 b_{i,s}=\frac{(ip-sq)^2-(p-q)^2}{4pq},\qquad
 U_{i,s}=L(c_{p,q},b_{i,s}).
\]
We use the indexing $1\le i<q$, $1\le s<p$ with $(i,s)\sim(q-i,p-s)$.

\begin{theorem}\label{thm:virnegative}
Let $V$ be strongly rational. Suppose that $M,X$ are simple $V$-modules with
\[
    M\boxtimes M\simeq V\oplus X,\qquad X\not\simeq V,\qquad
              h_X\notin\Z,\qquad 3h_X>8h_M .
\]
Then $3h_X-8h_M=1$ and $\dim M_{h_M}=1$. In lowest terms
\begin{equation}\label{eq:negparams}
    \frac{4h_M+2}{3}=\frac pq,\qquad p\ge2,\quad q\ge4,\qquad
          h_M=b_{2,1},\qquad h_X=b_{3,1}.
\end{equation}
The module $M$ determines a graded vertex subalgebra $U\simeq U_{1,1}$ of $V$. The lowest line of $M$ generates a copy of $U_{2,1}$ under $U$, and every simple $U$-summand of $V$ is of the form $U_{1,s}$ with $s$ odd. Moreover
\[
                       \operatorname{FPdim}M=2\cos(\pi/q).
\]
The component of a lift of the unit in the bipartite double cover of the fusion graph of $M$ is a path on $q-1$ vertices.
For $p=2,3$, the commutant $A=\operatorname{Com}_V(U)$ is strongly rational and
\[
                  V\simeq U\otimes A,\qquad M\simeq U_{2,1}\otimes A .
\]
\end{theorem}

The proof has three parts. Equality in the four-point estimate determines a vector of weight two and a relation of degree two on $M$. This relation controls fusion with $M$. Finally we use the last vertex of a path in the fusion graph to prove that the Virasoro subalgebra is simple. The last step matters because the central charge alone does not identify the quotient of the universal vacuum module.

\begin{proof}
Put $h=h_M$, $k=h_X$ and $P=M_h$. Write $d_N=S_{0N}/S_{00}$ for the categorical dimensions, which are real and nonzero, and $d=d_M$. The module $M$ is self-dual, so $S_{MN}/S_{0N}$ is real for each simple $N$, being an eigenvalue of the symmetric fusion matrix of $M$.

\emph{Step 1. The four-point estimate is an equality.}
By \cref{lem:squarebound} we have $3k-8h=1$. Put
\begin{equation}\label{eq:yltable}
 t=\frac{4h+2}3,\quad h=\frac{3t-2}4,\quad k=2t-1,\quad
              \lambda=-2h=1-\tfrac32t .
\end{equation}
The imaginary part in \eqref{eq:negbalance} gives
\[
              d^2=1+\frac{\sin(3\pi t)}{\sin(\pi t)}
                  =4\cos^2(\pi t).
\]
Write $t=p/q$ in lowest terms with $q>0$. Since $k\notin\Z$ and $d^2\ne1$, we have $q\ge4$ and $2h\notin\Z$. We shall prove $p\ge2$ in Step~5.

Here $\delta_M=0$, so $\dim P=1$ by \cref{cor:vacuumcutoff}. Choose $0\ne x\in P$ and use the normalization of \eqref{eq:ylb}.

\emph{Step 2. Recover the action on the lowest line.}
For $r=1,2$ the allowance in \eqref{eq:translatetest} is $2r<6$. Hence
\[
                  B_0x\in T M_h,\qquad B_{-1}x\in T M_{h+1}.
\]
Write $B_1x=\alpha x$. Here $L(1)$ is injective on translates by \eqref{eq:lastlowering}. Indeed $2(h+n)-j$ is nonzero for all integers $n,j$ since $2h\notin\Z$. Thus $[L(1),B_{1-r}]=(r+1)B_{2-r}$ gives
\[
     B_0x=(\alpha/h)Tx,\qquad
     B_{-1}x=\frac{3\alpha}{2h(2h+1)}T^2x .
\]
Applying $L(2)$ to the second identity gives the first equality below. Since $h(2h+1)\ne0$, this also shows that $5-8h\ne0$, and we can solve for $\alpha$.
\[
        4\alpha+h=\frac{9\alpha}{2h+1},\qquad
        \alpha=\frac{h(2h+1)}{5-8h}=\frac{th}{2(3-2t)} .
\]
Hence $e=(h/\alpha)B$ satisfies $e_1x=h x$ and
\begin{equation}\label{eq:ylthree}
                    e_0x=Tx,\qquad e_{-1}x=t^{-1}T^2x .
\end{equation}

Write $E(n)=e_{n+1}$. The commutator with $\mathcal B$ uses only $e_jx$ for $j\ge0$. The terms $j\ge2$ vanish by weight, so for every integer $n$,
\begin{equation}\label{eq:ylward}
 E(n)b(z)=\mathcal B(x,z)E(n)x+
                  \big(z^{n+1}\partial_z+(n+1)hz^n\big)b(z).
\end{equation}
For $n=-1$ the right-hand side is $Tb(z)$ by translation. Taking the coefficient of $z^{\lambda+2}$ for $n=-1,0,1,2$ gives respectively
\[
     e_0e=Te,\quad e_1e=2e,\quad e_2e=0,\quad e_3e=(h^2/\alpha)\vac .
\]
Thus the $E(n)$ satisfy the Virasoro relations of central charge $2h^2/\alpha=13-6t-6/t$. They commute with $L(m)-E(m)$ for all $m$, by the same identities for $L(m)e$ with $m\ge-1$. Let $U$ be the graded subalgebra generated by $e$. The normalization in \eqref{eq:ylb} makes $e$ independent of our choices.

\emph{Step 3. Bound the eigenvalues of fusion with $M$.}
Call a vector $E$-primary of weight $b$ if $E(0)y=by$ and $E(n)y=0$ for $n>0$. In a simple module $N$, take a nonzero such vector $y$ homogeneous for $L(0)$. For example take an $E(0)$-eigenvector of lowest ordinary weight. Let $\mathcal Y$ be a nonzero intertwining operator with input labels $M,N$ and simple output $N'$. Then
\[
                        g(z)=\mathcal Y(x,z)y\ne0 .
\]
Indeed if it vanished then locality with each field of $V$ would give the same vanishing on every mode applied to $y$, by cancelling the locality factor in the iterated Laurent series. Simplicity would give $\mathcal Y(x,z)=0$, and the Jacobi identity would then give vanishing on the submodule generated by $x$.

The iterate formula for $\mathcal Y(E(-2)x,z)$ and \eqref{eq:ylthree} give
\begin{equation}\label{eq:degiterate}
  t^{-1}\partial_z^2g
    =\sum_{i\ge0}z^i E(-2-i)g
       +z^{-1}\big(E(-1)-\partial_z\big)g+z^{-2}bg .
\end{equation}
In the second part of the iterate only $z^{-i-1}\mathcal Y(x,z)E(i-1)y$ for $i=0,1$ can contribute. We used $[E(-1),\mathcal Y(x,z)]=\partial_z\mathcal Y(x,z)$ for $i=0$. Thus the first exponent $a$ must satisfy
\begin{equation}\label{eq:indicial}
                    a(a-1)+t a-t b=0 .
\end{equation}
The leading coefficient is $E$-primary of weight $h+b+a$ by the commutators as in \eqref{eq:ylward}. All coefficients are killed by $T'=T-E(-1)$ if $T'y=0$.

Fix $y$ and let $N'$ vary. The two roots $a_\pm$ are rational since one occurs and their sum is $1-t$. Each directed edge $N\to N'$ of the fusion graph has phase
\[
          \zeta_{NN'}=e^{2\pi i(h_{N'}-h_N-h)}
                       \in\{e^{2\pi i a_+},e^{2\pi i a_-}\}.
\]
Indeed the leading exponent has this residue for every choice of $y$. Summing over the outgoing edges with multiplicities, balancing and multiplicativity give
\[
    R=\frac{S_{MN}}{S_{0N}}=\sum_{N\to N'}\frac{d_{N'}}{d_N}\zeta_{NN'},
                  \qquad d=\sum_{N\to N'}\frac{d_{N'}}{d_N}.
\]
Conjugating the first sum makes no difference since $R$ is real. The two root phases are distinct. Otherwise $R$ would be $d$ times their common value. That value would be real since $d\ne0$, forcing $1-t\in\Z$ by taking their product.

After multiplication by $e^{-\pi i(1-t)}$ both phases have the same real part, since $a_++a_-=1-t$. Taking real parts term by term and using $d^2=4\cos^2(\pi t)$ gives
\[
 R\cos\big(\pi(1-t)\big)=d\cos\big(\pi(a_+-a_-)\big),
 \qquad |R|=2|\cos\big(\pi(a_+-a_-)\big)|<2 .
\]

These $R$ are all the eigenvalues, so $\operatorname{FPdim}M<2$.

It remains to control the denominator of $a_+-a_-$. In each component choose $N$ of least Frobenius--Perron dimension. Then $M\boxtimes N$ is simple, since two summands would have total dimension at least $2\operatorname{FPdim}N$. Its single outgoing phase is real by $R=d\zeta_{NN'}$, so it is a $2q$th root of unity.

This property passes along every edge. Indeed
\[
   \zeta_{NN'}\zeta_{N'N}=e^{-4\pi i h},\qquad
          e^{2\pi i a_+}e^{2\pi i a_-}=e^{2\pi i(1-t)} .
\]
Both right sides are $2q$th roots of unity by \eqref{eq:yltable}. The first identity gives the phase on the reverse edge $N'\to N$, which is present by self-duality. The second gives the other root phase at $N'$, even if only one of the roots occurs there. Thus $q(a_+-a_-)=2qa_+-q(1-t)$ is integral at every vertex, while $a_+-a_-\notin\Z$. We conclude that
\[
                   \operatorname{FPdim}M\le2\cos(\pi/q).
\]

\emph{Step 4. Follow a path of primary vectors.}
Consider the component of the unit in the fusion graph of $M$. Its adjacency matrix is symmetric, with spectral radius $\operatorname{FPdim}M<2$, by the positive dimension vector. Thus there are no multiple edges. We count a loop as one diagonal entry. For integers $i$ put
\[
            f_i=\frac{i^2-1}4t-\frac{i-1}2,
           \qquad f_1=0,\quad f_2=h,\quad f_3=k .
\]
At $b=f_i$ the two roots in \eqref{eq:indicial} give
\begin{equation}\label{eq:negsteps}
    a_i^+=\frac{i-1}2t,\qquad a_i^-=1-\frac{i+1}2t,
             \qquad h+f_i+a_i^\pm=f_{i\pm1}.
\end{equation}
For $2\le i\le q-2$ both phases are nonreal. Both roots must occur among the outputs, since $R$ is real and $d\ne0$ in Step~3. Their phases are distinct since $q\nmid i$.

Start at $N_1=V,N_2=M$ with $\vac,x$. Successively take the plus root and the nonzero leading coefficient supplied by Step~3. This constructs a walk
\[
                      N_1,N_2,\ldots,N_{q-1}
\]
with $N_{i+1}\ne N_{i-1}$, since $f_{i+1}$ and $f_{i-1}$ differ modulo $\Z$. At each vertex we obtain a nonzero $E$-primary killed by $T'$, with ordinary and $E(0)$-weights both $f_i$. We need only the occurrence of this weight in $N_i$.

\emph{Step 5. The last vertex is invertible.}
Lift the walk to the bipartite double cover, where an edge joins opposite sheets and a loop lifts to a single edge. The positive dimension vector lifts too. Thus the component of the chosen lift of the unit has spectral radius at most $2\cos(\pi/q)<2$. It has no cycle, since a cycle has spectral radius two. Our walk never retraces an edge immediately, so it is a simple path on $q-1$ vertices.

This path already has spectral radius $2\cos(\pi/q)$, with positive eigenvector
\[
               \frac{\sin(i\pi/q)}{\sin(\pi/q)},\qquad 1\le i\le q-1 .
\]
Strict Perron--Frobenius monotonicity forces equality and makes the path the whole component. Normalization at the unit identifies the displayed vector with the Frobenius--Perron dimensions.

In particular $J=N_{q-1}$ has Frobenius--Perron dimension one, so it is invertible and $M\boxtimes J=N_{q-2}$. Its ordinary weights are nonnegative by \cite[Theorem 3]{DSW}. In particular
\begin{equation}\label{eq:negend}
                s_0=f_{q-1}=\frac{(p-2)(q-2)}4\ge0 .
\end{equation}
This proves $p\ge2$.

\emph{Step 6. Exclude the universal vacuum module.}
If $U$ were the universal vacuum module at $c_{p,q}$ it would have a nonzero singular vector of weight $(p-1)(q-1)$, by \cite[Theorem 4.2.1(iii)]{GKvac}. Starting with this vector, take successive leading coefficients of $\mathcal Y(x,z)$ along the walk. By Step~3 we obtain nonzero $E$-primaries in $N_i$ of ordinary and $E(0)$-weights
\[
                g_i=f_{2q-i}=f_i+(p-1)(q-i).
\]
Indeed $g_1=(p-1)(q-1)$. The two possible new weights at $g_i$ are $f_{2q-i\pm1}$ by \eqref{eq:negsteps}. The label $N_{i+1}$ requires the one congruent to $f_{i+1}$ modulo $\Z$, namely $g_{i+1}$, since $q\nmid i$.

We reach a nonzero $E$-primary $y\in J$ of weight $g_{q-1}=f_{q+1}$. In $\mathcal Y(x,z)y$ the output $N_{q-2}$ now forces the first exponent
\[
                    a_{q+1}^+=p/2 ,
\]
since $f_{q+2}\equiv f_{q-2}\pmod{\Z}$ and the other choice is incongruent. Choose a homogeneous functional $v$ on $J$ with $v(y)\ne0$. Use $x,x,y,v$ in \eqref{eq:modulefour}. There is only one channel, since $J$ is invertible, and the vacuum term at $1$ makes it nonzero. At $0$ we first expand $\mathcal Y(x,z)y$. At $\infty$ we use the reversed product and first expand $\mathcal Y(x,1)y$ by weight. Thus both intermediate weights are at least $h+g_{q-1}+p/2$. The scalar estimate in the proof of \cref{lem:wr4} gives
\[
              2(h+g_{q-1}+p/2)\le 2h+2g_{q-1},
\]
a contradiction.
Hence $U$ is a proper quotient of the universal vacuum module. The maximal proper submodule of the universal vacuum module is irreducible by \cite[Theorem 4.2.1(iii)]{GKvac}, so $U=L(c_{p,q},0)$.

\emph{Step 7. Determine the possible summands.}
The algebra $U$ is strongly rational with simple modules $U_{i,s}$ as above \cite[Section 4, example (e)]{DMRank}. In particular $x$ generates $U_{2,1}$ over $U$. For a highest weight vector $y$ of weight $b_{i,s}$ in $V$, homogeneous for $L(0)$, take the opposite action $\mathcal Y(x,z)y=e^{zT}Y_M(y,-z)x$. Its powers are integral. Thus at least one of the roots
\[
                \frac{1-s+(i-1)t}{2},\qquad
                \frac{1+s-(i+1)t}{2}
\]
of \eqref{eq:indicial} is integral. In the first case $i=1$ and $s$ is odd. In the second replace $(i,s)$ by $(q-i,p-s)$ to obtain the same conclusion.

For $p=2,3$ only the vacuum $U$-module occurs in $V$, so evaluation gives $V=U\otimes A$. The second factor is strongly rational by restriction of the form and decomposition of weak modules, as in \cref{thm:smallcoset}. As $T'x=0$, the simple multiplicity space in $M=U_{2,1}\otimes M_A$ receives a nonzero map from $A$ by \eqref{eq:vactrans}. Thus $M_A\simeq A$.
\end{proof}

\subsubsection{Two splittings with a Fibonacci fusion rule}

Davydov and Booker \cite[Proposition 15, Theorem 16 and Corollary 17]{DB} show that a simple object $X$ with $X\boxtimes X\simeq V\oplus X$ generates a nondegenerate rank-two subcategory and describe the corresponding factors of the module category. In two cases we obtain tensor factors of the VOA itself.

\begin{theorem}\label{thm:yanglee}
Let $V$ be strongly rational and $X$ a simple module satisfying $X\boxtimes X\simeq V\oplus X$.
\begin{enumerate}
\item If $h_X<0$, then $h_X=-1/5$. There is a strongly rational VOA $A$ with
\[
          V\simeq L(-22/5,0)\otimes A,\qquad
          X\simeq L(-22/5,-1/5)\otimes A .
\]
\item Let $J$ be a simple current of order two. If $M=J\boxtimes X$ has $h_M<0$, then
\[
     h_M=-1/20,\qquad h_X=1/5,\qquad h_J=3/4 .
\]
There is a strongly rational VOA $A$ with
\[
       V\simeq L(-3/5,0)\otimes A,\qquad
       N\simeq L(-3/5,h_N)\otimes A\quad(N=M,X,J).
\]
\end{enumerate}
In each case the negative lowest weight space in question is a line. Its simple module determines the Virasoro vector of the displayed factor.
\end{theorem}

\begin{proof}
In \textup{(1)} use \cref{lem:squarebound,thm:virnegative} with $M=X$. Then $-5h_X=1$ and $(p,q)=(2,5)$.

In \textup{(2)}, if $h_X<0$ apply \textup{(1)}. Every simple current of $V$ comes from the second factor. A simple current of order two has positive lowest weight by \cite[Theorem 3]{DSW} and twist of order dividing four, hence lowest weight at least $1/4$. This contradicts $h_M<0$.

Thus $h_X\ge0$. As $h_M<0$, the nonintegrality condition follows from \cref{lem:squarebound}. We have $M\boxtimes M\simeq V\oplus X$ and $\operatorname{FPdim}M=(1+\sqrt5)/2=2\cos(\pi/5)$. By \cref{thm:virnegative} we get $q=5$ and $p=2$ or $3$. The former would give $h_X=-1/5$. Hence $(p,q)=(3,5)$ and we obtain the asserted decompositions for $V,M$. They follow for $X,J$ by decomposing $M\boxtimes M$ and $M\boxtimes X\simeq M\oplus J$ with the fusion rules of the minimal model \cite[Section 5.2]{DB}.
\end{proof}

\begin{corollary}\label[corollary]{cor:yltwo}
Every strongly rational VOA with two simple modules is either positive or a tensor product of the Yang--Lee model with a strongly rational holomorphic VOA. In the latter case its central charge is $8k-22/5$ with $k\in\Z_{\ge0}$, and every such tensor product occurs.
\end{corollary}

\begin{proof}
Use the two fusion rules and twists of \cref{sec:ranktwo}. A nontrivial simple current has positive lowest weight by \cite[Theorem 3]{DSW}. In the other case apply \cref{thm:yanglee}\textup{(1)}. The converse follows from the two simple modules of the Yang--Lee model.
\end{proof}

\subsubsection{The three fusion rules at level five}\label{sec:3fusion}

We will use the next calculation both for a VOA with three simple modules and for one in which the same fusion rules occur among many others. Write $O$ for the module indexed by the column of positive ratios in \cref{lem:minprimary}.

\begin{lemma}\label[lemma]{lem:threeorders}
Let $V$ be strongly rational and let $M,X$ be distinct nonvacuum simple modules satisfying
\begin{equation}\label{eq:seventhfusion}
               M^2=1+X,\qquad MX=M+X,\qquad X^2=1+M+X
\end{equation}
in the fusion ring. Write $h=h_M$, $k=h_X$. Then $7h\in\Z$ and $k\equiv-2h\bmod\Z$. If $O=JX$ for an invertible $J$ with $J^2=1$, there are just two possibilities, with $r=h_{\min}(V)$.
\begin{enumerate}
\item $(h,k,r)=(-2/7,-3/7,-3/7)$. Then $J=1$ and $V=L(-68/7,0)\otimes A$ for some strongly rational $A$.
\item $(h,k,r)=(2/7,3/7,-1/14)$. Then $J$ centralizes $M,X$, has twist $-1$ and has categorical dimension one.
\end{enumerate}
\end{lemma}

\begin{proof}
The determinants of the three loops on the channels with labels $M,M,X,X$ and $M,X,X,X$ give respectively
\[
                         2h+k\in\Z,\qquad h-3k\in\Z .
\]
For the first quadruple the sum of all intermediate lowest weights in the three bases is $k+2(h+k)$, and for the second it is $3(h+k)$. Subtract twice the sum of the external weights in each case, as in \eqref{eq:negorders}. This proves the congruences.

Now suppose $O=JX$. Double braiding with $J$ gives scalars multiplicative on all fusion channels. They are one on $M,X$ by \eqref{eq:seventhfusion}. If $k\in\Z$, the two twists would be trivial, so that the subcategory generated by $M,X,J$ would have scalar double braidings on pairs of simple objects. This contradicts \cref{thm:unitary}, since $h_O\le0$. As $\theta_J^4=1$ we have $r=h_O<0$.

We determine $h$ modulo $\Z$ using balancing. Write $d,e$ for the categorical dimensions of $M,X$. Then
\[
    \operatorname{FPdim} M=\frac{S_{MO}}{S_{0O}}=\frac{S_{MX}}{S_{0X}}
               =(d/e)e^{-2\pi i k}+e^{-2\pi i h}
\]
or its conjugate. The imaginary and real parts, respectively, give
\[
            e/d=u=2\cos(2\pi h),\qquad
            \operatorname{FPdim} M=u-1/u .
\]
The first identity uses only reality of the ratio for the self-dual $M$, the congruences and $k\notin\Z$. For $7h\equiv\pm1\bmod7$ we have $1<u<\sqrt2$, and for $7h\equiv\pm3\bmod7$ we have $u<-1$. Both contradict $\operatorname{FPdim}M>1$. Thus $7h\equiv\pm2\bmod7$.

The four-point functions with four identical external labels $M,X,O$, respectively, give
\begin{equation}\label{eq:threeorders}
                  3k-8h\le1,\qquad h-3k\le1,\qquad h+k-4r\le1 .
\end{equation}
The first is \cref{lem:squarebound}. For $i=X,O$ the square has three summands of distinct twists $1,\theta_M,\theta_X$. Thus $\delta_i\ge0$ in \cref{cor:vacuumcutoff} gives $3(h+k)-12h_i\le3$.

As $h,k\ge r$, we obtain $r\ge-1/2$ and $h,k\le1+3r<1$. For $7h\equiv-2\bmod7$ the choices are $h=-2/7,5/7$ and $k=-3/7,4/7$. The first two inequalities exclude the mixed signs and $h+k<1$ excludes two positive signs. This leaves $h=-2/7$ and $k=-3/7$. Since $-1/2\le r\le k$ and $4(r-k)\in\Z$, we have $r=k$. By \cref{thm:virnegative} we obtain the tensor factor at $(p,q)=(2,7)$, with $M$ and by fusion also $X$ from that factor. Its only invertible simple is the vacuum. Thus $J$ is from $A$, and $h_{JX}=h_X$ forces $J=1$ by \cite[Theorem 3]{DSW}.

For $7h\equiv2\bmod7$ we get $h=2/7$, $k=3/7$. Hence $-1/14\le r<0$ and $4(r-k)\in\Z$, so $r=-1/14$ and $\theta_J=-1$. Finally $S_{JO}/S_{0O}=1$ is the categorical dimension of $J$ times $\theta_J^{-2}$, proving the claim.
\end{proof}

\begin{theorem}\label{thm:threevir}
A strongly rational VOA with exactly three inequivalent simple modules is either positive or of the form
\[
                        L(-68/7,0)\otimes A
\]
with $A$ strongly rational and holomorphic. In the latter case the two nonvacuum lowest weights are $-2/7,-3/7$ and both lowest spaces are lines. Every such tensor product occurs.
\end{theorem}

\begin{proof}
By \cref{prop:weakint} and \cite[Sections 3.1 and 3.4, final proposition]{Ostr3}, only \eqref{eq:seventhfusion} remains, since the other three rings have Frobenius--Perron dimensions $3,4,6$. Its nonvacuum twists are nontrivial by \cref{lem:threeorders} and nondegeneracy. If $V$ is not positive, $O$ is therefore $M$ or $X$. In the former case $h<0$ and $k\ge h$, so $3k-8h=1$ by \cref{lem:squarebound}. Thus $h\ge-1/5$, forcing $h=-1/7$ and $k=-1/21$, contrary to $7k\in\Z$. Hence $O=X$. Apply \cref{lem:threeorders} with $J=1$. The minimal model already has three simple modules, with the asserted lowest spaces by \cite[Section 4, example (e)]{DMRank}. This gives holomorphicity of $A$ and the converse.
\end{proof}

\section{Effective bounds for three simple modules}\label{sec:threebounds}

\begin{theorem}\label{thm:rankthree}
Given a rational upper bound $C$ on the central charge, one can compute the list of strongly rational VOAs with at most three inequivalent simple modules, up to isomorphism, with all the data in \cref{thm:arithmetic}. For regular VOAs of CFT type with at most three such modules, one can do the same given a rational upper bound on the effective central charge.
\end{theorem}

We may increase $C$ to be nonnegative. For at most two modules use \cref{thm:arithmetic,thm:ranktwo}. For three modules the pointed and Ising fusion rules give nilpotent categories, so \cref{thm:wgt} applies. The ring of $\operatorname{Rep}(S_3)$ cannot be modular by \cite[Section 4.4]{Ostr3}. In the nonpositive case of \cref{thm:threevir} take tensor products with the holomorphic list up to charge $C+68/7$. Thus by \cite[Sections 3.4 and 4.3]{Ostr3} it remains to consider the following case.

Throughout this section $V$ is positive strongly rational, $c\le C$, and its simple modules $V,M,X$ satisfy \eqref{eq:seventhfusion}. We use the labels $0,M,X$, in that order. All are self-dual. The lowest weights $h=h_M$ and $k=h_X$ satisfy $7h\in\Z$ and $k\equiv-2h\bmod\Z$ by the determinant calculation in \cref{lem:threeorders}. We have $h\notin\Z$, since otherwise the twist would be trivial on the entire category. Write $\bar h,\bar k$ for the fractional parts. Then
\begin{equation}\label{eq:positiveresidues}
                 (\bar h,\bar k)=(1/7,5/7)\quad\text{or}\quad (6/7,2/7).
\end{equation}
Indeed $S_{MX}/S_{0X}$ is real since the fusion matrix of $M$ is symmetric. Taking the imaginary part of the balancing formula as in \cref{lem:threeorders} gives $2\cos(2\pi h)=\dim_{\rm cat}X/\dim_{\rm cat}M>0$ by \cref{lem:positive}.

We bound the two parts of $R_V$ separately. First we show
\begin{equation}\label{eq:threeprimary}
          (R_V/([\omega]))_n=0\qquad(n>(31C-7)/5).
\end{equation}
Here $([\omega])$ denotes the ideal generated by the conformal vector class. We span each weight space of $X$ using an intertwining operator of type $\binom X{M\,M}$, and each weight space of $M$ using one of type $\binom M{X\,X}$. These two choices let us bound the first weights in both nonvacuum channels of a four-point function. A two-point calculation then bounds the primary vectors in $C_2(V)^\perp$.

The remaining problem is to bound the nilpotence index of $[\omega]$. For this we use only one-point functions. Long strings under $L(2)$ give linear conditions on modular forms of increasing weights. In \cref{sec:seventhforms} we reduce these conditions at a prime $p$ and compare two weights differing by $2p$. This gives a cutoff using the first primes in the two classes $2,-2$ modulo seven above a specified threshold (\cref{cor:threecutoff}).

\subsection{Spanning by one prescribed pair of modules}

We give a criterion that works in both directions between $M$ and $X$. We also use it below with four simple modules. In its statement $\{i,j\}$ is an unordered pair, allowing repetition.

\begin{lemma}\label[lemma]{lem:MMspan}
Let $V$ be positive strongly rational with all simple modules self-dual, and let $U$ be a nonunit simple module. Suppose all $N_{ij}^U$ are at most one. Put
\[
  \mathcal P=\{\{i,j\}:N_{ij}^U=1\},\qquad m=|\mathcal P|.
\]
Assume $m\le4$, that some pair has equal entries and that the sums $h_i+h_j$ on $\mathcal P$ are distinct modulo $\Z$. Choose $P=\{a,b\}\in\mathcal P$ other than $\{0,U\}$. Let $H_m$ be the sum of the $m$ smallest distinct numbers in $\bigcup_i(h_i+\Z_{\ge0})$, and put
\begin{equation}\label{eq:assignedpair}
 K_P=\frac{m(m-1)}4+\frac{mc}8-H_m
      -\sum_{\substack{Q=\{i,j\}\in\mathcal P\\Q\ne P,\{0,U\}}}(h_i+h_j)
      -\frac{4-m}2 h_U .
\end{equation}
For any nonzero $\mathcal I\in\mathcal I_{ab}^U$, every weight $u$ and every $\lambda\in\C$, the space $U_u$ is spanned by
\[
               \proj_u e^{\lambda T}\mathcal I(v,1)w,\qquad
                   v\in M^a_s,\quad w\in M^b_t,\quad s+t\le u+K_P .
\]
\end{lemma}

\begin{proof}
First set $\lambda=0$. If the assertion fails, let $u$ be the least weight where it fails. Choose $0\ne x\in U_u$ annihilating the proposed span under the contragredient pairing.

\emph{The two missing ranges of powers.}
The vector $x$ annihilates $z_n U_{u-l+n+1}$ for $z\in V_l$, $n<0$, $l>0$. Indeed express the lower input using the assertion and commute $z_n$ through the product using
\[
 [z_n,\mathcal I(v,1)]=\sum_{j\ge0}\binom nj\mathcal I(z_jv,1).
\]
The two input weights increase in sum by at most $l-n-1$. The same argument for $T$ increases the sum by one. This covers every $L(-i)$ with $i>0$, so $x$ is primary. As in the proof of \cref{prop:modulespan}, transposition and skew symmetry show that fields with input $x$ between $V$ and $U$ vanish in both directions on blocks of weight sum less than $u$. Indeed in testing the pairing with $x$, the other two weights can only decrease. At output weight $u$ one then has a negative mode of a positive-weight state or a translate from lower weight. Likewise for the pair $P$ the blocks vanish through sum $u+K_P$ by the choice of $x$.

\emph{All the symmetric sums are nonzero.}
Choose $y\in U_u$ with $(y,x)_U\ne0$. Let $G_{ij}(x,y)$ denote \eqref{eq:torusio} at $z=\tau/2$ with $v=x,w=y$, trace label $i$ and intermediate label $j$. Take the same basis operator at each occurrence of any given type. By \eqref{eq:qst} and cyclicity, $G_{ij}(x,y)=G_{ji}(y,x)$. Thus $G_{ij}(x,y)+G_{ij}(y,x)$ depends only on the unordered pair.

We claim that in the weight-$2u$ transform of $G_{ij}(x,y)$ under inversion the coefficient of $q^{-c/24}$ is a nonzero constant times $(y,x)_U$. Use \eqref{eq:fusetorus} with both input weights $u$. The change of channels is the same in the two orders, so \cref{lem:toruschannels} applies also to the symmetric sums.

Only the unit intermediate label can contribute to the horizontal vacuum term, since $\mathcal I_{k0}^0=0$ for $k\ne0$. Its fusing coefficient is nonzero. Closing the two $U$ legs by coevaluation and taking the trace on $i$ gives the categorical trace of a nonzero multiple of the projection of $U\boxtimes M^i$ onto $M^j$ by the duality triangles and multiplicity one. The trace is nonzero and inversion contributes $S_{i0}\ne0$. Continue from the collision to $-1/2$ along the negative real interval, using continuation of Fourier coefficients as in \cref{prop:modulespan}. The sphere vacuum coefficient there is
\[
        (2\pi i)^{2u}e^{\pi i u} z^u(1-z)^{-2u}(y,x)_U,\qquad z=e^{-\pi i},
\]
with the continued powers. The calculation in that proof works in either order since one input is primary. With the primary on the outside, all lower components on the inside pair to zero by \eqref{eq:pairingio}. The equal-entry pair therefore gives $(x,y)_U=(y,x)_U$ by cyclicity. This proves the required nonvanishing.

\emph{The order estimate.}
Apply \cref{lem:toruschannels} to the ordered list with inputs $(x,y)$ plus the ordered list with inputs $(y,x)$. The same matrices act on both lists, so the sum transforms by those matrices. At $\tau/2$ cyclicity identifies the two orders of each pair of labels. After removing the charge shift, their powers of $q^{1/2}$ lie in the distinct classes $h_i+h_j\bmod\Z$. Hence the $m$ nonzero sums form a basis there. Its transforms give bases at the other two half-periods. In particular we can use translation of this basis at $(\tau+1)/2$, which preserves each leading order.

At either vertical half-period the shifted orders in $q$ are at least $u/2$ for $\{0,U\}$, strictly greater than $(u+K_P)/2$ for $P$, and at least $(h_i+h_j)/2$ for each remaining pair. This uses the two vanishings above in either order of the inputs. At the horizontal half-period one can take a basis with distinct leading powers. Their shifted sum is at least $H_m$. Hence the Wronskian calculation of \cref{prop:modulespan} gives
\[
 2u+K_P+\sum_{\substack{Q=\{i,j\}\in\mathcal P\\Q\ne P,\{0,U\}}}(h_i+h_j)
       +H_m <\frac{mu}2+\frac{m(m-1)}4+\frac{mc}8 ,
\]
contrary to \eqref{eq:assignedpair} since $m\le4$ and $u\ge h_U$.

For any $\lambda$ the translated span contains $TU_{u-1}$ by induction on $u$, since $T$ on the product is the sum of translations of the inputs. Modulo this subspace the span is unchanged.
\end{proof}

For \eqref{eq:seventhfusion} use the two rows below. The last column gives convenient upper bounds for $K_P$.
\begin{equation}\label{eq:fourvertical}
\begin{array}{c|c|c|c}
 U & P &\mathcal P\ \text{in pair notation}& \text{bound}\\ \hline
 X & MM &0X,\ MM,\ MX,\ XX & K=C/2+2-2\bar h-4\bar k\\
 M & XX &0M,\ MX,\ XX & K'=3C/8+3/2-5\bar h/2-2\bar k
\end{array}
\end{equation}
Indeed the sums in each row are distinct modulo $\Z$ by \eqref{eq:positiveresidues}. The horizontal bounds are $H_4\ge1+\bar h+\bar k$ and $H_3\ge\bar h+\bar k$.

\subsection{Detecting the two nonvacuum labels}

Set
\[
     A=K+1-2k,\qquad B_*=K+K'/2+2-2(h+k).
\]
\begin{lemma}\label[lemma]{lem:threedetect}
In the notation of \cref{lem:channelprobe}, take $W^0=V,W^M=M,W^X=X$ with \eqref{eq:seventhfusion}. For $i=M,X$ and the tensor there, the first nonzero weight $l_0$ of $\sum\mathcal B_i(b,1)c'$ satisfies
\begin{equation}\label{eq:twoprobes}
                l_0\le
                \begin{cases}
                      3d+A & (i=M),\\
                      7d/2+B_* & (i=X).
                \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
The channel hypotheses in \cref{lem:channelprobe} hold for both choices of outside label $j=M,X$ by \eqref{eq:seventhfusion} and \eqref{eq:positiveresidues}. First \eqref{eq:traceprobe} gives
\begin{equation}\label{eq:sameprobe}
         \begin{aligned}
          l_0+l_X &\le4d+1-2k &&(i=M),\\
          l_0+l_M+l_X &\le6d+3-2(h+k) &&(i=X).
         \end{aligned}
\end{equation}

For outside label $M$ we can make \eqref{eq:leadingtranslate} nonzero through $X$ with outside weights summing to at most $l_X+K$. Indeed the contragredient of $\mathcal J^X$ in \cite[(7.13)]{HL2} has type $\mathcal I_{MM}^X$. At one the invertible map $e^{L(1)}e^{\pi i L(0)}$ preserves the filtration by weight, and transposing the exponential in \eqref{eq:leadingtranslate} gives translation by $-1/2$ on the product. Apply \cref{lem:MMspan} and the first row of \eqref{eq:fourvertical}. Thus \eqref{eq:outsideprobe} gives
\[
                   l_0-l_X\le 2d+2K+1-2\sum_{t\subset iM}h_t .
\]
Adding this to the first line of \eqref{eq:sameprobe} settles $i=M$.

For $i=X$ take also the outside label $X$ and use the second row of \eqref{eq:fourvertical} to detect $M$ with outside weights summing to at most $l_M+K'$. Now
\[
                 l_0-2l_M+l_X\le 3d+3K'+3-2(h+k).
\]
Add three times the preceding bound on $l_0-l_X$ and twice the second line of \eqref{eq:sameprobe}. Both intermediate weights cancel, giving the bound on $6l_0$.
\end{proof}

\begin{proposition}\label[proposition]{prop:threeprimary}
Let $V$ be positive strongly rational of central charge at most $C\ge0$, with the three simple modules and fusion rules \eqref{eq:seventhfusion}. Every nonzero primary in $C_2(V)^\perp$ has weight at most $(31C-7)/5$. In particular \eqref{eq:threeprimary} holds and $V$ is strongly generated through this bound.
\end{proposition}

\begin{proof}
Let $x\in C_2(V)^\perp$ be a nonzero primary of weight $n$. For $i=M,X$ let $d_i$ be the least $s+t$ with a nonzero component of $Y_i(x,1)$ from weight $t$ to weight $s$. These numbers are finite since the annihilator of a nonzero module is an ideal. The analogous minimum on the vacuum module is $n$ by \eqref{eq:triangular} and creation.

For each $i$ take a second insertion of bracket weight $l$ giving a nonzero two-point function at the vertical half-period, with $l$ bounded by the corresponding line of \eqref{eq:twoprobes} at $d=d_i$. Indeed use \cref{cor:firsttrace,lem:threedetect} and take a bracket component still giving a nonzero vertical coefficient.

We may also use a second insertion of bracket weight $n$ with nonzero horizontal vacuum term by pairing with $x$. For each of the three choices, all three vertical traces are nonzero. Otherwise a row of $S^{-1}$ annihilates the horizontal vector. The entries in this row are all nonzero, as follows by diagonalizing the fusion matrix of $M$ in \eqref{eq:seventhfusion}. Its three eigenvectors have no zero coordinates. Translation separates the horizontal terms since $0,h,k$ are distinct modulo $\Z$. This would give the zero vector. The vertical traces are independent by the distinct residues of $0,2h,2k$.

Put $D=d_M+d_X$. The three horizontal traces have shifted orders at least $0,h,k$. At each vertical half-period the bounds are $n/2,d_M/2,d_X/2$. Thus the same Wronskian calculation as in \eqref{eq:onegaptwo} gives
\[
                 n+D+h+k\le\frac{3(n+l+2)}4+\frac{3C}8 .
\]
Write $Q=3/2+3C/8-h-k$. Taking $l=n$ gives $D\le n/2+Q$. The smaller of the other two bounds on $l$ is at most their weighted average with coefficients $7/13,6/13$, giving
\[
          l\le (21D+7A+6B_*)/13,\qquad
          13n\le 11D+21A+18B_*+52Q .
\]
Eliminate $D$ and substitute \eqref{eq:fourvertical}. Since $h\ge\bar h$ and $k\ge\bar k$,
\[
       5n\le 42Q+14A+12B_*
          \le 31C+162-133\bar h-210\bar k\le 31C-7
\]
by \eqref{eq:positiveresidues}.

The dual of $R_V/([\omega])$ is the kernel of $L(2)$ in $C_2(V)^\perp$, so \cref{lem:ann} proves \eqref{eq:threeprimary}. The cutoff includes the generator $[\omega]$ itself. Indeed the three characters are independent by their distinct residues, so \eqref{eq:cusporders} gives $h+k-c/8\le1/2$. By \eqref{eq:positiveresidues} this implies $C\ge c\ge20/7$. Inducting on the weight now gives generation of $R_V$ through the stated cutoff, hence strong generation by \cite[Theorem 4.11]{LiFil}.
\end{proof}

\subsection{Nilpotence from one-point functions}\label{sec:seventhforms}

Write $\zeta=e^{2\pi i/7}$, $a=7h\bmod7$ in $(\Z/7\Z)^\times$, and let $\rho$ be the representation on the three traces with $S=\rho(\sh)$ and $T_\rho=\rho(\tht)$. We first separate off a scalar character. Up to common scalars on each matrix,
\begin{equation}\label{eq:sevenmat}
  T_\rho\sim\operatorname{diag}(1,\zeta^a,\zeta^{-2a}),\qquad
  S\sim\begin{pmatrix}1&d&e\\ d&-e&1\\ e&1&-d\end{pmatrix},
  \quad u=\zeta^a+\zeta^{-a},\qquad d=\frac{u}{1+u-u^2},\quad e=ud .
\end{equation}
Indeed $d,e$ are the categorical dimensions of $M,X$. Balancing gives $e/d=u$ as in \cref{lem:threeorders}. Using $d^2=1+e$ and $de=d+e$ gives the displayed values. The other entries follow by balancing, or by using the eigenvectors of the fusion matrix of $M$ and symmetry. The contragredient representation has the same description with $a$ replaced by $-a$.

We have $\rho=\chi R_a$ for a character $\chi$ of order dividing six and a representation $R_a$ of $\operatorname{PSL}_2(\mathbb F_7)$. Indeed $\rho(-\id)=\id$ and $(\det T_\rho)^6=1$ by the presentation of the modular group. Thus $T_\rho^{126}=\id$ and $\rho$ factors through the congruence quotient at $126$ by \cref{thm:regverlinde}. In its product decomposition at $7$ and $18$, the factor at $18$ acts by scalars. In fact $\tht^7$ acts by a scalar, and its powers and conjugates generate this factor by elementary row operations over the local factors. The representation of $\mathrm{SL}_2(\mathbb F_7)$ is irreducible by the distinct eigenvalues of $T_\rho$ and nonzero entries of $S$. This group is perfect, since elementary unipotents are commutators with diagonal matrices. Its central involution therefore acts by a scalar of determinant one, necessarily the identity in dimension three. This proves the decomposition, including the assertion on $\chi$ by the abelianization of $\operatorname{PSL}_2(\Z)$.

For $a=1,-1$ take $v=5,2$, respectively, so $v\equiv5a\bmod7$. Use $\bar h,\bar k$ from \eqref{eq:positiveresidues} and put
\[
                 \sigma=2(\bar h+\bar k)-1=
                 \begin{cases}5/7 & (a=1),\\9/7 & (a=-1).\end{cases}
\]
Thus $R_a(\tht)$ has exponents $v/7,v/7+\bar h,v/7+\bar k$ modulo integers, by determinant one and $R_a(\tht)^7=\id$.

The matrices of $R_a$ may be taken over a number field, with integral invertible reductions at the primes in use. In fact \eqref{eq:sevenmat} determines them up to scalars, and determinant one makes the normalizing scalars units away from seven. For the matrix of $\sh$ this follows also by taking the scalar multiple with entries
\[
         \zeta^{-4aij}-\zeta^{4aij},\qquad i,j\in(1,5,3)
\]
in the indicated order. Its square is $-7\id$. Its entries are nonzero also after reduction. Hence $R_a$ stays irreducible at every prime in the following argument.

\subsubsection{From powers to pairs of modular forms}

We state the estimate for both levels used here and in \cref{sec:doublefib}. For this section take $n=7$, $R=R_a$ and $(\alpha,\beta)=(\bar h,\bar k)$. The coordinate indexed by $0$ is the vacuum coordinate.

\begin{proposition}\label[proposition]{prop:seventhjet}
Choose a row of the following table, a prime $p$ as indicated and an integer $b$ with $B=b-6v/n\ge0$.
\[
\begin{array}{c|c|cc|c|c}
 n&v&n\alpha&n\beta&p\bmod n&\text{lower bound}\\ \hline
 7&5&1&5&5&p>\max(18,7B)\\
 7&2&6&2&2&p>\max(18,7B)\\
 5&3&2&4&2&p>\max(30,10B+1)\\
 5&2&3&1&3&p>\max(30,10B+1)
\end{array}
\]
Let $R$ be a determinant-one representation of $\operatorname{PSL}_2(\mathbb F_n)$ over a number field with translation exponents
\[
               v/n,\qquad v/n+\alpha,\qquad v/n+\beta\pmod\Z .
\]
Use a translation eigenbasis in this order in which all matrices are integral at a place above $p$. Assume $R$ is absolutely irreducible both before and after reduction there.

Suppose $g_0,\ldots,g_s$ are holomorphic modular forms for $R$ of weights $2(b+j)$, not all zero. Write $(g_j)_0$ for the first coordinate, of translation exponent $v/n$. Assume $g_j=O(q^{v/n})$ in every coordinate at infinity and
\begin{equation}\label{eq:binomialjet}
       \sum_{i=0}^j(-1)^{j-i}\binom ji(g_i)_0=O(q^{j+v/n})
                                             \qquad(1\le j\le s).
\end{equation}
The difference in \eqref{eq:binomialjet} is taken in the Fourier expansions at infinity, since the summands have different weights.
Then $J=B-\sigma$ with $\sigma=2(\alpha+\beta)-1$ is a nonnegative integer and $s<p+J$.
\end{proposition}

To see the application, suppose that $[\omega]^s\ne0$ in $R_V$. Choose $x_s\in C_2(V)^\perp$ of weight $2s$ with $(x_s,L(-2)^s\vac)=1$. Set
\[
                 x_j=L(2)^{s-j}x_s,\qquad 0\le j\le s .
\]
Then $x_0=\vac$ and $x_j\in C_2(V)^\perp$ by \cref{lem:ann}. With $Z$ the column of one-point functions put
\begin{equation}\label{eq:longchain}
 \begin{aligned}
   f_j&=(-12)^j j!\,Z(x_j),\\
   G_j&=(-12)^j j!\,Z(e^{-L(2)/12}x_j)
                 =\sum_{i=0}^j\binom ji f_i .
 \end{aligned}
\end{equation}
As in \cref{prop:U} the state in the second line has bracket weight $2j$, so $G_j$ is modular of that weight. The vacuum entry of $f_j$ has order at least $j-c/24$ by \eqref{eq:triangular} on equal weights. All entries have order at least $-c/24$. Set $b=c/4+6v/7$. This is an integer since $e^{2\pi i b/6}=\chi(\tht)^{-1}$ by the vacuum component. The forms
\[
                              g_j=\eta^{4b}G_j
\]
are holomorphic for $R_a$. They have the common vanishing required in \cref{prop:seventhjet}, and satisfy \eqref{eq:binomialjet} by binomial inversion. As $g_0\ne0$ we get $c/4\ge\sigma$ and $[\omega]^{p+c/4-\sigma}=0$ for any prime as there with $B=c/4$.

The reason to work modulo $p$ is the following identity. Write $a_i$ for the binomial differences of the columns $g_i$, with $a_0=g_0$. In characteristic $p$,
\begin{equation}\label{eq:jetcollision}
        (g_{p+j}-g_j)_0
            =\sum_{i=0}^j\binom ji(a_{p+i})_0=O(q^{p+v/n}).
\end{equation}
Indeed, invert the binomial transform and use $(1+z)^{p+j}=(1+z^p)(1+z)^j$ in characteristic $p$. We will prove that if the tuple were too long, two such columns would differ in weight by $2p$ and be related by a matrix of $p$th powers. Its first row is then prescribed to high order by \eqref{eq:jetcollision}. A test column and its first two covariant derivatives will rule out this matrix.

\subsubsection{Degrees of derivative minors}

Let $Y=X(n)$ be the compact modular curve of full level $n$ with fixed Weil pairing, $D$ the reduced divisor of cusps and $\mathcal L=\Omega^1_Y(D)$. Put $\gamma=g(Y)-1$, $L=\deg\mathcal L$, $A=\deg D$. We will use the identities $L=A+2\gamma$ and $nA=6L$.
\begin{equation}\label{eq:sevencurve}
\begin{array}{c|r|r|r|r}
 n & |\operatorname{PSL}_2(\mathbb F_n)|& A&\gamma& L\\ \hline
 7&168&24&2&28\\
 5&60&12&-1&10
\end{array}
\end{equation}
These numbers follow from the index, cusp width $n$ and absence of elliptic stabilizers. We use \cite[Sections 1.4--1.6]{KatzP} for the smooth proper model over $\Z[1/n,\zeta_n]$ with geometrically connected fibers, disjoint cusps and the identification of forms of weight $2l$ with sections of $\mathcal L^l$. The degrees are unchanged in reduction. At the primes in the table the quotient by $\operatorname{PSL}_2(\mathbb F_n)$ is the $j$-line, and the cover is tame since $p$ does not divide the group order. The stabilizer orders above $1728,0,\infty$ are $2,3,n$, respectively, from the automorphisms of elliptic curves modulo $\{\pm1\}$ and the cusp width. All other stabilizers are trivial. At infinity use $t=q^{1/n}$ and the frame $(dq/q)^l$. Transport these to each other cusp, transporting the column coordinates by $R$. Translation changes each coordinate by a scalar, so its order is well defined.

For a column of sections of a line bundle of degree $e$ on $Y$, form the matrix of successive derivatives in a local frame and parameter, starting with the column itself. Let $r$ be the rank over the function field of the matrix of all derivatives, including order zero. Its first $r$ columns are independent. Indeed the first dependence gives a span stable under differentiation. Changes of frame and parameter are triangular, so the maximal minors of these $r$ columns are sections of the $r$th power of the bundle times $(\Omega^1_Y)^{r(r-1)/2}$. Their degree is
\begin{equation}\label{eq:sevenderivative}
                              E=re+\gamma r(r-1).
\end{equation}
For a triple of rank three this gives the usual Wronskian. If the sum of the three orders at each cusp is at least $S$, then
\begin{equation}\label{eq:sevensum}
                  3e+6\gamma\ge A(S-3),\qquad e\ge AS/3-L .
\end{equation}
In characteristic zero irreducibility suffices for full rank, since the entries of a nonzero equivariant triple are linearly independent.

In characteristic $p$ the ratios of nonzero maximal minors are $p$th powers. Indeed the derivative of the wedge is proportional to the wedge, and the kernel of differentiation in a function field of one variable over an algebraically closed field is the field of $p$th powers, as one sees with a separating parameter. Take any three minors, not all zero, of the same bundle, transforming projectively by an irreducible representation. Remove their common zero divisor $Z$. Taking roots of their ratios gives a map $Y\to\mathbb P^2$, since a rational map from a smooth curve to projective space extends everywhere. Its three coordinate sections have no common zero. Their bundle has degree $d$ with
\begin{equation}\label{eq:rootdegree}
                           pd+\deg Z=E .
\end{equation}
Raising these sections to the $p$th power recovers the original map, multiplying all orders by $p$ after removal of $Z$. The new image spans the plane by irreducibility of the representation with entrywise $p$th roots. Thus $d\ge2$, and for $n=7$ even $d\ge4$. Indeed in genus three a bundle of degree three has at most two sections by Riemann--Roch and the bound of one section in degree one. Lower degrees follow by adding points.

\emph{A common Wronskian test.}
Measure degrees in units of $n-3=L/n$. Thus $\bar e=e/(n-3)$, one order at all cusps costs six units and the preceding lower bound on a root degree reads $\bar d\ge1$. Let $w$ be a lower bound on the sum of the two smallest orders at each cusp. For a nonzero projectively equivariant triple with irreducible action we have
\begin{equation}\label{eq:sevenwrtest}
          \bar e<\min\{p,6+3w\}
         \quad\Longrightarrow\quad\text{the Wronskian is nonzero}.
\end{equation}
Indeed rank one gives $\bar e\ge p$ by \eqref{eq:rootdegree}. In rank two the three minors transform by the exterior square, again irreducible by duality, and vanish to order at least $\max(0,w-1)$ at every cusp. Since $2\gamma/(n-3)=n-6$, \eqref{eq:sevenderivative} and \eqref{eq:rootdegree} give
\[
        2\bar e+n-6\ge p+6\max(0,w-1).
\]
This gives $\bar e\ge(p-n)/2+3w\ge6+3w$ for the primes in the table.

\subsubsection{Comparing the two columns}

\begin{proof}[Proof of \cref{prop:seventhjet}]
We have $J\in\Z$ by the table. At the first nonzero column $g_j$ remove the common order $v$ at all cusps. The resulting degree and lower bounds for the orders are
\begin{equation}\label{eq:firstjetdegree}
           e=L(B+j),\qquad (nj,n\alpha,n\beta).
\end{equation}
The bound on the first coordinate follows from \eqref{eq:binomialjet} and the other two from translation. Whenever the Wronskian is nonzero, \eqref{eq:sevensum} gives
\[
                   B+j\ge2(j+\alpha+\beta)-1,\qquad j\le J .
\]
In characteristic zero this proves $J\ge0$. If the asserted bound on $s$ fails, we can truncate to $s=p+J$ and still have a nonzero tuple.

The transformation laws and the finitely many coefficient vanishings are homogeneous linear conditions on spaces of sections defined over a number field. A nonzero complex solution therefore gives a nonzero solution over a number field. At a prime over $p$ scale it by one factor so that the sections extend over the local model and at least one has nonzero reduction. Indeed clear denominators on a finite affine cover and divide by a uniformizer as long as all reductions vanish. This terminates by following a nonzero Fourier coefficient. Work on the geometric special fiber.

Let $j$ now be the least index with nonzero reduction, and write $F=g_j$ on the special fiber. At this point we know only $j\le p+J$. We must recover $j\le J$ in characteristic $p$ before using $g_{p+j}$. We prove
\begin{enumerate}
\item[(i)] the derivative rank of $F$ is three, so $j\le J$ and $G=g_{p+j}$ exists,
\item[(ii)] stacking $G$ above $F$ leaves that rank unchanged.
\end{enumerate}
In both assertions remove order $v$ as in \eqref{eq:firstjetdegree}. In (ii) use the same local frames for the two blocks, with an extra factor $\mathcal L^p$ for $G$. The extra transition functions have derivative zero. Thus each $G$ row in a minor adds $Lp$ to \eqref{eq:sevenderivative}, and the wedge argument still gives $p$th powers for ratios of maximal minors in local frames.

\emph{The two possible failures.}
If (i) fails, put $u=r$, where $r\in\{1,2\}$ is the derivative rank of $F$. If (i) holds but (ii) fails, the stacked column has derivative rank $r=3+u$ with $1\le u\le3$. In this second case take all three $F$ rows and $u$ rows of $G$. Some such minor is nonzero because the $F$ rows are independent. In either case the varying $u$ rows give the action of $\bigwedge^u R$ on the minors, up to common scalars.

If $u=1,2$, take the three root sections of \eqref{eq:rootdegree} and let $m$ be the least order of a root coordinate whose varying rows include row $0$. This minimum is the same at every cusp, since the deck group acts transitively on the cusps and we transport the coordinates by its action. For $u=3$ use $m=d=0$, counting all zeros of the unique determinant in $Z$. Write $x_+=\max(x,0)$.

\emph{Count all the rows of a minor.}
The derivative orders in every term of an $r$-row determinant are $0,1,\ldots,r-1$. Thus we can add lower bounds on the row orders and subtract $\binom r2$ just once. In \textup{(i)} a minor using row $0$ has order at least $nj$. For two rows the other order is at least one, paying for the derivative.

In \textup{(ii)} all three rows of $F$ occur. Their orders sum to at least $nj+n(\alpha+\beta)\ge nj+n-1$. When $u=3$ the last two rows of $G$ contribute another $n-1$. Put
\[
                  a_1=a_2=n-1,\qquad a_3=2(n-1).
\]
Every minor thus has order at least $nj+a_u-\binom r2$. A minor using $G_0$ gains a further $np$ by subtracting $F_0$ in the cusp frame, by \eqref{eq:jetcollision}. The subtraction works for the derivatives as well.

To bound the common order, use a minor involving row $0$ whose root coordinate has order $m$ and subtract $pm$. Take the better of this and the bound valid for every minor. By \eqref{eq:rootdegree}, in the units $\bar d=nd/L$ of \eqref{eq:sevenwrtest} we get
\begin{equation}\label{eq:jetminorcost}
\begin{aligned}
 \text{(i)}\quad &p\bar d+6(nj-pm)_+
       \le un(B+j)+(n-6)\binom u2,\\
 \text{(ii)}\quad &p\big(\bar d+6(n-m)_+\big)+6(nj+a_u)\\
       &\hspace{28mm}\le rn(B+j)+n\binom r2+nup .
\end{aligned}
\end{equation}
Here $nA/L=6$ and $2n\gamma/L=n-6$. In the second line the derivative loss adds $6\binom r2$ on the right.

\emph{Upper bounds for the root degrees.}
Write $\rho=(n-3)/4$ and $T_u=nu+u+3$. We claim
\begin{equation}\label{eq:scaledroots}
\begin{aligned}
 \text{(i)}\quad &\bar d < u\min\{n+2\rho,m+\rho\},\\
 \text{(ii)}\quad &\bar d+6(n-m)_+ < T_u .
\end{aligned}
\end{equation}
In both cases $nB\le p\rho-\epsilon$, where $\epsilon=7$ for $n=7$ and $\epsilon=1$ for $n=5$. Indeed $7B\equiv p\bmod 7$ at level seven, while $5B$ is integral and $10B<p-1$ at level five.

In \textup{(i)} use $j\le p+B$ for the first bound and $unj-6(nj-pm)_+\le upm$ for the second. The term $(n-6)\binom u2$ is smaller than $u\epsilon$.

In \textup{(ii)} the net coefficient of $j$ is nonpositive since $r=3+u\le6$. Hence
\[
 p\big(\bar d+6(n-m)_+-nu-r\rho\big)
       \le n\binom r2-6a_u-r\epsilon
       \le\begin{cases}
             -1 & (n=7),\\
             21 & (n=5).
           \end{cases}
\]
Indeed the three values are $-22,-1,-9$ and $2,21,21$, respectively. This gives the claim since $p>30$ at level five. In particular \textup{(ii)} excludes $m=0$ since $T_u<6n$, ruling out $u=3$.

Both bounds give $\bar d<T_u\le p$ for $u=1,2$.

\emph{The three cusp orders.}
Let $R'$ denote the entrywise $p$th root of $R$ on the special fiber. For each of the four rows, multiply the translation exponents of $R$ in units of $1/n$ by $p^{-1}\bmod n$. The resulting exponents of $R^{\prime}$ are $(1,4,2)$ at level seven and $(-1,0,1)$ at level five. Put $\lambda=(n-1)/2$. Relative to coordinate $0$ the two other exponents are $1,\lambda$ in some order, at either level. Thus up to a common shift the root orders have residues
\begin{equation}\label{eq:rootcost}
            (0,1,\lambda)\quad(u=1),\qquad
            (1,\lambda,1+\lambda)\quad(u=2)
                    \pmod n .
\end{equation}
In each list the first $u$ positions involve row $0$, so their least order is $m$. Exactly one order is zero, since the sections have no common zero and the residues are distinct. Write $S$ for the sum of the orders and $w$ for the smaller positive order. The two Wronskian estimates give one lower bound for all three possible ranks,
\[
               \bar d\ge\min\{p,\ 6+3w,\ 2S-n\}.
\]
Indeed if $\bar d$ is below the first two entries, \eqref{eq:sevenwrtest} gives full rank and \eqref{eq:sevensum} gives the third bound.

If $m=0$, only \textup{(i)} is possible. Subtracting the residue of the zero entry in \eqref{eq:rootcost} gives $S\ge\lambda+1$ for $u=1$ and $S\ge n-2$ for $u=2$. Thus $\bar d\ge u\rho$, contradicting \eqref{eq:scaledroots}.

For $m>0$ write the two positive orders as $m,z$. Then $m\ne n$ by \eqref{eq:rootcost}, so
\[
      T_u-6(n-m)_+\le 2m+T_u-2n-2 .
\]
For $u=1$ the residues of $(m,z)$ are $(n-1,\lambda-1)$ or $(\lambda+1,\lambda+2)$. Hence $w\ge\lambda-1$ and $m+2z\ge n+1$. Since $6+3w\ge n+4=T_1$ and $\bar d<T_1\le p$, we must have
\[
                \bar d\ge 2S-n\ge\max\{m+1,2m+2-n\}.
\]
But \eqref{eq:scaledroots}\textup{(i)} gives $\bar d<m+1$ and \textup{(ii)} gives $\bar d<2m+2-n$.

For $u=2$ the residues are $\lambda+1,n-1$ in some order. Now $w=m$ and $z\ge n-1$, so both $6+3w$ and $2S-n$ are at least $2m+3$. Yet either line of \eqref{eq:scaledroots} gives $\bar d<2m+3$, and we already have $\bar d<p$. This proves both rank assertions.

\emph{The matrix of weight two.}
The common rank three says that the generic span of the derivative columns of the stack is the graph of a matrix $P$ from the $F$ coordinates to the $G$ coordinates. Its entries are ratios of maximal minors, hence $p$th powers in the local frames. They transform as sections of $\mathcal L^p$ with the conjugation action of $R$. Their denominator is the Wronskian of $F$. Its invariant divisor has degree $3L(B+j)+6\gamma$, and every orbit has at least $A$ points by the ramification indices $2,3,n$. Thus its order anywhere is at most
\[
     \frac{3L(B+j)+6\gamma}{A}
      \le nB-\frac{n\sigma}{2}+\frac{6\gamma}{A}
      \le\begin{cases}7B-2 & (n=7),\\ 5B-1/2 & (n=5).\end{cases}
\]
In either case this is less than $p-2$. Hence $P$ has no poles, since a pole would have order at least $p$. In the first row of $P-\id$ the numerator has order at least $np-2$ at infinity by \eqref{eq:jetcollision}, again by row subtraction. Thus each entry in that row after division vanishes to order strictly greater than $p(n-1)$. The entries of $P$ are $p$th powers and $1$ is a $p$th power in the cusp frame. Taking roots entrywise therefore gives a matrix $\Phi$ of global sections of $\mathcal L$ satisfying
\begin{equation}\label{eq:jetmatrix}
     \Phi|_2 g=R'(g)\Phi R'(g)^{-1},\qquad
                   \Phi_{0*}=(1,0,0)+O(t^n).
\end{equation}

\emph{A frame from one column.}
We will compute $\tr\Phi$ at infinity. It must vanish identically. Indeed an invariant section of $\mathcal L$ descends to a differential on the projective $j$-line with at most a simple pole at infinity, since the cover is tame.

Take a column $f$ for $R'$ of weight $2l$ with cusp orders at least $\nu$, as follows. The three orders are congruent to the translation exponents in units of $1/n$ and lie in an interval of length less than $n$. Coordinate zero has the largest order. Write $m_0=\min_i\nu_i$ and $e_0=Ll-Am_0$.
\[
\begin{array}{c|c|c|c}
 n&l&(\nu_0,\nu_1,\nu_2)&e_0\\ \hline
 7&3&(8,4,2)&36\\
 5&1&(4,0,1)&10
\end{array}
\]
Such a nonzero $f$ exists by Riemann--Roch on the quotient line. The equivariant sections with the given bounds form a rank-three bundle. Its degree is
\[
        \frac{3Ll}{6L}-\frac12-1-\frac{\sum_i\nu_i}{n}=-2 .
\]
Thus its Euler characteristic is one. To check the degree, on pullback the local generators in an eigenbasis are powers of a parameter. Thus we subtract the sum of the exponents divided by the ramification index. At the cusp the exponents are $\nu_i$. At indices two and three the sums are one and three, since $l$ is odd and the stabilizer generators on $R'$ have eigenvalues $1,-1,-1$ and the three cube roots, respectively, by determinant one and nonscalarity. A scalar generator would contradict irreducibility.

On sections of $\mathcal L^j$ use $\nabla f=df-(j/6)f\,d\log\Delta$ in a local frame, where $\Delta=\eta^{24}$ is a section of $\mathcal L^6$ and $d\log\Delta$ denotes the logarithmic derivative of its coefficient in the corresponding frame. The frame changes cancel and the operator preserves the cusp bounds. Form the three columns
\[
                        f,\quad \nabla f,\quad\nabla^2 f .
\]
Their determinant is nonzero. Away from the cusps it is the ordinary Wronskian in local frames, up to a unit. After removing $m_0$ at all cusps use \eqref{eq:sevenwrtest} with $(\bar e_0,w)=(9,2)$ at level seven and $(5,1)$ at level five. The determinant has degree $3(l+1)L=A\sum_i\nu_i$. Thus its cusp orders are exactly $\sum_i\nu_i$, all the orders of $f$ are exact and there are no other zeros.

Express $\Phi f$ and $\Phi\nabla f$ in this frame. Both columns still satisfy the bounds $\nu$. All entries have order at least $m_0$, and the residue modulo $n$ in each coordinate forces the bound there because $\nu_i<m_0+n$. Cramer's rule gives regular invariant coefficients, since every numerator retains the cusp orders. Coefficients in negative degree vanish by degree, and invariant sections of $\mathcal L$ vanish by descent to the $j$-line. Hence for constants $c_1,c_2$ and a section $H$ of $\mathcal L^2$,
\[
            \Phi f=c_1\nabla f,\qquad \Phi\nabla f=H f+c_2\nabla^2 f .
\]

\emph{The trace at the cusp.}
Divide coordinate $i$ by its leading term $a_i t^{\nu_i}$ in $f$. Order the coordinates by increasing $\nu_i$, putting row zero last. The matrix of $\Phi$ in these coordinates is regular, since the original entry $ij$ has order congruent to $\nu_i-\nu_j$ modulo $n$ and $|\nu_i-\nu_j|<n$. Its constant matrix $U$ is lower triangular with trace zero. Its last row is $(0,0,1)$ by \eqref{eq:jetmatrix}.

Write $x,y,z$ for the three values of $\nu_i/n-l/6$ in this order. The leading entries of $f,\nabla f,\nabla^2 f$ are $1,r,r(r-1/6)$ for $r=x,y,z$. Thus the two identities for $\Phi$ give
\begin{equation}\label{eq:jetframe}
 U\begin{pmatrix}1&x\\1&y\\1&z\end{pmatrix}
   =\begin{pmatrix} c_1x&P(x)\\ c_1y&P(y)\\ c_1z&P(z)\end{pmatrix},
   \qquad P(r)=H(0)+c_2 r(r-1/6).
\end{equation}
The last row gives $c_1 z=1$ and $P(z)=z$, and the first gives $P(x)=x^2/z$. For the first two rows together, the upper left $2$ by $2$ block of $U$ has trace $-1$. By Cayley--Hamilton the same block of $U^2+U$ is scalar. Applying $U^2+U$ to $(1,1,1)^\top$ therefore gives equal first two entries, so $P(y)+y=P(x)+x$.

Taking the two divided differences of $P$ based at $x$ gives
\[
 c_2(x+y-1/6)=-1,\qquad c_2(x+z-1/6)=1+x/z .
\]
The three orders are distinct modulo $p$. Since $x+y+z=1/2$, the first equality says $c_2(z-1/3)=1$. Eliminating $c_2$ now gives $2x+z=0$. But the table gives $2x+z=1/2-(y-x)=3/(2n)$, nonzero in the stated characteristics.
\end{proof}

\subsection{The resulting cutoff}

\begin{corollary}\label[corollary]{cor:threecutoff}
Let $V$ be positive strongly rational of charge at most $C\ge0$ with the three simple modules and fusion rules \eqref{eq:seventhfusion}. Take $a=7h\bmod7=\pm1$ in the notation of \eqref{eq:positiveresidues} and let $p$ be the least prime with
\[
                         3p\equiv a\bmod7,\qquad
                         p>\max(18,7c/4).
\]
Then $J=c/4-\sigma$ is a nonnegative integer and for $N=p+J$ we have
\[
          [\omega]^N=0\quad\text{in }R_V,\qquad
          (R_V)_n=0\qquad(n>(31C-7)/5+2(N-1)).
\]
One may use the maximum of $p_a+\lfloor C/4-\sigma\rfloor$ over the two choices of $a$, with $p_a$ chosen by the same rule using $C$ in place of $c$.
\end{corollary}

\begin{proof}
Dirichlet's theorem gives the required primes. The nilpotence bound follows from \cref{prop:seventhjet} applied to \eqref{eq:longchain}. Above weight $(31C-7)/5$ multiplication by $[\omega]$ from two weights lower is surjective by \eqref{eq:threeprimary}. Iteration proves the second assertion.
\end{proof}

\begin{proof}[\hypertarget{proof-rankthree}{Proof} of \cref{thm:rankthree}]
For \eqref{eq:seventhfusion} use \eqref{eq:thermal} to bound the sum of the graded dimensions through the cutoff of \cref{cor:threecutoff} and apply \cref{thm:arithmetic}. Filter by the indicated bounds and include the other cases at the start of the section. In the nonpositive case the $C_2$-dimension of $L(-68/7,0)$ is at most three by the degree-six vacuum relation \cite[Proposition 4.3.2]{GKvac}. Thus the \hyperlink{proof-c2tensor}{tensor product identity} and \cref{thm:c2} give the $C_2$-bound needed for the tensor products. This completes the algorithm for strongly rational VOAs.

Given instead an effective charge bound, we can use it as a central charge bound in this list and filter by the actual effective charge. By \cref{prop:weakreg} every regular VOA of CFT type in the stated rank range that is not strongly rational has cyclic fusion group of order three. Pointed categories are nilpotent, so \cref{thm:wgt} with rank bound three supplies all remaining entries.
\end{proof}

\section{Two Fibonacci factors with the same twist}\label{sec:doublefib}

The bound for three modules used different translation eigenvalues to separate the nonvacuum traces. We next treat a case in rank four where even the two lowest weights can agree. The first coefficients of two traces can cancel. The four choices for colliding two insertions with a pair of fixed points give four orders of vanishing. Restricting a polynomial to two lines bounds their sum. We use this bound in the third test of \cref{lem:fibsum} when the two earlier tests allow cancellation.

Throughout this section $V$ is a positive strongly rational VOA whose ribbon category is the product of two copies of the same Fibonacci category with positive dimensions. Write $0,X,Y,Z$ for the simple labels, using the letters also for the modules, with
\[
             X^2=0+X,\qquad Y^2=0+Y,\qquad XY=Z
\]
in the notation where $0$ denotes the tensor unit. The twists of $X,Y$ are $\theta=e^{2\pi i b/5}$, $b=2$ or $3$, and that of $Z$ is $\theta^2$. Write
\[
              m_*=\min(h_X,h_Y),\qquad M_*=\max(h_X,h_Y),
                    \qquad G=\tfrac12+c/8 .
\]

\begin{theorem}\label{thm:doublefib}
Let $V$ be a positive strongly rational VOA whose ribbon category is the product of two copies of one Fibonacci category with positive dimensions. The quotient $R_V/([\omega])$ vanishes in weights above $39c+298$. There is a computable bound on the highest weight of $R_V$ linear in $1+c$. Given a rational upper bound on $c$ one can list these VOAs up to isomorphism with the data of \cref{thm:arithmetic}.
\end{theorem}

\subsection{A symmetric column of three traces}

For a nonzero state $v\in V$, possibly inhomogeneous, let $D_i(v)$ be the least sum of weights of the input and output of a nonzero block of $Y_i(v,1)$ on label $i$. Put $D_i(v)=+\infty$ if all these blocks vanish. Write $D(v)=\min(D_X(v),D_Y(v))$. Take the two-point traces for bracket homogeneous $v,w$, using the multiplicative field convention of \cref{lem:twopoint}. Use the column with components on $0$, the sum on $X,Y$, and the component on $Z$.

Let $k$ be the sum of the bracket weights. If the column at the vertical half-period is nonzero and the horizontal vacuum entry has order at least $a-c/24$, then
\begin{equation}\label{eq:doubleval}
 D_0(v)+D(v)+D_Z(v)+a\le 3k/4+3G-m_*-h_Z .
\end{equation}
Indeed the two columns are exchanged under inversion by the symmetric square of the rank-two matrix, up to a scalar and the choice of coordinates for the sum. This follows from \eqref{eq:hseries} and \eqref{eq:ope} by the one-point laws. The vacuum row and column have no zero entries. On the horizontal column translation acts by a common scalar times $\operatorname{diag}(1,\theta,\theta^2)$. On the vertical column translation by two acts by a common scalar times $\operatorname{diag}(1,\theta^2,\theta^4)$. Both spectra are simple. Thus the span of the values of the horizontal column is the full space. In fact it is invariant under the diagonal matrix and under the conjugate of its square by inversion. An invariant coordinate subspace containing any coordinate line contains the vacuum line in the other basis, hence every coordinate line. In particular all three entries on each side are independent. At a vertical half-period the powers after adding $c/24$ are bounded below by $D_0(v)/2,D(v)/2,D_Z(v)/2$. For inhomogeneous $v$ this uses
\[
          Y_i(y^{L(0)}v,y)=y^{L(0)}Y_i(v,1)y^{-L(0)}.
\]
On the horizontal side the other two shifted orders are at least $m_*,h_Z$. The Wronskian calculation of \cref{prop:modulespan} gives \eqref{eq:doubleval}.

We record the numerical consequences
\begin{equation}\label{eq:doublecharges}
     4/5\le m_*+h_Z\le G,\qquad M_*\le3m_*/2+h_Z+1/2 .
\end{equation}
The first lower bound follows from the residues, and the upper bound uses both inputs equal to the vacuum in \eqref{eq:doubleval}. For the other bound apply \cref{lem:pairchannels} to $i$ of weight $m_*$ and $j=Z$, using top inputs with both pairings nonzero. The intermediate labels at zero are $0,i$ and at both other points have lowest weights $M_*,h_Z$. Thus $m_*+2(M_*+h_Z)\le4(m_*+h_Z)+1$.

For $0\ne B\in V_t$ killed by $L(p)$ for $p\ge2$ put $v=e^{L(1)/2}B$. This has bracket weight $t$ by \eqref{eq:bracketweight}. Choose $w$ of bracket weight $t$ whose top ordinary component $w_t$ pairs nontrivially with $B$. As $Jv=2^{-t}B$ for the operator $J$ of \eqref{eq:horiz}, the horizontal vacuum coefficient is $4^{-t}(B,w_t)\ne0$. Consequently

\begin{equation}\label{eq:doubleD}
           D_0(v)+D(v)+D_Z(v)\le 3t/2+3G-m_*-h_Z .
\end{equation}

We use \cref{lem:fibspans} for $P=X,Y$, with $K_P=(7h_P+1)/2$. The four pairs of \cref{lem:MMspan} for output $P$ are $0P,PP,QZ,ZZ$ with $Q$ the other factor. Their weight sums are congruent to $jb/5$ for $1\le j\le4$. Thus \eqref{eq:assignedpair} would also allow the bound $K_{\{P,P\}}=3+c/2-H_4-h_Q-3h_Z$ for this pair. We use $K_P$ throughout, so the spanning argument here needs only four-point functions.

\subsection{Four positions and two equal twists}

\begin{lemma}\label[lemma]{lem:fibdirection}
For $0\ne B\in V_t$ killed by $L(p)$ for $p\ge2$ one has
\[
                    D(e^{L(1)/2}B)\le 5t/6+W,\qquad W=G+m_*-h_Z.
\]
\end{lemma}

\begin{proof}
Omit the argument $v=e^{L(1)/2}B$ from the $D_i$. By \eqref{eq:doubleD} we know that $D_0,D,D_Z$ are finite. We use the following description of $D_i$. It is the least input sum for which
\begin{equation}\label{eq:centered}
              \big(B,e^{-T/2}\mathcal B_i(a,1)b'\big)\ne0 .
\end{equation}
Indeed move the translation to $B$. By the contragredient formula of \cite[(4.54)]{LiReg}, this tests $Y_i(e^{-L(1)/2}B,-1)$ between the two inputs up to a fixed nonzero factor and invertible triangular transformations on the inputs. More explicitly the vector paired with $b'$ is
$e^T Y_i(e^{-L(1)/2}B,-1)e^{L(1)}e^{\pi i L(0)}a$.
Transpose $e^T$ to the other input and change the coordinate $-1$ to $1$ by conjugation with $e^{\pi i L(0)}$. This replaces the state by $(-1)^t v$, proving the claim. Formula \eqref{eq:centered} places the two inputs at $1/2,-1/2$ with $B$ at infinity.

We show for each $P=X,Y$ that
\begin{equation}\label{eq:fibdirone}
                          2D_P\le t+D_0+4h_P.
\end{equation}
Fix $a,b'$ in $V$ of weights $A,E$ realizing $D_0=A+E$ in \eqref{eq:centered}. Put $h=h_P$ and take dual top states $u,u'$ of weight $h$ for $P$ and its contragredient. Consider the polynomial
\begin{equation}\label{eq:fibclear}
\begin{aligned}
 F(x,y,z)={}&(x-y)^{D_0}(x^2-z^2)^A(y^2-z^2)^E(2z)^{2h}\\
            &{}\cdot\big(B,Y(a,x)Y(b',y)e^{-zT}\mathcal B_P(u,2z)u'\big).
\end{aligned}
\end{equation}
Here the top states are inserted at $z,-z$. The Jacobi identity with vacuum-label fields suffices for polynomiality. Indeed first give the two top states independent positions. The pair of fields creating them from the vacuum consists of the opposite module operator and $\mathcal B_P$. Locality allows $Y(a,x)$ to pass both and $Y(b',y)$ after multiplication by the displayed difference factors. The powers $A,A$ suffice since $a_j$ kills top states for $j\ge A$, and $D_0$ suffices for $a,b'$. Moving to the vacuum gives only nonnegative powers of $x$, and the same holds for $y$. In the original order, the top pair after multiplication by its difference to power $2h$ has only nonnegative powers of both positions, by translation and \eqref{eq:weightout}. The resulting series is homogeneous of degree $t+2D_0$, hence a polynomial. Set the positions to $z,-z$. At $z=0$ only the vacuum term remains. Setting $x=1/2$ and $y=-1/2$ then gives a nonzero multiple of \eqref{eq:centered} for $a,b'$, by the continuation of the translation identity
$Y(a,x)Y(b',y)\vac=e^{yT}Y(a,x-y)b'$ after pairing with $B$. Thus $F\ne0$.

Consider the four points $x,y=\pm1/2$, $z=1/2$ with independent signs. Expand the vacuum-label fields about the indicated top states by associativity. For displacements scaled by one parameter, the contribution with final weights $s,s'$ has degree $s+s'-D_0-2h$ before multiplication. Its pairing is \eqref{eq:centered}, so a nonzero term requires $s+s'\ge D_P$. In particular $D_P$ is finite, since otherwise the polynomial would vanish to all orders at the collision. This calculation also works when both fields approach the same state, by taking successively ordered displacements. Generic displacement ratios compute the order in the affine plane $z=1/2$. The difference factors contribute $D_0$ for opposite signs and $2D_0$ for equal signs. Thus the orders are at least $D_P-2h$ at two points and $D_P+D_0-2h$ at the other two.

The sum of the four orders is at most twice the degree. Indeed $F(x,y,1/2)$ is nonzero by homogeneity. Factor out all powers of $x-1/2$ and $x+1/2$. Each linear factor contributes two to the sum. Restrict the remaining polynomial to each of the lines $x=\pm1/2$. Both restrictions are nonzero, and the sum of the two orders on each line is at most the remaining degree, since restriction cannot lower the order at a point. Hence
\[
                 4D_P+2D_0-8h\le 2(t+2D_0),
\]
proving \eqref{eq:fibdirone}. Taking $h_P=m_*$ gives $2D\le t+D_0+4m_*$, whether or not $D_P=D$. Use \eqref{eq:doubleD} and $D_Z\ge2h_Z$ to eliminate $D_0$. This proves the claim.
\end{proof}

\subsection{Detecting the sum of the two traces}

Let $x$ be a nonzero primary in $C_2(V)^\perp$ of weight $n$. Put
\[
                      d=D(x),\qquad e=D_Z(x).
\]
We have $D_0(x)=n$ by \eqref{eq:triangular} and creation. Thus $d+e\le n/2+3G-m_*-h_Z$ by \eqref{eq:doubleD}. We seek a second insertion of small weight giving a nonzero trace column.

For each of $X,Y$ take the action tensor in the proof of \cref{cor:firsttrace} at input and output weight sum $d$, using zero if this sum is below the minimum for that label. For $Z$ use the sum $e$. For each label absorb the inverse of the normalization scalar in \cref{cor:firsttrace} and multiply each slot pair of weights $s,t$ by $e^{-\pi i t}$. Thus for each ordinary homogeneous $w$ the coefficient \eqref{eq:firsttrace} is the pairing of $w$ with the vacuum product, up to the common sign $(-1)^{\wt w}$. Denote the sums of products of the tensor slots by $B_{i,r}^p$, where $i$ labels the tensor, $p$ the intermediate label and $r$ the output weight.

Both slots of each nonzero tensor are primary. For a positive integer $m$ the same argument as for $L(1)$ in \cref{cor:firsttrace} uses the commutator of $L(m)$ on the output and $L(-m)$ on the input. In both cases the commutator of the primary field is a linear combination of the field and its derivative at one, evaluated between spaces of smaller weight sum.

We need one consequence even for sums of tensors. Suppose the common weight sum is $d$, and put $B_r=\sum\mathcal I^p_r(b,c')$ in a fixed output label, summing also over the tensors in use. If $t$ is its first nonzero weight, then
\begin{equation}\label{eq:fibprimary}
                         L(m)B_t=0\qquad(m\ge2).
\end{equation}
Indeed, writing $s=\wt b$, the commutator gives
\[
 L(m)B_t=(t-m-d)B_{t-m}+(m+1)\sum s\,\mathcal I^p_{t-m}(b,c').
\]
Twice the last sum without $m+1$ is $L(1)B_{t-m+1}-(t-m-d)B_{t-m}$. Both terms vanish.

For reference, the argument of \cref{lem:channelprobe} proving \eqref{eq:outsideprobe} only needs irreducibility on the channels with the two chosen outside labels. In particular when the outside label is $P=X$ or $Y$ it applies to the inner label $Z$, since $ZP$ has distinct twists and is multiplicity free. Indeed $Z^2$ itself has repeated twists, so we cannot apply \eqref{eq:traceprobe} to it. With outside label $P$, we may first allow infinite orders and deduce finiteness for the two common channels from any nonzero vector of sums.

\begin{lemma}\label[lemma]{lem:fibsum}
The first nonzero weight $L$ of $B_{X,r}^0+B_{Y,r}^0$ exists and satisfies
\[
                         L\le 19d/5+R,\qquad R=7/2+3M_*/2+6W/5 .
\]
\end{lemma}

\begin{proof}
Let $t$ be the first weight of either vacuum product separately. This is finite by \cref{lem:channelprobe}. If there is cancellation at $t$, name the labels so that $X$ realizes the minimum $D$ in \cref{lem:fibdirection} for $B=B_{X,t}^0=-B_{Y,t}^0$. This is legitimate by \eqref{eq:fibprimary}. Otherwise take $X$ with $B_{X,t}^0\ne0$. Let $l$ be the first output weight of $B_{X,r}^X$.

Use two tests with outside label $X$, making the vector of sums of \cref{lem:channelprobe} for the $X$ tensor nonzero. Write $q_*=A+E$ for the sum of the outside weights.
\begin{enumerate}
\item We may take $q_*=d$, using the vacuum coefficient at one as in that lemma.
\item We may take $q_*\le l+K_X$ by \cref{lem:fibspans}, testing \eqref{eq:leadingtranslate} through $X$. Indeed transposition of $\mathcal J^X$ applies $e^{L(1)}e^{\pi i L(0)}$ to the outside input and transfers $e^{-L(1)/2}$ to the product as $e^{-T/2}$, as in \cref{lem:threedetect}.
\end{enumerate}
Put $A_*=3-2h_X$ and $K=K_X$. For two channels we may replace the constant $1-2h_X$ in \eqref{eq:outsideprobe} by $A_*$, which also works with three channels below. If $L=t$, the two tests give $L+l\le4d+A_*$ and $L-l\le2d+2K+A_*$ by \eqref{eq:outsideprobe}. Thus $L\le3d+K+A_*$ and we are done.

Suppose now there is cancellation. Include for the same outside vectors the single channel of the $Y$ tensor, through the unit. In both vectors take $\mathcal J^0$ to be the opposite module operator. In the sums with multipliers $z^d(1-z)^s$, the sum of the two unit components has order at least $L$ at zero, provisionally allowing $L=\infty$. Indeed the $L(1)$ calculation preceding \eqref{eq:outsideprobe} is linear and has exactly the same coefficients for the two tensors. If the extra scalar function is nonzero, it spans an invariant line. This line has zero intersection with the irreducible two-dimensional span of the $X$ components. In that case it cannot cancel the entire $X$ unit component. If the extra function vanishes, the $X$ unit component alone is nonzero. In either case $L$ is finite. In the three-dimensional case use the sum in place of one unit component, retaining the other of order at least $t$. In each of the other two bases the sum of the intermediate weights is at least $h_X$. The Wronskian gives the bounds
\begin{equation}\label{eq:fibtests}
 \begin{aligned}
 L+t+l&\le3(d+q_*)+A_* &&\text{if the extra function is nonzero},\\
 L+l&\le2(d+q_*)+A_* &&\text{otherwise}.
 \end{aligned}
\end{equation}

Our first two tests can have different channel counts. In either test we have
\[
             L+l+\min(t,d+q_*)\le3(d+q_*)+A_* .
\]
Equivalently the upper bound for $L+l$ is the larger of the two bounds in \eqref{eq:fibtests}, hence increases with $q_*$. Put
\[
         L'=L-K-A_*,\qquad r=l+K,\qquad t_0=\min(t,2d,d+r).
\]
Using $q_*=d$ and the upper bound $q_*\le r$ in the two tests gives
\[
          L'+r+t_0\le6d,\qquad L'-2r+t_0\le3d.
\]
Twice the first inequality plus the second gives $L'+t_0\le5d$.

We only need to consider $L'>3d$, since $W\ge0$ by \eqref{eq:doublecharges}. Then $t_0<2d$. If $t_0=d+r$ we have $r<d$ and the second inequality gives $L'\le2d+r<3d$. Thus $t_0=t$.

There is a third test in which both contributions are nonzero. In \eqref{eq:leadingtranslate} for $p=0$ and $B=B_{X,t}^0$ the vector inside the pairing is
\[
                   e^T Y_X(e^{-L(1)/2}B,-1)a .
\]
Transposition and rotation by $\pi$ show that the least $q_*$ detecting it is $D_X(e^{L(1)/2}B)$. The other contribution has the opposite nonzero coefficient. By our choice of $X$ and \cref{lem:fibdirection}, the first line of \eqref{eq:fibtests} therefore gives
\begin{equation}\label{eq:fibthird}
                       L+l\le3d+3t/2+3W+A_* .
\end{equation}

Twice \eqref{eq:fibthird} plus the second test now gives $3L'-2t\le9d+6W$. Adding twice $L'+t\le5d$ yields $5L'\le19d+6W$. Finally $K+A_*=7/2+3h_X/2\le7/2+3M_*/2$.
\end{proof}

\begin{lemma}\label[lemma]{lem:fibZ}
The first nonzero weight $L_Z$ of $B_{Z,r}^0$ exists and satisfies
\[
             L_Z\le4e+R_Z,\qquad R_Z=5/2+7M_*/2-2m_*-5h_Z/2 .
\]
\end{lemma}

\begin{proof}
Let $l_P$ be the first weight through $P=X,Y$ for the $Z$ tensor, allowing infinity. Take outside label $Z$ and $A+E=e$ as in the first test above. In product bases the four channels carry the tensor square of the two-channel system for one Fibonacci factor, up to a common scalar character. Its symmetric square has three distinct eigenvalues in each of the zero and one bases, with nonzero entries to and from the vacuum line by the duality triangles. Hence it is irreducible. The projection to it is nonzero since the vacuum coefficient at one is nonzero. At zero the vacuum component is unchanged and the mixed component has order at least $\min(l_X,l_Y)$. In each of the other two bases the intermediate weights for the three coordinates are bounded below by $0,m_*,h_Z$. This holds also for the mixed coordinate, since it is a sum. Including the order at least $h_Z$ through $Z$ at zero we get finiteness of $L_Z$ and $l=\min(l_X,l_Y)$, with
\[
                         L_Z+l\le6e+3-2m_*-3h_Z .
\]
Now take the outside label $P$ realizing $l$. As in the second test for \cref{lem:fibsum}, make \eqref{eq:leadingtranslate} nonzero through $P$ with $A+E\le l+K_P$. The two channels give
\[
             L_Z-l\le 2e+2K_P+1-2(m_*+h_Z)
\]
by \eqref{eq:outsideprobe}. Adding proves the assertion.
\end{proof}

\begin{proof}[Proof of the primary bound in \cref{thm:doublefib}]
The two lemmas supply ordinary second inputs detecting the coefficient at shifted vertical order $d/2$ in the sum, or $e/2$ on $Z$, by the choice of the action tensors. Use the smaller weight and pass to a bracket component still giving a nonzero coefficient. Its weight $P$ satisfies
\[
             P\le\min(19d/5+R,4e+R_Z)
                 \le\frac{76(d+e)+20R+19R_Z}{39}.
\]
By \cref{lem:horizontalgap} the horizontal vacuum order after shifting is at least $(n-P)/2$. Write $Q=3G-m_*-h_Z$. Hence \eqref{eq:doubleval} gives
\[
      \frac34 n+d+e\le\frac54 P+Q,\qquad d+e\le n/2+Q.
\]
Substitution gives
\[
 \begin{aligned}
 n&\le76Q+20R+19R_Z\\
  &=252G+235/2+193M_*/2-90m_*-295h_Z/2\\
  &\le1227G/4+663/4-423h_Z/4\le39c+298 .
 \end{aligned}
\]
Here we used \eqref{eq:doublecharges} and $h_Z\ge1/5$. As in \cref{prop:threeprimary}, this proves the bound on $R_V/([\omega])$.
\end{proof}

\subsection{The power of the conformal vector at level five}

Write
\[
      \alpha=b/5,\quad \beta=2\alpha-\lfloor 2\alpha\rfloor,\quad
      v=5-b,\quad \sigma=2(\alpha+\beta)-1,\quad B=c/4.
\]
We check the level-five hypotheses of \cref{prop:seventhjet} in the three trace coordinates used above.

\begin{proposition}\label[proposition]{prop:fifthjet}
We have $J=B-\sigma\in\Z_{\ge0}$. For any prime $p\equiv b\bmod5$ with $p>\max(30,10B+1)$ we have $[\omega]^{p+J}=0$.
\end{proposition}

\begin{proof}
Use the same three coordinates for one-point functions as for the two-point traces. The representation is $\chi R$, where $\chi$ is a character of order dividing six and $R$ factors through $\operatorname{PSL}_2(\mathbb F_5)$. In fact we can take
\[
 R(\tht)=\operatorname{diag}(\theta^{-1},1,\theta),\qquad
 R(\sh)=-\operatorname{Sym}^2
             \left(\frac{1}{\sqrt{1+\delta^2}}
                       \begin{pmatrix}1&\delta\\ \delta&-1\end{pmatrix}\right),
                \qquad \delta=(1+\sqrt5)/2
\]
in the coordinates for the sum. They have determinant one. For the rank-two matrix inside the symmetric square, its product with $\operatorname{diag}(1,\theta)$ has scalar cube whose square is $-\theta^3$, by the modular relations and the determinant. Thus the displayed matrices satisfy the relations of the triangle group of orders $2,3,5$, which is $\operatorname{PSL}_2(\mathbb F_5)$. The given one-point matrices differ by scalars and factor through $\operatorname{PSL}_2(\Z)$, proving the assertion. From $\chi(\tht)$ we obtain $a=B+6v/5\in\Z$ (this $a$ plays the role of the integer called $b$ in \cref{prop:seventhjet}), and $6v/5+\sigma$ is $5$ or $3$, respectively.

In characteristic zero and after reduction at any prime as in the statement, $R$ is irreducible. Indeed the translation spectrum is simple, and the vacuum row and column of inversion have no zeros by $\delta^2=\delta+1$ and $(1+\delta^2)(1+(1-\delta)^2)=5$. The exponents are $v/5,v/5+\alpha,v/5+\beta$ modulo integers.

Suppose $[\omega]^s\ne0$. Apply \eqref{eq:longchain} in these coordinates and put $g_j=\eta^{4a}G_j$. The columns have weights $2(a+j)$ for $R$, with common order at least $v/5$, and satisfy \eqref{eq:binomialjet} by binomial inversion. As $g_0\ne0$, the last two rows of \cref{prop:seventhjet} give $J\in\Z_{\ge0}$ and $s<p+J$, as required.
\end{proof}

\begin{proof}[Completion of the proof of \cref{thm:doublefib}]
The primary estimate and \cref{prop:fifthjet} give
\begin{equation}\label{eq:fifthcut}
             (R_V)_n=0\qquad(n>39c+298+2(p+J-1))
\end{equation}
by iterating multiplication by $[\omega]$ as in \cref{cor:threecutoff}. Use the least prime of the specified residue above the threshold with the given charge bound in place of $c$, taking the larger cutoff over $b=2,3$. The prime number theorem in arithmetic progressions gives linear growth. For the algorithm use \eqref{eq:thermal} and \cref{thm:arithmetic,thm:algcat} and keep the specified categories, charges and positive weights. Membership can also be tested from the fusion rules and twists by the Fibonacci classification used in \cref{thm:fibsplit} and the decomposition by a nondegenerate subcategory.
\end{proof}

\proofgroup{Regular VOAs, classification and embeddings}
\section{Modular data and conformal vectors of regular VOAs}\label{sec:regdata}

We return to regular VOAs of CFT type. We use the notation of \eqref{eq:correction}. Thus $V$ has the original conformal vector $\omega$, and the strongly rational subalgebra $U$ has conformal vector $\Omega=\omega+Ta$. We first compare one-point functions and then determine the possible choices of the original conformal vector.

The comparison \eqref{eq:regP} leads in two directions. For reconstruction in the original grading, continue from \cref{thm:regverlinde} to \cref{sec:conformal,sec:regshort}. The possible conformal vectors up to conjugacy come from shifts by central elements of $U_1$. Their number of orbits is at most the number of simple currents with one-dimensional lowest space. The size of a nontrivial change of central charge and examples at fixed charge are treated in \cref{sec:reggap,sec:shiftfamily}.

For finiteness when the rank is unknown, one can pass from \cref{thm:regverlinde} to \cref{sec:regspectrum,sec:lowlevel}. We first read the congruence level from low conformal weights. We then bound the rank using the leading coefficient of the diagonal partition function (\cref{prop:tied}). If we know only the number of states in an interval of length one, we use translation to bound the partition function at $i$ (\cref{lem:polarbound}), then count one term per label in \eqref{eq:firsttermrank}. We need the separate levels in \cref{prop:partlevel} only for the stronger growth estimate in \cref{thm:polar}. A different test uses the leading coefficient of a sum of characters under inversion (\cref{thm:onemin}).

\subsection{One-point functions, fusion and the congruence level}\label{sec:regmod}

The change of conformal vector also relates the modular transformations for the two VOAs. The induction theorem of Creutzig, Kanade and McRae \cite[Theorems 3.65 and 3.68]{CKM} computes the fusion rules in the auxiliary grading. In the half-integral case they give Verlinde formulas using local and twisted traces \cite[Sections 1.5.2 and 4.2.3]{CKM}. We explain why in the original integral grading the ordinary one-point functions alone give the following formula. Our $S$ is fixed by the transformations of the complete trace functions, even when some ordinary characters coincide.

\begin{theorem}\label{thm:regverlinde}
Let $V$ be a regular VOA of CFT type, $M^0=V,M^1,\ldots,M^{r-1}$ its simple modules, and $S,T$ the matrices of inversion and translation on the one-point functions
\[
                 Z_i(v,\tau)=\tr_{M^i} o(v)q^{L(0)-c/24}
\]
in Zhu's convention \eqref{eq:bracketweight}. Then $S$ is symmetric and unitary, $S_{0l}\ne0$ for every $l$, and $S^2$ permutes the labels by contragredience. The dimensions $N_{ij}^k$ of the intertwining spaces satisfy
\begin{equation}\label{eq:regverlinde}
                N_{ij}^k=\sum_l
                   \frac{S_{il} S_{jl}(S^{-1})_{lk}}{S_{0l}} .
\end{equation}
Put $n=\ord T$. The representation $\rho$ on the complete one-point functions has kernel containing $\Gamma(n)$ and is defined over $\Q(e^{2\pi i/n})$ in the indicated basis. For every automorphism $\gamma$ of this field, $G_\gamma=\gamma(S)S^{-1}$ is a signed permutation matrix and
\[
                 \gamma^2(\rho(g))=G_\gamma\rho(g)G_\gamma^{-1}
                           \qquad(g\in\SL).
\]
\end{theorem}

\begin{proof}
Continue with \eqref{eq:correction}. Put $d=\ord\sigma$, and let $\mathcal J=\{U\}$ for $d=1$ and $\mathcal J=\{U,J\}$ for $d=2$. Write products of simple currents and modules without the fusion symbol in this proof. By \cref{prop:regreduction} choose a constituent $X_i$ in each restriction to $U$, with $X_0=U$. Thus the constituents are $B X_i$ for $B\in\mathcal J$. For $d=2$ the $X_i$ represent the orbits with $\mu_{X_i}=1$. The fusion coefficients for $U$ and $V$ are related by
\begin{equation}\label{eq:reginduce}
                N_{ij}^k=\sum_{B\in\mathcal J} N^{U,BX_k}_{X_i X_j}.
\end{equation}
Here $N^{U,Z}_{XY}$ denotes the multiplicity of $Z$ in $X\boxtimes_U Y$. For $d=2$ apply \cite[Theorems 3.65 and 3.68]{CKM} with all parities even. The base category is the vertex tensor category of the strongly rational $U$, the extension is the commutative algebra $U\oplus J$, and the $X_i$ induce to local modules. Induction of $X_i\boxtimes_U X_j$ gives the product of the induced modules. Each summand has trivial monodromy with $J$, and precisely the summands $B X_k$ induce to $M^k$. Changing from $\Omega$ to $\omega$ preserves the intertwining operators, since their lower truncation, Jacobi and derivative identities use the same fields and translation. Weight compatibility follows from the commutator with the respective grading operator. This last argument proves \eqref{eq:reginduce} also for $d=1$.

\emph{Changing the insertion.}
Let $X^{(a)}$ be the module obtained by Li's operator in the proof of \cref{prop:regreduction}. By \cite[Corollary 2.10, Theorem 2.12 and Proposition 2.14]{LiSC},
\[
                         K=U^{(a)}\ \text{is a simple current},\qquad
                         X^{(a)}\simeq KX .
\]
Indeed $a$ is primary of weight one with integral zero-mode spectrum on $U$ and rational $a_1a$ in vacuum coordinates. For the neutral subspace $U^0=\ker(a_0|_V)\subseteq U$ put
\[
 D=\Delta(-a,1)=\exp R,\qquad R=\sum_{m\ge1}(-1)^m a_m/m=-a[1].
\]
Positive modes lower the auxiliary weight, so the exponential terminates on each vector. For $v\in U^0$ we have
\begin{equation}\label{eq:regtrace}
                Z_i(v,\tau)=\sum_{B\in\mathcal J} Z^U_{KBX_i}(Dv,\tau).
\end{equation}
Indeed on a summand $X=BX_i$ the shifted $U$-trace uses $H+a_0+\kappa/2-c(U)/24=L(0)-c(V)/24$. For a neutral vector $v$ of weight $b$, write $\Delta(-a,z)v=\sum_{j\ge0}v_j z^{-j}$ with $v_j$ of weight $b-j$. Taking the coefficient of $z^{-b}$ in
\[
       Y_{X^{(a)}}(\Delta(-a,z)v,z)=Y_X(v,z)
\]
gives the asserted zero-mode insertion. This proves \eqref{eq:regtrace} on $U^0$. An insertion of nonzero $a_0$-charge has trace zero by the commutator with $a_0$. This applies to insertions from $V$ in the $V$-traces and from $U$ in the $U$-traces.

The map $D$ intertwines the two bracket gradings on $U^0$. In fact with $H[0]$ denoting the bracket grading for $\Omega$, \eqref{eq:bracketweight} gives
\[
        L[0]=H[0]+a_0-R,\qquad [H[0],R]=-R .
\]
For the commutator, $a$ is primary of weight one and $a[1]=\Res_z\log(1+z)Y(a,z)$ for $\Omega$. Thus $D L[0]D^{-1}=H[0]+a_0$. In particular $D$ takes every neutral bracket weight space bijectively to the corresponding one for $\Omega$.

\emph{Restricting the modular representation.}
Let $P$ be the matrix with row $i$ the indicator of the $d$ labels $KBX_i$, $B\in\mathcal J$. The rows have disjoint supports and $PP^{\mathsf t}=d\,\id$. Write $\rho_U$ for the one-point representation for $U$. We have
\begin{equation}\label{eq:regP}
                  \rho(g)P=P\rho_U(g)\qquad (g\in\SL).
\end{equation}
Apply the one-point transformation law to \eqref{eq:regtrace} in the matching bracket weights, using \cite[Theorem 5.3.2]{Zhu} or \cite[Theorems 5.4 and 10.1]{DLM} with both automorphisms equal to the identity. For their applicability without self-contragredience see also \cite[Corollary 1.3]{WY}. The complete $U$-traces are linearly independent even on $U^0$. They vanish on the other eigenspaces, and independence on $U$ follows from \cref{lem:traceweight}. This proves \eqref{eq:regP}. It gives symmetry and unitarity of $S=d^{-1} P S_U P^{\mathsf t}$ since $S_U$ has these properties and the row space is invariant.

\emph{Fusion from one column.}
For each $l$ take the column of \eqref{eq:regP} for inversion indexed by $KX_l$. The ratios $\xi_l(Y)=S^U_{Y,KX_l}/S^U_{U,KX_l}$ give a character of the fusion ring of $U$. Thus
\[
   S_{il}=\sum_{B\in\mathcal J} S^U_{BKX_i,KX_l}
         = S^U_{KX_i,KX_l}\sum_{B\in\mathcal J}\xi_l(B).
\]
The column is nonzero, so the group character $\xi_l|_{\mathcal J}$ must be trivial. Hence
\[
       S_{il}=d\,S^U_{KX_i,KX_l},\qquad
       S_{0l}\ne0,\qquad
       \frac{S_{il}}{S_{0l}}=\xi_l(X_i),
\]
since $\xi_l(K)\ne0$ for the invertible $K$. Now apply $\xi_l$ to $X_i\boxtimes_U X_j$. Its value is the same on all $B X_k$ for fixed $k$, so \eqref{eq:reginduce} gives
\[
            \frac{S_{il}S_{jl}}{S_{0l}^2}
                 =\sum_k N_{ij}^k\frac{S_{kl}}{S_{0l}} .
\]
Multiplication by $S_{0l}$ and inversion give \eqref{eq:regverlinde}.

\emph{Contragredients.}
We give the trace identity in a form that also works for the list in \cref{thm:branchorbit}, where closure under contragredience is not known in advance. For any ordinary module $M$ the zero-mode adjoint formula gives
\[
 Z_{M'}(v,\tau)=Z_M(D_{\rm ad}v,\tau),\qquad
 D_{\rm ad}=e^{L(1)}(-1)^{L(0)} .
\]
On $V_{[k]}$ the operator $D_{\rm ad}$ acts by $(-1)^k$. To see this, represent the nonnegative Virasoro modes by $L(m)\mapsto-z^{m+1}\partial_z$. In this Lie algebra \eqref{eq:bracketweight} is $-p(z)\partial_z$ for $p(z)=(1+z)\log(1+z)$, and conjugation by $D_{\rm ad}$ is conjugation by substitution of $g(z)=-z/(1+z)$. Indeed $e^{-z^2\partial_z}$ substitutes $z/(1+z)$. Since $p(g(z))=g'(z)p(z)$, we have $[D_{\rm ad},L[0]]=0$. This computation is valid degree by degree, since the positive modes lower weight. On a vector of bracket weight $k$, the ordinary weight-$k$ component determines the vector by triangularity and acquires the sign $(-1)^k$, proving the assertion.

Applying inversion twice gives precisely this sign on such insertions. Hence the $i$th row of $S^2$ gives the complete trace of $(M^i)'$. Independence by \cref{lem:traceweight} identifies $S^2$ with the contragredient permutation.

In particular \eqref{eq:regP} identifies $V'$ with the simple current induced from $K^{-2}$, since $S_U^2$ takes the orbit of $K$ to the orbit of $K^{-1}$. Thus contragredience need not fix the fusion unit.

\emph{The level and field.}
Put $N=\ord T_U$. By \cite[Theorems II and 3.10]{DLN} and \eqref{eq:regP}, $\rho$ factors through $\mathrm{SL}_2(\Z/N\Z)$ and is defined over $\Q(e^{2\pi i/N})$. Here $n\mid N$. We record the elementary reduction used again in \cref{sec:lowlevel}. For $G_b=\mathrm{SL}_2(\Z/b\Z)$ we have
\begin{equation}\label{eq:levelker}
        \ker(G_N\to G_n)
           =\text{the normal subgroup generated by }\tht^n .
\end{equation}
The normal subgroup lies in the kernel and contains $U(u)$ and $L_-(u)$ for every multiple $u$ of $n$, by conjugation. Conversely, factor an element of the kernel as in \eqref{eq:fourunip} with $y$ a unit modulo $N$. Then
\[
                   L_-(z)U(y)L_-(x)\equiv U(-t)\pmod n .
\]
The diagonal entries give $yx\equiv zy\equiv0$, so $x,z$ vanish modulo $n$. The upper right entry gives $t+y\equiv0$. Thus in the quotient by the normal subgroup our element reduces to $U(t+y)=1$. This proves \eqref{eq:levelker}, hence $\Gamma(n)\subseteq\ker\rho$.

For an automorphism $\gamma$ of the larger cyclotomic field the signed permutation $G^U_\gamma=\gamma(S_U) S_U^{-1}$ preserves the row space of $P$ by \eqref{eq:regP} and its conjugate. Each row of $P G^U_\gamma$ has $d$ nonzero entries and is constant on each of the disjoint supports. Hence $G_\gamma=\gamma(S)S^{-1}$ is itself a signed permutation and the Galois identity follows by restriction. When $\gamma$ raises roots of unity to a unit power $u$ modulo $N$, \cite[Theorem II(iv)]{DLN} gives
\[
                  G_\gamma=T^u S T^{u^{-1}} S T^u S^{-1}.
\]
If $u\equiv1\bmod n$, this is the identity by the modular relation. Thus $S$ is defined over $\Q(e^{2\pi i/n})$, as is $T$. Every automorphism of this smaller field extends to the larger one, completing the proof.
\end{proof}

\begin{corollary}\label[corollary]{cor:regcat}
For a regular VOA $V$ of CFT type the module category is a nondegenerate braided fusion category. Writing $X^\vee$ for the fusion dual, one has
\[
             X'\simeq V'\boxtimes X^\vee .
\]
The twist $e^{2\pi iL(0)}$ is a ribbon twist if and only if $V$ is self-contragredient.
\end{corollary}

\begin{proof}
We give the argument since the distinction between the two dualities affects the interpretation of \eqref{eq:regverlinde}. For rigidity see also the proof of \cite[Theorem 5.12 and Main Theorem 6.22]{WY}.

In $\operatorname{Rep}(U,\Omega)$ the extension algebra $A=\bigoplus_{B\in\mathcal J}B$ is connected \'etale. Indeed, every component product $B\boxtimes C\to BC$ is an isomorphism. On each summand of $A$ take the sum of the inverses of the $d$ component products with that target, divided by $d$. This splits multiplication as a bimodule map by associativity, since left or right multiplication permutes the decompositions of a label into two factors. Thus the category of local modules is a nondegenerate braided fusion category by \cite[Corollary 3.30]{DMNO}.

The identification with the modules of $V$ in the proof of \cref{thm:regverlinde} preserves the braiding and associator. Here are the details concerning the two gradings. By \cite[Theorem 3.65 and Remark 3.67]{CKM} this holds for the auxiliary grading. In both gradings the objects are finite direct sums of the same simple modules. The actions of $L(0)$ and $H$ admit simultaneous eigenbases by the charge calculation on the $U$-summands in \cref{prop:regreduction}. The restricted dual spaces agree, since the weight spaces are finite dimensional in both gradings. In a product or iterate on simultaneous eigenvectors the intermediate $a_0$-charge is the sum of the corresponding input charges, by the zero-mode commutator. Thus the sums over intermediate weights agree term by term after translation of the weight index. The associator, characterized by these products and iterates on the positive real axis, is unchanged. The skew maps use the same translation and the same branch. This proves the assertion for the vertex tensor category of the original grading \cite[Proposition 4.1 and Theorems 4.10--4.11]{HProj}.

By \eqref{eq:regP} and the formula for $S^2$, the contragredient of the module induced from $X_i$ is induced from $K^{-2}X_i^\vee$. This proves the duality formula by \eqref{eq:reginduce}. Finally the twist $\theta$ has the same scalar on contragredient labels and $\theta_{V'}=1$. If it is ribbon, the scalars on fusion duals agree as well. Thus $\theta_{V'\boxtimes X}=\id_{V'}\boxtimes\theta_X$ for every simple $X$. The balancing identity puts $V'$ in the symmetric center, so $V'\simeq V$ by nondegeneracy. The converse follows from the duality formula and equality of the scalars on contragredients.
\end{proof}

\subsection{Conformal vectors on the same vertex algebra}\label{sec:conformal}

Moriwaki \cite[Corollary 4.2 and Theorem 5.1]{Mori} reduced the classification of conformal vectors of CFT type to weight two and proved conjugacy in strong CFT type for a simple vertex algebra. We give the remaining orbits for a regular VOA of CFT type in terms of the center of a reductive Lie algebra. In particular the number of orbits is bounded by the number of simple currents. Throughout this subsection $\Aut_{\rm va} V$ preserves the vertex algebra structure alone.

Write $\mathfrak l=U_1^\Omega$, $\mathfrak z=Z(\mathfrak l)$, and
\[
           G=\{g\in\Aut_{\rm va} V\mid g\Omega=\Omega\}.
\]
Thus $G$ preserves $H$, $U$ and $\mathfrak z$. The Lie algebra $\mathfrak l$ is reductive and acts completely reducibly by zero modes on $V$ by \cite[Theorem 1]{DMRank}. For $z\in\mathfrak z$ put $\omega_z=\Omega-Tz$ and $z_1 z=\kappa_z\vac$. By \eqref{eq:newone}, $a$ lies in $\mathfrak l$ and $a_0$ annihilates $\mathfrak l$. Thus $a\in\mathfrak z$ and $\omega_a=\omega$. Choose a finite strong generating set of simultaneous eigenvectors of $H$ and all $z_0$, of positive $H$-weights. For example lift a simultaneous eigenbasis of the positive part of $R_V$, using complete reducibility in each $H$-weight. For such a generator $x$ write $Hx=b_x x$ and $z_0x=\lambda_x(z)x$. Put
\begin{equation}\label{eq:admissible}
  \mathcal P=\{z\in\mathfrak z\mid b_x\pm\lambda_x(z)\in\Z_{>0}
                                    \text{ for every generator }x\}.
\end{equation}

\begin{theorem}\label{thm:conformal}
Let $V$ be a regular VOA of CFT type. With the preceding notation, the map $z\mapsto\omega_z$ induces a bijection
\[
      G\backslash\mathcal P\ \longrightarrow\
      \{\text{conformal vectors of CFT type on }V\}/\Aut_{\rm va} V .
\]
The pair $(V,\Omega)$ is determined up to isomorphism by the underlying vertex algebra. A self-contragredient structure of CFT type exists on it if and only if $\sigma=1$.

There is an injection $z\mapsto M_z$ of $\mathcal P$ into the simple currents of the original VOA with one-dimensional lowest space. It satisfies
\begin{equation}\label{eq:shiftchars}
        \chi_{(V,\omega_z)}=\chi_{M_z},\qquad
        c(V,\omega_z)=c(V,\omega)-24 h_{M_z}.
\end{equation}
In particular there are at most $r(V)$ orbits.
\end{theorem}

\begin{proof}
\emph{Conjugating the solutions of the weight-one equation.}
Let $\mathfrak n$ be the radical of the form $x_1 y$ on $V_1$ in vacuum coordinates. By \eqref{eq:newone} we have the Lie algebra decomposition
\[
            V_1=\mathfrak l\ltimes\mathfrak n,\qquad
            \mathfrak n=\bigoplus_{t>0}\{x\in V_1\mid a_0x=-tx\}.
\]
Indeed $a_0$ has no positive eigenvalues there and its kernel is $\mathfrak l$. The form pairs only opposite eigenvalues, and on $\mathfrak l$ it is nondegenerate by the invariant form of $U$. The positive indices $t$ add under brackets, so $\mathfrak n$ is nilpotent. For $u\in\mathfrak n$, $u_0$ is nilpotent on each $V_j$ since it strictly lowers the $a_0$-eigenvalue. It kills $\omega$, as holds for every zero mode of a weight-one vector by skew symmetry, also when $L(1)u\in\C\vac$. Thus $\exp(u_0)$ is a VOA automorphism.

The solutions of $2z_1 x=L(1)x$ on $V_1$ form $a+\mathfrak n$ by definition of the radical. This is the orbit of $a$ under the group $N=\{\exp(u_0)\mid u\in\mathfrak n\}$, and the action is simply transitive. Indeed the component of $\exp(u_0)a-a$ at index $t$ is $t u_t$ plus a polynomial in the components $u_s$ for $s<t$, where $u_t$ denotes the component of $u$ at index $t$. Solve in increasing order. The group law is given by the finite Baker--Campbell--Hausdorff formula. This proves conjugacy of all choices in \eqref{eq:correction} for the fixed VOA.

\emph{All conformal vectors of CFT type.}
For $z\in\mathfrak z$ the same Virasoro commutators as in \cref{prop:regreduction} give grading $H+z_0$ and charge $c(U)-12\kappa_z$ for $\omega_z$. Condition \eqref{eq:admissible} is necessary and sufficient for CFT type. Necessity for both signs follows from the contragredient pairings on $U,J$, as at the end of the proof of \cref{prop:regreduction}. For sufficiency use the negative mode strings on the chosen generators. They have positive integral degrees except for the empty word, and only finitely many have any one degree. The functionals $\lambda_x$ span $\mathfrak z^*$ since the zero modes are derivations and \cref{lem:injectzero} applies to $U$. Thus $\mathcal P$ is finite. For $z\in\mathcal P$ regularity follows from \cite[Proposition 2.14(2)]{SY}. Also $z$ solves the weight-one equation for $\omega_z$. In fact $\Omega_2$ takes the new weight-one space into the vacuum line since $[z_0,\Omega_2]=0$. Only $H$-weight one can contribute, and $\Omega_2$ kills $\mathfrak l$.

By \cite[Lemma 4.5 and Corollary 4.2]{Mori} every conformal vector of CFT type is conjugate to $\omega+Tb$ with $b\in V_1$. On $V_1$ the new grading is $1-b_0$. Hence $b_0$ is semisimple there with nonpositive eigenvalues, since $V_1$ contains no vector of new weight zero.

We can choose a solution of the weight-one equation commuting with $b$ simply by projecting $a$ onto the zero eigenspace of $b_0$. Indeed $a$ is central modulo $\mathfrak n$ and $\mathfrak n$ is an ideal, so
\[
                 a_*=\lim_{t\to+\infty}\exp(t b_0)a
                        \ \in\ (a+\mathfrak n)\cap\ker b_0 .
\]
Choose $g\in N$ with $ga_*=a$. Then $[gb,a]=0$, so $gb\in\mathfrak l$. On this reductive Lie algebra $\operatorname{ad}(gb)$ has trace zero, and is still semisimple with nonpositive eigenvalues. It is therefore zero, giving $gb\in\mathfrak z$. Since $g$ preserves $\omega$, the conjugated conformal vector is $\omega_{a-gb}$, proving surjectivity.

An isomorphism from $(V,\omega_z)$ to $(V,\omega_{z'})$ takes the solution $z$ to a solution for $\omega_{z'}$. By the first step, postcomposing by an automorphism of the target takes this solution to $z'$. The resulting map preserves $\Omega$ and hence belongs to $G$. This proves the bijection and the independence of $(V,\Omega)$. A self-contragredient grading of CFT type has zero as a solution, so in that case $H$ is integral. Conversely if $\sigma=1$ then $(V,\Omega)=(U,\Omega)$ is strongly rational.

\emph{Counting by simple currents.}
For $z\in\mathcal P$ let $K_z=U^{(z)}$ as in the proof of \cref{thm:regverlinde}. The eigenvalues of $z_0$ are integral on $U$ and half-odd-integral on $J$ when present, since $H+z_0$ is integral. The norm $\kappa_z$ is rational by the central charge formula. Thus $K_z$ is a simple current. Its lowest space is the original vacuum line, of weight $\kappa_z/2$, and the shifted action of $x_0$ there, for $x\in\mathfrak l$, is the scalar $x_1z$ in vacuum coordinates. In particular $K_z$ determines $z$.

As in \eqref{eq:regP}, the labels $B K_z$ for $B\in\mathcal J$ have equal twists and the corresponding characters sum to $\chi_{(V,\omega_z)}$. If $J$ occurs, the grading on $JK_z$ is the grading of $J$ for $\omega_z$ shifted by $\kappa_z/2$. Thus its lowest weight is strictly greater than that of $K_z$. Since $\theta_J=-1$ and $\theta_{JK_z}=\theta_{K_z}$, balancing gives $\mu_{K_z}=-1$. Hence $K_a^{-1}K_z$ is local in both cases. It induces a simple current $M_z$ for the original VOA by \eqref{eq:reginduce}. Its character is the indicated sum by \eqref{eq:regtrace}. The orbit $\{B K_z\}$ is recovered from the restriction of $M_z$ by multiplication by $K_a$. It has a unique member of least weight, giving injectivity. The leading term gives the dimension of the lowest space and the central charge identity in \eqref{eq:shiftchars}.
\end{proof}

\begin{corollary}\label[corollary]{cor:autreg}
For a regular VOA of CFT type the unipotent radical of $\Aut(V,\omega)$ is $N$ as in the preceding proof. One has
\[
             \Aut(V,\omega)=N\rtimes\operatorname{Stab}_G(a).
\]
In particular $\Aut(V,\omega)$ is reductive if and only if $x_1y$ is nondegenerate on $V_1$.
\end{corollary}

\begin{proof}
The action on the solutions gives the decomposition since $\mathfrak n$ is intrinsic to $(V,\omega)$. The group $N$ is closed and unipotent. Indeed on the finite sum of graded pieces through a generating weight it acts by unipotent matrices with logarithms in the linear space of restrictions of $\{u_0\mid u\in\mathfrak n\}$. The exponential and logarithm are polynomial inverses there.
By \cite[Theorem 1.1]{Han} the automorphism group is algebraic with Lie algebra the zero modes of $V_1$. The stabilizer has Lie algebra the zero modes of $\mathfrak l$, acting completely reducibly on the same faithful finite-dimensional representation by \cite[Theorem 1]{DMRank}. Its unipotent radical is therefore trivial. Indeed a connected normal unipotent subgroup fixes a nonzero vector on each irreducible summand for the identity component, hence fixes the whole summand by normality.
\end{proof}

\subsection{Reconstruction in the original grading}\label{sec:regshort}

We now extend the linear cutoff of \cref{thm:barerecover} to the grading in which a regular VOA is given. Two issues arise. Its weight-one form can be degenerate, and the mode of degree $-1$ changes when we correct the grading. We first recover the correcting current $a$. Translation then decreases a mode index, and the known mode $a_1$ increases it on every state of nonzero charge.

\begin{theorem}\label{thm:regshort}
Fix a real $C\ge0$ and an integer $r\ge1$. Among regular VOAs of CFT type with effective central charge at most $C$ and at most $r$ inequivalent simple modules, the graded space, vacuum and maps
\[
              V_i\times V_j\to V_{j-1},\qquad (x,y)\mapsto x_i y,
              \qquad 1\le i,j\le N,
\]
through $N=O_r(1+C)$ determine the VOA up to isomorphism. There is a $K_*\le N$ such that every isomorphism of these data restricts through original weight $K_*$ to a map extending uniquely to a VOA isomorphism. For rational $C$ both bounds are computable. The linear order is necessary even for holomorphic VOAs.
\end{theorem}

Use \eqref{eq:barecut} for $C,4r$ with the general choice of $u$. Keep the resulting $H_0,H,K$ fixed. To allow for the possible summand $J$ we apply the reconstruction argument for $U$ with starting weight $K$ in place of $H$. For agreement through $L^{\circ2}(K)$ the intermediate cutoffs $b',P'$ and the required input weight $M$ are
\[
 b'=L^{\circ4}(K),\qquad P'=4L(b'),\qquad
 M=\left\lceil P'+K+J(2R,K)+RP'/6\right\rceil .
\]
In the original grading we may take
\begin{equation}\label{eq:origcut}
                         N=3M+3,\qquad K_*=2K .
\end{equation}
Increasing $H$ is allowed throughout the proof of \cref{thm:barerecover}.

\begin{proof}
Use \eqref{eq:correction} on each side. For the moment write $s$ for a corrected weight, $j$ for an original weight and $\lambda$ for the $a_0$-eigenvalue, so $j=s+\lambda$. By \cref{prop:regreduction} the strongly rational $U$ satisfies the bounds $C,4r$. We have
\begin{equation}\label{eq:twogradings}
                  j\le2s,\qquad s\le 2j+5H_0 .
\end{equation}
Indeed $s-\lambda\ge0$ by the opposite shift. The shift by $2a$ on the simple $U$-modules $U,J$ occurring in $V$ gives $s+2\lambda+2\kappa\ge-H_0$, by the same calculation with $\Delta$ as in \cref{prop:regreduction}. Also $\kappa/2$ is the lowest weight of $U^{(a)}$, so $\kappa\le2H_0$. This proves \eqref{eq:twogradings}.

\emph{Finding the conformal vector.}
Identify the given data, treating the trivial VOA separately. The first translation argument in \cref{thm:onedegree} uses only CFT type. Thus $T$ is common through input weight $N-2$, and $x_1=-[T,x_2]/2$ for $x\in V_2$ is known there. We claim that $x_1=L(0)$ on these weights characterizes $\omega$.

Indeed for $z=x-\omega$ skew symmetry gives $0=z_1\omega=2z-TL(1)z$. Thus $z=Tw$ for $w\in V_1$ with $w_0=0$ on these weights. In particular $w_0a=0$, so $a_0w=0$ and $w\in U_1^\Omega$ by \eqref{eq:newone}. The automorphisms $\exp(t w_0)$ of $U$ act trivially through corrected weight $K$ by \eqref{eq:twogradings}. They are the identity by \cref{cor:barealgo} with the original $H$ of \eqref{eq:barecut}. Now \cref{lem:injectzero} gives $w=0$. This proves the claim.

It follows that the equation $2a_1x=L(1)x$ on $V_1$ is common. Take the same solution on the two sides, which is allowed by the conjugacy proved in \cref{thm:conformal}. We know $a_0=-[T,a_1]$ and $\Omega=\omega+Ta$. By \eqref{eq:twogradings} this identifies all corrected spaces through weight $M$ and distinguishes the presence of $J$, since its lowest weight is at most $H_0$.

\emph{Changing the mode index.}
Suppose $x$ has original weight $j$ and nonzero charge $\lambda$. Starting at $x_j$, we can recover every $x_p$ with $p\ge j$ on the given truncation. Indeed
\begin{equation}\label{eq:indexshift}
              \lambda x_{p+1}=[a_1,x_p]-(a_1x)_p .
\end{equation}
This is the commutator formula and $a_0x=\lambda x$. Induct on $j$, then increase $p$ starting at $j$. The state $a_1x$ has the same charge since $[a_0,a_1]=0$, and has weight $j-1$, so its modes on the right are already known. For $j=1$ it vanishes since the vacuum has charge zero. All modes used lower the original weight.

For $x\in U_s^\Omega$ with $1\le s\le M$ we need $x_s$ on corrected weights through $M$, including those of $J$. If $j=s+\lambda\le s$, the given mode and \eqref{eq:indexshift} suffice. If $j>s$, decrease the index using $[T,x_p]=-p x_{p-1}$. The original weights needed are at most $2M+\lambda\le3M$ by \eqref{eq:twogradings}.

On $U$ this supplies the data of \cref{thm:barerecover} through $M$. We obtain an isomorphism of the corrected VOAs $U$ agreeing through $L^{\circ2}(K)$. It takes $a$ to $a$, so it respects the original conformal vectors as well.

\emph{The possible second summand.}
Use this isomorphism to identify the two copies of $U$. If $J$ occurs, we know the action of the corrected zero modes $x_{s-1}$ of the preceding states on $J$ through corrected weight $L(K)$, by one more commutator with $T$. It suffices to use $s\le L^{\circ2}(K)$. By \cref{prop:loopdensity} at cutoff $L(K)$ these zero modes span all endomorphisms at each fixed weight simultaneously across the simple labels. Indeed project the source and target of each block in \eqref{eq:uniformdensity} to that weight. This identifies the label of $J$ already on its lowest space. At every weight through $L(K)$ the given map is a scalar multiple of the corresponding restriction of a fixed module isomorphism. These scalars agree, since $T$ is common and $\ker(T|_J)=0$ by \eqref{eq:vactrans} and $J\not\simeq U$. Rescale the module isomorphism by this scalar.

It remains to compare one vacuum coefficient. Let $h$ be the lowest weight of $J$. By the contragredient pairing choose lowest vectors $x,y$ of opposite charges $\lambda,-\lambda$ with $x_{2h-1}y\ne0$ on the first side. Indeed the pairing is perfect there and $a_0$ is skew-adjoint. The original weights $i=h+\lambda$, $j=h-\lambda$ are positive integers. Thus $\lambda\ne0$ since $h$ is half-odd-integral. As $a_1x=a_1y=0$, iteration of \eqref{eq:indexshift} gives
\begin{equation}\label{eq:chargevac}
       x_{2h-1}y=x_{i+j-1}y
                 =\lambda^{1-j} a_1^{\,j-1}(x_i y).
\end{equation}
Every operation on the right is in the given table, since $i,j\le2h\le2H_0$. The restriction of the vertex operator to $J\times J$ is an element of the one-dimensional space $\mathcal I_{JJ}^0$. The nonzero coefficient in \eqref{eq:chargevac} therefore determines this entire restriction. The mixed products agree by the module structure and skew symmetry.

The resulting isomorphism agrees through corrected weight $L(K)$, hence through original weight $2K$ since \eqref{eq:twogradings} gives $s\le4K+5H_0\le L(K)$ there. Conversely, an automorphism fixing the latter truncation fixes $a$ and $\Omega$, and fixes $U$ through corrected weight $K$. It acts trivially on $U$ by \cref{cor:barealgo} and fixes the lowest space of $J$ if present. Simplicity gives uniqueness. The lower bound is the one in \cref{thm:barerecover}.
\end{proof}

\begin{corollary}\label[corollary]{cor:regshort}
Under the hypotheses of \cref{thm:regshort} the automorphism group acts faithfully through weight $K_*$. For rational $C$, given the indicated data over a number field and the promise that they occur in this class, one can compute the image of this group, a presentation of the VOA and the data of \cref{thm:arithmetic,thm:algcat}.
\end{corollary}

\begin{proof}
Take the image on the smaller truncation of the group preserving the stated data. For the presentation use the search in \cref{cor:barealgo}, now retaining all regular entries of CFT type with the specified bounds on effective central charge and rank.
\end{proof}

\subsection{Weakly integral fusion rules and small ranks}\label{sec:ranksmall}

Call the fusion rules weakly integral if the sum of the squares of the Frobenius--Perron dimensions is an integer. For the following statements it suffices to use the fusion ring. By \eqref{eq:reginduce} this is the ring of the local labels of $U$ with each orbit identified, with involution induced by the fusion dual in $U$. Indeed the coefficient of the unit in a product is one precisely for the corresponding dual orbits and zero otherwise.

\begin{proposition}\label[proposition]{prop:weakreg}
For a regular VOA $V$ of CFT type with weakly integral fusion rules, $\sigma=1$ in \eqref{eq:correction}. Hence $V$ is a conformal shift of a positive strongly rational VOA. If in addition every simple current has order at most two, then $V$ itself is strongly rational.

For a regular VOA $V$ of CFT type which is not self-contragredient, $r(V)\le4$ if and only if contragredience on the simple modules interchanges just one pair and fixes all other labels. In this case the fusion group is cyclic of order three or four, and $K$ generates it.
\end{proposition}

\begin{proof}
Let $f_i$ be the Frobenius--Perron dimension of $X_i$ in the notation of \cref{thm:regverlinde}. This gives the positive dimension character of the fusion rules of $V$ by \eqref{eq:reginduce}, since $J$ has Frobenius--Perron dimension one. All simple $U$-modules are the $B X_i$ and, if $J$ occurs, the $B K X_i$ for $B\in\mathcal J$. Indeed $K$ interchanges the two monodromy sectors. Thus the Frobenius--Perron dimension of $\operatorname{Rep}(U)$ is $d^2\sum_i f_i^2$, where $d=\ord\sigma$. Under weak integrality, \cref{prop:weakint} gives positivity of $U$. If $J$ occurred, we would have $\mu_{KX_l}=\mu_K\mu_{X_l}=-1$ as in \cref{thm:conformal} with $z=a$. But the column calculation in \cref{thm:regverlinde} gives $\xi_l(J)=1$, so $\dim_{\rm cat} J=-1$. This contradicts \cref{lem:positive}. Thus $d=1$. In this case $V'$ is the simple current $K^{-2}$, so the order condition implies self-contragredience.

Suppose from now on that $V$ is not self-contragredient. Write $D=V'$ and use \cref{cor:regcat}. Suppose first that only $V,D$ are interchanged. Since $S$ commutes with $S^2$, its rows for $V,D$ coincide outside those two columns. In the two exceptional columns the ratios of the $D$-row to the vacuum row are $z,z^{-1}$ with $z=S_{D0}/S_{00}\ne1$, since equality would give identical rows. By \cref{thm:regverlinde} these ratios and the remaining ones are the eigenvalues of the permutation of fusion by $D$. Hence its order $n$ is the order of $z$. Every cycle has length $n$, since $X\mapsto S_{X0}/S_{00}$ is a character of the fusion ring, nonzero on all simples. Counting eigenvalues different from one gives $r(V)(1-1/n)=2$. Thus $r(V)=3$ or $4$.

Conversely suppose $r(V)\le4$. We show that every label is invertible. If some are not, the group of invertibles has order two or three. The twist of $D$ is one. If $D$ fixes every noninvertible, its double braiding with each is trivial by balancing. It also centralizes itself, since $DX=X$ for one such $X$ and the double braiding scalars with $D$ multiply on fusion by the hexagon relations. This contradicts nondegeneracy. The only other possibility is a group of order two with $D$ interchanging two noninvertibles $X,DX$. Here $D$ again centralizes itself by balancing. Both noninvertibles must have nontrivial double braiding with $D$, since they give the same scalar. Thus $X\boxtimes X^\vee$ contains only invertibles. It contains the unit once and $D$ zero times by rigidity, also a contradiction.

By the first assertion, $V$ is a shift of a positive strongly rational VOA $U$ with the same fusion group. This group has an element $K=U^{(a)}$ of order greater than two, since $D=K^{-2}$. Thus it is cyclic of order three or four with generator $K$. In additive notation with $K=1$, contragredience is $i\mapsto-2-i$, giving exactly one pair.
\end{proof}

\begin{example}[Three simple modules]\label[example]{ex:three}
The cyclic group of order three occurs for a non-self-contragredient VOA of central charge six. We describe the lattice to check the uniqueness required by CFT type. Start with $A_3^8$ and identify its discriminant group with $(\Z/4\Z)^8$. Use the subgroup generated by the rows of $(I_4\mid B)$, where
\[
                  B=\begin{pmatrix}
                  2&1&1&1\\3&2&1&3\\3&3&2&1\\3&1&3&2
                  \end{pmatrix}.
\]
In one factor the minimum squared norms in order are $0,3/4,1,3/4$. Each row has minimum squared norm four and $I_4+BB^{\mathsf t}=0$ modulo four. The subgroup thus gives an even unimodular lattice $\Lambda$, since it has order $4^4$. Every nonzero word modulo two has weight at least four, as the binary matrix on the right has zeros on the diagonal and ones elsewhere. A word with an odd entry therefore gives squared norm at least three. A nonzero word with only even entries has at least four entries equal to two. Consequently the only roots are those of the original factors.

Take $A_2$ on the first three coordinates in the first $A_3=\{x\in\Z^4\mid\sum x_i=0\}$. Its orthogonal complement $L$ in $\Lambda$ has rank $22$ and determinant three, since $A_2$ is primitive by its square-free determinant. The root $e_1-e_4$ projects to
$\xi=(1/3,1/3,1/3,-1)$ on $L$, with squared norm $4/3$. This vector belongs to $L^*$ and generates its discriminant group modulo $L$. It is uniquely shortest in its class. Otherwise adding back the $A_2$ component would give another root with the same nonzero projection on $A_2$, impossible from the root list. As in \cref{prop:shiftfamily}, $V_L$ with conformal vector $\omega_L+T\xi$ is regular of CFT type, has three simple modules and is not self-contragredient. Its central charge is $22-12\cdot4/3=6$.
\end{example}

\begin{example}[A half-integral auxiliary grading]\label[example]{ex:half}
The case $\sigma\ne1$ occurs in the Bershadsky--Polyakov example of Creutzig, Kanade and McRae \cite[Section 4.4.3, (4.32)--(4.34)]{CKM}. With $(\beta,\beta)=6$ and $L=\Z\beta$, their simple extension with unsigned locality is
\[
 U=V_L\otimes\operatorname{Vir}(3,5),\qquad
 J=V_{\beta/2+L}\otimes W_{1,4},\qquad V=U\oplus J ,
\]
where $W_{1,4}$ has lowest weight $3/4$. Denote the tensor product Virasoro vector by $\Omega$. Put $a=\beta/6$ in the Heisenberg space and use $\omega=\Omega-Ta$. On momentum $t\beta$ the new weight before the Virasoro and oscillator contributions is $3t^2+t$. On $U$ this is nonnegative integral with equality only for $t=0$. For $t\in\tfrac12+\Z$ the sum $3t^2+t+3/4$ is integral and at least one. Thus $\omega$ gives CFT type. The fixed points of the sign on $J$ are regular with this conformal vector by \cite[Proposition 2.14(2)]{SY}, so $V$ is regular by \cite[Lemma 2.15(2)]{SY}. The operator $\Omega_2$ kills the new weight-one space as in the proof of \cref{thm:conformal}. Hence $a$ solves the weight-one equation and $\sigma$ is the indicated sign. Here $r(U)=24$, $r(V)=6$, and \cref{thm:conformal} precludes any self-contragredient conformal vector of CFT type on this vertex algebra.
\end{example}

\subsection{The sharp gap between the two central charges}\label{sec:reggap}

We determine how close $c$ can be to $c_{\rm eff}$ when self-contragredience fails. The integral grading in \eqref{eq:correction} leads directly to a simple current estimate. For the half-integral grading we need to account for the contribution of the minimum weight of $U$ as well.

\begin{proposition}\label[proposition]{prop:reggap}
Let $V$ be a regular VOA of CFT type, $r=r(V)$ and $a_1a=\kappa\vac$ in \eqref{eq:correction}. Then $\kappa\ge0$ and its denominator divides $2r$ and is at most $r$. If $V$ is not self-contragredient, then
\begin{equation}\label{eq:reggap}
     c_{\rm eff}(V)-c(V)\ \ge\ \frac{12p}{r},
         \qquad p=\begin{cases}1&r\text{ even},\\2&r\text{ odd}.\end{cases}
\end{equation}
Equality holds precisely when $\sigma=1$ and $\kappa=p/r$. In this case $U$ is positive with cyclic fusion group of order $r$ generated by $K=U^{(a)}$. Equality occurs for every $r\ge3$.
\end{proposition}

\begin{proof}
The lowest weight of $K$ is $\kappa/2$. By \cite[Theorem 3 and Corollary 5.4]{DSW}, it is nonnegative, and zero only for $K=U$, which requires $a=0$ by the action of zero modes on the lowest space. Thus $\kappa>0$ in the non-self-contragredient case. Write $l$ for the denominator of $\kappa$ and $n$ for the order of $K$. Every $K$-orbit of simple $U$-modules has length divisible by $l$, since a shift by $a$ adds $\kappa$ to the $a_0$-spectrum, which is in a single coset modulo $\Z$. This is also the orbit estimate of \cite[Corollary 5.4]{DSW}. We have
\begin{equation}\label{eq:gapidentity}
       c_{\rm eff}(V)-c(V)=12\kappa-24h_{\min}(U).
\end{equation}

\emph{The integral case.}
If $\sigma=1$ then $l\mid r$. For odd $r$ the only possible positive $\kappa<2/r$ is $1/r$. This would give $n=r$ since $l\mid n\le r$, contradicting $n h_K\in\Z$ for odd $n$ by the same corollary. Thus $\kappa\ge p/r$. For $\kappa=p/r$ we have $l=n=r$, so the fusion group is cyclic and $U$ is positive by \cite[Theorem 3]{DSW}. This proves the characterization in this case.

\emph{The half-integral case.}
Suppose $\sigma\ne1$. For invertible $B$ write $M_{B,X}$ for the double braiding scalar with a simple $X$, and $d_B$ for the categorical dimension. As in \cref{thm:regverlinde,prop:weakreg},
\[
             M_{J,K}=-1,\qquad M_{J,J}=1,\qquad d_J=-1 .
\]
In particular $n$ is even, and $\operatorname{Rep}(U)$ is not weakly integral by \cref{prop:weakint}. The current $J$ pairs the $K$-orbits without fixed orbits. Indeed $JX=K^iX$ forces $i$ even by taking double braiding with $J$, and then $d_J=d_K^i=1$ by cancellation of the nonzero dimension of $X$. Hence $2l\mid4r$ and the group $G=\langle K,J\rangle$ has order $2n<4r$, as $U$ is not pointed. This proves $l\mid2r$ and $l\le r$.

It suffices to prove strict inequality in \eqref{eq:reggap} when $0<\kappa\le p/r$. For even $r$ this forces $l=r$. For odd $r$ we have $l\ge r/2$, with $l=r$ impossible since $n$ is an even multiple of the odd number $r$ in that case. Hence for odd $r$ the integer $2r/l$ lies in $(2,4]$ and cannot be four. In both cases $(p/r)l<2$, so the numerator of $\kappa$ is one. We obtain
\[
             m=2r/l=\begin{cases}2&r\text{ even},\\3&r\text{ odd}.\end{cases}
\]
We claim $n=l$ and $l=2s$ with $s$ odd. Since $l\mid n$ and $n<2r=ml$, the only possibility with $n\ne l$ is $m=3$ and $n=2l$. In this case $l=2(r/3)$ is even. There are $2l$ labels outside $G$, so they form one $G$-orbit, since each such orbit has size divisible by $2l$. Moreover the nonidentity element $Y=K^l$ centralizes $G$ since $l$ is even and $M_{K,K}=\theta_K^2=e^{2\pi i/l}$ by balancing and duality. If $n=l$ and $4\mid l$, then $m=2$ and again there are $2l$ labels outside $G$, forming one orbit. Now the nonidentity element $Y=JK^{l/2}$ centralizes $G$ since $M_{Y,J}=(-1)^{l/2}=1$ and $M_{Y,K}=-e^{\pi i}=1$.

In either case all labels outside $G$ are noninvertible, as otherwise all labels would be invertible. Since $Y$ centralizes $G$, the double braiding scalar $M_{Y,X}$ is constant on the remaining orbit. It cannot be one, since then $Y$ would centralize the entire category, contrary to nondegeneracy. For a member $X$ of the orbit, $X\boxtimes X^\vee$ centralizes $Y$ and so contains only invertibles. By rigidity it consists of the elements of the stabilizer of $X$, each once. Thus the squared Frobenius--Perron dimension of every such $X$ is an integer, a contradiction. This proves the claim.

The pointed subcategory $\mathcal G$ on $G$ is now nondegenerate. Indeed $K^jJ^b$ centralizes $G$ only if $j$ is even and $e^{2\pi i j/l}=(-1)^b$, forcing the unit since $s$ is odd. By \cite[Theorem 3.13]{DGNO},
\[
               \operatorname{Rep}(U)\simeq\mathcal G\boxtimes\mathcal D
\]
with $\mathcal D$ modular of rank $m$ and not weakly integral. The twists multiply since the factors centralize each other. The label of the positive column of ratios in \cref{lem:minprimary} is the product of the corresponding labels in the two factors. In $\mathcal G$ this label $g=K^jJ^b$ satisfies $M_{J,g}=-1$ and $M_{K,g}=\pm1$, since the positive character is one on each invertible. Thus $j$ is odd and $j=s\bmod l$. As $\theta_J=-1$,
\[
                \theta_g=\theta_{K^s}=e^{\pi i s/2}=\pm i .
\]

Since $\mathcal D$ is modular of rank two or three and is not weakly integral, its fusion rules are Fibonacci or \eqref{eq:seventhfusion}, respectively, by the fusion lists in \cref{sec:ranktwo,sec:threebounds}. Its simple twists have orders dividing five or seven, respectively. In rank two this is the balancing calculation in \cref{sec:ranktwo}. In rank three apply the two determinant identities in the proof of \cref{lem:threeorders} to the labels of $\mathcal D$ inside $\operatorname{Rep}(U)$.

The twist of the positive column of $U$ is therefore nontrivial of order at most $28$. By \cref{lem:minprimary} this gives $h_{\min}(U)\le-1/28$. For even $r$ this proves strict inequality in \eqref{eq:reggap}. For odd $r$, $3\mid r$ and $r\ge9$ by \cref{prop:weakreg}, so $12/l+24/28=18/r+24/28>24/r$ as required.

\emph{Examples attaining the bound.}
For even $r\ge4$ take the lattice $\Z\alpha$ with $\alpha^2=r$ as in \cite[Corollary 5.4]{DSW}. For odd $r\ge3$ start with $\alpha^2=2r$ and an even positive-definite lattice $C$ of determinant two. If $r\equiv1\bmod4$, take $C=E_7$, whose nontrivial dual coset has minimum squared norm $3/2$. This follows also by projecting roots of $E_8$ onto the complement of a root. If $r\equiv3\bmod4$, extend $A_{17}$ by classes $0,6,12$ in its discriminant group of order $18$. This extension $C$ is even and the remaining dual coset has minimum squared norm $5/2$, since it consists of classes $3,9,15$ and the minima are $j(18-j)/18$.

In the odd case adjoin $\alpha/2+\nu$ to $\Z\alpha\perp C$, with $\nu$ in the nontrivial dual coset of $C$. The resulting lattice $L$ is even of determinant $r$. In both cases, with $L=\Z\alpha$ for even $r$, the vector $\xi=\alpha/r$ belongs to $L^*$ and is uniquely shortest in its class. For odd $r$ and $t\alpha+x\in L$ this follows from
\[
       (t\alpha+x)^2/2-(\xi,t\alpha+x)=rt^2-2t+x^2/2 .
\]
For nonzero integral $t$ this is at least $r-2$, and for strictly half-integral $t$ it is at least $r/4-1+3/4>0$. For $t=0$ use positive definiteness of $C$. For even $r$ the difference is $rt^2/2-t>0$ for all nonzero integers $t$. Shift the lattice conformal vector by $-T\xi$. The new momentum weight of $x\in L$ is $x^2/2+(\xi,x)$, positive for $x\ne0$ by the minimum in $\xi+L$. Regularity and rank $r$ follow from \cite[Theorems 3.1 and 4.1]{DMShift}. Completing the square over $L^*$ gives minimum $-\xi^2/2$ at $-\xi$. Thus $c_{\rm eff}-c=12\xi^2=12p/r$ and $L(1)\xi=2\xi^2\vac\ne0$.
\end{proof}

\begin{theorem}\label{thm:gapequality}
For each $r\ge3$, the regular VOAs of CFT type of rank $r$ which are not self-contragredient and attain \eqref{eq:reggap} are obtained as follows. Put $L=\Z\alpha$ and write $\Omega$ for the tensor product conformal vector in the construction.
\begin{enumerate}
\item If $r$ is even, take $\alpha^2=r$ and $U=V_L\otimes C$ for any strongly rational holomorphic VOA $C$.
\item If $r$ is odd, take $\alpha^2=2r$ and a strongly rational VOA $C$ with fusion group of order two. Its nontrivial module $N$ must satisfy
\[
                         r/4+h_N\in\Z_{\ge2}.
\]
Take the unique simple extension
\[
          U=(V_L\otimes C)\oplus(V_{L+\alpha/2}\otimes N).
\]
\end{enumerate}
In both cases use $\omega=\Omega-T(\alpha/r)$ on $U$. For fixed $r$ two outputs are isomorphic if and only if the corresponding VOAs $C$ are isomorphic.
\end{theorem}

\begin{proof}
In the equality case of \cref{prop:reggap} put $\alpha=ra$, so $\alpha^2=pr$, where the form is $x_1y$ in vacuum coordinates. The zero mode $\alpha_0$ has spectrum in $r\Z$ on $U$. Moreover $U^{(\alpha)}\simeq U$, since the shifts compose and $K$ has order $r$. Apply Mason's lattice construction \cite[Theorem 1 and (38)--(41)]{MasLat} to the line $\C\alpha$ in a Cartan subalgebra of $U_1^\Omega$. The maximal lattice subalgebra with Heisenberg conformal vector $\alpha_{-1}^2\vac/(2pr)$ contains $V_L$. Indeed the shifts fixing the vacuum module belong to its lattice by the cited formulas. Every lattice vector $t\alpha$ in this line has $pt\in\Z$ by the spectrum of $\alpha_0$. For $p=2$ the half-vector cannot belong to an even lattice since $r$ is odd. Thus $V_L$ itself is the unique maximal subalgebra with that conformal vector.

Write $C=\operatorname{Com}_U(V_L)$ with conformal vector $\Omega-\omega_L$. Decompose $U$ as a $V_L$-module. The charges again give $pt\in\Z$ for each momentum $t\alpha$, so only the vacuum label and, for $p=2$, the label $\alpha/2$ can occur. The vacuum isotypic component is $V_L\otimes C$, by evaluating module maps on the vacuum. It is the fixed-point algebra of $\exp(\pi i a_0)$ when $p=2$, and all of $U$ when $p=1$. Thus it is strongly rational by \cite[Corollary 5.25]{CM} and \cite[Theorem 4.5]{ABD}. This descends to $C$ by the tensor factor argument in the proof of \cref{thm:smallcoset} and restriction of the invariant form. In the even case the rank formula for the tensor product forces $C$ to be holomorphic.

In the odd case the second label must occur since otherwise the rank is at least $2r$. Its summand is simple over $V_L\otimes C$ by \cite[Theorem 4.4]{DMG}. The index formula \eqref{eq:groupindex} applied to the involution gives
\[
                  2r\,\operatorname{FPdim}(\operatorname{Rep}(C))=4r .
\]
Thus $C$ has fusion group of order two. By integrality of weights the second summand is $V_{L+\alpha/2}\otimes N$ with $N$ nontrivial. The lowest original weight on this summand is $r/4+h_N-1$ by taking momentum $-\alpha/2$. This proves the stated condition.

Conversely in the odd case the second summand is an order-two simple current of twist and categorical dimension one, the latter by \cref{prop:weakint,lem:positive}. By \cite[Corollary 2.8 and Theorem 3.9]{CKL} there is a simple VOA extension. It is unique up to rescaling the second summand since the only undetermined product is in a one-dimensional intertwining space. The extension is regular by \cref{prop:interregular}, and self-contragredient since the weight-one space belongs to the tensor product. Its category has Frobenius--Perron dimension $r$ by \eqref{eq:groupindex}. The same conclusions in the even case follow from the tensor product.

In each case the shift gives CFT type. The contributions from momentum $t\alpha$ including the shift are $pr t^2/2+pt$, strictly positive for nonzero integral $t$. For half-integral nonintegral $t$ use the displayed condition on $h_N$. The shifted VOA is regular by \cite[Proposition 2.14(2)]{SY}, and $a=\alpha/r$ is a nonzero solution of the weight-one equation. The simple current $U^{(a)}$ has order at least $r$ by the denominator of $\kappa=p/r$. The Frobenius--Perron dimension just computed forces exactly $r$ labels, all invertible. This proves equality. Finally an isomorphism of the shifted VOAs can be adjusted to preserve $a$ and $\Omega$ by \cref{thm:conformal}. It then preserves the maximal lattice subalgebra and its commutant. The converse follows from the construction and uniqueness of the extension.
\end{proof}

\subsection{Possible central charges in ranks three and four}\label{sec:lowcharges}

\begin{theorem}\label{thm:onepair}
Let $V$ be a regular VOA of CFT type which is not self-contragredient. Suppose $r(V)\le4$. The possibilities for $c=c(V)$ are exactly
\[
 \begin{array}{c|l}
 r(V)&\text{central charges}\\ \hline
 3 & 6,10,14,18,\ldots\\
 4 & -2,\ 6,10,14,18,\ldots .
 \end{array}
\]
At $c=-2$ there is just one such VOA, the shift of the rank-one lattice VOA with generator $\alpha$ of squared length four by $-T(\alpha/4)$.

More precisely, put $b=r(V)(c_{\rm eff}(V)-c)/12$. In rank three $b$ is positive even, $3\nmid b$, and $c\equiv2$ or $6\bmod8$ according as $b\equiv 2$ or $4\bmod6$. In rank four all the pairs $(c,b)$ occur subject only to the displayed list and
\begin{equation}\label{eq:fourcharges}
            b>0\ \text{odd},\qquad c\equiv-2b\bmod 8,\qquad
            b=1\quad\text{if }c=-2 .
\end{equation}
\end{theorem}

\begin{proof}
\emph{The charges.}
Write $r=r(V)$, $N=c_{\rm eff}(V)=c(U)$ and $a_1a=\kappa\vac$. Then $\kappa=b/r>0$ by \eqref{eq:gapidentity} and the simple current bound in \cref{prop:reggap}. The twists are $e^{\pi i j^2\kappa}$ on $K^j$ since $h_K=\kappa/2$. Nondegeneracy gives $\gcd(b,r)=1$ and $rb$ is even. The modular relations give
\[
        e^{2\pi i N/8}=r^{-1/2}\sum_{j=0}^{r-1}e^{\pi i j^2 b/r}.
\]
Indeed take the vacuum entry of $S_U T_U S_U=T_U^{-1}S_U T_U^{-1}$, using the positive vacuum row $1/\sqrt r$. For $r=3$ the right-hand side is $i$ or $-i$ for $b\equiv2$ or $4\bmod6$. For $r=4$ it is $e^{2\pi i b/8}$. As $c=N-12b/r$, these give the claimed congruences. In particular $c\equiv2\bmod4$.

For a state $v\in U$ of odd bracket weight $k$, the column of traces is supported on $K,K^{-1}$ with opposite entries. Hence
\[
                        \eta^c Z^U_K(v,\tau)
\]
is a scalar modular form for $\SL$ of weight $k+c/2$, holomorphic also at infinity. Indeed the odd line is stable under $S_U,T_U$, and the multiplier after multiplication by $\eta^c$ is trivial on translation, hence trivial on the full modular group. The initial exponent is zero or larger by $h_K-N/24=-c/24$. The lowest space of $K$ is one dimensional with $a_0$ acting by $\kappa$. Taking $v=a$ gives constant term $\kappa\ne0$, so $1+c/2$ is nonnegative and cannot be two.

At $c=-2$, take $v=a[-1]^3\vac$ in the bracket VOA for $\Omega$. Its trace now gives a modular form of weight two, hence zero. On the Heisenberg states generated by $a$,
\[
 a[-1]^3\vac=a_{-1}^3\vac-\tfrac{\kappa}{4}a .
\]
In fact $a[-1]$ starts with $a_{-1}+\tfrac12 a_0-\tfrac1{12}a_1$, and the higher modes kill products of $a_{-1}$ on the vacuum. The zero mode of the normally ordered cube acts on the lowest space by $a_0^3$. The constant term is thus $\kappa^2(\kappa-1/4)$. It follows that $r=4$, $b=1$, $N=1$. By \cref{thm:gapequality} the complementary holomorphic factor has charge zero, hence is trivial.

\emph{Realization.}
In rank three \cref{ex:three} gives six. For ten use the odd case $r=3$ of \cref{prop:reggap}, with the rank-$17$ extension of $A_{17}$ there. This gives $N=18$ and $\kappa=2/3$. Tensoring either example with copies of $V_{E_8}$ adds arbitrary multiples of eight. In rank four all pairs in \eqref{eq:fourcharges} are realized in \cref{prop:shiftfamily}.
\end{proof}

\subsection{Characters of simple currents and their Galois translates}\label{sec:regspectrum}

The use of tensor powers in \cref{prop:thermal} has another consequence. For simple currents of strongly rational VOAs the trace estimate is the same as for the vacuum. For regular VOAs we will need to account for the shift of the conformal vector. This will also give bounds for certain modules which need not be invertible.

\begin{proposition}\label[proposition]{prop:regthermal}
Let $M$ be a simple current, possibly the vacuum module, of a regular VOA $V$ of CFT type. Use $U,\Omega,a$ as in \eqref{eq:correction}, with $a_1a=\kappa\vac$. For $t>0$ one has
\begin{align}
 \tr_M e^{-tL(0)}
      &\le \exp\!\left(\frac{\pi^2 c_{\rm eff}(V)}{6t}
                              +\frac{\kappa t}{2}\right),\label{eq:regtemp}\\
 \chi_M(it/(2\pi))
      &\le \exp\!\left(\frac{c_{\rm eff}(V)}{24}
                                     (t+4\pi^2/t)\right).\label{eq:regchibound}
\end{align}
For strongly rational $V$ one can take $\kappa=0$.
\end{proposition}

\begin{proof}
We use tensor powers of regular VOAs of CFT type. These are again regular. Indeed they are $C_2$-cofinite by the \hyperlink{proof-c2tensor}{tensor product identity} for $C_2$, their categories of grading-restricted generalized modules are the Deligne products by \cite[Theorem 5.1]{McTensor}, and \cite[Proposition 4.16]{McOrb} gives rationality. In particular effective central charges add.

For strongly rational $V$ take $a=0$. Apply \cref{prop:localcoeff} to the pointed subcategory generated by $M$. Here $B=0$ since $m_{ii}=1$ and $a_{ii}=0$ for every label in this subcategory. This proves \eqref{eq:regtemp} in this case.

In general $\chi_M$ is a sum of $d=\ord\sigma\le2$ simple current characters of $U$. Indeed the $X_i$ inducing simple currents are invertible by the dimension calculation in \cref{prop:weakreg}, and \eqref{eq:regtrace} applies. By the first case, \cref{prop:regreduction} and $c(U)=c(V)+12\kappa$, we get \eqref{eq:regtemp} with an extra factor of two. Apply this to $M^{\otimes j}$ over $V^{\otimes j}$ for arbitrary $j$. The sum of the $j$ copies of $a$ solves the weight-one equation with norm $j\kappa$, and the extra factor is still at most two. Taking $j$th roots and letting $j\to\infty$ removes it. Finally multiply by $e^{tc(V)/24}$ and use $c(U)\le c_{\rm eff}(V)$.
\end{proof}

For an automorphism $\gamma$ of the cyclotomic field of \cref{thm:regverlinde}, use the row convention $(G_\gamma)_{i,\widehat\gamma(i)}=\pm1$.

\begin{corollary}\label[corollary]{cor:regspectrum}
Fix $C\in\Q_{\ge0}$ and $b\in\Z_{>0}$. For regular VOAs $V$ of CFT type with $c_{\rm eff}(V)\le C$ and at most $b$ distinct lowest weights of simple modules modulo $\Z$, the level and weight bounds of \cref{lem:twistlevel} hold. The characters of all simple currents and of their Galois translates $\widehat\gamma(J)$ form a finite set. One can compute a common determining truncation and finite lists containing all such truncations and all possible values of any specified Fourier coefficient after any specified modular transformation.
\end{corollary}

\begin{proof}
Apply the proof of \cref{lem:twistlevel} using \cref{thm:regverlinde}. All translates of any character have order at least $-C/24$. For a simple current, \eqref{eq:regchibound} bounds the coefficient of $q^\alpha$ by $\exp(2\pi(\alpha+C/12))$, by evaluation at $\tau=i$ and nonnegativity. This gives a computable integral majorant on every bounded interval. The proof of \cref{thm:spectrum} and \cref{lem:cuspcompute} now apply. The same finite calculation gives all Galois translates. Indeed $G_\gamma$ is the matrix of a modular transformation by the proof of \cref{thm:regverlinde}, and we need only consider representatives modulo $\Gamma(L(b))$ and both signs.
\end{proof}

We can also bound the character of a single simple module using its Frobenius--Perron dimension. This will be useful when we have no information about the other labels.

\begin{corollary}\label[corollary]{cor:locdims}
In \cref{cor:regspectrum} take also a rational bound $L\ge1$. The assertions on characters and transformed coefficients hold for all simple modules of Frobenius--Perron dimension at most $L$, and for all their Galois translates. There are computable constants $0<l\le H$ depending only on $C,b,L$ such that
\begin{equation}\label{eq:locdims}
       l\le u_X/f_X,\qquad |\gamma(u_X/f_X)|\le H
                    \qquad(f_X\le L)
\end{equation}
for all embeddings $\gamma$, where $u_X$ is the leading coefficient of the character after inversion.
\end{corollary}

\begin{proof}
We first bound the dimension of the subcategory $\mathcal D$ generated by a simple $X$ with $f_X\le L$. All eigenvalues of $N_X$ belong to a computable finite set. They are algebraic integers in the common cyclotomic field of \cref{cor:regspectrum}, with all conjugates bounded in modulus by $L$. It suffices to bound the elementary symmetric functions of the conjugates. The same holds with $1+2L$ for fusion by $\mathbf1\oplus X\oplus X^\vee$. If that matrix has at most $e$ distinct eigenvalues then every simple of $\mathcal D$ occurs in the first $e$ powers, starting at the unit, by diagonalizability. Hence each occurs in power $e-1$ and $\operatorname{FPdim}\mathcal D\le(1+2L)^{2(e-1)}$.

Enlarge $L$ in the rest of the proof to bound the dimensions of all simples in $\mathcal D$. Use the strongly rational $U$ in \eqref{eq:correction}. The simples $B X_i$ in the notation of \eqref{eq:reginduce}, for $M^i\in\mathcal D$ and $B\in\mathcal J$, are closed under products and duals by that formula and rigidity. Their dimensions are $f_i$ by the proof of \cref{prop:weakreg}. Adjoin all powers of the simple current $K$. Every simple in the resulting subcategory is a translate of one of these labels by a power of $K$, so the bound $L$ still holds.

Let $h$ be the minimum weight in this enlarged subcategory. By \eqref{eq:fpchannels} and \cref{prop:localcoeff} one may take $B=(L^2-1)/2-2h$ there, giving $h\ge-B/3$ and hence $h\ge-(L^2-1)/2$. Use $B=3(L^2-1)/2$ in \eqref{eq:localtemp}. Multiplying by $e^{tc(U)/24}$, using $c(U)\le c_{\rm eff}(U)=c_{\rm eff}(V)$ and summing at most two terms in \eqref{eq:regtrace} gives
\[
      \chi_{M^i}(it/(2\pi))
            \le 2L\exp\!\left(\frac{C}{24}(t+4\pi^2/t)
                                  +\frac{L^2-1}{2}t\right).
\]
Evaluation at $t=2\pi$ now gives the same finite calculation as for \cref{cor:regspectrum}.

In particular the positive real $u_X$ belong to a computable finite list. The exponent $-c_{\rm eff}/24$ lies in a bounded interval with bounded denominator, so one may retain all positive coefficients in those positions. The $f_X$ already lie in the first finite set. This proves \eqref{eq:locdims}.
\end{proof}

\subsection{Reading the level from low weights}\label{sec:lowlevel}

We can restrict the count of residues in \cref{lem:twistlevel} to a short interval above the minimum. We will use this when the rank itself is unknown. For a regular VOA of CFT type write $A=c_{\rm eff}/24$, $N=\ord T$ and
\begin{equation}\label{eq:lowwindow}
       \Lambda_x=\big\{e^{2\pi i(h_i-c/24)}\ \big|\
                             h_i-h_{\min}\le x\big\},\qquad
       N_x=\operatorname{lcm}_{\lambda\in\Lambda_x}\ord\lambda .
\end{equation}
Thus $\Lambda_x$ records the exponents of the character column $\chi$ through $x-A$, modulo $\Z$. The common shift by $-c/24$ does not affect their number. The endpoint in \eqref{eq:lowwindow} is included. The counts $b(x)$ below use a strict upper bound instead.

\begin{theorem}\label{thm:lowlevel}
For every regular VOA of CFT type, the level of its one-point representation satisfies
\begin{equation}\label{eq:lowdivisibility}
                 N=N_{c_{\rm eff}/6},\qquad
                 N_{c_{\rm eff}/8}\mid N\mid 3N_{c_{\rm eff}/8}.
\end{equation}
Suppose $A>0$. Put $H=5+13A$ and count the distinct lowest weights modulo $\Z$ in $[h_{\min},h_{\min}+x)$, writing $b(x)$ for their number. The pairs $(x,K)$ we use are
\begin{equation}\label{eq:levelpairs}
       (x,K)=\big(2(1+\delta)A,(1+\delta)/\delta\big)\quad(\delta>0),
             \qquad (2A,H),\qquad \big((2-1/H)A,2H\big).
\end{equation}
Write $Y=Kb(x)$, let $s(n)$ be the number of squares in $(\Z/n\Z)^\times$ and put
\begin{equation}\label{eq:levelpower}
    \mathcal N(Y)=\{n\ge1\mid s(n)< Y^4 \nu(n)\},\qquad
    \nu(n)=\prod_{p^a\parallel n}\big(1+a(1-1/p)\big).
\end{equation}
Every prime power exactly dividing $N$ belongs to $\mathcal N(Y)$. For each Fourier exponent of a character its denominator divides some $n$ in this set. The integer $n$ may depend on the exponent. In \cref{lem:twistlevel} the bound on the dimension of the translates of a single character can also be taken to be $\sum_{n\in\mathcal N(Y)}n^2$.
\end{theorem}

Thus for fixed rational $\delta>0$ the number of residues strictly below $h_{\min}+(1+\delta)c_{\rm eff}/12$ alone bounds $N$ effectively. With an upper bound also on $c_{\rm eff}$ one can omit $\delta$ and even shorten the interval as in the last pair. These tests apply in particular to \cref{thm:spectrum,cor:regspectrum,thm:onemin,prop:tied,thm:wgt,thm:fiblist}.

The exponent denominators and the determining cutoffs grow at most polynomially in $Y$ for bounded $A$. Indeed
\begin{equation}\label{eq:smallorder}
           \max\mathcal N(Y)=O_\epsilon(Y^{4+\epsilon})
                           \qquad (\epsilon>0)
\end{equation}
with effective constants. For every $\eta>0$ the multiplicative function $n\nu(n)/s(n)$ is $O_\eta(n^\eta)$. Its value on $p^a$ is at most $8(1+a)$, which is at most $p^{a\eta}$ for $p^\eta\ge16$. At the remaining primes take the maximum of $8(1+a)p^{-a\eta}$ for $a\ge1$, a finite calculation for rational $\eta$. This gives \eqref{eq:smallorder} by taking $\eta$ sufficiently small. In particular the total number of residues is at most $\sum_{n\in\mathcal N(Y)}n$.

We first show that a nonzero part of a character vector must have substantial low terms both before and after inversion. Then we bound the norm of inversion between translation eigenspaces at each modulus. The exact assertion \eqref{eq:lowdivisibility} will use orders of scalar functions instead of norms.

\subsubsection{A mean square estimate on the fundamental domain}

\begin{lemma}\label[lemma]{lem:lowangle}
Let $F$ be a nonzero holomorphic column on $\HH$ transforming in weight zero under a finite-dimensional unitary representation $\rho$ of $\SL$. Put $S=\rho(\sh)$ and $T=\rho(\tht)$, with $T$ of finite order. Suppose all exponents are at least $-A$, where $A>0$. Let $P$ be an orthogonal projection commuting with $T$ whose range contains the coefficients of $F$ at exponents strictly below $B>0$. Write $\beta=\|PSP\|$. Then
\begin{equation}\label{eq:meanwindow}
             \beta>\frac{B-A}{B+A}\quad (B>A),\qquad
             \beta>\frac1H\quad (B=A),\qquad
             \beta>\frac1{2H}\quad \big(B=(1-1/H)A\big),
\end{equation}
where $H=5+13A$.
\end{lemma}

\begin{proof}
Identify the vertical sides of the standard fundamental domain by $q=e^{2\pi i\tau}$. Filling in the cusp gives the Jordan domain with boundary
\[
             q=\exp\big(2\pi i x-2\pi\sqrt{1-x^2}\big),
                          \qquad -1/2\le x\le 1/2 .
\]
On this boundary $\sh$ acts by complex conjugation. Let $q=\phi(z)$ be the Riemann map from the disk, normalized by $\phi(0)=0$ and $\phi'(0)>0$. It commutes with conjugation and extends homeomorphically to the boundary by the Carath\'eodory theorem.

\emph{The first moment of the exponents.}
In the disk coordinate write $F=\sum_\alpha v_\alpha z^\alpha$ on a finite root cover. Substitution adds only nonnegative integers to the powers, so $(1-P)v_\alpha=0$ for $\alpha<B$. Coefficients at different powers modulo $\Z$ are orthogonal, since they belong to different eigenspaces of $T$.

The one-form $(2\pi i)^{-1}F^*dF$ is invariant by unitarity. Integrate its exterior derivative over the part of the fundamental domain outside $|z|<r$, with $0<r<1$. In a local coordinate $\tau=x+iy$ this derivative is $\|F'(\tau)\|^2\,dx\,dy/\pi$. The vertical sides cancel by translation and the two halves of the lower arc cancel by inversion, with opposite orientations. Thus Stokes' theorem gives, with the circle traversed counterclockwise,
\[
   \sum_\alpha \alpha\|v_\alpha\|^2 r^{2\alpha}
                =\frac1{2\pi i}\int_{|z|=r}F^*dF\le0 .
\]
Only the inner circle was parametrized by the Riemann map, so no derivative at a corner is needed.

Write $u(t)=F(e^{it})$, $-\pi<t<\pi$, in the branch from the standard domain. Normalize its mean square norm to one. By continuity up to the boundary on the closed sector, Parseval's identity and the last inequality as $r\uparrow1$ give
\[
        \sum_\alpha\|v_\alpha\|^2=1,\qquad
        \sum_\alpha\alpha\|v_\alpha\|^2\le0 .
\]
Here the negative powers are finite and the positive terms increase monotonically. Put $v=Pu$, $x=u-v$ and $a=\|v\|^2$ in the mean square norm. The powers in $v$ start at $-A$ or higher, those in $x$ at $B$ or higher. Separating the two contributions gives
\begin{equation}\label{eq:excess}
    \sum_{\alpha\ge B}(\alpha-B)\|(1-P)v_\alpha\|^2
                         \le (A+B)a-B .
\end{equation}

\emph{The two projections.}
Now $Su(t)=u(-t)$. Thus for $Q=S^{-1}PS$ and $w=Qu$ we have $\|w\|^2=a$. We have $\|PQ\|=\beta$, so $|\langle v,w\rangle|\le\beta a$. Thus
\[
    4a^2=|\langle u,v+w\rangle|^2
                \le\|v+w\|^2\le2(1+\beta)a .
\]
Since $a\ge B/(A+B)$ by \eqref{eq:excess}, we get $2B/(A+B)\le2a\le1+\beta$. For $B>A$ equality throughout would force $u(t)=v_{-A}e^{-iAt}+v_B e^{iBt}$ since equality in the moment estimate requires $Pu$ to be supported at $-A$ and $(1-P)u$ at $B$. Such a nonzero sum cannot satisfy the reflection identity, by linear independence of the exponentials.

\emph{The endpoint.}
At $B=A$ the preceding argument gives only $\beta\ge0$. To use translation as well, set $\zeta=e^{2\pi i B}$. The error in replacing $w$ by $x$ and the error in treating $x$ as a $\zeta$-eigenvector of $T$ satisfy a single bound,
\[
          B\|w-x\|^2+\frac{\|(T-\zeta)x\|^2}{4\pi}
                           \le(A-B+2B\beta)a .
\]
Indeed $\|w-x\|^2=\|v+w\|^2-4a+1\le1-2(1-\beta)a$. The second term is at most $(A+B)a-B$ by \eqref{eq:excess} and $|e^{2\pi i y}-1|^2\le4\pi y$ for $y\ge0$. The constant terms cancel.

On the other hand $\|QTQ\|=\|PSTS^{-1}P\|=\beta$ since $STS^{-1}=T^{-1}S^{-1}T^{-1}$ and $P$ commutes with $T$. Thus $|\langle Tw,w\rangle|\le\beta a$. The triangle inequality and weighted Cauchy--Schwarz give
\begin{align*}
       \sqrt{2(1-\beta)a}
       &\le\|(T-\zeta)w\|
          \le 2\|w-x\|+\|(T-\zeta)x\|\\
       &\le 2\sqrt{(1/B+\pi)(A-B+2B\beta)a}.
\end{align*}
Squaring and cancelling $a>0$ gives
\[
       (5+4\pi B)\beta\ge1-2(1+\pi B)(A/B-1).
\]
At $B=A$ the right-hand side is one. At $B=(1-1/H)A$ it exceeds $1/2$ since $4(1+\pi B)<H-1$. In both cases $5+4\pi B<H$.
\end{proof}

\subsubsection{Two unipotent subgroups}

For an integer $q_0\ge1$ let $R=\Z/q_0\Z$ and let $G=\mathrm{SL}_2(R)$. Use
\[
 U(x)=\begin{pmatrix}1&x\\0&1\end{pmatrix},\quad
 D(t)=\operatorname{diag}(t,t^{-1}),\quad
 L(y)=\begin{pmatrix}1&0\\y&1\end{pmatrix},
                   \qquad S=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
Take a unitary irreducible representation $\pi$ on which $\pi(U(1))$ has order $q_0$. Write $P_\lambda$ for the projection to its $\lambda$-eigenspace.

\begin{lemma}\label[lemma]{lem:localangle}
For the above representation of $G$,
\begin{equation}\label{eq:anglemass}
           \|P_\lambda\pi(S)P_\mu\|^4
                   \le\frac{\nu(q_0)}{s(q_0)}.
\end{equation}
\end{lemma}

\begin{proof}
Multiply the operator in \eqref{eq:anglemass} by its adjoint on the right. The product is $\pi(f)=\sum_g f(g)\pi(g)$ for the function obtained by averaging
\[
                         U(x)L(y)U(z),\qquad x,y,z\in R ,
\]
with complex phases from the eigenprojections. In fact the middle projection $\pi(S)P_\mu\pi(S)^{-1}$ averages the lower subgroup. For fixed product matrix, $y$ is its lower left entry. The diagonal entries fix $xy,yz$. Any change in $x,z$ preserving these products leaves $xyz$ unchanged, so the upper right entry $x+z+xyz$ fixes $x+z$. Thus every nonempty fiber has size exactly $\gcd(y,q_0)$, by adding to $x$ and subtracting from $z$ an element annihilated by $y$. Dropping the phases gives
\[
       |G|\sum_g |f(g)|^2
       \le \frac1{q_0}\sum_{y\in R}\gcd(y,q_0)=\nu(q_0).
\]
The average factors by the Chinese remainder theorem, with local value $1+a(1-1/p)$ by summing over the valuations of $y$. Also $|G|\le q_0^3$ by counting first columns and then second columns. Schur orthogonality gives
\[
         \|\pi(f)\|^2\le\|\pi(f)\|_{\rm HS}^2
              \le \frac{|G|}{\dim\pi}\sum_g|f(g)|^2 .
\]
By the Chinese remainder theorem $\pi$ is a tensor product of irreducibles at the prime powers. Each local translation has full prime power order, hence a primitive eigenvalue. Their product gives a primitive $q_0$th root in the spectrum of $\pi(U(1))$, and conjugation by $D(t)$ gives all its powers by squares of units. This proves \eqref{eq:anglemass}.
\end{proof}

\begin{lemma}\label[lemma]{lem:localannihilator}
Now suppose $q_0=p^a$ and let $E$ be the fixed space of $U(p^{a-1}R)$. There is a nonzero vector perpendicular to $\pi(g)E$ for at least a quarter of the elements $g\in G$. Except for $p^a=3$ one can take at least a third.
\end{lemma}

\begin{proof}
Suppose first $a\ge2$. The kernel of reduction modulo $p^{a-1}$ identifies with the additive group of trace-zero matrices over $\mathbb F_p$ by $B\mapsto1+p^{a-1}B$. There are no invariant vectors for this kernel by normality and the order of $\pi(U(1))$. Take any eigenvector for a character of the kernel that occurs, and write its nonzero linear functional on the matrices as $\ell$, using $t\mapsto e^{2\pi it/p}$. For $g$ with first column $(x,y)^{\mathsf t}$ modulo $p$, the vector is perpendicular to $\pi(g)E$ whenever
\[
           \ell(g E_{12} g^{-1})=
            \ell\!\begin{pmatrix}-xy&x^2\\-y^2&xy\end{pmatrix}\ne0 .
\]
This is a nonzero binary quadratic form, even for $p=2$. It vanishes on at most two of the $p+1$ lines, and the lines occur equally often. The proportion is at least $(p-1)/(p+1)$.

Now let $a=1$ and put $m=\dim\pi$, $d=\dim E$. We may assume $d>0$. We show that
\[
                         m\ge (p+1)d/2 .
\]
Choose a simultaneous eigenvector $v\ne0$ for the diagonal group on $E$. Its line is stable under the upper triangular subgroup. The $p+1$ cosets of this subgroup therefore give a spanning list for $\pi$ by irreducibility,
\[
                        v,\qquad \pi(U(x)S)v
                              \quad(x\in\mathbb F_p).
\]
Under orthogonal projection to $E$ the last $p$ vectors all have the same image $w$. Thus $E$ is spanned by $v,w$.

If $d=1$, the spectrum of $\pi(U(1))$ includes $1$ and at least $(p-1)/2$ nontrivial eigenvalues by conjugation by the $D(t)$. If $d=2$, the displayed list is independent. Indeed projection to $E$ forces the coefficient of $v$ in any relation to be zero since $v,w$ are independent. The group permutes the list up to nonzero scalars, transitively on its positions, so every coefficient is zero. This proves the dimension bound in both cases.

The same cosets index the spaces $\pi(g)E$ with equal frequency. The sum of any $k<(p+1)/2$ of them has dimension at most $kd<m$. A nonzero vector perpendicular to that sum gives the required fraction on taking $k=\lfloor p/2\rfloor$.
\end{proof}

\begin{proof}[Proof of \cref{thm:lowlevel}]
If $A=0$, all characters are constant since their translates are bounded at infinity and the representation has finite image. Thus $N=1$ since every character is nonzero. Assume $A>0$ and use the unitary representation of $G_N=\mathrm{SL}_2(\Z/N\Z)$ given by \cref{thm:regverlinde}. Project $\chi$ orthogonally to any irreducible summand with nonzero projection $F$. Let $n\mid N$ be the order of translation on this summand.

By \eqref{eq:levelker} this summand factors through $G_n$.

\emph{Counting residues.}
Apply \cref{lem:lowangle} with $B=x-A$. Use either $q_0=n$ or a full prime power factor $q_0=p^a$ of $n$. On the summand $G_{q_0}$ acts by an irreducible representation $\pi$ on the first tensor factor, and $G_{n/q_0}$ acts on the second. Translation on the first factor is the power of the full translation with exponent one modulo $q_0$ and zero modulo $n/q_0$. Thus its order is $q_0$. Take the $T$-eigenvalues corresponding to the $b(x)$ residues and raise them to this power. For $P$ use the sum of the projections on the first factor for the resulting distinct eigenvalues, tensored with the identity on the second. Its range contains the coefficients of $F$ strictly below $B$ since descendants only raise the exponent by integers. Inversion acts by $\pi(S)$ tensored with a unitary operator. Hence
\[
             1/K<\|P\rho(\sh)P\|
                  \le b(x)\max_{\lambda,\mu}\|P_\lambda\pi(S)P_\mu\|
\]
by the block matrix norm estimate. Thus $q_0\in\mathcal N(Y)$ by \cref{lem:localangle}. Every eigenvalue of $T$ occurs in some such $F$ since all entries of $\chi$ are nonzero. In particular every prime power exactly dividing $N$ occurs as a full prime power factor of some $n$.

Group the projections of $\chi$ by $n$. For each $n$ the $i$th entry of the corresponding sum is invariant under $\Gamma(n)$ and an eigenfunction of translation if nonzero, since the projection commutes with $T$. Its translates therefore span a space of dimension at most $|G_n|/n\le n^2$, by taking cosets of the upper unipotent subgroup. This proves the dimension bound.

\emph{Reading the prime powers.}
Fix $p^a$ exactly dividing $N$ and a summand as above with $p^a\mid n$. Put $x=4A$ for $p^a=3$ and $x=3A$ otherwise. If $p^a$ does not divide $N_x$, every eigenvalue contributing through $x-A$ has $p$-part of order dividing $p^{a-1}$. Thus these coefficients of $F$ belong to the fixed space $E$ of \cref{lem:localannihilator} tensored with the multiplicity space. Pair $F$ against a vector as in \cref{lem:localannihilator} tensored with a suitable vector of the multiplicity space. We can arrange a nonzero scalar function $f$ this way. In fact the orbit of the first vector spans the irreducible space, and each of its translates has the same proportion in the lemma.

In the product of $f|_0 g$ over $\mathrm{SL}_2(\Z/N\Z)$ all factors have order at least $-A$. At least the fraction $A/x$ have order strictly greater than $x-A$, since their terms through that order are annihilated. The product is therefore a nonzero invariant function holomorphic on $\HH$ and vanishing at infinity, which is impossible. This proves $p^a\mid N_x$ and hence \eqref{eq:lowdivisibility}.
\end{proof}

\subsubsection{How much of the fusion category occurs in low weights?}

For a regular VOA of CFT type put $f_i=\operatorname{FPdim}M^i$, $F(V)=\sum_i f_i^2$, and
\[
             W(x)=\sum_{h_i-h_{\min}<x} f_i^2 .
\]
Each label contributes its squared Frobenius--Perron dimension, regardless of the number of states in the module. Let $o$ denote the column of positive Verlinde ratios as in \cref{lem:minprimary}, now using \cref{thm:regverlinde}. Write $\varphi$ for Euler's totient.

\begin{corollary}\label[corollary]{cor:lowfusion}
Let $V$ be a nontrivial regular VOA of CFT type. For each pair $(x,K)$ of \eqref{eq:levelpairs},
\begin{equation}\label{eq:lowfusion}
          \frac{\sqrt{F(V)}}{K}
                       < f_o^{\,\varphi(N)-1} W(x),\qquad N=\ord T .
\end{equation}
Fix a rational $\delta>0$. An upper bound on $W((1+\delta)c_{\rm eff}/12)$ alone gives a computable bound on $F(V)$, hence on the rank and all fusion multiplicities. With an upper bound also on $c_{\rm eff}$ there are only finitely many isomorphism classes, even if one uses just $W((2-1/H)A)$. For strongly rational VOAs, a bound on $W((1+\delta)c_{\rm eff}/12)$ together with an upper bound on $c$ suffices for finiteness.

In particular, for a positive strongly rational VOA with at least two simple modules the least nonvacuum conformal weight satisfies
\[
                     h_1<\frac{c}{12(1-F(V)^{-1/2})}.
\]
If $F(V)\ge H^2$, then $h_1<c/12$. If $F(V)\ge4H^2$, then $h_1<(2-1/H)A$.
\end{corollary}

\begin{proof}
Apply \cref{lem:lowangle} to the full character column with $P$ the projection onto the labels counted in $W(x)$. This gives $\|PSP\|>1/K$.

For $p_i=\dim M^i_{h_{\min}}$, \eqref{eq:effgrowth} gives $Sp>0$, and $S^2p=p$ by contragredience. Thus $p_o>0$ and $S_{io}=f_i/\sqrt{F(V)}$ by \cref{lem:integralties}.

For every $j$ the ratio $S_{oj}/S_{0j}$ is a nonzero algebraic integer in $\Q(e^{2\pi i/N})$. All conjugates have modulus at most $f_o$, being eigenvalues of fusion by $o$. The integral norm bounds its reciprocal by $f_o^{\varphi(N)-1}$. Using also $|S_{ij}/S_{0j}|\le f_i$, we obtain
\[
           |S_{ij}|\le
            f_o^{\varphi(N)-1} f_i |S_{oj}|
              =\frac{f_o^{\varphi(N)-1}}{\sqrt{F(V)}} f_i f_j .
\]
The Hilbert--Schmidt norm bound on the indicated block gives \eqref{eq:lowfusion}.

For each pair $(x,K)$ in \eqref{eq:levelpairs}, we have $f_o^2\le W(x)$, and $b(x)\le W(x)$ since $f_i\ge1$. Hence upper bounds on $K,W(x)$ bound $N$ by \cref{thm:lowlevel}. This proves effectivity. The rank is at most $F(V)$ and $N_{ij}^k\le f_i f_j/f_k\le F(V)$. Apply \cref{thm:regular,thm:rankintro}. In the positive case $o=0$ and $W(h_1)=1$. If $h_1>c/12$ use \eqref{eq:lowfusion} at $x=h_1$, and otherwise the displayed bound is immediate. The other two conclusions follow since $W(x)=1$ for $x\le h_1$.
\end{proof}

For pointed fusion rules $F(V)$ is the rank and $W(x)$ counts the labels in the interval. The quadratic order of the bound in this count cannot be reduced. For the rank-one lattice of norm $2m$ the rank of the module category is $2m$, whereas for fixed $x>0$ the number of residues $j\bmod 2m$ with $\min(j,2m-j)^2<4mx$ is of order $\sqrt m$.

\begin{corollary}\label[corollary]{cor:regularcandidates}
For regular VOAs of CFT type, rational upper bounds on $c_{\rm eff}$ and the number of inequivalent simple modules give a computable finite list containing and distinguishing the character vectors by truncations. One can include the fusion rules and the modular matrices on the full traces.
\end{corollary}

\begin{proof}
For $U$ in \eqref{eq:correction} use $r(U)\le4r(V)$ and $c(U)\le c_{\rm eff}(V)$ in \cref{prop:effchars}. Take all choices of the simple currents $J$ if present and $K$, and all choices of the labels $X_i$ in \cref{thm:regverlinde}. Compute the fusion rules by \eqref{eq:reginduce}, the characters by \eqref{eq:regtrace} at the vacuum and the matrices by \eqref{eq:regP} using $PP^{\mathsf t}=d\,\id$. The cutoff in \cref{lem:twistlevel} with the rank of $V$ suffices by \cref{thm:regverlinde}. Compute each character of $U$ through at least this exponent before adding the terms in \eqref{eq:regtrace}.
\end{proof}

\subsection{An explicit rank bound from the denominators of the lowest weights}\label{sec:tied}

In the rank estimates below $n$ denotes the least positive integer such that $nh_i\in\Z$ for every lowest weight. This is the order of the projective image of $T$, since the vacuum has lowest weight zero. Put
\[
                       K(n)=n\prod_{p\mid n}p^{1/(p-1)}
\]
with the product over distinct primes.

\begin{theorem}\label{prop:tied}
For any regular VOA $V$ of CFT type, put $m_i=\dim M^i_{h_{\min}}$ for the simple modules $M^i$. Then
\begin{equation}\label{eq:tiedrank}
               r(V)\le K(n)^{c_{\rm eff}(V)}\sum_i m_i^2 .
\end{equation}
Thus upper bounds on $c_{\rm eff}$, the number of distinct lowest weights modulo $\Z$ and the leading coefficient of the diagonal partition function suffice for finiteness up to isomorphism.

If the fusion rules are weakly integral, $\sum_i m_i^2=1$ and the integer $F(V)=\sum_i(\operatorname{FPdim}M^i)^2$ satisfies
\begin{equation}\label{eq:weakindex}
          F(V)\ \mid\ \prod_{p^a\parallel n}
              p^{\lfloor c_{\rm eff}(V)(a+1/(p-1))\rfloor}.
\end{equation}
The exponent $c_{\rm eff}$ in \eqref{eq:tiedrank} is asymptotically sharp even at fixed charge eight.
\end{theorem}

\begin{proof}
We use Kling's comparison of integral structures \cite[Theorem 1.1 and Remark 2.8]{Kling}. We first explain why we can use $n$ even when the linear representation has higher level.

For every prime $p$, normalize all valuations above it by $v(p)=1$. Put $A=c_{\rm eff}/24$. For any simple character $f$ and any $g\in\SL$, every nonzero coefficient $y$ of $f|_0 g$ satisfies
\begin{equation}\label{eq:klingvaluation}
 v(y)\ge
 \begin{cases}
   -12A\big(a+1/(p-1)\big) & (p^a\parallel n,\ a\ge1),\\
   0 &(p\nmid n).
 \end{cases}
\end{equation}
Indeed the projective representation is trivial on $\Gamma(n)$ by \eqref{eq:levelker} applied modulo scalars. Choose $l>0$ clearing the denominator of $A$ and killing the finite group of scalars on this kernel. Then
\[
                          \Delta^{lA}f^l,\qquad\Delta=\eta^{24},
\]
is a modular form on $\Gamma(n)$ of even weight $12lA$, integral at infinity and holomorphic at all cusps by \cref{thm:regverlinde}. We may assume $A>0$, as for $A=0$ the characters are constant.

Enlarge the prime-to-$p$ part of the level to a multiple at least three. If $p^a\parallel n$, Kling's theorem bounds the denominator at every cusp by $12lA\,p^{a-1}(pa-a+1)$ powers of a uniformizer of the corresponding cyclotomic field at $p$. Indeed geometric integrality gives integrality at each cusp by the change of level basis. Dividing by the ramification index $p^{a-1}(p-1)$ gives $12lA(a+1/(p-1))$ in our normalization. At primes outside $n$ use the prime-to-level comparison. The minimum valuation of the coefficients of a nonzero Laurent series with bounded denominators is additive under products, by scaling to minimum zero and reducing. This applies to $f|_0g$ since it is a finite algebraic combination of integral character series, and $\Delta$ has minimum valuation zero. Division by $l$ proves \eqref{eq:klingvaluation}.

Write $u=Sm$. Every $u_i$ is strictly positive by \eqref{eq:effgrowth} and inversion, and all its conjugates are real since complex conjugation commutes with the cyclotomic Galois group. Apply \eqref{eq:klingvaluation} to the leading coefficient $u_i$ at inversion. The product formula and the arithmetic and geometric mean inequality give
\[
      \frac1{[E:\Q]}\sum_{\gamma:E\hookrightarrow\C}\gamma(u_i)^2
                    \ge |\operatorname{Norm}_{E/\Q}(u_i)|^{2/[E:\Q]}
                    \ge K(n)^{-24A}
\]
in a common cyclotomic field $E$. Summing and using $\sum u_i^2=\sum m_i^2$ proves \eqref{eq:tiedrank}. For the finiteness assertion use \cref{cor:regspectrum,thm:regular}.

Under weak integrality the minimum is unique with multiplicity one by \cref{prop:weakreg} and \eqref{eq:regtrace}. Thus $u$ is the positive column and $u_0=1/\sqrt{F(V)}$ by normalization. This gives \eqref{eq:weakindex} directly from \eqref{eq:klingvaluation}.

Finally take the lattice $\sqrt p\,E_8$ for primes $p$. Its dual is $p^{-1/2}E_8$. The cosets give $p^8$ simple modules and a root gives the residue $1/p$, so $n=p$ and $c_{\rm eff}=8$ by the lattice character formula \cite[Example 2.4]{MR}. The quotient of the rank by $K(p)^8$ is $p^{-8/(p-1)}$, tending to one. The prime factors in $K(n)/n$ cannot simply be discarded. For the Yang--Lee model, $n=5$, $c_{\rm eff}=2/5$, $\sum_i m_i^2=1$ and $5^{2/5}<2$.
\end{proof}

The sum in \eqref{eq:tiedrank} can be restricted to certain labels. This will let us use a uniqueness condition on just those labels. For a fusion subcategory $\mathcal D\subseteq\operatorname{Rep}(V)$ put
\begin{equation}\label{eq:places}
  \begin{aligned}
  J(\mathcal D)&=\{j\mid S_{Xj}/S_{0j}=f_X
                  \ \text{for all simple }X\in\mathcal D\},\\
  A_{\mathcal D}&=\frac{1}{\operatorname{FPdim}\mathcal D}
             \sum_{X\in\operatorname{Irr}\mathcal D} f_X u_X,
       \qquad u=Sm,\qquad f_X=\operatorname{FPdim}X .
  \end{aligned}
\end{equation}
Here $m_i=\dim M^i_{h_{\min}}$ and $u_i$ is the leading coefficient of the $i$th character after inversion. The set $J(\mathcal D)$ always contains the label $o$ of \cref{lem:integralties}. For a group of simple currents the test is that each current act by the eigenvalue one on column $j$.

\begin{proposition}\label[proposition]{prop:projectrank}
Let $V$ be a regular VOA of CFT type and $\mathcal D$ any fusion subcategory. Write $b_{\mathcal D}=\operatorname{FPdim}\mathcal D$. Then
\begin{align}
         A_{\mathcal D}&=\sum_{j\in J(\mathcal D)}S_{0j}m_j ,
                                   \label{eq:restrictedlead}\\
     \sum_i m_i^2 &\le b_{\mathcal D}\sum_{j\in J(\mathcal D)}m_j^2 ,
                                   \label{eq:restrictedmass}\\
             r(V)&\le K(n)^{c_{\rm eff}(V)}
                        b_{\mathcal D}\sum_{j\in J(\mathcal D)}m_j^2 .
                                   \label{eq:restrictedrank}
\end{align}
The inequality in \eqref{eq:restrictedmass} is strict for a nontrivial $\mathcal D$.
\end{proposition}

\begin{proof}
Put $R=\sum_{X\in\operatorname{Irr}\mathcal D} f_X N_X$. The regular element of the fusion ring of $\mathcal D$ satisfies $N_Y R=f_Y R$ for every simple $Y$ there, by rigidity. Consequently $RS=b_{\mathcal D} S P$, with $P$ the coordinate projection onto $J(\mathcal D)$. This follows column by column from \cref{thm:regverlinde}. The vacuum component of $Ru=b_{\mathcal D} S Pm$ gives \eqref{eq:restrictedlead}. Also
\[
        b_{\mathcal D}\|Pm\|^2=u^*Ru\ge\|u\|^2=\|m\|^2 .
\]
Indeed $u$ is strictly positive and $R-\id$ is entrywise nonnegative, and nonzero for a nontrivial subcategory. Now use \eqref{eq:tiedrank}.
\end{proof}

\subsection{Finiteness from one interval of conformal weights}\label{sec:polar}

For the next result the individual exponents, the central charge and the number of characters may all vary. For a regular VOA of CFT type put
\begin{equation}\label{eq:defpolar}
 \begin{aligned}
   \mathcal P(V)&=\sum_i\sum_{h<c/24}\dim M^i_h ,\\
   W_V(x)&=\sum_i\sum_{x\le h-c/24<x+1}\dim M^i_h ,\\
   Z_V(t)&=\sum_i|\chi_{M^i}(\sqrt{-1}\,t)|^2 \qquad (t>0).
 \end{aligned}
\end{equation}
The function $W_V(x)$ counts states in an interval of length one, including the lower endpoint and excluding the upper one. We reserve $W(x)$ in \cref{cor:lowfusion} for a sum of squared dimensions of simple objects. The number $\mathcal P(V)$ is the sum of the coefficients of the negative powers of $q$ in the simple characters. The index $i$ runs over isomorphism classes, including separate terms for equal characters of inequivalent modules. We use the same convention in the diagonal partition function $Z_V(t)$.

\begin{theorem}\label{thm:polar}
For any family of regular VOAs of CFT type the following are equivalent.
\begin{enumerate}
\item There are only finitely many isomorphism classes in the family.
\item The total number $\mathcal P(V)$ of states of conformal weight strictly below $c(V)/24$ in the sum of the simple modules, counted with multiplicity, is bounded.
\item The values $Z_V(1)=\|\boldsymbol{\chi}_V(\mathrm i)\|_2^2$ of the diagonal partition functions are bounded.
\item The total number $W_V(-1)$ of states of the simple modules in the single interval $[c(V)/24-1,c(V)/24)$ is bounded, with multiplicity.
\end{enumerate}
Equivalently, in \textup{(3)} one can ask for a choice of $t_V>0$ for each $V$ such that $Z_V(t_V)$ is bounded. Likewise in \textup{(4)} one can ask for a choice of $x_V\ge-1$ such that $W_V(x_V)$ is bounded.

From a rational upper bound in any of \textup{(2)}--\textup{(4)} one can compute upper bounds on $c_{\rm eff}$, the rank and the level, and a finite list of truncations containing and distinguishing all possible character vectors. For every $x\ge-1$ we have
\begin{equation}\label{eq:windowgrowth}
\begin{aligned}
    c_{\rm eff}(V)+\log Z_V(1)&=O\big(\log^2(2+W_V(x))\big),\\
    \log r(V)&=O\big((1+\log Z_V(1))^2\big)
                =O\big(\log^4(2+W_V(x))\big)
\end{aligned}
\end{equation}
with absolute effective constants. For bounded $c_{\rm eff}$ the rank is bounded by a polynomial in $Z_V(1)$ and also by one in $1+W_V(x)$.
\end{theorem}

The length one in the moving interval cannot be decreased. For the holomorphic lattice VOAs of $E_8^{\oplus 3m}$ the exponents are integers. Any shorter length allows an interval inside $(0,1)$, where the count is always zero.

For the equivalence and the effective bounds we bound the leading exponent at infinity of each character and evaluate the corresponding term at $\tau=i$. We use only the first pair in \eqref{eq:levelpairs}. The arithmetic at the cusps in \cref{prop:tied} enters later, when we estimate the growth of the rank.

We first bound the effective central charge by counting Virasoro descendants. The representation of the Virasoro algebra on a minimizing module need not be a Verma module. At $c>1$ we instead count vacuum descendants and use \cref{prop:inject} to detect them on that module.

\begin{lemma}\label[lemma]{lem:polarbound}
With $A=c_{\rm eff}/24$ and $D=\mathcal P(V)$ we have
\begin{equation}\label{eq:polarbound}
 \begin{gathered}
     A\le D+1,\qquad D\le 1+\lceil A\rceil W_V(x)\quad(x\ge-1),\\
     D\ge 2^k\qquad\text{if } k\in\Z_{\ge1},\quad k(k+7)< A,\\
     \sqrt{Z_V(1)}\le 1+(1+Ae^{2\pi})De^{2\pi A}.
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
On each simple module translation is injective except for the vacuum line in $V$. Indeed \eqref{eq:vactrans} identifies its kernel with the images of the vacuum under module maps from $V$. Apply Schur's lemma.

If $h_{\min}<0$, translate a lowest vector at the minimum to see a nonzero state at each exponent $-A+n$ for $n\ge0$. If $h_{\min}=0$ and $A>0$, the vacuum and the translates of the nonzero conformal vector do the same for $n=0$ and $n\ge2$. This proves the first inequality. In each module there are at most $\lceil A\rceil$ negative exponents. For each such exponent $\alpha$, a unique nonnegative integer $j$ satisfies $\alpha+j\in[x,x+1)$ since $x+1\ge0$. Apply $L(-1)^j$ to the corresponding space. Only the vacuum line can be lost. Different exponents in the same module may map to the same space, which accounts for the factor $\lceil A\rceil$. This proves the second inequality.

Suppose $2r=k(k+7)<A$. There are at least $2^k$ partitions of $r$ into parts at least two. Choose any subset of $4,\ldots,k+3$ and replace the sum of the omitted parts by twos and threes, possible since that sum is zero or at least four. The chosen subset is recovered from the parts at least four.

Take a simple module $M$ at the minimum and grade it from zero. If $c>1$, the universal Virasoro vacuum module $U$ at charge $c$ is simple by \cite[Theorem 4.2.1(ii)]{GKvac}. It embeds in $V$ and has a nondegenerate invariant form. The ordered Virasoro monomials just counted are independent in $U_r$. Hence \eqref{eq:quadratic} for $U$ acting on $M$ gives
\[
                D\ge\sum_{j=1}^{2r}\dim M(j)
                     \ge\dim U_r\dim M(0)\ge 2^k.
\]
If $c\le1$, write $c=1-6(t-1)^2/t$ with $t>0$. The possible zeros in the Kac determinant are $(c-1)/24+(at-b)^2/(4t)$ for positive integers $a,b$ \cite[proof of Lemma 4.4.2]{GKvac}. Since $h_{\min}=c/24-A<(c-1)/24$, a lowest vector generates a Verma module. The same ordered monomials are independent already in $M(r)$.

Finally we pass to the diagonal partition function. Write $\chi_{M^i}=\sum_\alpha m_{i,\alpha}q^\alpha$, and put
\[
 a_i=\chi_{M^i}(\sqrt{-1}),\qquad
 u_i=\sum_{\alpha<0} m_{i,\alpha} e^{-2\pi\alpha},\qquad
 v_i=a_i-u_i .
\]
Inversion and unitarity give $Z_V(t)=Z_V(1/t)$. Differentiating at one yields
\[
       \sum_i a_i\sum_{\alpha>0}\alpha m_{i,\alpha}e^{-2\pi\alpha}
                   \le A\sum_i a_i u_i .
\]
By translation the inner sum is at least $e^{-2\pi}(v_i-\delta_{i0})$. Indeed every state with exponent $\alpha\ge0$ contributes at $\alpha+1$ with the extra factor $\alpha+1\ge1$, apart from the vacuum if it has nonnegative exponent. Its contribution to $v_0$ in that case is at most one. We obtain
\[
           \|a\|^2\le a_0+(1+Ae^{2\pi})\langle a,u\rangle .
\]
Now use Cauchy--Schwarz and $\|u\|\le De^{2\pi A}$.
\end{proof}

\begin{proof}[\hypertarget{proof-polar}{Proof} of the equivalence and effectivity in \cref{thm:polar}]
Finiteness gives all three bounds, and $W_V(-1)\le\mathcal P(V)$. Put $W=W_V(x)$ for any $x\ge-1$. If $A>8$, choose the largest positive $k$ with $k(k+7)<A$. Then \cref{lem:polarbound} gives
\[
          2^k\le D\le 1+(k+1)(k+8)W,\qquad A\le (k+1)(k+8).
\]
Thus $k=O(\log(2+W))$ effectively, since $(k+1)(k+8)\le2^{k/2}$ for $k\ge20$ by induction. This bounds $A$ and $D$ from $W$, also using the lemma for $A\le8$. The last estimate of the lemma now gives the first line of \eqref{eq:windowgrowth}. Combined with $A\le D+1$, it also proves \textup{(2)} $\Rightarrow$ \textup{(3)}.

For any $t>0$ we have $Z_V(1)\le Z_V(t)$. In fact $Z_V(t)$ is convex as a sum of positive multiples of exponentials and its derivative vanishes at one.

\emph{A lower bound from one term.}
Suppose $Z_V(1)\le B$ with $B\ge1$. A state at the minimum gives $e^{4\pi A}\le B$, so we can compute a rational upper bound $A_0$ for $A$. Suppose first that $A>0$. A label with $h_i-h_{\min}<3A$ has leading exponent below $2A$, so its contribution to $Z_V(1)$ is at least $e^{-8\pi A}\ge B^{-2}$. Hence $b(3A)\le B^3$.

Take $\delta=1/2$ in the first pair of \eqref{eq:levelpairs}. With $Y=3B^3$, \cref{thm:lowlevel} bounds all exponent denominators by divisors of the integers in $\mathcal N(Y)$, and the dimension of the translates of each character by
\[
                        d=\sum_{n\in\mathcal N(Y)}n^2 .
\]
These assertions include $A=0$ since then the characters are constant. All translates have order at least $-A_0$. Thus \eqref{eq:levelval} bounds the first exponent of \emph{every} character by $J(d,A_0)=(d-1)(A_0+d/12)$. Each leading coefficient is a positive integer. Keeping just this term for each label, even if two characters agree, gives
\begin{equation}\label{eq:firsttermrank}
                 B\ge Z_V(1)\ge r(V)e^{-4\pi J(d,A_0)} .
\end{equation}
This bounds the rank. Apply \cref{thm:regular} to conclude finiteness.

For a bound on the level take the least common multiple of the integers in $\mathcal N(Y)$. To distinguish the character vectors keep powers with the indicated denominators from $-A_0$ through $J(2d,A_0)$ by \eqref{eq:levelval} applied to differences. At exponent $\alpha$ the coefficient is at most $\sqrt B\,e^{2\pi\alpha}$. Computable integer majorants suffice for the list.
\end{proof}

\emph{The growth of the rank.}
The exponent in \eqref{eq:firsttermrank} can grow as fast as the square of our dimension bound. To prove the second line of \eqref{eq:windowgrowth} we estimate each row separately at one level on which it is nonzero. This avoids taking the least common multiple of all levels.

\begin{proposition}\label{prop:partlevel}
Let $V$ be a regular VOA of CFT type with character column $\chi$ and modular representation $\rho$. Let $\mathcal D$ consist of the orders of translation on the irreducible summands with nonzero projection of $\chi$. Put $\omega(d)=\#\{p\mid p\text{ prime},\ p\mid d\}$. Then
\begin{equation}\label{eq:partlevel}
        r(V)\le Z_V(1)\max_{d\in\mathcal D}
                            4^{\omega(d)} K(d)^{c_{\rm eff}(V)} .
\end{equation}
\end{proposition}

The maximum uses the individual levels. Their least common multiple can be much larger. To separate the summands without introducing large denominators, we take differences of translates one prime at a time.

\begin{proof}
Write $N=\ord T$, $A=c_{\rm eff}/24$, $G=\mathrm{SL}_2(\Z/N\Z)$ and $\chi=\sum_\alpha m_\alpha q^\alpha$. Let $P_d$ be the orthogonal projection onto all summands of level $d$. These representations factor through $G_d$ by \eqref{eq:levelker}. The projections are defined over $E=\Q(e^{2\pi i/N})$. Indeed sums over levels dividing a fixed divisor are projections to invariants of reduction kernels. Use inclusion-exclusion. For each fixed $\gamma\in\operatorname{Gal}(E/\Q)$ the matrices $\gamma(P_d)$ are again mutually orthogonal projections, since complex conjugation commutes with $\gamma$.

\emph{Step 1. Separate one level.}
For a scalar row $h$ of the projected characters or a linear combination of their translates over $E$, put
\begin{equation}\label{eq:rownorm}
       \|h\|_{\rm av}^2
        =\mathbb E_{g,\gamma}\sum_\alpha e^{-4\pi\alpha}
                 \big|\gamma\big([q^\alpha](h|_0 g)\big)\big|^2
\end{equation}
with uniform averages over $G$ and $\operatorname{Gal}(E/\Q)$. These sums converge since the translates are linear combinations of characters, whose coefficients are integers. A translate has the same norm by reindexing $g$. Hence taking a difference $h|_0k-h$ costs at most a factor of two in norm.

For each row $i$ choose a maximal $d$ for divisibility among the levels with $h=(P_d\chi)_i\ne0$. For $p^a\parallel d$ let $J_p\subset G$ be the kernel of reduction modulo $p^{a-1}$ in the $p$-factor, with identity in the other factors. On a summand of level $d'$ the $J_p$-invariants are the whole summand if $p^a\nmid d'$ and zero otherwise, by normality and the order of translation.

Starting with $h$, take one difference for each $p\mid d$, choosing $k_p\in J_p$ to keep the result nonzero. This is possible because the average over $J_p$ of the current function is zero. The same differences applied to $\chi_i$ give exactly the same final function $f$. Indeed they annihilate each level not divisible by $d$, and all strict multiples already give zero in row $i$. Thus
\[
           0<\|f\|_{\rm av}\le 2^{\omega(d)}\|(P_d\chi)_i\|_{\rm av}.
\]

\emph{Step 2. Control the denominators.}
For every $g\in G$ the coefficients of $f|_0g$ satisfy \eqref{eq:klingvaluation} with $d$ in place of $n$. Fix a prime $p$. At the original level the coefficients of $\chi_i|_0h$ are integral at $p$ whenever $h$ is the identity in the $p$-factor. For $p\mid N$ enlarge the prime-to-$p$ part to a multiple at least three, lifting $h$ to this level. The two cusps specialize to the same component, since the components are indexed by the kernels of the surjections on the unchanged $p$-part of the level structure \cite[Theorem 3.1]{Kling}. After clearing the poles with a power of $\Delta$, multiply by a common power of the uniformizer to obtain an integral section as in the proof of \eqref{eq:klingvaluation}. By \cite[Proposition 2.9]{Kling} the two minimum valuations of its expansions equal the valuation on that component. Undoing the common factors leaves these minima equal. For $p\nmid N$ use the prime-to-level assertion.

Apply to $\chi_i$ just the differences for primes other than $p$, calling the result $f_p$. If $p\nmid d$ this means $f_p=f$. Each translate entering $f_p$ has unchanged $p$-component, so the expansion of $f_p$ at infinity is integral at $p$. The $p$-part of its level divides $p^{v_p(d)}$, including when $p\nmid d$. Otherwise a surviving level would be a strict multiple of $d$, since the other prime powers of $d$ are forced by their differences. Apply the argument for \eqref{eq:klingvaluation} at this level to all translates of $f_p$. If $p\mid d$, subtract two such translates, using $f=f_p|_0k_p-f_p$. This gives the required bound at $p$. The pole bound $A$ is unchanged throughout.

To justify this comparison when the coefficients lie in a larger field, take the level after enlargement to be $m\ge3$ and put $K=\Q(e^{2\pi i/m})$. The space of holomorphic forms of the required weight has a basis with expansions over $K$ at all cusps. Indeed use the interpolation in \cref{lem:cuspcompute}, imposing holomorphy at the cusps without prescribing the expansion at infinity. The resulting system is defined over $K$, and its solutions span the space of forms by the interpolation identity. The $q$-expansion principle identifies the resulting forms over $K$ with sections over $K$ \cite[Proposition A.17]{Kling}.

The coordinates of our form in this basis are algebraic, since they are determined by finitely many Fourier coefficients at infinity. Fix a completion of $K$ at $p$ and a finite extension containing these coordinates. Expand the scalars in a basis of the extension ring of integers over the base ring of integers. Integrality at infinity then holds coordinate by coordinate. Applying Kling's bound to each coordinate gives the same normalized bound over the extension.

\emph{Step 3. One leading term per translate.}
Write $a_g,y_g$ for the order and leading coefficient of $f|_0g$. The product of all these translates is invariant and holomorphic on $\HH$, so $\mathbb E_g a_g\le0$. Step~2 and the product formula as in \cref{prop:tied} give $\mathbb E_\gamma|\gamma(y_g)|^2\ge K(d)^{-24A}$. Keeping just these terms and using convexity,
\[
          \|f\|_{\rm av}^2\ge K(d)^{-24A}\mathbb E_g e^{-4\pi a_g}
                                  \ge K(d)^{-24A}.
\]
Finally the total squared norm available to all rows and all levels is bounded by
\[
 \begin{aligned}
 \sum_{d,i}\|(P_d\chi)_i\|_{\rm av}^2
    &=\mathbb E_{g,\gamma}\sum_{d,\alpha}e^{-4\pi\alpha}
               \|\gamma(P_d\rho(g))m_\alpha\|^2 \\
    &=\sum_\alpha e^{-4\pi\alpha}\|m_\alpha\|^2
            \le Z_V(1)
 \end{aligned}
\]
by orthogonality, unitarity and nonnegativity of the coefficients. Each row contributes at least $4^{-\omega(d)}K(d)^{-24A}$ at its chosen level. This gives \eqref{eq:partlevel}.
\end{proof}

\begin{proof}[\hypertarget{proof-polargrowth}{Proof} of the growth estimates in \cref{thm:polar}]
Take $B=Z_V(1)$ and $Y=3B^3$ as above. The proof of \cref{thm:lowlevel} gives $\mathcal D\subseteq\mathcal N(Y)$ in \cref{prop:partlevel}. Hence for $R=\max\mathcal N(Y)$ we have
\[
                 r(V)\le B R^{2+48A}
\]
by $4^{\omega(n)}\le n^2$ and $K(n)\le n^2$. We have $\log R=O(1+\log B)$ by \eqref{eq:smallorder} and $4\pi A\le\log B$. Together with the first line of \eqref{eq:windowgrowth} proved above this gives the second. For bounded $A$, \eqref{eq:polarbound} gives $\sqrt B=O(1+W_V(x))$, proving both polynomial bounds.
\end{proof}

For large $B$ one can use a smaller cutoff when forming the list. For $A>0$ the labels with $h_i-h_{\min}<2A$ contribute at least $e^{-4\pi A}\ge1/B$ each. Thus $b(2A)\le B^2$, and the middle pair of \eqref{eq:levelpairs} allows $Y=(5+13A_0)B^2+1$ instead. Choose a rational $A_0$ with $0<A_0-(\log B)/(4\pi)<1$. Then \eqref{eq:smallorder} gives $d=\sum_{n\in\mathcal N(Y)}n^2=O_\epsilon(B^{24+\epsilon})$ for every $\epsilon>0$. Both the exponent cutoff and the number of possible powers to retain per character are polynomially bounded in $B$. This does not bound the running time of listing all candidate vectors by a polynomial.

By \cref{thm:polar}, a bound on $\mathcal P(V)$ gives finiteness even if several simple modules attain the minimum weight. In classes admitting effective classification from $c_{\rm eff}$ and rank, such as those of \cref{thm:rankthree,thm:wgt,thm:fiblist}, one can give the exact list with a prescribed integer upper bound on $\mathcal P(V)$. Indeed that bound is decidable on the resulting list by computing finitely many coefficients. For a bound on $Z_V(1)$ the argument gives an enclosing list in these classes and does not require comparing an infinite series with the input bound at equality.

\begin{corollary}\label[corollary]{cor:polarlabels}
Let $V$ be strongly rational. For each simple module $M^i$ with $h_i<c/24$ suppose that no nonvacuum constituent of $M^i\boxtimes(M^i)^\vee$ has lowest weight in $\Z_{\le0}$. Write $b$ for the number of such labels $i$ with $h_i<c/24$. Suppose $c_{\rm eff}\le C$ and
\[
        \dim\End\big(M^i\boxtimes(M^i)^\vee\big)
                =\sum_k(N_{i i^\vee}^k)^2\le d
                          \qquad(h_i<c/24),
\]
where the endomorphisms are in the fusion category and $d\ge1$ is integral. Then
\begin{equation}\label{eq:polarlabels}
       \mathcal P(V)\le b\exp\!\left(\pi\sqrt{CB/6}\right),
           \qquad B=dC/6+\binom d2 .
\end{equation}
Hence upper bounds on $C,b,d$ suffice for finiteness. The hypothesis on the constituents holds for every positive strongly rational VOA.

The same estimate and finiteness statement hold for regular VOAs of CFT type with weakly integral fusion rules, without any hypothesis on the lowest weights of the constituents. In particular for pointed fusion rules one can take $d=1$.
\end{corollary}

\begin{proof}
Apply \cref{lem:densitytwo}\textup{(1)} to one label at a time with $I=\{i\}$ and $a=c/24$. Then $a-h_{\min}=c_{\rm eff}/24$. The dimension of the part of $M^i$ strictly below $a$ is therefore at most
\[
                 \sqrt{\dim V_{\le B}}\le e^{\pi\sqrt{CB/6}}
\]
by \eqref{eq:thermal}. Sum over $i$ and apply \cref{thm:polar}.

For the last assertion use \cref{prop:weakreg}. The characters agree with those of a positive strongly rational VOA after permuting by a simple current, by \eqref{eq:regtrace}. This preserves the polar parts, and tensoring a simple label by a simple current leaves its product with its fusion dual unchanged. The same proof applies to the permuted labels.
\end{proof}

\subsection{Finiteness from a leading coefficient}\label{sec:oneprimary}

Let $V$ be a regular VOA of CFT type. Write $A$ for the leading coefficient of the vacuum character at the cusp zero,
\[
        \chi_V(-1/\tau)\sim A q^{-c_{\rm eff}/24}
                 \quad(\tau\to i\infty).
\]
For the trivial subcategory in \eqref{eq:places} one has $A_{\mathcal D}=A$ and $J(\mathcal D)$ is the full set of simple labels. Enlarging $\mathcal D$ allows ties outside $J(\mathcal D)$.

\begin{theorem}\label{thm:onemin}
Consider regular VOAs $V$ of CFT type with a fusion subcategory $\mathcal D$ such that just one simple module with label in $J(\mathcal D)$ has lowest weight $h_{\min}(V)$. This label is the one denoted by $o$ in \cref{lem:integralties}, whose column ratios give the Frobenius--Perron dimensions. Write $m$ for the dimension of its lowest space and $F(V)=\sum_i(\operatorname{FPdim}M^i)^2$. Then
\begin{equation}\label{eq:onemin}
                         F(V)=m^2/A_{\mathcal D}^2 .
\end{equation}
Each of the following sets of data suffices for finiteness of $V$ up to isomorphism.
\begin{enumerate}
\item Upper bounds on $c_{\rm eff}$, $1/A_{\mathcal D}$ and $\max_\gamma|\gamma(A_{\mathcal D})|/A_{\mathcal D}$ over all embeddings. With the bound on $c_{\rm eff}$ retained, prescribing $A_{\mathcal D}$ supplies both other bounds. For strongly rational VOAs one can replace the bound on $c_{\rm eff}$ by one on $c$.
\item Upper bounds on $c_{\rm eff}$, the number of distinct lowest weights modulo $\Z$ and the Frobenius--Perron dimensions of the individual simple objects of $\mathcal D$.
\end{enumerate}
In both cases one can compute upper bounds on $m,F(V)$, the rank and the fusion multiplicities, and a finite list of truncations containing and distinguishing the character vectors. The input bounds are rational. If given, $A_{\mathcal D}$ is specified as a real algebraic number.

In particular, if the minimizing module is unique among all simples, the leading term $Aq^{-c_{\rm eff}/24}$ of the vacuum character after inversion suffices, hence so does the vacuum character itself. For \textup{(2)} one may require uniqueness just among the columns on which all fusion matrices of a given group of simple currents act by one, with no bound on the order of the group. Under weak integrality of the fusion rules, the minimizing module is unique among all simples and its lowest space is a line.
\end{theorem}
The exponent in the leading term matters. For example, the holomorphic VOAs $V_{E_8}^{\otimes k}$ all have $A=1$, while $c_{\rm eff}=8k$ distinguishes them.

If $m_o=1$, it suffices to test for ties on the columns of $J(\mathcal D)$ for which $F(V)|S_{0j}|^2$ is irrational. We prove this for all regular VOAs of CFT type in \cref{prop:weakindex} below. The line condition holds, for example, in the range of \cref{thm:minprimarysmall}.

In \eqref{eq:onemin} the problem is to bound $m$ without already having a bound on the rank. If the label $o$ is a Galois translate of a simple current, as in the Galois shuffle property of \cite[Definition 4]{Gannon}, \cref{cor:regspectrum} bounds $m$ under the hypotheses of \textup{(2)}. The hypotheses of \cref{thm:onemin} do not imply this property. In Gannon's example of the Yang--Lee model tensored with $G_2$ at level one \cite[Section 1 and the discussion after Fact 4]{Gannon}, the four lowest weights are $0,-1/5,2/5,1/5$. The only simple current is the unit. The two columns of fusion eigenvalues in each factor are interchanged by the same nontrivial automorphism of $\Q(\sqrt5)$. Hence a Galois conjugate of the unit cannot change just the first label, as would be needed to reach the minimum. Nevertheless the class of the minimizing module $O=M^o$ is a unit of the integral fusion ring here. In the first factor its class $X$ satisfies $X(X-1)=1$. Thus \cref{lem:galtest} applies also beyond the Galois shuffle case, using \cref{thm:regverlinde} for regular VOAs.

Even without a bound on the level, the ratios of conjugates in \eqref{eq:onemin} will control the field generated by $F(V)$. We use the mean square of the conjugates, as in the work of Cassels and Loxton \cite{Cassels,Loxton} on sums of roots of unity. For related bounds see \cite[Sections 2 and 6]{BDKM}. We need only a sparse expansion at one prime at a time. For the use of cyclotomic degrees in short relations between roots of unity see \cite{Mann}.

\begin{lemma}\label[lemma]{lem:cyclounit}
For an integer $b\ge1$ there is a computable $N_b$ with the following property. If $\alpha$ is a cyclotomic integer, $\alpha^{-1}$ is integral and every conjugate of both numbers has modulus at most $b$, then $\alpha\overline\alpha\in\Q(\zeta_{N_b})$, where $\zeta_n=e^{2\pi i/n}$.
\end{lemma}

\begin{proof}
Multiplying $\alpha$ by a root of unity leaves the hypotheses and $\alpha\overline\alpha$ unchanged. Do so to minimize $n$ with $\alpha\in\Q(\zeta_n)$. We show that every $q=p^a\parallel n$ is at most $4^{2b^2}$. We can then take $N_b=\operatorname{lcm}(1,\ldots,4^{2b^2})$.

Fix $q$, and write $\xi=\zeta_q$, $K=\Q(\zeta_{n/q})$ and $t=1-1/p$. We will put the powers of $\xi$ occurring in $\alpha$ and $\alpha^{-1}$ in so short an interval that the identity $\alpha\cdot\alpha^{-1}=1$ must hold as a Laurent polynomial identity.

\emph{Count the powers in both factors together.}
Write $M(z)$ for the mean of the squared moduli of the conjugates of $z$. For $z=\alpha,\alpha^{-1}$ write
\[
        z=\sum_{0\le i<q/p}\xi^i\sum_{0\le j<p}c_{ij}\zeta_p^j
\]
with algebraic integers $c_{ij}$ in $K$, possible since $\Z[\zeta_n]=\Z[\zeta_{n/q},\xi]$. In each row subtract a most frequent entry from the whole row. The sum is unchanged. Averaging first over the lifts of a fixed image of $\zeta_p$ kills cross terms between rows. The average of $\zeta_p^{j-l}$ over its conjugates is $-1/(p-1)$ for $j\ne l$. Thus
\[
      (p-1)M(z)=\sum_i\sum_{j<l}M(c_{ij}-c_{il}).
\]
If a row has $k_i$ nonzero entries, each value occurs at most $p-k_i$ times, so each entry differs from at least $k_i$ others. This gives at least $pk_i/2$ unequal pairs. Each such pair contributes at least one by the norm inequality. Hence at most $2t M(z)$ powers suffice.

If $b=1$, each expansion has at most $2t<2$ terms. A single term would give a root of unity times $\alpha$ in $K$, contrary to minimality. For $b\ge2$,
\[
      M(\alpha)+M(\alpha^{-1})\le b^2+b^{-2}
\]
by applying $x+x^{-1}\le b^2+b^{-2}$ on $[b^{-2},b^2]$. Multiply the two factors by opposite powers of $\xi$ to make one exponent zero. The number $m$ of distinct nonzero exponents used in the two factors now satisfies
\[
             m\le 2t(b^2+b^{-2})-1\le 2t b^2 .
\]

\emph{Shorten the interval.}
If $m=0$, minimality already fails. Suppose $q>4^{2b^2}$. Then $q>(4/t)^m$ since $t\log(4/t)\le\log4$ for $0<t\le1$. For the $m$ exponents $i$ consider the $q$ points $(hi/q)_i$ modulo one, $0\le h<q$. Open cubes of side $t/4$ about them in the unit torus have total volume greater than one. Two intersect. Subtracting the indices gives $0<h<q$ such that every $hi$ is within $tq/4$ of a multiple of $q$, strictly.

Put $d=\gcd(h,q)$ and $Q=q/d>1$. Let $u$ be inverse to $h/d$ modulo $Q$ and $\eta=\xi^u$. Write $j\equiv hi/d\bmod Q$ with $|j|<tQ/4$. Then $\xi^i/\eta^j$ belongs to $K(\xi^Q)$ since $i-uj$ is divisible by $Q$. Thus the two factors are $f(\eta),g(\eta)$ for Laurent polynomials over $K(\xi^Q)$ supported in $(-tQ/4,tQ/4)$.

Clearing negative powers in $fg-1$ gives a polynomial of degree $<tQ$ vanishing at $\eta$. But $\eta$ is a primitive $q$th root, of degree $\varphi(q)/\varphi(d)\ge tQ$ over $K(\xi^Q)$. Thus $fg=1$. Both polynomials are monomials, so a root of unity times $\alpha$ belongs to $K(\xi^Q)=\Q(\zeta_{n/Q})$. This contradicts minimality.
\end{proof}

We now control the subcategory needed for \cref{prop:localcoeff}. The field degree bound will follow from a bound on the dimensions of the Galois translates of the unit.

\begin{lemma}\label[lemma]{lem:smallprimary}
Let $\mathcal C$ be a modular tensor category over $\C$, let $F=\operatorname{FPdim}\mathcal C$, and let $o$ be the label whose column of Verlinde ratios gives Frobenius--Perron dimensions. From an upper bound on
\[
                        \max_\gamma \sqrt{F/\gamma(F)}
\]
over all embeddings of $\Q(F)$, one can compute upper bounds on $[\Q(F):\Q]$, the Frobenius--Perron dimension of the centralizer of the largest weakly integral fusion subcategory, and that of the fusion subcategory generated by $o$.

\end{lemma}

\begin{proof}
We use Bowen Li's description of the largest weakly integral fusion subcategory \cite[Definition 3.3 and Proposition 3.5]{LiDim}. Put $K=\Q(F)$ and let $a_\gamma$ be the Galois image of the unit under an automorphism $\gamma$ of the cyclotomic field of the modular data. Set $Y_\gamma=a_\gamma\boxtimes a_\gamma^\vee$. For the simple character indexed by $j$, its value on $Y_\gamma$ is
\begin{equation}\label{eq:galindex}
              \gamma(S_{0j}^2)/S_{0j}^2 ,
\end{equation}
a totally positive algebraic integer, with value $F/\gamma(F)$ at $j=o$ \cite[Lemmas 2.6 and 2.8]{LiDim}. If $\gamma$ fixes $F$ then $Y_\gamma$ contains the unit and has Frobenius--Perron dimension one, hence is the unit. Thus every $S_{0j}^2$ belongs to $K$ and $Y_\gamma$ depends only on $\gamma|_K$, since the characters separate the classes. The category $\mathcal B$ generated by these $Y_\gamma$ is the centralizer of the largest weakly integral subcategory $\mathcal E$.

Let $b\ge1$ be an integer upper bound as in the statement. The number $\alpha=\operatorname{FPdim}a_\gamma$ satisfies $\alpha^2=F/\gamma(F)$. It is a cyclotomic integer and $\alpha^{-2}=\gamma(F/\gamma^{-1}(F))$ is integral as well. All conjugates of $F$ lie in $[F/b^2,F]$, the upper bound following either from $\alpha\ge1$ or from the spectral radius bound. Thus all conjugates of $\alpha$ and $\alpha^{-1}$ have modulus at most $b$. By \cref{lem:cyclounit} every $F/\gamma(F)$ belongs to $\Q(\zeta_{N_b})$. So does $F$, since the sum of their reciprocals over the embeddings is the nonzero rational trace of $F$ divided by $F$.

Take $k$ bounding $[K:\Q]$, for instance $\varphi(N_b)$, or use a given smaller bound. Let $Y$ be the sum of the $Y_\gamma$ for one lift per embedding of $K$. Its Frobenius--Perron dimension is at most $R=kb^2$. Every eigenvalue of its fusion matrix lies in $K$ and has all conjugates in $[0,R]$, by \eqref{eq:galindex}, the abelian Galois group and the spectral radius bound. There are at most $e=(R+1)^k$ distinct eigenvalues. Indeed the list of integer parts of the conjugates, taken in a fixed order of embeddings of $K$, distinguishes these algebraic integers, since otherwise their difference would have nonzero absolute norm less than one.

The matrix is diagonalizable. Thus the classes of the powers of $Y$ are spanned by the first $e$ powers, starting with the unit. Every simple of $\mathcal B$ occurs in these powers, hence in $Y^{\boxtimes(e-1)}$ since $Y$ contains the unit. Consequently $\operatorname{FPdim}\mathcal B\le R^{2(e-1)}$.

On $\mathcal E$ the spherical dimensions $d_j$ agree up to sign with the Frobenius--Perron dimensions $f_j$ \cite[proof of Proposition 3.5]{LiDim}. The signs multiply on all fusion summands by equality in the triangle inequality. Hence the subcategory $\mathcal E_+$ of positive sign has index at most two \cite[Corollary 4.28]{DGNO}. On it $S_{jo}/S_{0o}=f_j=d_j$. The centralizer criterion \cite[Proposition C.3]{DGNO}, applied to this entire subcategory, puts $o$ in $\mathcal E_+'$. Now \cite[Theorem 3.14]{DGNO} gives $\operatorname{FPdim}(\mathcal E_+')\le2\operatorname{FPdim}\mathcal B$.
\end{proof}

\begin{proof}[Proof of \cref{thm:onemin}]
Write $O_V$ for the simple module with label $o$ for $V$. It attains the minimum by \cref{lem:integralties} as in \cref{cor:lowfusion}. Now \eqref{eq:restrictedlead} gives $A_{\mathcal D}=m S_{0o}=m/\sqrt{F(V)}$, proving \eqref{eq:onemin}. When $\mathcal D$ is trivial, the full vector of leading coefficients is $m$ times column $o$, cf.\ \cite[Lemma 3.4 and Proposition 3.5]{GJ} in the self-contragredient case.

To reduce \textup{(2)} to \textup{(1)}, use \cref{cor:locdims}. Indeed $A_{\mathcal D}$ is an average of $u_X/f_X$ with weights $f_X^2/b_{\mathcal D}$. The conjugates of the weights are nonnegative and still sum to one, since the $f_X$ are totally real. Thus $A_{\mathcal D}\ge l$ and $|\gamma(A_{\mathcal D})|\le H$ independently of the number of summands.

Return to $U$ as in \eqref{eq:correction}. In the notation of \cref{thm:regverlinde,prop:weakreg},
\[
                     F(U)=d^2 F(V)=(dm)^2/A_{\mathcal D}^2 .
\]
The integer $dm$ cancels in $F(U)/\gamma(F(U))$, so the bound on $|\gamma(A_{\mathcal D})|/A_{\mathcal D}$ suffices in \cref{lem:smallprimary} for $\operatorname{Rep}(U)$. Enlarge the resulting subcategory generated by the minimal primary $O_U$ of $U$ by adjoining $J$ if present. This at most doubles its Frobenius--Perron dimension, since all new simples are translates by $J$.

The label of $O_U$ occurs in one of the sums \eqref{eq:regtrace}. For $d=1$ this is immediate. For $d=2$ one has $S^U_{J,O_U}/S^U_{U,O_U}=1$ and $d_J=-1$, so $\mu_{O_U}=-1$. This is precisely the sector exhausted by the $KBX_i$. The column ratio formula following \eqref{eq:regP} shows that the corresponding column of $V$ gives the Frobenius--Perron character, so this sum gives the character of $O_V$. Its one or two terms have labels in the bounded subcategory.

Let $P\ge1$ bound the Frobenius--Perron dimension of that subcategory. Then the simple dimensions there are at most $\sqrt P$ and $m_{ii}\le P$ by \eqref{eq:fpchannels}. The minimum $h$ of $U$ occurs there by \cref{lem:minprimary}. For strongly rational $V$ take $U=V$, so even if only an upper bound on $c$ was given we have $c_{\rm eff}\le c+12(P-1)$ by \eqref{eq:minweight}. Use \eqref{eq:localcoeff} with $s=h$, $B=(P-1)/2-2h$, so $s+B/3\le(P-1)/6$. As $c_{\rm eff}(U)=c_{\rm eff}(V)$ this bounds $m$ effectively. The bound for $1/A_{\mathcal D}$ now gives one on $F(V)$, hence on the rank and fusion multiplicities. Apply \cref{thm:regular,cor:regularcandidates}.

A fixed vacuum character fixes $c_{\rm eff}$ and $A$ by inversion. The simple-current case takes $L=1$. The weakly integral assertion was proved in \cref{prop:tied}.
\end{proof}

\subsubsection{The contribution of the weakly integral subcategory}

The next result allows ties at the minimum. We need a line only at the label $o$, where the fusion eigenvalues give the Frobenius--Perron dimensions. For any regular VOA of CFT type write
\[
    E=\sum_{i\,:\,f_i^2\in\Z} f_i^2,\qquad D=F(V)/E,\qquad
    g=\max_\gamma\sqrt{F(V)/\gamma(F(V))}.
\]
Thus $E$ is the dimension of the largest weakly integral fusion subcategory. Indeed the argument at the end of the proof of \cref{lem:integralties} applies to words in all the indicated simples, and every simple of a weakly integral fusion category has integral squared dimension \cite[Lemma 6.4]{DLN}.

\begin{proposition}\label[proposition]{prop:weakindex}
Let $V$ be a regular VOA of CFT type. Suppose that the lowest space of the simple module $O$ with label $o$ is a line. This holds in particular for strongly rational $V$ with pseudo-unitary module category. Write $m_i=\dim M^i_{h_{\min}}$, $u=Sm$, $A=u_0$, and let $n$ be the common denominator in \cref{prop:tied}. Then
\begin{align}
        \sum_i m_i^2&\le D, &
        r(V)&\le K(n)^{c_{\rm eff}}D,                 \label{eq:weakrank}\\
        u_i&\le \frac{D f_i}{\sqrt{F(V)}}, &
        E&\le \min\{A^{-2},K(n)^{c_{\rm eff}}\}D .    \label{eq:weaksize}
\end{align}
If $D>1$ then $\sum_i m_i^2<D$. Upper bounds on $c_{\rm eff}$, $1/A$ and $g$ therefore suffice for finiteness up to isomorphism. The same holds if the number of distinct lowest weights modulo $\Z$ replaces $1/A$. For strongly rational VOAs in both criteria one may use $c$ in place of $c_{\rm eff}$. In either case we obtain a computable bound on $F(V)$ for rational inputs. One may replace the bound on $g$ by the condition that $F(V)$ be a rational multiple of a prescribed positive algebraic number.
\end{proposition}

\begin{proof}
The assertion about pseudo-unitarity follows from the proof of \cref{prop:weakint}. We will apply \cref{prop:projectrank} with a subcategory obtained from the strongly rational $U$ of \eqref{eq:correction}.

\emph{Choose the subcategory on $U$.}
Let $\mathcal E_U$ be its largest weakly integral fusion subcategory and $\mathcal B_U$ the centralizer of $\mathcal E_U$. By \cite[proof of Lemma 3.4(i) and Propositions 3.5--3.6]{LiDim}, the simple labels $Y$ of $\mathcal E_U$ correspond bijectively to the columns in $J(\mathcal B_U)$ by
\[
   Y\longmapsto Z=Y O_U,\qquad
   F(U)|S^U_{U,Z}|^2=(\operatorname{FPdim}_U Y)^2 .
\]
Here $O_U$ gives the positive dimension character. These columns are precisely those for which $F(U)|S^U_{U,Z}|^2$ is rational. Indeed by \eqref{eq:galindex} this says that the column agrees with the positive character on every generator $Y_\gamma$ of $\mathcal B_U$, hence on all summands of their products by the triangle inequality.

\emph{Pass to the orbits for $V$.}
Use $\mathcal J,K,X_i,d$ from \cref{thm:regverlinde}. Call a label neutral if it centralizes $\mathcal J$. Since $\mathcal J\subseteq\mathcal E_U$, all labels of $\mathcal B_U$ are neutral. Their images under induction form a fusion subcategory $\mathcal B$ by \eqref{eq:reginduce}. The same formula gives $f_i=\operatorname{FPdim}_U X_i$ by uniqueness of the positive character. Thus $\operatorname{FPdim}\mathcal B\le\operatorname{FPdim}\mathcal B_U$, which is bounded effectively in terms of $g$ by \cref{lem:smallprimary} since $F(U)=d^2 F(V)$.

The column of $V$ indexed by $j$ uses the orbit of $KX_j$. By the column formula after \eqref{eq:regP},
\[
 j\in J(\mathcal B)\ \Longleftrightarrow\ KX_j\in J(\mathcal B_U),
 \qquad F(V)|S_{0j}|^2=F(U)|S^U_{U,KX_j}|^2 .
\]
Choose $KX_o=O_U$ as in the proof of \cref{thm:onemin}. Then $K^{-1}(Y O_U)=Y X_o$ is neutral exactly when $Y$ is, by multiplicativity of the double braiding with each simple current in $\mathcal J$. The bijection above commutes with tensoring by these currents. Restricting to neutral $Y$ and taking orbits therefore gives a bijection
\begin{equation}\label{eq:weakcolumns}
 \{i\mid f_i^2\in\Z\}\ \xrightarrow{\ M^i\mapsto M^i\boxtimes O\ }\
       J(\mathcal B)=\{j\mid F(V)|S_{0j}|^2\in\Q\}.
\end{equation}
Each product is simple by \eqref{eq:reginduce}, and the corresponding $j$ satisfies $F(V)|S_{0j}|^2=f_i^2$.

\emph{Apply the projection.}
Put $b=\operatorname{FPdim}\mathcal B$. For the matrix $R$ in the proof of \cref{prop:projectrank} with $\mathcal D=\mathcal B$, the vacuum diagonal entry gives
\[
         1=b\sum_{j\in J(\mathcal B)} |S_{0j}|^2=bE/F(V).
\]
Thus $b=D$. By \cref{lem:integralties} only $o$ contributes to the minimum on these columns. This proves \eqref{eq:weakrank} by \cref{prop:projectrank}. Also $Ru=D S e_o$, with $e_o$ the coordinate vector. Since $Ru\ge u$ entrywise, this gives the first inequality of \eqref{eq:weaksize}, hence $E\le D/A^2$.

Finally $D/\sqrt{F(V)}=(Ru)_0=\sum_{X\in\operatorname{Irr}\mathcal B} f_X u_X$ satisfies \eqref{eq:klingvaluation} since the $f_X$ are algebraic integers. Its square is $D/E$. All conjugates of $D/E$ are positive and at most $D/E$ since $E$ is rational and $D$ is a Frobenius--Perron dimension. Taking norms gives $D/E\ge K(n)^{-c_{\rm eff}}$, as required. Now use $F(V)=DE$, \cref{cor:regspectrum} for the alternative bound on $n$, and \cref{thm:regular}. For strongly rational $V$ a bound on $g$ bounds the dimension of the subcategory generated by $O$ by \cref{lem:smallprimary}, so we can bound $c_{\rm eff}-c$ by \eqref{eq:minweight} as in the proof of \cref{thm:onemin}. Rational factors cancel in the definition of $g$.
\end{proof}

\subsection{Four simple modules at one central charge}\label{sec:shiftfamily}

Dong and Mason \cite[Theorem 4.2]{DMShift} constructed infinitely many shifted holomorphic VOAs at a fixed central charge, allowing negative weights in the algebra. We keep CFT type by using a discriminant class with just one shortest representative.

\begin{lemma}\label[lemma]{lem:ternaryconstruction}
Let $s\ge9$ be an odd multiple of three. Take $l=3$ for $s\equiv1\bmod4$ and $l=5$ for $s\equiv3\bmod4$. There is a totally isotropic subspace $U$ of dimension $(s-l)/2$ for the dot product on $\mathbb F_3^s$ whose only words of full support are $\pm\mathbf1_s$, where $\mathbf1_s$ has every entry one.
\end{lemma}

\begin{proof}
We recall that nondegenerate symmetric forms over $\mathbb F_3$ are classified by dimension and determinant. Indeed one can diagonalize and replace two entries $-1,-1$ by $1,1$ using the sum and difference of the two basis vectors. In dimension at least three every such form has a nonzero isotropic vector, and a nondegenerate plane represents both nonzero scalars.

For odd $b\ge7$ we construct a space $P\subset\mathbb F_3^b$ of dimension $(b+1)/2$ on which the restricted form has rank four. Its only words with all coordinates nonzero are $\pm\mathbf 1_b$, and the image $v$ of $\mathbf 1_b$ modulo the radical is nonzero. At $b=7$ use the words
\[
        (x_0,x_1,-x_1-x_0,x_2,-x_2-x_0,x_3,-x_3-x_0).
\]
Their squared norm is $x_0^2-\sum_{i=1}^3(x_i-x_0)^2$, and full support requires $x_i=x_0\ne0$ for every $i$.

In the nondegenerate quotient of $P$, choose $u$ with $u^2=1$, $(u,v)=1$ and $u\ne v$. If $v^2=1$, add a nonzero isotropic vector in $v^\perp$ to $v$. If $v^2=-1$, add a vector of norm $-1$ in $v^\perp$ to $-v$. For isotropic $v$, add a suitable multiple of $v$ to a vector pairing to one with $v$. Denote by $\lambda(p)$ the pairing of the class of $p\in P$ with $u$. Replace $P$ by
\[
                \{(p,x,-x-\lambda(p))\mid p\in P,\ x\in\mathbb F_3\}.
\]
For full support one must have $p=\pm\mathbf 1_b$ and then $x=\lambda(p)=\pm1$ with matching sign. The new norm is
\[
                  p^2-\lambda(p)^2-(x-\lambda(p))^2 .
\]
Hence the nondegenerate quotient is $u^\perp$ in the old quotient plus a line of norm $-1$. Its determinant changes sign, and the new all-ones vector has nonzero class since $v-u\ne0$. This proves the induction.

Now take $b=s$. The determinant in rank four is $+1$ for $s\equiv1\bmod4$ and $-1$ for $s\equiv3\bmod4$. The all-ones vector is isotropic since $3\mid s$. Its image therefore belongs to a totally isotropic subspace of dimension two in the first case and one in the second. Indeed splitting off a hyperbolic plane through the given vector leaves a plane of the opposite determinant. Take $U$ to be the inverse image of the indicated subspace. Its dimension is $(s-3)/2$ or $(s-5)/2$, as required.
\end{proof}

\begin{proposition}\label[proposition]{prop:shiftfamily}
Let $b$ be a positive odd integer and $c\ge6$ an integer with $c\equiv-2b\bmod8$, or take $(c,b)=(-2,1)$. Then there is a non-self-contragredient regular VOA of CFT type with
\[
                      r(V)=4,\qquad c(V)=c,\qquad c_{\rm eff}(V)=c+3b .
\]
The simple modules can be labeled by $u\in\Z/4\Z$, with $0$ for the vacuum, so that fusion is addition and $\chi_0=\chi_2$. For each $c=6,10,14,\ldots$ infinitely many such VOAs have identical matrices on the complete one-point functions. For $c=6$ and $b=8j+1$, $j\ge0$, we have $c_{\rm eff}=24j+9$ and
\begin{equation}\label{eq:shiftmatrices}
 S_{uv}=\tfrac12 e^{-2\pi i(u-1)(v-1)/4},\qquad
 T_{uv}=\delta_{uv}e^{2\pi i((u-1)^2-3)/8}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{An odd unimodular lattice.}
It suffices to treat the first allowed charge for each $b$, since tensoring with $V_{E_8}$ increases both charges by eight. For $b=1$ take $M=\Z$ with $w=1$ of norm one and $c=-2$. For odd $b\ge3$ put $s=3b$ and use the following table, where $N=c+3b$ and $l$ is the dimension of the discriminant group of $Q$ over $\mathbb F_3$.
\[
\begin{array}{c|rrrl}
  b\bmod4 & c & N & l & Q\\ \hline
    1&6 &s+6 &5 &\sqrt3\,E_6^*\\
    3&10&s+10&3 &E_6\oplus A_2^2
\end{array}
\]
Use the ternary space $U$ of \cref{lem:ternaryconstruction}. Indeed $s=3b\equiv-b\bmod4$, so the two choices of $l$ agree. It is totally isotropic for the dot product and has odd dimension $(s-l)/2$. Its only words of full support are $\pm\mathbf 1_s$.

Start with the orthogonal sum $R=(\sqrt3\,\Z)^s$ and take the integral overlattice
\[
           R_U=\{x/\sqrt3\mid x\in\Z^s,\ x\bmod 3\in U\}.
\]
On discriminant groups of exponent three we use here the \emph{bilinear} form $3(x,y)\bmod 3$ on representatives in the dual. For $R_U$ this is the dot product on $U^\perp/U$, of dimension $l$ and determinant $(-1)^{\dim U}=-1$ by splitting off hyperbolic planes. For $Q=\sqrt3\,E_6^*$ the discriminant group is $E_6/3E_6^*$ with the root pairing modulo three. The $E_6$ Cartan matrix has determinant three. Deleting the end of a length-two arm gives a $D_5$ minor of determinant four, so the five remaining simple roots give a basis of the quotient and its form has determinant one in $\mathbb F_3$. Also $Q$ is integral since $3E_6^*\subset E_6$, and it is even since $3x^2=(3y)^2\in2\Z$ for $x=\sqrt3\,y$ with $y\in E_6^*$. For the other choice of $Q$ the three diagonal entries are $1,2,2$, using the dual vectors of squared norms $4/3,2/3,2/3$. Again the determinant is one. Hence the two bilinear forms are negatives of each other up to isometry. The inverse image of the graph of an anti-isometry in $R_U^*\oplus Q^*$ gives an integral unimodular lattice $M$ of rank $N$. Indeed its index over $R_U\oplus Q$ is $3^l$ and the latter determinant is $3^{2l}$. It is odd since $R$ contains vectors of norm three.

\emph{A unique shortest representative.}
The vector
\[
              w=(\mathbf 1_s/\sqrt3,0)\in R_U\oplus Q
\]
is characteristic in $M$, that is, $(w,x)\equiv x^2\bmod 2$ for all $x\in M$, where $x^2=(x,x)$. This holds on $R\oplus Q$ since $Q$ is even. It extends to $M$ since the index is odd. Every characteristic vector of $M$ has first $s$ coordinates odd multiples of $1/\sqrt3$, by pairing with the displayed generators of $R$. Thus its squared norm is at least $s/3$. Equality requires that the last component vanish and that the first $s$ signs give a word of $U$ by the graph construction. The only possibilities are $\pm w$.

This conclusion holds also for the indicated $M,w$ at $b=1$, with $N=1$. Let $L=\{x\in M\mid x^2\in2\Z\}$ and $\xi=w/2$. Then $\det L=4$ and $\xi\in L^*$. Since $w^2=b$ is odd, $2\xi\notin L$ and $4\xi\in L$. Thus $\xi+L$ generates $L^*/L$. Each $w+2x$ for $x\in L$ is characteristic. The vector $-w$ is excluded from $w+2L$ since $w\notin L$. Consequently $\xi$ is the unique shortest vector of $\xi+L$. In particular,
\[
                  x^2/2-(\xi,x)>0\qquad(0\ne x\in L).
\]

\emph{The shift.}
Take $V$ to be the lattice VOA $V_L$ with conformal vector $\omega_L+T\xi$, identifying $\xi$ with the corresponding Heisenberg state. The last strict inequality gives CFT type, since the left side is the integral weight of the momentum ground state and oscillators add nonnegative integers. Regularity and the parametrization of simple modules by $L^*/L$ follow from \cite[Theorems 3.1 and 4.1]{DMShift}. The fusion rule for the unshifted lattice VOA is addition in this group \cite[Example 2.4]{MR}. The fields on the same weak modules satisfy the same intertwining operator identities after the shift, since the products and translation are unchanged.

The central charge is $N-12\xi^2=N-3b=c$. Completing the square in $p^2/2-(\xi,p)$ for $p\in L^*$ shows that the least weight over all modules is $-\xi^2/2$, attained at $p=\xi$. Thus $c_{\rm eff}=N$, distinguishing the examples. The new $L(1)$ takes $\xi$ to $-2\xi^2\vac\ne0$, excluding self-contragredience by invariance.

The same completion of the square gives the character on the module of momenta $u\xi+L$ as
\[
      \chi_u(\tau)=\frac{\Theta_{(u-1)\xi+L}(\tau)}{\eta(\tau)^N},
      \qquad \Theta_{y+L}(\tau)=\sum_{p\in y+L}q^{p^2/2}.
\]
Here $\xi^2=b/4$. Thus $T_{uu}=\exp(2\pi i((u-1)^2 b/8-N/24))$ and $\chi_0=\chi_2$ by negation. If we have tensored with copies of $V_{E_8}$, increase $N$ accordingly and include these lattice factors in $L$.

To identify $S$ on the complete traces, use \eqref{eq:correction} with $a=-\xi$. Thus $\sigma=1$, $U$ is the unshifted lattice VOA and $K$ translates the momentum by $-\xi$, as follows from the zero modes of the Heisenberg states under $\Delta(-\xi,z)$. For $U$ consider
\[
      \frac1{\eta(\tau)^N}\sum_{p\in u\xi+L}
                 e^{2\pi i z(\xi,p)}q^{p^2/2}.
\]
Poisson summation at $(z/\tau,-1/\tau)$ gives the Fourier matrix with $(u,v)$-entry $\tfrac12 e^{-2\pi i b u v/4}$ and the common factor $e^{\pi i z^2\xi^2/\tau}$. Evaluation and differentiation in $z$ at zero therefore give the required laws in bracket weights zero and one, for $\vac$ and $\xi$. These insertions suffice to determine the entire matrix. For $U$ the three different theta series are independent by their distinct exponents modulo $\Z$. Thus the vacuum columns, as $\tau$ varies, span the hyperplane of vectors with entries $1$ and $3$ equal. The normalized derivatives $(2\pi i)^{-1}\partial_z$ at $z=0$ vanish at labels $0,2$ and are opposite at $1,3$. The entry at $1$ is nonzero since its first coefficient is $(\xi,\xi)=b/4$ by uniqueness of the shortest representative of $\xi+L$. This gives the missing direction.

Apply the permutation $u\mapsto u-1$ in \eqref{eq:regP}. In the shifted grading the corresponding bracket weight-one insertion is $\xi-\xi^2\vac$, and it separates labels $0$ and $2$ even though their characters agree. With $c$ fixed, increasing $b$ by eight increases $N$ by $24$, so preserves both matrices. The resulting VOAs are pairwise nonisomorphic by their effective central charges. For $c=6$ and $b=8j+1$ we obtain \eqref{eq:shiftmatrices}.
\end{proof}
\section{Complete reducibility for arbitrary twists}\label{sec:twregular}

The results of \cref{sec:gaps} apply to arbitrary twists. We now prove complete reducibility for regular VOAs and count the simple twisted modules. The grading operator need not act semisimply on them.

\begin{lemma}\label[lemma]{lem:twsemisimple}
Let $V$ be a simple $C_2$-cofinite VOA of CFT type and $M$ a simple weak $g$-twisted module for any automorphism $g=\sigma e^{-2\pi i\mathcal N}$. Then $L(0)$ is diagonalizable on $M$ if and only if $g$ is semisimple on $V$.
\end{lemma}
\begin{proof}
By \cref{thm:twbottom} there is an eigenvector, which generates $M$. For a homogeneous $\sigma$-eigenvector $a$ and $L(0)v=\lambda v$ the commutator in \cref{sec:gaps} gives
\[
 (L(0)-\lambda-d(a,p))^j a_pv=(-1)^j(\mathcal N^j a)_p v.
\]
If $\mathcal N=0$, the eigenvectors span a submodule. Conversely, if $L(0)$ is diagonalizable then the left side vanishes for $j=1$ since it vanishes for large $j$. Thus every field of an element of $\mathcal N V$ is zero, including its logarithmic coefficients. The kernel of the twisted field map is an ideal by the product identity and does not contain the vacuum. Simplicity gives $\mathcal N=0$.
\end{proof}

\begin{theorem}\label{thm:twregular}
Let $V$ be a regular VOA of CFT type and $g$ any automorphism. Every weak $g$-twisted module is a direct sum of simple weak $g$-twisted modules. The number of isomorphism classes of simple weak $g$-twisted modules is
\[
       |\mathcal S_g|=\#\{[M]\in\operatorname{Irr}(V):M\circ g\simeq M\}.
\]
Here $\mathcal S_g$ denotes the set of these twisted isomorphism classes. It is nonempty since $V\circ g\simeq V$. Every simple weak $g$-twisted module is a grading-restricted generalized module. On each such module $L(0)$ acts semisimply if and only if $g$ is semisimple on $V$.
\end{theorem}

We give the change of fields used in the proof. This is Li's construction \cite[Proposition 3.19]{LiPseudo}. Compare Huang and Sadowski \cite[Theorems 4.1 and 4.8]{HuSad} for generalized twisted modules, with the inverse convention for monodromy. For weak modules we do not require $L(1)t=0$.

\begin{lemma}\label[lemma]{lem:weakdelta}
Let $V$ be of CFT type, $\tau\in\Aut(V)$ and $t\in V_1$ with $\tau t=t$. An equivalence from weak $\tau$-twisted modules to weak $\tau e^{2\pi i t_0}$-twisted modules is given by
\[
     \widetilde Y(a,z)=Y^\tau(\Delta(t,z)a,z),\qquad
     \Delta(t,z)=z^{t_0}\exp\left(\sum_{j\ge1}
                             \frac{(-1)^{j-1}}{j}t_j z^{-j}\right).
\]
\end{lemma}

\begin{proof}
The $t_j$ for $j\ge0$ commute since $t_0t=0$, $t_1t\in\C\vac$ and $t_jt=0$ for $j>1$. The positive modes lower weights and $t_0$ is locally finite. Thus $\Delta(t,z)a$ is a finite sum of complex powers times polynomials in $\log z$ with state coefficients. For $A(z)=(\log z)t_0+\sum_{j\ge1}(-1)^{j-1}t_j z^{-j}/j$, the mode commutator gives $[A(z),Y(a,x)]=Y(A(z+x)a,x)$ by Taylor expansion of $\log(z+x)$. Exponentiation gives
\begin{equation}\label{eq:weakdelta}
 \Delta(t,z)Y(a,x)b=Y(\Delta(t,z+x)a,x)\Delta(t,z)b .
\end{equation}
One can first exponentiate with a formal scalar parameter and then set it to one coefficientwise, since only finitely many weights occur at each power of $x$ and the matrix exponentials are entire.

The new fields preserve the vacuum and are local by finiteness. One circuit in $z$ adds the factor $e^{2\pi i t_0}$, giving the asserted equivariance. For the product identity, multiplying two local fields by scalars $f(z),l(z)$ replaces their $n$-th product by
\[
       \sum_{j\ge0}\frac{(\partial_z^j f)(z)}{j!}l(z)
                    \big(Y^\tau(a,z)_{(n+j)}Y^\tau(b,z)\big)
\]
by the Leibniz rule in \cite[(3.2)]{BakTw}, differentiating also $\log z$. Thus the new $n$-th product is obtained by applying $Y^\tau(\,\cdot\,,z)$ to the coefficient of $x^{-n-1}$ on the right of \eqref{eq:weakdelta}. The left side gives $\widetilde Y(a_n b,z)$, as required. Maps are unchanged and $-t$ gives the inverse.
\end{proof}

\begin{proof}[Proof of \cref{thm:twregular}]
First take a finite-order automorphism $\gamma$. The fixed-point algebra $V^{\langle\gamma\rangle}$ is regular by \cite[Theorem 1.1]{SY}. Restrict a weak $\gamma$-twisted module to it and take a simple summand $P$ and a nonzero weight vector $v\in P$ of weight $\lambda$. By \eqref{eq:singlemode} the twisted submodule $U$ generated by $v$ is spanned by single modes on $v$. Thus the sum of its weight spaces in $\lambda+\Z$ is precisely $P$, since the modes returning to this coset are the invariant ones.

We show that every nonzero submodule of $U$ meets $P$. First, for any nonzero state $a\in V$ and nonzero vector $w\in U$ we have $Y^\gamma(a,z)w\ne0$. Otherwise locality gives
\[
          (z-x)^k Y^\gamma(a,z)Y^\gamma(b,x)w=0
\]
for each $b$ and some $k$. Cancel the factor by expanding first in $x/z$. Thus $Y^\gamma(a,z)$ kills the submodule generated by $w$. The kernel of the field map on this nonzero submodule is an ideal of $V$, a contradiction.

Take a nonzero weight vector $w$ of weight $\mu$ in the submodule. Put $\eta=\mu-\lambda+\Z$, of finite order $d$ in $\Q/\Z$. By the single-mode spanning of $U$ some homogeneous eigenstate $a$ has mode degrees in $\eta$. Apply modes of this same $a$ successively to $w$, choosing a nonzero output each time as just proved. After $d-1$ steps the weight is in $\lambda+\Z$, so the resulting nonzero vector lies in $P$. This includes $d=1$.

Since $P$ is simple and contains the generator, $U$ is simple. Such submodules span the original module, proving complete reducibility. By \cref{thm:twbottom,lem:twsemisimple} the simples are ordinary for this finite-order twist, so $V$ is $\gamma$-rational. The count follows from \cite[Theorem 10.2]{DLM}.

For general $g$, the eigenvalues of $\sigma$ generate a finitely generated subgroup $\Gamma$ of $\C^\times$, since $V$ has a finite homogeneous set of $\sigma$-eigenvectors strongly generating it. Split off the torsion and choose logarithms on a free basis, writing
\[
     \xi=\zeta(\xi)e^{2\pi i l(\xi)}\qquad(\xi\in\Gamma)
\]
with $\zeta$ a character of finite order and $l:\Gamma\to\C$ additive. On the $\xi$-eigenspace let $\gamma$ act by $\zeta(\xi)$ and $A$ by $l(\xi)$. Multiplicativity of eigenvalues makes $\gamma$ a finite-order automorphism and $A$ a derivation. By \cite[Theorem 1.1(1)]{Han}, $A-\mathcal N=t_0$ for a unique $t\in V_1$. Since $\gamma$ commutes with both derivations, $(\gamma t)_0=t_0$. Thus $\gamma t=t$ by uniqueness, and $g=\gamma e^{2\pi i t_0}$. Apply \cref{lem:weakdelta}. The exponential factor fixes every class of ordinary $V$-modules since it is implemented by $e^{2\pi i t_0}$ on their finite-dimensional weight spaces. This proves the count, with the vacuum module among the fixed classes. The last assertions follow from \cref{thm:twbottom,lem:twsemisimple}.
\end{proof}

\subsection{The minimum weight in finite twisted sectors}\label{sec:twistedmin}

For a strongly rational holomorphic VOA, M\"oller \cite[Theorem 1.4]{MoPos} proved nonnegativity of the lowest weight in a nonidentity finite twisted sector, with a one-dimensional lowest space in case of equality. Dong, Sun and Wang \cite[Corollary 5.5]{DSW} proved the strict inequality conjectured in \cite[Conjecture 1.1]{MoPos} by applying positivity for simple currents to cyclic fixed points. We allow several untwisted modules and compare with the least of their lowest weights, which can be negative. We keep the CFT type assumption throughout, as distinct from the setting of \cite[Conjecture 2.2]{MoPos}.

\begin{theorem}\label{thm:twistedmin}
Let $W$ be a regular VOA of CFT type, $G$ a finite group of automorphisms, and $h$ the minimum of the lowest weights of the simple untwisted $W$-modules. For $g\in G$ write $\mathcal S_g$ for the simple $g$-twisted modules up to isomorphism and set
\[
                         s(g)=\sum_{M\in\mathcal S_g}(\dim M_h)^2 .
\]
Every weight of every $M\in\mathcal S_g$ is at least $h$. The class function $s$ is strictly positive definite, that is, $(s(a^{-1}b))_{a,b\in G}$ is positive definite. In particular
\begin{equation}\label{eq:twistedmin}
                   s(g)<s(1)\qquad (g\ne1).
\end{equation}
The same positive definiteness and strict inequality hold with $s$ replaced by
\[
         s_{x,y}(g)=\sum_{M\in\mathcal S_g} t_x(M)t_y(M),
    \qquad
    t_x(M)=
    \begin{cases}
       \tr_M e^{-2\pi x(L(0)-c(W)/24)} & (0<x<\infty),\\
       \dim M_h & (x=\infty),
    \end{cases}
\]
for arbitrary $x,y\in(0,\infty]$.
\end{theorem}

\begin{corollary}\label[corollary]{cor:posorb}
Let $W$ be a regular VOA of CFT type with a unique simple module $M$ attaining the minimum $h$. Assume $\dim M_h=1$. For every nonidentity finite-order automorphism all simple twisted modules have lowest weights strictly greater than $h$. For every finite $G\le\Aut(W)$ the fixed-point algebra also has a unique minimizing simple module with a line at the same minimum. In particular a strongly rational $W$ is positive if and only if $W^G$ is positive.
\end{corollary}

We give a fusion ring argument. In a complexified fusion ring use the involution $*$ given by duality and conjugation of coefficients. Write $\tau$ for the coefficient of the unit. In the regular representation with orthonormal simple classes, $*$ acts by taking adjoints and $\tau$ is a faithful trace since $\tau(XX^*)$ is the sum of the squared absolute values of the coefficients of $X$. Write $X>0$ for positive definite left multiplication. A unital homomorphism respecting $*$ preserves this property. Indeed a positive definite matrix in the ring has a positive square root and inverse in the ring by polynomial interpolation.

\begin{lemma}\label[lemma]{lem:gradepositive}
In a fusion ring graded by a finite group $G$ let $X=\sum_g X_g$, $Y=\sum_g Y_g$ be the decompositions by degree. Suppose that for some $Z$ in the neutral component, invertible in the complexified fusion ring,
\[
                         XZ^*>0,\qquad YZ^{-1}>0 .
\]
If $s(g)=\tau(X_gY_g^*)$ is a class function, it is strictly positive definite.
\end{lemma}

\begin{proof}
Put $A=XZ^*$ and $B=YZ^{-1}$. Since $B=B^*$, we have $Z^*B=Y^*$. Thus
\[
                   s(g)=\tau(X_gY^*)=\tau(A_g B).
\]
The map $R\mapsto (R_{a^{-1}b})_{a,b\in G}$ is a unital $*$-homomorphism into matrices over the fusion ring. Indeed the paths $a,b,c$ in a matrix product run through the factorizations $a^{-1}c=(a^{-1}b)(b^{-1}c)$. Hence $(A_{a^{-1}b})$ is positive definite. For any nonzero complex vector $v$ so is its compression $C=\sum_{a,b}\overline v_a v_b A_{a^{-1}b}$. The required quadratic form is
\[
          \sum_{a,b}\overline v_a v_b\,s(a^{-1}b)
                         =\tau(B^{1/2}CB^{1/2})>0 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:twistedmin}]
Put $U=W^G$. It is regular by \cite[Theorem 1.1]{SY}. As a $U$-module $W$ is a finite sum of simples, since each multiplicity is bounded by the dimension in the corresponding lowest weight. Thus $c_{\rm eff}(U)=c_{\rm eff}(W)$ by \eqref{eq:effgrowth}. The conformal vector is common, so $h_{\min}(U)=h$. Restriction to $U$ proves the assertion about all twisted weights.

\emph{Induction and the positive column.}
Let $\mathcal C=\operatorname{Rep}(U)$ and let $\mathcal D$ be the category of modules over the algebra object $W$ in $\mathcal C$. This is a fusion category. The algebra is connected \'etale by the proof of \cref{prop:interregular} below, and one can use \cite[Section 3.3]{DMNO}. By \cite[Theorems 4.14, 4.15 and 4.17]{McCross} it is graded by $G$ with simple classes in degree $g$ given by $\mathcal S_{g^{-1}}$, and induction identifies $\mathcal C$ with its equivariantization. The inverse accounts for \cite[Definition 4.6]{McCross}, where $Y(gv,e^{2\pi i}z)=Y(v,z)$, whereas \cref{sec:gaps} uses $Y(v,e^{2\pi i}z)=Y(gv,z)$. Here $W$ is simple and all modules in question restrict to the vertex tensor category of $U$ by \cref{thm:twregular,cor:regcat}. We use the free module functor $F:\mathcal C\to\mathcal D$, which is tensor, in particular inducing a unital $*$-homomorphism. The forgetful functor in its adjunction is restriction to $U$. The image of a simple under $F$ is supported on one conjugacy class of degrees, since the sum over any one such class is an equivariant summand.

Let $B_{ij}$ be the multiplicity of $U^i$ in the restriction of an untwisted simple $W^j$. Then
\[
                          S_U B=B S_W .
\]
Indeed insertion of any state of $U$ gives the same equality of traces before transformation. Apply inversion in the common bracket grading and use \cref{lem:traceweight} on the complete $U$-traces. For the two positive columns $o_U,o_W$ of \cref{lem:integralties} we get
\[
        B_{o_U,o_W}=(S_U e_{o_U})^* B(S_W e_{o_W})>0 .
\]
Here $e_i$ is a coordinate vector. By adjunction $F(O_U)$ contains the untwisted simple $O_W$. Its supporting conjugacy class is therefore $\{1_G\}$, so $F(O_U)$ lies entirely in the neutral component.

\emph{Two positive elements.}
In the complexified fusion ring of $\mathcal C$ put
\[
                    P_x=\sum_i t_x(U^i)[U^i].
\]
The column $S_U(t_x(U^i))_i$ is strictly positive by the character transformation for finite $x$ and by \eqref{eq:effgrowth} for $x=\infty$. Hence $P_x O_U^*>0$ and $P_x O_U^{-1}>0$ for every $x$, where $O_U^{-1}$ denotes the inverse of its class in the complexified ring. Indeed the Verlinde eigenvalues of $O_U$ are nonzero, and those of these two products are respectively
\[
        \frac{(S_U t_x)_j(S_U)_{o_U j}}{|(S_U)_{0j}|^2},
                  \qquad \frac{(S_U t_x)_j}{(S_U)_{o_U j}} .
\]
By adjunction the coefficient at a simple $M$ of $F(P_x)$ is exactly $t_x(M)$, including when $x=\infty$. These coefficients are preserved by transport of twisted modules under $G$. Apply \cref{lem:gradepositive} to $F(P_x),F(P_y),F(O_U)$, where $F(O_U)$ is invertible in the neutral component. Indeed its inverse is a polynomial in $F(O_U)$ since the constant term of its minimal polynomial is nonzero. This proves strict positive definiteness for $g\mapsto s_{x,y}(g^{-1})$ and thus, by transposition, for $s_{x,y}$. Its principal matrix on $1,g$ gives strict inequality.
\end{proof}

\begin{proof}[Proof of \cref{cor:posorb}]
Here $s(1)=1$, so $s(g)=0$ for $g\ne1$. In the preceding notation $F(P_\infty)$ is a single simple class with coefficient one. Since $P_\infty$ is a nonnegative integral sum and $F$ kills no simple, $P_\infty$ itself is a single simple class with coefficient one. For strongly rational $W$ the fixed points are strongly rational, since the invariant form restricts nondegenerately by averaging. Positivity is the case $h=0$ of the line and uniqueness condition. Conversely if $U$ is positive, restriction gives nonnegative weights on all simple $W$-modules, and only $W$ can contain the vacuum $U$-module by adjunction.
\end{proof}

\begin{corollary}\label[corollary]{cor:groundunit}
Let $W$ be a regular VOA of CFT type with minimum weight $h$. Suppose that multiplication by
\[
             P_W=\sum_{M\in\mathcal S_1}(\dim M_h)[M]
\]
in the fusion ring of $W$ has determinant $\pm1$. For every nonidentity finite-order automorphism all simple twisted modules have lowest weight strictly greater than $h$. The test allows several untwisted contributions to $P_W$.
\end{corollary}

\begin{proof}
Use the cyclic group of the automorphism and the notation of the proof of \cref{thm:twistedmin}. In the graded ring put $X=F(P_\infty)$ and $Z=F(O_U)$. The neutral component of $X$ is $P_W$. The positive definite element $X Z^*$ has neutral component $P_W Z^*$, itself positive definite since its matrix keeps exactly the diagonal blocks for the grading. The element $P_W Z^*$ is central. Indeed the crossed braiding with a neutral object in the first position is an ordinary interchange \cite[Theorem 4.15]{McCross}. Hence
\[
                    X P_W^{-1}=(X Z^*)(P_W Z^*)^{-1}
\]
is positive definite. It is integral by hypothesis and its neutral component is the unit, so all diagonal entries are one. Positive definiteness forces every off-diagonal entry to vanish by integrality. Thus $X=P_W$, as claimed.
\end{proof}

\subsection{A quadratic bound for the level of a fixed-point algebra}

A cyclic grading gives a refinement of \cref{lem:twistlevel}. We keep $L(b)$ and $s(m)=|((\Z/m\Z)^\times)^2|$ from that lemma. For a rational $z$ write $\operatorname{den}(z)$ for its reduced positive denominator.

\begin{theorem}\label{thm:twistorder}
Let $W$ be a regular VOA of CFT type with $r$ simple modules and $g$ an automorphism of finite order $n$. Let $b_g$ be the number of distinct residues of $n h_M$ modulo $\Z$ as $M$ runs through the simple $g$-twisted modules of lowest weights $h_M$. Thus $b_g\le|\mathcal S_g|\le r$. For any weight $t$ in such a module put
\[
                  d=\operatorname{den}\big(n^2(t-c(W)/24)\big).
\]
Then $s(d)\le b_g$, so $d\le30 b_g^2$ and $d\mid L(b_g)$. In particular
\begin{equation}\label{eq:twistorder}
         n^2L(r)t\in\Z,\qquad
         t>h_{\min}(W)\ \Longrightarrow\
         t-h_{\min}(W)\ge\frac{1}{n^2L(r)} .
\end{equation}
For a finite group $G\le\Aut(W)$ of exponent $e$, the order of $T$ on the complete traces of $W^G$ divides $e^2 L(r)$. The representation has kernel containing $\Gamma(e^2 L(r))$.
\end{theorem}

\begin{proof}
\emph{Galois automorphisms preserving a degree.}
Take $U=W^{\langle g\rangle}$. The induction in the proof of \cref{thm:twistedmin} gives a cyclic grading of its fusion rules. Each simple $U$-module $i$ induces into a single degree since the group is abelian. Tensor products multiply degrees, and by adjunction the labels of degree $g^{-1}$ are precisely the constituents of the simple $g$-twisted modules.

Identify the cyclic group with the $n$-th roots of unity and write $\epsilon_i$ for the degree of $i$. Multiplying the fusion character $i\mapsto S_{i0}/S_{00}$ by $\epsilon_i$ gives another fusion character, say column $J$. By symmetry,
\[
               \frac{S_{Ji}}{S_{0i}}=a\epsilon_i,\qquad
                        a=\frac{S_{0J}}{S_{00}} .
\]
Unitarity gives $|a|=1$. The fusion matrix of $J$ has $n$-th power $a^n\id$ by \cref{thm:regverlinde}, so nonnegativity gives $a^n=1$. Thus any cyclotomic automorphism fixing the $n$-th roots preserves the degree of each label under its signed permutation. Indeed the signs cancel in the ratio when we apply the signed permutation to column $i$ using symmetry of $S$.

\emph{Counting the powers of one eigenvalue.}
Take a constituent in degree $g^{-1}$ with weight $t$. Its $T^n$-eigenvalue is $\xi=e^{2\pi i n(t-c(W)/24)}$, of order $D$, say. By \cref{thm:regverlinde} the powers $\xi^{u^2}$ for all units $u$ modulo $\operatorname{lcm}(D,n)$ congruent to $1$ modulo $n$ occur in this same degree. Indeed we can lift each unit to a unit modulo the least common multiple of $n$ and the order of $T$ for $U$. The corresponding Galois permutation preserves the degree by the preceding paragraph. All weights of a simple $g$-twisted module agree modulo $1/n$, so there are at most $b_g$ such powers.

We have $d=D/\gcd(D,n)$. The number of the indicated squares modulo $D$ is at least $s(d)$. To see this, work at a prime $p$ with $f=v_p(D)>0$ and $j=v_p(n)$. For $j=0$ we get $s(p^f)$, and for $j\ge f$ the required lower bound is one. For $0<j<f$ we square the subgroup of units congruent to $1$ modulo $p^j$. Its size is $p^{f-j}$. For odd $p$ squaring is bijective on it, and for $p=2$ the kernel has at most four elements. Thus the image has at least $s(p^{f-j})$ elements by \cref{lem:twistlevel}. At $p=2$ use $\max(1,2^{f-j}/4)$ for the lower bound. Multiply over the primes.

The numerical bounds now follow as in that lemma. Apply \cref{cor:regspectrum} to $W$ for the denominators of $c(W)/24$ and $h_{\min}(W)$. Finally every simple $W^G$-module occurs in some twisted sector since induction takes it to a nonzero object and restriction is right adjoint. Apply the cyclic bound to each such sector and use \cref{thm:regverlinde} for $W^G$.
\end{proof}

The quadratic dependence is necessary even for a fixed holomorphic VOA. In $V_{E_8}$ take a root $\alpha$ and $g=\exp(2\pi i\alpha_0/n)$ for $n\ge2$. Its order is $n$ since some lattice vector pairs to one with $\alpha$. By \cref{lem:weakdelta} the weights in the unique twisted simple are
\[
                  j+\tfrac12\|\beta+\alpha/n\|^2,
                  \qquad j\in\Z_{\ge0},\quad\beta\in E_8 .
\]
The minimum is $1/n^2$ by the minimum norm of the lattice and the triangle inequality. This proves sharpness of the power both for the denominator and for the gap. The level of the cyclic fixed points is a multiple of $n^2$, by taking the difference with the vacuum exponent.

\subsection{Real parts of weights for an arbitrary automorphism}

For $g\in\Aut(W)$ define $k$ and $Y_0$ on each generalized $\xi$-eigenspace of $g$ in $W$ by
\begin{equation}\label{eq:angle}
              k=\frac{\xi}{|\xi|}\id,\qquad
                Y_0=-\frac{\log|\xi|}{2\pi}\id .
\end{equation}
Products multiply generalized eigenvalues. Thus $k$ is an automorphism and $Y_0$ is a derivation, the zero mode of a unique $Y\in W_1$ by \cite[Theorem 1.1]{Han}. For $u,v\in W_1$ write $(u,v)_1\vac=u_1v$.

\begin{theorem}\label{thm:angle}
Let $W$ be a regular VOA of CFT type, $h$ its minimum untwisted conformal weight and $g$ any automorphism. The number $(Y,Y)_1$ of \eqref{eq:angle} is real and nonnegative, vanishing precisely when all eigenvalues of $g$ have modulus one. There is a bijection between the simple $g$-twisted and $k$-twisted modules such that for each corresponding pair $M,N$
\begin{equation}\label{eq:angleweights}
          \Re\operatorname{Spec}_M L(0)+\tfrac12(Y,Y)_1
                         =\operatorname{Spec}_N L(0)
\end{equation}
as multisets. Each weight on the left is counted with the dimension of its generalized weight space, adding multiplicities when different weights have the same real part. All numbers on the right are real and at least $h$.

Every weight on the right is strictly greater than $h$ if $k$ has infinite order. The same strict inequality holds for all $k\ne1$ if $\sum_{X\in\mathcal S_1}(\dim X_h)^2=1$ or the determinant condition of \cref{cor:groundunit} holds. For $k=1$ equality occurs in some simple module, even if $g$ has nontrivial unipotent part.
\end{theorem}

We will use the following trace calculation twice, here for the unipotent part and in \cref{lem:currentcut} for the torus. For $u\in W_1$ and $c=c(W)$,
\begin{equation}\label{eq:currentcut}
   \tr_W u_0^2 q^{L(0)-c/24}
       = Z_W(u[-1]u,\tau)+(E_2/12)(u,u)_1\chi_W .
\end{equation}
Indeed use the constant term calculation in \eqref{eq:hseries} and \eqref{eq:ope}, which needs only one-point convergence and ordinary homogeneity. Here $p(m)=m(u,u)_1\chi_W$ since $u_0u=0$. The constant of $y/(1-y)^2$ in $\log y$ is $-1/12$, and the last sum contributes the multiplier $(1-E_2)/12$. In particular $u$ need not be primary.

\begin{proof}
\emph{Writing the grading as a quadratic polynomial.}
Let $\gamma$ have finite order. Choose $t_1,\ldots,t_d\in W_1^\gamma$ whose zero modes commute, act semisimply with integral eigenvalues on $W$ and are linearly independent. For $z\in\C^d$ put
\[
    t(z)=\sum z_i t_i,\qquad Q_{ij}=(t_i,t_j)_1,\qquad
                    k(z)=\gamma\exp(2\pi i t(z)_0).
\]
Here and below $d=0$ is allowed. On a simple $\gamma$-twisted module $L$, transport the fields by \cref{lem:weakdelta}. Since $u_0\omega=0$, $u_1\omega=u$, $u_2\omega=-L(1)u$ for $u\in W_1$, the new grading is
\begin{equation}\label{eq:shiftgrade}
        L(0)+\sum z_i A_i+\tfrac12 z^{\mathsf T}Qz,\qquad
        A_i=(t_i)_0+\tfrac12 L(1)t_i ,
\end{equation}
identifying weight zero with scalars. The operators commute also on $L$, since $(t_i)_0t_j=0$ by the injectivity in \cite[Theorem 1.1]{Han}. Taking $z$ a coordinate vector gives the grading on another simple $\gamma$-twisted module. It is semisimple by \cref{thm:twregular}, so the $A_i$ are simultaneously diagonalizable on each weight space.

For a joint eigenvector, let $s$ be its original weight and $\lambda$ its column of $A_i$-eigenvalues. Its weight becomes
\begin{equation}\label{eq:chargepoly}
              p(z)=s+\lambda^{\mathsf T}z+\tfrac12 z^{\mathsf T}Qz .
\end{equation}
At rational points these values are rational, by restriction to a regular finite cyclic fixed-point algebra, and at least $h$ by \cref{thm:twistedmin}. Interpolation on a rational grid gives rational coefficients, and continuity gives $p\ge h$ on $\mathbb R^d$. In particular $Q$ is positive semidefinite. If $Qv=0$ for a real $v$, then every $\lambda^{\mathsf T}v=0$ by this lower bound on the line $\mathbb R v$. Thus $t(v)_0$ acts by a scalar on $L$. Commuting with the twisted fields shows that every field of $t(v)_0 W$ vanishes. The action is faithful by simplicity, as in \cref{lem:twsemisimple}. Independence gives $v=0$. Therefore $Q$ is positive definite. Any real point where $p=h$ must be $-Q^{-1}\lambda$, hence rational.

\emph{The unipotent part.}
Let $v\in W_1^\gamma$ have locally nilpotent zero mode on $W$ commuting with the $(t_i)_0$. We read the quadratic and linear terms of the grading change from traces.

First, adding $v$ to $u=0$ or $u=t_i$ leaves the left side of \eqref{eq:currentcut} unchanged. Indeed $v_0^2$ and $u_0v_0$ are nilpotent on each weight space of $W$. On the right, $u[-1]u$ has bracket weights among $0,1,2$. By \cref{thm:regverlinde,lem:separateE} the coefficient of $E_2$ is unchanged as well. Hence
\[
                    (v,v)_1=(v,t_i)_1=0 .
\]

Next, $v_0$ has just one eigenvalue $\lambda$ on $L$. Its generalized eigenspaces over all weights are submodules, by the zero-mode commutator and local nilpotence on $W$. Put $U=W^{\langle\gamma\rangle}$. By \eqref{eq:bracketweight} the state $\widehat v=v+\tfrac12 L(1)v$ has bracket weight one in $U$. Since $U$ is regular, $L$ restricts to a finite sum of simples. Indeed each simple with lowest weight $s$ occurs at most $\dim L_s$ times. Thus the function
\[
           Z_L(\widehat v,\tau)
                =\big(\lambda+\tfrac12 L(1)v\big)\chi_L(\tau)
\]
transforms with weight one on the left and weight zero on the right on a common congruence subgroup by \cref{thm:regverlinde}. It vanishes by \cref{lem:separateE}. The same calculation on $W$, where the eigenvalue is zero, gives $L(1)v=0$, hence $\lambda=0$. Thus adding $v$ to $t(z)$ in \eqref{eq:shiftgrade} adds only a commuting nilpotent on each weight space. This leaves the eigenvalues and their multiplicities unchanged.

\emph{An arbitrary twist.}
As in the proof of \cref{thm:twregular}, split the eigenvalue group as its torsion subgroup times a free abelian group with basis $\exp(2\pi i z_i)$. Take the torsion component for $\gamma$ and the integer coordinates for the derivations $(t_i)_0$. They are independent since the eigenvalues generate the group. Take $v_0=-\mathcal N$ for $g=\sigma e^{-2\pi i\mathcal N}$. All these derivations commute with one another and with $\gamma$, so their defining states are fixed by $\gamma$. Thus $g=k(z)\exp(2\pi i v_0)$. Write $z=x+iy$ with $x,y$ real. Now $k=k(x)$ and $Y=t(y)$. Transport the same simple $\gamma$-twisted module $L$ by $t(z)+v$ for $M$ and by $t(x)$ for $N$. The two equivalences of \cref{lem:weakdelta} give the bijection. Since $\Re p(x+iy)=p(x)-Q[y]/2$ with $Q[y]=y^{\mathsf T}Qy=(Y,Y)_1$, this proves \eqref{eq:angleweights}. Positive definiteness of $Q$ gives the assertion about vanishing. If $k$ has infinite order then $x$ cannot be rational, so the inequality is strict. For finite order use \cref{cor:posorb,cor:groundunit} and the definition of $h$ when $k=1$.
\end{proof}

\subsection{A finite list of formulas for all twisted characters}\label{sec:twistform}

Even for one lattice VOA the twisted characters form an infinite family. We give a uniform finiteness statement allowing the twist to vary. We use additive parameters $z_i\in\C$ for the torus coordinates $e^{2\pi i z_i}$. An integral shift of $z$ leaves the twist unchanged but may permute the simple modules. The elliptic translation law below gives a common period in each variable for the character of each individual module. Compare Krauel and Mason \cite[Theorem 1]{KMWeak}, \cite[Theorems 1.2 and 4.2]{KMJac} for Jacobi traces and the change of fields. Here we must bound the integral coordinates on the VOA and determine the possible quadratic forms without a list of the VOAs themselves.

Use $Q[u]=u^{\mathsf T}Qu$ and $q^a=\exp(2\pi i\tau a)$. A formula consists of a positive definite symmetric rational matrix $Q$ of size $d$, a lattice $\Lambda=D^{-1}\Z^d$ for a positive integer $D$, a positive integer $P$ with $PQ\Z^d\subset\Lambda$, and one Laurent series $C_\lambda$ in a fixed fractional power of $q$ for each $\lambda\in\Lambda/PQ\Z^d$. It gives the function
\begin{equation}\label{eq:twistform}
        \sum_{\lambda\in\Lambda/PQ\Z^d} C_\lambda(q)
        \sum_{a\in P\Z^d}
         q^{Q[Q^{-1}\lambda+a+z]/2},\qquad z\in\C^d .
\end{equation}
For $d=0$ the formula is a single series. The grading operator in the character includes the usual subtraction of $c/24$.

\begin{theorem}\label{thm:twistform}
Fix $C\in\Q_{\ge0}$ and $r\in\Z_{>0}$. For all regular VOAs $W$ of CFT type with $c_{\rm eff}\le C$ and at most $r$ simple modules one can compute the following data.
\begin{enumerate}
\item A finite list of tuples of formulas \eqref{eq:twistform} covering the characters of all simple weak $g$-twisted modules, for arbitrary $g\in\Aut(W)$. For each $W,g$ a single tuple evaluated at one common $z$ gives one character per simple isomorphism class, retaining repetitions. In every tuple on the list, all $C_\lambda$ have nonnegative integral coefficients and the sums in \eqref{eq:twistform} converge normally on $\HH\times\C^d$.
\item An integer $B$ such that if equality with $h_{\min}(W)$ occurs in \eqref{eq:angleweights}, then the order of $k$ in \eqref{eq:angle} divides $B$.
\end{enumerate}
The computation supplies the coefficients of candidate series to any prescribed order. We do not assert a test for realization of a tuple.
\end{theorem}

We begin by extracting the current form from a finite representation of the automorphism group.

\begin{lemma}\label[lemma]{lem:currentcut}
Under the bounds of \cref{thm:twistform} there is a computable $J$ such that for every $u\in W_1$, the scalar $(u,u)_1$ is determined linearly by
\[
                 \tr_{W_j}u_0^2,\qquad 0\le j\le J ,
\]
with computable coefficients depending only on $C,r,c(W)$.
\end{lemma}

\begin{proof}
Choose a common level $N\ge3$ by \cref{cor:regspectrum} and put $m=\lceil C/24\rceil$. The first term on the right of \eqref{eq:currentcut} has bracket weights among $0,1,2$. Its components and $\chi_W$ become holomorphic modular forms on $\Gamma(N)$ after multiplication by $\Delta^m$, by \cref{thm:regverlinde} and the bound at each cusp.

For $i=0,1,2$ use the proof of \cref{lem:cuspcompute} with $k=i$ to construct a finite-dimensional space $H_i$ containing the original components of weight $i$, before multiplication by $\Delta^m$. Include $\chi_W$ in this assertion for $i=0$. In the notation of that proof, with rows $v_1=(1,0)$ and $v_2=(0,1)$, take the span of the trial quotients
\[
        \frac{P(A_{v_1},A_{v_2})}{\Delta^m J_i L_{v_1}(A_{v_1})L_{v_2}(A_{v_2})},
        \qquad J_i=\begin{cases} B_{v_2} & i=1,\\ 1 & i=0,2.\end{cases}
\]
Use all the allowed monomials in the coefficients of $P$. These modular forms have computable expansions over a cyclotomic field. Clearing the common denominator reduces the basis calculation to the holomorphic order bound in that proof.

The space
\[
                H_0+H_1+H_2+(E_2/12)H_0
\]
is a direct sum by \cref{lem:separateE}. Increase the Fourier cutoff until the combined basis has full rank. This terminates by independence. Projection onto the last summand, division by $E_2/12$ and extraction of the coefficient at $-c/24$ give $(u,u)_1$ by CFT type. Take $J$ large enough for the finitely many possible $c$ from \cref{cor:regularcandidates}.
\end{proof}

\begin{lemma}\label[lemma]{lem:boundtorus}
Under the same bounds one may use decompositions
\[
             g=\gamma\exp(2\pi i(t(z)_0+v_0))
\]
as in the proof of \cref{thm:angle} with the order of $\gamma$ and the matrix $Q$ in computable finite sets. The angular part is $k=\gamma\exp(2\pi i t(\Re z)_0)$.
\end{lemma}

\begin{proof}
Take $K_*,N$ in \cref{thm:regshort} with $K_*\ge\max(J,1)$. This is allowed by increasing $H$ in \eqref{eq:barecut} and then using \eqref{eq:origcut}. The dimension through weight $N$ has a computable bound by \cref{cor:regularcandidates,lem:cuspcompute}.

Write $g=\sigma\exp(2\pi i v_0)$ with $\sigma$ semisimple and $v_0$ locally nilpotent. Choose a homogeneous eigenbasis of $\sigma$ through $N$, including the vacuum. The diagonal changes of basis preserving the data of \cref{thm:regshort} and commuting with $v_0$ form a diagonalizable algebraic group $D_0$ containing $\sigma$ on this truncation. Indeed its equations are
\[
             x_{\vac}=1,\qquad x_i x_j=x_l,\qquad x_i=x_j ,
\]
the last two types coming from nonzero product coefficients and nonzero matrix entries of $v_0$, respectively. There are only finitely many possible systems. Smith normal form gives a splitting into a finite group and a torus, together with the integer exponents of a basis of cocharacters of the torus on every coordinate. All these data run over computable finite lists.

The action through $K_*$ extends uniquely to $W$ by \cref{thm:regshort}. It is algebraic by \cref{cor:regshort}, since a faithful representation of a complex algebraic group identifies it with its image. It still commutes with $v_0$, by injectivity of restriction of the Lie algebra. Take the finite component of $\sigma$ for $\gamma$. From the cocharacters retain a maximal subset with independent differentials through $K_*$. They generate the image torus since the resulting connected subgroup has full dimension. Their infinitesimal actions are $(t_i)_0$ by \cite[Theorem 1.1]{Han}, with the normalization that a character $x^a$ has derivative $a$ at one. They commute with $v_0$ and are integral on the whole VOA. Write the torus component in these coordinates as $(e^{2\pi i z_i})_i$. The assertion about $k$ follows on every simultaneous eigenspace.

Finally \cref{lem:currentcut} on the $t_i$ and $t_i+t_j$ gives a finite list of $Q$ by polarization. The traces use only sums of squares of the integer exponents just bounded. Retain positive definite rational matrices, as justified by \eqref{eq:chargepoly}.
\end{proof}

\begin{proof}[Proof of \cref{thm:twistform}]
\emph{Bounded orders.}
For an automorphism $\delta$ of order $l$, $W^{\langle\delta\rangle}$ has the same effective central charge as $W$ and at most $l^2r$ simple modules. Indeed each simple in a sector for $\delta^i$ has restriction of length at most $l$. Under the equivariantization in the proof of \cref{thm:twistedmin}, the right adjoint of forgetting equivariance takes a simple to the sum of its $l$ translates with the permutation equivariance. This follows by projecting an equivariant map onto the identity summand, the other components being determined by equivariance. Since forgetting kills no nonzero object this bounds the length. All fixed-point simples occur and each sector has at most $r$ simples. Thus for bounded $l$ we have a computable finite list of possible twisted characters, using sums of at most $l$ characters from \cref{cor:regularcandidates}. To obtain full series, use truncations through the order required by \cref{lem:cuspcompute}. We can lengthen the truncations in \cref{cor:regularcandidates} to any prescribed order by the coefficient bounds in the proof of \cref{prop:effchars} for the summands. Solve the linear system, discarding inconsistent data. Every solution for actual data gives the required series by the order bound there.

\emph{Charges and equality.}
Use \cref{lem:boundtorus}. For $m=\ord\gamma$ let $D=2m^2 L(r)$ and take $\Lambda=D^{-1}\Z^d$. The polynomial \eqref{eq:chargepoly} has values in $(2/D)\Z$ on $\Z^d$ by \cref{thm:twistorder}, since the twist is then $\gamma$. First and second differences give
\[
                     \lambda\in\Lambda,\qquad
                     Q\Z^d\subset (2/D)\Z^d.
\]
Discard any proposed pair $(m,Q)$ failing the second inclusion. This ensures that the quotient in \eqref{eq:twistform} is defined even for candidates. Each possible $Q^{-1}\Lambda$ is contained in $b^{-1}\Z^d$ for a computable $b$. At equality $\Re z=-Q^{-1}\lambda$, so $k^{mb}=1$. Take the least common multiple over the finite list. This proves the second assertion.

\emph{Translation and interpolation.}
On a simple $\gamma$-twisted module $L$ write $L_{s,\lambda}$ for the joint spaces in \eqref{eq:chargepoly}. Under \cref{lem:weakdelta} with $t(a)$ for $a\in\Z^d$ the simultaneous labels become
\[
              (s+\lambda^{\mathsf T}a+Q[a]/2,\ \lambda+Qa).
\]
Indeed $\Delta(t(a),x)t_i=t_i+x^{-1}(Qa)_i\vac$. These changes of fields compose by addition since all nonnegative modes in their exponents commute. They permute the at most $r$ simple classes in the sector. Thus $a\in P\Z^d$, $P=r!$, preserves every class and hence the multiplicities under this translation. Completing the square gives \eqref{eq:twistform} with
\[
           C_\lambda(q)=
            \sum_s \dim L_{s,\lambda}\,
                  q^{s-c/24-Q[Q^{-1}\lambda]/2}.
\]
The expression is independent of the representative. The series converges normally on $\HH$ by comparison with the character of $L$, for each fixed representative. The theta sums converge normally on compact subsets by positive definiteness. This also proves convergence for arbitrary $z$ in the presence of the commuting nilpotent part, which leaves the trace unchanged.

To compute candidates for these finitely many series evaluate at $z=-Q^{-1}\mu$ for all representatives $\mu$. The automorphisms at which we evaluate are taken with $v=0$ and have order dividing $mb$. Write $H_\mu$ for the character at that point. Each $H_\mu$ belongs to the finite list for bounded orders computed above. The unknowns $C_\lambda$ enter linearly, with rows indexed by $\mu$ and columns by $\lambda$. The matrix of theta sums has constant term the identity, since an exponent vanishes precisely for $\lambda=\mu$ in the quotient, with one summand then contributing. The entries are computable series in a common fractional power of $q$, by positive definiteness. Invert over this power series ring and allow all choices of right-hand sides. The possible finite principal parts are known from the preceding computations.

An arbitrary choice of the $H_\mu$ need not come from a common sector. To ensure the coefficient and convergence assertions for every candidate, retain a proposed coefficient $a=[q^e]C_\lambda$ only if
\[
                  a\in\Z_{\ge0},\qquad a\le |[q^e]H_\lambda| ,
\]
and replace it by zero otherwise. This coefficientwise test is effective over the algebraic numbers. It makes no assertion that the modified series still solve the interpolation equations for an arbitrary choice of right-hand sides. It preserves every realized tuple since all theta coefficients at these points are nonnegative and the diagonal constant term is one. Each candidate $H_\lambda$ is holomorphic on $\HH$ and meromorphic at the cusp by construction. Its absolutely convergent Laurent expansion therefore gives a majorant for the modified series on compact subsets. Taking all choices simultaneously for the simple classes gives the required list.
\end{proof}

\begin{corollary}\label[corollary]{cor:heatall}
Let $W$ be a regular VOA of CFT type. For each semisimple automorphism $k\ne1$ with eigenvalues of modulus one,
\[
                  s_{x,y}(k)<s_{x,y}(1)
                      \qquad (0<x,y\le\infty)
\]
in the notation of \cref{thm:twistedmin}. For arbitrary $g$ and any simple $g$-twisted module $M$, let $d_M(R)$ count the weights with $\Re t+(Y,Y)_1/2\le h_{\min}(W)+R$, with generalized multiplicities as in \eqref{eq:angleweights}. For $R\ge0$ and $x>0$,
\[
             d_M(R)\le e^{2\pi x(R-c_{\rm eff}/24)}
                                   \sqrt{s_{x,x}(1)} .
\]
\end{corollary}

\begin{proof}
When either argument is infinite use \cref{thm:angle,thm:twistedmin}. Otherwise put $k$ in the compact abelian group generated by $\gamma$ and the real torus in the proof of \cref{thm:angle}. The function $s_{x,y}$ on this group is continuous by normal convergence of \eqref{eq:twistform}, applied separately on each translate of the torus. It is strictly positive definite on every finite subgroup. Any finite tuple of torsion points lies in one such subgroup. By density and continuity the matrices on arbitrary finite tuples are therefore positive semidefinite. If the value at $k$ equals the value at one, the rows indexed by $1,k$ in every such positive semidefinite matrix agree by the null vector criterion. Thus the value is the same on the closure of the powers of $k$. A nontrivial closed subgroup of a compact abelian Lie group contains a nonidentity torsion point, contradicting \cref{thm:twistedmin}. For the last assertion use \eqref{eq:angleweights} and keep the indicated terms in $t_x$ of the corresponding module. Each contributes at least $\exp(-2\pi x(R-c_{\rm eff}/24))$.
\end{proof}


\section{Higher Zhu algebras and truncation of modules}\label{sec:noethpaths}

The algebra on a finite set of consecutive levels will serve two purposes. We use its filtration to control the higher Zhu algebras, then its representations to test rationality. The second use will also require explicit equations, supplied in \cref{sec:arithmetic} in the $C_2$-cofinite case.

Let $V$ be a strongly finitely generated VOA of CFT type, $g$ an automorphism of finite order $t$, and $\Gamma=t^{-1}\Z_{\ge0}$. Choose a finite homogeneous strong generating set $X$ of positive-weight $g$-eigenvectors. Such a set exists by taking the eigencomponents of strong generators. The hypothesis on generators is equivalent to $C_1$-cofiniteness of the VOA, with
\[
 C_1(V)=TV+\operatorname{span}\{a_{-1}b:a,b\in V_{>0}\}
\]
as in \cite[(2.16) and Theorem 2.4]{NoethZ}. Liu proves left and right Noetherianity at level zero and under additional hypotheses at higher levels \cite[Theorems A and E]{NoethZ}. The next theorem proves the conjecture stated after Theorem E there. For the twisted higher Zhu algebras we use the circle product defined just before \cite[Remark 2.4]{DJrat}, with the eigenvalue convention of \cref{sec:gaps}.

\begin{theorem}\label{thm:noethzhu}
Let $V$ be a $C_1$-cofinite VOA of CFT type and $g$ an automorphism of order $t<\infty$. For all $k,l\in t^{-1}\Z_{\ge0}$ the following hold.
\begin{enumerate}
\item $A_{g,k}(V)$ is left and right Noetherian and finitely presented as an associative algebra. The Dong--Jiang bimodule $A_{g,k,l}(V)$ is finitely generated on each side.
\item All the $A_{g,k}(V)$ have the same Gelfand--Kirillov dimension, at most $\dim X_V^g$, where $X_V=\operatorname{Specm} R_V$ and $X_V^g$ is the fixed locus. In particular they are all finite dimensional if $A_g(V)$ is finite dimensional.
\end{enumerate}
\end{theorem}

\subsection{Paths between levels}

Use weak $g$-twisted modules graded by levels in $\Gamma$, so a mode of degree $d$ sends level $l$ to level $l+d$, with negative levels zero. Initial levels may vanish and the dimensions are unrestricted. This grading need not be the $L(0)$-grading. For $N\in\Gamma$ take vertices $l\in\Gamma$ through $N$ and arrows
\[
             a[k,l]=a_{\wt a+l-k-1}\colon l\longrightarrow k
                 \qquad(a\in X)
\]
whenever the index is allowed. Thus $ga=e^{-2\pi i(l-k)}a$. Set a disallowed mode equal to zero. Multiply paths by composition, with the right factor first, and denote the vertex idempotents by $e_l$. Write $P=P_{g,N}$ for the quotient of the path algebra by all relations holding on the truncations of the indicated modules to these levels. Filter by total letter weight, with the $e_l$ in degree zero. We distinguish this filtration from the \emph{mode degree} $k-l$.

\begin{lemma}\label[lemma]{lem:pathwords}
For the above $V,g,N$ the following hold.
\begin{enumerate}
\item Any product of modes between two of the levels is a sum of paths with the same endpoints, of total letter weight at most the sum of the state weights. The formula is independent of the module. The paths may be taken to lower the level first, preserve it, and then raise it.
\item There are canonical algebra and bimodule isomorphisms
\[
       e_l P e_l\simeq A_{g,l}(V),\qquad
       e_k P e_l\simeq A_{g,k,l}(V).
\]
For $g=1$ the second space also identifies with $A^\diamond_{k,l}(V)$ of \cite{LiBim}.
\item Every left $P$-module occurs as a truncation of a module generated by those levels. In any such graded weak module a $P$-submodule of the truncation generates a twisted submodule with precisely that truncation.
\end{enumerate}
\end{lemma}

\begin{proof}
The images of $X$ generate $R_V$, since negative strings reduce there to products with index $-1$ or to zero. Apply the sorting argument before \cref{lem:gaps} on the full module. At a given input level every expansion there terminates uniformly, since a mode lowering the level below zero vanishes. Thus the formulas do not depend on the module.

Order the modes to lower the level first, then preserve it and finally raise it. Intermediate levels may exceed $N$ during reordering, but a surviving ordered word stays between zero and the larger endpoint. This proves (1) and the assertion on generated submodules in (3).

For (2) use the induced module of the regular $A_{g,l}(V)$-module,
\[
           M_l=\bigoplus_{j\in\Gamma} A_{g,j,l}(V),
\]
from \cite[Proposition 5.4 and Theorem 5.12]{DJrat}. The universal property in Theorem~5.12 there applies to all inducing modules, including those that factor through a lower level. See also \cite[Proposition 5.4]{TwistedReg} for the relations of the bimodule. Its cyclic vector $u_l=[\vac]$ at level $l$ can be sent to any vector $v$ at that level in any graded weak module. Indeed $v\in\Omega_l$ and the map on the inducing module is $b\mapsto bv$. The resulting map preserves levels by the degrees of the modes. Thus $p\mapsto p u_l$ identifies $P e_l$ with the truncation of $M_l$. It is onto by (1), and injective since a path combination killing $u_l$ kills all such $v$. On level $l$ the zero modes act by left multiplication. Right multiplication on the column commutes with all fields and acts as prescribed on $u_l$. These are the asserted algebra and bimodule structures. For $g=1$ apply the same argument to \cite[Theorems 4.8 and 4.11 and Lemma 4.10]{LiBim}.

Finally present a $P$-module as a quotient of a sum of the columns $Pe_l$. In the corresponding sum of the $M_l$ divide out by the twisted submodule generated by the kernel. By the submodule assertion this gives exactly the desired truncation.
\end{proof}

Two inductions below use the same shift of levels. Put $\delta=1/t$, $I=Pe_0P$ and let $H_N$ act at level $j$ by $L(0)-j$. This is an element of $P$ by \cref{lem:pathwords}\textup{(1)} and is central by the mode degrees. For $N>0$ we have a filtered isomorphism
\begin{equation}\label{eq:bottomstep}
    P_{g,N}/I \simeq P_{g,N-\delta},\qquad H_N\longmapsto H_{N-\delta}-\delta .
\end{equation}
Shift the surviving vertices down by $\delta$, keeping the mode indices. This gives exactly the relations on the right. Indeed every graded module can be shifted up by $\delta$ with zero at the bottom. Conversely, by \cref{lem:pathwords}\textup{(3)}, the regular module of the quotient is a truncation with zero bottom level and hence shifts down. In both directions paths keep their letter weights. The formula for $H_N$ follows since the new level is $j-\delta$.

\subsection{The filtration by total letter weight}

\begin{proof}[Proof of \cref{thm:noethzhu}]
Write $G=\operatorname{gr}P$. For a homogeneous $g$-eigenvector $a$ let $z_a$ denote the symbol in filtration degree $\wt a$ of the sum of its zero modes over all levels. It is zero for a noninvariant vector. By \cref{lem:pathwords}\textup{(1)} and the commutator formula every $z_a$ is central in $G$. Indeed a zero mode preserves the level, so its commutator with an arrow uses just the two endpoints.

Let $S$ be the graded polynomial ring with one variable of weight $\wt a$ for each invariant letter $a$, acting by $z_a$. Ordered paths use at most $tN$ lowering and $tN$ raising arrows. Each remaining arrow in the symbol is the restriction of a $z_a$ to its vertex. Consequently $G$ is a finite $S$-module. Moreover, for the ideal $J$ in $G$ generated by arrows changing the level,
\begin{equation}\label{eq:pathnil}
                         J^{2tN+1}=0 .
\end{equation}
In fact reordering any word in its assigned filtration degree keeps the number of level changes, since all commutator terms disappear in that degree.

The same module finiteness holds for $e_k G e_l$, with the $S$-action factoring through the corner on either side. Lifting homogeneous generators gives finite generation on each side for $e_k P e_l$. Every left or right ideal in $P$ or a corner has a finitely generated associated graded ideal, so lifting its generators proves Noetherianity. Each graded algebra here is also finitely presented. Take central variables, a finite homogeneous $S$-module presentation, an expression for the unit and a multiplication table on the module generators. These relations suffice by reduction to $S$-linear combinations. For the filtered algebra lift homogeneous generators and correct each lifted relation by lower-weight terms. Any relation reduces by these corrected relations to one of lower weight, by first reducing its leading part. Induction proves finite presentation.

We prove equality of the supports over $S$. Put $B=e_0Pe_0=A_g(V)$ with the induced filtration. This is the weight filtration on $A_g(V)$. Indeed \cref{lem:pathwords}\textup{(1)} puts every zero mode of weight $h$ in filtration $h$. Conversely ordered paths from zero to zero use only zero modes, and the twisted Zhu product of invariant states preserves the filtration.

Suppose a homogeneous $x\in S$ of weight $d$ kills $\operatorname{gr} B$. We show by induction on $tN$ that $x$ is nilpotent in $G$. This is clear for $N=0$. Otherwise lift the image of $x$ to $u\in F_dP$. Since $x$ is central in $G$ and $x e_0=0$, it annihilates $G e_0$. Multiplication by $u$ on $Pe_0$ therefore raises the filtration degree by at most $d-1$, so
\[
              u^n F_q(Pe_0)\subset F_{q+nd-n}(Pe_0).
\]
By \eqref{eq:bottomstep} and induction some $x^m$ vanishes in $\operatorname{gr}(P/I)$, so
\[
                u^m\equiv\sum_i a_i e_0 b_i\pmod{F_{md-1}P}.
\]
Fix this one expression and bound the sums of the filtration degrees of $a_i,b_i$ by $D$. Multiplying on the left by $u^n$ puts the sum in $F_{D+nd-n}P$. For $n>D-md$ we get $x^{m+n}=0$ in $G$.

Conversely shifting level zero up to $k$ gives a strict surjection $e_kPe_k\to B$, since all zero modes are available there with their weight bounds. Hence
\begin{equation}\label{eq:pathsupp}
 \operatorname{Supp}_S(e_k G e_k)=\operatorname{Supp}_S G
                  =\operatorname{Supp}_S(\operatorname{gr} B) .
\end{equation}
The power of growth of a nonzero finite graded $S$-module, using cumulative dimensions, is the dimension of its support by homogeneous Noether normalization. On a corner the filtration agrees up to linear rescaling with a generating filtration, since homogeneous generators of its graded algebra lift to generators with the indicated weight bounds. Hence all the Gelfand--Kirillov dimensions agree. The zero algebra causes no exception, since if $B=0$ all corners vanish by the same induction.

For the geometric bound we record the map needed also at positive levels. Put
\[
          R_g=R_V/\langle g b-b:b\in R_V\rangle .
\]
There is a graded homomorphism
\begin{equation}\label{eq:pathsymb}
            R_g\longrightarrow G/J,\qquad
            \bar a\longmapsto z_a\bmod J .
\end{equation}
The symbols of $a_{-2}b$ vanish by \eqref{eq:modeweightdrop} with $s=2$. For $a_{-1}b$ we need only consider opposite eigenindices. In \eqref{eq:logborch} take $n=-1$ and allowed $p,q$ with $p+q=\wt a+\wt b-1$. For invariant inputs take $p=\wt a$, $q=\wt b-1$. The only term using two zero modes is then $a_{p-1}b_q$, with coefficient one. For noninvariant inputs there is no such term. All other two-mode terms vanish modulo $J$ after ordering in the assigned weight, and the terms with $j>0$ are of lower weight. The vacuum maps to the unit. This proves \eqref{eq:pathsymb}. At $N=0$ the map is onto, giving the usual bound from the fixed locus (compare \cite[Lemma 3.1]{LevQ}). Thus the common support in \eqref{eq:pathsupp} is a closed subset of $X_V^g$, which proves (2).
\end{proof}

In particular the finite presentation in \cref{thm:noethzhu} does not require a decision procedure for testing relations. The explicit procedure in \cref{prop:paths} will use more hypotheses.

\subsection{Centers and symplectic leaves}\label{sec:qcenter}

Recall that $V$ is quasi-lisse if it is strongly finitely generated and $X_V$ has finitely many symplectic leaves \cite[Definition 2.1]{AKquasi}. Finiteness of simple ordinary modules is due to Arakawa and Kawasetsu \cite[Theorem 4.1]{AKquasi} and in the twisted case to H.~Li \cite[Theorem 3.2]{LevQ}. Here we need a polynomial identity on arbitrary top spaces, including infinite-dimensional ones.

\begin{theorem}\label{thm:qcenter}
Let $V$ be a strongly finitely generated VOA of CFT type and $g$ an automorphism of order $t<\infty$. Suppose $\operatorname{Specm}\operatorname{gr} A_g(V)$ in the weight filtration has finitely many symplectic leaves. This holds in particular if $V$ is quasi-lisse. For every $N\in t^{-1}\Z_{\ge0}$ each of $P_{g,N}$ and $A_{g,N}(V)$ has finite-dimensional center and cocenter, and only finitely many prime ideals, all primitive. In particular $[\omega]$ is algebraic in $A_g(V)$.
\end{theorem}

\begin{proof}
\emph{The Poisson center in the presence of nilpotents.}
Let $R$ be an affine Poisson algebra over $\C$ with finitely many symplectic leaves. We show directly that its Poisson center is finite dimensional. Start with any nonzero subspace $U$ of that center and put $I=RU$. We will impose finitely many linear conditions on $U$ that decrease the generic lengths of $I$.

Every Hamiltonian derivation $D$ preserves $I$, hence also $\operatorname{Ann} I$ and its radical. For the radical, differentiate $b^s\in\operatorname{Ann} I$ $s$ times and reduce modulo the radical to get $s!(D b)^s=0$. Thus the support of $I$ is a union of leaves. Each irreducible component is the closure of a leaf, since the leaves are smooth locally closed algebraic subvarieties and there are only finitely many of them \cite[discussion after Definition 2.1]{AKquasi}.

For the generic point $\mathfrak p$ of each component of maximal dimension consider
\[
             U\longrightarrow I_{\mathfrak p}/\mathfrak p I_{\mathfrak p}.
\]
The target is a finite-dimensional vector space over the function field $K$ of that component. The Hamiltonian derivations act on it by the quotient rule and the Leibniz rule, since they preserve $\mathfrak p$. Their common constants in $K$ are $\C$, as they span the tangent spaces on the dense leaf. Consequently images independent over $\C$ are independent over $K$. Indeed, in a dependence with the fewest nonzero terms, normalize one coefficient to one. Differentiating kills the images, so minimality forces every coefficient to be constant. The displayed map therefore has finite rank over $\C$.

Replace $U$ by the common kernel of these maps. This costs only finite codimension. At each chosen point the new ideal localizes inside $\mathfrak p I_{\mathfrak p}$, a proper submodule by Nakayama's lemma. The old $I_{\mathfrak p}$ has finite length since its support there is just the closed point. After finitely many repetitions the dimension of the support drops. Continuing to empty support proves the assertion.

\emph{The fixed locus and level zero.}
The algebra $R_g$ in \eqref{eq:pathsymb} has the bracket given by invariant lifts. Indeed averaging gives such lifts and invariant Hamiltonians preserve the ideal of differences defining $R_g$. At level zero \eqref{eq:pathsymb} is a Poisson surjection, by the zero-mode commutator formula. Suppose $V$ is quasi-lisse. A leaf meeting $X_V^g$ is $g$-stable. Its fixed locus is smooth with tangent space the fixed subspace of the tangent space, by averaging local coordinates for the finite group. This subspace is symplectic, since the averaging projection is self-adjoint for the symplectic form. Invariant Hamiltonians span the fixed tangent space by averaging the Hamiltonians spanning the original tangent space. Their flows preserve the original leaf and its fixed locus. Hence the connected components of these fixed loci are the symplectic leaves for $R_g$. There are only finitely many of them and the closed Poisson subvariety for $\operatorname{gr} A_g(V)$ is a union of such leaves.

\emph{Passing to higher levels.}
Let $A=P_{g,N}$ or one of its corners $e_k P_{g,N} e_k$ and put $Z=Z(\operatorname{gr}A)$. It is a finite module over $S$, as a submodule of $G$, and $\operatorname{gr} A$ is finite over $Z$. Commutators of lifts of central symbols lose at least one in filtration degree. Their symbols with this loss of one give $Z$ a Poisson bracket, by the Jacobi identity. Thus the filtered-algebra hypotheses of \cite[Theorem 1.4 and Appendix, Theorem A.1]{ESpoisson} hold with $d=1$ and any linear lift respecting weights. It remains to check finiteness of leaves for $Z$.

For each vertex $k$ of $A$, restriction to that vertex and the graded map from shifting level zero up to $k$ give a Poisson surjection
\[
                Z\longrightarrow \operatorname{gr} B .
\]
Indeed central elements are diagonal. Compute their brackets using diagonal lifts and the filtered maps from the corners to $B$. Surjectivity follows from the symbols of invariant letters.

To see that the joint kernel consists of nilpotents, write each diagonal entry as $s e_k+y$ with $s\in S$ and $y\in e_k J e_k$. Every closed path that changes level vanishes under the graded map to level zero. Indeed, in its assigned filtration degree it can be ordered without commutator terms. Its first step then lowers the level and acts by zero when the starting vertex is shifted down to zero. Thus in the kernel $s$ kills $\operatorname{gr} B$, so is nilpotent in $G$ by \eqref{eq:pathsupp}. Since $y$ is nilpotent by \eqref{eq:pathnil} and commutes with $s e_k$, each entry is nilpotent. The spectrum of $Z$ is therefore covered by finitely many closed Poisson subvarieties with finitely many leaves, as desired.

The cited results of Etingof--Schedler and Losev now give the assertions on the cocenter $A/[A,A]$ and prime ideals. The associated graded of the center of $A$ lies in the Poisson center of $Z$, which is finite dimensional by the first argument. Finally $[\omega]$ is central at level zero.
\end{proof}

\subsection{How many levels determine a module?}\label{sec:qequiv}

For $C_2$-cofinite VOAs Matsuo, Nagatomo and Tsuchiya \cite[Theorem 3.3.4 and Corollary 9.2.2]{Mnt} obtain an equivalence for exhaustive modules by using the Hamiltonian of a quasi-finite algebra. Here the algebra controlling the category can be infinite dimensional. Only a polynomial relation at level zero is needed.

\begin{theorem}\label{thm:qequiv}
Let $V$ be a strongly finitely generated VOA of CFT type and $g$ an automorphism of order $t<\infty$. Suppose $f([\omega])=0$ in $A_g(V)$ for a nonconstant polynomial $f$ of degree $d$. In particular such a polynomial exists for quasi-lisse $V$. Take the category of weak $g$-twisted modules which admit a $\Gamma=t^{-1}\Z_{\ge0}$ grading by levels, with all twisted module maps. Then the following hold.
\begin{enumerate}
\item The weak $g$-twisted modules admitting such a grading are precisely those $W$ with $W=\bigcup_{j\in\Gamma}\Omega_j(W)$, where $\Omega_j$ consists of vectors killed by all modes of degree $<-j$. On such modules $L(0)$ is locally finite, with Jordan blocks of size at most $d$ and spectrum in the union of $\mu+\Gamma$ over the roots $\mu$ of $f$.
\item Group the roots of $f$ modulo $t^{-1}\Z$. In each group write $\lambda$ and $\lambda+N_\lambda$ for the least and greatest roots in the order given by $\Gamma$. Restriction to generalized weights $\lambda+j$ for $0\le j\le N_\lambda$, $j\in\Gamma$, gives an equivalence with left modules over
\begin{equation}\label{eq:qalg}
 \prod_\lambda
 \frac{P_{g,N_\lambda}}{\big((H-\lambda)^d\big)},\qquad
 H=H_{N_\lambda}\quad\text{as in \eqref{eq:bottomstep}}.
\end{equation}
This algebra is left and right Noetherian and finitely presented.
\item Finitely generated modules in this category are Noetherian. Grading-restricted generalized modules correspond exactly to finite-dimensional modules over \eqref{eq:qalg}. In particular they have finite length.
\end{enumerate}
\end{theorem}

\begin{proof}
In any module graded by levels,
\begin{equation}\label{eq:shiftpoly}
          \prod_{\substack{s\in\Gamma\\ s\le j}} f(L(0)-s)
                 \quad\text{kills level }j .
\end{equation}
In fact $\prod_{r=0}^{tN} f(H_N+r\delta)=0$ in $P_{g,N}$. The central factor $f(H_N)$ kills $e_0$ and hence $I$. The remaining product belongs to $I$ by \eqref{eq:bottomstep} and induction, starting with the given relation at level zero. Take $N=j$ and restrict to its last level to get \eqref{eq:shiftpoly}. Each linear factor has multiplicity at most $d$, since each root contributes for at most one shift.

Every vector in a graded module belongs to some $\Omega_j$. Conversely a vector in $\Omega_j$ of a weak module is the image of $u_j$ in the induced module $M_j$ of \cref{lem:pathwords}, by \cite[Theorems 2.5(3) and 5.12]{DJrat}. Hence \eqref{eq:shiftpoly} kills the vector. Decomposing into generalized eigenspaces gives a grading by levels, assigning $\lambda+j$ to level $j$ in each group. This proves (1) and the decomposition into the indicated groups is functorial.

Within one group, any nonzero module has a least generalized weight, necessarily a root of $f$ by the action of $A_g(V)$ there. This applies also to every subquotient because the locally finite weight decomposition is exact. Thus restriction is exact and detects nonzero modules. The selected weight spaces generate the module, since the quotient by the submodule they generate restricts to zero. On the restriction, $(H-\lambda)^d=0$ by the Jordan block bound, so the action factors through \eqref{eq:qalg}. To prove fullness, consider two modules in this group. Given a map of the restrictions, generate a twisted submodule from its graph in the direct sum. Its truncation is the graph by \cref{lem:pathwords}\textup{(3)}. Projection to the source is an isomorphism on the truncation, hence an isomorphism because its kernel and cokernel vanish there. Projection to the target now gives the required map, unique by generation.

Conversely realize a module for the factor of \eqref{eq:qalg} by \cref{lem:pathwords}\textup{(3)}, taking the module generated by the truncation. The identity $(L(0)-j-\lambda)^d=0$ on level $j$ propagates from the truncation to all levels by the mode degrees. This proves essential surjectivity. The algebra assertions follow from the filtration proof of \cref{thm:noethzhu} and the finite list of central relations.

For the last part, submodules correspond under restriction. Any finitely generated twisted module is generated by finitely many vectors of its truncation, by expressing the original generators in terms of that truncation. Its restriction is therefore finitely generated by \cref{lem:pathwords}\textup{(3)}. Finally a finite-dimensional restriction gives finite-dimensional spaces in every weight. Indeed the ordered paths of \cref{lem:pathwords}\textup{(1)} to a given output use only boundedly many lowering and raising letters. The intervening zero modes act in the truncation. This proves (3).
\end{proof}

\begin{corollary}\label[corollary]{cor:singletest}
Suppose $V$ is a strongly finitely generated VOA of CFT type, $g$ has finite order $t$ and $A_g(V)$ is finite dimensional. Let $R$ be the largest difference in $t^{-1}\Z_{\ge0}$ of two eigenvalues of $[\omega]$ on $A_g(V)$, taking $R=0$ for the zero algebra.
\begin{enumerate}
\item $V$ is $g$-rational if and only if $P_{g,R}$ is semisimple.
\item If $V$ is simple and $g=1$, put $j=R$ except that we take $j=2$ if $R=1$, $V_1=0$ and $1$ occurs as a lowest weight. Then $V$ is rational if and only if $A_j(V)$ is semisimple.
\end{enumerate}
\end{corollary}

\begin{proof}
All $P_{g,N}$ are finite dimensional by \eqref{eq:pathsupp}. If $V$ is $g$-rational, realize a $P_{g,N}$-module by \cref{lem:pathwords}\textup{(3)}. For any submodule in the truncation take a twisted module projection onto the submodule it generates. The component preserving levels is still a projection onto that graded submodule. Restricting splits the original inclusion. Hence every $P_{g,N}$ and every corner is semisimple.

Conversely take for $f$ the minimal polynomial on $A_g(V)$, assuming $A_g(V)\ne0$. If $A_g(V)=0$, a nonzero graded module is impossible since its first nonzero level would be a unital $A_g(V)$-module. In \cref{thm:qequiv} one may enlarge all the $N_\lambda$ to $R$, since the restriction still detects every nonzero subquotient. Thus semisimplicity of $P_{g,R}$ suffices.

For (2) the category is equivalent to modules over a finite-dimensional algebra, so it suffices to split extensions of two simples. Such simples are ordinary by \cref{thm:qequiv}, since their restrictions are finite dimensional and the nilpotent part of $L(0)$ commutes with the modes. Their lowest weights are eigenvalues of $[\omega]$. Different cosets modulo $\Z$ split by weights. Otherwise let the two lowest weights be $h,h+r$, $0\le r\le R$. At generalized weight $h+r$ both simples occur, with the sole possible exception that the lower simple is $V$, $r=1$ and $V_1=0$. Indeed translation is injective off the vacuum line by the first argument of \cref{lem:polarbound}, and for nontrivial $V$ the translates of $\omega$ give nonzero spaces in every weight at least two. In the exceptional case use weight $2$.

Grade the extension from $h$. The chosen common level $l$ is $r$ in the usual case and $2$ in the exceptional case. In either case $l\le j$ for the index $j$ in \textup{(2)}. Since $A_j(V)$ surjects onto $A_l(V)$, the latter acts semisimply at level $l$. A complement there generates a splitting. Indeed its generated submodule returns to level $l$ in exactly the complement by the corner identity of \cref{lem:pathwords}. It thus maps onto the simple quotient and meets the simple submodule trivially. This proves (2).
\end{proof}

\section{Effective classification and fields of definition}\label{sec:arithmetic}

We now give an algorithm. It applies with a dimension bound for $R_V$ as the only input, so no central charges, ranks or conformal weights have to be specified. For holomorphic VOAs the explicit dimension bound of \cref{thm:c2} makes it possible to start with the central charge alone. No practical estimate on the running time is intended.

\begin{theorem}\label{thm:arithmetic}
Given an integer $D\ge1$, one can compute a number field and a finite list of VOAs over it whose complexifications represent exactly once each isomorphism class of regular VOAs of CFT type with $\dim R_V\le D$. For each complex VOA on the list one can compute a representative of every simple module up to isomorphism, with all these representatives defined over one common number field. The output includes finite presentations of the VOAs as vertex algebras and algorithms computing bases and all mode maps of the VOAs and modules in any specified weights. The fusion rules and bases of the intertwining spaces with all their formal coefficients are computable over the same field. The algorithm identifies the strongly rational members. It also computes the matrices $S,T$ on the complete one-point functions in the simple basis. Finally, it groups the list by isomorphism of the underlying vertex algebras, thereby listing all their conformal vectors of CFT type up to vertex algebra automorphisms.

Given $c\in8\Z_{\ge0}$ alone, one can do the same for the strongly rational holomorphic VOAs of charge $c$ over a number field $K_c$. In particular the number of such classes, their characters and the maximum of $\dim R_V$ among them are computable.
\end{theorem}

The proof uses two finite tests. The first constructs the simple VOA from the singular products of generators. The second detects rationality by testing matrices between a bounded number of levels of a module. Both must accommodate relations among the negative mode strings.

\subsection{Presentations}

\begin{proposition}\label[proposition]{prop:presentation}
Every strongly finitely generated VOA $V$ of CFT type for which $[\omega]$ is algebraic in $A(V)$ has a finite presentation as a vertex algebra. In particular this holds for every quasi-lisse VOA of CFT type. The vacuum algebra has the empty presentation. For $V\ne\C\vac$ with $A(V)=\C$ it suffices to prescribe the singular products of a finite homogeneous strong generating set $X$ of positive weights containing $\omega$ and satisfying $L(1)X\subseteq\operatorname{span}(X\cup\{\vac\})$, together with one relation expressing $\omega$ as a sum of circle products.

For the explicit bound, let $V\ne\C\vac$ be of CFT type, and take integers $D,B\ge2$ with $\dim R_V\le D$ and $(R_V)_j=0$ for $j>B$. Take $X$ as above of weights at most $B$, without any restriction on $A(V)$. The singular products together with the relations among negative strings through weight
\begin{equation}\label{eq:actualcut}
                         K=\max(2B,H_D)
\end{equation}
give a presentation. All relations in this presentation are homogeneous and each term has total letter weight at most $K$. More precisely, for generators through $b$ with $2\le b\le B$, it suffices to impose the linear relations through $B+b$ and at the weights in the finite set $S$ of \eqref{eq:resonantset} with $L=B$ and $M=B+b$.
\end{proposition}

\begin{proof}
By a presentation we mean that assignments of the generators to states of any vertex algebra satisfying the relations extend uniquely to homomorphisms of vertex algebras. The vacuum algebra needs no generators. For any other $V$, take strong generators of positive weight. Adjoin $\omega$ and close the span under $L(1)$, including the vacuum, which requires only finitely many states. Write each singular product as a linear combination of strings of negative modes on the vacuum, using $\omega_0 a=Ta$, $\omega_1 a=h_a a$, and expressing $\omega_2 a$ linearly in the letters and vacuum. Here $h_a$ denotes the weight of a generator $a$.

\emph{Only products with nonnegative output weight are needed.}
For every ordered pair $a,b$ impose the singular products with
\[
                        0\le j<h_a+h_b .
\]
We show that the higher products vanish in any target, even if it has no grading. Induct on $s=h_a+h_b$. By skew symmetry it suffices to prove the vanishing for $h_a\le h_b$, since the reversed product of index $j$ uses only indices at least $j$.

The relations with $\omega$ give
\[
 (2h_a-j-2)a_{j+1}b
   =\omega_2(a_j b)-a_j(\omega_2 b)-(\omega_2 a)_j b .
\]
For $j\ge s-1$ the last two terms vanish by induction, using creation and the vacuum identity for terms of weight zero. The coefficient on the left is at most $h_a-h_b-1<0$. Start at $j=s-1$, where $a_jb$ is prescribed to be a scalar multiple of the vacuum. Thus $a_s b=0$, and the same formula gives all higher vanishings.

\emph{Excluding a kernel by its lowest weight.}
Take a nonzero polynomial $f$ with $f([\omega])=0$ in $A(V)$. Express $f(\omega)$, formed with the Zhu product, as a finite sum of circle products of words. Impose this equality as a relation among words, expanding all Zhu and circle products by their definitions. For each positive integer root $r$ of $f$ impose a basis of the linear relations in $V_r$ among the negative words of weight $r$. These are finite lists since the letter weights are positive.

Given a solution in a vertex algebra $B$, pair each generator of $V$ with its prescribed image in $B$. Let $U$ be the subalgebra of $V\times B$ generated by these pairs. We need only show that the projection $U\to V$ is injective. Its inverse followed by the other projection will give the required homomorphism.

The relations hold in $U$. By \cref{lem:negativewords}\textup{(2)} the negative strings span it. The commutator formula shows that the modes $\omega_0,\omega_1$ of the paired conformal vector give translation and the prescribed weights on these strings. The singular products of $\omega$ give the Virasoro relations. Thus $U$ is a VOA of CFT type with finite-dimensional weight spaces.

Now use the lowest-weight argument of \cite[Theorem 2]{DZ}. A nonzero kernel would have a positive integral lowest weight $r$. Its lowest space is an $A(U)$-module on which $[\omega]$ acts by $r$. The circle relation gives $f([\omega])=0$ in $A(U)$, so $f(r)=0$. But at precisely these weights the imposed linear relations already give $\dim U_r\le\dim V_r$, a contradiction.

For quasi-lisse VOAs apply \cref{thm:qcenter}. In the $C_2$-cofinite case, homogeneous lifts of a basis of $R_V$ give finite strong generation by \cite[Theorem 4.11]{LiFil}. The surjection $R_V\twoheadrightarrow\operatorname{gr} A(V)$ for the weight filtration makes $A(V)$ finite dimensional, so $[\omega]$ is algebraic. For $A(V)=\C$ we can take $f(X)=X$, with no positive integer roots.

For the last assertion use the singular products and just the linear relations in the indicated weights. The graph subalgebra $U$ is again a VOA of CFT type. Its map to $V$ is an isomorphism through $B+b$ and at the weights in $S$, by the imposed relations and spanning by negative strings. By \cref{lem:spread}\textup{(1)} applied to $U$ with $L=B$, the algebra $R_U$ has no weights above $B$, since $U$ itself is generated through $b$. The construction of $Z$ uses only products through $B+b$, so we may use the same choices and the same $S$ for $U$ and $V$. Thus a kernel starting above $B+b$ would have to start in $S$ by the lowest-weight argument, which is impossible. Taking $b=B$ gives the uniform assertion.
\end{proof}

\begin{corollary}\label[corollary]{cor:fulltrunc}
Let $V$ be any VOA of CFT type with $\dim R_V\le D$, let $A$ be a commutative $\C$-algebra and let $W$ be a VOA of CFT type over $A$. For every $n\ge2B_D$, restriction is a bijection from VOA homomorphisms $V\otimes_\C A\to W$ to graded $A$-linear maps through weight $n$ preserving the vacuum, the conformal vector and the products with inputs and output through $n$. For a nontrivial $V$ one may use $n\ge\max(2B,H_D)$ instead, with any $B\ge2$ bounding the weights of $R_V$. If $V$ is strongly generated through $b$, $2\le b\le B$, it even suffices to take
\[
              n\ge\max(\{B+b\}\cup S)
\]
with $S$ as in \eqref{eq:resonantset} for $L=B$. To test a homomorphism for injectivity or surjectivity it suffices to test the corresponding property on the weight spaces at all positive integers that occur as lowest weights of simple $V$-modules. In particular every isomorphism of the indicated truncations extends uniquely to a VOA isomorphism.
\end{corollary}

\begin{proof}
For the vacuum VOA the assertion follows since preservation of the conformal vector forces all positive weights of $W$ to vanish. Otherwise $D\ge2$, and $B=B_D$ gives $\max(2B_D,H_D)=2B_D$. Use bases of the positive weights through $b$ as generators in \cref{prop:presentation}, taking $b=B$ for the uniform claim. All prescribed singular products have output weights in $[0,2b-1]$. Negative strings of weight at most $n$ stay in $[0,n]$ at every intermediate step. The truncated map therefore preserves all the relations. Extending the resulting homomorphism $A$-linearly recovers the whole prescribed map by negative strings. Any nonzero kernel or cokernel, viewed over $\C$, is a $V$-module with a positive integral first weight $j$. Its space of weight $j$ is an $A(V)$-module. A nonzero cyclic submodule has a simple quotient, giving $j$ as a lowest weight. By \cref{prop:hd} and the construction of $Z$, either $j\le B+b$ or $j\in S$. Thus $j\le n$.
\end{proof}

\subsection{A finite algebra for a truncation}

The use of several levels to detect rationality goes back to the higher Zhu algebras of Dong, Li and Mason \cite[Theorems 4.10 and 4.11]{DLMAn}. See also Dong and Jiang \cite[Theorem 6.7]{DJrat} for a criterion involving the ordinary Zhu algebra and ordinariness of the simple admissible modules. Huang \cite[Theorems 4.6, 5.6 and 5.13]{HA} studies a finite-dimensional algebra $A^N(V)$ and nondegenerate graded modules obtained from a filtration, with the differences of lowest weights controlling the number of levels required. We present the algebra acting on the level spaces $0,\ldots,N$ themselves by explicit finite relations. Its generators are the maps between these spaces induced by modes of a fixed set of states. This will also compute the higher Zhu algebras and the bimodules of \cite{LiBim}. We give a direct argument for the rationality test.

In the remainder of this subsection $V$ is a nontrivial simple $C_2$-cofinite VOA of CFT type with $\dim R_V\le D$. Put $B=B_D$. Choose homogeneous representatives $X$ of a basis of the positive part of $R_V$, including $\omega$, such that $L(1)x=0$ for $x\in X$ of weight $>1$. On letters of weight one, $L(1)$ takes values in $\C\vac$.

Indeed $L(1)T$ is invertible on $V_{j-1}$ for $j>1$ by \eqref{eq:lastlowering}. Thus we may replace any lift $x$ of weight $j>1$ by
\begin{equation}\label{eq:primarylift}
                    x-T(L(1)T)^{-1}L(1)x .
\end{equation}
This kills its $L(1)$-image and preserves its class since $TV\subset C_2(V)$. Also $\omega\notin C_2(V)$, since otherwise $\omega\in TV_1$ and $T=\omega_0=0$, forcing $V=\C\vac$. By \cref{lem:spread} the weights of $X$ are at most $B$, and $X$ strongly generates $V$ by \cite[Theorem 4.11]{LiFil}.

For $N\ge0$ take the path algebra with vertices $0,\ldots,N$ and one arrow $A^a_{kl}$ from $l$ to $k$ for each $a\in X$ and each ordered pair $k,l$. Multiplication is composition with the right factor first. Denote the vertex idempotents by $e_l$. Impose the finite conditions of \cref{thm:modtest} as relations, writing $e_l$ for the identity of level $l$. They are linear combinations of paths with fixed endpoints, since \eqref{eq:modrec} uses matrix products and linear combinations, and the coefficient extractions are linear. Denote the quotient by $P_N$. By that theorem the representations of $P_N$ are exactly the possible truncations of $\Z_{\ge0}$-graded weak $V$-modules, with maps of the modes of the letters between these levels.

\begin{proposition}\label[proposition]{prop:paths}
Let $V$ be a nontrivial simple $C_2$-cofinite VOA of CFT type with $\dim R_V\le D$. For $N\ge0$ and the generating set $X$ described above, the path algebra quotient $P_N$ satisfies
\[
        \dim P_N\le\sum_{l=0}^N D^{N+l+1}.
\]
The algebra has a computable multiplication table over any number field containing the coefficients of the tests. For $0\le n,m\le N$ there are natural identifications
\[
             e_nP_N e_n\simeq A_n(V),\qquad
             e_nP_N e_m\simeq A^\diamond_{n,m}(V)
\]
as algebras and as bimodules, respectively, with the notation of \cite{LiBim}.
\end{proposition}

\begin{proof}
Use \cref{thm:modtest} on the regular left module of $P_N$, initially allowing infinite-dimensional spaces. The column $P_N e_l$ is spanned by paths applied to $e_l$ in level $l$. In the module realizing this truncation, use the degree ordering proof of \cref{lem:gaps} on $e_l$. It works for a vector of level $l$ with the last degree bounded below by $-l$ in place of zero. In a surviving string the sum of the absolute values of the negative degrees is at most $l$, since these modes act first. For output level at most $N$ the sum of the positive degrees is therefore at most $N$. Each integer degree from $-l$ through $N$ is used at most once, with at most $D-1$ choices of letter. This bounds the dimension of the column by $D^{N+l+1}$.

The path quotient $P_N$ is $P_{1,N}$. Indeed all actual truncations satisfy the imposed relations and conversely the regular representation of $P_N$ is one of these truncations. Thus the identifications follow from \cref{lem:pathwords}\textup{(2)}.

\emph{Computing the regular module by linear algebra.}
Let $\mathcal S$ be the spanning paths just counted, including the trivial paths $e_l$. Thus their mode degrees strictly increase in the order of application. Every suffix of such a path is again in $\mathcal S$, where a suffix consists of the rightmost arrows, which act first. There may be relations among these paths. We find all of them without choosing a basis in advance.

Take the vector space $F$ with formal basis $[s]$ for $s\in\mathcal S$, graded by the final vertex. For each arrow $a$ define a matrix on $F$ by reducing $as$ to a combination of paths in $\mathcal S$ with the same endpoints. Use zero for a noncomposable pair and $[as]$ itself if $as\in\mathcal S$. The sorting in \cref{lem:gaps} supplies these reductions. If only the defining path relations over a number field $K$ are given, one may also find the reductions over $K$ by row reduction. Enumerate the products $uRv$ of relations $R$ by paths on both sides in order of total length of $u,v$. Stop when every $as$ lies in the span of $\mathcal S$ and the products listed so far. This terminates by spanning, since every ideal membership uses a finite sum and linear solvability descends to $K$.

The matrices so obtained need not satisfy the defining relations on $F$. Let $J$ be the span of the images of the relation matrices, enlarged repeatedly by its images under the arrows until stable. This takes at most $\dim F$ strict increases. Since the relations have fixed endpoints, $J$ is graded by vertices. The quotient $F/J$ is a $P_N$-module, and the following maps are inverse
\begin{equation}\label{eq:cyclicpath}
      F/J\longrightarrow P_N,\quad [s]\longmapsto s,
      \qquad
      P_N\longrightarrow F/J,\quad p\longmapsto p\sum_l[e_l].
\end{equation}
Indeed evaluation $F\to P_N$ intertwines each arrow by the choice of reductions, so kills $J$. Conversely, applying the arrows of $s$ to $[e_l]$ at its initial vertex gives $[s]$ at the end, since each intermediate suffix is retained. This proves \eqref{eq:cyclicpath}. Now choose a basis of surviving paths by row reduction and apply their matrices to the basis vectors to obtain the multiplication table.
\end{proof}

\subsection{The rationality test}

\begin{proposition}\label[proposition]{prop:ratpaths}
Under the hypotheses of \cref{prop:paths}, $V$ is rational if and only if $P_{H_D}$ is semisimple, or equivalently if and only if $A_{H_D}(V)$ is semisimple. The simple $V$-modules are recovered from the simple $P_0$-modules by \cref{thm:modtest}.
\end{proposition}

\begin{proof}
The spectrum of $[\omega]$ on $A(V)$ consists of the lowest weights of the simple modules. Indeed these are the scalars on its simple modules by Zhu's correspondence, and all simple factors occur in the regular representation. By \cref{prop:hd} the bound $H_D$ covers the differences in \cref{cor:singletest}. When $H_D<2$ we have $D\le3$ and the unrounded bound in \eqref{eq:hd} is strictly less than one. Thus the exception in \cref{cor:singletest}\textup{(2)} requires no increase. The proof of that corollary gives both criteria.

Finally for $N=0$ the construction on a simple $P_0$-module gives a module generated by its top and having every nonzero graded submodule meet that top. The operator $L(0)$ acts on the top by a scalar by centrality of $[\omega]$ in $A(V)$. It therefore acts by this scalar plus the level everywhere, so every submodule is graded. The constructed module is simple. Conversely any ordinary simple module has these properties, and \cref{thm:modtest} gives uniqueness.
\end{proof}

\begin{remark}\label[remark]{rem:rattest}
For simple self-contragredient VOAs of CFT type which have passed the $C_2$-test, \cref{cor:onekernel} gives a second rationality test. In particular, to test for the holomorphic case it suffices that $P_0$ have only one simple module, by \cref{thm:only}. This test requires no higher Zhu algebras.
\end{remark}

\subsection{Two gradings on the generators}\label{sec:twogradings}

We explain why the finite test in \ref{app:ope} also gives an algorithm for regular VOAs of CFT type without self-contragredience. Its partial fraction argument uses quasi-primary generators for a grading in which vacuum matrix coefficients are M\"obius covariant. The given conformal vector need not have this property.

\begin{lemma}\label[lemma]{lem:twogradings}
Let $V\ne\C\vac$ be regular of CFT type with $\dim R_V\le D$. With $a,\Omega,H$ as in \eqref{eq:correction}, there are simultaneous homogeneous representatives $\mathcal S$ of a basis of $R_{V,+}$ containing $\Omega$ and, if nonzero, $a$. Each $x\in\mathcal S$ is killed by $\Omega_2$. Its eigenvalues $d_x$ for $L(0)$ and $b_x$ for $H$ satisfy
\begin{equation}\label{eq:bidegrees}
       d_x,\ 2b_x-d_x\in\{1,\ldots,B_D\},\qquad
       b_x\in\tfrac12\Z,\qquad a_0 x=(d_x-b_x)x .
\end{equation}
In particular $1\le b_x\le B_D$.
\end{lemma}

\begin{proof}
The two commuting gradings $H+a_0$ and $H-a_0$ come from conformal vectors of CFT type by \cref{prop:regreduction}. The subspace $C_2(V)$ is homogeneous for both and independent of the conformal vector. Apply \cref{lem:spread} twice to obtain \eqref{eq:bidegrees} on the quotient. The class of $\Omega$ is that of $\omega$, which is nonzero since $C_2(V)_2=TV_1$ in the original grading. A nonzero $a$ has nonzero class in weight one.

Use \eqref{eq:primarylift} with $\Omega_2$ in place of $L(1)$. Indeed \eqref{eq:lastlowering} uses only $[\Omega_2,T]=2H$, the weight relations and the absence of negative weights. Thus $\Omega_2 T$ is invertible on every positive $H$-weight space, including the half-integral ones. If $\Omega_2 x$ has weight zero, it already vanishes by \eqref{eq:newone} and self-contragredience of $U$. The correction commutes with $a_0$, so the two degrees are preserved. The distinguished letters already have the desired property.
\end{proof}

For enumeration take at most $D-1$ letters with the pairs of weights in \eqref{eq:bidegrees}. Take $\Omega$ of weights $(2,2)$ and either $a=0$ or a letter $a$ of weights $(1,1)$. In \cref{thm:finitecheck} use the auxiliary weights $b_x$ and distinguished letter $\Omega$, and require each prescribed product also to respect $d_x$. Impose $a_0 x=(d_x-b_x)x$ on all letters, with the left side zero when $a=0$. These are finite tests of word identities in the simple realization.

For each passing realization, $a_0$ is a derivation, diagonal on the spanning words with eigenvalue the sum of the charges $d_x-b_x$ of their letters. Since $a$ is primary of auxiliary weight one when nonzero, $\omega=\Omega-Ta$ satisfies the Virasoro relations and gives translation $T$ and grading $H+a_0$. Explicitly, if $a_1a=\kappa\vac$, the new central charge is $c_\Omega-12\kappa$. This follows from the same commutators as in \cref{prop:regreduction}. The negative strings have nonnegative integral weights for this grading and only the empty string has weight zero. There are finitely many strings of any given weight. Thus we have a simple VOA of CFT type in the required grading. Computing a mode map in this grading needs only finitely many negative strings, grouped by their auxiliary weights for the sphere test. Conversely \cref{lem:twogradings} supplies these inputs for every VOA sought. Singular products admit simultaneous homogeneous expressions by projecting the spanning strings onto the two prescribed degrees.

\subsection{Intertwining operators from their dimensions}\label{app:computeio}

The relation of fusion rules to bimodules over Zhu's algebra is due to Frenkel and Zhu \cite{FZ} and Li \cite{LiFusion}. For the description using $A^\infty(V)$ and, under additional module hypotheses, $A^N(V)$, see Huang \cite[Theorems 5.5 and 6.7]{HIO}.

We use the ordinary Jacobi identity. First, traces on the lowest spaces give a triangular matrix from which we compute $S$. Then we fix one input vector and one output functional in the lowest spaces. The resulting matrix entry is still a linear functional of the first input, and we need its values on only finitely many levels. We recover the column inputs with the output row still fixed, then all the rows by the commutator formula. All equations will be in the same finite set of unknowns. The dimension from \eqref{eq:regverlinde} tells us when to stop.

\begin{proposition}\label[proposition]{prop:computeio}
Let $V$ be a regular VOA of CFT type. Suppose we are given a presentation of $V$, a bound on the weights of $R_V$ and a complete list of simple modules up to isomorphism with their lowest weights. Assume we can compute homogeneous bases and mode maps for $V$ and all these modules over a number field $K$ in any specified weights. For any three labels $U,M,Q$ one can compute the dimension of the intertwining space of type $\binom{Q}{U\,M}$ and a basis whose coefficients can all be computed over $K$. To compute $S,T$ we may first adjoin roots of unity to $K$.
\end{proposition}

\begin{proof}
\emph{One coefficient identity.}
For an intertwining operator, an input $c\in M$ and a row $\mu\in Q'$ write
\[
                 P(c,\mu)(u)=\langle\mu,\mathcal Y(u,1)c\rangle
                                  \qquad (u\in U).
\]
For homogeneous $c,\mu,u$ the matrix coefficient at $z$ is a single monomial of degree $\wt\mu-\wt c-\wt u$ by \eqref{eq:weightout}. Thus evaluation at $1$ extracts its scalar coefficient and requires no convergence argument. For $a\in V_m$ and integers $s,n$ the Jacobi identity reads
\begin{equation}\label{eq:iojac}
\begin{aligned}
  &\sum_{i\ge0}\binom si P(c,\mu)(a_{n+i}u)\\
  &\qquad=\sum_{i\ge0}(-1)^i\binom ni
    \big(P(c,\mu a_{s+n-i})(u)-(-1)^n P(a_{s+i}c,\mu)(u)\big).
\end{aligned}
\end{equation}
Here $\mu a_j$ denotes composition with the mode on $Q$. Indeed expand $w^s(w-z)^n$ about $w=z$ on the left and in the two orders on the right, then cancel the common power of $z$. Conversely all coefficients of Jacobi are obtained this way. With $a=\omega$, $s=1$ and $n=0$ we also get
\[
     P(c,\mu)(Tu)=(\wt\mu-\wt c-\wt u)P(c,\mu)(u)
\]
on homogeneous inputs, the derivative identity.

\emph{Reducing the first input.}
Fix $b\in M(0)$, $\lambda\in Q'(0)$ and put $p=P(b,\lambda)$. Take $s=m$, $n=-2$ in \eqref{eq:iojac}. Both terms on the right vanish since $a_{m+i}b=0$ and $\lambda a_{m-2-i}=0$ for $i\ge0$. Thus
\begin{equation}\label{eq:topreduction}
           p(a_{-2}v)=-\sum_{i=1}^m\binom mi p(a_{i-2}v).
\end{equation}
All inputs on the right have lower level. Let $B\ge0$ be an integer bounding the weights of $R_V$ and set $J=\binom{B+1}2$. By \cref{lem:cn} with $n=2$, the vectors $a_{-2}v$ span every $U(j)$ with $j>J$, using translation for indices below $-2$. In each level compute the expressions by finite linear algebra. For $U=V$ the cutoff is just $B$. In particular the same reduction applies to the trace of a zero mode on any simple top by summing diagonal entries of the module action.

\emph{Computing the one-point matrices.} The eigenvalues of $T$ follow from the lowest weights and central charge. Put $N=3\ord T$ and $m=\lceil c_{\rm eff}/24\rceil$. For every $v$ of bracket weight $k$ in the chosen form over the number field, the traces $Z_i(v,\tau)$ of \cref{thm:regverlinde} satisfy the hypotheses of \cref{lem:cuspcompute}. Indeed the complete trace representation is trivial on $\Gamma(N)$, and all its components have order at least $-c_{\rm eff}/24$ at infinity, hence the same bound at every cusp. Their coefficients are known by the mode calculations. This calculation takes place over $K(e^{2\pi i/N})$.

Order the labels temporarily by increasing lowest weight $h_i$, allowing ties. Choose $v_j\in V_{\le B}$ over $K$ by solving
\[
             \tr_{M^i(0)} o(v_j)=\delta_{ij} .
\]
Indeed the top traces are independent on $V$ by \cref{lem:traceweight}. By \eqref{eq:topreduction} they remain independent on $V_{\le B}$. Put $\alpha_j=h_j-c/24$ and decompose $v_j=\sum_k v_{jk}$ by bracket weight $k$ using \eqref{eq:bracketweight}. Compute
\begin{equation}\label{eq:tracecolumns}
 \begin{aligned}
        C_{ij}&=[q^{\alpha_j}]Z_i(v_j,\tau),\\
        C^S_{ij}&=[q^{\alpha_j}]\sum_k
                  \tau^{-k}Z_i(v_{jk},-1/\tau).
 \end{aligned}
\end{equation}
The second line uses \cref{lem:cuspcompute} separately for each $k$. The first matrix $C$ is upper triangular with identity blocks for tied lowest weights. Indeed the coefficient vanishes for $h_i>h_j$, and for $h_i=h_j$ it is the prescribed top trace. Since $C^S=SC$, we recover $S=C^S C^{-1}$ even when some characters coincide. Compute $d=N_{UM}^Q$ from \eqref{eq:regverlinde}. Only this integer enters the remaining calculation over $K$. If $d=0$ we are done.

\emph{Vary the column first.}
Take homogeneous bases over $K$ containing fixed nonzero $b\in M(0)$ and $\lambda\in Q'(0)$. The only unknowns are the entries of
\begin{equation}\label{eq:topentries}
                 p=P(b,\lambda)\big|_E,\qquad
                 E=\bigoplus_{j=0}^{J} U(j).
\end{equation}
Use \eqref{eq:topreduction} to evaluate $p$ on all of $U$. Keeping $\lambda$ fixed, write $R_c=P(c,\lambda)$. By simplicity and \eqref{eq:singlemode}, every $c$ is a sum of $a_s b$ with $s\le m-1$ for $a\in V_m$. Then
\begin{equation}\label{eq:moveoneend}
  R_{a_s b}(u)=
  \begin{cases}
    -\displaystyle\sum_{i\ge0}\binom si p(a_i u),&s<m-1,\\[1mm]
     \displaystyle\sum_{i\ge0}\binom{m-1}i p(a_{i-1}u),&s=m-1.
  \end{cases}
\end{equation}
In the first case use the commutator, $n=0$ in \eqref{eq:iojac}, since $\lambda a_s=0$. In the second take $n=-1$. The row terms still vanish and on $b$ only the term $a_{m-1}b$ survives.

\emph{Vary the row.}
Write any $\mu$ as a sum of $\lambda y_t$ by simplicity of $Q'$, \eqref{eq:singlemode} and the contragredient formula. For both the column and the row, enumerate modes of the required degree until their images span the known level. Now $n=0$ in \eqref{eq:iojac} gives
\begin{equation}\label{eq:movetop}
           P(c,\lambda y_t)(u)=R_{y_t c}(u)
                  +\sum_{i\ge0}\binom ti R_c(y_i u).
\end{equation}
Both terms are known since the column $c$ was already arbitrary.

\emph{When to stop.}
Fix the expressions on basis vectors, retaining the prescribed entries on $E$. Impose \eqref{eq:iojac} on all basis vectors and all integers $s,n$. Each row is finite by truncation, and the equations are enumerable over $K$ in $\dim E$ unknowns. Every intertwining operator is recovered by the reductions. Conversely a solution defines an operator by \eqref{eq:weightout}, with lower truncation by the grading of $Q$. By the coefficient calculation leading to \eqref{eq:iojac}, the reconstructed series satisfies Jacobi and the derivative identity, so the operator is an intertwining operator with the prescribed entries.

If $A_n$ is the matrix of the first $n$ equations, stop when
\begin{equation}\label{eq:iostop}
                        \dim E-\rank A_n=d .
\end{equation}
The decreasing kernels have intersection of dimension $d$, so this happens after finitely many rows. A $K$-basis of that kernel gives the desired basis, and the same reductions compute every further coefficient.
\end{proof}

\subsection{Enumeration of the isomorphism classes}

\begin{proof}[\hypertarget{proof-arithmetic}{Proof} of \cref{thm:arithmetic}]
Include the vacuum algebra separately. For nontrivial $V$, enumerate the finitely many lists of letters $\mathcal S$ with the two weights and distinguished elements of \cref{sec:twogradings}. For each list take as variables the auxiliary central charge and the coefficients of the simultaneous homogeneous singular products written as negative strings. Impose the sphere test of \cref{thm:finitecheck} and the zero-mode identities of \cref{sec:twogradings}. Use $\omega=\Omega-Ta$ and the original integral grading for the $C_2$ and rationality tests.

We explain why all further tests on this parameter set are effective constructible conditions over $\Q$. In any specified weight the algorithm of \cref{thm:finitecheck} computes relations among words by a finite matrix with polynomial entries. Stratify according to the rank and a choice of nonzero maximal minor. On each stratum bases and products in that weight are given by rational functions with denominators nonzero there. This works for any finite number of weights and applies also to specified words whose mode indices are not negative. Require $\{\vac\}\cup\mathcal S$ to represent a basis of the quotient by $C_2$ through weight $B_{D+1}$. This is a finite rank test and suffices by \eqref{eq:dimensiontest}, since the list has at most $D$ elements including the vacuum. Indeed this gives $\dim R_V\le D$, and then \cref{lem:spread} bounds the top weight by $B_D$, so the same representatives give a basis of the full quotient. Now choose $X$ containing $\omega$ as in \cref{prop:paths}, by linear algebra on the same type of strata.

\emph{Testing rationality in families.}
Use \cref{prop:presentation} and the expressions $P_{-1}$ of \ref{app:truncated} to write the path relations at $N=H_D$. On each stratum their coefficients are regular. Compute \eqref{eq:cyclicpath} on a finite refinement of these strata. Here we can use the sorting procedure directly. It is uniform for the finitely many paths $as$, since the starting levels bound the lowering modes and the induction in \cref{lem:gaps} depends only on the degrees and letter weights. At a fixed weight the required expressions in representatives of $R_V$ and $C_2$-terms are found by row reduction. The remaining steps take spans and quotients of spaces of bounded dimension. Choosing nonzero minors as above gives a multiplication table on each stratum.

For a path basis $p_1,\ldots,p_m$ let $L_i$ be the matrix of left multiplication by $p_i$. Retain just the parameters for which
\begin{equation}\label{eq:graphpath}
                 \det\big(\tr(L_i L_j)\big)_{1\le i,j\le m}\ne0 .
\end{equation}
This tests semisimplicity. Every element of the radical pairs to zero with the whole algebra since its products lie in the nilpotent radical. Conversely, on a simple block of size $d$ the regular trace pairing is $d$ times the nondegenerate matrix trace pairing, and distinct blocks are orthogonal.

By \cref{prop:ratpaths} the remaining parameters give exactly the desired regular VOAs of CFT type. The further condition $L(1)V_1=0$ selects the strongly rational ones by \cite[Theorem 3.1]{LiForm}.

\emph{One table for the two isomorphism problems.}
Return to the auxiliary grading $H=\Omega_1$. For each surviving parameter take the graded spaces and all products with inputs and output through $H$-weight $2B_D-1$. To compare two tables, ask for an invertible graded map preserving the vacuum, $\Omega$ and all these products. We claim that
\begin{enumerate}
\item this test detects isomorphism of the underlying vertex algebras,
\item requiring in addition that the map match $\omega$ detects isomorphism of the VOAs.
\end{enumerate}
Both conditions are constructible on every pair of strata by the finite matrix calculations above and elimination of the change of basis.

First we show that every such map extends. The letters in the source have $H$-weights at most $B_D$, so every singular product of two letters has weight at most $2B_D-1$. In a negative string expressing this product, the weight increases at every step. All intermediate states therefore lie in the table. Hence the images of the letters satisfy the same prescribed singular products. By surjectivity on the table, negative strings in the images span the target through weight $B_D$. This includes every letter of the target. The images therefore generate the target. It is a second realization of the source data in the sense of \ref{app:ope}, and uniqueness in \cref{thm:finitecheck} gives the isomorphism. It agrees with the given map on the whole table, again by negative strings.

Conversely, the underlying vertex algebra determines the pair $(V,\Omega)$ up to isomorphism by \cref{thm:conformal}. This proves necessity for the first test. For the second, start with a VOA isomorphism. On each side the chosen $a$ solves $2a_1x=L(1)x$ on $V_1$. Indeed $\Omega_2$ maps $V_1$ into $V_0$ in the original grading, so only $H$-weight one can contribute. That space is spanned by letters killed by $\Omega_2$. Thus $L(1)=\Omega_2+2a_1$ gives the equation. Its solutions are conjugate by automorphisms fixing $\omega$, as proved in \cref{thm:conformal}. Composing with such an automorphism in the target makes the isomorphism match $a$ and hence $\Omega=\omega+Ta$.

\emph{Choosing one point per isomorphism class.}
Use the second test to enumerate VOAs. Start with no representatives. At each step use quantifier elimination to test whether any parameter remains outside the classes already chosen. If so, choose one such point over $\overline{\Q}$ and add it to the list. Indeed the remaining set is constructible over $\overline{\Q}$, and a nonempty such set has an algebraic point, which can be found by enumeration. Each step adds a new class, so \cref{thm:regular} guarantees termination.

Group the resulting list by the first test. Since neither regularity nor $\dim R_V$ changes with the conformal vector of CFT type, each group gives all such vectors up to vertex algebra automorphisms.

\emph{Modules and fields of definition.}
For these representatives compute $P_0$ by \cref{prop:paths}. It is semisimple by the proof of \cref{prop:ratpaths}. Find matrix units for its simple factors over a finite extension of the field of the parameters, by solving the finite system for a basis of matrix units over $\overline{\Q}$. The possible sizes of the matrices are bounded by the dimension. This gives explicit simple tops, and \cref{thm:modtest} computes each simple module. All the entries required in the finite choices generate one number field. The presentations work over this field as well. Indeed for any assignment over the field the asserted homomorphism exists after scalar extension to $\C$, and the images of the words already lie in the original target. The bases and mode calculations over this field follow from \cref{thm:finitecheck,thm:modtest}.

We now know the simple modules. The calculation in \cref{prop:computeio} gives the one-point matrices, the fusion coefficients and bases of all the intertwining spaces with their formal coefficients. Adjoin the roots of unity used for the one-point matrices to the common number field.

\emph{The holomorphic case.}
For a given holomorphic charge $c$ use, for example, $D=2^{2c}$ by \cref{thm:c2}, since $\pi/\sqrt6<2\log 2$. Retain the VOAs of charge $c$ with a single simple module. These are self-contragredient by \cref{thm:only}. This list is nonempty by taking tensor powers of $V_{E_8}$ including the vacuum algebra. The calculations through $c/4$ give the dimensions of the $C_2$-algebras, and the character is determined by its coefficients through weight $\lfloor c/24\rfloor$ by \eqref{eq:eta}. This completes the proof.
\end{proof}

\subsection{Computing the braided tensor category}\label{sec:algcat}

The formal coefficients from \cref{thm:arithmetic} permit a further comparison. The fusing matrices involve analytic continuation, and their entries in the chosen bases need not be given by the formal calculations. We first obtain approximations with certified errors. Then we use rigidity of fusion categories to identify an exact equivalence class. Our input includes the vertex operators. For a method starting from modular data in the unitary case with a self-dual simple generator, see \cite[Section 3]{BCPT}.

\begin{theorem}\label{thm:algcat}
For each regular VOA of CFT type on the list of \cref{thm:arithmetic}, one can compute the following data.
\begin{enumerate}
\item In the chosen bases of intertwining operators, one can approximate every fusing matrix to any prescribed positive rational error and compute the exchange matrices exactly.
\item Up to changes of the intertwining bases over $\C$, one can give all the matrices of the associator and braiding over a computable number field, with the simple labels retained. In particular one can decide braided equivalence, with or without preservation of the given twists, and group the strongly rational VOAs on the list by bulk genus.
\end{enumerate}
The second assertion gives a model of the category. It makes no algebraicity assertion about the change of bases from part~\textup{(1)}.
\end{theorem}

Two facts allow us to use one value of $z$ throughout. Varying the states at that point recovers the entire space of channels. A differential equation bounds the tails of the two series even when the chosen point is a zero of its leading coefficient.

\begin{lemma}\label[lemma]{lem:pointspan}
Take a finite list of pairwise inequivalent simple ordinary modules of a VOA. For each triple choose a finite linearly independent list of intertwining operators, possibly empty. Fix the four external labels in \eqref{eq:modulefour}.
\begin{enumerate}
\item The formal product channels are linearly independent as the homogeneous inputs and output functionals vary. The same is true of the iterates.
\item If the series converge and the columns extend holomorphically along a common path, then at its endpoint, on the branch so obtained, the columns for varying inputs and functionals span the full coordinate space of the channels. This applies separately to products and to iterates.
\end{enumerate}
\end{lemma}

\begin{proof}
Form a single inner field with one component for each listed operator on the two inner inputs. Its coefficients as the inputs vary span the direct sum of the output modules with one copy for each component. Indeed their span is a submodule by the intertwining commutator formula. If proper, some nonzero module map to a simple summand would kill it, giving a linear relation on the list for that summand.

In a relation on products take the coefficient at intermediate weight $t$ in the expansion at zero. By the preceding paragraph the inner coefficients span the entire weight-$t$ space of the direct sum, even when exponents coincide. Testing one copy at a time gives a relation on the outer operators evaluated at $1$. Homogeneous matrix coefficients are monomials, so this relation is zero by independence. For iterates remove $z^{D-C-A-B}$ and use powers $((1-z)/z)^{t-A-B}$. This proves \textup{(1)}.

A row killing the columns at one point kills all their derivatives there, by applying powers of $L(-1)$ to the state at $z$. For iterates the derivative of $1-z$ cancels the part differentiating the first input in the translation of the inner product. The row therefore gives a relation of functions, and \textup{(1)} applies to their expansions.
\end{proof}

\begin{lemma}\label[lemma]{lem:analyticeval}
Let $V$ be a regular VOA of CFT type with the formal data of \cref{thm:arithmetic}. In \eqref{eq:modulefour} fix homogeneous inputs over the resulting number field, taking $v$ in the restricted linear dual of the output. The vector of product channels, or that of iterate channels, can be evaluated with certified errors at any specified rational point $1/2<z<1$. In particular one can always use $z=2/3$.
\end{lemma}

\begin{proof}
\emph{One equation for both expansions.}
Write $f(z)$ for the product vector and $m$ for its length, assumed positive. By \cite[Theorems 3.5 and 3.7 and Remark 3.8]{HDiff} the expansions in \cref{sec:fusion} apply. In particular the iterate vector is obtained from $f$ by a constant invertible matrix on the overlap. We do not know this matrix yet, but any scalar differential equation for $f$ works for the iterates as well.

Use the following local coordinates, with $\delta=D-A-B-C$. The third column gives the factor for intermediate weight $t$ in \eqref{eq:modulefour} and its iterate.
\begin{equation}\label{eq:twocharts}
\begin{array}{c|c|c|c}
    & x & \text{factor} & \partial=z(1-z)\,d/dz\\ \hline
 \text{product} & z & x^{t-B-C} & (1-x)x\,d/dx\\
 \text{iterate} & (1-z)/z & z^\delta x^{t-A-B} & -x\,d/dx
\end{array}
\end{equation}
Thus after a known power and a common factor, each series is an ordinary Taylor series on $|x|<1$, with computable coefficients. At $z=2/3$ we need $x=2/3$ and $x=1/2$.

Let $\nu_0=h_{\min}-B-C$, $\nu_1=h_{\min}-A-B$ and $\nu_\infty=h_{\min}+B-D$ be the order bounds for $f$ in the $z$-sphere. Put $\nu=\nu_0+\nu_1+\nu_\infty$ and
\begin{equation}\label{eq:odedegree}
            l=\max\{0,\lfloor m(m+1)/2-m\nu\rfloor\}.
\end{equation}
Using only the expansion of $f$ at zero, solve for polynomials satisfying
\begin{equation}\label{eq:algode}
    \sum_{j=0}^d p_j(z)\partial^j f=0,\qquad
    d\le m,\quad \deg p_j\le l-j,\quad p_d(0)=1 .
\end{equation}
Here a negative degree bound requires the zero polynomial. The choice of $\partial$ preserves orders at $0,1$ and loses at most one at infinity. Thus the left side has orders at least $\nu_1,\nu_\infty-l$ at $1,\infty$. Its components span a space stable under continuation of dimension at most $m$. By \eqref{eq:sphereorders} it is enough to kill all terms at zero of order below any $K_0$ satisfying
\[
                  K_0+\nu_1+\nu_\infty-l>(m-1)/2 .
\]
This gives finite linear systems over the number field.

To see that one is solvable, take a basis $f_i$ of the scalar span of $f$, of size $d$. If $d=0$ take $p_0=1$. Otherwise the signed minors $W_j$ deleting column $j$ of $(\partial^j f_i)_{1\le i\le d,\,0\le j\le d}$ give an equation by determinant expansion. At zero choose the basis with distinct leading exponents. By the Vandermonde determinant, $W_d$ has order $\alpha$ equal to their sum and no other minor has smaller order. At one repeat this argument in a basis adapted there, using the negatives of the exponents. A basis change scales all minors by the same constant. Write $\beta$ for the order of $W_d$ there.

The minors have common scalar monodromy. Dividing them by $z^\alpha(1-z)^\beta$ removes it, since loops at zero and one generate. The quotients are entire. At infinity the orders of the minors are at least $d\nu_\infty-d(d+1)/2+j$, by adding the differentiation orders in the surviving columns. Since $\alpha\ge d\nu_0$ and $\beta\ge d\nu_1$, the quotients are polynomials of degrees at most
\[
              \lfloor d(d+1)/2-d\nu\rfloor-j\ \le\ l-j
\]
by convexity on $[0,m]$. The quotient formed from $W_d$ is nonzero at zero by the definition of $\alpha$. Scaling all quotients by the same constant gives $p_d(0)=1$.

\emph{A tail estimate on one circle.}
For $d=0$ all components vanish. Otherwise write a component in \eqref{eq:twocharts} as $a(x)x^\lambda h(x)$, with $a=1$ or $(1+x)^{-\delta}$, taking $\lambda$ from the lowest intermediate weight. Put $E=x\,d/dx$. Conjugating by $a(x)x^\lambda$ replaces $E$ by $E+\lambda+(Ea)/a$ with rational coefficients. Solving for $E^dh$ gives a computable rational system
\[
             EY=M(x)Y,\qquad
             Y=(h,Eh,\ldots,E^{d-1}h)^{\mathsf t}
                  =\sum_{j\ge0} y_j x^j .
\]

For the desired argument $x_*$ choose a rational $R$ with $x_*<R<1$, avoiding the moduli of the finitely many poles of $M$. The matrix $M$ may have poles inside the circle. The vector $Y$ itself is holomorphic on $|x|<1$ by convergence of the channel expansion, so the maximum principle below applies to $Y$ and its Taylor remainder.

Write $\|\cdot\|_R$ for the maximum on the circle, using the maximum norm on vectors and the row sum norm on matrices. Compute $K\ge\|M\|_R$ by bounding numerators and the distances to denominator roots. For $n>K$ put
\[
             P=\sum_{j<n}y_jx^j,\qquad Z=Y-P .
\]
Both $Z$ and $EZ$ vanish to order at least $n$. Thus $\|(EZ)(tx)\|\le t^n\|EZ\|_R$ for $|x|=R$, $0\le t\le1$, by the maximum principle applied to $x^{-n}EZ$. Integrating in $dt/t$ gives $n\|Z\|_R\le\|EZ\|_R$. Since $EZ=MZ+MP-EP$, applying the same maximum principle to $x^{-n}Z$ gives
\begin{equation}\label{eq:eulertail}
     \|Y(x_*)-P(x_*)\|\le
         \left(\frac{x_*}{R}\right)^n\frac{\|MP-EP\|_R}{n-K}.
\end{equation}
We may use $\sum_{j<n}(K+j)\|y_j\|R^j$ for the numerator. This stays bounded by convergence on a larger disc. For a smaller bound, after clearing the denominator of $M$ only terms of degree at least $n$ remain in the residual. Restore the known factor $a(x_*)x_*^\lambda$. This also works when $x_*$ itself is an apparent singularity of the equation.
\end{proof}

\begin{proof}[\hypertarget{proof-algcat}{Proof} of \cref{thm:algcat}]
Normalize the two unit channels by the module and opposite operators. The exchange matrices are algebraic and computable by \eqref{eq:skewio}, since the powers are rational and each coefficient uses only finitely many translations. For each target space, add coefficient rows in order of increasing weight cutoff until the basis matrix has full column rank. A vector in the common kernel would give a zero operator, so this stops. The same rows then give the coordinates of every exchanged operator.

For each set of four labels use $z=2/3$. By \cref{lem:pointspan} the iterate columns at this one point span the channel space. It suffices to use inputs in the chosen number field bases by multilinearity. Enumerate such inputs, increasing both their number and the precision in \cref{lem:analyticeval}, until a square matrix of iterate columns has determinant certified to be nonzero. Spanning proves termination. Invert this matrix and use the matching product columns to compute the fusing matrix with arbitrarily small certified errors. By the vertex tensor category identification these matrices and the exchanges give the associator and braiding, with the choices in \cref{sec:fusion}.

\emph{Passing from approximations to a category over a number field.}
Use the given simple labels and fusion spaces, fixing the unit bases. The arrays of associators and braidings for braided fusion categories with these data form a constructible set over $\overline{\Q}$. Indeed take the invertible matrices between the indicated direct sums of tensor products of fusion spaces and impose the unit, pentagon and hexagon identities on simple labels. Require duality maps solving the two duality identities for each simple label. These are finite polynomial conditions with existential variables, since the additive category consists of sums of the finitely many labels. Extend all maps additively. The prescribed scalar twists can also be imposed by the balancing identity.

The product of the general linear groups changing the nonunit fusion bases has finitely many orbits by \cite[Theorem 2.28 and Remark 2.33]{ENO1}, since the number of labelings is finite. Each orbit is relatively open. For closedness of the orbits of associators see \cite[Lemma 3.3]{HT}. We include the dimension argument for the braided case, since the algorithm needs to distinguish orbits at finite precision.

A stabilizer consists of the tensor structures on the identity functor respecting the braiding, normalized at the unit. There are finitely many up to tensor isomorphism by \cite[Theorem 2.31]{ENO1}. Within one isomorphism class the structures are obtained by changing one scalar per nonunit label. The kernel of this action consists of the monoidal automorphisms of the identity. If such an automorphism acts by $u$ on a simple $X$, it acts by $u^m$ on each summand of $X^{\otimes m}$. For $0\le m\le r(V)$ choose one simple summand in each tensor power, starting with the unit. Two chosen labels coincide, so the corresponding powers of $u$ agree. Hence $u$ has order at most $r(V)$ and the kernel is finite. Thus all stabilizers have dimension $r(V)-1$. All orbits have the same dimension, and the boundary of an algebraic group orbit has smaller dimension. Hence each orbit is relatively closed and therefore relatively open.

Compute closed rational boxes containing the actual arrays, of diameters tending to zero. Test by quantifier elimination over real closed fields whether every two valid arrays in the box differ by the indicated changes of bases, expressing complex entries by real and imaginary parts. The test eventually succeeds by relative openness. The box contains a valid array with algebraic entries, since the conditions and the box are defined over the real algebraic numbers. Find one by elimination. This yields the promised number field model. Testing for changes of basis and label permutations between the models, imposing equality of the twists if required, decides equivalence. For strongly rational VOAs preserving the twists gives ribbon equivalence. Comparing the central charges as well then decides equality of bulk genera.
\end{proof}

\subsection{Fields of definition for intertwining operators}

We record the uniform field statement for the formal coefficients separately. By \cref{thm:algcat} a further finite extension gives models of all the braided categories, possibly in other bases.

\begin{theorem}\label{thm:field}
Fix a real number $C$ and a positive integer $r$. There is a number field $K\subset\C$ with the following property. Every regular VOA $V$ of CFT type of rank at most $r$ satisfying either $c_{\rm eff}(V)\le C$, or $c(V)\le C$ and self-contragredience, admits a $K$-form. One can choose $K$-forms of all the simple modules and bases of all the spaces $\mathcal I_{ij}^p$ so that every coefficient of every basis intertwining operator maps the tensor product of the two input forms to the output form.
\end{theorem}

\begin{proof}
Use \cref{thm:regular,cor:bounded} to bound $\dim R_V$ in the two cases. Now \cref{thm:arithmetic} gives one number field $K$ for the VOAs, their simple modules and the coefficients in question.

Here is a direct reason why the intertwining operators require no further field extension once the modules are defined over $K$. Choose homogeneous bases over $K$. In an intertwining space of dimension $d$, choose $d$ scalar entries in \eqref{eq:weightout} giving coordinates. This is possible because all the entries together separate the operators. Normalize a basis by requiring its coordinate matrix to be the identity.

Extend $1$ to a $K$-basis of $\C$ and let $\pi:\C\to K$ take the coefficient of $1$. Apply it to every coefficient of each basis operator. The weights fix the powers of $z$, and the coefficient identities \eqref{eq:iojac} are finite linear equations over $K$. Thus we still have intertwining operators with the same coordinates. By uniqueness they are unchanged, so every coefficient lies in $K$.

The same argument gives the contragredient pairings over $K$. The equations for a map to the contragredient are linear over $K$ by the adjoint formula. For two simple modules paired this way, normalize one nonzero entry to one and use Schur's lemma. For the invariant form of a self-contragredient $V$ take the vacuum entry.
\end{proof}


\section{Embeddings and gluing}\label{sec:embeddings}

The gluing principle of M\"oller and Rayhaun \cite[Proposition 3.8]{MR} reduces finiteness in other genera to an embedding problem inside holomorphic VOAs. In \cite[Proposition 3.16]{MR} the fixed subalgebra is a tensor product of simple affine VOAs at positive integral levels, so one can use finiteness of Lie algebra embeddings. We prove an embedding theorem without assuming generation in weight one.

\subsection{Zero modes with values in a module}

Use the opposite field of \cref{sec:vacext}, now for an ordinary module $M$ over $U$. For $u\in M_1$ the map $u^{\rm op}_0$ is a zero-mode derivation into $M$ in the terminology of Qi \cite[Definition 2.7]{Qi}. The following lemma gives equality in the dimension bound of \cite[Proposition 2.9]{Qi} for the conformal grading under rationality. For $M=U$ compare \cite[Lemma 5.1]{Han}.

\begin{lemma}\label[lemma]{lem:modulezero}
Let $U$ be regular of CFT type and $M$ an irreducible $U$-module. Then
\[
 \{u\in M_1\mid u^{\rm op}_0 U=0\}=T_M M_0 .
\]
\end{lemma}

\begin{proof}
This is \cref{prop:vacext} and regularity, as in \cref{cor:onekernel}.
\end{proof}

\subsection{Embeddings of graded vertex algebras}

A graded vertex algebra embedding preserves the vacuum, the products and the grading. The conformal vectors can differ. For a vertex subalgebra $U\subset H$ put
\[
        \operatorname{Com}_H(U)=\{v\in H\mid a_j v=0,\ a\in U,\ j\ge0\}.
\]
Following \cite[Section 2]{CL}, an embedding of vertex algebras underlying VOAs is \emph{semi-conformal} if it intertwines $L(n)$ for every $n\ge0$. For a VOA $H$ of CFT type, the criterion in \cite[Theorem 3.11.12]{LL}, \cite[Section 2]{CL} asks that the image of $\omega_U$ be of weight two and killed by $L_H(1)$. We show that when $U$ is regular of CFT type the second condition follows from the grading.

\begin{proposition}\label[proposition]{prop:semiconf}
Let $U$ be regular of CFT type and $H$ a VOA of CFT type. Every graded vertex algebra embedding $U\to H$ is semi-conformal. Identifying $U$ with its image and writing $e$ for the image of $\omega_U$, one has
\[
 \omega_H-e\in\operatorname{Com}_H(U),\qquad
 \ker(T_H-e_0)=\operatorname{Com}_H(\operatorname{Com}_H(U)).
\]
\end{proposition}

\begin{proof}
We show that $s=L_H(1)e$ vanishes. The difficulty in applying \cref{lem:modulezero} to $s$ is that skew symmetry in $H$ uses $T_H$, whereas the opposite field for $U$ uses $T_U=e_0$. Put
\[
         T'=T_H-T_U,\qquad R=H/T'H .
\]
Since the two translations agree on $U$, $T'$ commutes with all $U$-modes. Thus $R$ is a weak $U$-module graded by the original degrees of $H$. The two translations agree on $R$, although the original degree operator need not be $e_1$. Writing bars for classes in $R$, skew symmetry gives
\begin{equation}\label{eq:onetranslation}
   \overline{Y_H(v,z)b}=e^{zT_U}Y_R(b,-z)\bar v
                       =Y^{\rm op}(\bar v,z)b\qquad(v\in H,\ b\in U).
\end{equation}

There are two identities to check. First, $e_1s=s$. Indeed applying $L_H(1)$ to $e_1e=2e$ gives $2s=s_1e+e_1s$ since $e_2e=0$, and $s_1e=e_1s$ by skew symmetry and $T_H H_0=0$. Second, $s_0 U\subset T'H$. For $b\in U$, using $e_0 b=T_H b$ gives
\[
   2e_1 b+s_0 b=[L_H(1),e_0]b=2L_H(0)b+T'L_H(1)b .
\]
The grading agrees on $U$, so $s_0 b=T'L_H(1)b$.

By \eqref{eq:onetranslation}, $\bar s^{\rm op}_0 U=0$. The class $\bar s$ has $U$-weight one, so $\bar s\in T_U R$ by \cref{lem:modulezero}, applied to each simple summand of $R$ using regularity. Now take degree one in the original grading of $H$. We get
\[
                 s\in T_U H_0+T'H_0=0 ,
\]
since both translations kill the vacuum.

Now $e_0\omega_H=T_H e$ by skew symmetry, so $T_U$ kills $\omega_H-e$. For every $a\in U$ the identity $[T_U,a_{j+1}]=-(j+1)a_j$ and descending induction show that $a_j$ kills this difference for $j\ge0$. This proves the commutant assertion, and by skew symmetry it proves semi-conformality. If $a\in\operatorname{Com}_H(U)$ then $[T',a_{j+1}]=-(j+1)a_j$. The same induction proves that $\ker T'$ lies in the double commutant. The reverse inclusion follows by taking the zeroth mode of $\omega_H-e$.
\end{proof}

\subsection{Regular fibers in families}\label{sec:families}

A family of graded vertex algebras on a $\C$-scheme $S$ will mean a graded $\mathcal O_S$-module with $\mathcal O_S$-linear vacuum and translation and $\mathcal O_S$-bilinear mode maps in the prescribed degrees, satisfying the vertex algebra identities. We require lower truncation locally on sections. For families of VOAs of CFT type we require nonnegative grading induced by the conformal vector, with degree zero freely generated by the vacuum and with finite-dimensional homogeneous pieces on each geometric fiber.

\begin{lemma}\label[lemma]{lem:geometric}
For any algebraically closed extension $K/\C$, scalar extension induces a bijection on isomorphism classes of regular VOAs of CFT type.
\end{lemma}

\begin{proof}
Here an ordinary module has diagonalizable $L(0)$, finite-dimensional eigenspaces and weights bounded below in each coset of $\Z$ in the ground field. We use the following test. A VOA is regular precisely when every cyclic weak module is ordinary and each of its submodules is a direct summand. Indeed in the regular case a cyclic module is a finite sum of simple ordinary modules. Conversely the complement condition makes each cyclic module semisimple, and submodules of ordinary modules are ordinary. Every module is a sum of its cyclic submodules.

\emph{Transporting the test.}
Let the VOA be defined over a countable field $k$ embedded in two uncountable algebraically closed fields $F,G$ of characteristic zero. Every countable field extension $k'/k$ embeds over $k$ into either field. Indeed $F\otimes_k k'$ is a nonzero countably generated $F$-algebra, so the residue field argument in \cref{lem:commonfiber} gives an $F$-algebra map to $F$. Its restriction to $k'$ is an embedding. The same holds for $G$.

Assume regularity over $G$. Over $F$ choose a cyclic weak module $M$ and any submodule $U$. A basis adapted to $U$ is at most countable since mode words on one generator span $M$. Enlarge $k$ inside $F$ by the mode matrices, the generator and expressions for the basis vectors in terms of this generator. Embed the enlarged field in $G$. This gives a cyclic module there with the indicated submodule.

Over $G$ choose an $L(0)$-eigenbasis and a module retraction onto the submodule. Adjoin the change of basis and its inverse, the weights and the matrix of the retraction. This is still a countable extension, so it embeds back in $F$ extending the inverse of the preceding embedding. We obtain an eigenbasis of $M$ with the same multiplicities and integer weight differences, and a retraction onto $U$. This proves regularity over $F$.

\emph{Isomorphism classes.}
For a regular VOA over $K$, embed the field generated by its graded structure constants and $\overline{\Q}$ in $\C$ over $\overline{\Q}$. The resulting complex VOA is regular by the test above, hence isomorphic to one defined over $\overline{\Q}$ by \cref{thm:arithmetic}. Transport the matrices of this isomorphism and its inverse back to $K$ by the same countable extension argument. Conversely regularity persists on extension from $\C$ to $K$ by the test. Injectivity follows from the same isomorphism equations over $\C$ as in \cref{lem:commonfiber}.
\end{proof}

\begin{theorem}\label{thm:family}
Let $V$ be a regular VOA of CFT type and let $\mathcal H$ be a family of $\Z$-graded vertex algebras over a $\C$-scheme $S$, with nonzero fibers and finite locally free homogeneous pieces. The functor of graded vertex algebra embeddings
\[
           V\otimes_\C\mathcal O_S\longrightarrow\mathcal H
\]
is represented by a smooth affine $S$-scheme of finite presentation. Its image in $S$ is open, and embeddings exist \'etale locally over this image.

If $\mathcal H$ is a family of VOAs of CFT type, the scheme of VOA isomorphisms from the constant family with fiber $V$ is also smooth affine of finite presentation over $S$. In fact it is the restriction of the embedding scheme to the open and closed locus where the graded ranks agree in the finite set of degrees
\begin{equation}\label{eq:isotest}
        \{2\}\ \cup\ \{h_M\in\Z_{>0}\mid M\text{ is a simple }V\text{-module}\}.
\end{equation}

More generally, in a family of VOAs of CFT type with quasi-coherent homogeneous pieces, fix an integer $D\ge1$ and assume that the pieces in degrees $0,\ldots,2B_D$ are locally of finite type. Both loci
\[
 \{s:\dim R_{\mathcal H(\bar s)}\le D\},\qquad
 \{s:\dim R_{\mathcal H(\bar s)}\le D,\ \mathcal H(\bar s)\text{ regular}\}
\]
are open. The second is a finite disjoint union of open subschemes on each of which the family is \'etale locally isomorphic to a single constant regular VOA. Here $\bar s$ denotes a geometric point over $s$.

If the pieces are locally of finite type in all weights, the $C_2$-cofinite and the regular loci are open without fixing $D$. On a nonempty connected base with all geometric fibers regular, there is a single complex VOA $V$ such that the family is \'etale locally isomorphic to $V\otimes_\C\mathcal O_S$ throughout $S$. For $S$ of finite type over $\C$ one need only test the complex fibers.
\end{theorem}

\begin{proof}
\emph{One scheme of homomorphisms.}
We first explain which pieces of the target need to be locally free. Use the finite homogeneous presentation of $V$ in \cref{prop:presentation}. We only require finite local freeness in the degrees of the generators and relations, and a vacuum line that stays free after base change. Other homogeneous pieces may be quasi-coherent. In the first assertion of the theorem these conditions hold because the vacuum is nonzero in every fiber, hence locally part of a basis in degree zero.

The relations give finitely many polynomial equations in the vector bundles of possible images of the generators. Indeed over a test ring $R$ one applies the presentation to the underlying complex vertex algebra and then extends the map $R$-linearly. This gives an affine scheme of finite presentation over $S$. All these maps are injective. The kernel in $V\otimes R$ is a $V$-submodule of a direct sum of copies of the simple adjoint module. A nonzero kernel would therefore meet $\vac\otimes R$, contrary to the vacuum condition.

For an affine test scheme $\operatorname{Spec} R\to S$ and $I\subset R$ with $I^2=0$, the sections of each pulled-back homogeneous piece surject onto its sections modulo $I$ by quasi-coherence. The kernel in the graded vertex algebra is square-zero by $R$-bilinearity. A graded homomorphism over $R/I$ restricts to a complex homomorphism on $V$. Lift it by \cref{thm:reglift} and extend $R$-linearly. This proves smoothness by the infinitesimal criterion \cite[Tag 02H6]{Stacks}. Smooth morphisms are open and admit \'etale local sections over their image \cite[Tag 055U]{Stacks}.

\emph{When is an embedding an isomorphism?}
For targets of CFT type assume finite local freeness also in the degrees in \eqref{eq:isotest}. Matching the ranks of $V$ there is an open and closed condition. Over this locus the map is an isomorphism in those degrees by fiberwise injectivity. In particular the target conformal vector has a preimage in degree two, which explains the separate inclusion of $2$ in \eqref{eq:isotest}. The difference between this preimage and $\omega$ has modes $0,1$ zero on $V\otimes R$. Thus it is zero by the coefficientwise argument of \cref{cor:ungraded}.

The cokernel is now a weak $V$-module with its conformal grading, concentrated in positive integral weights. If nonzero, it contains an irreducible ordinary summand by regularity, so is nonzero in a degree in \eqref{eq:isotest}. This proves surjectivity and the description of the isomorphism scheme over all test rings.

\emph{Finding neighborhoods with the required ranks.}
For the first bounded locus use \eqref{eq:dimensiontest}, which holds over every algebraically closed extension of $\C$ by embedding the countable field of structure constants in $\C$. The direct sum of the cokernels defining the $C_2$-quotient in weights through $B_{D+1}\le2B_D$ is quasi-coherent of finite type. Its formation commutes with passage to a fiber. Upper semicontinuity of fiber dimension proves openness.

Let $s$ lie in the regular part of this locus. The geometric fiber is obtained from a regular complex VOA $V$ by \cref{lem:geometric}. The fiber over the residue field is simple, since an ideal extends to an ideal of the geometric fiber. In each degree $j$ through $2B_D$ choose a basis in the residue field fiber. The linear forms
\[
          a\longmapsto b_{d+j-1}a\in\mathcal H(s)_0,\qquad b\in\mathcal H(s)_d ,
\]
as $d,b$ vary, separate all vectors in the degree-$j$ fiber by simplicity and \eqref{eq:singlemode}. Choose enough such rows to give an invertible square matrix on the basis. Lift the basis and the states $b$ to local sections. The matrix remains invertible near $s$ and the lifted basis generates there by finite generation and Nakayama's lemma. This proves local freeness near $s$ in all the specified degrees, including those of rank zero.

These degrees include \eqref{eq:isotest} by \cref{prop:hd} and \eqref{eq:BD}. For $D\ge2$ they include all degrees of the generators and relations in \cref{prop:presentation}, since no relation of negative degree was needed. For $D=1$ the fiber is the vacuum VOA and has no positive generators. Thus after shrinking about $s$ the same smooth scheme of homomorphisms already parametrizes isomorphisms.

The image contains $s$ and admits \'etale local sections. Taking the union of such neighborhoods for each isomorphism class, we obtain disjoint open sets by \cref{lem:geometric}. There are finitely many classes for fixed $D$ by \cref{thm:arithmetic}. For pieces locally of finite type in every weight take the union over $D$. On a connected nonempty base on which it is the whole base, only one such image occurs. If the base is of finite type over $\C$, it suffices to test regularity on complex fibers since any nonempty closed subset contains a complex point.
\end{proof}

On each open set for a fixed isomorphism class the isomorphism scheme is a torsor for $\Aut(V)$ in the \'etale topology. Thus the theorem allows nontrivial gluing by automorphisms even when all fibers are isomorphic.

\begin{corollary}\label[corollary]{cor:gradedlocal}
Let $(A,\mathfrak m)$ be any commutative local $\C$-algebra with residue field $\C$, and let $B$ be a $\Z$-graded vertex algebra over $A$ with each homogeneous piece finitely generated over $A$. Suppose a graded isomorphism $B/\mathfrak m B\simeq V$ is given for a regular VOA $V$ of CFT type. Put $A'=A/\operatorname{Ann}_A B$.
\begin{enumerate}
\item Each $B_n$ is free over $A'$ of rank $\dim V_n$. In particular, if the vacuum has zero annihilator then $B$ is free over $A$.
\item The given isomorphism lifts after an \'etale neighborhood of the closed point of $\operatorname{Spec} A'$. If $A$ is henselian, it lifts to a graded isomorphism $B\simeq V\otimes_\C A'$ over $A'$ itself. If a conformal vector induces the grading of $B$ and reduces to that of $V$, the isomorphisms preserve it.
\end{enumerate}
Neither a flatness assumption nor a nilpotence assumption is needed.
\end{corollary}

\begin{proof}
Part \textup{(1)} only uses simplicity and CFT type of the special fiber. By Nakayama's lemma the negative pieces vanish and $B_0=A'\vac$ since the annihilator of the vacuum is that of $B$. For each $n>0$ use the single modes into the vacuum line from the proof of \cref{thm:family}. It uses only the graded products and the equality $B_0=A'\vac$. The lifted basis generates over the local ring and is independent by its invertible evaluation matrix.

Apply \cref{thm:family} over $\operatorname{Spec} A'$ to the underlying graded family. By part \textup{(1)} the embedding scheme already parametrizes isomorphisms, degree by degree. A smooth morphism has an \'etale local section through the specified complex point by the construction in \cite[Tag 055U]{Stacks}. For henselian $A$, its quotient $A'$ is henselian by the simple-root criterion, and the pointed \'etale neighborhood admits a section \cite[Tag 04GG]{Stacks}. The conformal vector assertion follows as in \cref{thm:family}.
\end{proof}

\subsection{Finitely many orbits of embeddings}

For the two orbit counts we use only the assertion about derivations in \cref{thm:reglift}. A tangent vector to the space of embeddings of $U$ in $H$ is a derivation into $H$. For subalgebras generated in bounded degrees we will read the tangent vector in a quotient of $H$. In both cases a single zero mode gives the tangent vector.

\begin{lemma}\label[lemma]{lem:orbitrank}
Let a group act on the complex points of a scheme $Z$ of finite type over $\C$. Suppose that through each $z$ we have a holomorphic map $a\mapsto\phi_z(a)$ near zero in a fixed finite-dimensional complex vector space, with $\phi_z(0)=z$ and image in its orbit. Assume that the differential $D_z$ at zero depends algebraically on $z$ in local coordinates. The points where $\operatorname{im}D_z=T_zZ$ meet at most one orbit per irreducible component.
\end{lemma}

\begin{proof}
In a chart with $n$ coordinates let $J_z$ be the Jacobian of the defining equations. We have $J_zD_z=0$, so the condition is
\begin{equation}\label{eq:orbitrank}
                   \operatorname{rank}J_z+\operatorname{rank}D_z=n .
\end{equation}
Since the sum is at most $n$, this is the union over $r$ of the open conditions $\operatorname{rank}J_z\ge r$, $\operatorname{rank}D_z\ge n-r$.

Choose equations whose differentials give a basis of the row space of $J_z$. Near $z$ their common zeros form a complex manifold with tangent space $\ker J_z$. Under \eqref{eq:orbitrank} the map $\phi_z$ is a submersion onto this manifold near $z$. Thus the orbit contains an analytic neighborhood of $z$ in $Z$. This also proves smoothness at $z$. Indeed the remaining equations vanish on a neighborhood in that manifold, so the dimension at $z$ is $\dim\ker J_z$, equal to the tangent dimension.

On each irreducible component the open set in \eqref{eq:orbitrank}, if nonempty, is connected also in the analytic topology \cite[Proposition 2.4]{SGAone}. Its partition by orbits is a partition into open subsets and hence has only one part.
\end{proof}

\begin{theorem}\label{thm:embedding}
Let $U$ be regular of CFT type and $H$ a $\Z$-graded vertex algebra with finite-dimensional graded pieces. Assume $H\ne0$. The scheme of graded vertex algebra embeddings $U\to H$ is smooth and affine of finite type. There are only finitely many orbits under postcomposition by the group generated by $\exp(u_0)$, $u\in H_1$. If $H$ is a VOA of CFT type this group lies in $\Aut(H)$.
\end{theorem}

\begin{proof}
As in the construction of the embedding scheme in \cref{thm:family}, specify the images of finitely many homogeneous generators and impose all relations among their mode words. This gives a closed subscheme of a finite-dimensional affine space, and every map it parametrizes is injective by simplicity and the vacuum condition. We can prove smoothness here at the same time as finiteness of the orbits.

Each $u_0$ for $u\in H_1$ is a degree-zero derivation, so it exponentiates on the finite-dimensional graded pieces. In the VOA case $u_0\omega_H=0$ by skew symmetry since $L_H(1)u$ is a multiple of the vacuum. This proves the automorphism assertion.

At an embedding $\iota$ a tangent vector is a graded homomorphism $\iota+\e\delta$ over $\duals$. Comparing coefficients of $\e$ gives
\[
          \delta(a_jb)=(\iota a)_j\delta b+(\delta a)_j\iota b .
\]
Here $H$ is a weak $U$-module via $\iota$, with compatible translation $T_H$. By skew symmetry the second term is the right action for this translation. Thus \eqref{eq:reginner} gives
\begin{equation}\label{eq:grasstangent}
                 \delta a=u_0\iota a
                      \qquad\text{for some }u\in H_1\text{ and all }a\in U.
\end{equation}
This is the differential of $u\mapsto\exp(u_0)\iota$ at zero, linear in the images of the generators. Now apply \cref{lem:orbitrank} and the smoothness observation in its proof.
\end{proof}

\subsection{Allowing the source to vary}\label{sec:varysource}

There is a second finiteness theorem for embeddings in which no character bound is needed. We count the images together with their conformal vectors. We allow arbitrary mode indices in the generation hypothesis.

\begin{theorem}\label{thm:varysource}
Let $H$ be a $\Z$-graded vertex algebra with finite-dimensional graded pieces. Let $G$ be the group generated by the $\exp(u_0)$ for $u\in H_1$. For any collection of regular graded vertex subalgebras $U$ of CFT type in $H$, the following are equivalent.
\begin{enumerate}
\item The pairs $(U,\omega_U)$ meet only finitely many $G$-orbits.
\item There is a common $n$ such that each $U$ is generated as a vertex algebra by $U_{\le n}$.
\end{enumerate}
In particular neither the central charges nor the numbers of simple modules have to be specified. No double commutant hypothesis is needed.
\end{theorem}

\begin{proof}
Each regular $U$ is $C_2$-cofinite and hence finitely generated, giving the necessity. Assume \textup{(2)}, enlarging $n$ to at least two. We may fix the dimensions in degrees $0,\ldots,n$. A point $(U_0,\ldots,U_n)$ determines $U$ by generation. It also determines $\omega_U$. Indeed two conformal vectors giving the grading differ by a vector of weight two with modes $0,1$ zero, which vanishes by the argument in \cref{cor:ungraded}. Thus we need only consider subspaces.

In the product of Grassmannians of subspaces $W_i\subseteq H_i$ of the chosen dimensions impose $W_0=\C\vac$ and the following condition. Every word formed from the $W_i$ and the vacuum by taking modes, with output degree $0\le j\le n$, must have value in $W_j$. Allow all bracketings, indices and intermediate degrees. Each word imposes closed equations on the tautological bundles. The resulting scheme $Z$ is of finite type by Noetherianity. It is $G$-stable and contains all the points under consideration.

\emph{Reading the tangent vector in a quotient.}
A tangent vector at $(U_i)_i$ gives direct summands $\widetilde W_i\subseteq H_i\otimes D$ lifting $U_i$, with $D=\duals$. Let $B$ be the graded vertex subalgebra over $D$ they generate. Its image under reduction $H\otimes D\to H$ is $U$ by generation. Put
\[
                 M=\{v\in H\mid \e v\in B\}.
\]
This space measures the ambiguity of the first-order term in a lift of $a\in U$. Thus we have a graded linear map
\[
      \delta:U\longrightarrow H/M,\qquad
             \delta a=v+M\quad\text{if }a+\e v\in B .
\]
The space $M$ is stable under $T_H$ and the action of $U$, since $(a+\e v)_j\e m=\e a_jm$ for $m\in M$. Hence $H/M$ is a weak $U$-module with translation induced by $T_H$. Multiplying two lifts gives
\[
                \delta(a_jb)=a_j\delta b+(\delta a)_j b ,
\]
where the right action descends by skew symmetry. By \eqref{eq:reginner} we have $\delta a=u_0a+M$ for a representative $u\in H_1$.

For $0\le i\le n$ the word conditions give $B_i=\widetilde W_i$. Since this is a direct summand, $\e v\in B_i$ holds exactly when $v\in U_i$. Thus $M_i=U_i$ throughout the required range. The original Grassmannian tangent vector is therefore
\[
           U_i\longrightarrow H_i/U_i,\qquad a\longmapsto u_0a+U_i
                         \qquad(0\le i\le n).
\]
No assertion about freeness of $B$ in higher degrees is needed.

In Grassmannian charts the differential of $u\mapsto\exp(u_0)(W_i)_i$ is algebraic in the $W_i$. It is given by restriction of $u_0$ to $W_i$ followed by projection to $H_i/W_i$. We have just verified \eqref{eq:orbitrank} at every point we wish to count. Apply \cref{lem:orbitrank} to $Z$.
\end{proof}

\subsection{The possible central charges in a fixed target}\label{sec:chargeid}

The argument of \cref{thm:varysource} does not bound the charges directly. We now show that the corrected charges belong to a finite set even without a generation bound. We use the idempotent equation in degree two, as in the study of semi-conformal vectors \cite[Section 2]{CL}. Here the target need not have a conformal vector, and its grading can have negative degrees.

\begin{lemma}\label[lemma]{lem:chargeid}
Let $H\ne0$ be a $\Z$-graded vertex algebra with finite-dimensional graded pieces. Consider the affine scheme of pairs $(p,c_p)\in H_2\times\C$ defined by
\begin{equation}\label{eq:chargeid}
              p_1p=2p,\qquad p_3p=(c_p/2)\vac .
\end{equation}
The values of $c_p$ at points where its differential on the tangent space is zero form a finite set. This finite set contains the corrected charge $c(U^\sigma,\Omega)$ in \eqref{eq:correction} for every regular graded vertex subalgebra $U$ of CFT type in $H$. From the two indicated products and the vacuum over the algebraic numbers this finite set is computable.
\end{lemma}

\begin{proof}
The zero differential condition says that the row for $dc_p$ belongs to the row space of the Jacobian in \eqref{eq:chargeid}. It is constructible by matrix ranks. On each smooth irreducible locally closed piece of this set the function has zero differential and is therefore constant, in characteristic zero. This proves finiteness, and elimination gives the assertion about computation.

\emph{A retraction respecting translation.}
We may assume $U\ne\C\vac$, since $(0,0)$ satisfies the zero differential condition. Use the quotient in \eqref{eq:onetranslation}, with $T'=T_H-(\omega_U)_0$. The argument there needs only the translation on $H$. Here $H$ can have negative degrees, so we first check that the vacuum survives in the quotient. We claim $U\cap T'H=0$. Otherwise simplicity and commutation with the $U$-action would give $T'v=\vac$ for some $v\in H_{-1}$. For each nonzero $u_j\in U_j$ this would give
\[
          v_{-1}^{\,j}u_j\in H_0,\qquad
          (T')^j v_{-1}^{\,j}u_j=j!u_j,\qquad
          (T')^{j+1}v_{-1}^{\,j}u_j=0 ,
\]
since $T'$ is a derivation killing $U$. There are arbitrarily large such $j$, by injectivity of translation in positive weights. These vectors would be linearly independent in $H_0$.

Thus $U$ embeds in the weak $U$-module $H/T'H$. By regularity it has a $U$-linear retraction there, which we can take graded by passing to the degree-zero component. Composition with the quotient gives a map $\pi\colon H\to U$ respecting translation, since $T_H$ acts on the quotient by $(\omega_U)_0$. In particular
\[
        \pi(a_jv)=a_j\pi(v),\qquad \pi(v_ja)=\pi(v)_ja
                 \qquad (a\in U,\ v\in H),
\]
the second identity by \eqref{eq:onetranslation} and $U$-linearity of the retraction.

\emph{Evaluating the differential.}
Set $p=\Omega$ in $U_2$. We have $p_2 U_1=0$ by the choice $2a_1x=L_U(1)x$ before \eqref{eq:correction}. Let $(y,\gamma)$ be tangent to \eqref{eq:chargeid} at this point and put $z=\pi(y)$. Project both linearized equations to $U$. Since $T_H U_0=0$ and negative degrees of $U$ vanish, skew symmetry gives
\[
          2z=2p_1z-T_H p_2z,\qquad
                     (\gamma/2)\vac=2p_3z .
\]
Apply $p_3$ to the first equation. The Virasoro relations give $p_3p_1z=2p_3z$, since $p_1$ kills $U_0$. Also $p_3T_Hp_2z=3p_2^2z=0$. Hence $p_3z=0$ and $\gamma=0$.
\end{proof}

\begin{corollary}\label[corollary]{cor:subalgebras}
For any collection of regular graded vertex subalgebras $U$ of CFT type in a fixed $\Z$-graded vertex algebra $H$ with finite-dimensional graded pieces, the two conditions in \cref{thm:varysource} are also equivalent to an upper bound on the numbers $r(U)$ of inequivalent simple modules. In particular for a VOA $H$ of CFT type a rank bound alone gives finitely many $\Aut(H)$-orbits, with the conformal vectors.

If $H$ is a $C_2$-cofinite VOA of CFT type, every such subalgebra $U$ satisfies
\[
                            c_{\rm eff}(U)\le c_{\rm eff}(H).
\]
\end{corollary}

\begin{proof}
By \cref{lem:chargeid} the strongly rational VOAs $(U^\sigma,\Omega)$ have only finitely many possible central charges. Their ranks are at most $4r(U)$ by \cref{prop:regreduction}. Apply \cref{thm:rankintro}. Their effective central charges, which equal those of the original $U$, are therefore bounded. Now use \cref{thm:regular} for the possible sources and \cref{thm:embedding} for each source. The converse follows from invariance of the rank. In a VOA of CFT type every $u\in H_1$ satisfies $u_0\omega_H=0$ by skew symmetry.

For the last assertion compare the two graded dimensions in each weight. The vacuum character of $U$ has the growth in \eqref{eq:effgrowth}. The character of $H$ is a finite sum of simple characters, even if $H$ is nonsimple. Indeed every nonzero subquotient of the adjoint module has a nonzero space at one of the finitely many simple lowest weights by Zhu's correspondence. The sum of the dimensions at those weights bounds the length. By \eqref{eq:poltr} with inversion,
\[
 \limsup_{t\downarrow0}t\log\chi_H(it/(2\pi))
                         \le\pi^2 c_{\rm eff}(H)/6 .
\]
The polynomial factors and the different normalizations of the two characters do not affect the comparison. This proves the inequality.
\end{proof}

\subsection{A test in weights one and two}\label{sec:mixed}

We give a sufficient condition that uses neither a rank bound nor generators. Let $H$ be a VOA of CFT type and $U$ a regular graded vertex subalgebra of CFT type. Suppose
\[
       A=\operatorname{Com}_H(U),\qquad U=\operatorname{Com}_H(A).
\]
Put $e=\omega_U$, $f=\omega_H-e$, $T_e=e_0$, $T_f=f_0$. By \cref{prop:semiconf} and regularity we can write
\[
           H=\bigoplus_i M^i\otimes N^i,\qquad M^0=U,
\]
with pairwise inequivalent simple $U$-modules $M^i$ and multiplicity spaces $N^i$. The $e$-modes act on the first factor and the $f$-modes on the second. Since $e_1$ and $L_H(0)$ are commuting diagonalizable operators, $H$ has bidegrees for $e_1,f_1$, with $H_{\alpha,\beta}=\bigoplus_i M^i_\alpha\otimes N^i_\beta\subset H_{\alpha+\beta}$. The Lie algebras $\mathfrak u=U_1$ and $\mathfrak a=A_1$ act by zero modes, preserving both degrees and commuting with both translations. Put
\begin{equation}\label{eq:mixed}
   J_e=\left(\frac{H_{1,1}}{T_e H_{0,1}+T_f H_{1,0}}\right)^{
                                     \mathfrak u\oplus\mathfrak a}.
\end{equation}
For instance, if $H_1=0$ this simply tests the eigenspace of $e_1$ with eigenvalue one on $H_2$.

\begin{theorem}\label{thm:mixed}
In a fixed $H$ as above the number of $\Aut(H)$-orbits of such pairs $(U,e)$ with $J_e=0$ is at most
\[
                  (m+1)^2\max(2,m)^d,\qquad
                     m=\dim H_1,\quad d=\dim H_2 .
\]
For $J_e=0$ it suffices that one of $\mathfrak u,\mathfrak a$ have zero center and that every nonvacuum simple $U$-module $M$ occurring in $H$ satisfy
\begin{equation}\label{eq:nomixed}
                     (M_1/T_M M_0)^{\mathfrak u}=0 .
\end{equation}
If no nonvacuum simple $U$-module has integral lowest weight, both \eqref{eq:nomixed} and the double commutant condition are automatic.
\end{theorem}

\begin{proof}
In $H_2$ impose $e_1e=2e$ and $L_H(1)e=0$. Stratify by the two ranks of $T_e,T_f$ from $H_1$ to $H_2$. At a point under consideration, the tangent space to this stratum modulo the infinitesimal actions from $H_1$ injects into $J_e$.

Indeed for a tangent vector $y$ the derivative of the idempotent equation gives $e_1y\equiv y\bmod T_H H_1$. Take its class modulo $T_H H_1+T_e H_1$. This subspace is stable under $e_1$ by $[e_1,T_H]=[e_1,T_e]=T_e$. Its quotient in eigenvalue one is precisely the quotient in \eqref{eq:mixed}, since $T_H=T_e+T_f$. By \cref{prop:semiconf} the kernels of $T_f,T_e$ on $H_1$ are $\mathfrak u,\mathfrak a$, respectively, using \eqref{eq:vactrans} for $T_e$. For $u$ in either kernel we have $y_0 u$ in the image of the corresponding map, by the tangent equation for constant rank. As $u_0 y\equiv-y_0 u\bmod T_H H_1$, the class belongs to $J_e$.

Conversely the classes of infinitesimal actions vanish by $u_0e\equiv-T_e u\bmod T_H H_1$. If the class of $y$ is zero, subtracting such an action leaves $T_H v$ with $v\in H_1$. The remaining vector is killed by $L_H(1)$, so $2v=0$. This proves injectivity.

When $J_e=0$ the vectors $u_0 e$ span the tangent space of the stratum. Thus \cref{lem:orbitrank} applied to $u\mapsto\exp(u_0)e$ gives at most one orbit per component. The vector $e$ determines $U=\ker T_f$. There are at most $(m+1)^2$ strata. Each is open in a set defined by equations of degrees at most $D=\max(2,m)$, including the minors for the rank bounds. Such a set has at most $D^d$ irreducible components by B\'ezout. Indeed when intersecting successively with the equations the sum of $\deg(X)D^{\dim X}$ over the components cannot increase.

In the above $U$-decomposition of $H$ the quotient in \eqref{eq:mixed} is the sum of
\[
   (M^i_1/T_e M^i_0)\otimes (N^i_1/T_f N^i_0).
\]
Here the first Lie algebra acts on the first factor and the second on the second factor. In the vacuum sector $M^0=U$, $N^0=A$ and both translations kill the degree-zero lines. The invariants there are precisely the tensor product of the two centers. This proves the sufficient condition. Finally the double commutant is a conformal extension of $U$ with conformal vector $e$ by \cref{prop:semiconf}. Only integral modules can occur in it, and the multiplicity of $U$ is one.
\end{proof}

For strongly rational $H$ we can describe exactly what freedom the centers leave. Use the current form defined by $v_1w=\langle v,w\rangle\vac$. For a nondegenerate abelian space of currents $P$ put $\omega_P=\tfrac12\sum_i (v_i)_{-1}v^i$ for dual bases in $P$.

\begin{corollary}\label[corollary]{cor:centralplanes}
Fix a strongly rational $H$. Let $U$ vary as in \cref{thm:mixed}, with the double commutant condition and \eqref{eq:nomixed} for every nonvacuum summand. We impose no condition on the centers. Write $Z,W$ for the centers of $\mathfrak u,\mathfrak a$, respectively. Then
\[
                     (e-\omega_Z,\ f-\omega_W,\ Z\oplus W,\ \dim Z)
\]
meets only finitely many $\Aut(H)$-orbits, with the same upper bound. Thus, after fixing one of these tuples, the only remaining choice is a nondegenerate subspace of the indicated dimension in $Z\oplus W$. We do not claim that every such choice gives a regular subalgebra.
\end{corollary}

\begin{proof}
The current form is nondegenerate on each of the two subalgebras of currents. Indeed the form of $H$ restricts to the normalized invariant form of the simple $U$, and on the vacuum multiplicity $A$ it is nondegenerate by the $U$-isotypic decomposition and self-duality of $U$. Here self-duality follows already from \cref{prop:semiconf} and the invariant form criterion. Both current algebras are reductive. To see this for either subalgebra $\mathfrak b$, use reductivity of $H_1$ by \cite[Theorem 1]{DMRank}. On its simple factors the current form is a sum of multiples of Killing forms. The ideal $[\mathfrak b,\operatorname{rad}\mathfrak b]$ acts by zero on every simple finite-dimensional $\mathfrak b$-module by Lie's theorem. Taking composition series in the trace forms shows that this ideal is orthogonal to $\mathfrak b$, and it has zero projection to the center of $H_1$. Thus it vanishes. It follows that $Z,W$ are nondegenerate. They are mutually orthogonal since the two algebras commute as vertex algebras.

Let $P$ vary near $Z$ in the Grassmannian of nondegenerate subspaces of $Z\oplus W$ of dimension $\dim Z$, and take $P^\perp$ there. Replace $e,f$ by
\[
          e_P=e-\omega_Z+\omega_P,\qquad
          f_P=f-\omega_W+\omega_{P^\perp}.
\]
These are complementary commuting Virasoro vectors. Indeed $e-\omega_Z,f-\omega_W$ commute with all these currents by the Heisenberg construction, and the two Heisenberg vectors add to $\omega_{Z\oplus W}$. All currents are primary in $H$. The kernels on $H_1$ of $(f_P)_0,(e_P)_0$ contain $[\mathfrak u,\mathfrak u]\oplus P$ and $[\mathfrak a,\mathfrak a]\oplus P^\perp$, respectively. Equality holds on a Zariski open neighborhood by the ranks at $Z$.

The tangent of $P\mapsto e_P$ at $Z$ maps onto $Z\otimes W=J_e$. Indeed the matrix of the derivative of the orthogonal projection for a graph $Z\to W$ has this map and its transpose as the two off-diagonal blocks. In the quadratic expression for $\omega_P$ they give exactly the mixed product of the two currents. By \cref{thm:mixed} and its tangent calculation, adjoining the automorphism action now gives a surjective differential onto the tangent of the rank stratum. The point is smooth and the image contains an open subset of its component, by constructibility since $\Aut(H)$ acts algebraically. Throughout this image the tuple in the statement is constant up to conjugacy, by the two kernel equalities. Two such open subsets on one component intersect, which proves the bound.
\end{proof}

\begin{example}
In $H=V_{\sqrt2\,\Z^2}$ take the lattice subalgebra on the line of $\sqrt2(k,1)$ for $k=1,2,\ldots$. Its commutant is the lattice subalgebra on the perpendicular line, by the Heisenberg decomposition. The two are mutual commutants since both vectors are primitive in the lattice. The rank on either side is $2(k^2+1)$. No nonvacuum module has weight one, since $j^2/(4(k^2+1))=1$ has no integral solution and the only module of lowest weight zero is the vacuum. Here both centers have dimension one and the rank is unbounded. Thus \eqref{eq:nomixed} alone does not give finitely many orbits of $e$.
\end{example}

\subsection{Orthogonal projections onto graded subalgebras}\label{sec:projorbit}

The embedding theorem concerns maps with fixed source. For partition functions we will need the orbit of the image subspace when the basis on the source is allowed to change.

\begin{proposition}\label[proposition]{prop:projorbit}
Let $A\subset H$ be a graded inclusion of strongly rational VOAs. Suppose $A$ is generated as a vertex algebra through weight $n\ge2$. In $\End(H_{\le n})$ the projection $P$ onto $A_{\le n}$ orthogonal for the normalized invariant bilinear form of $H$ has Zariski closed orbit under conjugation by $\Aut(H)$.
\end{proposition}

\begin{proof}
By \cref{prop:semiconf} the form restricts to the normalized invariant form of $A$. In particular the projection exists. The group $\Aut(H)$ is algebraic by \cref{cor:autreg}, acting algebraically on each truncation.

Suppose $P(0)$ lies in the closure of this orbit. We may approach it by a holomorphic arc $P(t)$ with $P(t)$ in the orbit for $0<|t|<\delta$. Indeed an orbit is open in its closure. Take a curve through the point meeting this open set, by successive general hyperplane sections through the point on an irreducible component, and normalize a branch there. An isolated point already belongs to the orbit. Along the arc $P(t)$ is self-adjoint, idempotent and of constant rank in each grade.

At a positive $t_0<\delta$ choose a translate of the inclusion whose restriction to $A_{\le n}$ is $X(t_0)$ with image $\im P(t_0)$. Transport this map to $t=0$ by the linear differential equation
\begin{equation}\label{eq:projtransport}
                       X'(t)=P'(t)P(t)X(t).
\end{equation}
The coefficients are regular at zero. We have $P(t)X(t)=X(t)$, since $Z=PX-X$ satisfies $Z'=-P'Z$ by $PP'P=0$ and $Z(t_0)=0$. Thus $X'$ is orthogonal to the image and $X$ remains an isometry onto $\im P(t)$.

We check all relations among the generators by pairing words. For each $t\ne0$ choose a translate $A(t)$ of $A$ with $A(t)_{\le n}=\im P(t)$. No continuity of this choice is needed. Evaluate each mode word $w$ in the generators $A_{\le n}$ using $X(t)$, and denote the result by $w(t)$. Then
\[
           w(t)\in A(t),\qquad w'(t)\in A(t)^\perp .
\]
Indeed $X'$ takes values in this complement by homogeneity. The complement is stable under the modes of $A(t)$ by invariance, and under $T_H$ since its adjoint $L_H(1)$ preserves $A(t)$ by semi-conformality. Skew symmetry therefore gives stability under right products as well. The derivative of a word replaces one input at a time by its derivative, proving the assertion.

It follows that all pairings $(w(t),v(t))_H$ are constant. Every linear relation at $t_0$ thus gives a vector in $A(t)$ orthogonal to all the words. They span $A(t)$, whose form is nondegenerate, so the relation holds for $t\ne0$ and by continuity at zero. Hence $X(t)$ extends throughout the disc to a graded vertex algebra map $A\to H$, injective by simplicity.

These maps give a connected family in the embedding scheme, since their generator coordinates are holomorphic. Each orbit is open there by the proof of \cref{thm:embedding}. Thus $X(0)$ is the restriction of a translate of the inclusion, and its image in degrees through $n$ has projection $P(0)$. This proves closedness.
\end{proof}

\subsection{Simple conformal extensions and intermediate subalgebras}\label{sec:ext}

We fix a conformal inclusion $U\subseteq W$, so the conformal vector $\omega$ is the same. For strongly rational $U$, strong rationality of a simple extension of CFT type follows from \cite[Theorem 4.10]{CMSY}. For finite group fixed points, Sun and Yang \cite[Theorem 1.1]{SY} prove equivalence of regularity in the two directions. We use the fusion category in \cref{cor:regcat} to treat arbitrary conformal inclusions and to prove simplicity of every intermediate vertex subalgebra.

\begin{proposition}\label[proposition]{prop:interregular}
Let $U$ be a regular VOA of CFT type and $W$ a simple VOA of CFT type containing $U$ conformally. Every vertex subalgebra $B$ with $U\subseteq B\subseteq W$ is simple and regular, with $c_{\rm eff}(B)=c_{\rm eff}(U)$.
\end{proposition}

\begin{proof}
Write
\begin{equation}\label{eq:multSpaces}
 W=\bigoplus_i E_i\otimes M^i,\qquad m_i=\dim E_i ,
\end{equation}
where $M^0=U$ and the $M^i$ run over the simple $U$-modules. Regularity gives this decomposition. Each multiplicity is finite by finiteness of the weight space at the lowest weight. Moreover $m_0=1$ and all other summands have positive integral lowest weights.

Every intermediate algebra $B$ belongs to $\operatorname{Rep}(U)$ by the same argument. Its product makes it a connected commutative algebra object by \cite[Theorem 3.2 and Remark 3.3]{HKL}. Here we use the vertex tensor category of \cref{cor:regcat}. Its multiplication cannot vanish on the tensor product of any two nonzero subobjects. Otherwise the corresponding restriction of the field would vanish by the universal property of the tensor product, whereas
\begin{equation}\label{eq:Winject}
             W\otimes W\longrightarrow W((z)),\qquad
                      x\otimes y\longmapsto Y_W(x,z)y
\end{equation}
is injective by \cite[Lemma 3.1]{DMG}. In particular there is no nonzero nilpotent ideal, since the last nonzero power of such an ideal would have square zero.

By \cite[Theorem 7.1]{CSZ} the algebra object is exact and a product of simple algebras. The tensor unit occurs once, so there is only one factor. Every VOA ideal of $B$ gives an ideal of this algebra object, by composing the restricted field with the quotient map. This proves simplicity of $B$. Exactness in a fusion category implies semisimplicity of the category of right modules by taking the unit as the projective object in the definition. Thus $B$ is separable by \cite[Proposition 2.7]{DMNO}.

The grading-restricted generalized $B$-modules restrict to objects of $\operatorname{Rep}(U)$ since the conformal vector is common. Their category is the braided fusion category of local modules for the connected \'etale algebra $B$, by \cite[Theorem 3.65]{CKM} and \cite[Corollary 3.30]{DMNO}. Also $B$ is $C_2$-cofinite by \cref{lem:cn} applied to each simple $U$-summand of $B$, since $x_p B\subseteq C_2(B)$ for $x\in U$ and $p\le-2$. Thus semisimplicity gives rationality by \cite[Proposition 4.16]{McOrb}, hence regularity. The finite character sum and \eqref{eq:effgrowth} give equality of effective central charges.
\end{proof}

For a regular VOA $U$ of CFT type write $f_i=\operatorname{FPdim}_U M^i$ for the positive dimension character of the fusion ring, extended additively to direct sums. Put
\[
                       F(U)=\sum_i f_i^2 .
\]
We use the index $\operatorname{FPdim}_U W$. If $U$ has a unique simple module of minimum conformal weight, the proof of \cref{thm:onemin} identifies this index with $\lim_{t\downarrow0}\chi_W(it)/\chi_U(it)$.

Dong, Jiao and Xu \cite[Remark 6.11]{DJX} asked about recognizing finite group fixed points by the degree of an extension. Gu and Jiang \cite[Theorem 1.2 and Corollary 4.11]{GJ} give a criterion in terms of the multiplicities and the degree for positive strongly rational $U$ and condensable extensions. For connected \'etale algebras in braided fusion categories, Greenough \cite[Lemma 3.1 and Theorem 3.3]{Gr} proves the multiplicity bound and the recognition criterion with Frobenius--Perron dimensions, without pseudo-unitarity. By \cref{cor:regcat} and the proof of \cref{prop:interregular} this applies here. We give a direct reconstruction of the group from the two-input vertex operators, including a formula for the coproduct on its group algebra.

\begin{theorem}\label{thm:index}
Let $U\subseteq W$ be a conformal inclusion of VOAs of CFT type with $U$ regular and $W$ simple. With \eqref{eq:multSpaces} put $G=\Aut_U(W)$, the group of automorphisms fixing $U$ pointwise. Then $m_i\le f_i$ for every $i$ and
\begin{equation}\label{eq:groupindex}
    |G|\ \le\ \dim\End_U W=\sum_i m_i^2\
      \le\ \operatorname{FPdim}_U W=\sum_i m_i f_i
      =\sqrt{F(U)/F(W)} .
\end{equation}
Equality in either inequality is equivalent to $U=W^G$. In this case $G$ is the unique finite group of automorphisms of $W$ with fixed points $U$.
\end{theorem}

\begin{proof}
\emph{Multiplicities and index.}
Restriction of the product to two summands gives a linear map
\begin{equation}\label{eq:twoinputs}
 Q_{ij}:E_i\otimes E_j\longrightarrow
                 \bigoplus_k E_k\otimes\mathcal I_{ij}^k ,
\end{equation}
where the intertwining operators are for $U$. This uses the common translation operator. Evaluating on fixed nonzero vectors of $M^i,M^j$ and using \eqref{eq:Winject} gives injectivity. Thus
\[
               m_i m_j\le\sum_k N_{ij}^k m_k .
\]
Choose $j$ maximizing $m_j/f_j$. The right side is at most $(m_j/f_j)f_i f_j$, and $m_j>0$. This proves $m_i\le f_i$.

By the proof of \cref{prop:interregular}, $W$ is connected \'etale in the nondegenerate braided fusion category $\operatorname{Rep}(U)$ and the category of local modules is braided equivalent to $\operatorname{Rep}(W)$. Thus \cite[Corollary 3.32]{DMNO} gives $F(U)=F(W)(\operatorname{FPdim}_U W)^2$.

\emph{Automorphisms.}
The distinct elements of $G$ are linearly independent in $D=\End_U W$. Given a shortest nontrivial relation $\sum_g c_g g=0$, apply it to $Y_W(x,z)y$. By \eqref{eq:Winject} one gets $\sum_g c_g gx\otimes gy=0$ for all $x,y$. Apply any functional to the first factor. Minimality forces the values of this functional on all $gx$ in the relation to agree. This is impossible. Thus $|G|\le\dim D$, and equality implies $W^G=U$. Indeed if $D$ is spanned by $G$, the projection onto the complement of $U$ in \eqref{eq:multSpaces} is a combination with sum of coefficients zero, so kills $W^G$.

Conversely, suppose $U=W^H$ for some finite subgroup $H$. By \cite[Theorem 1]{DMC} the multiplicity spaces are precisely the irreducible representations of $H$, each once, so $|H|=\dim D$ and $H=G$. By \cite[Corollary 4.8]{McOrb} the corresponding simple $U$-modules form the tensor subcategory equivalent to $\operatorname{Rep}(H)$, with dual labels for the multiplicity spaces. This applies with trivial cocycle since $W$ is a VOA, using the vertex tensor category of $U$-modules from \cite[Proposition 4.1 and Theorems 4.10--4.11]{HProj}. Thus $m_i=f_i$ whenever $m_i>0$, by uniqueness of the positive dimension character on this subring.

\emph{Recovering the group from the multiplicities.}
It remains to prove that equality in the second inequality suffices. It implies $m_i=f_i$ on the support. For $m_i m_j>0$ we obtain
\[
      m_i m_j\le\sum_k N_{ij}^k m_k\le f_i f_j=m_i m_j .
\]
Thus all the maps \eqref{eq:twoinputs} with nonzero source are isomorphisms. Using
$D=\bigoplus_{m_i>0}\End(E_i)$, define $\Delta:D\to D\otimes D$ on each such block by
\[
 \Delta(b)_{ij}=Q_{ij}^{-1}
        \Big(\bigoplus_k b_k\otimes\id_{\mathcal I_{ij}^k}\Big)Q_{ij}.
\]
Equivalently, writing $\Delta(b)=\sum_\ell b'_\ell\otimes b''_\ell$,
\begin{equation}\label{eq:coact}
             b\,Y_W(x,z)y
                  =\sum_\ell Y_W(b'_\ell x,z)b''_\ell y .
\end{equation}
This determines $\Delta$ by \eqref{eq:Winject}. Setting either input equal to the vacuum gives a counit $\epsilon(b)$ defined by $b\vac=\epsilon(b)\vac$. Skew symmetry gives cocommutativity since $D$ commutes with translation.

For coassociativity, apply $b$ to weak associativity on $x,y,w$. Expanding \eqref{eq:coact} twice applies $(\Delta\otimes\id)\Delta(b)$ to the inputs on the iterate side and $(\id\otimes\Delta)\Delta(b)$ on the product side. Use weak associativity again on the finitely many resulting triples, taking one common clearing power of $z_0+z_2$. Cancelling this power gives equality under the map
\[
        x\otimes y\otimes w\longmapsto Y_W(Y_W(x,z_0)y,z_2)w .
\]
It is injective by \eqref{eq:Winject} applied first to the coefficient of each power of $z_0$ paired with the third input, and then to $x\otimes y\mapsto Y_W(x,z_0)y$. This proves coassociativity.

Now $D^*$ is a finite-dimensional commutative unital algebra. Its characters are the $b\in D$ with $\epsilon(b)=1$ and $\Delta(b)=b\otimes b$. By \eqref{eq:coact} and \eqref{eq:Winject} these are exactly $G$. In fact any such $b$ preserves the vacuum and products, fixes $U$ and is injective by simplicity, hence bijective weight by weight. There are no nonzero tangent vectors at the identity. Such a vector would be a derivation of $W$ vanishing on $U$, and its exponential on each finite-dimensional weight space gives a one-parameter subgroup in the finite group $G$. Composing with group elements gives the same vanishing at every character. A finite-dimensional commutative algebra over $\C$ with this property is reduced by Nakayama's lemma at each maximal ideal. Hence $\dim D=|G|$ as required.
\end{proof}

In particular $F(U)=|G|^2F(W)$ for $U=W^G$. For any proper conformal inclusion as in \cref{thm:index}, one has $\operatorname{FPdim}_U W\ge2$. Thus the number of strict inclusions in any chain between $U$ and $W$ is at most $\log_4(F(U)/F(W))$ by \cref{prop:interregular}. We next bound the total number of intermediate subalgebras. For the description of simple intermediate algebras in a holomorphic extension of a positive strongly rational VOA by fusion subcategories, see \cite[Section 7.2]{MRII}.

\begin{theorem}\label{thm:intermediates}
Let $U\subseteq W$ be a conformal inclusion of VOAs of CFT type with $U$ regular and $W$ simple. The scheme of intermediate vertex subalgebras, in the Grassmannians of the multiplicity spaces \eqref{eq:multSpaces}, is finite \'etale over $\C$. The number of these subalgebras, counted as subspaces of $W$, is at most
\begin{equation}\label{eq:intercount}
        2^{\sum_{i\ne0}m_i}
                    3^{\sum_{i\ne0}\lfloor m_i^2/4\rfloor}.
\end{equation}
One may replace $m_i$ by $\lfloor f_i\rfloor$.
\end{theorem}

\begin{proof}
Every intermediate subalgebra has the form $\bigoplus_i P_i\otimes M^i$ with $P_i\subseteq E_i$ and $P_0=E_0$. For each tuple $p_i=\dim P_i$ impose the closed conditions
\[
       Q_{ij}(P_i\otimes P_j)
                \subseteq\bigoplus_k P_k\otimes\mathcal I_{ij}^k
\]
on $\prod_{i\ne0}\operatorname{Gr}(p_i,E_i)$. By linear independence of any bases of the intertwining spaces these are precisely the product conditions. Their disjoint union defines the scheme in the statement.

A tangent vector at $B$ is a $U$-linear map $\delta:B\to W/B$ vanishing on $U$ and satisfying
\[
   \delta(Y_B(x,z)y)=Y_{W/B}(x,z)\delta y+
                   e^{zT}Y_{W/B}(y,-z)\delta x .
\]
Indeed use graphs modulo $\e^2$, project the coefficient of $\e$ to $W/B$ and use skew symmetry. The quotient is a graded $B$-module and the common conformal vector induces its translation. By \cref{prop:interregular,thm:reglift} the derivation is given by the opposite zero mode of some $w\in(W/B)_1$. This mode vanishes on $U$, so \cref{lem:modulezero} on each simple $U$-summand gives $w\in T(W/B)_0=0$. Thus each closed point has zero tangent space. This proves finiteness and reducedness, hence the assertion over $\C$.

On a standard affine chart the graph coordinates enter each product condition in degree at most three, twice in the inputs and once in the quotient projection. Put $n=\sum_{i\ne0}p_i(m_i-p_i)$. There are at most $3^n$ points on that chart by the affine B\'ezout bound. Indeed take $n$ general linear combinations of the equations, reducing the dimension of every remaining positive-dimensional component at each step. This is possible since the common zero set is finite. Apply the degree bound for an intersection of $n$ hypersurfaces with isolated affine intersections. The case $n=0$ gives at most one point. There are $\prod_{i\ne0}\binom{m_i}{p_i}$ charts. Sum over the $p_i$, using $p_i(m_i-p_i)\le\lfloor m_i^2/4\rfloor$ and \cref{thm:index}.
\end{proof}

\subsection{Counting simple modules of bounded dimension}\label{sec:smalllabels}

We give a finiteness criterion allowing arbitrary ties at the minimum. Here the dimension of a simple object means its Frobenius--Perron dimension. For a fusion category $\mathcal C$ write $r(\mathcal C)$ for its rank and put
\[
       s_L(\mathcal C)=\#\{X\in\operatorname{Irr}\mathcal C
                              \mid \operatorname{FPdim}X\le L\},
       \qquad s_L(V)=s_L(\operatorname{Rep}(V)).
\]

\begin{theorem}\label{thm:smalllabels}
Let $V$ range over regular VOAs of CFT type with $c_{\rm eff}\le C$ and at most $b$ distinct lowest weights modulo $\Z$. Put $\phi=(1+\sqrt5)/2$. For every $L\ge1$,
\begin{equation}\label{eq:fewdims}
       s_L(V)\le K_{C,b,L}\,(1+\log r(V))^{\lfloor\log_\phi L\rfloor}.
\end{equation}
In particular the number of simple currents is bounded independently of the rank. For fixed $L\ge1$ and $\delta,\epsilon>0$, only finitely many isomorphism classes satisfy $s_L(V)\ge\delta r(V)^\epsilon$. This includes any fixed positive fraction of the labels. The constant in \eqref{eq:fewdims}, and under this lower bound an upper bound on the rank, are computable for rational inputs.
\end{theorem}

After reduction to a strongly rational VOA we pass to a conformal extension of bounded index. A maximal symmetric subcategory there has at most four simple objects. Its centralizer splits into factors over this symmetric subcategory. In each factor a simple outside the common subcategory generates the whole factor together with it. Thus \cref{cor:locdims} bounds the size of each factor that can contribute a simple of small dimension. We count the positions that can occur in such a simple. To keep the exponent in \eqref{eq:fewdims} when returning to the original VOA, we compare pairs of labels.

\begin{lemma}\label[lemma]{lem:boundedlength}
In the setting of \cref{thm:smalllabels} the length over $V$ of any simple conformal extension $B$ of CFT type is at most
\begin{equation}\label{eq:boundedlength}
            \exp\left(\pi C/6+2\pi J(b^3,C/24)\right).
\end{equation}
Here $J$ is as in \cref{lem:twistlevel}.
\end{lemma}

\begin{proof}
By \cref{prop:interregular}, $B$ is regular with $c_{\rm eff}(B)=c_{\rm eff}(V)$. The bound \eqref{eq:regchibound} gives $\chi_B(i)\le e^{\pi C/6}$. Each simple $V$-character contributes at least $\exp(-2\pi J(b^3,C/24))$ at $i$ by its first term and \cref{lem:twistlevel,cor:regspectrum}. This gives the assertion.
\end{proof}

\begin{proof}[Proof of \cref{thm:smalllabels}]
\emph{Reduction to a strongly rational VOA.}
Use $U$ in \eqref{eq:correction}, with $d=\ord\sigma$. We have $c_{\rm eff}(U)=c_{\rm eff}(V)$ and, as in the proof of \cref{prop:weakreg},
\[
         s_L(U)=d^2s_L(V),\qquad r(U)=d^2r(V).
\]
We may take $b$ integral by rounding down. To count the distinct twists of $U$, let $\Xi=\{e^{2\pi i h_i}\}$ for the simple $V$-modules, so $|\Xi|\le b$. Call a simple $U$-module $X$ local if it occurs in a restriction from $V$. For the simple current $K$ of \cref{thm:regverlinde}, comparison with the vacuum row in \eqref{eq:regP} for translation gives
\[
                   \theta_{KX}/\theta_K\in\Xi
                         \qquad(X\text{ local}).
\]
For $d=1$ this accounts for every label. For $d=2$, taking $X=J$ gives $\theta_{KJ}=\theta_K$ since $J$ occurs in the vacuum. Thus $\mu_K=-1$ since $\theta_J=-1$. By \cref{prop:regreduction} multiplication by $K$ exchanges the local and nonlocal labels.

For local $X$ the label $K^{-2}X$ is local as well. The double braidings with $K$ and $K^{-1}$ are inverse scalars. Balancing and $\theta_{K^{-1}}=\theta_K$ therefore give
\[
       \theta_X^2=\frac{\theta_{KX}}{\theta_K}
                         \frac{\theta_{K^{-1}X}}{\theta_K}\in\Xi\Xi .
\]
There are at most $b(b+1)/2$ unordered products and at most two square roots of each. Thus $b_0=b+b(b+1)$ bounds the number of twists of $U$. If $n$ clears the denominators of the $h_i$, all local twists have order dividing $2n$. In particular $K^2$ is local and $\theta_{K^2}=\theta_K^4$, so $\theta_K^{8n}=1$. The remaining twists lie in $\theta_K\Xi$, hence also have order dividing $8n$. For the rest of the counting argument we write $V$ for this strongly rational $U$, with at most $b_0$ twists. We return to the original rank and count at the end.

\emph{Removing Tannakian subcategories with trivial twist.}
If the module category contains a nontrivial Tannakian subcategory $\operatorname{Rep}(G)$ with trivial twist, extend by the algebra of functions on $G$ with left translation. It is connected \'etale \cite[Example 3.3(i)]{DMNO} and simple, since its ideals correspond to invariant subsets. The extension is of CFT type by \cref{thm:unitary} applied inside $\operatorname{Rep}(G)$, since no nonunit label there has weight zero or negative weight. It is a simple strongly rational VOA by \cite[Theorem 3.2]{HKL} and \cite[Theorem 4.10]{CMSY}. Its effective central charge is unchanged, and restriction shows that the set of lowest weights modulo $\Z$ can only decrease.

Repeat until there is no such subcategory. If $M$ is an integer upper bound in \eqref{eq:boundedlength} with $b_0$ in place of $b$, the length over the initial VOA increases strictly and never exceeds $M$. At each step $\sum_{X\in\operatorname{Irr}G}\dim X\le M$ by the multiplicities in the regular representation. Thus $|G|\le M^2$. Write $W$ for the last extension, $A$ for its algebra in $\mathcal C=\operatorname{Rep}(V)$ and $a=\operatorname{FPdim}_{\mathcal C}A$. The index formula in \cref{thm:index} gives $a=\prod |G|\le M^{2M}$, since the ratios of the global Frobenius--Perron dimensions telescope and the index at each step is $|G|$.

Write $\mathcal B=\operatorname{Rep}(W)$ and $\mathcal M=\mathcal C_A$ for the fusion category of all right $A$-modules. Then $\mathcal B$ is the category of local modules and
\[
        \operatorname{FPdim}\mathcal M=a\operatorname{FPdim}\mathcal B,
        \qquad r(\mathcal B)\le a r(\mathcal C),
        \qquad s_L(\mathcal C)\le a L\,s_L(\mathcal M).
\]
Indeed $A$ is connected \'etale by \cref{prop:interregular} and its proof. For the dimension formula use \cite[Section 3.3, Lemma 3.11 and Corollary 3.32]{DMNO}. A simple of $\mathcal M$ occurs in a free module $X\boxtimes A$ on a simple $X\in\mathcal C$, by adjunction. The endomorphism space of this free module has dimension $[X\boxtimes A:X]\le a$ by rigidity and $[X^\vee\boxtimes X:Y]=[X\boxtimes Y:X]\le f_Y$ for each simple $Y$. Thus each free module on a simple has length at most $a$. Since $\mathcal B$ is a full fusion subcategory of $\mathcal M$, this proves the rank bound. The free functor is tensor, so for $f_X\le L$ any simple summand has dimension at most $L$ in $\mathcal M$. Each such summand determines at most $aL$ choices of $X$, since its underlying object contains $X$ and has dimension at most $aL$ in $\mathcal C$.

\emph{The common symmetric subcategory.}
Choose a maximal symmetric subcategory $\mathcal S\subseteq\mathcal B$. By Deligne's theorem \cite[Theorem 2.43]{DGNO} it is $\operatorname{Rep}(H,z)$, with braiding given by the parity of a central involution $z$, possibly trivial. The twist on a symmetric category is a tensor automorphism of the identity, so it is given by another central element $t$ of $H$, with $t^2=1$ by duality. The subcategory $\operatorname{Rep}(H/\langle z,t\rangle)$ is Tannakian with trivial twist. Hence $H=\langle z,t\rangle$ and $\mathcal S$ is pointed of order $h\le4$.

Put $\mathcal A=\mathcal S'$ in $\mathcal B$. The simples of $\mathcal S$ act freely by tensor product on the simple labels of $\mathcal A$. Indeed if $gX\simeq X$, then $\theta_g=1$ by balancing and its categorical dimension is one by multiplicativity. With trivial twist on $g$ the latter dimension is its parity sign in $\operatorname{Rep}(H,z)$ \cite[discussion following Corollary 2.46]{DGNO}. Thus both $z,t$ act trivially and $g=1$.

\emph{Decomposition over $\mathcal S$.}
Every fusion subcategory $\mathcal D$ between $\mathcal S$ and $\mathcal A$ has symmetric center $\mathcal S$ by maximality. If $\mathcal D\ne\mathcal S$, take a minimal $\mathcal D_1$ strictly containing $\mathcal S$ in $\mathcal D$, and let $\mathcal D_2$ be its centralizer in $\mathcal D$. Then
\[
       \mathcal D_1\cap\mathcal D_2=\mathcal S,\qquad
       \mathcal D_1\vee\mathcal D_2=\mathcal D
\]
by \cite[Theorem 3.14 and Lemma 3.38]{DGNO}. For simples $X,Y$ from the two factors, $X\boxtimes Y$ is simple. Its endomorphism space has dimension given by the common summands of $X^\vee\boxtimes X$ and $Y\boxtimes Y^\vee$ with multiplicities. These must lie in $\mathcal S$ and hence only the unit contributes, by freeness. The same calculation shows that two pairs give isomorphic products exactly when they differ by $(X,Y)\mapsto(gX,g^{-1}Y)$ for $g$ in $\mathcal S$. Every simple occurs since the two factors generate and centralize each other.

Starting with $\mathcal D=\mathcal A$ and iterating on the second factor now identifies the $\mathcal S$-orbits of simple labels of $\mathcal A$ with tuples of $\mathcal S$-orbits in factors $\mathcal A_1,\ldots,\mathcal A_p$ minimal above $\mathcal S$. Dimensions multiply. Each factor gives at least two choices, so $2^p\le r(\mathcal A)/h$. For a simple $X$ of $\mathcal A$ call the positions at which the corresponding simple is noninvertible its support. The braiding lets us compute tensor products one factor at a time. In particular multiplying at a position by an invertible preserves noninvertibility there.

\emph{Factors with extra invertibles.}
Fewer than $b_0$ factors contain an invertible outside $\mathcal S$. Otherwise choose one such $g_i$ from each of $b_0$ distinct factors. They centralize each other, so the successive products
\[
             \mathbf1,\quad g_1,\quad g_1g_2,\quad\ldots,\quad
                          g_1\cdots g_{b_0}
\]
have twists given by the corresponding products of twists. Two twists coincide since $\mathcal B$ still has at most $b_0$. The intervening product $g$ has twist one and lies outside $\mathcal S$ by the tuple description. Yet $g$ centralizes $\mathcal S$ and itself, since its self-monodromy is $\theta_g^2=1$. This contradicts maximality of $\mathcal S$.

In every other factor each noninvertible has dimension at least $\phi$. Indeed take one of minimum dimension $x>1$. Its product with its dual has no invertible summand except the unit, by freeness, so $x^2\ge1+x$.

There is a computable bound on the number of choices of dimension at most $L^2$ at any one position. If there is a simple of dimension at most $L^2$ outside $\mathcal S$, it generates the factor together with $\mathcal S$. Its own generated subcategory has bounded dimension by the proof of \cref{cor:locdims} for $W$. Adjoining $\mathcal S$ multiplies this dimension by at most four by \cite[Lemma 3.38]{DGNO}.

\emph{Returning to all modules.}
We have $\operatorname{FPdim}\mathcal B=h\operatorname{FPdim}\mathcal A$ by \cite[Theorem 3.14]{DGNO}. Partition the simples of $\mathcal M$ by the relation that $Z$ is a summand of $X\boxtimes Y$ for some $X\in\mathcal A$, writing $Y\sim Z$. This is an equivalence relation by rigidity. Each class contributes at least $\operatorname{FPdim}\mathcal A$ to $\operatorname{FPdim}\mathcal M$. Indeed, for any $Y$ in the class, rigidity gives
\[
 f_Y\operatorname{FPdim}\mathcal A
    =\sum_{Z\sim Y} f_Z
        \sum_{X\in\operatorname{Irr}\mathcal A}
          f_X[Z\boxtimes Y^\vee:X]
    \le f_Y\sum_{Z\sim Y}f_Z^2 .
\]
For the equality decompose $X\boxtimes Y$ and sum its dimension against $f_X$. For the inequality keep in $Z\boxtimes Y^\vee$ only summands belonging to $\mathcal A$. Dividing by $f_Y$ and summing over classes gives at most $ah$ classes.

In one class containing labels of dimension at most $L$, fix such a label $Y$. For each such $Z$ in the class choose a simple $X_Z\in\mathcal A$ with $Z\subseteq X_Z\boxtimes Y$. Then $X_Z\subseteq Z\boxtimes Y^\vee$, so $f_{X_Z}\le L^2$. A fixed $X_Z$ accounts for at most $L^3$ labels $Z$, since $\operatorname{FPdim}(X_Z\boxtimes Y)\le L^3$ and each simple has dimension at least one. Delete from the set of positions those factors having extra invertibles and the supports of all simple $\mathcal A$-summands of $Y\boxtimes Y^\vee$. Only a bounded number of positions are deleted, since there are at most $L^2$ such summands, each of dimension at most $L^2$, and a noninvertible has dimension at least $\sqrt2$. Write $I_Z$ for the remaining support of $X_Z$.

For any $Z,Z'$ under consideration,
\begin{equation}\label{eq:supportdiff}
               |I_Z\mathbin{\triangle} I_{Z'}|\le\log_\phi L^2 .
\end{equation}
Indeed take a simple summand in $\mathcal A$ of $Z\boxtimes (Z')^\vee$, which exists by equivalence. It occurs in
\[
           X_Z\boxtimes Q\boxtimes X_{Z'}^\vee
\]
for some simple summand $Q$ of $Y\boxtimes Y^\vee$. Necessarily $Q\in\mathcal A$ by rigidity. At every position of the symmetric difference, exactly one of the three entries is noninvertible. Thus the chosen summand has dimension at least $\phi^{|I_Z\mathbin{\triangle} I_{Z'}|}$ and at most $L^2$, proving \eqref{eq:supportdiff}.

Choose $I_Z$ of largest size. Its size is bounded since $f_{X_Z}\le L^2$. The choice of $Z$ saves a factor of two in the exponent, since
\[
         2|I_{Z'}\setminus I_Z|\le |I_Z\mathbin{\triangle}I_{Z'}|
                                  \le 2\log_\phi L .
\]
Thus we have at most
\[
        \sum_{j=0}^{\lfloor\log_\phi L\rfloor}\binom pj
\]
choices for these additional positions. Outside the union of the deleted, fixed and additional positions only the unit orbit is possible. On that union there are boundedly many choices per position, as shown above, and the orbit determines the simple up to $h$ choices. This proves \eqref{eq:fewdims} since $p\le\log_2(a r(V))$. Restoring the original notation, the logarithm is $\log_2(a r(U))\le\log_2(4a r(V))$, and $s_L(V)=s_L(U)/d^2$. This changes only the computable constant. Finally $\delta r^\epsilon\le K_{C,b,L}(1+\log r)^{\lfloor\log_\phi L\rfloor}$ bounds $r$ effectively, by monotonicity of the ratio for large $r$. Apply \cref{thm:regular}.
\end{proof}

\begin{corollary}\label[corollary]{cor:boundedext}
Upper bounds on $c_{\rm eff}(V)$ and the number of distinct lowest weights modulo $\Z$ of a regular VOA $V$ of CFT type give a uniform bound on the number of conjugacy classes of conformal vectors of CFT type on its underlying vertex algebra. In every simple conformal extension $B$ of CFT type, if $M$ bounds \eqref{eq:boundedlength}, the pointwise stabilizer of $V$ in $\Aut(B)$ has order at most $1+(M-1)^2$, and there are at most $2^{M-1}3^{\lfloor(M-1)^2/4\rfloor}$ intermediate subalgebras. The bounds are computable for rational inputs.
\end{corollary}

\begin{proof}
Use \cref{thm:conformal,thm:smalllabels} with $L=1$. For the extension use \cref{thm:index,thm:intermediates} and $\sum_{i\ne0}m_i\le M-1$ in \eqref{eq:multSpaces}.
\end{proof}

\subsection{Effective lists of extensions and finite group actions}

\begin{theorem}\label{thm:extlist}
Given $D\ge1$, one can list, up to isomorphism, all conformal inclusions $U\subseteq W$ of VOAs of CFT type with $U$ regular, $\dim R_U\le D$ and $W$ simple. One can keep the source marked, that is, take only isomorphisms over a chosen representative $U$. For each inclusion one can compute all intermediate subalgebras with their inclusions and the group $\Aut_U(W)$ acting on them. All data can be taken over a computable number field.

In particular one can list all pairs $(W,G)$ with $W$ simple of CFT type, $G\subseteq\Aut(W)$ finite, $W^G$ regular and $\dim R_{W^G}\le D$, up to isomorphisms carrying one subgroup to the other. No bound on $|G|$ is needed as input.

Finiteness up to isomorphism still holds with upper bounds on $c_{\rm eff}(U)$ and $r(U)$ in place of $D$, with $U=W^G$ in the second assertion.
\end{theorem}

\begin{proof}
By \cref{lem:spread,lem:cn,thm:index},
\begin{equation}\label{eq:extbound}
       \dim R_W\le D + D^{B_D+1}\sum_{i\ne0}\lfloor f_i\rfloor .
\end{equation}
Indeed on each copy of $M^i$ the space spanned by $x_p v$ for $x$ in the chosen representatives of $U$, $p\le-2$, is contained in $C_2(W)$. On the vacuum copy we can divide out by $C_2(U)$. The right side is computable from $D$ and the fusion rules of $U$, since the $f_i$ are spectral radii of integral matrices.

Apply \cref{thm:arithmetic} first to $U$ and then, by \cref{prop:interregular} and \eqref{eq:extbound}, to $W$. The condition on the image of the conformal vector is a closed condition on the solutions of the presentation equations in \cref{prop:presentation}. The solution set is invariant under $\Aut(W)$ and has finitely many orbits by \cref{thm:embedding}. We can compute representatives as in \cref{thm:arithmetic}, testing by quantifier elimination for a point outside all orbits already found. Both automorphism groups and their actions are given by the images of finitely many generators. Allow precomposition by $\Aut(U)$ to forget the marking. The pointwise fixer is finite by \cref{thm:index} and its elements and multiplication table can be found by solving the stabilizer equations.

We describe the finite calculations for the intermediate algebras. Take finite homogeneous strong generators of $U$. For each lowest weight $h_i\in\Z_{\ge0}$ find the simultaneous kernel in $W_{h_i}$ of their modes of negative degree. Only the degrees $-h_i,\ldots,-1$ need testing. Other lowest weights give zero multiplicity.

This kernel is exactly the sum of the simple tops at $h_i$. Indeed in a simple summand a nonzero vector generates by strings of the chosen modes, by strong generation and \eqref{eq:iterate}. Move the modes of negative degree to the right by induction on the total weight of the letters and then on the number of pairs out of order. Each commutator replaces two letters by a singular product of strictly smaller total weight. Expanding the product in negative strings and then applying \eqref{eq:iterate} preserves this decrease. Hence a vector in the kernel generates only weights at least $h_i$ and must lie on the top. The converse follows from the grading.

To obtain $E_i$, compute the maps from the top of $M^i$ into the kernel commuting with the zero modes of the generators. Their classes generate Zhu's algebra. Indeed modulo lower filtration a $(-1)$-product is the Zhu product and the $(-j)$-products with $j\ge2$ vanish, by the surjection $R_U\to\operatorname{gr}A(U)$. By semisimplicity and Zhu's correspondence the top maps extend uniquely to $U$-module maps. For each requested higher weight find a basis of words on the top by enumeration and apply the same words to its image.

With this decomposition, compute \eqref{eq:twoinputs} using the bases of intertwining operators from \cref{thm:arithmetic}. Take finite matrix coefficients in order of increasing bound on the three levels until the evaluation matrix has full column rank. The common kernel is zero by linear independence, so this stops. Now solve the finite systems of \cref{thm:intermediates} and test inclusions by linear algebra. Restricting the group elements to the multiplicity spaces gives their action. All steps use finitely many algebraic extensions of the chosen number field.

Finally \cref{thm:index} recognizes exactly the fixed points and recovers the unique group. The last finiteness claim uses \cref{thm:regular} to bound $\dim R_U$ and makes no claim to compute this bound from the two upper bounds.
\end{proof}

\begin{corollary}\label[corollary]{cor:actionlist}
Given integers $D,N\ge1$ one can list, up to isomorphism, all regular VOAs $W$ of CFT type with $\dim R_W\le D$ together with a subgroup of $\Aut(W)$ of order at most $N$. One can compute presentations of the fixed-point VOAs and the inclusions, and in particular the maximum dimension of their $C_2$-quotients. For strongly rational holomorphic $W$ one can replace $D$ by the central charge.
\end{corollary}

\begin{proof}
For each $W$ from \cref{thm:arithmetic} and each group $H$ of order at most $N$, given by a multiplication table, solve the equations for faithful actions in the algebraic group $\Aut(W)$. These are locally closed conditions. There are finitely many conjugacy classes. In fact a tangent vector at an action $\alpha$, translated to the identity in each factor, satisfies
\[
       v(gh)=v(g)+\operatorname{Ad}(\alpha(g))v(h).
\]
Averaging over $h$ gives $v(g)=u-\operatorname{Ad}(\alpha(g))u$ with $u$ the average of $v(h)$. This is the differential of conjugation by $\exp(u)$ at zero. The displayed formula depends algebraically on $\alpha$, so \cref{lem:orbitrank} applies. Compute representatives by quantifier elimination, also identifying actions under changes of the group labels.

The invariants $U=W^H$ are regular by \cite[Theorem 1.1]{SY}. Compute bases by averaging in each requested weight and restrict the products. For increasing $L\ge2$ test \eqref{eq:finitegap} on $U$. This stops by $C_2$-cofiniteness. At the first gap compute $S$ by \eqref{eq:resonantset} with $b=L$, testing the indicated integers by determinants. If $(R_U)_j=0$ for $j\in S$ we already have $R_U=(R_U)_{\le L}$. Otherwise compute also the pieces in the intervals of \cref{lem:spread}\textup{(2)}. These, with the pieces through $L$, give the entire dimension. Use \cref{prop:presentation} to finish.
\end{proof}

\subsection{Application to gluing}

Write $\mathcal C^{\rm rev}$ for the ribbon reverse of a modular tensor category $\mathcal C$, with inverse twist and reversed braiding. The equivalences of modular categories below preserve the ribbon structure. For an irreducible module $M$ let $h(M)$ denote its lowest conformal weight.

\begin{theorem}\label{thm:reverse}
Fix a strongly rational VOA $U$ and a central charge $c$. There are only finitely many isomorphism classes of strongly rational VOAs $W$ of charge $c$ admitting an equivalence
\[
 F:\operatorname{Rep}(U)^{\rm rev}\longrightarrow\operatorname{Rep}(W)
   \quad\text{with}\quad h(M)+h(FM)>0\quad(M\text{ simple},\ M\not\simeq U).
\]
For a given equivalence $F$, the weight inequalities hold if and only if all categorical dimensions of simple objects are positive and no nonvacuum pair $M,FM$ has both lowest weights zero. In particular the inequalities hold if $U$ is positive.
\end{theorem}

\begin{proof}
Gluing $U$ and $W$ as in \cite[Proposition 3.8 and its proof]{MR} gives a strongly rational holomorphic extension $H$ of $U\otimes W$. Its central charge is $c_U+c$, and $U$ and $W$ are mutual commutants in $H$. The condition on the lowest weights makes this extension of CFT type. By \cref{thm:finite} there are only finitely many choices of $H$, and by \cref{thm:embedding} only finitely many orbits of the embeddings of $U$ in question for each $H$. The orbit determines the isomorphism class of the commutant $W$, including its conformal vector $\omega_H-\iota\omega_U$.

For the weight criterion use the label $o$ in \cref{lem:minprimary}. Ribbon reversal preserves the label $o$. Indeed it replaces the normalized columns of the categorical $S$-matrix by their complex conjugates, equivalently it replaces a label by its dual in one index. This also follows from the balancing formula, since the categorical dimensions are real and the twists have finite order. By \cite[Theorem 3.10]{DLN} the normalization by the vacuum entry of each column is the same for the character and categorical matrices. Hence $F$ matches the two minimal primaries. Both their lowest weights are at most zero. The strict inequalities therefore imply $o=0$, which says exactly that all categorical dimensions are positive. Conversely, in this case all weights on both sides are nonnegative by \cref{lem:positive}, so only simultaneous zeros need to be excluded. This proves the equivalence. If $U$ is positive use also the first assertion of \cref{lem:positive}.
\end{proof}

\begin{remark}\label[remark]{rem:reverse}
This argument only requires nonnegative lowest weights on the $W$ side when $U$ is positive. Compare the sufficient condition for strict positivity in \cite[Proposition 3.10]{MR}. For examples of reverse realizations see \cite[Section 5]{DLRW}. That paper uses braided equivalences between categories realized by positive strongly rational VOAs. Such an equivalence preserves the ribbon structures here, since their dimensions are positive. Indeed the ratio of two twists for a fixed braiding is a tensor automorphism of the identity. Its scalars on simple objects are roots of unity by taking tensor powers, and the ratios of the dimensions are positive, so those scalars are one.
\end{remark}

\section{Effective classification for weakly group-theoretical module categories}\label{sec:wgt}

We can now give numerical inputs for \cref{thm:arithmetic} beyond the holomorphic case. A fusion category is \emph{weakly group-theoretical} if it is categorically Morita equivalent to a nilpotent fusion category, that is, one obtained from vector spaces by a sequence of finite group extensions \cite[Definition 1.1]{ENO}. Such a category is weakly integral, since each extension multiplies the Frobenius--Perron dimension by the group order and Morita equivalence preserves this dimension. We use no converse. Recall that a category is \emph{pointed} if all simple objects are invertible.

\begin{theorem}\label{thm:wgt}
Given a nonnegative rational number $C$ and an integer $b\ge1$, one can list up to isomorphism all regular VOAs of CFT type with weakly group-theoretical module category such that
\[
       c_{\rm eff}(V)\le C,\qquad
       \#\{h_i+\Z\mid M^i\text{ simple}\}\le b .
\]
The output includes all the data in \cref{thm:arithmetic}. In particular the maximum of $\dim R_V$ in this class is computable. The second bound can be replaced by a rank bound. For strongly rational VOAs in this class one can use the central charge in place of the effective central charge.

More generally, on the list of \cref{thm:arithmetic} one can decide which module categories are weakly group-theoretical.
\end{theorem}

The proof uses two finite group actions. We first construct a holomorphic extension of the eighth tensor power of a positive strongly rational VOA with pointed module category. We then realize the tensor square of the positive VOA associated to a member of the list as finite group fixed points in such a pointed example. The two steps do not require that a group acting at one step lift to the other.

\begin{lemma}\label[lemma]{lem:eight}
Let $P$ be a positive strongly rational VOA with pointed module category of rank $s$. Then $P^{\otimes8}=H^L$ for a strongly rational holomorphic VOA $H$ and a finite abelian group $L$ of order $s^4$. In particular $c(P)$ is a nonnegative integer.
\end{lemma}

\begin{proof}
Use the metric group $(A,q)$ of the simple modules of $P$, with $q(x)=h_x+\Z\in\Q/\Z$ by \cite[Theorems 3.4 and 3.6]{EMS}. We use the usual identification of the categories of tensor products with Deligne products \cite[Theorem 5.1]{McTensor}. Tensor products here are again strongly rational. Indeed they are $C_2$-cofinite by the \hyperlink{proof-c2tensor}{tensor product identity} for $C_2$, semisimplicity follows from the category identification, and the tensor products of invariant forms are nondegenerate. Apply \cite[Proposition 4.16]{McOrb} for rationality.

Let $N$ annihilate the values of $q$, and write $N-1=a^2+b^2+c^2+d^2$ by the four-square theorem. The integral matrix
\[
 D=\begin{pmatrix}
 a&-b&-c&-d\\
 b&a&-d&c\\
 c&d&a&-b\\
 d&-c&b&a
 \end{pmatrix}
       \qquad\text{satisfies}\qquad D^{\mathsf t}D=(N-1)I .
\]
For $q_4(x)=\sum_{j=1}^4q(x_j)$ on $A^4$, expansion by the associated bilinear form gives $q_4(Dx)=(N-1)q_4(x)$. The mixed terms vanish by orthogonality of the columns. Thus the graph $K=\{(x,Dx)\mid x\in A^4\}$ is isotropic in $A^8$. Its order $s^4$ gives $K=K^\perp$. By \cite[Theorem 4.2]{EMS} the sum of the modules in $K$ has a strongly rational holomorphic extension structure $H$. The character group $L$ of $K$ acts faithfully by the $K$-grading and fixes precisely $P^{\otimes8}$. Since $8c(P)=c(H)$ is a nonnegative multiple of eight, the last assertion follows.
\end{proof}

\begin{proposition}\label[proposition]{prop:wgtcover}
For a positive strongly rational VOA $A$ the following conditions are equivalent.
\begin{enumerate}
\item $\operatorname{Rep}(A)$ is weakly group-theoretical.
\item There are a positive strongly rational VOA $P$ with pointed module category and a finite subgroup $G\subseteq\Aut(P)$ such that $A^{\otimes2}\simeq P^G$.
\end{enumerate}
In this case $c(A)\in\tfrac12\Z_{\ge0}$ and $|G|^2 r(P)=F(A)^2$.
\end{proposition}

\begin{proof}
We recall how the categorical reduction is realized by VOAs. For a positive strongly rational VOA $B$ let $\mathcal E\simeq\operatorname{Rep}(G)$ be a Tannakian subcategory of $\mathcal C=\operatorname{Rep}(B)$, that is, a full symmetric tensor subcategory with the usual symmetry of representations. Its twist is trivial. Indeed categorical dimensions are positive, so the spherical structure restricts to the usual one by uniqueness of the positive dimension character and the scalar comparison of pivotal structures on simples. The braiding then determines the twist.

The algebra of functions on $G$ with left translation is connected \'etale in $\mathcal C$ by \cite[Example 3.3(i)]{DMNO}. By \cite[Theorem 3.2]{HKL} the corresponding conformal extension $P$ of $B$ is of CFT type. The algebra is simple since its ideals are the translation-invariant ideals of the function algebra, so $P$ is simple and strongly rational by \cite[Theorem 4.10]{CMSY}. It is positive because a simple $P$-module with weight zero would contain the vacuum $B$-module. By free-module adjunction it would then receive a nonzero map from the unit $P$ and be $P$ itself. Negative weights are excluded by restriction. Right translation acts by VOA automorphisms with $P^G=B$.

Conversely a finite group extension $B=P^G$ as above corresponds to such a function algebra. Indeed \cite[Corollary 4.8]{McOrb} and \cite[Theorem 1]{DMC} identify the subcategory of the summands of $P$ with $\operatorname{Rep}(G)$. The connected separable commutative algebra $P$ in it is the algebra of functions on a transitive $G$-set. Separability holds inside the subcategory by fullness. Its dimension $|G|$ makes this a free transitive set.

In either direction, the local module category $\operatorname{Rep}(P)$ is the neutral component of the de-equivariantization of $\mathcal C$ by $\mathcal E$, by \cite[Theorem 3.65]{CKM}, \cite[Example 3.14]{DMNO} and \cite[Proposition 4.56]{DGNO}. The de-equivariantization is faithfully $G$-graded with this neutral component, and its equivariantization is $\mathcal C$. Thus, if $\operatorname{Rep}(P)$ is pointed, $\mathcal C$ is weakly group-theoretical by \cite[Proposition 4.1]{ENO}. Taking $B=A^{\otimes2}$ and then its first tensor factor proves \textup{(2)} $\Rightarrow$ \textup{(1)}.

For the converse, take a maximal Tannakian subcategory of $\operatorname{Rep}(A^{\otimes2})$. The resulting neutral component is called its core. We show that it is pointed. By \cite[Theorem 1.1]{Nat}, the core of each of $\operatorname{Rep}(A)$ and $\operatorname{Rep}(A^{\otimes2})$ is pointed or a product of a pointed category and an Ising category. These cores are nondegenerate, and each has the same Witt class as the category from which it is obtained by \cite[Proposition 5.4]{DMNO}. In the Witt group the pointed subgroup has exponent eight. Every Ising class has order sixteen and its square is pointed, by \cite[Sections 5.3 and 6.4(3)]{DMNO}. It follows that $[\operatorname{Rep}(A)]^2$ belongs to the pointed subgroup and the core of $\operatorname{Rep}(A^{\otimes2})$ cannot have an Ising factor. The extension from this maximal Tannakian subcategory gives \textup{(2)}. The remaining assertions follow from \cref{lem:eight,thm:index} and $c(P)=2c(A)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:wgt}]
Test weak integrality first using the fusion rules. When it holds, \cref{prop:weakreg} gives a positive strongly rational VOA $A=(V,\Omega)$ on the same vertex algebra with the same braided fusion category by \cref{cor:regcat} and its proof. The twists may change. We have $c(A)=c_{\rm eff}(V)$ and $F(A)=F(V)$. Recall from the \hyperlink{proof-c2tensor}{proof} of \cref{thm:c2} that for any VOAs $X,Y$,
\begin{equation}\label{eq:rtensor}
              R_{X\otimes Y}\simeq R_X\otimes R_Y .
\end{equation}

It follows already that we can test membership given the output of \cref{thm:arithmetic}. Find a correction over the field of definition by linear algebra, compute $A^{\otimes2}$ and use \cref{thm:extlist} with its known $C_2$-dimension to list the simple conformal extensions over this source. Test for a pointed extension and the fixed-point equality of \cref{thm:index}. Every such extension is positive strongly rational by the restriction argument above and \cite[Theorem 4.10]{CMSY}. This is exactly the test of \cref{prop:wgtcover}.

Now suppose only $C,b$ are given. Let $n$ be the least common denominator of the lowest weights. By \cref{cor:regspectrum} we have $n\mid L(b)$, since $n$ is the projective order of $T$. Since $c_{\rm eff}(V)\le C$, comparison of the exponents in \eqref{eq:weakindex} prime by prime gives
\[
          F(V)\ \mid\ M,\qquad
          M=\prod_{p^a\parallel L(b)}
                  p^{\lfloor C(a+1/(p-1))\rfloor}.
\]
In the cover of \cref{prop:wgtcover} we have $|G|^2 r(P)=F(V)^2$, so $|G|$ divides $M$ and $r(P)$ divides $M^2$. Also $c(P)=2c_{\rm eff}(V)\le2C$.

By \cref{lem:eight}, $P^{\otimes8}$ is the fixed algebra of a group of order $r(P)^4\le M^8$ on a holomorphic VOA of charge $8c(P)\le16C$. Apply \cref{cor:actionlist} to holomorphic VOAs of charges in $8\Z\cap[0,16C]$ with groups of order at most $M^8$. This bounds $\dim R_{P^{\otimes8}}$ effectively, hence $\dim R_P$ by \eqref{eq:rtensor}. Apply \cref{cor:actionlist} again with this last bound and group order at most $M$. Since $P^G\simeq A^{\otimes2}$, this bounds $\dim R_{A^{\otimes2}}=(\dim R_V)^2$ effectively. We may use all the outputs at both stages when taking maxima.

Finally run \cref{thm:arithmetic} with the resulting bound, using the membership test and the computed weights to select the required classes. A rank bound also bounds the number of residues, and the strongly rational members are positive by \cref{prop:weakint}. This proves all assertions.
\end{proof}

\proofgroup{Cosets, factors and partition functions}
\section{Cosets and multiplicity spaces}\label{sec:coset}

Let $H$ be a VOA of CFT type and $U\subseteq H$ a regular graded vertex subalgebra of CFT type. How much can one learn about $A=\operatorname{Com}_H(U)$ from the known modules of $H$ and $U$? We use the difference of the conformal vectors for $A$ by \cref{prop:semiconf}. We begin with the special case where the difference in growth rates is less than one. For the general case there are two paths through the section.

\emph{Nonvanishing.}
For regular $H,U$, \cref{thm:costrace} computes the leading term after inversion. A zero coefficient could still leave a branching space of smaller growth. To exclude this we separate its simple constituents by actions on finitely many levels (\cref{thm:relbranch}) and compare each of their graded dimensions with the same quotient of characters (\cref{prop:branchgrowth}). This gives the Kac--Wakimoto assertion in \cref{thm:kw,cor:affinekw}. No local module category is needed for this part.

\emph{Finiteness.}
To count cosets we need to recognize a constituent even when it occurs in several branching spaces. For strongly rational $H$ the kernel of coset translation supplies the labels in \cref{thm:localcos,thm:alllocal}. We then recover the products and compare families in \cref{thm:cosrecover,thm:cosfinite}. The change of conformal vector in \cref{thm:relativeall} gives \cref{thm:relativeintro} for regular $H$. Regularity of $A$ itself is a separate question.

\begin{theorem}\label{thm:smallcoset}
Let $H$ be a simple VOA of CFT type, $U\subseteq H$ a regular graded vertex subalgebra of CFT type and $A=\operatorname{Com}_H(U)$. Put
\[
      \Delta=\limsup_{t\downarrow0}
         \frac{6t}{\pi^2}\log\Big(\sum_{j\ge0}\dim H_j\,e^{-jt}\Big)
                    -c_{\rm eff}(U),
\]
where a divergent graded dimension has value $+\infty$. If $\Delta<1$, then $H$ and $A$ are regular and
\begin{equation}\label{eq:smallcoset}
 \Delta=c_{\rm eff}(H)-c_{\rm eff}(U)=c_{\rm eff}(A)=1-\frac6{pq},
 \qquad c(A)=1-\frac{6(p-q)^2}{pq}
\end{equation}
for coprime integers $2\le p<q$. In fact $A$ is a conformal extension of the simple Virasoro minimal model of charge $c(A)$ and is strongly rational.

In particular, if $H$ is $C_2$-cofinite and $c_{\rm eff}(H)-c_{\rm eff}(U)<1$, these conclusions hold. Under this cofiniteness hypothesis, $c_{\rm eff}(H)=c_{\rm eff}(U)$ if and only if the inclusion is conformal. The least possible positive difference is $2/5$, attained precisely for $A\simeq L(-22/5,0)$.
\end{theorem}

\begin{proof}
This is a relative form of the growth argument in \cite[Section 6]{DMRank} and \cite[Theorems 7, 8 and Corollary 9]{MasLat}. Let $B$ be the Virasoro subalgebra of $A$ generated by $\omega_H-\omega_U$. We have conformal inclusions
\[
                 U\otimes B\subseteq U\otimes A\subseteq H.
\]
Indeed the products of the commuting fields give the homomorphism $u\otimes v\mapsto u_{-1}v$, and it is injective by \eqref{eq:Winject} since $Y(u,z)v$ is regular at zero and equals the image of $e^{zT_U}u\otimes v$. More explicitly, a kernel is a $U$-submodule, so the translates by $T_U$ of a kernel tensor in the first factor still belong to the kernel.

If $B$ is the universal vacuum module, its graded dimension is $\prod_{j\ge2}(1-q^j)^{-1}$. This contributes one to the growth rate above by the transformation formula for $\eta$. Together with \eqref{eq:effgrowth} for $U$ this gives $\Delta\ge1$. Otherwise $B$ is a simple minimal model. Indeed by \cite[Theorem 4.2.1(ii)--(iv)]{GKvac} the universal Virasoro vacuum module is either simple or has irreducible maximal proper submodule, the latter case occurring at the indicated charges. In that case the simple quotient is strongly rational of effective central charge $1-6/(pq)$ by \cite[Section 4, example (e)]{DMRank}. This includes the trivial algebra at $(p,q)=(2,3)$.

For our regular $U$ and any VOA $E$ of CFT type, $U\otimes E$ is regular exactly when $E$ is. Indeed any weak module for the tensor product decomposes over $U$ as $\bigoplus_i U^i\otimes N_i$, with $U^i$ simple. The commuting $E$-action makes each $N_i$ a weak $E$-module, with lower truncation checked by evaluation on one nonzero vector of $U^i$. If $E$ is regular, decomposing the $N_i$ proves regularity of the product, as in \cite[Theorem 2.7]{McMirror}. Conversely decompose $U\otimes N$ for a weak $E$-module $N$ into simple ordinary modules of the product. Each is of the form $U\otimes N'$ with $N'$ simple, since any $E$-submodule of $N'$ gives a submodule of the product. The space $N'$ is ordinary by restriction to $\vac\otimes N'$. Taking the $U$-multiplicity spaces gives the required decomposition of $N$.

Now \cref{prop:interregular} gives regularity of $H$ and $U\otimes A$ and hence of $A$. In particular $A$ is simple. Since it contains the simple Virasoro algebra conformally it is strongly rational by \cite[Theorem 4.10]{CMSY}. Equality of effective central charges under these conformal extensions, additivity on tensor products and \eqref{eq:effgrowth} give \eqref{eq:smallcoset}.

If $H$ is $C_2$-cofinite, then $\Delta\le c_{\rm eff}(H)-c_{\rm eff}(U)$ as in \cref{cor:subalgebras}. A conformal inclusion gives equality of effective central charges by \cref{prop:interregular}. Conversely for difference zero the Virasoro vector of $A$ vanishes, so the inclusion is conformal. The next value is $2/5$ at $(2,5)$, where the other simple Virasoro module has lowest weight $-1/5$ and cannot occur in $A$. Conversely if $A$ is this minimal model, apply \cref{prop:interregular} to $U\otimes A\subseteq H$. Tensor products realize all the values in \eqref{eq:smallcoset}.
\end{proof}

\subsection{The full traces on multiplicity spaces}

Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type. Write $U^i,H^j$ for their respective simple modules, with superscript zero for the vacuum. Set
\begin{equation}\label{eq:cosdec}
 A=\operatorname{Com}_H(U),\qquad L_i^j=\operatorname{Hom}_U(U^i,H^j),
 \qquad H^j=\bigoplus_i U^i\otimes L_i^j .
\end{equation}
The last identification is by evaluation. The $L_i^j$ are ordinary $A$-modules, possibly zero. Indeed $A$ acts by postcomposition, with grading operator $L_H(0)-L_U(0)$, and the assertions follow by restricting to a nonzero vector at the top of $U^i$. We have $L_0^0=A$ by evaluation at the vacuum. See \cite[(2.6)--(2.7) and Theorem 2.7]{McMirror}.

For strongly rational $U,H$ with $U$ equal to its double commutant, McRae \cite[Theorems 6.10 and 6.11]{McR} proves a transformation formula and strong rationality assuming $C_2$-cofiniteness of $A$. We need the transformation law before knowing cofiniteness. Varying the insertion from $U$ lets us use just one modular parameter.

We will solve the same linear system for one-point traces, sphere products and torus two-point traces. The columns on the two sides come from $U$ and $H$, respectively. Each time, the unknown matrix consists of functions on the multiplicity spaces.

\begin{lemma}\label[lemma]{lem:solvecos}
Let $F_j,G_j$ be two families of holomorphic columns on a connected domain, indexed by the same set. Allow a covering space for continuation. Suppose the $F_j$ span their full coordinate space at each point. On a product of punctured discs suppose both families have convergent Laurent expansions bounded below in each variable, after passage to fixed roots if necessary. If
\[
                           G_j=B F_j
\]
holds formally for one matrix $B$ of Laurent series bounded below in each variable, then the entries of $B$ converge on those punctured discs in the chosen roots and continue holomorphically to the common domain of the columns.
\end{lemma}

\begin{proof}
Form the matrices $F,G$ with columns $F_j,G_j$. Let $r$ be the number of rows of $F$. Append any row of $G$ to $F$. All $(r+1)$-rowed minors vanish formally, hence identically by continuation. Thus the equations have a unique solution at each point. Choosing a full minor of $F$ locally gives a holomorphic matrix. On the product of punctured discs it is single-valued in the chosen roots by uniqueness.

It remains to identify its Laurent series. Each entry is a quotient $a/b$ of convergent power series there, by a fixed nonzero minor and clearing monomials. Fix one variable $x$ and write $b=x^k b_0$ with $b_0|_{x=0}$ not identically zero. For generic values of the other variables the order in $x$ is at least $-k$. All lower Laurent coefficients vanish identically by holomorphy in the remaining variables. Doing this for each variable bounds the powers below in every coordinate. Multiplication by $b$ now identifies the Laurent expansion with the formal solution, since the formal Laurent series with these lower bounds form an integral domain.
\end{proof}

To check the spanning hypothesis we use the following observation. If each first derivative of a column is locally a holomorphic linear combination of columns, a constant row killing all the columns at one point kills all their derivatives there. Thus any failure of spanning gives a constant relation valid everywhere.

\begin{theorem}\label{thm:costrace}
Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type and use \eqref{eq:cosdec}. Then $A$ is simple. If $H$ is self-contragredient, so are $U,A$. The following assertions hold without any finiteness hypothesis on $A$.
\begin{enumerate}
\item For $v\in A$ of bracket weight $k$ the matrix of traces
\[
       Z(v,\tau)_{ji}=\tr_{L_i^j} o(v)q^{L_A(0)-c(A)/24}
\]
converges on $\HH$ and satisfies
\begin{equation}\label{eq:cosmod}
              Z(v)|_k g=\rho_H(g)Z(v)\rho_U(g)^{-1}
                   \qquad(g\in\SL).
\end{equation}
\item The minimum conformal weight among all nonzero $L_i^j$ is
\begin{equation}\label{eq:cosmin}
              a=h_{\min}(H)-h_{\min}(U)\le0 .
\end{equation}
It occurs in $L_{o_U}^{o_H}$, where $o_U,o_H$ label the strictly positive columns of $S_U,S_H$, respectively. In particular $h_{\min}(H)=0$ implies $h_{\min}(U)=a=0$.
\item If $A$ is $C_2$-cofinite, it is regular and every simple $A$-module occurs in some $L_i^j$.
\end{enumerate}
\end{theorem}

\begin{proof}
First put $D=\operatorname{Com}_H(A)$. This is a conformal extension of $U$ with conformal vector $\omega_U$, by \cref{prop:semiconf} and the coset identities. It belongs to $\operatorname{Rep}(U)$ by the weight-space argument of \cref{prop:interregular}. The simplicity argument there applies to $D$, since the injectivity \eqref{eq:Winject} holds on $H$. Thus $D$ is simple and regular. Now $D,A$ are mutual commutants. By \cite[Theorem 2.6(4)]{McMirror} this implies simplicity of $A$. In the self-contragredient case the normalized form on $H$ restricts to invariant forms on $U,A$ by semi-conformality, nondegenerate by simplicity.

\emph{Step 1. Separate the simple traces at a fixed parameter.}
Let $Z_U(u)$ be the column of full traces of $U$ and use the same convention for $H$. The columns $Z_U(u,\tau)$ span at every $\tau$ by the observation just made. Indeed apply \eqref{eq:hseries} and \eqref{eq:ope} with $w=\omega_U$ and the other insertion $u$, as in \cref{lem:twopoint} for unequal weights. The constant mode term $B_0$ is
\[
                 (q\partial_q+c(U)/24)Z_U(u).
\]
Comparing constant terms at the collision expresses the derivative as a finite linear combination of columns with holomorphic scalar coefficients. A constant relation is impossible by \cref{lem:traceweight}.

\emph{Step 2. Solve for the traces.}
For $u\in U,v\in A$ we have formally
\begin{equation}\label{eq:cossolve}
                  Z_H(u_{-1}v)=Z(v)Z_U(u).
\end{equation}
Indeed only the separately weight-preserving terms of the product of the two fields contribute to the trace, and at each total weight the sum is finite. Apply \cref{lem:solvecos} with a root of $q$ clearing the denominators of the exponents. This gives convergence near infinity and holomorphy on $\HH$. Periodicity on the root cover then gives convergence for all $0<|q|<1$.

If $u$ has bracket weight $l$, then $u_{-1}v$ has bracket weight $k+l$ under the conformal embedding of $U\otimes A$. Apply the transformation laws for $H,U$ in \eqref{eq:cossolve}, and use Step 1 for the spanning set of bracket-homogeneous insertions. This proves \eqref{eq:cosmod}.

\emph{Step 3. Find the minimum.}
For either regular VOA, \cref{thm:regverlinde,cor:regcat} give a unique column of strictly positive ratios $S_{io}/S_{0o}$ by the Frobenius--Perron character. In fact $S_{0o}>0$ by symmetry and the $o$-component of $S\chi(i)=\chi(i)$. As in \cref{lem:minprimary}, the minimum is attained at $o$. Explicitly, if $p$ records dimensions at the minimum, $Sp$ is nonnegative and nonzero by \eqref{eq:sasym}, so $p_o>0$ by applying $S^{-1}=S^*$.

Now take $a$ to be the minimum on the multiplicity spaces. The same argument with $Z(\vac)$ uses the unitary matrix $S_H\otimes\overline{S_U}$, with strictly positive column $(o_H,o_U)$. Indeed the vector of dimensions at $a$ has a nonzero, entrywise nonnegative transform by inversion of the character matrix. Applying the adjoint and using this strictly positive column shows that the minimum occurs on $L_{o_U}^{o_H}$. It is at most zero since $L_0^0=A$. Every weight of every $H^j$ is at least $h_{\min}(U)+a$ by \eqref{eq:cosdec}, and we have just proved simultaneous attainment in $H^{o_H}$. This gives \eqref{eq:cosmin}.

Finally if $A$ is $C_2$-cofinite, each $L_i^j$ has finite length by the simple-top argument in \cref{cor:subalgebras}. Its trace is a sum of full simple traces. Use \eqref{eq:cosmod} with $g=\sh^{-1}$ and take the $(0,0)$ entry. By \eqref{eq:geomslash} this expresses the $S$-transform of the full vacuum trace of $A$ in the convention of Wang and Yang as a linear combination of these traces with coefficients independent of the insertion. Thus $A$ is rational by \cite[Main Theorems 1.2 and 6.22]{WY}, hence regular. Independence and the nonvanishing vacuum row in \cref{thm:regverlinde} give the last assertion.
\end{proof}

\begin{corollary}\label[corollary]{cor:unitarycoset}
Let $H$ be strongly rational with $h_{\min}(H)=0$ and let $U$ be a regular graded vertex subalgebra of CFT type. Then $U$ is strongly rational with $c(U)=c_{\rm eff}(U)\le c(H)$. If the vacuum row of $S_H$ is strictly positive, so is that of $S_U$. If $c(H)-c(U)<1$, the coset is a strongly rational conformal extension of a unitary Virasoro minimal model. The smallest positive difference is $1/2$, with coset the Ising VOA.
\end{corollary}

\begin{proof}
Use \cref{thm:costrace} and \cref{thm:smallcoset}. If $o_H=0$, a lowest vector of $U^{o_U}$ tensored with a lowest vector of $L_{o_U}^0$ belongs to $H_0$ by \eqref{eq:cosmin}. The vacuum already gives this line in the summand for $U$, so $o_U=0$ as well. Comparing the two charges in \eqref{eq:smallcoset} gives $q=p+1$. For $p=3$ the other two simple Virasoro modules have nonintegral lowest weights, so there is no proper extension. Tensoring with the Ising VOA realizes this difference.
\end{proof}

\begin{corollary}\label[corollary]{cor:minprimaryvir}
Let $H$ be strongly rational and suppose a simple module $M$ of lowest weight $h_{\min}(H)<0$ satisfies $M\boxtimes M\simeq H\oplus X$ with $X$ simple and nonvacuum. Then \cref{thm:virnegative} applies, with
\[
             |2p-q|=1,\qquad h_{\min}(U)=h_{\min}(H).
\]
Every nonzero multiplicity space in \eqref{eq:cosdec} has nonnegative weights. The lowest space of $M$ is a line. It generates the unique simple $U$-module of least weight.
\end{corollary}

\begin{proof}
We have $3h_X\ge3h_M>8h_M$, and $h_X\notin\Z$ by \cref{lem:squarebound}. Now $h_{\min}(H)=b_{2,1}\ge h_{\min}(U)$ by \cref{thm:virnegative}, whereas \eqref{eq:cosmin} gives the reverse inequality and nonnegativity of all multiplicity weights. By \cite[Section 4, example (e)]{DMRank}, the least weight for the minimal model occurs exactly at $|ip-sq|=1$. This proves the claims.
\end{proof}

\subsection{Products and iterates on the branching spaces}

We need a sphere counterpart of \cref{thm:costrace}. We use all the modules of $H$ so that the same argument will apply in \cref{thm:cosrecover}. Write $L_i=L_i^0$ and $M^{a,i}=L_i^a$ in \eqref{eq:cosdec}. Both indices start at zero, so $M^{0,0}=A$. A pair of indices is dualized componentwise.

\begin{lemma}\label[lemma]{lem:multsphere}
Let $H$ be strongly rational, $U\subseteq H$ a regular graded vertex subalgebra of CFT type and $A=\operatorname{Com}_H(U)$. Opposite multiplicity spaces $M^{a,i}$ and $M^{a^\vee,i^\vee}$ carry perfect contragredient pairings. The expansion \eqref{eq:cosio} below associates to
\begin{equation}\label{eq:cosindices}
       \mathcal I_{ab}^d(H)\otimes\mathcal I_{ij}^p(U)^*
\end{equation}
intertwining operators for $A$ with inputs $M^{a,i},M^{b,j}$ and output $M^{d,p}$. Their four-point functions converge near each expansion point and continue with the changes of channel of $H$ tensored with the inverse transpose changes of $U$. In particular, for $H$-indices all zero we have just the inverse transpose changes of $U$.
\end{lemma}

\begin{proof}
\emph{Factor the three-point coefficients.}
By \cref{thm:costrace} the VOAs $U,A$ have nondegenerate invariant forms. The contragredient pairing of $H^a$ with $H^{a^\vee}$ pairs $U^i\otimes M^{a,i}$ with $U^{i^\vee}\otimes M^{a^\vee,i^\vee}$ and vanishes on other pairs of isotypic summands, by invariance and Schur's lemma for $U$. On each such pair it is the product of the chosen pairing for $U$ and a perfect contragredient pairing for $A$.

Fix $\mathcal X\in\mathcal I_{ab}^d(H)$. Take $u\in M^{a,i}_s$, $v\in M^{b,j}_t$, and write $\pi_p$ for projection onto $U^p\otimes M^{d,p}$. For a functional $\lambda$ supported on $M^{d,p}_r$, the field
\[
    (c,c')\longmapsto
 z^{s+t-r}(1\otimes\lambda)\pi_p
           \mathcal X(c\otimes u,z)(c'\otimes v),\qquad c\in U^i,\quad c'\in U^j ,
\]
is a $U$-intertwining operator. It has the required grading and lower truncation, and the Jacobi identity is the one with insertions from $U$. For the derivative property, the $L_U(0)$ commutator gives the field on $L_U(-1)c$ times $z$ plus the field on $L_U(0)c$. By the adjusted powers this is also $z\partial_z$ of the displayed field plus the latter term.

Expanding in a basis $\mathcal Y_\alpha$ of $\mathcal I_{ij}^p(U)$ and varying $r,\lambda$ gives
\begin{equation}\label{eq:cosio}
 \pi_p\mathcal X(c\otimes u,z)(c'\otimes v)
       =\sum_\alpha\mathcal Y_\alpha(c,z)c'\otimes
                        \mathcal J^\alpha_{\mathcal X}(u,z)v .
\end{equation}
The coefficient of weight $r$ in the multiplicity field has power $z^{r-s-t}$. Each coefficient on the right is a finite sum by the lower bounds on both weights. To see the Jacobi identity with an $A$-input, take the same expansion in the identity for $\mathcal X$. Fix the multiplicity input and output weights and the power of the variable of the $A$-insertion. After removing the prescribed multiplicity power of $z$, this is a relation among the full $U$-fields for all $c,c'$. Their linear independence gives the identity for each $\alpha$. The derivative property follows from $T_H=T_U+T_A$.

The translation and adjoint exponentials split into the two commuting factors, including the powers of $e^{\pi i L(0)}$. Applying skew symmetry or contragredience to \eqref{eq:cosio} and comparing coefficients therefore gives on \eqref{eq:cosindices} the operation on the first factor and the inverse transpose of the operation on the second. In particular these are invertible changes of indices even for higher fusion multiplicities. With the unit conventions of \cref{sec:fusion} we have the ordinary action of $A$ and its opposite. For dual labels and output $(0,0)$ we get the operator to $A$ of \cite[(4.54)]{LiReg} up to a fixed nonzero scalar, by applying the preceding operations to the action. We write $\mathcal J^\alpha$ when $\mathcal X=Y_H$.

\emph{Recover the four-point functions.}
Fix four homogeneous multiplicity inputs at $1,z,0,\infty$ and vary the homogeneous $U$-inputs with the corresponding labels. In terms of the columns $F_H,F_U$ of all channels of \eqref{eq:modulefour}, we have formally at zero
\begin{equation}\label{eq:cosfour}
                 F_H(z)=G(z)F_U(z) .
\end{equation}
The row of $G$ for a given $H$-channel uses the corresponding products of the fields in \eqref{eq:cosio}, one for each $U$-channel. This follows by inserting the decompositions at each intermediate weight. We allow zero entries. With external labels $\mu^\vee,\nu,\nu^\vee,\mu$ in that order the entry through $(0,0)$ is the vacuum channel of \eqref{eq:singlevac} before its multiplier, up to a fixed nonzero scalar.

At each point of the universal cover of $\C\setminus\{0,1\}$ the columns $F_U(z)$ span the channel space as the $U$-inputs vary, by \cref{lem:pointspan}.

Apply \cref{lem:solvecos} to \eqref{eq:cosfour} with a root of $z$ near zero. This gives convergence there and continuation on the cover. At $1,\infty$ use associativity and exchange in $H$ and the corresponding bases of $U$ in the same argument. In each local basis the multiplicity functions have the powers described after \eqref{eq:modulefour}, using the multiplicity weights. If the changes of channel on the columns are $C_H,C_U$, then $G$ changes to $C_H G C_U^{-1}$ by full rank. In particular, with $\mu=\nu$ above, the coefficient from the vacuum channel to the vacuum channel at $1$ is nonzero. Both factors are nonzero by the duality triangles. This argument uses no positivity of the multiplicity weights.
\end{proof}

\subsection{Restriction to a regular subalgebra and its commutant}\label{sec:relbranch}

There is a finite length assertion even when neither the ambient VOA nor the coset is known to be regular. We use a finite-dimensional action in the fusion category of the subalgebra. Keeping several ambient modules in the same action gives a bound in both directions on the branching multiplicities.

\begin{theorem}\label{thm:relbranch}
Let $H$ be a VOA of CFT type, $U\subseteq H$ a regular graded vertex subalgebra of CFT type and $A=\operatorname{Com}_H(U)$. For a simple ordinary $H$-module $M$ write
\[
       N_i(M)=\operatorname{Hom}_U(U^i,M),\qquad
       M=\bigoplus_i U^i\otimes N_i(M),\qquad
       f_i=\operatorname{FPdim}(U^i).
\]
\begin{enumerate}
\item Each $N_i(M)$ is a finite direct sum of simple ordinary $A$-modules. Write $m_i(M,P)$ for the multiplicity of $P$. Every finite submatrix of $(m_i(M,P))_{M,P}$ on isomorphism classes has Euclidean operator norm at most $f_i$. In particular
\begin{equation}\label{eq:branchmatrix}
       \dim\End_A N_i(M)=\sum_P m_i(M,P)^2\le f_i^2,\qquad
                           \sum_M m_i(M,P)^2\le f_i^2 .
\end{equation}
For an invertible $U^i$ the nonzero $N_i(M)$ are simple and distinguish the $M$ in which $U^i$ occurs.
\item Suppose $H$ is simple and $U=\operatorname{Com}_H(A)$. Then the nonzero $L_i=N_i(H)$ are simple and pairwise inequivalent as $A$-modules. The simple $U$-modules $U^i$ with $L_i\ne0$ are precisely the simples of a fusion subcategory of $\operatorname{Rep}(U)$. For three such labels the multiplicity fields in \eqref{eq:cosio} for $Y_H$ are linearly independent as the index dual to a basis of the $U$-intertwining operators varies.
\end{enumerate}
\end{theorem}

Compare the decomposition and the vacuum multiplicity in \cite[Theorem 2.6]{McMirror}. The argument will also give interpolation for the multiplicity fields, which we use in \cref{sec:branchleading}.

\begin{proof}
\emph{The action on finitely many levels.}
Use \cref{prop:semiconf} and the argument of \eqref{eq:cosdec}. Each $N_i(M)$ is ordinary. Its weights are in a translate of $\Z$ and bounded below in real part. The same holds for $L_i$ without assuming $H$ simple. Work in $\mathcal D=\operatorname{Rep}(U)$ with fusion duals by \cref{cor:regcat}. Fix a finite list of pairwise inequivalent simple ordinary $H$-modules $M$. For a multiplicity weight $s$ and a real cutoff $a$ put
\[
  Q_s^M=\bigoplus_i U^i\otimes N_i(M)_s,\qquad
  Q^M=\bigoplus_{\Re s\le a} Q_s^M,\qquad Q=\bigoplus_M Q^M .
\]
Take $a$ large enough that each $Q^M$ is nonzero. Write $Q_s=\bigoplus_M Q_s^M$. These are objects of $\mathcal D$ with finite multiplicities. We use the ordinary fields of $H$ on the chosen modules in place of all the intertwining operators of \cref{lem:multsphere}.

For $w\in(L_b)_r$ define
\begin{equation}\label{eq:branchletter}
      C_{ts}(w)\colon U^b\boxtimes Q_s\longrightarrow Q_t
\end{equation}
by \eqref{eq:cosio} for $Y_M$. The $i,k$ block on $M$ is the sum of the morphisms $\mathcal Y_\alpha\colon U^b\boxtimes U^i\to U^k$ tensored with the weight-$t$ coefficients of $\mathcal J^\alpha_{Y_M}(w,z)$ acting on $N_i(M)_s$. The coefficient has power $z^{t-r-s}$. The three-point argument of \cref{lem:multsphere} uses only the module identities for this factorization.

For fixed $s,t$ in the truncation regard \eqref{eq:branchletter} as a map $U^b\to Q\boxtimes Q^\vee$, zero on other blocks. Let $E$ be the sum of the images over all $b,w,s,t$, with no cutoff on $r$. This sum in the internal endomorphism object is already a finite sum. We claim it is a unital subalgebra. The vacuum gives the weight projections, whose sum is the identity. To compose two blocks, take $v\in(L_c)_l$ and $f\colon U^d\to U^b\boxtimes U^c$. The following are the product and iterate expansions of the same function, with values in $\operatorname{Hom}_{\mathcal D}(U^d\boxtimes Q_s,Q_t)$,
\begin{equation}\label{eq:branchiterate}
 \begin{aligned}
   &\sum_u z^{u-l-s}
       C_{tu}(w)(\id\boxtimes C_{us}(v))(f\boxtimes\id),\\
   &\sum_p(1-z)^{p-r-l}z^{t-p-s}
                           C_{ts}(\mu_p^f(w,v)).
 \end{aligned}
\end{equation}
Here the first sum uses \emph{all} intermediate weights, including those outside the truncation. In the second sum $\mu_p^f(w,v)\in(L_d)_p$ is the coefficient from $Y_H$ obtained by composing the $U$-morphisms with $f$ and identifying $\End(U^d)$ with $\C$.

Indeed \eqref{eq:cosfour} holds with a single row for the product on each $M$. Its left side, paired with restricted dual vectors, is rational by the module Jacobi identity. The columns of $U$-products have full span at each ordinary point by \cref{lem:pointspan}, with the channel changes of \cref{cor:regcat}. Thus \cref{lem:solvecos} gives convergence and continuation. On each nonzero block $u$ and $s$ differ from weights of the same $M$ by rational numbers, while $l$ is rational. Thus $u-l-s$ is rational even if the lowest weight of $M$ is not. Near $z=1$ use the module iterate, and at infinity use the exchanged product. In morphism notation a change of basis of $U$-products acts by the inverse transpose on the coefficients. Thus composing the resulting morphism with $f\boxtimes\id$ gives precisely \eqref{eq:branchiterate}, with associators understood. No pairing on $H$ or $M$ is needed.

Apply to both expansions a linear functional killing the $s,t$ block of $\operatorname{Hom}_{\mathcal D}(U^d,E)$. It kills the entire iterate, hence every coefficient of the product. Distinct $u$ give distinct powers $u-l-s$. Reading the coefficients for $u$ in the truncation proves the claim, since the maps $f$ span the source as $d,f$ vary. This is the qualitative form of the argument for \eqref{eq:internaliterate}. Here the category is $\mathcal D$ itself since the fields acting on the multiplicities carry the dual indices.

\emph{Simplicity and semisimplicity.}
In fact every $E$-submodule of $Q$ is a sum of some of the $Q^M$. By the weight projections it is enough to start with a copy $U^i\otimes x$ in that submodule at a single weight $s$. Write $x=(x_M)_M$ and choose a nonzero homogeneous $c\in U^i$. The $H$-submodule generated by $c\otimes x$ is
\[
                        \bigoplus_{M:\,x_M\ne0}M ,
\]
since the summands are simple and pairwise inequivalent. By \eqref{eq:singlemode} single modes on this vector already span this sum. Their projections to each retained $Q_t$ lie in our submodule by \eqref{eq:cosio} and stability under \eqref{eq:branchletter}. Thus it contains $Q^M$ for every nonzero component $x_M$. This proves the assertion, in particular simplicity and pairwise inequivalence of the $Q^M$ (an isomorphism would give a graph).

A nilpotent two-sided ideal of $E$ kills every $Q^M$, since its image on a simple module is zero or the whole module. The inclusion $E\subseteq Q\boxtimes Q^\vee$ then forces the ideal to be zero. By \cite[Theorem 7.1]{CSZ} the algebra is exact. We use the left module version, obtained also by reversing the tensor product. Since the unit of $\mathcal D$ is projective, every left $E$-module is projective and the finite module category is semisimple.

It follows that
\[
            B=\operatorname{Hom}_{\mathcal D}(\mathbf1,E)
                 \simeq\End_E(E)^{\rm op}
\]
is a semisimple ordinary algebra. By semisimplicity of $\mathcal D$, its action on the multiplicity spaces is spanned by the blocks of the modes of $A$. Indeed only $b=0$ contributes to this Hom space and $L_0=A$. For each $i$ the truncated space is the $B$-module
\begin{equation}\label{eq:branchco}
   \operatorname{Hom}_{\mathcal D}(U^i,Q^M)
      \simeq \operatorname{Hom}_E(E,Q^M\boxtimes (U^i)^\vee),
\end{equation}
with $B$ acting by precomposition. In the semisimple category of left $E$-modules the functor $\operatorname{Hom}_E(E,-)$ sends the distinct simple summands of $E$ to distinct simple $B$-modules and all other simples to zero.

For a simple $X$ in $\mathcal D$ write $D_X(R,S)=[R\boxtimes X:S]$ on the simple left $E$-modules. By adjunction $D_X^{\mathsf t}=D_{X^\vee}$. The positive vector of Frobenius--Perron dimensions of the underlying objects is an eigenvector of both matrices of eigenvalue $\operatorname{FPdim}X$. Consequently $D_XD_X^{\mathsf t}$ has spectral radius $(\operatorname{FPdim}X)^2$. By \eqref{eq:branchco} the matrix of truncated multiplicities is a submatrix of $D_{(U^i)^\vee}$. This proves the asserted norm bound at every cutoff.

\emph{Removing the cutoff.}
Write $B_a$ for $B$ at cutoff $a$, and $N_{\le a}$ for any of the truncated $N=N_i(M)$. As $B_a$ is spanned by individual mode blocks, for $b\ge a$ the projection $e$ onto the weights through $a$ satisfies
\begin{equation}\label{eq:cutcorner}
                        e\in B_b,\qquad eB_be=B_a .
\end{equation}
In each matrix block of $B_b$ this just cuts down the first tensor factor. For a simple module $W$ with multiplicity space $Z$ the change is
\[
 e\,\End(W)\,e\simeq\End(eW),\qquad
          e(W\otimes Z)=eW\otimes Z .
\]
Distinct blocks with $eW\ne0$ stay distinct.

It follows that the lengths of $N_{\le a}$ are nondecreasing. Each is bounded by $f_i^2$, since every integral multiplicity is at most its square. Choose $a$ where all the lengths have stabilized for our finite list of $M,i$. For $b\ge a$ the projection $e$ then kills no simple summand in any of the truncations.

Decompose $N_{\le a}$ into simple summands $S$ and lift each by taking its span $B_b S$. In the displayed block this just replaces $eW\otimes\C v$ by $W\otimes\C v$ on the same multiplicity line. Thus the lifts are simple and decompose $N_{\le b}$. An isomorphism between two such summands at $a$ acts on the multiplicity lines in a single block. Tensoring that map with $\id_W$ gives the unique extension at $b$. By \eqref{eq:cutcorner} all these lifts are compatible.

Each union $\bigcup_{b\ge a} B_b S$ is an $A$-module, since any mode on a homogeneous vector occurs in some truncation. A nonzero submodule meets some $B_b S$ nontrivially. Its intersection with each larger truncation of this union is stable under the mode blocks, since the submodule is graded by $L_A(0)$. Simplicity at each larger cutoff gives the entire union. Isomorphisms at $a$ extend by the preceding paragraph, and any $A$-isomorphism restricts at $a$ since it preserves weights. Thus the multiplicity matrix is already the one at $a$, proving \textup{(1)} for the arbitrary finite list of $M$.

\emph{The case of mutual commutants.}
Take $M=H$ alone and $a\ge1$. The complementary projection to $Q_0$ and the block $C_{10}(\omega_A)$ have common kernel precisely the copy of $\mathbf1$ given by the vacuum. Indeed the second block acts on $Q_0$ by $T_A$ and $\ker T_A=U$ by \cref{prop:semiconf}. This copy generates $Q$ over $E$ by simplicity. Hence for any $X$ in $\mathcal D$ restriction induces
\[
      \operatorname{Hom}_E(Q,Q\boxtimes X)
                   \simeq\operatorname{Hom}_{\mathcal D}(\mathbf1,X).
\]
The image of the vacuum lies in the common kernel tensored with $X$, and each possible restriction extends by tensoring the identity. Applying the displayed isomorphism to $Y\boxtimes X^\vee$ and using adjunction gives $\operatorname{Hom}_E(Q\boxtimes X,Q\boxtimes Y)\simeq\operatorname{Hom}_{\mathcal D}(X,Y)$ via tensoring with $\id_Q$. Thus $X\mapsto Q\boxtimes X$ is fully faithful. Its image is closed under subobjects by semisimplicity. The left submodule $E\subseteq Q\boxtimes Q^\vee$ is therefore $Q\boxtimes X$ for some $X\subseteq Q^\vee$. It contains the coevaluation, forcing $X=Q^\vee$ by a duality triangle.

In particular for every $b,s,t$ with $s,t$ retained, extension by linearity gives a surjection
\begin{equation}\label{eq:branchinterp}
        L_b\longrightarrow
           \operatorname{Hom}_{\mathcal D}(U^b\boxtimes Q_s,Q_t),
                      \qquad w\longmapsto C_{ts}(w).
\end{equation}
Indeed the images defining $E$ span, and maps from $U^b$ lift to their direct sum. The unit case gives the full matrix actions on the truncated multiplicities independently for all $i$, proving simplicity and inequivalence. If $L_i,L_k\ne0$ and $N_{bi}^k>0$, then $L_b\ne0$ and the coefficient maps for these fusion channels are independent, by prescribing one block at a time. Taking $k=0$ gives closure under fusion duals. Rigidity then gives closure under tensor products. This proves \textup{(2)}.
\end{proof}

\subsection{Leading terms of the branching functions}\label{sec:branchleading}

The next comparison works one simple constituent at a time. We write
\[
  D_W(t)=\sum_s\dim W_s\,e^{-t\Re s}
\]
for the unshifted graded dimension of an ordinary module, using the real part to allow an arbitrary lowest weight.

\begin{proposition}\label[proposition]{prop:branchgrowth}
In \cref{thm:relbranch} suppose $H$ is simple and let $P$ be any simple constituent of any $N_i(M)$. There is a constant $K>0$ depending only on the inclusion such that for $0<t\le1$
\begin{equation}\label{eq:branchgrowth}
         K^{-1}D_U(t)D_P(t)\le D_M(t)
                     \le K D_U(t)D_P(t).
\end{equation}
The inequalities allow infinite sums. In particular the two sides have the same range of convergence on this interval.
\end{proposition}

\begin{proof}
Replace $U$ by $\operatorname{Com}_H(A)$ as in the first paragraph of the proof of \cref{thm:costrace}. This argument for the double commutant needs only simplicity of $H$. The coset stays the same. Every simple module of the new subalgebra restricts to a finite direct sum of simple modules of the original one, by conformality. Thus $P$ still occurs in some multiplicity space. Also the graded dimensions of the two subalgebras have bounded ratio in both directions on $0<t\le1$. Indeed for a regular VOA the simple graded dimensions are comparable by \eqref{eq:effgrowth} and the Laurent expansions after inversion. Hence we may assume $U=\operatorname{Com}_H(A)$.

\emph{Count all the multiplicities together.}
Use the notation of \cref{thm:relbranch} with this single $M$ and write
\[
   Q_s=Q_s^M,\qquad d_s=\sum_a\dim N_a(M)_s,\qquad
                 G(t)=\sum_s d_s e^{-t\Re s}.
\]
Thus $d_s$ counts the simple summands of $Q_s$ with multiplicity. The character decomposition and the comparison for $U$ give
\begin{equation}\label{eq:branchcompare}
       D_M(t)\asymp D_U(t)G(t),\qquad D_P(t)\le G(t).
\end{equation}
To bound $G$ by $D_P$, group the weights into intervals of length $L$, a positive integer. Throughout the proof compare weights by their real parts. Write
\[
 I_b=[bL,(b+1)L),\qquad
        g_b=\sum_{s\in I_b}d_s,\qquad p_b=\sum_{s\in I_b}\dim P_s .
\]
We will show that one integer $C\ge1$ depending only on the inclusion works for every $L$ and every $b\in\Z$ in
\begin{equation}\label{eq:nearby}
      g_b\le C\left(\sum_{a<b}g_a+\sum_{a=b}^{b+C-1}p_a\right).
\end{equation}
The point of the strict inequality $a<b$ is that multiplying by a small geometric weight will make the first sum absorbable.

\emph{Start with one vector of $P$.}
Fix a copy $P\subseteq N_j(M)$, put $J=U^j$ and choose $0\ne p_*\in P_{s_*}$, viewed as a map $J\to Q_{s_*}$. For $X=U^i$ let
\[
 R_i(s)=\{C_{s s_*}(w)(\id_X\boxtimes p_*)\mid w\in L_i\}
           \subseteq\operatorname{Hom}_{\mathcal D}(X\boxtimes J,Q_s),
\]
using \eqref{eq:branchletter} linearly in $w$. Two consequences of the single-block description of $E$ in \cref{thm:relbranch} will suffice.
\begin{enumerate}
\item The images of these maps for all $i$ span $Q_s$. Indeed at any cutoff retaining $s,s_*$ the $E$-module $Q^M$ is simple, so $p_*$ generates it. Hence $d_s\le C_0\sum_i\dim R_i(s)$, with $C_0$ bounding the number of simple summands in any product of two simples of $\mathcal D$.
\item We have $R_0(s)=P_s$ by the single-mode spanning property for $A$. In particular for $v\in L_{i^\vee}$, $x\in R_i(s)$ and coevaluation $\mathrm{coev}\colon\mathbf1\to X^\vee\boxtimes X$,
\begin{equation}\label{eq:branchreturn}
       B_{us}(x)=C_{us}(v)(\id_{X^\vee}\boxtimes x)
                  (\mathrm{coev}\boxtimes\id_J)\in P_u .
\end{equation}
Indeed the composite of the two blocks contracted with coevaluation is a block with unit label, by closure of $E$ under multiplication. Take a cutoff retaining all three weights.
\end{enumerate}
Thus we can test all input spaces $R_i(s)$ by looking for a return to $P$.

\emph{An insertion with a prescribed collision.}
For $i=0$ the interval estimate for $R_0$ is immediate. Take $i\ne0$ with $L_i\ne0$. By \cref{thm:relbranch}\textup{(2)} we may fix $0\ne v\in(L_{i^\vee})_l$. By \eqref{eq:branchinterp} on $H$, choose finitely many $w_r\in(L_i)_r$ so that on $U^{i^\vee}\otimes v$ the sum of the weight-zero outputs is exactly
\[
             U^i\boxtimes U^{i^\vee}
                  \xrightarrow{\ \mathrm{ev}\ }\mathbf1
                  \xrightarrow{\ \vac\ } Q_0^H .
\]
Here evaluation has the matching coevaluation $\mathbf1\to U^{i^\vee}\boxtimes U^i$. We can arrange at the same time that the output is zero at every negative weight. Indeed with $S_A=T_A+L_A(0)$ the derivative identity gives
\[
                C_{pl}(S_A w)=(p-l)C_{pl}(w).
\]
For $w$ of weight $r$ the derivative contributes $p-l-r$ and the grading contributes $r$. Apply to $\sum_r w_r$ a polynomial in $S_A+l$ taking value one at zero and zero at the finitely many negative output weights. Denote the resulting homogeneous components again by $w_r$. Only their sum is required to give these prescribed outputs.

\emph{Test an entire interval.}
Put $n=bL$. Work on one translate of $\Z$ in $I_b$, writing $s=s_0+k$, $0\le k<L$, with $n\le\Re s_0<n+1$. For each $s$ take an unknown polynomial $x_s(z)\in R_i(s)[z]$ of degree $<L$. Impose the following linear conditions on their coefficients,
\begin{align}
 \sum_s C_{us}(v)(\id\boxtimes x_s(z))&=0
                  &&(u<n),\notag\\
 \sum_s z^{s-s_0}C_{us}(w_r)(\id\boxtimes x_s(z))&=0
                  &&(u<n,\ \text{all }r),\label{eq:blocktests}\\
 \sum_s B_{us}(x_s(z))&=0
                  &&(n\le u<n+CL).\notag
\end{align}
The first two rows remove earlier intervals from the expansions at zero and infinity, respectively. The last tests the return to $P$ in $C$ consecutive intervals. Its left side already vanishes for $u<n$ by the first row. Using polynomials of degree $<L$ gives $L$ unknowns per basis vector. The shifts in the second row then cost less than a factor of two in the number of equations.

\emph{Why a nonzero input must be detected.}
Suppose there is a nonzero solution. Divide by the largest common power of $1-z$. Choose $t$ in the interval and a projection $\gamma\colon Q_t\to U^a$ to a simple summand with $\gamma x_t(1)\ne0$. Consider the products with $w_r,v$ at $1,z$, respectively,
\[
 F_r(z)=\sum_{u,s}z^{u-l-s_0}
      \gamma C_{tu}(w_r)(\id\boxtimes C_{us}(v))
                (\id\boxtimes\id\boxtimes x_s(z)).
\]
These are morphisms from $X\boxtimes X^\vee\boxtimes X\boxtimes J$ to $U^a$. The input is $\sum_s z^{s-s_0}x_s(z)$, which cancels the dependence on $s$ in the displayed power.

Precompose with $\kappa=\id_X\boxtimes\mathrm{coev}\boxtimes\id_J$. We claim
\[
     \lim_{z\to1}\sum_r(1-z)^{r+l} F_r(z)\kappa
                                      =\gamma x_t(1)\ne0 .
\]
In the iterate \eqref{eq:branchiterate} a term of weight $p$ has factor
\[
       z^{s-s_0}(1-z)^p z^{t-p-s}=z^{t-s_0}((1-z)/z)^p .
\]
This factor is independent of $r$. Thus at each intermediate weight $p<0$ we may first sum the weight-$p$ outputs of the $w_r$ acting on $v$. This sum is zero by construction. At $p=0$ the vacuum preserves the input weight, leaving only $s=t$. The remaining contraction is the duality triangle
\[
   (\mathrm{ev}\boxtimes\id_X)(\id_X\boxtimes\mathrm{coev})=\id_X ,
\]
which proves the claim.

Consequently some scalar component $f$ of some $F_r(z)\kappa$ is nonzero. Its order at zero is greater than $(C-1)L-l$ by the last test and \eqref{eq:branchreturn}. To bound this order from above, keep \emph{all} components of this $F_r$ before precomposition. They span a continuation-invariant space of dimension $m$ bounded solely by the fusion rules. Indeed decompose $X\boxtimes J$ into simples. On each copy the channel changes are the inverse transpose changes of $U$ by the argument for \eqref{eq:branchiterate}, with the same external labels for all $s$. The coefficients $z^{s-s_0}x_s(z)$ are single-valued.

Write $h$ for the least weight among the $L_k$. Lower bounds at zero, one and infinity for this space are respectively
\[
                       -L-l,\qquad h-r-l,\qquad -3L+l .
\]
At zero the first test removes the terms with $u<n$. At infinity exchange the two fields, so that $w_r$ acts first on the input and $v$ acts last. The second test then removes the terms with $u<n$. Both identities persist on restriction to each simple summand of $X\boxtimes J$. The respective factors are $z^{u-l-s_0}$ times a polynomial of degree $<L$ and $z^{t-u-l}$ times one of degree $<2L$. Since $\Re s_0,\Re t<n+L$, these give the stated bounds. At $z=1$ use the iterate. All local powers are rational with bounded denominators since the common shift of the weights of $M$ cancels.

Include $f$ in a basis at zero. The sum in \eqref{eq:sphereorders} is greater than
\[
                       (C-4m)L+m(h-r-l)
\]
and at most $\binom m2$. Since $L\ge1$, it suffices to choose $C>4m+\binom m2+m\max(0,r+l-h)$ for all the possible $m,r,l$. This is a finite requirement because $m$ is bounded by the fusion rules and $v,w_r$ were fixed for finitely many labels.

\emph{Count the tests and sum.}
The first two rows of \eqref{eq:blocktests} have degree $<2L$ and take values in morphism spaces of dimension at most a fixed multiple of $d_u$. The last has degree $<L$. Comparing the number of equations with the $L\sum_s\dim R_i(s)$ unknowns cancels $L$. Summing over $i$ and the bounded number of translates of $\Z$ gives \eqref{eq:nearby}, increasing $C$ if needed. These bounds are independent of $M,P$.

For $0<t\le1$ choose $L=\lceil t^{-1}\log(2C+2)\rceil$ and $x=e^{-tL}$. Thus $e^{-1}/(2C+2)\le x\le1/(2C+2)$. Multiply \eqref{eq:nearby} by $x^b$ and sum through $b=B$. A given $g_a$ on the right is counted only from $b=a+1$ on, so
\[
 \sum_{b\le B}x^b g_b
     \le \frac{Cx}{1-x}\sum_{b\le B}x^b g_b
         +C\left(\sum_{j=0}^{C-1}x^{-j}\right)\sum_{a\le B+C-1}x^a p_a .
\]
The sums are finite by lower truncation. The first coefficient is less than $1/2$ and the second is bounded in terms of $C$. Move the first sum to the left and let $B$ increase. Since $x^{b+1}\le e^{-t\Re s}\le x^b$ for $s\in I_b$, we obtain $G(t)\le K'D_P(t)$. Now \eqref{eq:branchcompare} proves the result.
\end{proof}

For a graded inclusion $U\subseteq H$ of regular VOAs of CFT type, use $A,L_i^j,Z$ as in \cref{thm:costrace}. Set
\begin{equation}\label{eq:kwmatrix}
 \begin{aligned}
   a&=h_{\min}(H)-h_{\min}(U),& P_{ji}&=\dim(L_i^j)_a,\\
   \delta&=c_{\rm eff}(H)-c_{\rm eff}(U),& Q&=S_H P S_U^* .
 \end{aligned}
\end{equation}
Thus $P$ counts vectors, including their multiplicities. By \eqref{eq:cosmod},
\begin{equation}\label{eq:kwlimit}
             \lim_{t\downarrow0} e^{-\pi^2\delta/(6t)}
                      Z(\vac,it/(2\pi))=Q .
\end{equation}
In particular $Q$ is real and nonnegative.

\begin{theorem}\label{thm:kw}
Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type, and use \eqref{eq:cosdec} and \eqref{eq:kwmatrix}. Then
\begin{equation}\label{eq:kw}
        L_i^j\ne0\quad\Longleftrightarrow\quad Q_{ji}>0 .
\end{equation}
In particular $Q_{00}>0$, and for each $L_i^j\ne0$ the ratio $Z(\vac,it)_{ji}/Z(\vac,it)_{00}$ tends to $Q_{ji}/Q_{00}>0$ as $t\downarrow0$. Every simple constituent $P'$ of every nonzero branching space satisfies
\[
       \log D_{P'}(t)=\frac{\pi^2\delta}{6t}+O(1)
                                 \qquad(t\downarrow0).
\]
No finiteness assumption on the coset is needed.
\end{theorem}

\begin{proof}
By \eqref{eq:effgrowth} the ratio $D_{H^j}(t)/D_U(t)$ is comparable to $e^{\pi^2\delta/(6t)}$ near zero. Apply \cref{prop:branchgrowth} to obtain the estimate for $P'$. If $L_i^j\ne0$, it has such a constituent and
\[
      Z(\vac,it/(2\pi))_{ji}\ge e^{tc(A)/24}D_{P'}(t).
\]
Thus the corresponding limit in \eqref{eq:kwlimit} is strictly positive. The converse and the assertion on ratios follow from the same limit.
\end{proof}

\begin{corollary}\label[corollary]{cor:affinekw}
Let $\mathfrak p\subseteq\mathfrak g$ be an inclusion of complex semisimple Lie algebras. Take positive integral levels on the simple factors of $\mathfrak g$ and the induced levels on $\mathfrak p$. Index the integrable highest weight modules for the ambient and the smaller affine algebras by $j$ and $i$, respectively. Write $Z_{ji}$ for their branching functions normalized with the coset central charge. Put $P_{lk}$ equal to the multiplicity at coset conformal weight zero in the branching space for $(l,k)$. Then
\[
        \sum_{l,k} (S_{\mathfrak g})_{jl}\,
              \overline{(S_{\mathfrak p})_{ik}}\,P_{lk}>0
              \qquad\text{whenever } Z_{ji}\ne0 .
\]
Here the two matrices are the modular inversion matrices at the indicated levels.
\end{corollary}

\begin{proof}
Use the simple affine VOAs $U,H$ for the subalgebra and ambient algebra. The currents give the graded inclusion, since the integrable vacuum representation restricts integrably at the induced levels. The VOAs are regular by \cite[Proposition 3.3 and Theorem 3.7]{DLMReg} and self-contragredient by the invariant forms. Their simple modules are the integrable highest weight modules \cite{FZ}. The Sugawara formula gives strictly positive lowest weight for every nontrivial highest weight. Thus $a=0$ in \eqref{eq:kwmatrix}. Apply \cref{thm:kw}.
\end{proof}

This is the positivity assertion of Kac and Wakimoto \cite[Conjecture 2.5]{KW}, in the semisimple affine setting, with the multiplicity convention of their (2.5.4), cf.\ \cite[Section 1, (1) and footnote 3]{XKW}. Xu proves it and a statistical dimension formula for cofinite inclusions in type $A$ \cite[Theorem 3.4 and Corollary 3.5]{XKW}. Dong, Ren and Xu prove a dimension formula in a pseudo-unitary categorical setting \cite[Proposition 5.3]{DRXCos}. The argument here applies before establishing finiteness of the coset. The stronger Kac--Wakimoto hypothesis would require $(S_{\mathfrak g})_{jl}\overline{(S_{\mathfrak p})_{ik}}\ge0$ whenever $Z_{ji}\ne0$ and $P_{lk}>0$. See \cite[Sections 1 and 7]{DRXCos} for the distinction and counterexamples.

\subsection{Two-point traces on the branching spaces}

We first separate the ordered two-point traces. Write $m_H(a),m_U(i)$ for the channel counts in \eqref{eq:m12} for the two VOAs.

\begin{lemma}\label[lemma]{lem:costorus}
In \cref{lem:multsphere} take inputs from $M^{a^\vee,i^\vee}$ and $M^{a,i}$. The ordered traces \eqref{eq:torusio} with the fields indexed by \eqref{eq:cosindices} have the continuation and half-period laws of \cref{lem:toruschannels} with at most $m_H(a)m_U(i)$ channels. The matrices are those of $H$ tensored with the inverse transposes of those of $U$. The vertical expansions are given by \eqref{eq:qst} for the multiplicity weights, and the horizontal expansion has the continued Fourier coefficients from the ordered domain.
\end{lemma}

\begin{proof}
Let $F_H,F_U$ be the columns of the ordered traces on the two VOAs with dual pairs of labels $a^\vee,a$ and $i^\vee,i$, respectively. The two inputs for $H$ are tensors. As in \eqref{eq:cosfour} the multiplicity traces form a matrix $G$, with rows indexed by $H$-channels. The geometric modification factors and we have formally
\begin{equation}\label{eq:torcos}
                     F_H(z,\tau)=G(z,\tau)F_U(z,\tau).
\end{equation}

To apply \cref{lem:solvecos} we check spanning by differentiation in both variables on the cover of $z\notin\Z+\Z\tau$. The $z$-derivative is obtained by inserting $T_U$ on the moving state \cite[Proposition 3.7]{HTor}. For the $\tau$-derivative use \cite[Theorem 2.4, (2.22)]{HTor} with $u=\omega_U$ and $l=1$ there. The last term inserts $o(\mathcal U(1)\omega_U)$ on the trace space, a nonzero multiple of $L_U(0)-c(U)/24$. All other terms are traces with changed input states and holomorphic scalar coefficients independent of the channel, finite by truncation. Thus spanning follows from independence as maps of the inputs \cite[Proposition 2.2]{HVer}. Passing to the difference variable loses no information by \eqref{eq:qst}.

Take fixed roots of $y=e^{2\pi iz}$ and $q/y$ clearing the exponents. By \eqref{eq:qst} the monomial for the intermediate weights $s,t$ is
\[
                   (q/y)^{s-c/24}\,y^{t-c/24},
\]
with the central charge of the corresponding algebra. Thus both powers are bounded below independently. The columns for $H,U$ converge on the product of punctured unit discs by \cref{lem:toruschannels}. By \cref{lem:solvecos} so do the entries of $G$, and they continue holomorphically on the cover. This gives the vertical expansions. For the horizontal expansion continue from $y=-1/2$ to $-1$, using Cauchy's formula for the Fourier coefficients as in \cref{prop:modulespan}.

The continuation and period matrices in \cref{lem:toruschannels} and the modular matrices in \eqref{eq:fusetorus} are invertible and independent of the inputs. Use the sum of the input weights for each slash operation. These weights add in \eqref{eq:torcos}, so for matrices $C_H,C_U$ on the two lists, full rank gives $G\mapsto C_H G C_U^{-1}$.
\end{proof}

\subsection{Separating the simple constituents of a branching space}
\label{sec:localcos}

There are two obstacles to using the two-point estimates for $A$. The spaces $M^{a,i}$ need not be simple, and even the same simple module can occur in several of them. We resolve both problems using just the copies of $A$ among the multiplicities. In particular the object used to separate them depends on the kernel of translation, which can be smaller than the space of weight zero.

Assume in this subsection that $H$ is strongly rational and $U\subseteq H$ is a regular graded vertex subalgebra of CFT type. Thus $U$ is also strongly rational. Use the ribbon category
\[
             \mathcal D=\operatorname{Rep}(H)^{\rm op}
                               \boxtimes\operatorname{Rep}(U).
\]
On an opposite category the associator and braiding are represented by the inverse arrows, and the twist by the inverse twist. Equivalently, dualization gives an equivalence from the category with reversed braiding and inverse twist to this opposite category. Denote the simple labels by $x=(a,i)$ and put $M^x=M^{a,i}$. Form the objects
\begin{equation}\label{eq:kernelcos}
       Q_s=\bigoplus_x x\otimes M^x_s,\qquad
       K=\ker(T_A\colon Q_0\longrightarrow Q_1).
\end{equation}
Here and below the ordinary vector spaces written after $\otimes$ are multiplicity spaces. All sums and kernels in the category are taken in individual weights or on finite truncations. In particular no completion of the category is required. The multiplicity of $x$ in $K$ equals $\dim\operatorname{Hom}_A(A,M^x)$ by evaluation at the vacuum, as in \cref{lem:polarbound}.

\begin{theorem}\label{thm:localcos}
The constant fields in \eqref{eq:cosio} make $K$ a connected \'etale algebra of trivial twist in $\mathcal D$. Let $\mathcal L=\mathcal D_K^0$ be the ribbon category of local modules. Each $Q_s$ is a local module. For simple $X$ of $\mathcal L$ put
\[
      P_X=\bigoplus_s\operatorname{Hom}_{\mathcal L}(X,Q_s).
\]
The following assertions hold on the labels with $P_X\ne0$.
\begin{enumerate}
\item These labels form a fusion subcategory of $\mathcal L$. The $P_X$ are simple pairwise inequivalent ordinary $A$-modules, $P_K=A$, and
\begin{equation}\label{eq:costyped}
    M^x=\bigoplus_X \operatorname{Hom}_{\mathcal D}(x,X)\otimes P_X
\end{equation}
as $A$-modules, with the forgetful functor understood.
\item For each triple there is an injective map
\begin{equation}\label{eq:localio}
   \operatorname{Hom}_{\mathcal L}(X\boxtimes_K Y,Z)^*
            \longrightarrow \mathcal I_{P_X P_Y}^{P_Z}(A).
\end{equation}
The images contain the actions of $A$ and are closed under skew symmetry and contragredience, with $P_{X^\vee}\simeq P_X'$. Products and iterates have the sphere expansions and changes of channel for the opposite ribbon category. In particular the fractional weight of $P_X$ gives the inverse twist of $X$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The fields as morphisms.}
For weights $r,s,t$ group \eqref{eq:cosio} into a map
\[
      \Phi_t\colon Q_r\boxtimes Q_s\longrightarrow Q_t.
\]
For each triple of labels use the tensor of the coefficient of weight $t$ with the morphism dual to the indices \eqref{eq:cosindices}. Explicitly the first factor of this morphism is the inclusion dual to the $H$-projection, as in \eqref{eq:internalletter}, and the second is the $U$-projection. Write $\Phi(z)$ for the collection of these coefficients with powers $z^{t-r-s}$. Its unit is the vacuum of $A$ in the copy of $\mathbf1$ in $Q_0$. The action on a vacuum input on the right is creation by $e^{zT_A}$.

Associativity for these maps is the equality between the continued product and iterate, formed using the associator of $\mathcal D$. This follows by \cref{lem:multsphere}, since the changes on \eqref{eq:cosindices} are precisely dual to the changes for the morphisms just used. Likewise skew symmetry is
\[
               \Phi(z)=e^{zT_A}\Phi(e^{\pi i}z)c_{\mathcal D}
\]
with the positive half-turn convention for the braiding $c_{\mathcal D}$. These identities are tested on each triple of input labels and each output weight. In particular the braiding in the $H$-factor is represented by an inverse arrow. The assertions on iterates and skew symmetry use all multiplicity slots, including those of coincident weights.

On $Q=\bigoplus_{s\le a}Q_s$ for $a\ge1$ let $E$ be the subobject of the internal endomorphism algebra spanned by the blocks of $\Phi$, as for \eqref{eq:branchletter}. It is a unital algebra by \eqref{eq:branchiterate} with the two factors just described. The argument with a functional annihilating the iterate applies verbatim. Moreover $Q$ is simple over $E$. A nonzero submodule contains a copy of some $(a',i)$ in a weight space. The blocks with first $H$-label zero reach the entire retained part of $H^{a'}$ by the single-mode argument of \cref{thm:relbranch}. We detail the passage to other labels since a product to the vacuum might first appear outside the truncation.

Starting with the given copy, allow a single block to any weight. This collection of images is stable under further blocks by the same argument with \eqref{eq:branchiterate}, taking the three weights inside any sufficiently large truncation. It therefore contains all of $H^{a'}$ in multiplicity notation. An $H$-intertwining operator from $H^{(a')^\vee},H^{a'}$ to $H$ is nonzero, so at least one of the corresponding multiplicity fields is nonzero on these spaces. We reach the whole vacuum sector by the single-mode argument. Creation now reaches every label in every weight. Restriction back to the original cutoff proves simplicity, since only single blocks are needed at the two ends.

\emph{Constant fields and relative tensor products.}
On $K$ in the first input the derivative of $\Phi(z)$ vanishes, so the only power is zero. Write $\mu$ for these constant maps. Products of two elements of $K$ are again in $K$ by the translation identity. The unit, associativity and skew identities give a commutative algebra on $K$ acting on all $Q_s$. It is connected since the copy of $A$ has a one-dimensional weight-zero space. For each simple summand $x=(a,i)$ of $Q_s$ we have $s\equiv h(H^a)-h(U^i)\bmod\Z$. The opposite category in the first factor therefore gives $\theta_x=e^{-2\pi i s}$. In particular $K$ has trivial twist, and the balancing identity makes every $Q_s$ local since its twist is scalar.

Each $\Phi_t$ factors through a morphism
\begin{equation}\label{eq:locprod}
                Q_r\boxtimes_K Q_s\longrightarrow Q_t .
\end{equation}
Indeed associativity with the first input in $K$ gives left linearity. With the middle input in $K$, the inner iterate at difference $z_1-z_2$ is the right action followed by $e^{(z_1-z_2)T_A}$, by skew symmetry. Translation of the outer field from $z_2$ to $z_1$ gives exactly the balancing relation for the right action on $Q_r$ and the left action on $Q_s$. In these calculations the constant input can be moved to either side by braiding. Thus the image of an ideal of $K$ acting on $Q$ is stable under $E$. If $I$ is a nonzero ideal, then $IQ$ contains $I$ by creation, so $IQ=Q$ by simplicity over $E$. Hence $I^nQ=Q$ for every $n\ge1$, excluding a nonzero nilpotent ideal. As in the proof of \cref{thm:unitary}, \cite[Theorem 7.1]{CSZ} and \cite[Proposition 2.7]{DMNO} imply separability.

For clarity, the hypotheses for the dimension formulas of Kirillov and Ostrik are satisfied also for nonpositive categorical dimensions. For the unit projection $\epsilon\colon K\to\mathbf1$ the pairing $\epsilon\mu$ is nondegenerate by \cite[Remark 3.4]{DMNO}. Its inverse tensor $b$ is central for the two actions by associativity. The space of such tensors is one-dimensional, since contraction with the pairing identifies it with the endomorphisms of the regular module and $K$ is connected. A bimodule section of multiplication applied to the unit is such a tensor and has nonzero product. Thus $\epsilon\mu b\ne0$. This is the ribbon dimension $\dim_{\mathcal D}K$. Indeed the ribbon trace inserts the braiding and a twist on one leg between $b$ and $\epsilon\mu$. The twist is trivial and $\epsilon\mu$ is symmetric under braiding, so both can be omitted. This verifies the nonvanishing in \cite[Definition 1.11]{KiO}. Consequently $\mathcal L$ is modular and
\begin{equation}\label{eq:localdim}
 d_X:=\dim_{\mathcal L}X=\frac{\dim_{\mathcal D}X}{\dim_{\mathcal D}K},
 \qquad \sum_X d_X^2=
                    \frac{\dim\mathcal D}{(\dim_{\mathcal D}K)^2}
\end{equation}
by \cite[Theorems 1.17, 1.18 and 4.5]{KiO}. Here $\dim\mathcal D$ denotes the sum of the squared ribbon dimensions. All simple ribbon dimensions are real and nonzero.

\emph{Interpolation in the local category.}
The maps \eqref{eq:locprod} obey the same associativity and exchange identities now in $\mathcal L$. Indeed the iterated quotient onto the relative product is epic, and precomposition gives the original identities with the induced associator and braiding. Coefficients after decomposition in $\mathcal L$ are linear combinations of the old ones, using fixed maps on the finite label multiplicities. The $A$-action commutes with $K$ by the constant-field identities. This gives the decomposition \eqref{eq:costyped} into ordinary modules and the map \eqref{eq:localio}, with the indicated changes of channel. The unit multiplicity is $A$, since maps out of $K$ are maps out of $\mathbf1$ on forgetting. The twist assertion follows from the scalar twist on $Q_s$.

Apply the single-block argument in $\mathcal L$ to \eqref{eq:locprod}. The resulting algebra again acts simply on $Q$, since any stable subobject is stable on forgetting by the quotient formula. Its action is faithful by construction, so its module category is semisimple as in \cref{thm:relbranch}. The common kernel of the complementary projection to weight zero and the block of $\omega_A$ from zero to one is now exactly $K$, the tensor unit of $\mathcal L$. The proof of \eqref{eq:branchinterp} gives the surjections
\begin{equation}\label{eq:locinterp}
       P_X\longrightarrow
               \operatorname{Hom}_{\mathcal L}(X\boxtimes_K Q_s,Q_t)
\end{equation}
for every $X,s,t$. As there, these give simplicity, inequivalence, fusion closure and injectivity in \eqref{eq:localio}.

For the pairing assertion, the field to the unit for $X^\vee,X$ is nonzero by \eqref{eq:locinterp}. It identifies $P_{X^\vee}$ with the contragredient of $P_X$ by simplicity, the invariant form on $A$ and the contragredient and skew isomorphisms for intertwining operators. To see closure of the subspaces under adjoints, compose a field to $P_Z$ with this pairing for $Z^\vee,Z$ and take the vacuum coefficient. Associate instead with the first two inputs together. This expresses the corresponding three-point coefficient using the fields for $Z^\vee,X$ to $Y^\vee$ and the pairing for $Y^\vee,Y$. More explicitly, on the label indices this is the isomorphism obtained by writing
\[
      \operatorname{Hom}_{\mathcal L}(Z^\vee\boxtimes_K X
                                  \boxtimes_K Y,K)
\]
first with the last two inputs fused and then with the first two fused. On the states the two pairings give the usual adjoint change of coordinates by \cite[(4.54)]{LiReg}, with the nonzero normalization factors of the two unit fields. Nondegeneracy of the pairings gives the assertion for operators. This also verifies that the inverse transposes of the local channel changes have the unit conventions of \cref{sec:fusion}.
\end{proof}

\subsection{All local labels occur}\label{sec:localtor}

Continue with $H$ strongly rational and $U$ regular as in \cref{thm:localcos}. Write $\mathcal C=\mathcal L^{\rm op}$ with the ribbon convention of \cref{sec:localcos}, and denote its tensor product simply by $\boxtimes$. Until occurrence is proved let $\mathcal B$ be the full fusion subcategory on the labels with $P_X\ne0$. We use only the operator spaces \eqref{eq:localio} on these modules. Thus a morphism $X\boxtimes Y\to Z$ in $\mathcal B$ specifies a field, and the operator to the tensor product means the column of fields for the projections onto simple summands. We do not assume that the modules of $A$ have a tensor category structure.

\begin{lemma}\label[lemma]{lem:localtor}
The ordered two-point traces \eqref{eq:torusio} for these fields have the continuations, changes of order and modular invariance of the span in \cref{lem:toruschannels}, with the channel counts of $\mathcal B$. Near a collision they have the iterate expansions with the same geometric modification as in \cite[Theorem 4.3]{HTor}. In particular all the ordinary one-point functions of the $P_X$ converge on $\HH$.
\end{lemma}

\begin{proof}
\emph{Extract the traces.}
The calculation of \cref{lem:costorus} works for two arbitrary external labels, using the corresponding spaces of ordered channels for $H,U$. Indeed the rank argument there uses \cite[Proposition 2.2]{HVer} for arbitrary input labels. Under a modular substitution use the sum of the two external weights as slash weight. The matrices are independent of the input vectors, including the choice of their weights.

Fix external states of $P_X,P_{X'}$. First take their components in $M^x,M^{x'}$ using arbitrary maps $x\to X,x'\to X'$ in $\mathcal D$. Each trace in the calculation just recalled is a linear combination of the desired traces. In fact use \eqref{eq:costyped} at the two intermediate positions and expand the fixed morphisms \eqref{eq:locprod} in bases of local morphisms. Taking the ordinary traces over the finite multiplicity indices gives constants independent of the weights. The geometric modification acts on the $P$-factors since the Virasoro modes are modes of $A$.

Conversely, we can take each local trace on the larger spaces of morphisms in $\mathcal D$. We lift each channel once, independently of the weights. For a coefficient from $P_Y$ to $P_Z$ with insertion from $P_X$, lift the specified map $Z\to X\boxtimes_K Y$ to
\[
                j\colon Z\longrightarrow X\boxtimes_{\mathcal D}Y
\]
as a map of left $K$-modules, with $K$ acting on $X$ in the target. This is possible since the quotient onto $X\boxtimes_K Y$ is left linear and the category of left modules is semisimple by separability \cite[Proposition 2.7]{DMNO}.

For an external state $v\colon X\to Q_r$ in $\mathcal L$, use
\begin{equation}\label{eq:traceblock}
    \operatorname{Hom}_{\mathcal D}(Y,Q_s)
        \longrightarrow\operatorname{Hom}_{\mathcal D}(Z,Q_t),
              \qquad f\longmapsto\Phi_t(v\boxtimes f)j .
\end{equation}
The result is $K$-linear even for arbitrary $f$, since the left action passes through $j$, $v$ and $\Phi_t$, all on the first factor. On $K$-linear $f$ we recover the desired coefficient by \eqref{eq:locprod}. Thus at each trace weight the product of blocks takes the full Hom space into its subspace of $K$-linear maps. The endomorphism induced on the quotient is zero. Thus the trace on the full space equals the trace on the $K$-linear maps.

Expanding the fixed objects in simples of $\mathcal D$ now gives a finite linear combination of the original multiplicity traces with the chosen external components. This proves equality of the spans, hence the analytic continuation and modular assertion.

\emph{Collision and exchange.}
First fix one coefficient of $q$. In the ordered domain it is a trace over a single weight space of a product of sphere fields, summed over the intermediate weights. Its continuation to the collision is the iterate by \cref{thm:localcos}, in the additive difference variable with $\mathcal U$ acting on the result. The change of coordinates uses \cite[(1.4)--(1.5)]{HTor}, which follows from the Virasoro commutator on the individual fields. The finitely many lowest weights bound the collision powers below, independently of the trace weight.

To pass to the full trace, use a root of the difference coordinate to clear fractional powers. Extract Laurent coefficients on a small circle around the collision. For small $|q|$ continue the Fourier expansion along the circle from the ordered strip. On each successive arc use a simply connected neighborhood avoiding the collision, uniformly for small $|q|$. On a fixed root cover of the punctured $q$-disc, monodromy in $q$ is trivial at the start by \eqref{eq:qst} and stays trivial by continuation. Thus the Fourier coefficients continue by Cauchy's formula and the Laurent expansion in the root of $q$ converges normally on compact subsets. After a full turn in the root of the difference coordinate every coefficient returns to its initial value by the sphere iterate. The trace therefore does too, and we can integrate the series term by term. For small $|q|$ this identifies each collision coefficient with the corresponding iterate trace. In particular the coefficients below the common lower bound are zero.

Continue in $\tau$, keeping the circle smaller than the distance to the other lattice points. The radius may be chosen locally and Cauchy's formula is independent of this choice. Trivial monodromy around the collision on the chosen root cover persists by continuation. The collision coefficients are therefore holomorphic on $\HH$, and those below the bound vanish identically. Each coefficient has the same multiplier under $\tau\mapsto\tau+1$ as the original ordered trace, by the expansion near infinity. On removing that multiplier, its Laurent series in $q$ converges for $0<|q|<1$. Thus the trace series obtained for each coefficient near infinity converges throughout $\HH$, and the Laurent expansion at the collision is the convergent iterate. Skew symmetry gives exchange by comparison with the other order. For cyclic permutation use the finite-level calculation \eqref{eq:qst}.

Taking one of the two inputs to be the vacuum gives the assertion on one-point functions.
\end{proof}

For a state $v\in A$ of ordinary weight $k$ write
\[
        Z_X(v,\tau)=\tr_{P_X} o(\mathcal U(1)v)q^{L_A(0)-c(A)/24}.
\]
The bracket weight of $\mathcal U(1)v$ is $k$. Put
\begin{equation}\label{eq:localS}
       s=(S_H)_{00}\overline{(S_U)_{00}}\dim_{\mathcal D}K,\qquad
       B_{XY}=\tr_{\mathcal C}\!\big(c_{Y,X}c_{X,Y}\big),
\end{equation}
where $c$ denotes braiding and the trace in the second formula is the ribbon trace. We use $-1/\tau$ as the factor on input states for the \emph{inverse} of the usual inversion matrix. This accounts for the absence of a dual in the first index of $B$.

\begin{theorem}\label{thm:alllocal}
Every simple local label in \cref{thm:localcos} occurs. The complete one-point functions of these simple constituents satisfy
\begin{equation}\label{eq:resS}
 Z_X\big((-1/\tau)^{L_A(0)}v,-1/\tau\big)
                    =s\sum_Y B_{XY} Z_Y(v,\tau).
\end{equation}
For the usual inversion the matrix is $(s B_{X^\vee Y})_{X,Y}$, and translation acts by $\theta_X e^{-2\pi i c(A)/24}$ with the twist of $\mathcal C$. Thus the matrices form a modular representation of $\mathcal C$.
\end{theorem}

\begin{proof}
\emph{The vacuum row.}
Apply \eqref{eq:cosmod} to the pair $(0,0)$ and use \eqref{eq:costyped}. The coefficient of $Z_Y$ is
\[
      (S_H)_{00}\overline{(S_U)_{00}}\dim_{\mathcal D}Y=s d_Y
\]
by \eqref{eq:localdim} and \cite[Theorem 3.10]{DLN}. This holds for either inversion since the vacuum row is real and unchanged by duality. Initially $Y$ ranges only over $\mathcal B$.

\emph{Moving an insertion through a period.}
We give the two-point argument for this system. It is the calculation of \cite[Lemma 5.1 and Theorem 5.2, (5.6)--(5.9)]{McR}, following \cite[Section 4]{HVer}. In that theorem the ambient category of modules is already available. Here the analytic input is \cref{lem:localtor} and the coevaluation will be inserted by \eqref{eq:locinterp}. We describe the two expansions to specify where these facts suffice.

Fix $X$ in $\mathcal B$, with evaluation $e\colon X^\vee\boxtimes X\to K$ and coevaluation $i\colon K\to X\boxtimes X^\vee$ in $\mathcal C$. Write $\mathcal Y_{X,Y}$ for the column to $X\boxtimes Y$. For a morphism
$g\colon (X\boxtimes X^\vee)\boxtimes Y\to Y$ let $T_Y(g,b;\tau)$ be the geometrically modified trace on $P_Y$ of the corresponding field with input $b$ in the column of states for $X\boxtimes X^\vee$. Thus for input $i(v)$ and $g(i\boxtimes\id_Y)=\lambda\id_Y$ the trace is $\lambda Z_Y(v,\tau)$. We suppress associators and unit maps in the following two morphisms,
\[
 \begin{aligned}
          g_X&=\id_X\boxtimes e ,\\
          g'_Y&=(e\boxtimes\id_Y)
                 (\id_{X^\vee}\boxtimes c_{Y,X}c_{X,Y})
                 (c_{X,X^\vee}\boxtimes\id_Y)
                 (\theta_X\boxtimes\id_{X^\vee}\boxtimes\id_Y).
 \end{aligned}
\]
For $w\in P_X,w'\in P_{X^\vee}$ compare the two expansions with
$b(z)=\mathcal Y_{X,X^\vee}(w,e^{\log z-2\pi i})w'$. They give the coefficientwise identity
\begin{equation}\label{eq:loopcompare}
 T_X\big(g_X,(-1/\tau)^{L_A(0)}b(z);-1/\tau\big)
             =\sum_{Y\in\mathcal B} s d_Y T_Y(g'_Y,b(z);\tau).
\end{equation}

Here are details of the comparison. On the torus of modulus $-1/\tau$ use the ordered trace on the vacuum module of the $X^\vee$-field at additive coordinate $(z+1)/\tau$ and the $X$-field at zero, contracted by $e$, with inputs scaled by $(-1/\tau)^{L_A(0)}$. Use the branch of \cite[(5.6)]{McR}. Take $z=-a+b\tau$ with $0<a,b<1$ sufficiently close to zero. Then $z+1$ lies in the fundamental open parallelogram and both collision coordinates $-z/\tau,-z$ are small.
\begin{enumerate}
\item Translating by the period $-1/\tau$ and cycling the two fields changes the trace space to $P_X$ by \eqref{eq:qst}. The product then contracts the last two inputs with $e$. Reassociation gives $g_X$ in the first iterate. Moving the scaling through the inner field gives the left side of \eqref{eq:loopcompare}, since
\[
      \log(-z/\tau)-\log(-1/\tau)=\log z-2\pi i
\]
on this branch, with $\arg\tau<\arg z<\pi$.
\item For the second expansion start with $z+1$ close to zero inside the open parallelogram and fuse through the vacuum before changing the modulus. The vacuum row above applies term by term to the iterate, since rescaling the difference and the two external inputs gives the weight of its coefficient. Continue inside the parallelogram to the region where $z$ is small. The outside input is now $w'$ at $-z-1$, with $w$ at zero. Compared with $-z$, a term going from weight $u$ on $P_Y$ to weight $t$ on the label $D$ of $X\boxtimes Y$ acquires $e^{-2\pi i(u-t)}=\theta_D/\theta_Y$ by \eqref{eq:qst}. By balancing this is $\theta_X$ times the double braiding on $X\boxtimes Y$. Returning to the iterate at $-z$ and exchanging the two inputs gives $c_{X,X^\vee}$ and, since $\log(-z)=\log z-\pi i$, the same branch $e^{\log z-2\pi i}$ as in the first computation. These are exactly the three factors before evaluation in $g'_Y$ \cite[(5.7)--(5.8)]{McR}. The translation exponential from skew symmetry drops out since insertion of $\mathcal U(1)L_A(-1)$ gives $2\pi i$ times a commutator with $L_A(0)$ under the trace.
\end{enumerate}
The two expansions converge on a common open set by \cref{lem:localtor}. Comparison of coefficients is therefore valid, with arbitrary homogeneous $w,w'$.

In each fixed weight the coefficients of $b(z)$ as the two inputs vary span the full column of that weight. This follows from \eqref{eq:locinterp} by fixing any nonzero second input and prescribing every target component. Thus we may substitute $i(v)$ in \eqref{eq:loopcompare}. This use of the full column avoids any assumption on other states at weight zero. Now $g_X(i\boxtimes\id_X)=\id_X$ by a duality triangle. The other composition is the partial ribbon trace of the double braiding on $X\boxtimes Y$, hence is the scalar $B_{XY}/d_Y$ on $Y$ \cite[(5.4)]{McR}. We obtain \eqref{eq:resS} on the labels of $\mathcal B$.

\emph{No missing labels.}
By \cref{lem:traceweight} and invertibility of $\mathcal U(1)$, the complete one-point functions are linearly independent. This comparison also works for the union of two lists of simple ordinary modules once repetitions are removed.

Apply \eqref{eq:resS} twice to the vacuum row. The action of the central element $-I$ fixes the vacuum trace by self-contragredience. The coefficient of that trace gives
\[
     1=s^2\sum_{X\in\mathcal B}d_X^2 .
\]
On the other hand $s^2\sum_{X\in\mathcal C}d_X^2=1$ by \eqref{eq:localdim} and the squares of the two normalized vacuum rows. Every term $d_X^2$ is strictly positive. Hence $\mathcal B=\mathcal C$. The inverse matrix is as stated by the Hopf link formula for the square of the modular matrix \cite[(1.3)]{DLN}. Translation follows from the weights, and independence gives the group relations.
\end{proof}

\subsection{Reconstruction before regularity of the coset}

For a graded inclusion $U\subseteq H$ as in \cref{thm:localcos} write $r_A$ for the number of distinct isomorphism classes of simple $A$-modules occurring in the $L_i^a$ over \emph{all} $i,a$. Denote the category $\mathcal L^{\rm op}$ of \cref{thm:alllocal} by $\mathcal C_A$. These definitions initially use the inclusion.

\begin{theorem}\label{thm:cosrecover}
Let $H$ be strongly rational, $U\subseteq H$ a regular graded vertex subalgebra of CFT type and $A=\operatorname{Com}_H(U)$.
\begin{enumerate}
\item The simple constituents $P_X$ and the spaces of fields \eqref{eq:localio} are intrinsic to $A$, up to relabeling and module isomorphism. So is $\mathcal C_A$ up to ribbon equivalence. In particular
\begin{equation}\label{eq:brank}
        r_A=\operatorname{rank}\mathcal C_A,\qquad
        r_A\le \operatorname{FPdim}\mathcal C_A
              =\frac{F(H)F(U)}{(\operatorname{FPdim}_{\mathcal D}K)^2}.
\end{equation}
All the $P_X$ have characters with finite strictly positive limiting ratios to the vacuum character on the positive imaginary axis at zero.
\item Fix a real number $C$ and an integer $r\ge1$. Among these cosets with $c(A)\le C$ and $r_A\le r$, the graded space, vacuum and degree $-1$ modes \eqref{eq:onedegree} through weight $n_0$ determine the VOA up to isomorphism. Every isomorphism of these data restricts through weight $K_0$ to a map extending uniquely to a VOA isomorphism.

Take $n_0,K_0$ to be the cutoffs $n_0,K$ of \eqref{eq:barecut} with charge bound $C$ and an integer $R\ge2$ bounding $\operatorname{FPdim}\mathcal C_A$ for both cosets. One may use any such $R$ with $R\ge D(r)$. The letters $A,H,K$ in that formula denote numbers, independently of the algebras here. One may take $u=0$ if all nonvacuum $P_X$ in both systems have positive lowest weight.
\item If $A$ is $C_2$-cofinite, it is strongly rational, the modules and intertwining spaces in \textup{(1)} are exhaustive and $\operatorname{Rep}(A)\simeq\mathcal C_A$ as ribbon categories.
\end{enumerate}
Neither \textup{(1)} nor \textup{(2)} requires $C_2$-cofiniteness of $A$ or a sign condition on the lowest weights.
\end{theorem}

In particular, taking $U=\C\vac$ allows comparisons with arbitrary strongly rational VOAs. There is no requirement that an isomorphism extend to the ambient algebras.

\begin{proof}
The rank and dimension statements follow from \cref{thm:alllocal} and \cite[Corollary 3.32]{DMNO}. Apply \eqref{eq:resS} to the characters. Their minimum exponent is $-\delta/24$ by \eqref{eq:cosmin} and \eqref{eq:costyped}, where $\delta=c_{\rm eff}(H)-c_{\rm eff}(U)=c(A)-24a$ and $a$ is the least of the lowest weights of the $P_X$. No row can lose this leading term by cancellation, by the lower bound on the size of each constituent from \cref{thm:kw}. This proves the assertion on ratios.

\emph{The intrinsic list and fields.}
Identify the cosets in two realizations of the same $A$. Its complete vacuum trace has the same inverse modular transform in both realizations. Every coefficient in its expansion \eqref{eq:resS} is nonzero. By the independence on the union proved in \cref{thm:alllocal}, the two lists of modules therefore coincide up to isomorphism. Identify them and use the same pairings.

For each triple take a basis of the \emph{sum} of the two proposed spaces of fields inside the space of intertwining operators for $A$. Both lists are finite, even if we have no dimension bound on the full intertwining space. The vacuum iterate \eqref{eq:crossvac} is fixed by the module actions and pairings. Its expansion at zero has a unique coefficient tensor in these bases by \cref{lem:pointspan}\textup{(1)}. For each intermediate label $k$ this tensor has the form
\[
                   \sum_\alpha J_\alpha^k\otimes I_\alpha^k
\]
in paired bases of either system, by the duality argument of \cref{lem:pairedvac}. Contracting the first factor with all linear functionals gives exactly the proposed space of $I$'s. Hence these spaces coincide for every triple. Independence of products and iterates now identifies the changes of channel. Skew symmetry gives the same exchange maps and the weights give the same twists. This proves the remaining assertions of \textup{(1)}.

\emph{Recognition in bounded weights.}
For \textup{(2)} we have only a finite table. Apply \cref{thm:barerecover} with the $P_X$ as the simple objects and the images of \eqref{eq:localio} as the operator spaces. The following checks replace the use of strong rationality.

\begin{enumerate}
\item The sphere expansions and pairings are given by \cref{thm:localcos}. They work for any fixed number of insertions used in \cref{sec:loopdensity}. Indeed separate the products of the $H$-operators using the ordered $U$-products as in \eqref{eq:cosfour}. At an ordinary point these have full span by differentiation in every moving variable and independence of products, proved successively from the innermost coefficients. At a nested collision the formal solution is convergent by \cref{lem:solvecos} applied in roots of the successive ratios of coordinates. As in \cref{lem:costorus}, the exponent of each ratio is an intermediate weight up to a fixed shift, hence bounded below. Passing to the relative products as in \eqref{eq:locprod} gives the asserted local expansions. Equivalently, the fixed composable contractions in the local category may be lifted one at a time as in \eqref{eq:traceblock}. The constants are independent of the intermediate weights. This supplies the continuation argument with the additional pair in \eqref{eq:extraprobe}.
\item The estimates \eqref{eq:minweight} and \eqref{eq:fpchannels} apply unchanged. The first uses only the four-point changes, the unit pairing and the Wronskian. The second is numerical. In particular $h_{\min}\ge-(R-1)/2$. The full traces have the modular law of \cref{thm:alllocal}, with no zero in the vacuum row. Thus \eqref{eq:levelval} gives the same upper bound $c(A)/24+J(R,\delta/24)$ on the lowest weights as for the original proof. Here $\delta\ge0$ by \cref{cor:subalgebras}, and $\delta/24=c(A)/24-a\le C/24+(R-1)/2$.
\item By \cref{lem:localtor}, the two-point argument of \cref{prop:modulespan} gives the spanning conclusion with
\[
                  C(l)=c(A)/8-h_{\min}+(R-1)/4.
\]
Indeed the number of ordered channels is at most $R$ by \eqref{eq:fpchannels}. The horizontal channel on the vacuum is nonzero by the same leading pairing, and \cref{lem:fixedtranspose} uses just the sphere expansions and pairings already checked. The Wronskian of the three half-period spaces suffices without any gain from spacing or unitarity. For the inverse tensors use the vacuum iterate column. Its changes along the torus are fixed by the sphere data and its modular matrices by \cref{thm:alllocal}. This is the bound needed for \eqref{eq:generalthresh}.
\end{enumerate}
The proof of \cref{thm:vacmatrix} uses the block maps \eqref{eq:internalletter} in the opposite category and the kernel of translation. On the present simple modules only $A$ has a vector killed by translation, by the vacuum homomorphism property. The argument gives \eqref{eq:unittensor} with the same bounds. Then \cref{prop:loopdensity} applies by the first check and the nondegenerate Hopf link matrix of \cref{thm:alllocal}. We have thus supplied both estimates preceding Step 1 of \cref{thm:barerecover}. Its four steps recover the actions, the spaces of fields, their fusing and exchange matrices, and finally all coefficients by \cref{lem:recoverall}. The same uniqueness argument applies. This proves \textup{(2)}.

Finally, if $A$ is $C_2$-cofinite, \cref{thm:costrace} gives strong rationality and exhaustion of the simple modules. The modular matrices are exactly those of \cref{thm:alllocal} by independence of full traces. Verlinde's formula gives equality of the fusion multiplicities, so \eqref{eq:localio} is onto. The associativity, braiding and twist identifications of \cref{thm:localcos} now give \textup{(3)}.
\end{proof}

One case will be useful in the applications. If
\begin{equation}\label{eq:cospos}
       (L_i^a)_{\le0}=0\qquad\text{for }(a,i)\ne(0,0),
\end{equation}
then $K=\mathbf1$ in \eqref{eq:kernelcos}. Thus all the $M^{a,i}$ are nonzero, simple and pairwise inequivalent. The fields are exactly those indexed by \eqref{eq:cosindices} and
\[
                  \mathcal C_A\simeq
                   \operatorname{Rep}(H)\boxtimes\operatorname{Rep}(U)^{\rm rev}.
\]
In fact these conclusions require only $K=\mathbf1$. The stronger condition \eqref{eq:cospos} supplies positivity. If $H$ is holomorphic it amounts to $\ker L_A(0)|_H=U$ by \cref{thm:costrace}. Thus it holds, for instance, for mutual commutants in this case when $\operatorname{Rep}(U)$ is unitarizable as a fusion category, by \cref{prop:coszero}.

\subsection{Finiteness with no bound on the two ambient charges}
\label{sec:cosfinite}

One cannot deduce the following statement by listing the inclusions. Tensoring both members of an inclusion with the same strongly rational VOA leaves the coset unchanged and can increase both charges and both ranks without bound.

\begin{theorem}\label{thm:cosfinite}
Fix a real number $C$ and an integer $r\ge1$. Among the cosets $A=\operatorname{Com}_H(U)$ for strongly rational $H$ and regular graded vertex subalgebras $U$ of CFT type, only finitely many isomorphism classes occur if
\[
                c(A)\le C,\qquad r_A\le r .
\]
Here $r_A$ counts the distinct simple constituents of all branching spaces as in \cref{thm:cosrecover}. In particular no regularity of $A$ is assumed. For each such $A$ there is a number field over which $A$, all the $P_X$ and bases of the spaces \eqref{eq:localio} are defined.
\end{theorem}

The trivial subalgebra gives back \cref{thm:rankintro}. For finiteness we use the same rigidity input as there, applied to the ambient VOA. The inclusion used to realize a table may vary from point to point.

\begin{proof}
\emph{Fixing the data.}
By \cref{thm:alllocal} and rank finiteness \cite[Theorem 3.1]{BNRW}, we may fix the labeled ribbon category $\mathcal C_A=\mathcal C$. We may also fix the character vector of the $P_X$. Indeed the argument in \cref{sec:twovalues} applies to this list alone. The four-point systems and pairings in \cref{thm:localcos} give \eqref{eq:singleio} and \eqref{eq:minweight}. By \cref{thm:alllocal} the symmetric matrix $S$ exchanges the two character vectors at $i/2$ and $2i$, giving \eqref{eq:twovalues}. Thus \eqref{eq:twovaluebound} bounds both the coefficients of nonpositive exponent and the absolute values of the exponents at which they are nonzero. As in \cref{sec:twovalues} there are only finitely many choices of $S,T$. For each choice, apply \eqref{eq:charnorm} to differences. The nonpositive terms determine the vector by the maximum principle. The vacuum character fixes $c(A)$.

For the fields \eqref{eq:localio} take the finite tables of \cref{sec:localfamily}, including the inverse pairings. All changes of channel in the chosen fusion bases are fixed. Let $X'$ be the set of realized tables and $Z'$ its reduced closure. Fix an irreducible component $D$ of $Z'$ and a point $x\in D\cap X'$ with a realizing inclusion $U\subseteq H$.

Over $R_x=\bigo_{D,x}$ reconstruct all fields as in \cref{sec:localfamily}, using the spanning and weight estimates checked in \cref{thm:cosrecover}. Write $\mathcal P_X$ for the graded spaces so obtained and $\mathcal A$ for the VOA on the vacuum label. They are free in each weight. At each finite cutoff the formulas give the actual tables at all realized points in some neighborhood of $x$.

\emph{Putting the coset family back into the ambient algebra.}
By \eqref{eq:costyped}, setting $D_{iX}=\operatorname{Hom}_{\mathcal D}((0,i),X)$, we have
\begin{equation}\label{eq:fixedambient}
        H=\bigoplus_{i,X} U^i\otimes D_{iX}\otimes P_X,\qquad
        \mathcal H^{(x)}=\bigoplus_{i,X} U^i\otimes D_{iX}\otimes\mathcal P_X .
\end{equation}
In the formula for $Y_H$ keep the $U$-operators and all coefficients on the multiplicity spaces $D_{iX}$ fixed at their values at $x$. Replace only the fields between the $P_X$ by their versions over $R_x$. We claim that this defines a family of VOAs on $\mathcal H^{(x)}$ with fiber $H$ at $x$ and coset $\mathcal A$ throughout.

We check the Jacobi identity first at an arbitrary realized table with the same labeled data. The key is that every numerical channel identity for the chosen inclusion can be read off at one point of the sphere. To see this, fix four external pairs of labels $(i,X)$ and take matrix entries on their multiplicity spaces $D_{iX}$. Each product of the proposed fields is then a sum of products of $U$-channels and $A$-channels. Its coefficients are contractions of the fixed numerical coefficients of $Y_H$ over the intermediate multiplicity spaces. The same is true for iterates and the exchanged products.

At the original inclusion express all three sums in the product basis, using the two changes of channel of \cref{thm:localcos} and of $U$. Their coefficient rows agree. Indeed the functions agree by Jacobi in $H$. With the other three points at $0,1,\infty$, evaluate at $z=2/3$. In each factor the columns obtained by varying the states span the channel space by \cref{lem:pointspan}. The two sets of inputs vary independently, so their tensor products span as well. This uses only the independence in \eqref{eq:localio}. The argument allows a zero coefficient on any missing intermediate summand.

These row equalities persist at every realized table because the changes of channel are fixed. Thus products, iterates and exchanged products give the same continuation. The weights and their multiplicities are those of $H$ by the fixed characters and $D_{iX}$. In particular the powers are integral, so the matrix coefficients are single-valued with finite pole orders at $0,1,\infty$. The three expansions of the resulting rational functions give Jacobi. The normalized unit fields give the vacuum and the actions of $U$ and the vacuum label as at the original inclusion. The sum of the two conformal vectors gives the grading and translation.

Each coefficient of the VOA identities involves finitely many products. The preceding check applies at every realized point where the formulas for these products are defined, hence the identities hold over $R_x$ by density. The pieces of \eqref{eq:fixedambient} are finite locally free of the same ranks as in $H$. The $U$-action is constant on the indicated factors. Its vacuum multiplicity is exactly $\mathcal A$ since
\[
    D_{0X}=\operatorname{Hom}_{\mathcal D}(\mathbf1,X)
                     \simeq\operatorname{Hom}_{\mathcal L}(K,X).
\]
Equivalently, taking the kernel of $(\omega_U)_0$ in \eqref{eq:fixedambient} selects this summand. This description commutes with base change.

\emph{Comparing cosets.}
The local reconstructions agree up to isomorphism at the generic point after extending scalars to $\overline{\C(D)}$, by the same density argument as in \cref{sec:localfamily}. By \cref{lem:commonfiber} it remains to identify $\mathcal A$ with its special fiber over a collection of $R_x$-algebras detecting every nonzero element of $R_x$.

The shortest argument uses \cref{thm:reglift}. The quotients by powers of the maximal ideal detect every nonzero element by the Krull intersection theorem. Over each quotient trivialize $\mathcal H^{(x)}$ by \cref{thm:split} as in \cref{lem:commonfiber}, starting with the identity at $x$. In the constant target the resulting embedding of $U$ and the original one agree modulo the maximal ideal. By \cref{thm:reglift} they are conjugate by a graded exponential of a zero mode. The exponential fixes the ambient conformal vector by the argument of \cref{thm:embedding}, and so identifies the two cosets with their conformal vectors.

\emph{Using only the rigidity of $H$.}
For an argument independent of \cref{thm:reglift}, use the local maps $R_x\to\C[[t]]$ through $x$. To check \cref{lem:commonfiber}\textup{(1)}, we first show that each $0\ne f\in R_x$ survives on some such curve. For a unit take the constant map.

For a nonunit work on an affine neighborhood where $f$ is regular. By Noether normalization take a finite map to $\mathbb A^d$, where $d=\dim D$. The image of the zero set of $f$ is a proper closed subset. Choose a line through the image of $x$ going outside this subset. Its inverse image contains a curve through $x$. Indeed it is cut out by $d-1$ equations and the map is finite, so every component through $x$ has dimension one and maps onto the line. Hence $f$ does not vanish identically on this curve. Normalize the curve and complete at a point over $x$ to obtain the desired map.

\emph{\hypertarget{proof-projectcoset}{Projecting differentiation to the coset.}}
Fix a local map $R_x\to\C[[t]]$. On the ambient family apply \cref{thm:split} successively modulo the powers of $t$, lifting each preceding choice of bases as in \cref{lem:commonfiber}. In each weight take the compatible limit. In the resulting constant ambient VOA denote differentiation by $\partial$. It preserves the grading, kills the vacuum and the ambient conformal vector, and differentiates every mode product. The subalgebra $U$ may move in this trivialization.

Use the decomposition \eqref{eq:fixedambient}, transported by this trivialization. Let $P$ project to the vacuum line of $U$ in the $i=0$ summand, with image $\mathcal A$. It commutes with the modes of $\mathcal A$ and with $T_H=T_U+T_{\mathcal A}$. Indeed the coset acts on the multiplicity spaces, and $T_U$ has zero projection to the vacuum line. By skew symmetry $P$ also commutes with right multiplication by coset states. Consequently $\nabla=P\partial$ on $\mathcal A$ satisfies
\[
                 \nabla(a_j b)=(\nabla a)_j b+a_j\nabla b .
\]

To see that $\nabla$ kills the coset conformal vector it remains to show $P\partial e=0$ for $e=\omega_U$. Only $U_0$ and $U_1$ in the vacuum summand can contribute to $Pe_1$ and $Pe_2$, respectively. But $L_U(0)U_0=L_U(1)U_1=0$ by CFT type and self-contragredience of $U$ (\cref{thm:costrace}). Thus $Pe_1=Pe_2=0$. Put $b=\partial e$. Differentiate $e_1e=2e$ and apply skew symmetry to get
\[
           2P b=P(e_1 b+b_1 e)=P(2e_1 b-T_H e_2 b)=0 .
\]
Here $e_3b$ is a multiple of the vacuum and $P$ commutes with $T_H$.

Now take Taylor coefficients using $\nabla$. In each weight the map to the constant family is
\[
       \Theta:\mathcal A_j\longrightarrow A_j[[t]],\qquad
            a\longmapsto\sum_{m\ge0}\frac{t^m}{m!}
                              \left.(\nabla^m a)\right|_{t=0}.
\]
Since $\nabla(fa)=f'a+f\nabla a$, the Leibniz formula makes $\Theta$ linear over $\C[[t]]$. The same formula for each mode product gives $\Theta(a_n b)=(\Theta a)_n\Theta b$. The vacuum and conformal vector are constant under this map. It reduces to the identity modulo $t$, so it is invertible in every weight by finite freeness.

In either case \cref{lem:commonfiber} gives a single isomorphism class of cosets on the realized part of $D$. Neither argument requires a finite generating set for the coset.

For the field of definition fix one realizing inclusion. The argument of \cref{cor:coslist} up to the computation of the multiplicity spaces gives a model of this inclusion over a number field by \cref{thm:arithmetic,thm:embedding}. The linear algebra in the proof of \cref{cor:coscandidates}\textup{(1)} then separates the constituents and their fields over a finite extension. It uses the bounds in \cref{thm:cosrecover} for this one inclusion. Neither the finiteness just proved nor a regularity test for the coset enters this construction.
\end{proof}

\subsection{Mutual commutants and centralizers}

We give a way to compute both sides of the correspondence for mutual commutants. Compare \cite[Theorems 2.6 and 4.6]{McMirror}. Here the category on the coset side is the one on the constituents with the specified fields. Its construction requires no prior tensor category of modules for the coset.

\begin{theorem}\label{thm:branchmirror}
Let $H$ be strongly rational and let $U$ be a regular graded vertex subalgebra of CFT type, with $A=\operatorname{Com}_H(U)$ and $U=\operatorname{Com}_H(A)$. There are fusion subcategories $\mathcal T_H,\mathcal T_U$ of $\operatorname{Rep}(H),\operatorname{Rep}(U)$ and a ribbon equivalence $\phi\colon\mathcal T_H\to\mathcal T_U$ such that
\begin{equation}\label{eq:vacgraph}
             K=\bigoplus_{a\in\operatorname{Irr}\mathcal T_H}
                         (a,\phi(a)).
\end{equation}
The labels $i$ with $L_i^0\ne0$ and $a$ with $L_0^a\ne0$ are precisely those of $\mathcal F_U=\mathcal T_U'$ and $\mathcal F_H=\mathcal T_H'$, respectively. Primes on subcategories denote centralizers in the indicated module categories. These two sets of nonzero multiplicity spaces give full ribbon embeddings
\[
        \mathcal F_U^{\rm op}\ \longrightarrow\ \mathcal C_A
                      \ \longleftarrow\ \mathcal F_H
\]
whose images are mutual centralizers. In particular, if $H$ is holomorphic then $\mathcal C_A$ is ribbon equivalent to $\operatorname{Rep}(U)^{\rm rev}$.
\end{theorem}

\begin{proof}
There is no nonunit summand of $K$ in the second factor by the double commutant condition and \cref{prop:semiconf}. Nor is there one in the first factor, even without that condition. Indeed a vector in the kernel of $T_A$ in $L_0^a$ gives, on the $U$-vacuum, a vector killed by $T_H=T_U+T_A$ in $H^a$. By the translation argument of \cref{lem:polarbound} it belongs to the vacuum line of $H$.

Apply \cite[Theorem 3.6]{DNO} to these trivial intersections. This gives \eqref{eq:vacgraph}. The first factor of $\mathcal D$ is opposite, so the dual on the first label of the diagonal algebra cancels the dualization identifying $\operatorname{Rep}(H)^{\rm op}$ with $\operatorname{Rep}(H)^{\rm rev}$. The twists agree by triviality of the twist on $K$.

Free induction to $\mathcal D_K$ is fully faithful on each factor separately, by adjunction and the two trivial intersections. In particular the free module on $(0,i)$ is simple. It is local precisely when $(0,i)$ centralizes $K$, as one sees by evaluating locality on the free generator. Thus it occurs in \eqref{eq:costyped} precisely for $i$ in $\mathcal T_U'$ by \cref{thm:alllocal}, and then $L_i^0$ is its simple multiplicity space. The argument for $(a,0)$ is identical. On these centralizers induction preserves braidings and twists, by the relative product of free modules. Passing to the opposite gives the displayed embeddings. They centralize each other, and
\[
 \operatorname{FPdim}\mathcal F_U\,\operatorname{FPdim}\mathcal F_H
   =\frac{F(U)F(H)}{(\operatorname{FPdim}\mathcal T_H)^2}
   =\operatorname{FPdim}\mathcal C_A
\]
by \cite[Theorem 3.14]{DGNO} and \eqref{eq:brank}. The same centralizer formula proves the assertion in $\mathcal C_A$.
\end{proof}

\begin{proposition}\label[proposition]{prop:coszero}
Let $H$ be strongly rational and $U\subseteq H$ a regular graded vertex subalgebra of CFT type. Let $A=\operatorname{Com}_H(U)$ and $D=\operatorname{Com}_H(A)$. Suppose the four-point monodromies for $U$ are unitarizable for external labels occurring in $H$. Then $L_A(0)$ has nonnegative spectrum on $H$ and
\begin{equation}\label{eq:coszero}
                     \ker L_A(0)|_H=D .
\end{equation}
In particular this holds if the $U$-summands of $H$ belong to a unitarizable fusion subcategory.
\end{proposition}

\begin{proof}
First assume $U=D$ and apply \cref{thm:branchmirror}. On the image of $\mathcal F_U^{\rm op}$ the four-point monodromies are unitarizable, since the channel changes are dual to those on the $U$-side. Thus \cref{thm:unitary} gives strict positivity off the unit on this image. To check the use of that proof, it needs the four-point functions, the unit pairings and an extension for the weight-zero idempotent argument. The first two are supplied by \cref{thm:localcos}. For the extension, replace the summands of the commutative algebra constructed there by the corresponding $P_X$ and its multiplication by the specified fields. Its twist is trivial and the weights are nonnegative. The sphere identities give a vertex algebra by the rational-function argument of \cref{thm:cosfinite}. Its translation kernel is the vacuum line by connectedness and simplicity of the distinct $P_X$. This proves the same positivity criterion on any fusion subcategory of the specified system.

For general $U$, the extension $D$ of $U$ is strongly rational by \cref{thm:costrace} and its proof. The four-point spaces for $D$ with external labels occurring in $H$ are subquotients of those for $U$ on their restrictions. Indeed the tensor products over $D$ are quotients of the tensor products over $U$ and the braid actions descend, by \cite[Theorem 3.65]{CKM}. Precomposition embeds the morphisms out of the relative products into the corresponding morphisms over $U$, compatibly with pure braids. Every restricted external summand occurs in $H$. Unitarizability thus passes to these spaces. The first case for $D$ gives the assertion.
\end{proof}

\begin{corollary}\label[corollary]{prop:cosdensity}
In \cref{thm:branchmirror} suppose the monodromy hypothesis of \cref{prop:coszero} holds. Put
\[
 d=\max_{i\in\mathcal F_U}\sum_{j,p\in\mathcal F_U}N_{j j^\vee}^p N_{i^\vee p}^{i^\vee},
               \qquad B(a)=4da+\binom d2 ,
\]
with the indices ranging over simple labels. For $a\ge0$ the map
\[
 A_{\le B(a)}\longrightarrow\bigoplus_i\End((L_i^0)_{\le a}),\qquad
 w\longmapsto\big(\proj_{\le a}Y_{L_i^0}(w,1)|_{(L_i^0)_{\le a}}\big)_i
\]
is onto. The same holds whenever all $L_i^0$, $i\ne0$, have strictly positive weights.
\end{corollary}

\begin{proof}
Use \cref{lem:densitytwo}\textup{(2)} in the image of $\mathcal F_U^{\rm op}$. The channel count is internal to that subcategory and positivity there is exactly what separates the vacuum coefficient in \eqref{eq:singlevac}.
\end{proof}

\subsection{A regularity criterion on the summands of the ambient algebra}\label{sec:solvcoset}

A fusion category is \emph{solvable} if it is obtained from vector spaces by extensions and equivariantizations by cyclic groups of prime order \cite[Proposition 4.4]{ENO}. A subcategory is \emph{transparent} if its objects have trivial double braiding with every object of the category.

\begin{theorem}\label{thm:solvcoset}
Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type. Let $\mathcal F$ be the fusion subcategory of $\operatorname{Rep}(U)$ generated by the simple $U$-summands of $H$. Suppose there is a braided tensor functor from $\mathcal F$ to a solvable braided fusion category. Then $\operatorname{Com}_H(U)$ is regular. If $H$ is strongly rational, so is the coset.
\end{theorem}

This includes solvable and symmetric $\mathcal F$, and products of such categories. Indeed every symmetric fusion category has a braided tensor functor to super vector spaces \cite[Theorem 2.43]{DGNO}. In particular the criterion applies if $\operatorname{FPdim}(\mathcal F)=p^a q^b$ for primes $p,q$ and nonnegative integers $a,b$ by \cite[Theorem 1.6]{ENO}.

\begin{lemma}\label[lemma]{lem:passsolv}
The categorical hypothesis of \cref{thm:solvcoset} passes to fusion subcategories and to local modules over a connected \'etale algebra. It is equivalent to the following test. Successively de-equivariantize by any nontrivial transparent Tannakian subcategory until none remains. The remaining category must be solvable. In particular every category satisfying the hypothesis is weakly group-theoretical.
\end{lemma}

\begin{proof}
Given the functor $F\colon\mathcal F\to\mathcal S$, restrict it for the assertion on subcategories. For a connected \'etale algebra $E$ choose any connected component $B$ of $F(E)$. Such a decomposition is given by the primitive idempotents of $\operatorname{Hom}(\mathbf1,F(E))$, a commutative semisimple algebra since it is the endomorphism algebra of the regular module. Each component is \'etale by restricting the splitting of multiplication. Applying $F$ and projecting to this component gives a braided tensor functor
\[
                       \mathcal F_E^0\longrightarrow \mathcal S_B^0 .
\]
Indeed $F$ preserves the coequalizers defining relative products by semisimplicity, and these products are componentwise. The target is solvable by \cite[Proposition 4.5]{ENO}, since $\mathcal S_B$ is a quotient under free induction and local modules form a fusion subcategory.

A transparent Tannakian subcategory gives a braided de-equivariantization by local modules over its function algebra \cite[Theorem 4.18]{DGNO}. Thus the hypothesis passes down each step, and it passes up by composition with free induction. The dimension drops by a factor of at least two. At the last step we show $F$ is fully faithful.

If $X$ is simple and $f\colon F(X)\to\mathbf1$ is nonzero, then $X$ is transparent. Indeed applying $F$ to the double braiding on $X\boxtimes Y$ minus the identity and following by $f\boxtimes\id$ gives zero. Under duality the difference corresponds to a map $X\boxtimes Y\boxtimes Y^\vee\to X$. If nonzero it would be a split epimorphism, impossible after applying $F$ and composing with $f$. The transparent subcategory is now trivial or super vector spaces by \cite[Theorem 2.43]{DGNO}, since the even representations form a Tannakian subcategory. The odd line cannot map to the unit since it has self-braiding $-1$. Thus only the unit can have such an $f$, proving full faithfulness by duality and semisimplicity. This proves the test. The final assertion follows by equivariantization back up the sequence \cite[Proposition 4.1]{ENO}.
\end{proof}

\begin{lemma}\label[lemma]{lem:centralcoset}
Under the assumptions of \cref{thm:branchmirror} suppose $\mathcal E\simeq\operatorname{Rep}(G)$ is transparent in $\mathcal F_U$ and has trivial twist. There is a graded inclusion $P\subseteq W$ of strongly rational VOAs with $W^G=H$ and $P^G=U$. The $P$-summands of $W$ belong to $(\mathcal F_U)_G$, and
\[
                     A=\operatorname{Com}_W(P)^G .
\]
\end{lemma}

\begin{proof}
Since $\mathcal F_U'=\mathcal T_U$, the subcategory $\mathcal E$ lies in $\mathcal T_U$. Use the function algebra of $\phi^{-1}\mathcal E$ to extend $H$ to $W$ with $W^G=H$. This gives a strongly rational VOA by the construction in \cref{prop:wgtcover}. For CFT type one only needs positivity on $\phi^{-1}\mathcal E$, which follows from \cref{thm:unitary}.

Set $P=\operatorname{Com}_W(A)$. Then $P=\ker(T_A|_W)$. Indeed $P$ is contained in this kernel, which equals $\operatorname{Com}_W(\operatorname{Com}_W(U))$ by \cref{prop:semiconf} applied to $U\subseteq W$, since $T_W-T_U=T_A$. The reverse inclusion follows from $A\subseteq\operatorname{Com}_W(U)$. In particular $P$ is a conformal extension of $U$. Thus $P^G=U$. As a $U$-module it is exactly the regular representation of $\mathcal E$, by \eqref{eq:vacgraph} and the decomposition of the function algebra on the $H$-side. It is simple and regular by the double commutant argument of \cref{thm:costrace}, and strongly rational by that theorem. Its connected \'etale algebra in $\mathcal E$ must be the function algebra by the transitive set argument in \cref{prop:wgtcover}. Hence $\operatorname{Rep}(P)$ contains $(\mathcal F_U)_G$ as the modules over this algebra in $\mathcal F_U$, since they are all local.

To check the support of $W$, denote free induction in \cref{thm:branchmirror} by $I$. For $a\in\phi^{-1}\mathcal E$ we have
\[
       I(a,0)\simeq I(0,\phi(a)^\vee),\qquad
       I(a,i)\simeq I(0,\phi(a)^\vee\boxtimes U^i).
\]
Indeed the first two simple objects have a nonzero morphism by adjunction and \eqref{eq:vacgraph}. Tensoring the first isomorphism with $I(0,i)$ gives the second since induction is tensor. If $L_i^a\ne0$ the last object maps nontrivially to a simple local module. Therefore some summand of $\phi(a)^\vee\boxtimes U^i$ belongs to $\mathcal F_U$ by \cref{thm:branchmirror}. Since $\phi(a)$ also belongs to it, so does $U^i$. This proves the support assertion by restriction. Finally $\operatorname{Com}_W(P)=\ker T_U|_W$ since $P$ and $U$ have the same conformal vector. Taking invariants gives $A$.
\end{proof}

\begin{proof}[Proof of \cref{thm:solvcoset}]
First suppose $H$ strongly rational. We may replace $U$ by $D=\operatorname{Com}_H(A)$ for $A=\operatorname{Com}_H(U)$. Indeed the connected \'etale algebra $D$ belongs to $\mathcal F$, and the $D$-summands of $H$ belong to $\mathcal F_D^0$ by restriction. Apply \cref{lem:passsolv}. Thus assume $U=D$ and write $\mathcal F=\mathcal F_U$ as in \cref{thm:branchmirror}.

Induct on $\operatorname{FPdim}\mathcal F$, a positive integer by \cref{lem:passsolv}. For $\mathcal F=\mathrm{Vec}$ we have $H=U\otimes A$ and regularity passes to $A$ as in \cref{thm:smallcoset}. If $\mathcal F$ has a nontrivial faithful grading, the group is abelian by braiding. Its characters act on $H$ by \eqref{eq:cosio}. The fixed points are strongly rational by \cite[Theorem 1.1]{SY} and restriction of the invariant form. They have the same coset, still with double commutant $U$, and their support is the neutral component. Apply induction.

Otherwise the spherical structure of $\mathcal F$ agrees with the positive one, since a nontrivial tensor automorphism of the identity would give a grading. Here use weak integrality and \cite[Corollary 2.24]{DGNO}. Thus every Tannakian subcategory has trivial twist. There must be a nontrivial transparent one if $\mathcal F$ is nontrivial. Indeed in its absence $\mathcal F$ would be solvable by \cref{lem:passsolv}. The final step in a solvable presentation must be an equivariantization by a cyclic group of prime order, since there is no faithful grading. Its canonical representation subcategory has a lift to the center with its usual symmetry \cite[Section 4.2.2]{DGNO}. On each of its invertibles a half-braiding is unique, since the ratio of two gives a tensor automorphism of the identity after cancellation of the invertible factor. Both the given and the reverse braidings must coincide there with the lift. This gives a nontrivial transparent Tannakian subcategory after all.

Apply \cref{lem:centralcoset} to a nontrivial transparent Tannakian subcategory. The new inclusion is again a mutual commutant inclusion since $\operatorname{Com}_W(P)$ contains $A$ and $P=\operatorname{Com}_W(A)$. Its support satisfies the hypothesis by \cref{lem:passsolv} and the dimension drops by at least the group order. Induction followed by \cite[Theorem 1.1]{SY} gives the desired regularity. Self-contragredience follows from \cref{thm:costrace}.

\emph{Pass to general regular VOAs.}
We use the order-at-most-two reduction \eqref{eq:correction} simultaneously on both VOAs. The correcting element of $H$ may be taken in $U_1\oplus A_1$. Indeed the weight-one space of the $U$-vacuum summand $U\otimes A$ is $U_1\oplus A_1$. Project a solution onto this summand. Both $L_H(1)$ in weight one and the current pairing with $U_1\oplus A_1$ vanish on the other summands, since the relevant operators preserve the $U$-isotypic decomposition and take values in $H_0$. By symmetry of the current pairing, the projection still solves the equation. Its $U_1$-part solves the equation for $U$.

Write $H_*,U_*$ for the corrected strongly rational fixed points and $\sigma$ for the involution or identity on $H$. We have a graded inclusion $U_*\subseteq H_*$. Its coset is $A^\sigma$ as a vertex algebra, by the kernel formula \cite[(2.6)]{McMirror}, since the shift preserves $(\omega_U)_0$. The $U_*$-labels in $H_*$ occur in restrictions of $U$-labels in $\mathcal F$. If $U_*=U$ as vertex algebras, use \cref{cor:regcat}. Otherwise $U=U_*\oplus J$ as in \cref{prop:regreduction}. The restrictions centralize $J$, and braided induction from that centralizer to $\operatorname{Rep}(U)$ sends each simple summand of a restriction to the original label by \eqref{eq:reginduce}. Thus on the subcategory generated by these summands we have the required functor by composition.

The strongly rational case gives regularity of $A^\sigma$, unchanged on restoring the original conformal vector by \cite[Proposition 2.14(2)]{SY}. Since $A$ is simple by \cref{thm:costrace}, the converse of the fixed-point result \cite[Theorem 1.1]{SY} gives regularity of $A$.
\end{proof}

\subsection{Relative finiteness for regular ambient algebras}
\label{sec:relativeall}

Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type. For $A=\operatorname{Com}_H(U)$ define $r_A$ as above, counting once each isomorphism class of simple $A$-modules in all the branching spaces. Put
\[
                \delta_A=\lim_{t\downarrow0}
                        \frac{6t}{\pi^2}\log D_A(t).
\]
This limit exists and equals $c_{\rm eff}(H)-c_{\rm eff}(U)$ by \cref{thm:kw}.

\begin{theorem}\label{thm:relativeall}
Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type, and put $A=\operatorname{Com}_H(U)$. The isomorphism classes of simple $A$-modules occurring in the $L_i^j$ are intrinsic to $A$. Their number satisfies $r_A\le r(H) F(U)$, where $F(U)=\sum_i(\operatorname{FPdim} U^i)^2$. A family of these cosets contains only finitely many VOA isomorphism classes if and only if $\delta_A$ and $r_A$ are bounded above.

Fix $C\ge0$ and an integer $r\ge1$. Among these cosets with $\delta_A\le C$ and $r_A\le r$, the degree $-1$ modes \eqref{eq:onedegree} on the graded space with vacuum distinguish isomorphism classes through $N=O_r(1+C)$. For some $K_*\le N$, every isomorphism of these data restricts through weight $K_*$ to a map extending uniquely to a VOA isomorphism. One can use the computable bounds \eqref{eq:origcut} for rational $C$. For self-contragredient cosets one can use $c(A)$ in place of $\delta_A$ in both assertions. For an arbitrary real upper bound $C$ on $c(A)$, use the cutoffs of \cref{thm:cosrecover}, of order $O_r(1+\max(C,0))$.
\end{theorem}

\begin{proof}
\emph{Correction on the coset.}
For every $P$ counted by $r_A$, some $m_i(H^j,P)$ is positive. Thus $r_A\le\sum_{i,j,P}m_i(H^j,P)^2\le r(H)F(U)$ by \eqref{eq:branchmatrix}. Take the simultaneous correction $x=x_U+a$ with $a\in A_1$ from the proof of \cref{thm:solvcoset}, and denote the corrected fixed-point algebras by $U_*\subseteq H_*$. Write $\sigma=e^{2\pi i x_0}$ and
\[
     B=\operatorname{Com}_{H_*}(U_*)=A^\sigma,\qquad
     \Omega_B=\omega_A+Ta .
\]
The equality of vertex algebras and the formula for the conformal vector use the kernel of $T_U$ as in that proof. By \cref{prop:regreduction} applied to both ambient algebras, $\delta_B=\delta_A$. The spectrum and weight-one assertions of \eqref{eq:newone} restrict to $A$ since the corrected grading there is the grading by $\Omega_B$. In particular $a\in B_1$, where subscripts on $B$ use the corrected weights. Also $2a_1v=L_A(1)v$ on $A_1$ by semi-conformality.

This correction on $A$ is intrinsic up to inner automorphisms. Indeed the proof in \cref{thm:conformal} uses for this assertion only the absence of positive $a_0$-eigenvalues on $A_1$ and nondegeneracy of the current pairing on its kernel $B_1$. The pairing on $B_1$ is nondegenerate by simplicity and self-contragredience of $B$ (\cref{thm:costrace}). The radical on $A_1$ is the sum of the strictly negative eigenspaces. The same triangular calculation with their zero modes conjugates the solutions. Such exponentials preserve the isomorphism class of every ordinary $A$-module by exponentiating on each weight space. If $A$ is self-contragredient, zero is a solution. Its orbit is a single point, so $a=0$.

\emph{Counting the labels on the two sides.}
We claim
\begin{equation}\label{eq:relativefour}
                    r_B=(\ord(\sigma|_A))^2 r_A .
\end{equation}
If $\sigma$ is trivial on $H$, only the conformal vectors have changed. The weak actions and the labels of $H,U$ are unchanged, giving the claim. Otherwise write $H=H_*\oplus J_H$ and apply \cref{thm:localcos,thm:alllocal} to $U_*\subseteq H_*$. In their notation set $h=(J_H,\mathbf1)$ in $\mathcal D$. For a simple object $Y$ of $\mathcal D$ write $\mu_h(Y)$ for the scalar of the double braiding with $h$. It is a sign since $h^2=\mathbf1$. By the hexagon identity the signs multiply on each fusion channel. By \cref{prop:regreduction} and its proof, the $H_*$-labels obtained on restricting all simple $H$-modules are exactly those with sign $+1$.

If $U=U_*\oplus J_U$, the invertible label $(J_H,J_U)$ occurs in $K$. In fact $J_U$ occurs in $J_H$ with multiplicity vector the inclusion, killed by $T_B$. Multiplication by this label is invertible on $K$, since the pairing from multiplication to the unit is nondegenerate. Its action is therefore invertible on each local module. By locality its monodromy is trivial on every constituent of the underlying object of a local module. Consequently on such constituents the two signs for $(J_H,\mathbf1)$ and $(\mathbf1,J_U)$ agree.

It follows that the simple $B$-modules obtained by restricting all the branching spaces for $U\subseteq H$ are exactly the $P_X$ for which the underlying $X$ has a constituent of sign $+1$ for $h$. Indeed decompose each simple $H$-module first under $H_*$ and then under $U_*\otimes B$ in the sense of \eqref{eq:costyped}. Alternatively first use \eqref{eq:cosdec} and restrict the simple $U$-factors to $U_*$. Both computations take the same multiplicities of the simple $U_*$-modules. In particular the restrictions to $B$ under consideration are finite semisimple.

If $K$ has a constituent of sign $-1$, the underlying object of every simple local module contains constituents of both signs. Otherwise the negative part of $K$ would act by zero, impossible since the annihilator is an ideal and $K$ is simple as a module over itself. Here simplicity follows from connectedness and separability. In this case the free module on $h$ is simple but not local. Indeed tensoring with an invertible object carries the regular module to a simple module, and the free module is local precisely when $h$ centralizes $K$, by testing the double braiding on the free generator. Thus $h$ occurs in no local module by free-forgetful adjunction. This says precisely that $\operatorname{Hom}_{U_*}(U_*,J_H)=0$, so $\sigma|_A=1$. All the $P_X$ occur and \eqref{eq:relativefour} follows.

Suppose now $h$ centralizes $K$. The free module on $h$ is a simple local object $j$ of order two and twist $-1$. In fact induction is tensor on the centralizer and preserves twists, and $h$ has twist $-1$. By the same adjunction
\[
                         A=B\oplus P_j .
\]
In this expression the grading is the corrected one. The remaining product $P_j,P_j\to B$ is nonzero by simplicity of $A$ and belongs to the one-dimensional space \eqref{eq:localio}, by restricting the $H_*$-intertwining operator on $J_H,J_H$. Every simple local object has a single sign for $h$, equal to its monodromy with $j$, since $K$ has positive sign. Thus the $B$-labels seen on restriction are exactly those with trivial monodromy with $j$.

The permutation $X\mapsto jX$ is free. Indeed choose an $a_0$-eigenvector in a nonzero finite-dimensional weight space of $P_X$. It generates $P_X$ over $B$, whose states have integral charges. The zero-mode commutator therefore gives an eigenbasis with eigenvalues in a single translate of $\Z$. The nonzero field for $j,X$ to $jX$ shifts this translate by $1/2$, by the zero-mode commutator. As in the proof of \cref{prop:regreduction}, the fusion matrix of $j$ has trace zero, and its eigenvalues are $d_j$ times the monodromy signs. Exactly half the labels have positive sign, and they are permuted in pairs.

We can now count by the same free modules as in \cref{prop:regreduction}. There is one point to check since $B$ need not be known to be regular. The product on $A$ and its actions on the branching spaces use the specified $B$-fields \eqref{eq:localio}. For the actions this follows by restricting the action of $J_H$ on the ambient modules. By \cref{lem:pointspan} the associativity and skew identities give a commutative algebra $E=\mathbf1\oplus j$ in $\mathcal C_B$ and an $E$-action on the object representing each restricted space. Indeed the coefficients on the multiplicity spaces must agree after change of channel, by independence of the products. The algebra is connected and separable by the averaging argument of \cref{cor:regcat}.

A simple $A$-constituent gives a simple $E$-module. In fact its $B$-submodules are given by subspaces on the multiplicities, and by independence of the specified fields stability under $A$ is exactly stability under $E$. The same test identifies the homomorphisms. For any constituent $X$ on restriction, adjunction now gives a nonzero map from the free module
\begin{equation}\label{eq:cosfreepair}
                        E\boxtimes X=X\oplus jX .
\end{equation}
It is simple since $j$ interchanges the two inequivalent summands, and local since the sign is positive. Thus the map is an isomorphism. Every positive pair occurs by the restriction calculation above. There are $r_B/2$ positive labels, giving $r_B/4$ such pairs and hence $r_B/4$ distinct simple $A$-modules. This proves \eqref{eq:relativefour}. For a fixed correction, $B$ and the $B$-summand $P_j$ of $A$ are determined by the two eigenspaces of $\sigma|_A$. Thus the description by free modules is intrinsic by \cref{thm:cosrecover} for $B$ and conjugacy of the corrections. When $\sigma|_A=1$ the same description uses $E=\mathbf1$.

\emph{Recovering the original conformal vector.}
By \cref{thm:cosfinite} there are only finitely many possibilities for $B$, since $c(B)\le\delta_A$ and $r_B\le4r$. The possible $P_j$ and the extension product have just been described. It remains to bound the choices of $a$.

For $m=1,2$ apply $\Delta(mx,z)$ to the simple $H_*$-modules. On $U_*\otimes B$ it factors as the shifts by $mx_U$ and $ma$. These shifts are untwisted on the fixed-point algebras. Thus shifting any $P_X$ by $ma$ gives another of the $P_Y$. Indeed use an occurrence in a simple $H_*$-module and shift that module and its $U_*$-factor. The shifted $B$-action is simple since the inverse change of the input fields recovers the old action by finite sums on each state. No regularity of $B$ is used. For $m=1$ on $B$ the shifted simple has lowest space the original vacuum line. The zero modes of $B_1$ on this line recover $a$ by the last paragraph of the proof of \cref{thm:regular}. This proves finiteness. Conversely, $\delta_A$ is determined by the graded dimensions of $A$ and $r_A$ by the intrinsic list, so both are bounded on a finite set of classes. If $A$ is self-contragredient, $a=0$ gives $A=B$ as VOAs and $r_A=r_B$. Thus the charge bound in \cref{thm:cosfinite} applies directly.

\emph{The effective comparison.}
We check the ingredients for using the proof of \cref{thm:regshort} with $B$ in place of the corrected regular algebra. Use \eqref{eq:barecut} with the bounds $C,4r$. The lowest weights of the $P_X$ are bounded in absolute value by $H_0$ as in \cref{thm:cosrecover}. The comparison \eqref{eq:twogradings} follows for $A$ from the shifts just used. In detail, if $s$ is the corrected weight and $\lambda$ the charge, $s-\lambda\ge0$ by the opposite grading on $H$. With $a_1a=\kappa\vac$, the two shifts give $\kappa/2\le H_0$ and $s+2\lambda+2\kappa\ge-H_0$.

The zero-mode map on $B_1$ is injective. If $w_0$ vanishes on $B$, it acts by scalars on the simple $P_X$ by commutation. These scalars add on every fusion channel by the zero-mode identity for \eqref{eq:localio}. If one scalar were nonzero, its positive integer multiples would all occur by taking tensor powers of that label, contradicting finiteness. Thus $w_0$ vanishes on $H_*$, so $w=0$ by \cref{lem:injectzero} there. Consequently the argument recovering the conformal vector in \cref{thm:regshort} applies, using uniqueness in \cref{thm:cosrecover} for $B$. Conjugacy of the correcting states was proved above. Changing the mode indices by \eqref{eq:indexshift} now gives the data for $B$ with the same enlarged cutoff. The simultaneous action on the $P_X$ and identification of the spaces of fields used in \cref{thm:cosrecover} identify the possible $P_j$ and the line of its products. To fix the scalar use \eqref{eq:chargevac}. On the lowest space of $P_j$ the pairing is perfect and $a_0$ is skew-adjoint. The corrected weight is half-odd-integral, so opposite charges there are nonzero. The two original weights are positive integers and $a_1$ kills both lowest vectors. Thus \eqref{eq:indexshift} recovers their nonzero vacuum coefficient from the given modes just as in \cref{thm:regshort}. The extension and uniqueness arguments there give the stated $N,K_*$.
\end{proof}

This also proves \cref{thm:relativeintro}. Indeed \cref{thm:relbranch}\textup{(1)} gives the finite direct sums, and \cref{thm:kw} applied to $L_0^0=A$ identifies the effective charge difference with the growth rate $\delta_A$ of $A$ itself. The intrinsic list and both finiteness criteria now follow from \cref{thm:relativeall}.

\subsection{Regularity from the category of the branching spaces}
\label{sec:ressmall}

We give a criterion on the intrinsic category. In particular it can be applied when neither of the two input categories is small. We will use the following consequence of the comparison of periods.

\begin{lemma}\label[lemma]{lem:puncturedS}
In the system of \cref{thm:localcos,thm:alllocal}, one-point traces of the fields \eqref{eq:localio} with any fixed insertion label are stable under modular transformation, using constant matrices for all vectors of that label with the corresponding weight factors. For two-point traces expanded as iterates near a collision, the transformation preserves the label through which the two insertions fuse.
\end{lemma}

\begin{proof}
In \eqref{eq:loopcompare} insert $j(v)$ for any simple label $D$, morphism $j\colon D\to X\boxtimes X^\vee$ and $v\in P_D$. This is allowed by the same spanning as for $i(v)$. The maps $g_X(j\boxtimes\id_X)$ run through all morphisms $D\boxtimes X\to X$ by adjunction. The right side uses only fields with insertion label $D$, and the matrices are independent of $v$. Translation in $\tau$ follows from the powers of $q$. Apply this one-point law term by term in the collision expansion. The weight factors cancel those of the difference coordinate. This proves the second assertion near the collision and hence by continuation, with the paths obtained from this branch.
\end{proof}

\begin{theorem}\label{thm:ressmall}
Suppose $H$ is strongly rational and $U\subseteq H$ is a regular graded vertex subalgebra of CFT type. The coset $A=\operatorname{Com}_H(U)$ is strongly rational in each of the following cases.
\begin{enumerate}
\item $\mathcal C_A$ is weakly group-theoretical.
\item $r_A\le3$.
\item There is a ribbon factorization $\mathcal C_A=\mathcal R\boxtimes\mathcal W$, where $\mathcal W$ is weakly group-theoretical with positive categorical dimensions and $\mathcal R$ has rank at most three or is the product of two copies of the same pseudo-unitary Fibonacci category.
\end{enumerate}
In particular for a graded inclusion of two regular VOAs of CFT type with weakly group-theoretical module categories the coset is regular, with no rank bound.
\end{theorem}

\begin{proof}
\emph{Removing a weakly group-theoretical factor.}
We work with the simple self-contragredient VOA, the finite list of simple modules including the vacuum, and the specified fields furnished by \cref{thm:localcos,lem:localtor,thm:alllocal}. We allow tensor products with strongly rational VOAs. The same assertions hold for their product systems by tensoring the fields and traces. In particular the modules are simple and inequivalent by density on finite subspaces in each tensor factor. We need neither exhaustiveness of the list nor equality with all the intertwining spaces.

In this setting \cref{thm:unitary} gives strict positivity off the unit in any weakly group-theoretical fusion subcategory, as verified in the proof of \cref{prop:coszero}. In case \textup{(1)} it applies to the entire list, so all categorical dimensions are positive by the inversion calculation in \cref{lem:positive}. Thus it suffices to handle \textup{(3)}, allowing either factor to be trivial.

\emph{A function algebra extension.}
Let $\operatorname{Rep}(G)$ be Tannakian in the factor $\mathcal W$ and take $E=\operatorname{Fun}(G)$ there. Its twist is trivial as in \cref{prop:wgtcover}. The extension $V_E$ constructed using the specified fields is of CFT type by the positivity on this factor. Its group of right translations fixes precisely the original VOA $V$. For the next step we verify that it carries the same kind of system for the category of local $E$-modules.

Replace each underlying object of a simple local module by the corresponding sum of the given $V$-modules, with the action of $E$ in the fields. The action has integral powers by locality and the scalar twist, and satisfies Jacobi by the module associativity and exchange equations. A $V_E$-submodule must be a sum of the simple $V$-modules with subspaces of their multiplicities. It is stable under the algebra action on those multiplicities by linear independence of the specified fields. Thus simplicity and distinction of labels follow from the local module category, including simplicity for $V_E$ itself. Its invariant form exists since $L(1)$ kills weight one. This holds on the unit summand, and all other summands have no weight zero. The form is nondegenerate by simplicity.

Use for the fields between these modules the maps from relative products, precomposed with the quotient onto the relative product. They are independent since this quotient is epic and the old fields are independent. Their intertwining identities follow by balancing over $E$ and locality, applying the sphere identities with an $E$-input. Their changes of channel are those on relative products by precomposition with the iterated quotient, exactly as in \eqref{eq:locprod}. The pairings and adjoints follow from the unit output as in \cref{thm:localcos}. All traces of products and iterates converge in their respective domains with the stated continuations. Indeed expansion into the old simple summands gives finite linear combinations of the old traces for arbitrary external labels, with the same coordinate changes.

To check inversion on the new vacuum first take an insertion from $V$. Write $G_{iX}$ for the multiplicity of the old label $i$ in the underlying object of the local module $X$. This is the matrix of the forgetful functor on the Grothendieck groups. By \cite[Theorems 4.1 and 4.5]{KiO} we have $(s B)G=G(s_E B_E)$ for the old and new Hopf link matrices $B,B_E$, with $s_E=s\dim E$ in \eqref{eq:resS}. Taking the column for the unit $E$ and using symmetry shows that on these insertions the inverse transform of the vacuum trace is $s_E$ times the sum of the new traces weighted by the new ribbon dimensions. The identity extends to all insertions in $V_E$ by averaging over right translations. Indeed twisting the local action by a translation permutes the local simples and preserves their dimensions by \eqref{eq:localdim}. Both sides are therefore invariant.

The two expansions of \eqref{eq:loopcompare} now apply to $V_E$. The inner field coefficients span the direct sum of the output simples with their multiplicities by the first paragraph of the proof of \cref{lem:pointspan}. Hence \eqref{eq:resS} and \cref{lem:puncturedS} hold for the new system. This gives the transformations of the two-point traces by the iterate expansions and continuation as in \cref{lem:toruschannels}. These arguments also apply at the next function algebra extension.

\emph{Reduction to the small factor.}
We can tensor first with a positive strongly rational VOA of weakly group-theoretical category whose Witt class is the inverse of that of $\mathcal W$. Indeed by \cite[Theorem 1.1]{Nat} and \cite[Proposition 5.4 and Section 6.4(3)]{DMNO}, this inverse is a product of a pointed class and a nonnegative power of the class of $L_2(\mathfrak{sl}_2)$. Realize the pointed class by a positive definite even lattice \cite[Example 2.4 and the following discussion]{MR}. This makes the enlarged weakly group-theoretical factor Witt trivial. Take a maximal Tannakian subcategory of that factor and perform the extension. The remaining part of this factor is its core and is pointed by the same argument as for \cref{prop:wgtcover}, since its Witt class is trivial. Its metric group has a Lagrangian subgroup by \cite[Section 5.3, Proposition 5.17]{DMNO}. The associated Tannakian extension leaves just $\mathcal R$. Regularity descends through both actions by \cite[Theorem 1.1]{SY} and then to a tensor factor as in \cref{thm:smallcoset}.

\emph{The remaining labels.}
When the entire category is weakly group-theoretical take it as $\mathcal W$ in the preceding reduction. This includes the case in which both factors are weakly group-theoretical. A system with just the unit satisfies \textup{(M)}, since inversion is scalar and evaluation on the character at $\tau=i$ gives scalar one. Apply \cref{thm:converse}. This proves \textup{(1)}. For rank at most three the remaining rules are Fibonacci and \eqref{eq:seventhfusion} by the classification used in \cref{sec:threebounds}.

Suppose first there is a negative weight. For the product of two equal pseudo-unitary Fibonacci factors the spherical structure is unique by the fusion rules and the dimensions positive, excluding this case by \cref{lem:positive}. For the two remaining rings all nonunit twists are nontrivial. In the Fibonacci case \cref{lem:squarebound} gives $h=-1/5$. In the other case use the proof of \cref{thm:threevir}. The positive column occurs at the minimum since the leading vector after inversion is nonnegative and nonzero and the inversion matrix is unitary. Thus the determinant and order arguments in \cref{lem:threeorders} give $h=-2/7,k=-3/7$. These calculations use only the fusion and modular data and the four-point changes.

\emph{Splitting off the minimal model.}
In both negative cases use Steps 1--7 of \cref{thm:virnegative} through the tensor decomposition. These steps use the listed modules, their sphere products, the fusion graph and regularity of the Virasoro minimal model. They give
\[
     V=W\otimes V',\qquad
      W=L(-22/5,0)\quad\text{or}\quad L(-68/7,0),
\]
respectively. The module with the two-channel square is $W_{2,1}\otimes V'$ in the notation of that proof. Indeed $T'x=0$ gives the vacuum multiplicity module by \eqref{eq:vactrans} without any regularity assumption on $V'$.

For three labels the remaining module is $W_{3,1}\otimes V'$. To see this, take the nonzero field to that module from the two copies of $W_{2,1}\otimes V'$. Decompose under the regular $W$ as in \eqref{eq:cosio}. On the second factor both inputs are the vacuum module of $V'$, so creation gives a module map out of $V'$. Its nonzero image and simplicity give the assertion.

\emph{Cancelling the character column.}
Write $C$ for the column of all $m$ characters of $W$, $S_W$ for its inversion matrix and $S$ for that of the list. We show that $S C=S_W C$ directly. On the positive imaginary axis the inversion law for the vector of characters of the list gives
\[
        S_W^{-1}S\, C(\tau)
           =\frac{\chi_{V'}(-1/\tau)}{\chi_{V'}(\tau)}\, C(\tau).
\]
The quotient is well defined since the character has positive values there. It is continuous and takes values in the finite spectrum of a fixed matrix. Its value at $\mathrm i$ is one. Hence $S C=S_W C$ on this axis and then on $\HH$.

For $v'\in V'_{[k]}$ the trace column of $\vac\otimes v'$ is $C(\tau)Z_{V'}(v',\tau)$. To justify division throughout $\HH$, the entries of $C$ have distinct leading exponents with sum
\[
              \sum_i(h_i^W-c(W)/24)=m(m-1)/12
                          \qquad(m=2,3).
\]
Thus the Wronskian in the proof of \cref{lem:orders} attains the valence bound at the cusp and has no zero on $\HH$. In particular the entries of $C$ have no common zero. Dividing the convergent column locally gives a holomorphic function with the prescribed Fourier expansion, so the trace converges throughout $\HH$. Cancelling $C(-1/\tau)=S C(\tau)$ in the inversion law gives \textup{(M)} for $V'$. As $V'$ is simple of CFT type, \cref{thm:converse} proves regularity.

\emph{Positive lists.}
The remaining lists are positive since the nonunit twists are nontrivial. For two labels the proof of \cref{thm:ranktwo} uses only the action traces, the two-channel changes on the sphere and the ordinary VOA identities. For three labels use \cref{sec:threebounds}, and for the two Fibonacci factors use \cref{sec:doublefib}. The three-label case uses \cref{lem:MMspan} to span a module from a prescribed pair. In that calculation inversion preserves the iterate label by \cref{lem:puncturedS}. Thus only the unit insertion contributes to its horizontal vacuum coefficient, with nonzero coefficient by the same categorical trace of a projection. For the two Fibonacci factors the spanning estimate comes directly from \cref{lem:fibspans}. The order estimates and the primary and Virasoro bounds then apply unchanged. In particular the bounds on $R_V$ in these three arguments give $C_2$-cofiniteness.

The modular-form calculations use the congruence property for a modular representation of the stated ribbon category \cite[Theorem II]{DLN}. Finally the simple self-contragredient VOA is regular by \cite[Main Theorems 1.2 and 6.22]{WY} as in \cref{thm:costrace}, since its full vacuum transform is a sum of ordinary traces.

For the last assertion of the theorem apply \cref{prop:weakreg} and the simultaneous correction of \cref{thm:relativeall}. The corrected algebras have unchanged braided categories and no nontrivial fixed-point step. The local category is weakly group-theoretical by closure under products, modules over connected \'etale algebras and fusion subcategories as in \cref{prop:branch}. Apply \textup{(1)} and restore the grading by \cite[Proposition 2.14(2)]{SY}.
\end{proof}

\subsection{Fusion rules on the constituents in the original grading}
\label{sec:branchorbit}

For a graded inclusion of regular VOAs of CFT type let $A=\operatorname{Com}_H(U)$. We now use only the $r_A$ distinct simple constituents of the branching spaces. Write $M^0=A,M^1,\ldots,M^{r_A-1}$ for them.

\begin{theorem}\label{thm:branchorbit}
Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type and $A=\operatorname{Com}_H(U)$. The simple constituents $M^i$ of the branching spaces label an intrinsic nondegenerate braided fusion category $\mathcal N_A$ with balancing $e^{2\pi i L_A(0)}$. Their one-point functions satisfy the conclusions of \cref{thm:regverlinde}, with $N_{ij}^k$ interpreted as the fusion coefficients of $\mathcal N_A$. On labels, contragredience takes $X$ to $A'\boxtimes X^\vee$, where $A'$ is invertible. If $A$ is $C_2$-cofinite, this list exhausts the simple $A$-modules and $\mathcal N_A$ is the braided module category of $A$.
\end{theorem}

In particular \cref{lem:integralties} applies within this list. Indeed, let $p_i$ be the multiplicity of the minimum weight in $M^i$. Then $S^2p=p$ by contragredience. By \cref{thm:kw}, each character has the same exponential growth rate at zero, so no entry of $Sp$ can vanish. All entries are positive by the inversion law.

Before $C_2$-cofiniteness is known we make no assertion here about other weak modules or the full dimensions of the intertwining spaces for $A$.

\begin{proof}
Take $B,a,E$ as in \cref{thm:relativeall}. Write $d=\ord(\sigma|_A)$ and $\mathcal J=\{\mathbf1\}$ or $\{\mathbf1,j\}$ according as $d=1$ or $2$, so $E=\bigoplus_{I\in\mathcal J}I$. Put
\[
           \mathcal N_A=(\mathcal C_B)^0_E,\qquad
           \operatorname{FPdim}\mathcal C_B=d^2\operatorname{FPdim}\mathcal N_A
\]
by \cite[Corollaries 3.30 and 3.32]{DMNO}. We have already identified the simple constituents with the free modules on representatives $X_i$ of the neutral orbits, with $X_0=\mathbf1$. These exhaust the local simples. For $d=2$ each simple receives a nonzero map from a free module as in \eqref{eq:cosfreepair}, which can be local only for positive sign. The product rule is \eqref{eq:reginduce} with $\mathcal C_B$ in place of $\operatorname{Rep}(U)$.

Multiplying the twist of $\mathcal C_B$ by $e^{2\pi i a_0}$ gives another balancing. The latter factor is scalar on each $P_X$ and multiplicative on every channel by the zero-mode commutator. The new balancing is trivial on $E$ by integrality on $A$ and hence descends to local modules by the balancing identity. This gives the asserted operator. Intrinsicness follows from the conjugacy in \cref{thm:relativeall} and \cref{thm:cosrecover}. If $A$ is $C_2$-cofinite, it is regular by \cref{thm:costrace}. Taking the presentation $\C\vac\subseteq A$ now identifies this category with the one in \cref{cor:regcat}.

\emph{Shifting a constituent.}
We verify the input to \eqref{eq:regtrace}. In the notation of \cref{thm:relativeall} take the invertible pair
\[
           y=(H_*^{(x)},U_*^{(x_U)})
       \quad\text{in }\operatorname{Rep}(H_*)^{\rm op}
                           \boxtimes\operatorname{Rep}(U_*) .
\]
Invertibility follows from \cite[Corollary 2.10, Theorem 2.12 and Proposition 2.14]{LiSC}. The shifted copy $B^{(a)}$ occurs at this pair, by restricting the shifted vacuum. Thus the free $K$-module on $y$ is simple and local by the adjunction argument of \cref{thm:relativeall}. It gives an invertible label $L$ of $\mathcal C_B$ with $P_L=B^{(a)}$.

For every $X$ we have $P_X^{(a)}\simeq P_{XL}$. To see this, take an occurrence of $U_*^i\otimes P_X$ in a simple $H_*$-module $W$ and use the creation operator of type $\binom W{W\,H_*}$. Replace its first input $w$ by $\Delta(x,z)w$. This shifts the second module and the target, by the proof of \cite[Proposition 2.9]{LiSC}. On the chosen summand the input operator factors as $\Delta(x_U,z)\otimes\Delta(a,z)$. The powers in these operators are defined on eigenvectors. Indeed a weight-one zero mode with integral semisimple action on the algebra acts semisimply on each simple module by generating from one eigenvector, and the charges are rational by the weights before and after shifting. For $a_0$ use the difference of the commuting actions for $x,x_U$.

On second input $U_*\otimes B$ the resulting operator is therefore the product of the two shifted creation operators. It is nonzero by evaluating at the two vacua and using invertibility of the input change. Its $B$-component belongs to \eqref{eq:localio} since it is a component of an ambient operator as in \eqref{eq:cosio}. This gives the required channel from $X,L$ to the label of $P_X^{(a)}$. Invertibility of $L$ proves the assertion.

\emph{Inversion without a regularity assumption.}
Use the matrix $P$ with rows the indicators of the sets $\{L I X_i\mid I\in\mathcal J\}$. Equation \eqref{eq:regtrace} holds by the same calculation with $B,a,L$ replacing $U,a,K$. On charged insertions both sides vanish and on neutral insertions the bracket gradings match as before. For the $B$-traces use \cref{thm:alllocal}, passing between the geometrically modified traces and the bracket convention by the same change of input as in \eqref{eq:cosmod}.

Here we must prove invariance of the row space directly. For $d=2$ the two labels in each row have equal twists, since the shifted weights on both summands are their original weights plus $\kappa/2$. If the labels are $Y,jY$, the balancing identity gives $\mu_Y=\theta_{jY}/(\theta_j\theta_Y)=-1$ since $\theta_j=-1$. They exhaust this sector since tensoring by $L$ exchanges the two signs. The categorical dimension of $j$ is $-1$ since its self-braiding is the identity and its ribbon twist is $-1$, by the partial trace of the braiding. Thus for monodromy sign $\mu_Z$ the Hopf link formula gives
\[
             S^B_{jY,Z}=-\mu_Z S^B_{Y,Z}.
\]
Adding the rows for $Y,jY$ with $\mu_Y=-1$ gives zero on the positive sector and equal entries on the pairs of the negative sector. This proves invariance under inversion, and equality of twists gives invariance under translation. For $d=1$ invariance is automatic.

Consequently \eqref{eq:regP} holds on the indicated traces. The remainder of the proof of \cref{thm:regverlinde} uses only this restriction, the product rule and the modular representation of the corrected ribbon category. In particular $S_{il}=d S^B_{LX_i,LX_l}$. 

It remains to check that contragredience preserves the list. Squaring inversion dualizes the labels $L I X_i$ in the $i$th row. Removing the factor $L$ from the dual row gives the orbit of $L^{-2}X_i^\vee$. On the other hand, the bracket-weight calculation in the proof of \cref{thm:regverlinde} identifies this transformed row with the complete trace of $(M^i)'$. By \cref{lem:traceweight} these traces cannot agree for inequivalent simple ordinary modules, even if we have to adjoin $(M^i)'$ to the list for the comparison. Thus $(M^i)'$ is the indicated constituent. Taking $i=0$ identifies $A'$ with the orbit of $L^{-2}$.
\end{proof}

\begin{corollary}\label[corollary]{cor:lowbranch}
In the setting of \cref{thm:branchorbit}, $A$ is regular if $\mathcal N_A$ is weakly group-theoretical, if $r_A\le3$, or if $r_A=4$ and $A$ is not self-contragredient. In the non-self-contragredient cases with $r_A\le4$ the fusion group is cyclic of order three or four.
\end{corollary}

\begin{proof}
Weak group-theoreticity passes from $\mathcal N_A$ to $\mathcal C_B$. Indeed for $d=2$ the algebra $E$ is the function algebra of a Tannakian subcategory by its self-braiding. The de-equivariantization is a group extension of its neutral component $\mathcal N_A$, and equivariantizing recovers $\mathcal C_B$ \cite[Proposition 4.56]{DGNO}, \cite[Proposition 4.1]{ENO}. Now \cref{thm:ressmall} gives regularity of $B$. Restore the grading and the possible extension by \cite[Proposition 2.14(2) and Lemma 2.15(2)]{SY}.

If $A$ is self-contragredient then $A=B$ and \cref{thm:ressmall} applies at rank at most three. Otherwise $A'$ is a nonunit invertible of twist one. The double-braiding argument in the converse part of \cref{prop:weakreg} uses only this fact, balancing and nondegeneracy. Hence at rank at most four all labels are invertible. This gives weak group-theoreticity and therefore regularity. Apply \cref{prop:weakreg}, since now $r_A=r(A)$ by \cref{thm:costrace}.
\end{proof}

\begin{theorem}\label{thm:twocoset}
Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type. Suppose $\operatorname{Rep}(H)$ is weakly group-theoretical. Suppose further that, as braided categories,
\[
             \operatorname{Rep}(U)\simeq\mathcal R\boxtimes\mathcal W
\]
where $\mathcal W$ is weakly group-theoretical, and $\mathcal R$ has rank at most three or is the product of two copies of the same pseudo-unitary Fibonacci category. Either factor can be trivial. Then $A=\operatorname{Com}_H(U)$ is regular, and is strongly rational if $H$ is.

Suppose moreover that $U$ itself has two simple modules, has the three simple modules of \eqref{eq:seventhfusion}, or has the product of the two Fibonacci categories just specified. Then $U$ is positive strongly rational. If $H\ne U\otimes A$, there is a braided equivalence
\begin{equation}\label{eq:twocomplement}
         \operatorname{Rep}(A)\simeq
          \operatorname{Rep}(U)^{\rm rev}\boxtimes\operatorname{Rep}(H).
\end{equation}
For strongly rational $H$ this is a ribbon equivalence and $A$ is positive. In particular when $H$ is strongly rational holomorphic the coset realizes the reverse ribbon category in these cases.
\end{theorem}

\begin{proof}
First suppose $H$ strongly rational. It is positive by \cref{thm:unitary}. Thus $U$ is strongly rational with positive categorical dimensions by \cref{cor:unitarycoset}. If $\mathcal R$ is weakly group-theoretical, regularity follows from \cref{thm:ressmall}. Otherwise $\mathcal R$ has the Fibonacci rules, \eqref{eq:seventhfusion} or the two equal Fibonacci factors. In each case every nonunit label has nontrivial twist and generates a subcategory which is not weakly integral. For the product case its square contains a Fibonacci label. The twist assertion follows from \cref{lem:threeorders} and the rank-two twists of order five, using the uniqueness of the ribbon structure on a Fibonacci category.

In \eqref{eq:kernelcos} put $\mathcal T=\operatorname{Rep}(H)^{\rm op}\boxtimes\mathcal W$, so that $K$ belongs to $\mathcal T\boxtimes\mathcal R$. Its intersection with $\mathcal R$ is the unit by trivial twist. By \cite[Theorem 3.6]{DNO}, any nontrivial pairing across the two factors would identify a nontrivial fusion subcategory of $\mathcal R$ with the reverse of a subcategory of the local modules over $K\cap\mathcal T$ in $\mathcal T$. The latter category is weakly group-theoretical by \cite[Proposition 4.1]{ENO}, since it is a fusion subcategory of the category of modules over a connected \'etale algebra, a quotient under the free module functor. This is impossible. Thus $K$ lies entirely in $\mathcal T$. Taking local modules leaves $\mathcal R$ unchanged, since the action and locality equations separate on its isotypic components. The other factor still has positive dimensions by \eqref{eq:localdim}. Apply \cref{thm:ressmall}.

In the second assertion the nonunit twists of $U$ are nontrivial, so $U$ is positive by \eqref{eq:cosmin}. The intersection of $K$ with $\operatorname{Rep}(H)^{\rm op}$ is trivial by the first paragraph of the proof of \cref{thm:branchmirror}. Assume now $H\ne U\otimes A$. The preceding argument gives $K=\mathbf1$ unless $U$ has rank two with invertible nonunit label $i$. In this remaining case $M^{0,i}\ne0$, since otherwise only the vacuum summand $U\otimes A$ would occur. The free module on $(0,i)$ is simple and admits a nonzero map to a local module by \eqref{eq:costyped} and adjunction, hence is local. Thus $(0,i)$ centralizes $K$, excluding $i$ from its support by nondegeneracy. Again $K=\mathbf1$.

For $H\ne U\otimes A$, \cref{thm:cosrecover} now gives \eqref{eq:twocomplement}. To see positivity, both factors have positive categorical dimensions. Every Galois translate of the unit in the weakly integral factor is invertible, since its squared dimensions are integers and the absolute value of the vacuum entry of $S$ is fixed. The product of a Galois translate of the unit with its dual therefore belongs to the first factor. All its nonunit labels have nontrivial twists. Thus \cref{prop:weakint} gives positivity. When $H=U\otimes A$, positivity follows by tensoring any simple $A$-module with $U$. This case is impossible for holomorphic $H$ and nontrivial $\operatorname{Rep}(U)$.

For regular $H$, the simultaneous correction of \cref{thm:relativeall} has $\sigma=1$ on $H$ by \cref{prop:weakreg}, so $H_*,U_*$ have the same braided categories as $H,U$. The preceding argument gives regularity of the coset with corrected grading, hence with the given one by \cite[Proposition 2.14(2)]{SY}. In the second assertion $U$ is already strongly rational by \cref{prop:weakreg}. Thus the correcting state on $U$ is zero by \cref{thm:conformal}. The corrected coset has the same braided category as $A$ by the change of grading in \cref{cor:regcat}, giving the equivalence.
\end{proof}

\subsection{Dimensions in individual weights}\label{sec:branchcoeff}

We give the coefficient form of \cref{thm:kw}, including a uniformity statement when the two ambient algebras vary. The Bessel function here is the usual first term of the Rademacher expansion, cf.\ \cite[(2.12)--(2.14)]{DMMV}. We give the estimate directly since we need the dependence on the coset alone.

\begin{corollary}\label[corollary]{cor:branchcoeff}
For a graded inclusion $U\subseteq H$ of regular VOAs of CFT type suppose $A=\operatorname{Com}_H(U)\ne\C\vac$. Write $b=\delta_A/24>0$. Let $P$ be a nonzero branching space $L_i^j$ or any one of its simple constituents. Set
\[
             u_P=\lim_{y\downarrow0} e^{-2\pi b/y}\chi_P(iy).
\]
This limit is strictly positive. It is $Q_{ji}$ for $L_i^j$, and $(Sm)_P$ for a simple constituent, with $S$ from \cref{thm:branchorbit} and $m_i=\dim M^i_{c(A)/24-b}$.
For $x$ in the translate of $\Z$ of the exponents of $\chi_P$,
\begin{equation}\label{eq:branchcoeff}
    \dim P_{x+c(A)/24}
        = 2\pi u_P\sqrt{b/x}\ I_1(4\pi\sqrt{bx})
                      \left(1+O_r(e^{-\epsilon_r\sqrt{x/b}})\right)
                      \qquad \bigl(x\ge C_r(1+b)^2\bigr).
\end{equation}
Here $I_1$ is the modified Bessel function. The positive constants depend only on an upper bound $r$ for $r_A$, even for a branching space of unbounded length. In particular the leading equivalent is
\[
                   \frac{u_P b^{1/4}}{\sqrt2\,x^{3/4}}e^{4\pi\sqrt{bx}} .
\]

One can also retain the whole polar part. Write $u_P(\beta)$ for the coefficient of $q^{-\beta}$ in $\chi_P(-1/\tau)$, so that $u_P(b)=u_P$. For every $x\ge4b$ in the exponent class of $\chi_P$ we have
\begin{equation}\label{eq:branchpolar}
 \left|\dim P_{x+c(A)/24}-
     2\pi\sum_{0<\beta\le b} u_P(\beta)\sqrt{\beta/x}\,
                                I_1(4\pi\sqrt{\beta x})\right|
            \le u_P\exp\!\big(2\pi\sqrt{bx}+O_r(1+b)\big).
\end{equation}
\end{corollary}

\begin{proof}
If $\delta_A=0$, \cref{thm:kw} gives bounded graded dimension for $A$, hence finite dimension. Translation is injective on positive weights by \eqref{eq:lastlowering}, forcing $A=\C\vac$. For $b>0$ take the column $F$ of simple constituent characters. Its least exponent is $-b$ by \eqref{eq:cosmin}. Inversion and \cref{thm:kw} give $u=Sm>0$, since a vanishing entry would reduce the exponential rate. Each branching space is a finite sum of these constituents on the same translate of $\Z$. Its leading coefficient is their sum with multiplicities by \eqref{eq:kwlimit}. Thus it will suffice to give a relative error bound for each entry of $F$.

We record the two uniform estimates needed below. The exponents belong to $\lambda\Z$ for some $\lambda>0$ depending only on $r$, by \cref{thm:branchorbit,lem:twistlevel}. For example, one may take $\lambda=1/L(r)$ in the notation of \cref{lem:twistlevel}. In particular $b\ge\lambda$. For $v\ge1/2$ we have
\begin{equation}\label{eq:branchuniform}
 \|F(iv)\|\le \exp\!\big(2\pi bv+O_r(v+b/v)\big),
          \qquad \min_P u_P\ge\exp\!\big(-O_r(\sqrt{1+b})\big).
\end{equation}
For the first inequality use \eqref{eq:regtrace} in the proof of \cref{thm:branchorbit}. Each entry is a sum of at most two characters of the corrected coset $B$ of rank at most $4r$. Its effective charge difference is $24b$. As in \cref{thm:cosfinite}, \eqref{eq:localtemp} applies there with the constant in the linear term bounded in terms of $r$, by \eqref{eq:minweight} and the bound $D(4r)$ for the Frobenius--Perron dimension. Here $t=2\pi v$ in \eqref{eq:localtemp}. Restoring the character normalization contributes the factor $\exp(2\pi v c(B)/24)$, at most $\exp(2\pi bv)$. This proves the first inequality. Taking $v=\sqrt{1+b}$ bounds the coefficient column at $q^{-\beta}$, for $0<\beta\le b$, by
\begin{equation}\label{eq:branchpolarsize}
             \exp\!\big(O_r((1+b-\beta)\sqrt{1+b})\big).
\end{equation}
This also bounds $|u_P(\beta)|$ by unitarity. In particular $m_P\le\exp(O_r(\sqrt{1+b}))$. There are only finitely many possibilities for $S$ at bounded $r$, by the ribbon category of $B$, rank finiteness and the formula for $S$ in \cref{thm:branchorbit}. Its entries are algebraic. Clear a common denominator and take norms of the nonzero entries of $Sm$ to obtain the second inequality.

To prove \eqref{eq:branchpolar}, set $y=\tfrac12\sqrt{b/x}\le1/4$ and integrate $F_P(\tau)e^{-2\pi i x\tau}$ on $\tau=t+iy$ for $-1/2\le t\le1/2$. On $|t|\ge\sqrt3\,y$ the height $v$ in the standard fundamental domain is at most $1/(4y)$. Indeed $|c\tau+d|^2\ge4y^2$ for every primitive bottom row, by considering $|c|=0,1$ and $|c|\ge2$. By unitarity and nonnegativity of the coefficients,
\[
      \|F(\tau)\|\le\|F(iv)\|\le e^{2\pi b(v-1/2)}\|F(i/2)\|.
\]
Since $b/(4y)+xy=\sqrt{bx}$, the integral over this part has the required bound by \eqref{eq:branchuniform}.

On $|t|\le\sqrt3\,y$ write $F(\tau)=S F(-1/\tau)$. Thus the coefficient of $e^{2\pi i\beta/\tau}$ in the $P$-entry is $u_P(\beta)$. The height $\Im(-1/\tau)$ is at least $1/(4y)\ge1$. The nonpolar part of $F(-1/\tau)$ has norm at most $\|F(i/2)\|$. For each polar term integrate $e^{2\pi i(\beta/\tau-x\tau)}$ by closing the segment clockwise along the lower arc of $|\tau|=2y$. On the arc the modulus is at most
\[
              e^{2\pi y(\beta/(4y^2)+x)}\le e^{2\pi\sqrt{bx}}.
\]
The sum of the absolute polar coefficients is at most $\sqrt r\,\|F(i/2)\|$ by nonnegativity before inversion. Multiplying the residues at zero by $-2\pi i$ for the clockwise orientation gives exactly the Bessel terms in \eqref{eq:branchpolar}, by $I_1(2z)=\sum_{k\ge0}z^{2k+1}/(k!(k+1)!)$. This proves the estimate for a simple constituent.

Finally $I_1(z)\sim e^z/\sqrt{2\pi z}$ on the positive real axis. Put $w=\sqrt{x/b}$. For $\beta<b$ the loss in the exponent compared with the term at $b$ is
\[
            4\pi(\sqrt{bx}-\sqrt{\beta x})\ge2\pi(b-\beta)w .
\]
Since $b-\beta\ge\lambda$ and $w\ge\sqrt{C_r}\sqrt{1+b}$, increasing $C_r$ absorbs \eqref{eq:branchpolarsize} and $1/u_P$ into half this loss. The remaining exponential bounds sum geometrically to $O_r(e^{-\epsilon_r w})$. The error in \eqref{eq:branchpolar} divided by the leading Bessel term satisfies the same estimate since $b\ge\lambda$. This proves \eqref{eq:branchcoeff}, and summation proves both formulas for the full branching spaces.
\end{proof}

\subsection{Detecting the summands and computing the coset}

Write $b(V)$ for the number of distinct lowest weights modulo $\Z$ of a regular VOA $V$ of CFT type.

\begin{proposition}\label[proposition]{prop:branch}
Let $U\subseteq H$ be a graded inclusion of regular VOAs of CFT type and use \eqref{eq:cosdec}. Put
\[
       \delta=c_{\rm eff}(H)-c_{\rm eff}(U),\qquad
       d=\min\{r(U)r(H),\, (b(U)b(H))^3\}.
\]
Then $\delta\ge0$. Each nonzero $L_i^j$ contains a vector of weight at most
\begin{equation}\label{eq:branch}
          h_{\min}(H)-h_{\min}(U)+d\delta/24+d(d-1)/12 .
\end{equation}
If $A$ is regular, then
\[
 c_{\rm eff}(A)=\delta,\qquad b(A)\le b(U)b(H),\qquad
 F(A)\le F(U)F(H).
\]
Equality in the last bound is equivalent to a braided equivalence $\operatorname{Rep}(A)\simeq\operatorname{Rep}(U)^{\rm rev}\boxtimes\operatorname{Rep}(H)$. If the categories of both $U$ and $H$ are weakly group-theoretical, or both solvable, the category of $A$ has the same property.
\end{proposition}

\begin{proof}
By \cref{thm:costrace} the minimum exponent of the column of all branching functions $Z(\vac)$ is $-\delta/24$. It cannot be positive since the column is modular of weight zero for a congruence subgroup. Its translation matrix has at most $b(U)b(H)$ eigenvalues. As in \eqref{eq:fourunip}, each entry has a space of translates of dimension at most $d$. Thus \eqref{eq:levelval} gives \eqref{eq:branch}. When $A$ is regular, all its simples occur in the $L_i^j$ and every weight there is congruent to $h_{H^j}-h_{U^i}$ modulo $\Z$. This proves the first two assertions on $A$.

Use the reversal theorem of Davydov, Nikshych and Ostrik \cite[Theorem 3.14]{DNO}. Indeed $H$ is a connected \'etale algebra in $\operatorname{Rep}(A)\boxtimes\operatorname{Rep}(U)$ with local modules $\operatorname{Rep}(H)$, by the proof of \cref{prop:interregular}. Its intersection with the first factor is the unit, because $L_0^0=A$. Thus there is a connected \'etale algebra $B$ in $\mathcal D=\operatorname{Rep}(U)\boxtimes\operatorname{Rep}(H)^{\rm rev}$ with
\[
      \mathcal D^0_B\simeq\operatorname{Rep}(A)^{\rm rev},\qquad
       F(A)=F(U)F(H)/\operatorname{FPdim}(B)^2 ,
\]
using \cite[Corollary 3.32]{DMNO}. Equality in the bound holds precisely for $B=\mathbf1$, giving the stated equivalence. Its converse follows by taking dimensions. The free module functor $\mathcal D\to\mathcal D_B$ is a surjective tensor functor and the local modules form a fusion subcategory. The permanence assertions follow by \cite[Propositions 4.1 and 4.5]{ENO}.
\end{proof}

\begin{corollary}\label[corollary]{cor:coslist}
Given an integer $D\ge1$, one can list up to isomorphism all graded inclusions $U\subseteq H$ of regular VOAs of CFT type with $\dim R_U,\dim R_H\le D$. For each inclusion one can determine which $L_i^j$ occur and test the hypotheses of \cref{thm:smallcoset,thm:solvcoset,thm:twocoset}. Whenever one of these theorems applies one can compute the coset, with all the data of \cref{thm:arithmetic,thm:algcat}, and the decompositions of all the $H^j$ into simple $U\otimes A$-modules.

For $U,H$ both having weakly group-theoretical module categories we can instead use upper bounds on $c_{\rm eff}(H), b(U),b(H)$.
\end{corollary}

\begin{proof}
Use \cref{thm:arithmetic}, or \cref{thm:wgt} with $c_{\rm eff}(U)\le c_{\rm eff}(H)$ in the second case. Apply \cref{thm:embedding} and the orbit computation of \cref{thm:extlist}, omitting the constraint on the conformal vector. To find $(L_i^j)_s$, use the simple top of $U^i$ in weight $s+h_{U^i}$ of $H^j$. As in \cref{thm:extlist} impose the negative degree and zero-mode conditions for the strong generators of $U$. The $U$-mode degrees are the ambient degrees, so only finitely many negative degrees can contribute. The argument in each $U$-summand gives the same characterization of the tops even when the multiplicity spaces are infinite. This calculates each space by linear algebra, and \eqref{eq:branch} gives a stopping rule.

For \cref{thm:solvcoset} use \cref{lem:passsolv} on the fusion subcategory generated by the labels with $L_i^0\ne0$. Test for transparent Tannakian subcategories by enumerating fusion subcategories, checking double braidings and testing braided equivalence with $\operatorname{Rep}(G)$ over the algebraic numbers. The group order is the Frobenius--Perron dimension of the candidate, so a noninteger excludes it. For a given order enumerate finite multiplication tables. The equivalence equations are the tensor and braid equations in \cref{thm:algcat}.

To test solvability pass to the neutral component of the universal grading when this reduces the dimension. It is generated by the products of simple objects with their duals \cite[Proposition 2.3]{DGNO}. Solvability is equivalent for these two categories since the grading group is abelian. Otherwise, unless the category is trivial, the half-braiding argument in \cref{thm:solvcoset} shows that solvability requires a transparent cyclic Tannakian subcategory of prime order. This argument needs no ribbon structure. If one exists, solvability is equivalent to that of the de-equivariantization by \cite[Theorem 4.18]{DGNO} and \cite[Proposition 4.5]{ENO}.

For either test transport the function algebra by the chosen equivalence. Split the free modules on simples by primitive idempotents of their endomorphism algebras, computed by the module equations. They contain all simples since every module is a quotient of a free one. Compute the relative tensor products by coequalizing the two actions, and the associator and braiding by passing the original ones to the quotients. These are finite linear algebra or polynomial equations, as are identifying equivalent summands and choosing decomposition maps. Each recursion decreases the dimension by a factor of at least two.

To test \cref{thm:twocoset}, enumerate the fusion subcategories of the indicated ranks and rules in $\operatorname{Rep}(U)$. Check nondegeneracy and compute their centralizers by double braiding. The product with the centralizer exhausts the category by \cite[Theorem 3.13]{DGNO}. For two equal Fibonacci factors one checks that the two simple Fibonacci labels centralize one another, generate the indicated subcategory and have equivalent braided categories of the specified type by \cite[Theorem 16]{DB}.
For the nondegenerate centralizer $\mathcal W$ use the categorical part of \cref{prop:wgtcover}. Choose a maximal Tannakian subcategory of $\mathcal W\boxtimes\mathcal W$ by the finite tests above, here without requiring transparency. Compute the local modules over its function algebra and test whether they are pointed. If $\mathcal W$ is weakly group-theoretical, pointedness follows from the core and Witt class argument in that proof. Conversely a pointed neutral component gives a weakly group-theoretical de-equivariantization by the faithful grading, and then the same holds for its equivariantization and the subcategory $\mathcal W$ by \cite[Proposition 4.56]{DGNO} and \cite[Proposition 4.1]{ENO}. This test needs no VOA realizing the centralizer.

All other tests use the charges, the fusion rules and \cref{thm:wgt}. Compute the coset in each weight by the kernel formula \cite[(2.6)]{McMirror} and compute its $C_2$-dimension by the gap and determinant tests in the proof of \cref{cor:actionlist}. These tests need only $C_2$-cofiniteness and the products in each requested weight. Identify the coset on the resulting list of \cref{thm:arithmetic} by \cref{cor:fulltrunc}. The top calculation with $U\otimes A$ in place of $U$ now gives the last assertion, since the inclusion is conformal.
\end{proof}

\begin{corollary}\label[corollary]{cor:coscandidates}
\begin{enumerate}
\item In \cref{cor:coslist} one can list up to VOA isomorphism all cosets for strongly rational $H$. One can compute over a common number field their graded spaces and all products in any specified weights, together with the modules and the fields in \cref{thm:cosrecover}\textup{(1)}.
\item Fix a strongly rational $U$ given on a list of \cref{thm:arithmetic}. Given a nonnegative rational $C$ and an integer $r\ge1$, one can compute a finite list of pairwise nonisomorphic simple self-contragredient VOAs of CFT type with the same output as in \textup{(1)}. Its $C_2$-cofinite members are precisely the positive strongly rational VOAs $V$ of charge at most $C$ with
\begin{equation}\label{eq:reversecandidates}
       \operatorname{Rep}(V)\simeq
          \operatorname{Rep}(U)^{\rm rev}\boxtimes\mathcal W,
       \qquad \mathcal W\text{ weakly group-theoretical of rank at most }r
\end{equation}
as ribbon categories. One may prescribe the charge and a given $\mathcal W$ over the algebraic numbers. For $r=1$ this gives a computable upper bound on the number of positive members of each reverse bulk genus and a common number field for their models. If $\operatorname{Rep}(U)$ is unitarizable as a fusion category, the bound covers the entire reverse bulk genus.
\end{enumerate}
These algorithms terminate without a regularity test for the cosets. They do not decide in general which entries are $C_2$-cofinite.
\end{corollary}

\begin{proof}
For \textup{(1)}, compute the inclusions and the actions by restriction. For each coefficient in \eqref{eq:cosio} one can select finitely many coordinates of the $U$-fields of full rank by searching in increasing weights, since they form a basis. This calculates the coefficient by linear algebra from the $H$-fields. Work over the field of these coefficients and of the inclusion. Use $c(A)=c(H)-c(U)$ to bound the charges on this finite list. By \eqref{eq:brank} an integer $R\ge2$ bounding the products $F(H)F(U)$ suffices for both rank and Frobenius--Perron dimension, without computing $K$. Compare the data in \cref{thm:cosrecover} by polynomial equations with inverse matrices adjoined.

To separate the $P_X$ over a number field there is no need to compute a change from analytic to algebraic fusion bases. Use the simultaneous algebra of the action blocks on all $M^x$ through weight $b$ in \eqref{eq:barecut}. The spanning assertion used in Step~1 of \cref{thm:barerecover} identifies it with the direct sum of the matrix algebras on the distinct $P_X$ through $b$, with repetitions in its representation given by \eqref{eq:costyped}. Compute matrix units over a finite number field extension, separating the weight projections. Choose a basis of each multiplicity space at a lowest matrix unit in each $M^x$. Images of a chosen vector under single mode blocks give its copy of $P_X$ in each later weight. Use the bound $B(a)$ of that step for $a\ge b$ large enough to include the target weight. Thus all copies are computed in compatible bases over the same field.

The components of \eqref{eq:cosio} between these copies span the images of \eqref{eq:localio}. Indeed a nonzero morphism from $X\boxtimes_K Y$ to $Z$ remains nonzero on precomposing with the quotient and taking some simple source and target components in $\mathcal D$. Dualizing gives the spanning assertion. Use \eqref{eq:onepairio} to select a basis in a bounded range and use the same combinations in all weights. This proves the field assertion.

For \textup{(2)}, list the strongly rational $H$ with weakly group-theoretical category, charge at most $C+c(U)$ and rank at most $r$ by \cref{thm:wgt}, using the empty list if the charge bound is negative. Impose any prescribed category or charge on this list, adding $c(U)$ to the prescribed charge. Use \textup{(1)} for the inclusions of the given $U$ in these $H$, retaining only those satisfying \eqref{eq:cospos} before removing repetitions. This is a finite test by \eqref{eq:cosmin} and the calculation of each multiplicity space. For a $C_2$-cofinite entry, \cref{thm:cosrecover}\textup{(3)} and \eqref{eq:cospos} give positivity and \eqref{eq:reversecandidates} with $\mathcal W=\operatorname{Rep}(H)$.

Conversely let $V$ satisfy the stated conditions. The simple objects of $\operatorname{Rep}(U)$ have positive categorical dimensions by the equivalence, so their lowest weights are nonnegative by \cref{lem:positive}. Glue the two reverse factors of $U\otimes V$ as in \cref{thm:reverse}. Every nonunit pair has strictly positive total lowest weight. The resulting strongly rational extension $H$ has category $\mathcal W$ by the local module calculation in \cref{thm:twocoset}. More precisely its simples are the local inductions from the unit on the paired factors and a label $a$ on $\mathcal W$. Indeed the diagonal algebra has trivial local category on the paired factors, and leaves the last factor unchanged. Restricting the free module gives
\[
                    H^a=\bigoplus_i U^i\otimes V^{i^\vee,a}
\]
in the labeling of \eqref{eq:reversecandidates}. Thus $A=V$ and \eqref{eq:cospos} holds. This proves exhaustion. For $r=1$ and unitarizable $\operatorname{Rep}(U)$ use \cref{thm:unitary}. In any case a search for \eqref{eq:finitegap} recognizes each $C_2$-cofinite entry eventually.
\end{proof}

\section{Factors with two or three simple objects}\label{sec:products}

For a strongly rational VOA with a product of non-pseudo-unitary Fibonacci categories and a pseudo-unitary complement, we treat the two possible twists of a Fibonacci generator separately. Factors of twist $e^{-2\pi i/5}$ split off as Yang--Lee VOAs. For twist $e^{2\pi i/5}$ we instead find a simple current extension encoded by an even binary code (\cref{thm:fibpower}). We determine the charges and the algebras of least charge for pure products in \cref{cor:fibpure}, and then turn to the classification algorithm in \cref{thm:fiblist}.

We first allow a pseudo-unitary complement for the non-pseudo-unitary Fibonacci factors. For positivity of the remaining VOA and for the three-object factors we will use the more specific hypothesis
\begin{equation}\label{eq:complementhyp}
       \mathcal D\simeq\mathcal U\boxtimes\mathcal W ,
\end{equation}
where $\mathcal U$ is braided equivalent to a unitary braided fusion category and has no nontrivial invertible simple objects, and $\mathcal W$ is weakly integral. All equivalences of products here are braided. In particular one may take $\mathcal U$ trivial. The point of the restriction on invertibles is that a simple current of $\mathcal D$ then belongs to $\mathcal W$.

\begin{lemma}\label[lemma]{lem:unitaryfactor}
Let $H$ be strongly rational with $\operatorname{Rep}(H)\simeq\mathcal U\boxtimes\mathcal W$, where $\mathcal U$ is unitary up to braided equivalence and $\mathcal W$ is weakly integral. Then $H$ is positive. Here $\mathcal U$ may have nontrivial invertible objects.
\end{lemma}

\begin{proof}
The two factors are nondegenerate and pseudo-unitary, hence so is their product. Equip them with the induced ribbon structures. By \cref{prop:weakint} the dimensions are positive, and we need only consider summands of $aa^\vee$ for Galois translates $a$ of the unit. In the product the Galois action on columns of fusion eigenvalues is componentwise, by restriction to either factor. In $\mathcal W$ the translate of the unit is invertible since the square of the vacuum entry is rational, as in the last paragraph of the proof of \cref{prop:weakint}. Thus $aa^\vee$ belongs to $\mathcal U$. Every nonvacuum simple there has positive lowest weight by \cref{thm:unitary}.
\end{proof}

We will use unitarity for the subcategories on the even labels of $L_k(\mathfrak{sl}_2)$, $k$ odd. The affine module category is unitary by \cite[Theorem 8.4]{GuiII}. These subcategories are nondegenerate, since the order-two current of label $k$ has twist $\pm i$ and precisely the even labels in its centralizer. They have no nontrivial invertibles by the fusion rules \cite[Section 5.1]{DB}. The reverse braiding is again unitary. The cases $k=3,5$ give the two sets of fusion rules below.

\subsection{Recognizing the \texorpdfstring{$(3,5)$}{(3,5)} model at weight \texorpdfstring{$1/5$}{1/5}}\label{sec:fiborder}

A Fibonacci category has simple labels $\mathbf1,X$ with $X^2=\mathbf1+X$. The twist distinguishes the four braided possibilities \cite[Theorem 16 and Sections 5.1--5.2]{DB}. The two with $h_X\equiv\pm2/5\bmod\Z$ are unitary up to braided equivalence by the level-three example above. Write $\mathcal F_-,\mathcal F_+$ for the other two, with $h_X\equiv-1/5,1/5$ respectively. The ribbon structure on each is unique by the fusion rule.

Put
\[
            Y=L(-22/5,0),\qquad U=L(-3/5,0).
\]
The category of $Y$ is $\mathcal F_-$. The category of $U$ is $\mathcal F_+\boxtimes\mathcal J$, with $\mathcal J$ generated by the order-two current $J$ of weight $3/4$. Write $Z$ for the simple $U$-module of weight $1/5$. Then $K=JZ$ has weight $-1/20$ \cite[Section 5.2]{DB}. The categorical dimension of $J$ is $-1$. Indeed the positive column is indexed by $K$ by \cref{lem:minprimary}, and $J$ has monodromy $-1$ with $K$.

\begin{theorem}\label{thm:fibrecognize}
Let $V$ be strongly rational. Let $X$ be a simple module with $X^2=\mathbf1+X$ and $h_X=1/5$. Then $X_{1/5}$ is a line determining a graded copy of $U=L(-3/5,0)$ in $V$. Its commutant $A$ is strongly rational and either
\begin{equation}\label{eq:plusstep}
     V=U\otimes A\qquad\text{or}\qquad
     V=(U\otimes A)\oplus(J\otimes N),
\end{equation}
where $N$ is an order-two simple current of $A$ of twist $i$. The module $X$ is induced from $Z\otimes A$.

If $\mathcal D$ is the centralizer of $X$ in $\operatorname{Rep}(V)$, in the two cases respectively
\[
      \mathcal D\simeq\mathcal J\boxtimes\operatorname{Rep}(A),
           \qquad
      \operatorname{Rep}(A)\simeq\langle N\rangle\boxtimes\mathcal D .
\]
\end{theorem}

In \cref{thm:yanglee}\textup{(2)} a negative module supplied a relation at level two. Here the input has positive weight. We will obtain a relation at level three by examining the odd coefficients after the leading powers have been removed from the two products of $X$ with itself.

\begin{proof}
\emph{Step 1. The lowest space.}
Put $h=1/5$ and $P=X_h$. For four inputs from $P$ the sum of the six lower bounds on the intermediate weights in \cref{lem:pairchannels} can increase by at most
\[
                          1+8h-3h=2
\]
for a nonzero column. The lowest product $P\otimes P\to P$ is nonzero. Otherwise each of the three channels through $X$ would gain at least one, while the vacuum pairing makes some column nonzero.

Both this product and the nondegenerate vacuum pairing are symmetric. Indeed the exchange scalars on the two one-dimensional spaces of operators are those in the $(3,5)$ model by the braided classification. The leading powers in skew symmetry are the same since the weights agree. In that model the two leading maps are also nonzero by the preceding argument, and the lowest space is a line.

The weight-one term in the vacuum product gives an injection
\[
                            \bigwedge^2 P\longrightarrow V_1 .
\]
In fact for a tensor in the kernel used at $z,0$, the leading terms in both channels vanish by symmetry. The weight-one vacuum term also vanishes by the kernel condition. This raises the sum of the orders at zero by at least three, exceeding the allowance of two. Thus the whole column is zero for any two outside vectors from $P$. The vacuum contraction at one then pairs the tensor to zero against every pair, proving injectivity.

The transpose of this injection identifies the image of the zero modes of $V_1$ with $\mathfrak{so}(P)$. Indeed applying $v_1$ for $v\in V_1$ to the weight-one term gives the vacuum pairing with $v_0$ applied to the first input, by the commutator. The form on $V_1$ is nondegenerate and the zero modes preserve the vacuum pairing. They also preserve the symmetric product to $P$. If $\dim P\ge2$, complete a nonisotropic $x$ to an orthogonal basis. Simultaneously changing the signs of $x$ and one other basis vector is a rotation, hence fixes the square of $x$. The common fixed space of these rotations is zero. Thus $x^2=0$ on a dense set and polarization contradicts the nonzero product.

\emph{Step 2. The level-three relation.}
Take $0\ne x\in P$ and use \eqref{eq:ylb} for the vacuum product. Normalize the other product by
\[
          \mathcal I(x,z)x=z^{-h}\sum_{n\ge0} w_n z^n,\qquad w_0=x.
\]
Skew symmetry gives $w_1,w_3\in TX$. For $r=1,3$ the $X$-channel gains one in each expansion in \eqref{eq:translatetest}. Indeed the leading vector is $x$, whose product with the remaining $x$ gives $w_r$ in the test weight. The test functional kills this translate. Thus $\delta_X+2r=2+2r<6+3$ and
\[
                 B_0x\in T X_h,\qquad B_{-2}x\in T X_{h+2}.
\]

Write $B_1x=\alpha x$. Applying $L(1)$ to the two translates gives
\[
    B_0x=(\alpha/h)Tx,\qquad
    B_{-2}x=a T B_{-1}x+b T^3x,\qquad
    a=\frac2{h+2},\quad b=-\frac{a\alpha}{2h(h+1)} .
\]
Indeed $L(1)$ is injective on translates by \eqref{eq:lastlowering} since $2h\notin\Z$, and these expressions have images $2\alpha x$ and $4 B_{-1}x$. Applying $L(2)$ to the second identity gives
\[
             5\alpha/h=a(4\alpha+h+9\alpha/h)+b(18h+6),
                         \qquad \alpha=-2/15 .
\]
As in \eqref{eq:ylward}, $e=(h/\alpha) B$ is a Virasoro vector of charge $2h^2/\alpha=-3/5$. Indeed only $e_0x=Tx$ and $e_1x=h x$ enter that commutator. The modes $E(n)=e_{n+1}$ commute with all $L(m)-E(m)$. The second identity becomes
\begin{equation}\label{eq:levelthree}
               E(-3)x=\tfrac{10}{11}T E(-2)x-\tfrac{25}{66}T^3x .
\end{equation}

\emph{Step 3. Simplicity.}
Take a nonzero $E$-primary $y$ of $E(0)$-weight $\beta$, homogeneous in a simple $V$-module. For any nonzero intertwining operator with first input label $X$, second the label of $y$ and simple output, write
\[
                \mathcal Y(x,z)y=z^u(y'+O(z)),\qquad y'\ne0 .
\]
Nonvanishing and primarity of $y'$ of $E(0)$-weight $h+\beta+u$ follow as in Step~3 of \cref{thm:virnegative}. For inputs $E(-2)x,E(-3)x$ the coefficients at $u-2,u-3$ are $(\beta-u)y'$ and $(u-2\beta)y'$. Indeed in \eqref{eq:degiterate} use the iterate on the right. For $E(-3)$ the two terms with negative powers are $-z^{-2}(E(-1)-\partial_z)$ and $-2z^{-3}\beta$ on the series. Thus \eqref{eq:levelthree} gives
\[
 u-2\beta=\tfrac{10}{11}(u-2)(\beta-u)-\tfrac{25}{66}u(u-1)(u-2),
 \qquad (5u+1)(5u^2-4u-12\beta)=0 .
\]

If the generated subalgebra were the universal vacuum module, take its singular vector of weight eight \cite[Theorem 4.2.1(iii)]{GKvac}. For $\beta=8$ the roots are $-4,-1/5,24/5$. The product into $X$ has integral powers, forcing $u=-4$. This gives an $E$-primary $y'$ of ordinary and $E(0)$-weight $21/5$. Now the roots are $-14/5,-1/5,18/5$. By the ordinary weights, the product of $x,y'$ into $V$ starts at exponent $18/5$ and that into $X$ at $-1/5$. Thus the intermediate weights are at least $8,21/5$ in this pairing. Take $x,x,y'$ at the finite points with a functional of weight $21/5$ nonzero on $y'$ at infinity. The vacuum term at one is nonzero. But the left side of \eqref{eq:NStotal} is at least
\[
                1/5+2(8+21/5)-4(1/5+21/5)=7>1 .
\]
This contradiction proves simplicity as in Step~6 of \cref{thm:virnegative}.

\emph{Step 4. The commutant.}
For an $E$-primary in $V$ the exponent into $X$ is integral. For $\beta=0,3/4$ the quadratics above have integral roots $0,-1$, respectively. For $\beta=1/5,-1/20$ neither the quadratic nor the linear factor has an integral root. Thus only $U,J$ occur. The commutant $A$ is strongly rational by \cref{thm:solvcoset}. If $J$ occurs, the sign on its summands defines an involution with fixed algebra $U\otimes A$. By the fixed-point calculation of \cref{thm:index} the odd part is a single order-two current $J\otimes N$. The integral grading gives $\theta_N=i$.

Since $(T-E(-1))x=0$, the multiplicity space of $Z$ in $X$ contains the vacuum module of $A$ by \eqref{eq:vactrans}. The free module on $Z\otimes A$ is local since $Z$ centralizes $J$, and simple by free-module adjunction since $JZ\ne Z$. Hence it is $X$.

The centralizer assertion is immediate for the tensor product. Otherwise $N$ generates a nondegenerate pointed subcategory by its twist. Split it off by \cite[Theorem 3.13]{DGNO}. The local modules on $\mathcal J\boxtimes\langle N\rangle$ for the order-two extension have dimension one as a category by \cite[Corollary 3.32]{DMNO}. Thus the centralizer of $N$ in $\operatorname{Rep}(A)$ is identified with $\mathcal D$ by $D\mapsto\operatorname{Ind}(U\otimes D)$.
\end{proof}

\subsection{Products of Fibonacci categories}\label{sec:fibpower}

We now determine the effect of arbitrarily many factors of the two non-pseudo-unitary types. For $S\subseteq\{1,\ldots,p\}$ write $J_S$ for the simple current of $U^{\otimes p}$ equal to $J$ in the indicated positions and the vacuum elsewhere. Use symmetric difference as addition of subsets, so a subgroup is a binary linear code. The weight $|S|$ of a word is its cardinality. The code is even if all these weights are even.

\begin{theorem}\label{thm:fibpower}
Let $V$ be strongly rational with
\begin{equation}\label{eq:manyfib}
   \operatorname{Rep}(V)\simeq
    \mathcal F_-^{\boxtimes m}\boxtimes\mathcal F_+^{\boxtimes p}
                  \boxtimes\mathcal D
\end{equation}
where $m,p$ are nonnegative integers and $\mathcal D$ is pseudo-unitary. Then
\begin{equation}\label{eq:fibcode}
    V=Y^{\otimes m}\otimes W,\qquad
    W=\bigoplus_{S\in C} J_S\otimes N_S
        \ \supseteq\ U^{\otimes p}\otimes A .
\end{equation}
Here $A$ is strongly rational with pseudo-unitary module category, $C$ is an even code of length $p$, and $S\mapsto N_S$ is a homomorphism into the simple currents of $A$ with
\begin{equation}\label{eq:wordtwist}
                         \theta_{N_S}=i^{|S|}.
\end{equation}
Conversely each such choice of $m,p,A,C$ and the $N_S$ gives a strongly rational VOA with \eqref{eq:manyfib} for a pseudo-unitary complement $\mathcal D$, namely the centralizer of the displayed Fibonacci factors. Two choices give isomorphic VOAs exactly when $m,p$ agree and the remaining data agree up to a permutation of the $p$ positions and an isomorphism of $A$ carrying the indicated modules to one another.

Write $X_i$ for the label nontrivial only in Fibonacci position $i$. Its lowest space is a line, of weight $-1/5$ or $1/5$ according to the sign. Furthermore
\begin{equation}\label{eq:fibcount}
       h_{\min}(V)=-m/5-p/20,\qquad
       c_{\rm eff}(V)=2m/5+3p/5+c(A).
\end{equation}
With $d=\dim_{\mathbb F_2}C$ and the induced ribbon structures,
\begin{equation}\label{eq:fibstable}
    \mathcal D\boxtimes(\mathcal J^{\rm rev})^{\boxtimes d}
         \simeq\mathcal J^{\boxtimes(p-d)}\boxtimes\operatorname{Rep}(A).
\end{equation}
If $\mathcal D$ satisfies \eqref{eq:complementhyp}, so does $\operatorname{Rep}(A)$, with the same $\mathcal U$, and conversely. The weakly group-theoretical property of $\mathcal W$ is preserved in both directions. Under \eqref{eq:complementhyp}, the minimum in \eqref{eq:fibcount} occurs in a unique simple module and its lowest space is a line.
\end{theorem}

The proof has three parts. We first construct and analyze the extensions. We then use the description of their weight-two spaces to rule out larger lowest weights. Finally we recover the defining data from the VOA.

\begin{proof}[Proof of \cref{thm:fibpower}, construction and invariants]
\emph{The extension.}
First consider any simple extension $W$ of CFT type with the indicated conformal subalgebra, supported on the $J_S$ on the first side and with multiplicity space $A$ at $S=\varnothing$. Its support is a subgroup by \eqref{eq:Winject}. Its characters act by automorphisms, with fixed algebra $U^{\otimes p}\otimes A$. By \cref{thm:index} and its fixed-point proof each component is a single simple current and their products give the group law. This gives the homomorphism and the integral grading gives \eqref{eq:wordtwist}. Each extending current has trivial self-braiding by commutativity and nonvanishing of the product. Thus its categorical dimension is one by \cite[Corollary 2.8]{CKL}. Since $J$ has dimension $-1$ and $A$ has positive dimensions by \cref{prop:weakint}, $C$ is even.

Conversely the conditions make the extending currents a pointed subcategory with trivial self-braidings by the same formula. It is Tannakian by the classification of braided pointed categories \cite[Proposition 2.41]{DGNO}. Its regular algebra gives the extension by \cite[Theorem 3.2]{HKL}. The algebra is simple as a module over itself. All nonempty words give positive integral weights since $|S|\ge2$ and $h_{\min}(A)=0$. Hence $W$ is of CFT type and strongly rational by \cref{prop:interregular} and \cite[Theorem 4.10]{CMSY}. It is unique over the subalgebra. Indeed two multiplications differ by a symmetric scalar $2$-cocycle on $C$, hence by a coboundary. In the corresponding abelian extension by $\C^\times$ one can normalize lifts of a basis to have order two.

\emph{The category.}
The algebra is supported on $\mathcal J^{\boxtimes p}\boxtimes\operatorname{Rep}(A)$, so the $\mathcal F_+$ factors are unchanged by taking local modules, by the separation of isotypic components in the proof of \cref{thm:twocoset}. The simple label in position $j$ is induced from $Z$ there and the vacuum elsewhere. It has lowest space the original line at $1/5$. Indeed any other summand has at least one $J$ outside $j$, and replacing $Z$ by $K$ at $j$ can lower the weight by only $1/4$.

To compute the remaining category, remove the first position and restrict to the subcode with that entry zero. The resulting extension $W'$ with $p-1$ positions is strongly rational by the construction. If all words have first entry zero then $W=U\otimes W'$. Otherwise $W$ is an order-two extension of $U\otimes W'$ by $J\otimes N$, by the sign on the first position and \cref{thm:index}. In this case $N$ has twist $i$ and dimension $-1$, hence generates $\mathcal J^{\rm rev}$ by the pointed classification. It belongs to the complement of all the Fibonacci factors of $W'$ since they have no nontrivial invertibles. By the local module calculation of \cref{thm:fibrecognize} we have removed this pointed factor. There are $d$ such removals and $p-d$ tensor products. This proves \eqref{eq:fibstable}, including pseudo-unitarity of $\mathcal D$ since the operation at each step adds or removes a pointed factor.

In either direction a pointed factor to be removed in \eqref{eq:complementhyp} lies in $\mathcal W$. Its centralizer there is weakly integral by the product decomposition. The assertion on weakly group-theoretical categories follows by \cite[Proposition 4.1]{ENO}. In this case $A$ is positive by \cref{lem:unitaryfactor}.

\emph{Lowest weights.}
The effective charge is unchanged by the extension by \cref{prop:interregular}. This proves \eqref{eq:fibcount} from the two minimal models and \cref{prop:weakint}. If $A$ is positive, the unique minimum before extending $U^{\otimes p}\otimes A$ occurs in $K^{\otimes p}\otimes A$, on a line. This module has trivial monodromy with every extending current since $C$ is even. Its orbit is free since $JK=Z$. It therefore induces a simple local module by adjunction. Any module attaining the minimum must have this summand upon restriction and the summand occurs just once in the induced module. Tensoring with $Y^{\otimes m}$ gives the last assertion.
\end{proof}

We recall one operation used in the other direction. Suppose a ribbon factor of $\operatorname{Rep}(V)$ has its reverse in the category of a strongly rational $B$. Extend $B\otimes V$ by the diagonal algebra on these factors, pairing each simple with its corresponding dual \cite[Proposition 3.8 and proof]{MR}. If the nonunit pairs have strictly positive total lowest weights, the extension is of CFT type and strongly rational by the same extension theorems as above. Its ribbon category is the product of the remaining factors since the local category on the paired factors has dimension one. A label in the remaining product is realized by induction from the unit on the paired factors. Indeed the algebra acts only on the paired factors, so the locality equations separate as in the proof of \cref{thm:twocoset}. The dimension formula of \cite[Corollary 3.32]{DMNO} gives the claim on the paired factors. In particular we know the full restriction of each such induced label.

\begin{proof}[Proof of \cref{thm:fibpower}, exhaustion]
Induct on $m+p$. The case of no factors is immediate. A negative $h_{X_i}$ gives a tensor factor $Y$ by \cref{thm:yanglee}\textup{(1)}, and we can apply induction to the remaining VOA. Hence assume that every minus position has $h_{X_i}\ge4/5$ and every plus position has $h_{X_i}\ge1/5$, using the twists.

\emph{A plus position of weight $1/5$.}
Apply \cref{thm:fibrecognize} at this position. The commutant has the other Fibonacci factors and a pseudo-unitary complement, by \eqref{eq:plusstep} and the centralizer assertion there. Indeed the other Fibonacci labels project trivially to any pointed direct factor by their fusion rule. For each such label its lowest weight in $V$ is at most its lowest weight in the commutant, by restriction in the tensor case or induction in the extension case. By the induction hypothesis applied to the commutant this excludes all minus positions and gives weight $1/5$ at every plus position.

Write the commutant as in \eqref{eq:fibcode} with $p-1$ positions. In the extension case of \eqref{eq:plusstep}, $N$ is invertible. Thus all its constituents on restriction to the $p-1$ copies of $U$ are products of $J$ and the vacuum. Indeed the local module description in the construction leaves the $\mathcal F_+$ factors unchanged, and the projection of $N$ there must be trivial. Consequently $V$ itself is supported on the $J_S$, with multiplicity space $A$ at the empty word since the extra part has first entry one. The first paragraph of the construction gives \eqref{eq:fibcode}.

\emph{Only minus positions.}
If $p=0$ and $m>0$, pair one minus position with the $\mathcal F_+$ in $U$ by the diagonal extension. Its nonunit pair has weight at least $4/5+1/5=1$. The resulting VOA has $m-1$ minus positions with complementary category $\mathcal J\boxtimes\mathcal D$. By induction all these minus factors split off as copies of $Y$. Their commutant has pseudo-unitary category and hence positive categorical dimensions by \cref{prop:weakint}. But the surviving $J$ still has categorical dimension $-1$, a contradiction.

\emph{All plus positions have weight at least $6/5$, with $p>0$.}
Pair one of them, say $i$, with $Y$. Write $Y_-$ for the nonvacuum simple of $Y$. The diagonal extension is
\[
               H=(Y\otimes V)\oplus(Y_-\otimes X_i).
\]
It is of CFT type by the assumed bound. Let $e$ be the Virasoro vector of this $Y$. It satisfies
\begin{equation}\label{eq:ynull}
                    e_1e=2e,\qquad e_{-1}e=\tfrac3{10}T^2e .
\end{equation}
The second identity is the vacuum singular relation at level four, obtained by applying the positive Virasoro modes. By induction $H$ has \eqref{eq:fibcode} with $m,p-1$ positions and the same $\mathcal D$. For each remaining position $j$ its simple module restricts to
\[
                  (Y\otimes X_j)\oplus(Y_-\otimes X_i X_j).
\]
Its lowest space has weight $-1/5$ at a minus position and $1/5$ at a plus position. At that same position the first summand starts at least at $4/5$ or $6/5$, respectively. Hence the lowest space lies in the second summand. The $Y$-weight there is $-1/5$. Indeed the lowest space for the sum of the two energies uses lowest spaces on both sides.

If there is a minus position $j$, split off the corresponding $Y$ of $H$, with Virasoro vector $e_j$. Since $Y_1=0$, we have $e=\lambda e_j+a$ with $a$ in the other tensor factor. The action of $e_1$ on the lowest line just considered gives $\lambda=1$. Projecting the second identity of \eqref{eq:ynull} to bidegree $(2,2)$ gives $2e_j\otimes a=0$. Thus $e=e_j$, which is impossible. The operator $(e_j)_1$ has integral spectrum on the tensor product with the vacuum copy of $Y$, whereas $e_1$ has eigenvalue $-1/5$ on $Y_-\otimes X_i$. This leaves $m=0$. If also $p=1$ then $H$ has pseudo-unitary category, whereas $h_{\min}(H)=h_{\min}(V)-1/5<0$ by \cref{prop:interregular}.

\emph{Two pairings in weight two.}
There remain $n=p-1\ge1$ plus positions in $H$. Let $e_j$ be their $U$-vectors and write $C$ for the code of $H$. Set
\[
 E_j(k)=(e_j)_{k+1},\qquad E=\sum_j e_j,\qquad
                  H_U=\sum_j E_j(0).
\]
We will use only the sum $t$ of the contributions from words of weight two. By \eqref{eq:fibcode},
\begin{equation}\label{eq:ygriess}
          e=-E+a+t,\qquad a\in A_2,\qquad
          t\in\bigoplus_{\substack{S\in C\\ |S|=2}}(J_S\otimes N_S)_2 .
\end{equation}
Indeed $U_1=0$, and words of weight at least four cannot contribute since $h_{\min}(A)=0$. In a pair of positions the two $J$-weights must both be $3/4$, leaving $A$-weight $1/2$. Thus all $E_j(k)$ with $k>0$ kill $t$. To find the coefficient of $e_j$, act on the lowest line at $j$. Only $(e_j)_1$ contributes there, with eigenvalue $1/5$, since pair terms change summands. As $e_1$ acts by $-1/5$, the coefficient is $-1$.

Normalize the invariant form at the vacuum and put $\nu=(e_j,e_j)=-3/10$. The three summands in \eqref{eq:ygriess} are orthogonal by their distinct $H_U$-weights $2,0,3/2$. Pairing the first relation of \eqref{eq:ynull} with $E$ gives
\[
      -2n\nu=2(e,E)=(e,H_U e)=2n\nu+\tfrac32(t,t),
             \qquad (t,t)=4n/5 .
\]
Here and below we use invariance and skew symmetry, since $L(1)e=0$ kills the translation terms in the pairing.

For the second relation use $b=\sum_{j<l}(e_j)_{-1}e_l$. The commuting actions give
\[
 b_3=\sum_{j<l}\sum_{k\in\Z}E_j(k)E_l(-k),\qquad
 b_3 E=(n-1)\nu E,\quad b_3 a=0,\quad b_3 t=\tfrac9{16}t .
\]
Indeed $k=\pm2$ exchanges the two vacuum descendants in a pair with coefficient $\nu$. On a word of weight two only $k=0$ and its own pair contribute, with coefficient $(3/4)^2$. Since $L(1)b=0$, we have $(T^2e,b)=0$. Pairing the second identity of \eqref{eq:ynull} with $b$ and using invariance gives
\[
             0=(e_{-1}e,b)=(e,b_3 e)=n(n-1)\nu^2+\tfrac9{16}(t,t)=\frac{9n(n+4)}{100} .
\]
For $n=1$ the contradiction is already in the first pairing, since $t=0$ then. We needed no positivity assumption on the form. This completes the induction.
\end{proof}

\begin{proof}[Proof of \cref{thm:fibpower}, isomorphisms]
In \eqref{eq:manyfib} the nonunit labels satisfying the Fibonacci rule with twists $e^{\pm2\pi i/5}$ are precisely the indicated single positions. In fact the rule forces all but one component to be trivial, and a pseudo-unitary category cannot contain either of these non-pseudo-unitary categories. Their lines determine the Virasoro vectors by \cref{thm:yanglee,thm:fibrecognize}. In the construction these are the displayed copies. For a plus position, the vacuum product on the generating line has values in the vacuum summand of $U^{\otimes p}\otimes A$ by restriction and the fusion rules. On the other positions and $A$ the inputs are vacua, so the weight-two coefficient used in \cref{thm:fibrecognize} lies in that single copy of $U$.

Thus the simultaneous commutant recovers $A$ and restriction recovers $C$ and the modules $N_S$, up to the stated permutations and isomorphism. Conversely such an identification extends by uniqueness over the subalgebra. In particular the kernel of the resulting action of $\Aut(V)$ on the positions and $A$ is the character group of $C$, by Schur's lemma and nonvanishing of every product.
\end{proof}

\subsubsection{Which products occur without a complementary factor?}

A binary code is \emph{doubly even} if every word has weight divisible by four. Write $B^\perp$ for orthogonality with respect to the binary dot product. Put $\epsilon_p=0$ if $8\mid p$ and $\epsilon_p=4$ if $p\equiv4\bmod8$.

\begin{corollary}\label[corollary]{cor:fibpure}
The category $\mathcal F_-^{\boxtimes m}\boxtimes\mathcal F_+^{\boxtimes p}$ occurs as the braided module category of a strongly rational VOA if and only if $4\mid p$. Its possible central charges are exactly
\begin{equation}\label{eq:fibcharges}
                   -\frac{22m+3p}{5}+\epsilon_p+8k ,
                         \qquad k\in\Z_{\ge0}.
\end{equation}
At the least charge, the isomorphism classes correspond bijectively to permutation classes of doubly even codes $B$ of length $p$ containing the all-ones word, of dimension $p/2$ if $\epsilon_p=0$ and $p/2-1$ if $\epsilon_p=4$.
\end{corollary}

\begin{proof}
Take $\mathcal D$ trivial in \cref{thm:fibpower}. By \eqref{eq:fibstable} the simple modules of $A$ form an elementary abelian group $G$ of order $2^{2d-p}$. In particular $A$ is positive. The kernel $B$ of $C\to G$ is contained in $C^\perp$. Indeed the double braiding of $J_S$ with $J_R$ is $(-1)^{|S\cap R|}$, and the extending currents have trivial double braiding. The kernel has dimension at least $d-(2d-p)=p-d$ by the order of $G$. Since $\dim C^\perp=p-d$, this gives equality and the map onto $G$ is surjective. Thus
\begin{equation}\label{eq:fibquotient}
               B=C^\perp,\qquad G\simeq B^\perp/B,\qquad
                   \theta_{S+B}=i^{|S|}.
\end{equation}
Thus $B$ is doubly even by \eqref{eq:wordtwist} and contains the all-ones word because $C$ is even. In particular $4\mid p$.

Conversely any such doubly even $B$ is self-orthogonal by polarization. Set $C=B^\perp$, which is even. For any positive strongly rational $A$ with the pointed category \eqref{eq:fibquotient}, use the quotient map to form \eqref{eq:fibcode}. The remaining category is trivial by \eqref{eq:fibstable} and the orders. One such $A$ is the lattice VOA for the overlattice $L_B$ of $A_1^p$ obtained by adjoining the cosets in $B$. Indeed each nonzero $A_1$ coset has minimum squared norm $1/2$, so this lattice is even and its discriminant form gives exactly \eqref{eq:fibquotient} by the lattice module and fusion rules \cite[Theorems 3.1 and 4.1]{DMShift}, \cite[Example 2.4]{MR}.

All the twists in \eqref{eq:fibquotient} are signs. Thus the category of $V_{L_B}$ also realizes the ribbon reverse of the category of $A$, by the pointed classification and positivity of dimensions. Their diagonal extension is strongly rational holomorphic, so $c(A)+p\in8\Z$. As $c(A)\ge0$ and $4\mid p$, this gives the necessity in \eqref{eq:fibcharges}.

If $c(A)=0$ then $A=\C\vac$ by \cref{cor:thermal} and $B=B^\perp$. If $c(A)=4$ then $A\simeq V_{D_4}$. To see this, multiply the characters by $\eta^4$. These are holomorphic forms of weight two for $\Gamma(2)$. Indeed the translation on the resulting column is given by the twists, so its square acts trivially, and the conjugates of the squared translation together with $-I$ generate $\Gamma(2)$. Holomorphy at every cusp follows by modularity and nonnegativity of the weights. Subtract the corresponding vacuum form for $V_{D_4}$ from the vacuum form for $A$. The difference is $O(q)$, of order at least two in the cusp parameter $q^{1/2}$. The valence bound is $2\cdot6/12=1$, so the difference vanishes.

Consequently $\dim A_1=28$. By \cite[Theorems 1--3]{DMRank} the reductive Lie algebra $A_1$ has rank at most four, hence exactly four since a reductive algebra of rank at most three has dimension at most $21$. Thus $A$ is a lattice VOA of rank four. There are $24$ roots, forcing $D_4$ by the simply laced list. It has no proper even overlattice since all three nonzero discriminant classes have minimum squared norm one.

In this case $B^\perp/B$ has dimension two. Conversely, for any $B$ in the statement with $\epsilon_p=4$ this plane has twist $-1$ on every nonzero class. Indeed
\[
  |B|\sum_{S+B\in B^\perp/B} i^{|S|}
     =\sum_{S\in B^\perp}i^{|S|}
     =\frac1{|B|}\sum_{R\in B}(1+i)^{p-|R|}(1-i)^{|R|}
     =(1+i)^p .
\]
The sum on the plane is therefore $-2$. This is exactly the form of $D_4$, and its six isometries all lift by the diagram automorphisms of $D_4$. Thus in both cases \cref{thm:fibpower} gives precisely the asserted classification.

For existence at the least charge use direct sums of the length-eight code of affine linear functions on $\mathbb F_2^3$ and, when $\epsilon_p=4$, one copy of the length-four repetition code. The first code is doubly even of dimension four, the second of dimension one. Tensor with $V_{E_8}^{\otimes k}$ for every other charge.
\end{proof}

\subsubsection{A bound inside a larger category}

The same operations give a sharp bound on individual labels even when the indicated product is only a subcategory. In the following result one may in particular use a unitary or a weakly group-theoretical $\mathcal E$.

\begin{theorem}\label{thm:fibminimum}
Let $V$ be strongly rational and suppose $\operatorname{Rep}(V)$ contains a fusion subcategory braided equivalent to
\[
      \mathcal F_-^{\boxtimes r}\boxtimes
      \mathcal F_+^{\boxtimes s}\boxtimes\mathcal E
\]
with unitarizable four-point monodromy on all quadruples from $\mathcal E$. Assume $h_{X_j}\ge0$ at each minus position. Let $M$ be a simple object of this subcategory with the nonunit label at every displayed Fibonacci position and any simple label in $\mathcal E$. Then
\begin{equation}\label{eq:fibpoint}
                            h_M\ge (r-s)/20 .
\end{equation}
Equality is impossible if $r>0$. For $r=0$ there is equality precisely when $V$ has a conformal extension presentation
\[
     V=\bigoplus_{S\in C} J_S\otimes N_S\ \supseteq\ U^{\otimes s}\otimes A
\]
with the following properties. The VOA $A$ is strongly rational, $C$ is an even code of length $s$ and $S\mapsto N_S$ is a homomorphism into the simple currents of $A$. The displayed plus labels are induced from the individual copies of $Z$, and $M$ is induced from $K^{\otimes s}\otimes A$. We require no pseudo-unitarity of $\operatorname{Rep}(A)$.

At equality $M$ is self-dual with a one-dimensional lowest space, its $\mathcal E$-label is invertible, and $h_{X_j}=1/5$ at every displayed plus position.
\end{theorem}

By \cref{thm:yanglee} the sign assumption can always be arranged by splitting off the negative positions first and subtracting $1/5$ for each such position in the formula for $h_M$. Unused positions can be left out of the subcategory.

\begin{proof}
Induct on $r+s$, starting with \cref{thm:unitary}. The Fibonacci factors are nondegenerate and split off by \cite[Theorem 3.13]{DGNO}. We use two observations about the induction.

First, in a product with a pointed factor, adjoining that factor to $\mathcal E$ or projecting $\mathcal E$ away from it preserves the monodromy hypothesis. For projection take the full fusion subcategory on the projected labels. A quadruple there with a vacuum channel lifts to one with total pointed label trivial. Indeed lift its entries arbitrarily. Their product contains the resulting pointed label alone, which therefore belongs to $\mathcal E$ and can be cancelled on one entry. The pointed contribution is a one-dimensional system of phases.

Second, when we pair a position $i$ of weight at least $4/5$ for a minus or $6/5$ for a plus with the reverse factor in $U$ or $Y$, respectively, no other minus position acquires negative weight. Otherwise the new VOA splits off $Y$ there by \cref{thm:yanglee}. As in the exhaustion proof above, the lowest line at this position comes from the nonunit pair in the diagonal extension. Write the embedded Virasoro vector of $U$ or $Y$ as $\lambda e_j+a$ in the splitting. For $U$ its eigenvalue $1/5$ forces $\lambda=-1$, incompatible with $\lambda^2=\lambda$ from the Virasoro relation. For $Y$ the eigenvalue $-1/5$ forces $\lambda=1$, and \eqref{eq:ynull} again gives the contradiction.

If $s=0$ and $r>0$, pair one minus position with $U$. Denote by $M'$ the label with that position removed. Induce $J\otimes M'$ to the diagonal extension. Its restriction contains $K\otimes M$, so
\[
            h_M\ \ge\ 1/20+h_{\operatorname{Ind}(J\otimes M')}
                  \ \ge\ 1/20+(r-1)/20 .
\]
Use $\mathcal J\boxtimes\mathcal E$ in the induction. The bound is strict by induction if $r>1$, and by \cref{thm:unitary} if $r=1$, since the $J$ component is nontrivial.

If $s>0$, choose a plus position. For weight at least $6/5$ pair it with $Y$. The label obtained by removing this position induces to a module containing $Y_-\otimes M$. Thus $h_M\ge1/5+(r-s+1)/20$, again strict.

In the remaining case use \cref{thm:fibrecognize}. The other minus positions still have nonnegative weight in the commutant by the restriction inequality in the exhaustion proof. In the tensor product of \eqref{eq:plusstep}, $M$ has first component $Z$ or $K$. In the extension case it restricts to
\[
                       Z\otimes M'\ \oplus\ K\otimes NM' ,
\]
by the description of the centralizer there. In either case apply induction to the other component, projecting away $\mathcal J$ in the tensor case and adjoining $\langle N\rangle$ in the extension case. The two possible contributions to the weight are bounded below by
\[
                        1/5+(r-s+1)/20,\qquad
                       -1/20+(r-s+1)/20 .
\]
This proves the bound.

Equality requires the $K$ term and equality at the next step. Thus $r=0$, since otherwise the induction reaches the strict bound for $s=0$. Iterating gives a strongly rational commutant $A$ and a summand $K^{\otimes s}\otimes A$ of $M$. As in the exhaustion proof the successive extensions are supported on products of $J$ and the vacuum, with neutral term $U^{\otimes s}\otimes A$. The fixed-point argument gives the code and simple currents without any assumption on the dimensions of $A$-modules. Locality with $K^{\otimes s}\otimes A$ forces the code to be even since the monodromy is $(-1)^{|S|}$. The orbit is free, so adjunction gives the claimed induction. Its square is the induction of $Z^{\otimes s}Z^{\otimes s}\otimes A$ since $K^2=Z^2$ in the fusion ring. Hence the $\mathcal E$-label squares to the unit.

Conversely the induced module has a unique lowest line of weight $-s/20$. Every nonempty word replaces some $K$ by $Z$ and tensors with a simple current of nonnegative weight by \cite[Theorem 3]{DSW}. The same observation for the single plus labels gives $h_{X_j}=1/5$ as in the construction. Self-duality follows from induction or the vacuum summand of the square.
\end{proof}

\subsection{One Fibonacci factor}\label{sec:fibclass}

For the classification algorithm we also need the two pseudo-unitary possibilities. Here the nontrivial label has twist of order five with exponent $2/5$ or $3/5$.

\begin{corollary}\label[corollary]{thm:fibsplit}
Let $V$ be strongly rational with $\operatorname{Rep}(V)\simeq\mathcal F\boxtimes\mathcal D$, where $\mathcal F$ is Fibonacci and $\mathcal D$ satisfies \eqref{eq:complementhyp}. Then exactly one of the following holds.
\begin{enumerate}
\item $V$ is positive. It is the coset of $L_1(\mathfrak g_2)$ or $L_1(\mathfrak f_4)$ in a positive strongly rational VOA $H$ with $\operatorname{Rep}(H)\simeq\mathcal D$.
\item $V=L(-22/5,0)\otimes A$ for a positive strongly rational VOA $A$ with $\operatorname{Rep}(A)\simeq\mathcal D$.
\item $V=L(-3/5,0)\otimes A$ for a positive strongly rational VOA $A$ with $\mathcal D\simeq\mathcal J\boxtimes\operatorname{Rep}(A)$.
\end{enumerate}
The category of $H$ or $A$ has the form \eqref{eq:complementhyp} with the same $\mathcal U$ and with the weakly group-theoretical property of $\mathcal W$ preserved in both directions.
\end{corollary}

\begin{proof}
For $\mathcal F_-,\mathcal F_+$ use \cref{thm:fibpower}, since the only even code of length at most one is zero. Otherwise $\mathcal F$ is unitary up to braided equivalence. Thus $V$ is positive by \cref{lem:unitaryfactor}. Its Fibonacci factor has ribbon reverse realized by one of the two indicated affine VOAs, of respective nontrivial lowest weights $2/5,3/5$ and charges $14/5,26/5$ \cite[Section 5.2]{DB}. Form the diagonal extension as above. It has category $\mathcal D$, so is positive by \cref{lem:unitaryfactor}. The multiplicity space of the affine vacuum is precisely $V$. This proves \textup{(1)}. The three cases have different minimum weights.
\end{proof}

\subsection{A factor with the fusion rules of the even labels at level five}\label{sec:seventhproduct}

We next replace the Fibonacci category by a braided category with fusion rules \eqref{eq:seventhfusion}. We will again obtain effective classification with no restriction on the rank of the weakly group-theoretical factor. There is a new possibility for the minimum weight. The algebra that occurs in this case is the even subalgebra of the simple Neveu--Schwarz vacuum superalgebra of charge $-11/14$. We first recognize it inside a VOA from a small number of modules.

\begin{proposition}\label[proposition]{prop:NSrecognition}
Let $V$ be strongly rational. Suppose $M,X$ are distinct nonvacuum simple $V$-modules satisfying \eqref{eq:seventhfusion} and $J$ is a simple current of order two centralizing them, with categorical dimension one and twist $-1$. Write $Y=JX$ and suppose
\begin{equation}\label{eq:NSweights}
        r=h_Y=h_{\min}(V)=-1/14,\qquad h=h_M=2/7,\qquad k=h_X=3/7 .
\end{equation}
Then $\dim Y_r=1$. The superalgebra $V\oplus J$ contains a graded copy of the simple Neveu--Schwarz vacuum superalgebra of charge $-11/14$. Write $B\subset V$ for its even part. The only simple $B$-modules occurring in $V$ are the vacuum and possibly a simple current of order two and lowest weight $3/2$.
\end{proposition}

\begin{proof}
We construct a vector $g\in J_{3/2}$ and determine its action in the first two levels of $Y$ and $X$. This will give both the Neveu--Schwarz relations and a relation on the lowest line of $Y$. We then use the latter relation to prove simplicity.

\emph{Step 1. The lowest coefficients in three four-point functions.}
We use \eqref{eq:modulefour} with two pairs of self-dual labels $R,R,S,S$ in the following table. The second column gives the channels for the pairing $RR,SS$ and the last column gives them for either other pairing.
\[
\begin{array}{c|c|c}
 (R,S)& RR,SS & RS,RS\\ \hline
 (Y,Y) & V,M,X & V,M,X\\
 (Y,M) & V,X & JM,Y\\
 (Y,X) & V,M,X & J,JM,Y
\end{array}
\]
All multiplicities are one and the twists within each entry are distinct. Thus \cref{lem:pairchannels} applies to each row. In \eqref{eq:NStotal} write $d$ for the number of channels, $s$ for the sum of input weights and $b$ for the sum of lower bounds on the $3d$ intermediate weights. We use the inequality $b-ds\le\binom d2$ also when some of these bounds can be increased at the chosen inputs.

When reading a leading coefficient we can use either pair of inputs. For vectors killed by $L(1)$ the three-point contractions under permutation agree up to fixed nonzero factors by skew symmetry and contragredience. More explicitly one pairs the coefficient for one pair with that for the other, using the contragredient identification on the intermediate module. The change of local coordinate can add descendants of lower coefficients, which do not contribute when those lower coefficients vanish.

In the first row at the four lowest weights we have $3(h+k)-12r=3$. Thus $\delta_Y=0$ and $\dim Y_r=1$ by \cref{cor:vacuumcutoff}. Fix $0\ne x\in Y_r$. In the $X$-channel the coefficient of weight $k$ of the product of $x,x$ is a vector $w$ with $(w,w)_X\ne0$, since the corresponding four-point coefficient is nonzero. In the vacuum channel take the normalization of \eqref{eq:ylb}, with lowest weight $r$. We keep the notation $b_2$ for the weight-two state, reserving $B$ for the even subalgebra.

In the second row take lowest inputs with nonzero vacuum contraction. Then
\[
             k+2(h_{JM}+r)-4(h+r)\le1 .
\]
Since $h_{JM}\equiv h+1/2\bmod\Z$ and $h_{JM}\ge r$, we get $h_{JM}=11/14$.

In the third row, $h_J$ could a priori be $1/2$. But the product of $x,w$ has zero component in $J_{1/2}$. Indeed take three copies of $x$ and a dual vector of weight $1/2$ in $J'$. There is just one channel, through $X$ in all three expansions. A nonzero function would give $3k\le3r+1/2$ by \cref{lem:wr4}, which is false. The leading term in the $x,x$ expansion gives the required vanishing.

Use $x,x,w,w$ in the third row. We may use $3/2$ as lower bound on both $J$-channels, and
\[
          h+k+2(3/2+h_{JM}+r)-6(k+r)=3 .
\]
The vacuum contraction is nonzero. Thus the product of $x,w$ gives a vector $g\in J_{3/2}$ with nonzero self-pairing. It is primary by the vanishing at $1/2$ and the Virasoro commutator. We may replace one $w$ by any vector in $X'_k$ annihilating $w$. Both improved bounds still hold since in each mixed pairing one pair is $x,w$. Now the vacuum coefficient is zero, raising the bound in the equality above by at least one. Thus the entire vector of functions is zero. Read the leading $J$-coefficient with $x,w$ fused first. The weight-$k$ coefficient of the product of $g,x$ is killed by every functional annihilating $w$, but not by the original functional. It is therefore a nonzero multiple of $w$. The product of $g,w$ likewise has a nonzero multiple of $x$ in weight $r$.

\emph{Step 2. The coefficients one level higher.}
For $Y$ at level one, \eqref{eq:translatetest} applies with $\delta_Y+3=3<6$. Thus the weight-$(r+1)$ coefficients from $x,x,x$ lie in $\C Tx$. In the vacuum channel this gives $(b_2)_0x\in\C Tx$. In the $X$-channel it puts the weight-$(r+1)$ coefficient of the product of $x,w$ into $Y$ on the same line.

The zero mode of $b_2$ acts by the same scalar times $T$ on $w$, by the commutator with the intertwining operator on $x,x$. Now put a vector of $X'_{k+1}$ killed by $L(1)$ at infinity with $x,x,w$ at the finite points. In the $x,x$ channel the vacuum order improves by four. Indeed $b_0,b_1$ give zero, the contribution from $b_2$ vanishes by $(b_2)_0w\in\C Tw$, and $b_3$ gives a derivative. Here one may put the $x,x$ pair at $z,0$ and use the opposite action at $1$. The exponential of $T$ transfers to the functional at infinity. The bounds in the other two pairings still use weight $3/2$ for $J$. Raising one input weight by one increases $ds$ by only three, while $b$ increases by at least four. Thus the whole vector vanishes. The $J$ coefficient in the product of $x,w$ now puts the weight-$(k+1)$ coefficient of the product of $g,x$ in $T X_k$. It belongs to $\C Tw$. Indeed $L(1)$ takes it to a multiple of the preceding coefficient, which is proportional to $w$, and $L(1)T=2k$ on $X_k$ with $k\ne0$.

Finally take any functional in $Y'_{r+1}\cap\ker L(1)$ at infinity and use $g,x,x$. There is just one channel, through $X$. The bound $k$ improves by one in both pairings with $g,x$ because their leading vector is proportional to $w$, and $w,x$ give only translates at weight $r+1$. Since
\[
                    3k+2>3/2+3r+1 ,
\]
the function is zero by \cref{lem:wr4}. Taking the $x,x$ coefficient at weight $k$ shows that the weight-$(r+1)$ coefficient of the product of $g,w$ belongs to $\C Tx$.

\emph{Step 3. The supercurrent and the lowest vector.}
By \cite[Theorems 1.2 and 3.9]{CKL} we have a vertex operator superalgebra $V\oplus J$. The modules $V,M,X$ and their products with $J$ centralize $J$. Their inductions are untwisted modules. We also use the following consequence of \cite[Theorems 3.65 and 3.68 and the discussion following (4.13)]{CKM}. Every intertwining operator for these labels lifts to an intertwining operator on the induced modules. Indeed put the chosen labels in even parity and apply the tensor induction functor to the corresponding morphism. The restriction to the chosen inputs is the original morphism, by the unit of induction. Choosing the parity on the output accordingly gives an even operator. This applies separately to each chosen triple.

Use the action on the induced module $Y\oplus X$. It is nonzero from either summand to the other on the $J$ factor by associativity with the product $J\boxtimes J\to V$. Thus $g_0x$ is a nonzero multiple of $w$ and $g_1w$ is a nonzero multiple of $x$. By Step~2, $g_0w$ is a multiple of $Tx$, necessarily nonzero by $[L(1),g_0]=g_1$. Rescale $g$ so that $g_0^2x=Tx$, and then put $w=g_0x$. Write
\[
           e=\tfrac12g_0g,\qquad E(n)=e_{n+1},\qquad
           G_s=g_{s+1/2}\quad(s\in\tfrac12+\Z).
\]
Odd skew symmetry gives $g_1g=0$ since $g_2g$ is a multiple of the vacuum. Thus $L(1)e=0$. The supercommutator gives $e_0x=g_0^2x=Tx$ and hence $e_1x=rx$ by applying $L(1)$. All higher modes of $e$ kill $x$.

It follows that $L(n)-E(n)$ kills $x,w,g,e$ for $n\ge-1$. Indeed these operators commute with the intertwining fields with input $x$ by the commutator formula, so they kill the coefficients giving $w$ and then $g$. The same applies to the field of $g$ and gives the assertion for $e$. Consequently $e$ is a Virasoro vector, $g$ is primary of weight $3/2$ for $e$ and
\[
          E(2)e=L(2)e=\tfrac34g_2g=\tfrac{c_*}2\vac .
\]
The mode relations are those of the Neveu--Schwarz algebra, in particular
\[
           \{G_s,G_t\}=2E(s+t)+\tfrac{c_*}3(s^2-1/4)\delta_{s+t,0}.
\]
The vector $x$ is a Neveu--Schwarz highest weight vector since $G_sx=0$ for $s>0$ by the weights in $X$. By Step~2, $G_{-3/2}x$ is proportional to $Tw$. Applying $E(1)$ gives $2w$ on $G_{-3/2}x$ and $2kw$ on $Tw$, so the proportionality factor is $1/k$. Comparing the two sides under $G_{3/2}$ gives
\begin{equation}\label{eq:NSrelation}
            G_{-3/2}x=\tfrac73 T G_{-1/2}x,\qquad
            2r+2c_*/3=\tfrac{28}3 r,\qquad c_*=-11/14 .
\end{equation}

\emph{Step 4. Simplicity.}
Suppose $y$ is homogeneous for $L(0)$ and is a nonzero Neveu--Schwarz highest weight vector of $E(0)$-weight $\beta$ in a chosen summand of an induced module. Use an even lifted operator $\mathcal Y$ as in Step~3, nonzero on the chosen labels. Put
\[
          f(z)=\mathcal Y(x,z)y,\qquad p(z)=\mathcal Y(w,z)y,\qquad
          f(z)=z^\alpha(f_\alpha+O(z)),\quad f_\alpha\ne0 .
\]
The nonvanishing argument of Step~3 of \cref{thm:virnegative} applies to the restriction to the original labels. Write $Q$ for the output label of $f$. Replacing $x$ by $w$ raises the input weight by $1/2$ and changes the output label to $JQ$. Since $Q$ centralizes $J$, we have $h_{JQ}-h_Q\equiv 1/2\bmod\Z$. Hence the powers of $p$ lie in $\alpha+\Z$. We have
\begin{align}
  G_{1/2} f&=z p,\qquad G_{1/2}p=(z\partial_z+2r)f,\label{eq:NScomm}\\
  \big(\tfrac73 z\partial_z+1\big)p
     &=\sum_{i\ge0}z^iG_{-1/2-i}f .\label{eq:NSiter}
\end{align}
The first line follows from the supercommutator with $g_1$, since $g_0x=w$, $g_0w=Tx$ and $g_1w=2rx$. For the second take the iterate with $g_{-1}x$ in \eqref{eq:NSrelation}. The part acting to the left is $\sum_{i\ge0} z^iG_{-3/2-i}f$. The other part is $z^{-1}\mathcal Y(x,z)G_{-1/2}y=z^{-1}(G_{-1/2} f-p)$, since positive modes kill $y$. Multiplication by $z$ gives \eqref{eq:NSiter}.

By \eqref{eq:NScomm} the order of $p$ is at least $\alpha-1$, with order $+\infty$ allowed for the zero series. If it is $\alpha-1$, then \eqref{eq:NSiter} gives $\alpha=4/7$. Otherwise the order is at least $\alpha$. In this case $f_\alpha$ is a Neveu--Schwarz highest weight vector with $E(0)$-eigenvalue $\beta+r+\alpha$. Indeed for $s>0$ the commutator gives $G_s f=z^{s+1/2}p$, and the Virasoro commutator is as in \eqref{eq:ylward}. Apply $G_{1/2}$ to the coefficient at $\alpha$ of \eqref{eq:NSiter} and use \eqref{eq:NScomm}. This gives
\begin{equation}\label{eq:NSindicial}
       (7\alpha/3+1)(\alpha+2r)=2(\beta+r+\alpha),
       \qquad 7\alpha^2-4\alpha-6\beta=0 .
\end{equation}
This also covers a zero coefficient of $p$ at $\alpha$.

If the subalgebra generated by $g$ were the universal vacuum module, it would contain a highest weight vector of weight six in $V$ by \cite[Theorem 5.2.1(ii)]{GKvac}. Starting there, apply the leading coefficient of $x$ twice, first with output $Y$, then with output $M$. The ordinary weight and the $E(0)$-weight agree at each step. The following table gives the choices. The last column gives the allowed exponents in the order of the output labels. It includes the exceptional exponent $4/7$ only where the ordinary weights permit it.
\[
\begin{array}{c|c|c|c|c}
 \text{second input}&\beta&\text{roots of \eqref{eq:NSindicial}}
         &\text{output}&\alpha\\ \hline
 V&6&-2,\ 18/7&Y&-2\\
 Y&55/14&-11/7,\ 15/7&M&-11/7\\
 M&16/7&-8/7,\ 12/7&Y,\ JM&12/7,\ 4/7
\end{array}
\]
For instance the first exponent must be integral in the first row, and must be $h-2r$ modulo $\Z$ in the second. Thus the first two steps give a nonzero vector $y\in M$ of weight $16/7$. By the last row the two products of $x,y$ into $Y,JM$ start at weights $55/14,39/14$, respectively.

Use $x,x,y$ at $1,z,0$ and at infinity a functional of weight $16/7$ nonzero on $y$. The vacuum term at one makes this vector nonzero. At zero the pair at $z,0$ fuses, and at infinity the pair at $1,0$ fuses by the reversed product in \eqref{eq:modulefour}. Both fuse $x,y$, so the improved bounds apply twice. The second row of Step~1 now gives
\[
              k+2(55/14+39/14)-4(r+16/7)\le1 ,
\]
where the left-hand side is five. This excludes the universal vacuum module. Its unique nonzero proper submodule is irreducible by \cite[Theorem 5.2.1(ii)]{GKvac}, proving simplicity.

\emph{Step 5. The Virasoro algebra in the even part.}
We give the calculation also for the abstract simple vacuum superalgebra $\mathcal S$ at this charge. Its even part $B$ is simple. Indeed \eqref{eq:singlemode} holds unchanged for a vertex superalgebra, since the sign in Jacobi multiplies the reverse product, which vanishes by the choice of truncation index. For any nonzero even $v$ the single modes on $v$ therefore span $\mathcal S$ by simplicity. Taking the even part gives $B$ using only modes from $B$.

Write $q=e^{-t}$. By \cite[Theorem 5.2.1(ii)]{GKvac} the graded dimension of $\mathcal S$ is
\[
       \prod_{j\ge1}\frac{1+q^{j-1/2}}{1-q^j}
          \sum_{n\in\Z}\left(q^{(21n^2+4n)/2}
                        -q^{(21n^2+10n+1)/2}\right).
\]
Indeed the universal vacuum module contributes the product times $1-q^{1/2}$, and one subtracts the singular submodule. On completing the squares the offsets in the two exponents are both $-2/21$. Thus in Poisson summation the two constant Fourier terms cancel, and the sum is $O(t^{-1/2}\exp(-2\pi^2/(21t)))$ at $0^+$. The product has logarithm $\pi^2/(4t)+O(|\log t|)$ by the eta transformation. Hence the growth in \cref{thm:smallcoset} for $B$ with trivial subalgebra is at most $3/2-12/21=13/14$. In particular $B$ is strongly rational and contains the simple Virasoro minimal model $U$ with $(p,q)=(12,7)$ and conformal vector $e$.

Use $U_{i,s}$ as in \cref{thm:virnegative} and write $D_s=U_{1,s}$. The only integral lowest weights in the Kac table are $0,4$, on $D_1,D_7$. The product above gives $\dim B_4=3$, while the Virasoro vacuum module contributes two states in weight four. Thus
\begin{equation}\label{eq:NSbranches}
                       B=D_1\oplus D_7 .
\end{equation}
In particular $B$ is generated by its conformal vector and one primary of weight four.

\emph{Step 6. The summands in $V$.}
We use \eqref{eq:NSindicial} a second time. For the opposite action on the induced module $Y\oplus X$, the exponent $\alpha$ is an integer. This will force every $E(0)$-weight in $V\oplus J$ to be a half-integer.

Indeed, $U$ is regular, so $E(0)$ acts semisimply on the weak $U$-module $V\oplus J$ and commutes with $L(0)$. If the assertion fails, take a simultaneous eigenvector $y$ of least ordinary weight among those with $E(0)$-weight $\beta\notin\tfrac12\Z$. All positive Neveu--Schwarz modes kill $y$. They lower both weights by the same element of $\tfrac12\Z$. Thus $y$ is a highest weight vector for the Neveu--Schwarz algebra and hence also for the Virasoro algebra of $U$. It follows that $\beta=b_{i,s}$ for some entry in the $(12,7)$ Kac table.

Take $x$ even in $Y\oplus X$. Then
\[
                  \mathcal Y(x,z)y=e^{zT}Y_{Y\oplus X}(y,-z)x
\]
is nonzero by the nonvanishing argument of Step~4 on the two original labels. Here $y$ lies in one of $V,J$ by the ordinary grading, and the $J$ action is nonzero by Step~3. All powers are integral since the induced module is untwisted. This excludes the extra exponent $4/7$, so \eqref{eq:NSindicial} gives
\[
  (12i-7s)^2=25+56\alpha(7\alpha-4)
              \equiv 1-\alpha(\alpha-1) \pmod 3 .
\]
The residue $\alpha\equiv2$ would make this square $-1$ modulo three. Thus $3\mid\alpha(7\alpha-4)=6\beta$, contradicting $\beta\notin\tfrac12\Z$.

It remains to read the half-integers in the Kac table. Choose $1\le i\le3$ by the Kac identification. We need $(12i-7s)^2\equiv25\pmod{168}$. Modulo seven this forces $i=1$, and modulo eight and three it says that $s$ is odd and prime to three. Hence the only possible $U$-summands are
\[
                             D_1,\quad D_5,\quad D_7,\quad D_{11}.
\]

\emph{Which of these labels can occur together?}
Write $F_s$ for the free $B$-module on $D_s$ in $\operatorname{Rep}(U)$. We use all right $B$-modules here, a semisimple category by the proof of \cref{prop:interregular}. We have $F_1=B$. The simple current $D_{11}$ centralizes $B$ by its twists, so $F_{11}=P=D_5\oplus D_{11}$ is a local simple current of order two with $h_P=3/2$ by \cite[Theorems 3.65 and 3.68]{CKM}. The other two inductions are
\begin{equation}\label{eq:NSfree}
                 F_5=P\oplus F_3,\qquad F_7=B\oplus F_3 .
\end{equation}
To see this, adjunction gives
\[
       \dim\operatorname{Hom}_B(F_i,F_j)=\delta_{ij}+N_{7j}^{\,i},
\]
where $N$ denotes the fusion coefficients of the $D_s$. Since $D_7\boxtimes_U D_3=D_5\oplus D_7\oplus D_9$, $F_3$ is simple and occurs in both $F_5$ and $F_7$. The other displayed summands occur by restriction of $P$ and $B$. These exhaust the two inductions since $N_{75}^{\,5}=N_{77}^{\,7}=1$, so both endomorphism spaces have dimension two.

Every simple $B$-summand of $V$ must occur in one of $F_1,F_5,F_7,F_{11}$ by adjunction. The common extra summand $F_3$ contains $D_3$, already excluded by the congruence. This leaves exactly the stated possibilities.
\end{proof}

\subsubsection{A sharp dimension threshold for the minimum}\label{sec:primarygap}

We can recognize the two situations above without specifying any fusion rules or bounding the number of simple modules. Put
\[
            u=2\cos(\pi/7),\qquad D=1+2\cos(2\pi/7)=u^2-1 .
\]
These are the Frobenius--Perron dimensions of $M,X$ in \eqref{eq:seventhfusion}. We have $D^2=u(u+1)$, $D(u^2-u-1)=1$ and $2.24<D<2.25$.

\begin{theorem}\label{thm:minprimarysmall}
Let $V$ be strongly rational. Let $O$ be the simple module indexed by the positive column of Verlinde ratios and $d=\operatorname{FPdim}O$. If $1<d\le D$, then $h_O=h_{\min}(V)<0$ and the lowest space of $O$ is a line.
\begin{enumerate}
\item If $d<D$, then $O^2=1+X$ with $X$ simple and nonvacuum. The graded Virasoro subalgebra of \cref{cor:minprimaryvir} has parameters
\[
             q=2p\pm1,\qquad d=2\cos(\pi/q)<2 .
\]
\item If $d=D$, then $O=JX$ with $J$ invertible, $J^2=1$ (possibly $J=1$), and $M,X$ as in \eqref{eq:seventhfusion}. Either $V$ has the tensor factor $L(-68/7,0)$ and $h_O=-3/7$, or $h_O=-1/14$ and $V$ contains the graded even subalgebra of \cref{prop:NSrecognition}.
\end{enumerate}
In particular the interval $[2,D)$ is excluded. The right endpoint occurs for $L(-68/7,0)$.
\end{theorem}

\begin{proof}
Write $f_Y=\operatorname{FPdim}Y$. Every noninvertible simple has $f_Y\ge\sqrt2$, by looking at $Y^\vee Y$. The module $O$ is self-dual by reality of its column. The eigenvalues $S_{Oi}/S_{0i}$ of multiplication by $O$ are all nonzero by symmetry of $S$ and positivity of the column. Thus we may cancel $O$ in identities in the fusion ring. In particular $gO=O$ for an invertible $g$ implies $g=1$.

\emph{Step 1. At most two nonunit summands.}
For each nonunit simple $Y$ occurring $m$ times in $O^2$, the product $OY$ contains $m$ copies of $O$ by reciprocity. It has at least one other summand, since $OY=mO$ would give $Y=m\mathbf1$ by cancellation. Thus $f_Y\ge m+1/d$. Since
\[
    d^2-1\le D^2-1<\min\{2(2+1/D),\,3(1+1/D)\},
\]
all multiplicities are one and there are at most two nonunit summands.

If $O^2=1+X$, then $h_O\le0$ and $h_X\ge h_O$ by \cref{lem:minprimary}. As $h_X\notin\Z$ by \cref{lem:squarebound}, we have $3h_X>8h_O$. By \cref{thm:virnegative}, $d<2$ and $h_O\ne0$ since $p/q\ne2/3$. This gives \textup{(1)} by \cref{cor:minprimaryvir}.

\emph{Step 2. Determine the smaller summand.}
Suppose $O^2=1+M+X$, where $y=f_M\le x=f_X$. Then $y\le(d^2-1)/2<d$. If an invertible $g$ occurred in $OM$, reciprocity would give $M=gO$, contrary to $y<d$. After removing the unique copy of $O$ there remains dimension
\[
                    d(y-1)\le D(D^2-3)/2<2\sqrt2 .
\]
Thus $OM=O+A$ with $A$ simple and noninvertible. In the orthonormal basis of simple classes,
\[
      2=\langle OM,OM\rangle
        =\langle 1+M+X,M^\vee M\rangle
        =1+[M^\vee M:M]+[M^\vee M:X].
\]
The last two multiplicities sum to one. Since $M^\vee M$ is self-dual, $M,X$ cannot be dual to each other. They must therefore both be self-dual. We have found $1$ and exactly one $T\in\{M,X\}$ in $M^2$. The remaining dimension is at most $y^2-1-y<\sqrt2$, allowing only invertible summands.

If a nontrivial invertible $g$ occurred in $M^2$, it would fix $M$. Hence $g$ permutes the two summands of $OM$. Since it cannot fix $O$, we have $gO=A$. But then
\[
                     OM=O+A=O(1+g).
\]
Cancelling $O$ gives $M=1+g$, impossible for a simple $M$.

\emph{Step 3. The last possible dimension.}
We have proved $M^2=1+T$. If $T=M$, then $y=(1+\sqrt5)/2$ and $f_A=d(y-1)\le D/y<\sqrt2$, contradicting noninvertibility of $A$. Thus $T=X$. Now $x\ge y$ implies $y\ge(1+\sqrt5)/2$, and equality gives the same contradiction for $f_A$. Hence
\[
                 x=y^2-1,\qquad d^2=y(y+1),\qquad
                    (1+\sqrt5)/2<y\le u .
\]
The product $MA$ contains $O$. After removing it the remaining dimension is
\[
                 0<d(y^2-y-1)\le D(u^2-u-1)=1 .
\]
A nonzero object has dimension at least one, so equality holds. Thus $d=D$ and $MA=O+J$ with $J$ invertible. Reciprocity gives $A=JM$, so $O+J=MA=J(1+X)$ and $O=JX$. Dualizing gives $O=J^{-1}X$, whence $J^2O=O$ and $J^2=1$ by cancellation. Substituting in $OM=O+A$ and in $O^2=1+M+X$ gives \eqref{eq:seventhfusion}.

Apply \cref{lem:threeorders}. In its first case $X$ is from the minimal model factor and has a lowest line. In its second case use \cref{prop:NSrecognition}. Finally \cref{thm:threevir} and its proof identify $O=X$ for $L(-68/7,0)$.
\end{proof}

\subsubsection{The possible factors at negative minimum weight}

The following four VOAs will occur. In the last row use the even part of the simple Neveu--Schwarz vacuum superalgebra, as in \cref{prop:NSrecognition}. Write $P$ for the specified order-two current when one is needed.
\begin{equation}\label{eq:negativefour}
\begin{array}{c|r|r|c}
 B & c(B)& h_{\min}(B)& P\\ \hline
 L(c_{2,7},0)&-68/7&-3/7&\\
 L(c_{3,7},0)&-25/7&-5/28&\\
 L(c_{4,7},0)&-13/14&-1/14&U_{1,3}\\
 \mathcal S^{\rm even}&-11/14&-1/14&D_5\oplus D_{11}
\end{array}
\end{equation}

\begin{lemma}\label[lemma]{lem:negativefour}
Each $B$ in \eqref{eq:negativefour} has a unique minimizing simple module with one-dimensional lowest space, and
\[
                 \operatorname{Rep}(B)=\mathcal B\boxtimes\mathcal E ,
\]
where $\mathcal B$ has \eqref{eq:seventhfusion} and $\mathcal E$ is nilpotent of Frobenius--Perron dimension $1,2,4,4$, respectively. In the last two rows $P$ belongs to $\mathcal E$ and has lowest weight $5/2,3/2$, respectively.
\end{lemma}

\begin{proof}
First take $U=L(c_{p,7},0)$ with $p=2,3,4,12$. Choose the indices $i=1,3,5$ in the Kac table. The labels $U_{i,1}$ have \eqref{eq:seventhfusion} with $M=U_{5,1}$, $X=U_{3,1}$ by \cite[Section 5.1]{DB}. They centralize the $U_{1,s}$ since
\[
           b_{i,s}-b_{i,1}-b_{1,s}=-(i-1)(s-1)/2 .
\]
Their products $U_{i,s}$ are all the simples without repetition. Thus the tensor product functor gives a braided factorization. In particular both factors are nondegenerate. The second factor has the level-$(p-2)$ fusion rules of $\mathfrak{sl}_2$. For $p=2,3,4$ this proves the category assertion, and the minima follow directly from $|ip-7s|=1$.

For $p=12$ take local modules for \eqref{eq:NSbranches}, which changes only the second factor since $D_1,D_7$ both belong to it. Its new Frobenius--Perron dimension, by \cite[Corollary 3.32]{DMNO}, is
\[
        \frac{\sum_{s=1}^{11}(\sin(s\pi/12)/\sin(\pi/12))^2}
                    {(3+\sqrt3)^2}=4 .
\]
A weakly integral category of dimension four is pointed or has Ising fusion rules. Indeed the squared dimensions are integers, and the rank-two possibility $1,\sqrt3$ contradicts the square of the second label. The current $P$ was identified in Step~6 of \cref{prop:NSrecognition}.

The unique minimizing $U$-label is $U_{3,5}$. By \eqref{eq:NSfree}, only $P$ and $F_3$ in the second factor contain $D_5$, each once. The latter is not local since $D_3$ and $D_5$ have different twists. Consequently precisely one simple $B$-module contains $U_{3,5}$, with multiplicity one. This proves the last minimum assertion.
\end{proof}

\begin{theorem}\label{thm:seventhsplit}
Let $V$ be strongly rational and suppose that as braided categories
\begin{equation}\label{eq:seventhfactor}
                  \operatorname{Rep}(V)\simeq\mathcal B\boxtimes\mathcal D
\end{equation}
where $\mathcal B$ has \eqref{eq:seventhfusion} and $\mathcal D\simeq\mathcal U\boxtimes\mathcal W$ with $\mathcal U$ unitary up to braided equivalence and without nontrivial invertible objects, and $\mathcal W$ weakly integral.
\begin{enumerate}
\item If $V$ is positive, there is a graded inclusion $U\subseteq H$ of positive strongly rational VOAs with $V\simeq\operatorname{Com}_H(U)$ and $\operatorname{Rep}(H)\simeq\mathcal D$. The VOA $U$ has three simple modules with fusion rules \eqref{eq:seventhfusion}.
\item Otherwise there are a $B$ from \eqref{eq:negativefour} and a positive strongly rational $A$ with $\operatorname{Rep}(A)\simeq\mathcal U\boxtimes\mathcal W'$, $\mathcal W'$ weakly integral, such that
\begin{equation}\label{eq:seventhext}
       V=B\otimes A\qquad\text{or}\qquad
       V=(B\otimes A)\oplus(P\otimes N) .
\end{equation}
The second alternative denotes a simple conformal extension and occurs only with one of the last two rows. Here $N$ is an order-two simple current of $A$ with twist $-1$.
\end{enumerate}
In both cases the minimizing simple module is unique and its lowest space is a line. In \textup{(2)} its lowest weight is $h_{\min}(B)$. Conversely every simple extension of the indicated form in \textup{(2)}, including the tensor products, satisfies \eqref{eq:seventhfactor} with the same $\mathcal U$ in \eqref{eq:complementhyp}. In \textup{(2)}, $\mathcal W$ is weakly group-theoretical if and only if $\mathcal W'$ is.
\end{theorem}

\begin{proof}
Write $h=h_M$, $k=h_X$. By the determinant calculation in \cref{lem:threeorders}, $a=7h\bmod7$ is an integer residue and $k\equiv-2h\bmod\Z$. The residue $a$ is nonzero by nondegeneracy. We use the spherical structures induced by $V$. Apply the column norm comparison of \cref{prop:weakint} to the pseudo-unitary category $\mathcal D$. The label $J$ of its positive column is invertible. Since the positive character is real, $J$ is self-dual. Its categorical dimension when $\theta_J=-1$ is one, since the ratio at the positive column is $d_J\theta_J^{-2}=1$. The calculation of \eqref{eq:sevenmat} in $\mathcal B$ uses just its fusion rules and twists, so gives the following label for the positive column in the product.
\[
         \begin{array}{c|ccc}
                a&\pm1&\pm2&\pm3\\ \hline
                o&J&JX&JM
         \end{array}
\]
To read the table, substitute $u=2\cos(2\pi a/7)$ in \eqref{eq:sevenmat} and divide each column by its first entry. The unique column of positive ratios in $\mathcal B$ is the first, third or second for $a=\pm1,\pm2,\pm3$, respectively. In the last two columns the twist of $o$ is nontrivial since $\theta_J^4=1$, so $h_o=h_{\min}(V)<0$ by \cref{lem:minprimary}.

\emph{Step 1. Positive realizations.}
If $o=J$, it is the unit by \cite[Theorem 3]{DSW}. Thus all categorical dimensions are positive.

Let $\mathcal C$ be the integer-spin subcategory in the module category of $L_5(\mathfrak{sl}_2)$. We show that $\mathcal B$ with positive dimensions is $\mathcal C$ or $\mathcal C^{\rm rev}$ as a ribbon category. By \cite[Section 4.3]{Ostr3} the three underlying fusion categories with these rules are Galois conjugate. A pivotal structure is unique when it exists, since the fusion rules force every tensor automorphism of the identity to be trivial. The dimension of $M$ is a root of the irreducible cubic $x^3-x^2-2x+1$. Its three roots occur on the three conjugates, and only $\mathcal C$ has positive dimensions on both $M$ and $X$.

The current of label five in $L_5(\mathfrak{sl}_2)$ has twist $i$ and precisely the even labels in its centralizer by the conformal weights $j(j+2)/28$. Thus $\mathcal C$ is nondegenerate. A braiding on its underlying fusion category gives a fully faithful braided functor by half-braidings to
\[
              Z(\mathcal C)\simeq\mathcal C\boxtimes\mathcal C^{\rm rev}
\]
by \cite[Proposition 3.7]{DGNO}. The least nontrivial simple dimension is $\dim M=2\cos(\pi/7)>1$. A simple of this dimension in the product has just one nonunit component. Since $M$ generates, the image is one of the factors, and the pivotal structure fixes the twist.

In particular $\mathcal B$ is unitary up to braided equivalence. Thus $V$ is positive by \cref{lem:unitaryfactor} with $\mathcal B\boxtimes\mathcal U$. Both possibilities have positive strongly rational realizations. For $\mathcal C$ glue the two pointed factors of $L_5(\mathfrak{sl}_2)$ and $L_1(\mathfrak e_7)$ of opposite twists $i,-i$, as in \cite[Remark 3.12]{MR}. For $\mathcal C^{\rm rev}$ use the full reverse of $L_5(\mathfrak{sl}_2)$, realized by \cite[Theorem 5.7]{DLRW} and \cref{rem:reverse}, and $L_1(\mathfrak{sl}_2)$. In both cases the pointed factors are ribbon reverses by the classification of pointed categories, and the diagonal extension argument of \cref{thm:fibsplit} gives a strongly rational realization. It is positive by \cref{thm:threevir} and its twists. Glue $V$ to the realization of $\mathcal B^{\rm rev}$ by the same argument. This gives $H$ and the required coset, with $H$ positive by \cref{lem:unitaryfactor}.

\emph{Step 2. The two negative columns.}
For $o=JM$ we have $(JM)^2=V+X$ and $\operatorname{FPdim}JM=2\cos(\pi/7)$. By \cref{cor:minprimaryvir,thm:virnegative} we have $q=7$ and $p=3$ or $4$. For $p=3$ this gives a tensor product, and for $p=4$ the allowed summands over the Virasoro algebra are the vacuum and $U_{1,3}$.

For $o=JX$ apply \cref{lem:threeorders}. Its first case gives the tensor factor at $(2,7)$ and its second gives precisely the hypotheses of \cref{prop:NSrecognition}. This completes the list of the possible $B$ and the restrictions on their summands in $V$.

\emph{Step 3. The complementary category.}
Put $A=\operatorname{Com}_V(B)$. By \cref{thm:solvcoset} it is strongly rational. When $P$ occurs, the algebra $B\otimes A$ is the fixed algebra of the involution negating the $P$-summands. By the fixed-point calculation in \cref{thm:index}, the odd summand is a single order-two simple current $P\otimes N$. The integral grading forces $\theta_N=-1$. This gives \eqref{eq:seventhext}.

In either direction start with \eqref{eq:seventhext} and use \cref{lem:negativefour}. The factor of $\operatorname{Rep}(B)$ with \eqref{eq:seventhfusion} is unchanged by taking local modules. This factor is not pseudo-unitary. Indeed the weights of its generator $U_{5,1}$ give $7h_M\equiv6p\bmod7$ with $p=2,3,4,12$, hence $7h_M\not\equiv\pm1$. Its pivotal structure is unique, and the only pseudo-unitary choices in the table above have $a=\pm1$. Thus in the forward direction the factor cannot lie in the pseudo-unitary complement $\mathcal D$, since the positive spherical structure of \cite[Proposition 8.23]{ENO1} would restrict to it. Its generator has Frobenius--Perron dimension $2\cos(\pi/7)$. This is the least dimension of a nontrivial simple object in $\mathcal B$, attained only by $M$. Thus the generator is $M$ tensored with an invertible object of the complement. Writing the generator as $M\boxtimes g$, its square contains the unit, so $g^2=\mathbf1$ and the other summand is $X\boxtimes\mathbf1$. The product with this summand contains $X\boxtimes\mathbf1$ by \eqref{eq:seventhfusion}, forcing $g=\mathbf1$.

It follows that $\mathcal D$ is $\mathcal E\boxtimes\operatorname{Rep}(A)$ in the tensor product case and the local modules in this category for $\mathbf1\oplus(P\otimes N)$ otherwise. We show that the factor $\mathcal U$ passes in both directions. For tensor products, the first two rows of \eqref{eq:negativefour} have $\mathcal E$ pointed. In the last two, $\mathcal E$ is pointed or Ising. Any such factor in $\mathcal U\boxtimes\mathcal W$ lies in $\mathcal W$. Indeed all invertibles do, and a simple of dimension $\sqrt2$ in an Ising factor has a square consisting of two distinct invertibles. Its $\mathcal U$-component therefore has square supported on the unit, so is invertible. This proves the assertion for tensor products by taking centralizers.

In the extension case let $J_*$ be the free module on $P\boxtimes\mathbf1$, equivalently on $\mathbf1\boxtimes N$. It is a nontrivial invertible of $\mathcal D$ by adjunction. Induction gives a braided equivalence of centralizers
\begin{equation}\label{eq:fermcentralizers}
       \{N\}'_{\operatorname{Rep}(A)}
            \simeq \{J_*\}'_{\mathcal D},\qquad
       Z\longmapsto\operatorname{Ind}(\mathbf1\boxtimes Z).
\end{equation}
Indeed these objects centralize the extending current and induce local modules. The functor is fully faithful since in free-module adjunction the second summand has first label $P\ne\mathbf1$. It lands in the indicated centralizer by the first description of $J_*$. Both centralizers have Frobenius--Perron dimension $F(A)/2$ by \cite[Theorem 3.14]{DGNO} and \cref{thm:index}, since $\operatorname{FPdim}\mathcal E=4$. This proves essential surjectivity. The factor $\mathcal U$ on either side centralizes the indicated current and splits off on the other side by \cite[Theorem 3.13]{DGNO}.

Now the extension object is supported on $\mathcal E\boxtimes\mathcal W'$ because $N$ lies in $\mathcal W'$. Hence $\mathcal W$ is obtained from $\mathcal E\boxtimes\mathcal W'$ by the same operation, with no $\mathcal U$ factor. We have
\[
     \operatorname{FPdim}\mathcal W=
     \frac{\operatorname{FPdim}\mathcal E\cdot\operatorname{FPdim}\mathcal W'}{d^2},
       \qquad d=1,\ 2
\]
for the tensor product and extension respectively. Thus weak integrality passes in either direction since these dimensions are algebraic integers. In particular $A$ is positive by \cref{lem:unitaryfactor}. The equivalence for the weakly group-theoretical property follows from \cite[Proposition 4.56]{DGNO} and \cite[Proposition 4.1]{ENO} as in the proof of \cref{prop:wgtcover}. Indeed $\mathcal E$ is nilpotent, and in the second case the extending current has trivial self-braiding by commutativity, giving a Tannakian subcategory. Conversely the extensions are strongly rational by \cite[Theorem 4.10]{CMSY}.

It remains to check the minimum in the extension case. By \cref{prop:interregular} the effective charge is unchanged, hence the minimum is unchanged. In $B\otimes A$ it occurs only in the module $B^o\otimes A$ from \cref{lem:negativefour}, with a one-dimensional lowest space. The order-two current acts freely on this label because $N\ne A$. The free module on this label has a one-dimensional endomorphism algebra by adjunction, so is simple. Any simple $V$-module attaining the minimum must contain the label and therefore be this free module, again by adjunction. The other summand on restriction has strictly larger lowest weight since $N$ is nontrivial and $A$ is positive. Thus the lowest space is still a line.
\end{proof}

\subsection{Effective classification with additional factors}\label{sec:productlist}

\begin{theorem}\label{thm:fiblist}
Consider regular VOAs $V$ of CFT type with a braided equivalence
\begin{equation}\label{eq:listproduct}
         \operatorname{Rep}(V)\simeq
                   \mathcal B\boxtimes\mathcal U\boxtimes\mathcal W .
\end{equation}
Take $\mathcal W$ weakly group-theoretical. Allow $\mathcal U$ to be trivial, a pseudo-unitary category with the Fibonacci rules or \eqref{eq:seventhfusion}, or the product of two braided equivalent pseudo-unitary Fibonacci categories. Allow the following choices of $\mathcal B$.
\begin{enumerate}
\item $\mathcal F_-^{\boxtimes m}\boxtimes\mathcal F_+^{\boxtimes p}$ for arbitrary $m,p\ge0$.
\item A non-pseudo-unitary factor with \eqref{eq:seventhfusion}.
\end{enumerate}
Given a rational upper bound on $c_{\rm eff}(V)$ and an integer upper bound on the number of distinct lowest weights modulo $\Z$, one can list these VOAs up to isomorphism with all the data of \cref{thm:arithmetic}. One can decide membership on the list of that theorem, also for specified choices of the rules and the integers $m,p$.

For the strongly rational members, a rational upper bound on $c(V)$ can replace the bound on $c_{\rm eff}(V)$ if we keep the bound on the number of residues and also bound $m+p$ in \textup{(1)}. Alternatively, a rational upper bound on $c(V)$ and an integer rank bound suffice to list all the strongly rational members of both families.
\end{theorem}

A bound on $c(V)$ and the number of residues alone would not suffice in \textup{(1)}. For $V=Y^{\otimes m}$ with $m\ge1$, we have $c(V)=-22m/5$ and $r(V)=2^m$, while the lowest weights $-j/5$ for $0\le j\le m$ give at most five residues. Without self-contragredience even $c(V)=6$ and rank four allow infinitely many examples in \textup{(1)} with $m=p=0$ and pointed module category (\cref{prop:shiftfamily}).

\begin{proof}
We first work with strongly rational VOAs, given upper bounds $C,r$ on effective central charge and rank. We may take $C\ge0$. In \textup{(1)} we have $2m+3p\le5C$ by \cref{thm:fibpower}. To turn a bound on $c(V)$ into one on $c_{\rm eff}(V)$, add $24m/5+6p/5$ in \textup{(1)} or $72/7$ in \textup{(2)} by \cref{thm:fibpower,thm:seventhsplit}. In \textup{(1)} use $24(m+p)/5$ if only the sum is bounded. A rank bound supplies such a bound since $2^{m+p}\le r(V)$. The possible $\mathcal U$ are unitary up to braided equivalence by \cref{thm:fibsplit,thm:seventhsplit}. Indeed the pivotal structure is unique for either ring, so pseudo-unitarity gives positive dimensions. Thus \eqref{eq:complementhyp} applies. In all cases there is a unique minimizing module with a one-dimensional lowest space, by \cref{lem:unitaryfactor,thm:fibpower,thm:seventhsplit}. We can therefore compute an upper bound $M$ for $F(V)$ from $C,r$ by \cref{thm:onemin}\textup{(2)} with the trivial subcategory, since the number of residues is at most $r$.

\emph{Step 1. List the positive members.}
These have $\mathcal B$ trivial since positive dimensions restrict to every fusion subcategory. For $\mathcal U$ trivial use \cref{thm:wgt}. Otherwise choose one positive strongly rational realization $U$ of each possible ribbon reverse of $\mathcal U$. For each individual factor we can find these by \cref{thm:rankthree} with increasing integer charge bounds, using the fusion rules and twists to distinguish them. For the product take the tensor square of the realization of one reverse factor. Existence and sufficiency of these tests follow from \cref{thm:fibsplit} and Step~1 of \cref{thm:seventhsplit}.

Apply \cref{cor:coscandidates}\textup{(2)} to each $U$ with bounds $C,r$. Every coset on the resulting list is regular by \cref{thm:twocoset}. Thus the search for \eqref{eq:finitegap} terminates on every entry. As in the proof of \cref{cor:coslist}, compute the $C_2$-dimension, identify the coset on the corresponding list of \cref{thm:arithmetic} and impose the actual bounds.

\emph{Step 2. List the nonpositive members.}
Take the positive strongly rational $A$ from Step~1 with the prescribed type of $\mathcal U$, using charge and rank bounds $C,4M$. Indeed effective charge is additive on tensor products and is unchanged by conformal extension by \cref{prop:interregular}. In \textup{(1)} the rank identity from \eqref{eq:fibstable} is $r(V)=2^{m+2(p-d)}r(A)$, so $r(A)\le r(V)$. In \textup{(2)} the extension object has dimension at most two, so \cref{thm:index} suffices.

For a fixed Virasoro minimal model of parameters $a,b$ use \cref{thm:arithmetic} with the bound $(a-1)(b-1)/2$ on its $C_2$-dimension from the singular vector \cite[Theorem 4.2.1 and Proposition 4.3.2]{GKvac}. Select the VOA generated by its conformal vector at the specified charge by checking the span of Virasoro words through a known strong generating bound. The simple quotient is unique.

In \textup{(1)} enumerate even codes and the homomorphisms to the simple currents satisfying \eqref{eq:wordtwist}, and form \eqref{eq:fibcode}. In \textup{(2)} use the models in \eqref{eq:negativefour}. For the last row take the simple conformal extensions with restriction \eqref{eq:NSbranches}. The proof of \cref{lem:negativefour} works for every such extension and identifies $P$ by restriction. Now form the tensor products and extensions of \eqref{eq:seventhext}. In both cases use \cref{thm:extlist} at each extension, keeping exactly the indicated decompositions by the multiplicity calculation there. By \cref{thm:fibpower,thm:seventhsplit} the prescribed categories occur and these constructions exhaust the list. Remove repetitions by the isomorphism test and impose the actual bounds.

\emph{Step 3. Lift the factors across a change of conformal vector.}
Let $V$ now be regular of CFT type and use $\sigma,U,J$ from \eqref{eq:correction} and \cref{prop:regreduction}. We claim that the categorical condition in the theorem is equivalent for $V$ and $U$. It suffices to consider $\sigma\ne1$. In this case $\mathbf1,J$ generate a Tannakian subcategory, since the self-braiding of $J$ is trivial by commutativity and the product $J\boxtimes J\to\mathbf1$ is an isomorphism. This uses the braiding alone. The local modules for $\mathbf1\oplus J$ give $\operatorname{Rep}(V)$ by \cref{cor:regcat} and its proof.

If $\operatorname{Rep}(U)$ has the chosen factors $\mathcal B,\mathcal U$, then $J$ belongs to the centralizer of their product since these factors have no nontrivial invertibles. Taking local modules preserves these factors. On its centralizer the neutral component of de-equivariantization is weakly group-theoretical if and only if the centralizer is. Indeed use \cite[Proposition 4.56]{DGNO} and closure under quotients, subcategories, group extensions and equivariantization \cite[Proposition 4.1]{ENO}.

Conversely we lift the generating labels to simples of $U$ centralizing $J$. In the Fibonacci case take a lift $Y$ of the nonunit label. By the free action and \eqref{eq:reginduce},
\[
         Y^2=B+C Y,\qquad B,C\in\{\mathbf1,J\}.
\]
Replace $Y$ by $CY$ to get $C=\mathbf1$. Now $Y^\vee=BY$. Squaring this dual gives both $B+Y$ and $B+BY$, so $B=\mathbf1$ by freeness.

For \eqref{eq:seventhfusion} take a lift $m$ of $M$ and choose the lift $x$ of $X$ in its square. Thus
\[
         m^2=B+x,\qquad mx=Cm+Dx,\qquad B,C,D\in\{\mathbf1,J\}.
\]
We have $m^\vee=Bm$, hence $x^\vee=x$. Comparing the $x$-terms in the dual of $mx$ gives $B=\mathbf1$. Replace $m$ by $Dm$ to arrange $D=\mathbf1$. Comparing $m^2x$ with $m(mx)$ gives $x^2=C+Cx+Cm$. Since $x$ is self-dual, $C=\mathbf1$.

For either set of rules the lifted labels form a fusion subcategory mapped equivalently onto the given factor by braided induction, since their images are simple and distinct. Lift each of the chosen factors in this way. The lifts centralize one another since induction sends their double braidings to the identity and is faithful. Faithfulness also follows by restricting an induced morphism to the unit summand. The lifted factors are nondegenerate and hence split off by \cite[Theorem 3.13]{DGNO}. Their pseudo-unitarity is unchanged under equivalence. The assertion on centralizers proves the claim.

\emph{Step 4. Return to the given bounds.}
The unique minimizing module with lowest space a line for $U$ gives the same property for $V$ by \eqref{eq:regtrace}. The sums are disjoint and one contains the minimal primary of $U$ as in the proof of \cref{thm:onemin}. Thus from $C$ and the number of residues we can compute a rank bound $r$ by part~\textup{(2)} of that theorem with the trivial subcategory. For $U$ we may use $C,4r$. On the resulting strongly rational list take a common bound $D$ for $\dim R_U$. Then
\[
                        \dim R_V\le D^{B_D+1}.
\]
Indeed $C_2(V)$ contains $C_2^U(U)$ and also $C_2^U(J)$ if the second summand is present, where the superscript specifies the acting VOA. Both summands are included in the same sum in \eqref{eq:cn} for $n=2$ and the identity automorphism of $U$. The conformal shift leaves all these subspaces unchanged. Apply \cref{thm:arithmetic}. Test the categorical condition by computing the corrected $U$ and comparing with the strongly rational list. The correction is found by a linear system. One obtains a presentation for $U$ by the same kernel and finite-gap calculations, using \eqref{eq:newone} and the weight comparison in \cref{thm:arithmetic} to compute each requested space. This also decides membership for any given entry by taking its effective central charge and rank as bounds.
\end{proof}

\begin{corollary}\label[corollary]{cor:effectivegenus}
Let $c$ be rational and let $\mathcal C$ be a modular tensor category specified by fusion rules, associativity and braiding matrices and twists over the algebraic numbers. Suppose $\mathcal C$ has rank at most three, is weakly group-theoretical or satisfies the categorical hypotheses of \cref{thm:fiblist}. One can compute the entire bulk genus of strongly rational VOAs with these data up to isomorphism. In particular one can decide existence and uniqueness. A factorization of $\mathcal C$ need not be supplied.
\end{corollary}

\begin{proof}
Take the union of the lists of \cref{thm:wgt,thm:rankthree,thm:fiblist} with upper charge bound $\max(c,0)$ and rank bound $\rank\mathcal C$. Keep the strongly rational members of charge $c$, test ribbon equivalence by \cref{thm:algcat} and remove repetitions.
\end{proof}


\section{Reconstruction from partition functions}\label{sec:recon}

We now turn the invariant functions of \cref{sec:moduli} into coefficients of the partition functions of Carpi and Codogni. Their definition \cite[Definition 3.2]{CC} uses
\[
 \gamma_k(w,z)=\sum_{a\otimes a^\vee\text{ in }\Omega_k}Y(a,w)Y(a^\vee,z),
 \quad
 Z_{V,g}=\sum_{k_1,\ldots,k_g\ge0}
  (\vac,\gamma_{k_1}(w_1,z_1)\cdots\gamma_{k_g}(w_g,z_g)\vac)
       \prod_{\nu=1}^g q_\nu^{k_\nu}.
\]
We write $Z_{V,0}=1$. A coefficient in the sewing parameters $q_\nu$ is a rational function of the insertion points $w_\nu,z_\nu$. By a Laurent coefficient we mean a scalar obtained by expanding this rational function in the displayed order, in the region $|w_1|>|z_1|>\cdots>|w_g|>|z_g|>0$. We prove a uniform version of reconstruction, addressing \cite[Question 9.4]{CC} in the strongly rational holomorphic case. For the counterexamples with only self-contragredience and CFT type assumed, go directly to \cref{sec:cc}. For two simple unitary VOAs we need just the conversions in \cref{lem:contract,lem:handlepower} for triples, without the holomorphic trace formula for $\omega$. In \cref{sec:orbrec} we descend to graded subalgebras.

\begin{theorem}\label{thm:effective}
For $c\in8\Z_{\ge0}$, take an integer
\[
                             m\ge\max(1,c/8-1)
\]
and any integer $g\ge 2^{\,7^c}$. The single rational function
\begin{equation}\label{eq:diagonalhandle}
                         [q_1^m\cdots q_g^m]Z_{V,g}
\end{equation}
determines $V$ up to isomorphism among strongly rational holomorphic VOAs of the fixed charge $c$. A sufficient finite list of its Laurent coefficients can be computed from $c,m,g$ alone. For $c\ge32$ and $V_1=0$ the same conclusions hold for $m\ge c/8-2$. In particular one can take all handle weights equal to two at charge $24$, and also at charge $32$ when $V_1=0$.
\end{theorem}

The genus bound is large and independent of the common handle weight. We obtain it without enumerating VOAs. First we write contractions of the three-point tensors as vacuum expectations with paired inputs. A Jacobi form calculation lets us apply invariant theory on lower weight spaces. We then use collisions between points belonging to different pairs of weight $m$. For bounded $m$ we separate the quasi-primary spaces by interpolation, a step valid without holomorphicity. For arbitrarily large $m$ we use the collisions to distinguish a fixed number of modular traces.

\subsection{Recovering the conformal vector}

The tensors in \eqref{eq:triple} use the invariant form and we have also included $\omega$ explicitly. The partition functions have only paired insertions. To pass between these descriptions we first express $\omega$ using paired insertions. This step uses holomorphicity. Carpi and Codogni obtain inclusion of the conformal vector in their partition function subalgebra in the unitary case \cite[Lemma 12.11]{CC}.

\begin{lemma}\label[lemma]{lem:omega}
For each $c\in8\Z_{>0}$ there are computable rational constants $r_0,\ldots,r_J$ with $J\le\max(1,c/8-1)$ such that every strongly rational holomorphic VOA of charge $c$ satisfies
\begin{equation}\label{eq:omega}
 \omega=\sum_{j=0}^J r_j
           \sum_{a\otimes a^\vee\text{ in }\Omega_j}B_2(a,a^\vee).
\end{equation}
The right side is a finite linear combination of mode products of paired inputs from the tensors $\Omega_k$ and their translates by powers of $L(-1)$, with no other states required.
\end{lemma}

\begin{proof}
For $u\in V_2$ put $u'=u+\tfrac12 L(1)u-\tfrac1{12}L(2)u$. Since $L(1)V_1=0$, \eqref{eq:bracketweight} gives $u'\in V_{[2]}$. The trace of $L(1)u$ vanishes by odd bracket weight and $L(2)u=(u,\omega)\vac$. Hence
\begin{equation}\label{eq:weightsplit}
 Z_V(u,\tau)=Z_V(u',\tau)+\tfrac1{12}(u,\omega)\chi_V(\tau).
\end{equation}
We can read off $(u,\omega)$ from the coefficients of $q^{j-c/24}$ in this trace for $0\le j\le J$, where
\begin{equation}\label{eq:smallJ}
                          J=\lfloor(c+4)/12\rfloor .
\end{equation}
Indeed multiply \eqref{eq:weightsplit} by $\eta^c$. The two terms on the right now have weights $k+2$ and $k$ with $k=c/2$ by \eqref{eq:eta}. We want twelve times the constant term of the weight-$k$ part.

In the combined monomial bases in $E_4,E_6$, the exponents of $E_6$ run from $0$ to $J$ exactly once. Even exponents occur in weight $k$ and odd ones in weight $k+2$ since $4\mid k$. Form the square matrix with rows indexed by the powers $q^0,\ldots,q^J$ and columns by the monomials in order of increasing exponent of $E_6$. Reduce it modulo five. As $E_4\equiv1$ and $E_6\equiv1+q+O(q^2)$, its columns are the powers $E_6^b$ for $0\le b\le J$. Passing to $(E_6-1)^b$ gives a triangular matrix with diagonal one. Thus the original matrix is invertible over $\Q$.

Multiplication by $\eta^c$ uses only the indicated coefficients through this order. Extracting the desired constant therefore gives
\[
               (u,\omega)=\sum_{j=0}^J r_j\tr_{V_j} u_1
\]
with computable rational $r_j$. Now $J\le\max(1,c/8-1)$ and \eqref{eq:transpose} gives \eqref{eq:omega}.

To remove $L(1)$ from \eqref{eq:Bstate}, apply \eqref{eq:lowerlegs} to the vacuum module. It uses only the adjointness of $L(1)$ and $T=L(-1)$ and the relation $[L(1),T]=2L(0)$. Thus each $(L(1)^r\otimes L(1)^s)\Omega_j$ is a computable rational combination of
\[
          (T^{s-i}\otimes T^{r-i})\Omega_{j-r-s+i},
                             \qquad 0\le i\le\min(r,s),
\]
with negative indices omitted. These are exactly the allowed paired inputs.
\end{proof}

\subsection{From contractions to vacuum expectations}

We retain the cutoff $N$ and the space $\mathcal A$ of \cref{sec:moduli}. In this section $g$ denotes the genus. By a contraction of the tensors in $\mathcal A$ we mean a product of copies of the forms \eqref{eq:triple} and the linear form $(\omega,\cdot)$, with all positive-weight arguments paired using the inverse forms on the corresponding $E_k$, and weight-zero slots set to $\vac$. We include pairings of slots in the same tensor. By the first fundamental theorem for orthogonal groups \cite[Chapter II]{Weyl}, these contractions span the invariant polynomials on $\mathcal A$. Indeed, polarize in each tensor variable and view the resulting multilinear function as an invariant on the separate slots of all the tensors. Apply the theorem independently in each positive weight and then specialize the copies back to the original variables.

\begin{lemma}\label[lemma]{lem:degree}
Let $\mathcal T$ be a nonzero finite direct sum of tensor products of at most $Q$ factors from finite-dimensional complex orthogonal spaces $E_i$ or their duals, with $Q\ge2$. For the product $G$ of their orthogonal groups the invariant ring on $\mathcal T$ is generated by contractions of degrees at most
\[
                 2(\dim\mathcal T)Q^{2s},\qquad s=\sum_i(\dim E_i)^2 .
\]
\end{lemma}

\begin{proof}
Let $\sigma$ be the least degree through which the positive-degree homogeneous invariants cut out the null cone, the set of points whose orbit closure contains zero. Derksen's degree bound \cite{Derksen}, also stated in \cite[Section 1, after Remark 1.2]{DerM}, gives generators of degree at most
\[
               \max\{2,\tfrac38(\dim\mathcal T)\sigma^2\}.
\]
Here we have bounded the Krull dimension of the invariant ring by $\dim\mathcal T$. The group is reductive over $\C$. It suffices to see that $\sigma\le Q^s$.

We give the degree estimate for the null cone in these coordinates. If $0\notin Y=\overline{Gx}$ then $\deg Y\le Q^s$. Indeed $G$ is cut out by quadrics in $\mathbb A^s$, and $g\mapsto gx$ has degree at most $Q$, since inverses of orthogonal matrices are transposes. Write $a=\dim G$ and $b=\dim Y$. All components of $Y$ have dimension $b$, as they are translates of the closure of the orbit of the identity component. Cut $Y$ by $b$ general affine hyperplanes. The $\deg Y$ intersection points belong to $Gx$. Pulling back the hyperplanes gives fibers of dimension $a-b$ over these points. Another $a-b$ general affine hyperplanes in $\mathbb A^s$ cut every such fiber in a nonempty finite set. The resulting system has at most $ Q^s$ isolated points by B\'ezout's inequality.

There is a polynomial of degree at most $\deg Y$ vanishing on $Y$ and taking value one at zero. To see this, in the projective completion choose a general linear subspace of codimension $b+1$ through zero. It misses the projective closure of $Y$ by dimension. Project to $\mathbb P^{b+1}$ from its intersection with the hyperplane at infinity, using the identity if the center is empty. The projection is finite on the closure, since every positive-dimensional projective subset of a fiber would meet the center. Its image is a hypersurface of degree at most $\deg Y$ missing the image of zero. Pull back its equation, dehomogenize and normalize. Averaging the polynomial over the product of real orthogonal groups preserves both conditions and gives an invariant by Zariski density. The averaged polynomial has value one at zero and vanishes at $x$. Its positive-degree homogeneous terms are invariants and at least one must be nonzero at $x$. This proves the estimate for $\sigma$, and the assertion on contractions now follows by polarization as above.
\end{proof}

\begin{lemma}\label[lemma]{lem:contract}
Fix $c\in8\Z_{>0}$. For a strongly rational holomorphic VOA of charge $c$ with orthonormal bases as in \cref{sec:moduli}, a contraction of degree $l$ is a rational linear combination of Laurent coefficients of $Z_{V,g}$ with $g\le 3l/2$ and handle weights at most $N$. The combination can be computed from $c$ and the contraction.
\end{lemma}

\begin{proof}
First turn each scalar into a word of weight zero. Indeed for $p=i+j-k-1$ we have by \eqref{eq:contract}
\begin{equation}\label{eq:threeextract}
 C_{ijk}(a,u,t)\vac=(-1)^k\sum_{j'=0}^k
          \frac1{j'!}(L(1)^{j'}t)_{2k-j'-1}(a_p u).
\end{equation}
Use the same formula for $(t,\omega)\vac$ with $\omega$ in place of $a_p u$. Combine all these words by successive $(-1)$-products, since each evaluates to a scalar multiple of the vacuum. Every variable of positive weight is paired. As in the last paragraph of the proof of \cref{lem:omega}, on each pair we can trade all powers of $L(1)$ for translations on pairs of the same or smaller weight. We have thus obtained words in the vacuum, $\omega$ and paired inputs, allowing translations.

For every $\omega$ use a fresh pair of inputs as in \cref{lem:omega}. If there are $s$ linear factors and $l-s$ triples, the total number of pairs is at most
\[
                         s+\frac{s+3(l-s)}2=\frac{3l}2 .
\]
Expand the words into strings by \eqref{eq:iterate}, treating a translate $L(-1)^r a$ of an input as one letter. Remove translations by $Y(L(-1)a,z)=\partial_zY(a,z)$ and evaluate vacuum factors. The result, paired with the vacuum, is a finite linear combination of expressions
\begin{equation}\label{eq:pairedvac}
 \sum_{\text{paired inputs}}(\vac,(a^1)_{m_1}\cdots (a^{2g})_{m_{2g}}\vac)
\end{equation}
with each pair summed against a full $\Omega_k$.

Finally we must allow orders other than the paired order in the definition of $Z_{V,g}$. By locality the corresponding sphere functions are expansions of the same rational function in the various orders \cite[Theorem 3.5 and Remark 3.6]{CC}. More explicitly, for weights $h_1,\ldots,h_{2g}$ and variables $z_1,\ldots,z_{2g}$ multiply the vacuum function by
\[
 D_{\mathbf h}(\mathbf z)=\prod_{\alpha<\beta}
                 (z_\alpha-z_\beta)^{h_\alpha+h_\beta}.
\]
The indicated powers suffice since $a_m^\alpha a^\beta=0$ for $m\ge h_\alpha+h_\beta$. The product is a polynomial. Indeed locality now permits any variable to occur last, and creation then gives no negative powers of that variable. By the grading, only monomials of total degree $\deg D_{\mathbf h}-\sum_\alpha h_\alpha$ can occur. We compute their coefficients by multiplying the Laurent expansion in paired order by the polynomial $D_{\mathbf h}$. Divide by $D_{\mathbf h}$ in the desired order to obtain \eqref{eq:pairedvac}. For any given Laurent coefficient the binomial expansions involve finitely many choices, since the required powers in the ordered variables successively bound the outgoing exponents. This procedure also applies after the finite sums over paired inputs. It supplies a finite computation of the desired list. No paired weight greater than $N$ was used, by \cref{lem:omega}.
\end{proof}

\subsection{Reducing the weights of the paired insertions}

\begin{lemma}\label[lemma]{lem:handlewords}
Fix $c\in8\Z$ with $c\ge24$ and a realized holomorphic character with $\dim V_1\ne c(2c-1)$. Put $b=c/8-1$, or $b=c/8-2$ if $c\ge32$ and $V_1=0$. Every tensor $\Omega_n$ is a finite sum of tensors of two words formed with the vacuum, the conformal vector and paired inputs from the $\Omega_j$ with $1\le j\le b$. The expressions are uniform for strongly rational holomorphic VOAs with this character and are computable over $\Q$. For $n\ge1$, each term of this expression uses at most $17\cdot 2^n$ pairs, counting each occurrence of $\omega$ as one additional pair.
\end{lemma}

\begin{proof}
We need only a variant of \eqref{eq:primarycas} in which the two products are allowed to use any modes. For $n>b$ we claim that on $P_n$,
\begin{equation}\label{eq:squaremetric}
                   (v,w)=\sum_{1\le i,j<n}r_{ij}A_{ij}(v,w).
\end{equation}
Indeed $n\ge3$. For $n>c/8$ use the first line of \eqref{eq:squarethree}. At $n=c/8$ use the second line and the hypothesis on $\dim V_1$. The remaining case is $n=c/8-1$ with $V_1=0$. In the last line $A_{1n}=0$ and $64n^2-252n+248>0$ for $n\ge3$. In all three cases \cref{lem:squareforms} supplies the rational coefficients, uniform for the fixed character.

Substitute \eqref{eq:tracerep} in \eqref{eq:squaremetric} and project both factors to primaries to obtain $\Omega_n^P$ as in \eqref{eq:primarycas}. In this step both inverse forms used have smaller weights. Now \eqref{eq:fullcas} gives $\Omega_n$. Induction, starting with $\Omega_j$ for $j\le b$, proves the lemma. In this use of the recursion it is enough to get words. No coordinates for their intermediate states are needed.

To count the pairs, $\Pi_n$ in \eqref{eq:projection} uses at most $2n$ Virasoro modes in each term, by induction on $n$. Each $B_n$ uses at most $i+j$ such modes on inputs of weights $i,j$. Let $p_n$ bound the cost for both $\Omega_h$ and $\Omega_h^P$ through weight $h=n$, counting a Virasoro mode as one copy of $\omega$. One can take
\[
                  p_0=1,\qquad p_n=2p_{n-1}+8n .
\]
Indeed a primary inverse form through weight $b$ costs at most $1+4n$. Above $b$ we use two smaller pairs, two $B_n$ and two projections, at cost at most $2p_{n-1}+8n$. A descendant term in \eqref{eq:fullcas} uses a smaller primary inverse form and at most $2n$ more modes. Thus $p_n/2^n\le 1+8\sum_{j\ge1} j/2^j=17$.
\end{proof}

\begin{proposition}\label[proposition]{prop:handleslow}
Fix $c\in8\Z_{\ge0}$. The coefficients of the partition functions at genera at most $2^{\,7^c/2}$ with every handle weight at most $\max(1,c/8-1)$, viewed as rational functions of the insertion points, separate the strongly rational holomorphic VOAs of charge $c$. For $c\ge32$ and $V_1=0$ the upper bound on handle weights can be reduced to $c/8-2$.
\end{proposition}

\begin{proof}
First suppose $c\ge24$ and take $b$ as in \cref{lem:handlewords}. The genus-one functions give the dimensions through weight $\lfloor c/24\rfloor\le b$ by a triangular calculation, cf.\ \cite[Remark 3.3]{CC}. Indeed the collision formula \eqref{eq:Kcollision} below gives, up to the sign $(-1)^j$, the sum
\[
  \sum_{h=1}^j \binom{2j-1}{j-h}\dim(\ker L(1)\cap V_h)
\]
from the coefficient of $q_1^j$, for $1\le j\le\lfloor c/24\rfloor$. The coefficient of the last summand is one. The collision identity also holds when $V_j=0$, with both sides zero. No division by the trace is needed here. The orthogonal decomposition in the proof of \cref{lem:handlepower} then gives each $\dim V_j$. These dimensions determine $\eta^c\chi_V$ by the valence bound in weight $c/2$, hence determine the character. When $\dim V_1=c(2c-1)$ the Lie algebra and lattice argument at the end of the proof of \cref{thm:ordinarygen} gives $V\simeq V_{D_c^+}$.

The orbits in $\mathcal A$ are closed by the proof of \cref{thm:finite}, so contractions separate them by \cite[Chapter 1]{GIT}. To bound the degree required, we first pass to tensors on weights through $b$. This reduces the dimension of the group in \cref{lem:degree}.

In an arbitrary contraction on $\mathcal A$, keep its trilinear and linear factors separate. Write each factor as a vacuum coefficient by \eqref{eq:threeextract}, counting each $L(1)$ as one mode of $\omega$. Replace every contracted pair above $b$ by the two words of \cref{lem:handlewords}. Then replace each occurrence of $\omega$ by \cref{lem:omega}. By \eqref{eq:smallJ} only pairs through $b$ occur, with one case to check. For $c=32$, $V_1=0$ and $b=2$, the trace of $o(u)$ for $u\in P_2$ vanishes identically, since after multiplication by $\eta^{32}$ it has weight $18$ and order at least two. Thus on $V_2=\C\omega\oplus P_2$ we have $(u,\omega)=8\,\tr_{V_2}u_1/\dim V_2$ by testing on $\omega$. This gives \eqref{eq:omega} with $J=2$ in this case.

Each of the original factors now gives a vacuum coefficient of a word with at most
\[
             3\cdot34\cdot2^N+2(N+1)\le Q:=2^{N+7}
\]
individual inputs from weights $1,\ldots,b$. This counts both ends of every pair in the expression for an incident edge, even if some belong to a different factor. The iterate and derivative formulas express it by sphere functions of at most this arity as in \cref{lem:contract}. All the operations are uniform for the fixed character. Take as tensors all the coefficients of the numerators of these sphere functions after multiplication by $D_{\mathbf h}$, allowing all ordered lists of weights in the indicated range. Thus every original contraction is a linear combination of contractions on this new tuple. Conversely a contraction on this tuple with $2l$ slots is obtained from the paired functions with $l$ handles. Expand each numerator coefficient into scalar vacuum words and place the words consecutively, as in \cref{lem:contract}.

Put $D=\dim V_{\le b}$ and $s=\sum_{i=1}^b(\dim V_i)^2$. The tuple belongs to a tensor space of dimension $D'$ with
\[
        D'\le (Q+1)(b(1+bQ^2)D)^Q,\qquad
        s\le D^2\le e^{\pi\sqrt{8cb/3}}\le e^{\pi(c-4)/\sqrt3}.
\]
Indeed the numerator degree is at most $bQ^2$, and the second estimate follows from \cref{cor:thermal} and $b\le c/8-1$. Apply \cref{lem:degree} to this tuple for the product of the orthogonal groups in weights $1,\ldots,b$. We need at most
\begin{equation}\label{eq:paircount}
                     2Q D' Q^{2s} \le 2^{\,7^c/2}
\end{equation}
handles. For the numerical bound use $\log_2 D'\le 6cQ$, $Q\le2^{7+c/4}$ and $s\le(25/4)^c/1024$. Indeed $1+\log_2 Q+6cQ+(14+c/2)(25/4)^c/1024<7^c/2$ at $c=24$, and each term relative to $7^c$ decreases thereafter. No closedness assertion for the new tuple is needed, since its contractions recover all those on $\mathcal A$.

For $c=0,8$ there is just one algebra. At $c=16$ we must distinguish the weight-one Lie algebras $E_8\oplus E_8$ and $D_{16}$ of the two lattice VOAs in \cite[Theorem 2]{DMSmall}. On $\End(V_1)$ consider
\[
 C=\sum_{a\otimes a^\vee\text{ in }\Omega_1}
              R(a)R(a^\vee),\qquad
                 R(a)X=[\operatorname{ad}a,X].
\]
All traces of powers of $C$ are contractions of the bracket and the invariant form. They can be read from paired vacuum expectations of weight-one inputs alone. Indeed the bracket is $a_0 u$ and the pairing is $-(a_1u,\vac)$. Thus the matrix coefficients of the bracket with one dual output are vacuum expectations of three weight-one inputs. For products of these scalars one can take the words consecutively, each acting on the vacuum and returning a scalar multiple of it, and then reorder by locality as in \cref{lem:contract}.

The normalized invariant form on $V_1$ is positive definite on a compact real form for both examples. It is the negative of the level-one form on each simple summand by \eqref{eq:adjoint}. In a real orthonormal basis the $R(a)$ are skew-adjoint for the induced Hermitian form on endomorphisms. Consequently $\ker C$ is the commutant of the adjoint action, of dimension two and one, respectively. The traces through power $496^2=\dim\End(V_1)$ distinguish the characteristic polynomials by the Newton identities. Each power $j$ uses $2j$ brackets and hence at most $3j$ pairs, within the bound on the right in \eqref{eq:paircount} also at $c=16$.
\end{proof}

\subsection{One weight in one genus}

For a list of weights write
\[
       Z(k_1,\ldots,k_r)=[q_1^{k_1}\cdots q_r^{k_r}]Z_{V,r}.
\]
In this notation the positions are still variables, so $Z(k_1,\ldots,k_r)$ is a rational function. We will use the leading term at a collision between positions that are \emph{not} paired with each other.

\begin{lemma}\label[lemma]{lem:handlepower}
Let $V$ be a VOA of CFT type with a normalized nondegenerate invariant form. Suppose $m,g\ge1$ are integers and $V_m\ne0$. From $Z(m,\ldots,m)$ with $g$ entries one can recover all $Z(k_1,\ldots,k_r)$ with $mr\le g$ and $0\le k_i\le m$.
\end{lemma}

\begin{proof}
Set $A=L(1)$, $T=L(-1)$, and let $Q_h=\ker A\cap V_h$. We have
\[
        V_m=\bigoplus_{h=1}^m T^{m-h}Q_h,\qquad
 (T^p a,T^p b)=p!\,(2h)(2h+1)\cdots(2h+p-1)(a,b)
                \quad(a,b\in Q_h).
\]
This is an orthogonal sum with nondegenerate summands. Indeed $AV_1=0$ and $AT^p a=p(2h+p-1)T^{p-1}a$. Inductively $TV_{m-1}$ is nondegenerate and its orthogonal complement is $Q_m$. We use the value one for the empty product.

Define on $V_m$ the self-adjoint operator
\[
                K_m=\sum_{j\ge0}\frac{T^j A^j}{(j!)^2}.
\]
The coefficient of the pole of order $2m$ for $a,b\in V_m$ is
\begin{equation}\label{eq:Kcollision}
                       a_{2m-1}b=(-1)^m(K_m a,b)\vac .
\end{equation}
In fact apply \eqref{eq:adjoint} with the vacuum and expand the two exponentials using creation. On $T^p Q_h$, $p=m-h$, the eigenvalue of $K_m$ is
\[
 \sum_{j=0}^p \binom pj\binom{2h+p-1}j=\binom{2m-1}p .
\]
These $m$ possible values are positive and mutually distinct. In particular $\tr K_m>0$. Colliding the two points of a single pair and taking this coefficient multiplies the remaining function by $(-1)^m\tr K_m$. Colliding all $g$ pairs gives $(-1)^{mg}(\tr K_m)^g$. Taking the positive $g$th root after removing the sign determines $\tr K_m$, and we obtain the equal-weight functions with any smaller number of pairs.

Use now $j+1$ pairs of weight $m$ in a row. For each of the first $j$ pairs collide its second point with the first point of the next pair and take the coefficient in \eqref{eq:Kcollision}. After removing the sign $(-1)^{mj}$ the two free positions are paired by $(K_m^j\otimes 1)\Omega_m$. Indeed each contraction replaces $\sum(a,e)e^\vee=a$ by $\sum(K_m a,e)e^\vee=K_m a$. The collapsed positions have vacuum insertions, so their variables drop out. The same procedure works on disjoint lists of pairs in a single rational function.

Interpolation in $K_m$ of degree at most $m-1$ gives the orthogonal projection to each $T^{m-h}Q_h$. Thus, using at most $m$ pairs per desired pair, we get independently in each pair the tensor
\[
             (T^{m-h}\otimes T^{m-h})\Omega_h^{Q}
\]
after multiplying by the known factor in the norm formula, where $\Omega_h^Q$ is the inverse form on $Q_h$. This gives the rational functions for the $\Omega_h^Q$ with $m-h$ derivatives in each of their two variables.

These derivatives can be removed uniquely. A vacuum expectation with a positive-weight input tends to zero as its variable tends to infinity, by \eqref{eq:adjoint} after putting this input first. Differentiating in any of the other variables preserves this property, by Laurent expansion at infinity. Hence a derivative of prescribed order determines the function, since the polynomial ambiguity vanishes. This also gives a finite linear computation by the pole and degree bounds in \cref{lem:contract}. This recovers the functions with a full inverse form $\Omega_h^Q$ at each pair, independently for $1\le h\le m$. The orthogonal sum and translation now give the functions with full inverse forms $\Omega_{k_i}$. Weight zero just inserts vacua.
\end{proof}

\subsection{Recovering low weights from arbitrarily large handle weights}\label{sec:largehandles}

Interpolation on all the eigenspaces of $K_m$ costs up to $m$ handles per pair. To obtain a genus independent of $m$ we use a different calculation when $m$ is large. It suffices to recover $\omega$. Indeed, for $1\le h<m/2$ and $p=m-h$ the Virasoro relations give
\begin{equation}\label{eq:highlow}
   (L(p)\otimes L(p))\Omega_m
    =\left(2ph+\frac{c(p^3-p)}{12}\right)\Omega_h .
\end{equation}
Here the transposed operator is $L(-p)$, and $L(p)$ kills $V_h$.

\begin{proposition}\label[proposition]{prop:highhandles}
Suppose $V$ is strongly rational and holomorphic of charge $c\ge16$ and $m\ge2^{c^4}$. For fixed $c,m$, the scalar $\tr K_m$ determines the character among such VOAs. Once the character is fixed, $\omega$ is a computable rational linear combination of words, each using at most $\lceil c/24\rceil$ pairs of weight $m$. Thus from $Z(m,\ldots,m)$ at genus $g$ one can recover every $Z(h_1,\ldots,h_l)$ with
\[
     0\le h_i<m/2,\qquad (1+2\lceil c/24\rceil)l\le g .
\]
\end{proposition}

We use two kinds of collisions. A closed chain measures the character. An open chain with one final collision gives a vector of weight two. Its pairing with a quasi-primary measures a difference of two traces. We will use several chain lengths to separate the conformal vector from primary vectors. The next estimate makes both separations quantitative. Write
\[
 A=c/24,\qquad k_h=\binom{2m-1}{m-h},\qquad r_h=k_h/k_1
        \quad(1\le h\le m).
\]
For $0\le t<A$ integral, put $d=c-24t$ and define
\[
 G_t=\frac{E_4^{d/8}}{\eta^d}=q^{-A}\sum_{h\ge0}b_hq^h,\qquad
 D_h=b_h-b_{h-1},\qquad b_{-1}=0 .
\]
The coefficients $b_h,D_h$ depend on $t$. They are nonnegative integers by the products, since the factor $1-q$ for $D_h$ cancels one denominator. If $A$ is integral we also use $G_A=1$.

\begin{lemma}\label[lemma]{lem:binmom}
For $c,m$ as in \cref{prop:highhandles}, $0\le t<A$ and $1\le j\le c$ integral, let
\[
  L_{tj}=\frac32\left(\frac{\pi^2(c-24t)}6\right)^{2/3}
                        \left(\frac{m}{2j}\right)^{1/3},
      \qquad w_h=h(2h-1)(2h-2).
\]
Each of the three sums below is positive with logarithm differing from $L_{tj}$ by at most $100(c+\log m)$.
\[
 \sum_{h=1}^m r_h^j D_h,\qquad
 \sum_{h=2}^m w_h r_h^j D_h,\qquad
 \sum_{h=2}^m w_h r_h^j
 \left(\frac{h-A}{h}b_h-\frac{h-1-A}{h-1}b_{h-1}\right).
\]
\end{lemma}

\begin{proof}
\emph{Use the character of a lattice VOA.}
The function $G_t$ is the character of $U=V_{E_8}^{\otimes d/8}$, since $\eta^8\chi_{V_{E_8}}$ is a modular form of weight four and constant term one. Put $\nu=\pi^2d/6$ and $B(x)=\sum_{h\ge0}D_he^{-xh}$. For $x>0$ we have
\begin{equation}\label{eq:laplacebin}
   e^{\nu/x-Ax}
       \le \frac{B(x)}{1-e^{-x}}
       =\sum_{h\ge0}b_he^{-xh}=e^{-tx}F_U(x)
       \le e^{\nu/x}.
\end{equation}
The upper bound is \cref{cor:thermal}. For the lower bound use modular inversion on $e^{-Ax}G_t(ix/(2\pi))$ and keep just the vacuum.

\emph{Where the mass lies.}
The binomial factor $r_h^j$ is approximately $e^{-jh^2/m}$. Choose $x$ so the maximum of $xh-jh^2/m$ occurs at $h=\nu/x^2$, the negative derivative of $\nu/x$. Thus
\[
      x=(2j\nu/m)^{1/3},\qquad u=\nu/x,\qquad
      xh-jh^2/m=u/2-\frac{(xh-u)^2}{2u}.
\]
Here $L_{tj}=3u/2$. The assumptions give $1/m\le x<1/c$ and $u\ge (m/(2c))^{1/3}>144(c+\log m)$.

Give $h\ge0$ probability $D_he^{-xh}/B(x)$. We claim that at least half the mass lies in $|xh-u|\le6\sqrt u$. Indeed, for $\lambda=\pm1/\sqrt u$,
\[
     \mathbb E e^{\lambda(xh-u)}
       =e^{-\lambda u}\frac{B((1-\lambda)x)}{B(x)}
       \le 2\exp\!\left(Ax+\frac{u\lambda^2}{1-\lambda}\right)
       \le 2e^3 .
\]
The factor two bounds the ratio of the factors $1-e^{-x}$ in \eqref{eq:laplacebin}. On each tail one exponential exceeds $e^6$, so the total probability outside is at most $4e^{-3}<1/2$.

\emph{The cost of replacing the Gaussian by the binomial.}
In $\log r_h=\sum_{v=1}^{h-1}\log((m-v)/(m+v))$ the linear terms give $-h(h-1)/m$. The remainder is nonpositive, and for $h\le m/2$ its absolute value is at most $h^4/m^3$ by $2\sum_{l\ge1} z^{2l+1}/(2l+1)\le z^3$ for $0\le z\le1/2$. Hence
\[
 \begin{aligned}
    xh+j\log r_h&\le u/2+c &&(1\le h\le m),\\
    xh+j\log r_h&\ge u/2-18-4c &&(|xh-u|\le6\sqrt u).
 \end{aligned}
\]
Indeed on the indicated interval $2c<h\le2u/x=mx/j<m/2$, so $jh^4/m^3\le2\nu x/j^2\le4c$.

\emph{The three sums.}
Write each as $\sum_{h=1}^m r_h^j\alpha_h$, putting $\alpha_1=0$ when the sum starts at two. The parentheses in the third sum equal
\[
               (1-A/h)D_h+\frac{A b_{h-1}}{h(h-1)}.
\]
Thus $\alpha_h\ge D_h/2$ for $h\ge2c$, and $|\alpha_h|\le4h^3(1+2c)b_h$ for all $h\ge1$. The terms below $2c$ cost at most $32c^3(1+2c)e^{2c+\nu}\le e^{6c}$ by \eqref{eq:laplacebin} at one.

For the lower bound keep half the mass of $B(x)$ as above. For the upper bound sum against $b_he^{-xh}$. Using $1-e^{-x}\ge x/2$ and $Ax<1$, we obtain
\[
      \frac x8 e^{3u/2-19-4c}-e^{6c}
          \ \le\ \sum_{h=1}^m r_h^j\alpha_h
          \ \le\ 4m^3(1+2c)e^{3u/2+c}.
\]
Since $3u/2=L_{tj}$, $x\ge1/m$ and $u>144(c+\log m)$, this proves the assertion.
\end{proof}

\begin{proof}[Proof of \cref{prop:highhandles}]
\emph{The character.}
The same count of powers of $E_6$ as in \cref{lem:omega} gives
\[
   \dim\mathcal L_{c,0}=\lfloor A\rfloor+1,\qquad
   \dim\mathcal L_{c,2}=\lceil A\rceil .
\]
Indeed the even powers $2t$ correspond to $0\le t\le A$ and the odd powers $2t+1$ to $0\le t<A$, since $3A$ is integral. Now $\eta^cG_t=\Delta^t E_4^{c/8-3t}$ with $\Delta=\eta^{24}$, so the $G_t$ belong to $\mathcal L_{c,0}$ by \eqref{eq:eta}. Differentiating a weight-zero transformation law gives weight two. Thus the leading terms
\[
        G_t\sim q^{t-A}\quad(t\le A),\qquad
        q\,dG_t/dq\sim(t-A)q^{t-A}\quad(t<A)
\]
give bases of the two spaces by triangularity.

Write $\chi_V=\sum_{t\le A}a_tG_t$, with $a_0=1$. The $a_t$ are integers of absolute value at most $e^{10c^2}$. Indeed through $h\le A$ the coefficients of $q^A\chi_V$ and $q^A G_t$ are at most $e^{4c}$ by \cref{cor:thermal} and \eqref{eq:laplacebin} at one. Back substitution in a unit triangular system of size at most $c$ gives the bound. In particular we can enumerate a finite list containing all the characters.

If $v_h=\dim V_h$, then
\[
           \tr K_m/k_1=1+\sum_{h=1}^m r_h(v_h-v_{h-1}) .
\]
The extra one corrects for $T\vac=0$. By \cref{lem:binmom} with $j=1$ the least $t<A$ where two expansions differ determines the sign of their difference in this trace. To quantify this and the determinant comparison below, consider the successive differences $L_{tj}-L_{t+1,j}$ and the mixed differences
\[
 L_{tj}+L_{t+1,j+1}-L_{t,j+1}-L_{t+1,j}.
\]
Both are at least $m^{1/3}/(10c^2)$ in the indicated ranges, setting $L_{Aj}=0$ when applicable. Apply the mean value theorem to the two factors, or integrate their derivatives up to the endpoint zero. This lower bound exceeds $10^4 c^3(1+\log m)$ for $m\ge2^{c^4}$ and $c\ge16$, as is seen first at $2^{c^4}$ and then by monotonicity. The term from $G_A$ alone, when present, has factor $r_A-r_{A+1}>0$. Thus even a difference just in the constant is detected.

\emph{Weight two.}
For $j\ge1$ after the first $j-1$ collisions of a chain of $j$ pairs in \cref{lem:handlepower}, remove their signs. The coefficient of the pole of order $2m-2$ at the two remaining positions gives the state
\[
              B_j=\sum_{\Omega_m}(K_m^{j-1}a)_{2m-3}a^\vee .
\]
For $u\in Q_2=\ker L(1)\cap V_2$, write $z_h=\tr_{V_h}u_1$. Then
\begin{equation}\label{eq:momentomega}
     \frac{(-1)^m(2m-1)(2m-2)}{k_1^j}(u,B_j)
       =\sum_{h=2}^m w_h r_h^j
                 \left(\frac{z_h}{h}-\frac{z_{h-1}}{h-1}\right).
\end{equation}
\emph{From the whole space to a diagonal block.}
The mode $u_1$ need not preserve $Q_h$. Let $U_h$ be the block obtained by restricting to $Q_h$ and projecting back orthogonally, and let $t_h=\tr U_h$. For $a\in Q_h$ the $TQ_h$ component of $u_0a$ is $T U_h a/h$. Indeed apply $L(1)$ and project onto $Q_h$. Only that component survives, and
\[
              L(1)u_0a=2u_1a,\qquad L(1)T U_h a=2hU_h a .
\]
Since $u_1T^p a=T^p u_1a+pT^{p-1}u_0a$, the diagonal block on $T^pQ_h$ corresponds to $(1+p/h)U_h$. Thus
\[
            \frac{z_l}{l}=\sum_{h=1}^l\frac{t_h}h,\qquad
            \frac{t_h}h=\frac{z_h}h-\frac{z_{h-1}}{h-1}
                   \quad(h\ge2).
\]

\emph{The factor contributed by a pair.}
For $a,b\in Q_h$, adjunction, skew symmetry and $L(1)u=0$ give
\[
   (u,Y(a,z)Y(b,w)\vac)=(-1)^h(u_1 b,a)(z-w)^{2-2h}.
\]
Put $p=m-h$ and differentiate $p$ times in each variable. The trace over a dual pair in $Q_h$ gives $t_h$. Dividing by the norm factor in \cref{lem:handlepower} and including the $j-1$ earlier collisions gives the contribution to $(u,B_j)$,
\[
       (-1)^m k_h^{j-1}\frac{(2h-2)_{2p}}{p!(2h)_p}\,t_h
        =(-1)^m k_h^j
          \frac{(2h-1)(2h-2)}{(2m-1)(2m-2)}\,t_h .
\]
Here $(x)_l=x(x+1)\cdots(x+l-1)$. The equality follows by canceling factorials for $h\ge2$, and both sides vanish for $h=1$ since $m>1$. Substituting the difference formula for $t_h$ proves \eqref{eq:momentomega}.

Also $B_j\perp TV_1$. Indeed for $y\in V_1$ the three-point function with $y$ and a dual pair summed over $Q_h$ is a fixed function of the positions times the trace of $y_0$ on $Q_h$, by the quasi-primary three-point formula \eqref{eq:trishape} below. Since $[L(1),y_0]=0$, the operator $y_0$ preserves $Q_h$ and is skew-adjoint for its nondegenerate form. Thus the trace on all of $Q_h$ is zero, even though it need not vanish on an individual eigenspace. Differentiating the paired positions proves the same for the descendant pairs. Thus the coefficient at infinity pairing with $Ty$ vanishes.

\emph{Separating the conformal vector.}
Now $Q_2=\C\omega\perp P_2$ by \cref{lem:vir}. For $\omega$ we have $z_h=hv_h$. For $u\in P_2$ its trace lies in $\mathcal L_{c,2}$ and the vacuum coefficient is zero, so it is a linear combination of $q\,dG_t/dq$ for $1\le t<A$. Take the matrix on the right of \eqref{eq:momentomega} for the sequence $hv_h$ and these derivative sequences, with columns $j=1,\ldots,\lceil A\rceil$ in order. By \cref{lem:binmom} its entries are positive with logarithms within $200(c+\log m)$ of $L_{tj}$, using $t=0$ for the first row. In that row the $a_0$ term dominates all the others by the difference estimate above, including the possible $G_A$ term of size at most $8m^3 e^{10c^2}$. For the determinant, order the rows by $t=0,1,\ldots,\lceil A\rceil-1$. The diagonal term dominates the sum of the absolute values of all other terms. Indeed removing any inversion increases the sum of the $L_{tj}$ by at least the mixed difference bound, which exceeds $400c(c+\log m)+\log(c!)$.

Undo the nonzero column factors on the left of \eqref{eq:momentomega} and invert the resulting rational matrix. This gives a linear combination of the $B_j$ pairing to zero with $P_2$ and to $c/2$ with $\omega$. It equals $\omega$ by nondegeneracy and the orthogonality to $TV_1$. Apply \eqref{eq:highlow} with fresh copies of this expression at both ends of each pair of positive target weight. A target of weight zero needs only vacuum insertions. Collisions and reordering are justified as in \cref{lem:contract,lem:handlepower}. This proves the proposition.
\end{proof}

\begin{proof}[\hypertarget{proof-effective}{Proof} of \cref{thm:effective}]
For $c=0,8$ there is nothing to distinguish. Otherwise $V_m\ne0$ in the indicated range, since $T^{m-2}\omega\ne0$ for $m\ge2$ and $V_1\ne0$ at $c=16$. By \cref{prop:handleslow} it suffices to recover the paired functions with at most $2^{7^c/2}$ pairs and the low weights indicated there. For $m<2^{c^4}$ apply \cref{lem:handlepower}, using $c^4\le7^c/2$. For larger $m$ those low weights are less than $m/2$, so \cref{prop:highhandles} suffices. In both cases $g\ge2^{7^c}$ covers the number of pairs required. To obtain a sufficient list take the Laurent coefficients giving the numerator after multiplication by $D_{\mathbf h}$ as in \cref{lem:contract}, with $\mathbf h=(m,\ldots,m)$ of length $2g$.
\end{proof}

\begin{remark}\label[remark]{rem:leastgenus}
For any allowed $m$, one can find the least positive genus for which \eqref{eq:diagonalhandle} separates, by computing representatives using \cref{thm:arithmetic} and comparing these numerators in successive genera. Equality of the entire series $Z_{V,g,i}$ for a single alternative sewing in \cite[Definition 3.2]{CC} at this genus also implies isomorphism by \cite[Corollary 8.2]{CC}. The statement about a single coefficient uses the paired convention displayed at the beginning of this section.
\end{remark}

\subsection{The reconstruction conjecture without rationality}\label{sec:cc}

Here self-duality means the existence of a nondegenerate invariant bilinear form, as in \cite[Section 2]{CC}. The examples below disprove \cite[Conjecture 1.3]{CC} and give a negative answer to \cite[Question 9.4]{CC} for every positive integral central charge. We then prove reconstruction for two simple unitary VOAs. Neither argument requires a bound on the number of modules.

\begin{theorem}\label{thm:counterpart}
For every $c\in\C$ there are uncountably many pairwise nonisomorphic self-contragredient VOAs of CFT type of charge $c$ with identical partition functions at every genus. This holds also for all the sewings $Z_{V,g,i}$ in \cite[Definition 3.2]{CC}. For example, at $c=6$ a nonabelian affine VOA and the rank-six Heisenberg VOA have the same partition functions in every genus.
\end{theorem}

\begin{proof}
\emph{An affine family.}
Let $E$ be a complex vector space of dimension $d$ and $\phi\in\bigwedge^3 E^*$. On $\mathfrak g=E\oplus E^*$ use the symmetric form
\[
        \langle x+\xi,y+\eta\rangle=\xi(y)+\eta(x)
\]
and bracket
\[
        [x+\xi,y+\eta]_t=t\phi(x,y,-)\in E^* .
\]
The derived algebra is central, and the form is invariant by alternation. This is the $T^*$-extension of an abelian Lie algebra by a three-form, cf.\ \cite[Corollary 2.23 and Theorem 4.2]{BRL}. For $t\ne0$, scaling $E$ by $s^{-1}$ and $E^*$ by $s$, with $s^3=t$, identifies the metric Lie algebra at one with that at $t$.

Take the universal affine vacuum vertex algebra $A_t$ with currents
\[
 [x_m,y_n]=([x,y]_t)_{m+n}+m\delta_{m+n,0}\langle x,y\rangle\id
                 \qquad(x,y\in\mathfrak g).
\]
We use the vacuum module induced from the trivial action of the nonnegative current modes and central element acting as one. Ordered monomials in negative current modes on the vacuum give a common graded basis by the Poincar\'e--Birkhoff--Witt theorem. The rule $[T,x_m]=-m x_{m-1}$, $T\vac=0$, is well defined since the derivation of the affine Lie algebra given by this formula preserves the inducing subalgebra and kills the central element. The commutator above gives lower truncation on the ordered monomials and locality of order at most two. The current fields create their states and are translation covariant, so give the vertex algebra by reconstruction \cite[Chapter 5]{LL}. All mode coefficients in these bases are polynomial in $t$, by commuting current modes and using \eqref{eq:iterate}.

For dual bases $e_i\in E$, $e^i\in E^*$ take
\[
                         \omega=\sum_i(e_i)_{-1}e^i .
\]
This is the zero Killing form case of the nonsemisimple Sugawara construction \cite[Section 2]{FSug}. Here one can check it directly. For $x\in\mathfrak g$, $x_0\omega=0$ by invariance, $x_1\omega=x$ and $x_n\omega=0$ for $n\ge2$, since all brackets lie in the central isotropic space $E^*$. Skew symmetry gives $\omega_0x=Tx$, $\omega_1x=x$ and $\omega_jx=0$ for $j\ge2$. The commutator with a current is therefore $[\omega_{m+1},x_n]=-n x_{m+n}$. This gives translation and the stated grading on the whole vacuum module. Applying it to $\omega$ gives $\omega_3\omega=d\vac$, $\omega_2\omega=0$, $\omega_1\omega=2\omega$, and $\omega_j\omega=0$ for $j>3$. Thus $A_t$ is a VOA of CFT type of charge $2d$.

\emph{Nondegeneracy and the partition functions.}
Since $L(1)(A_t)_1=0$, the normalized invariant form exists by \cite[Theorem 3.1]{LiForm}. Its entries in each weight are polynomial by the current adjoints $x_n^*=-x_{-n}$. At $t=0$ the bracket vanishes and the fiber $A_{t=0}$ is the rank-$2d$ Heisenberg VOA, whose form is nondegenerate. In each weight the Gram determinant is therefore a nonzero polynomial. Its vanishing at one nonzero $t$ would imply its vanishing at all nonzero $t$ by the metric isomorphisms above, which preserve $\omega$. Thus it never vanishes. This proves self-contragredience and hence simplicity by CFT type.

All scalar coefficients of the indicated sewings are now regular at $t=0$. For fixed sewing weights and Laurent exponents each coefficient uses finitely many modes and inverse Gram matrices. For $Z_{V,g,i}$ the additional pair contracted between the two vacuum expectations uses one more such inverse matrix. The isomorphisms for $t\ne0$ make each scalar sewing coefficient constant on $\C^\times$, so regularity gives the same value at zero.

The individual matrix entries can vary. For example, take $d=3$ and $\phi(e_1,e_2,e_3)=1$. Then
\[
       \big((e_1)_{-2}\vac,(e_2)_{-1}e_3\big)_t
       =-\big(\vac,(e_1)_2(e_2)_{-1}e_3\big)_t=-t .
\]
The weight-one Lie algebra is abelian at $t=0$ and nonabelian for $t\ne0$. This proves the assertion at charge six.

\emph{Counting the examples.}
Take $d=9$ and let $\phi$ range over the nonempty open set on which $x\mapsto\phi(x,-,-)$ is injective. For example a sum of volume forms on three complementary three-spaces has this property. At $t=1$ the center is precisely $E^*$. The metric Lie algebra recovers $\phi$ on the quotient by the center as $\langle[x,y],z\rangle$. Both bracket and metric are preserved by any VOA isomorphism, by the products of indices zero and one. The space of three-forms has dimension $84$ and $\dim\mathrm{GL}(E)=81$. Each orbit has closure of dimension at most $81$ and hence empty interior in the complex topology. By the Baire category theorem countably many such closures cannot cover the indicated open set. This gives uncountably many classes, all with the partition functions of the same Heisenberg VOA.

Finally tensor each family member with the same simple Virasoro vacuum VOA of central charge $c-18$, taking the trivial algebra at zero. This factor is self-contragredient and has zero weight-one space. Indeed the simple vacuum quotient has the nondegenerate form induced by the Virasoro contravariant form and $L(-1)\vac=0$. Thus the weight-one argument is unchanged. The sewing functions multiply, by decomposing each paired weight according to the two factors, so the assertion holds at every $c$.
\end{proof}

The affine examples are outside the $C_2$-cofinite case. In the ordered current basis, the quotient by $C_2$ is the symmetric algebra on the currents. Indeed a monomial with a mode of index at most $-2$ lies in $C_2$ after commuting it to the left. Conversely expansion of a $(-2)$-product in current modes gives monomials of length at most the sum of the input lengths, strictly less than the output weight. The commutators cannot increase this length.

\begin{lemma}\label[lemma]{lem:triplepartition}
Let $V$ be a self-contragredient VOA of CFT type. Write $y_n(V)$ for the tuple of the triples \eqref{eq:triple} through weight $n$ in orthonormal bases, fixing the vacuum, and $G_n=\prod_{j=1}^n\mathrm O(V_j)$. The paired functions over all genera with each handle weight at most $n$ determine the dimensions through $n$ and the values of all $G_n$-invariant polynomials on $y_n(V)$. For a contraction of degree $l$ at most $\lfloor3l/2\rfloor$ handles suffice.

For $n\ge2$, a grading-preserving isometry between two such truncations fixing the vacuum and matching the triples also matches the conformal vectors.
\end{lemma}

\begin{proof}
The triangular genus-one calculation in \cref{prop:handleslow} uses only \cref{lem:handlepower} and works in every weight. For the invariant polynomials apply the orthogonal first fundamental theorem. In the proof of \cref{lem:contract} omit the linear factors $(\omega,\cdot)$. Then \eqref{eq:threeextract} and transposition of $L(1)$ on the two ends of a pair give the assertion without introducing $\omega$ or using modularity.

The triples give $T\colon V_1\to V_2$ by $a\mapsto a_{-2}\vac$, hence $L(1)\colon V_2\to V_1$ by adjunction. The difference $x$ of the two conformal vectors lies in $\ker L(1)$ and $x_1$ vanishes on $V_2$, since both vectors act there by twice the identity. Skew symmetry in the first VOA gives
\[
          0=x_1\omega=2x-TL(1)x+\tfrac12T^2 L(2)x=2x .\qedhere
\]
\end{proof}

\subsection{A square-root bound for the number of handles}\label{sec:sqrthandles}

The uniform genus in \cref{thm:effective} uses scalar modularity. We now improve the linear cost in \cref{lem:handlepower} for the contractions of \cref{lem:triplepartition} without any modularity assumption. We combine two measurements of a quasi-primary weight $h$. Collisions give $k_h$, and expansion of a three-point function at infinity gives polynomials in $h(h-1)$. Each of the two measurements can be used on many different edges at once.

\begin{lemma}\label[lemma]{lem:binplane}
For any integer $m\ge1$, put
\[
          X_h=h(h-1),\qquad k_h=\binom{2m-1}{m-h}
                                  \quad(1\le h\le m).
\]
Every function on the $m$ points $(X_h,k_h)$ is represented by a polynomial of degree at most $R=\lceil\sqrt m\rceil-1$ in each variable, hence of total degree at most $2R$.
\end{lemma}

\begin{proof}
Put $s=\lceil\sqrt m\rceil$ and $z_h=m^2-X_h>0$. We use the first $m$ monomials in the list
\[
       z^i y^j,\qquad j=0,1,\ldots,\qquad i=0,\ldots,s-1
                      \quad\text{for each }j .
\]
Both exponents are less than $s$ since $m\le s^2$. To prove invertibility of the real evaluation matrix at $(z_h,k_h)$ we count positive zeros.

\emph{An entire function through the points.}
Each factor of
\[
        P(z)=\prod_{r=m}^\infty
       \frac{r(r+1)-m^2+z}{(r+1-m)(r+m)}
\]
is linear with positive coefficients. It differs from $1$ by $(z-m)/((r+1-m)(r+m))$, so the product converges locally uniformly. Factoring the numerators gives
\begin{equation}\label{eq:binshift}
  P(z_h)=\lim_{N\to\infty}\prod_{r=m}^{m+N-1}
        \frac{(r+1-h)(r+h)}{(r+1-m)(r+m)}
       =\frac{(2m-1)!}{(m-h)!(m+h-1)!}=k_h .
\end{equation}
Indeed the finite product divided by $k_h$ is $\prod_{i=1}^{m-h}\frac{N+i}{N+m+h-1+i}$, which tends to one. For $z\ge m$ each omitted factor is at least one, so the infinite product dominates every initial product. Thus $P$ grows faster than any polynomial there. After substituting $y=P(z)$, a nontrivial linear combination of the monomials cannot vanish identically, since its highest power of $P$ dominates at infinity.

\emph{Counting changes of sign.}
Ignore zero coefficients and read the Taylor coefficients in increasing order. Multiplication by a linear factor with positive coefficients cannot increase the number of sign changes. Indeed a nonzero coefficient in position $i$ has the sign of an old coefficient in position $i-1$ or $i$. The chosen positions are nondecreasing. This also holds for multiplication by $P$, since any finite sequence of nonzero signs in the limit already occurs for a sufficiently long partial product.

A nonzero real combination of the first $l$ monomials after substitution has at most $l-1$ sign changes. This is clear for $l\le s$. Otherwise write it as $p+PG$ with $\deg p<s$ and $G$ a combination of the first $l-s$ monomials. For $G=0$ the claim is clear. Otherwise multiplication by $P$ keeps the bound $l-s-1$ from induction. Adding $p$ changes only the first $s$ coefficients, adding at most $s$ sign changes.

Finally a real entire series with $v$ sign changes has at most $v$ distinct positive zeros unless it is identically zero. For $v=0$ this is immediate. Otherwise let $d$ be the last index in the first block of like signs of the series $F$. Then
\[
          (z\partial_z-d)F=z^{d+1}(z^{-d}F)'
\]
has $v-1$ sign changes. Induction and Rolle's theorem prove the bound. Taking $l=m$ now excludes vanishing at all $m$ distinct positive points $z_h$. Replacing $z$ by $m^2-X$ proves the lemma.
\end{proof}

The two variables will be read from different edges. We can therefore use the degree in each variable separately. Put
\begin{equation}\label{eq:handlecost}
             b_n(m)=\min\{m,n+\lceil\sqrt m\rceil-1\}.
\end{equation}

\begin{proposition}\label[proposition]{prop:handlegraph}
Let $V$ be a self-contragredient VOA of CFT type and $m\ge n\ge2$ integers with $V_m\ne0$. Given the dimensions through $n$, one can recover every contraction of degree $l\ge1$ in the triples $y_n(V)$ from \eqref{eq:diagonalhandle} whenever
\[
                    g\ge b_n(m)\lfloor 3l/2\rfloor .
\]
The linear combinations after removing surplus pairs depend only on the specified dimensions, weights and contraction.
\end{proposition}

\begin{proof}
For $b_n(m)=m$ use \cref{lem:handlepower,lem:triplepartition}. Assume $m>n+R$, with $R$ from \cref{lem:binplane}.

\emph{Trivalent graphs.}
Use the orthogonal decomposition into translates of the spaces $Q_h$ from \cref{lem:handlepower}. On three quasi-primaries of positive weights $a,b,h$ at $y,w,z$ the vacuum expectation is a scalar times
\begin{equation}\label{eq:trishape}
     (y-w)^{-a-b+h}(y-z)^{-a-h+b}(z-w)^{a-b-h}.
\end{equation}
To see this, divide by \eqref{eq:trishape}. The identities for $L(-1),L(0),L(1)$ say that the quotient is killed by $\sum_{s=y,w,z}s^j\partial_s$ for $j=0,1,2$. At distinct points this is an invertible Vandermonde system for the three derivatives. Translations differentiate these factors. Consequently the triples on the translates are known scalar multiples of the same trilinear form on $Q_a,Q_b,Q_h$. A vacuum slot gives a multiple of the pairing between equal quasi-primary weights, or zero. Contract away such pairings, using $\dim Q_h$ for a closed circle. Thus it suffices to recover a contraction on a trivalent graph with a prescribed weight between $1$ and $n$ on every edge. Loops and multiple edges are allowed.

Use one pair of weight $m$ per edge, with a point at each end, and form a three-point vacuum expectation at each vertex. The product with all the indicated pairings is accessible by taking vacuum outputs in the separate words, as in \cref{lem:contract}. By the chains in \cref{lem:handlepower}, on each edge independently we can insert a polynomial in $K_m$ of degree $j$ at cost $j+1$ pairs. In the resulting sum the edge of variable quasi-primary weight $h$ uses the inverse form on $Q_h$, divided by $(m-h)!(2h)_{m-h}$, with the polynomial evaluated at $k_h$. Each of its endpoints contributes $m-h$ derivatives. Here $(u)_j$ denotes the rising factorial.

\emph{Choose one slot at each vertex.}
Mark one incidence per vertex so that its prescribed weight $a$ satisfies $a<b+h$ for the other two weights, and no edge is marked twice. We can arrange that the edges without marks form a forest.

Indeed each vertex has at least two allowed incidences. Thus any set of $d$ vertices has at least $2d$ allowed incidences on at least $d$ edges, counting a loop twice. Hall's theorem matches each vertex to a distinct allowed edge. Mark its incidence there.

Choose such marks minimizing the number of unmarked cycles. The unmarked graph has degree at most two. On any cycle each vertex marks its third incidence. Move one of these marks onto an allowed incidence of the cycle. The freed edge goes outside the cycle. If its other endpoint were on the cycle, it too would have marked this edge, contrary to the matching. Thus the change breaks the cycle and creates none, contradicting minimality.

\emph{Read the marked weights.}
At a marked slot take the coefficient of $y^{-m-a-s}$ at infinity for $0\le s\le R$. For a quasi-primary of weight $a'$ the three-point function is $O(y^{-2a'})$ by \eqref{eq:trishape}. After $m-a'$ derivatives in $y$ it is $O(y^{-m-a'})$. Thus only $a'\le a+s$ can contribute, even if the leading term vanishes after differentiation in the other variables. On this edge use interpolation in $K_m$ to keep just $a$ among them, at cost at most $a+s$ pairs. The $y$ derivative contributes the known nonzero factor $(-1)^{m-a}(2a+s)_{m-a}$. Divide it out. We can now use any of the first $R+1$ coefficients of \eqref{eq:trishape} at $y=\infty$, retaining the derivatives at the other two slots. All these extractions at distinct vertices are independent.

\emph{Read a leaf of the forest.}
At a vertex with one remaining edge let $h$ be its variable weight. The other two weights $a,b$ are fixed, with $a$ marked. Set $w=0$, $z=1$ after taking the derivatives. For $s=0$ the scalar at this vertex is
\begin{equation}\label{eq:trizero}
        C_h=(-1)^{m-h}(b+h-a)_{m-h}(b+m-a)_{m-b}.
\end{equation}
It is nonzero at the prescribed weight since $a<b+h$ there. For $0\le s\le R$ the scalar is $C_h$ times a polynomial in $X_h$ of degree exactly $s$, with coefficients independent of $h$.

Here is a recurrence explaining the variable $X_h$. Expand \eqref{eq:trishape} in $(z-w)/(y-w)$ and apply $\partial_z^{m-h}$. This gives
\[
    \sum_{j\ge0} D_j (y-w)^{-2a-j}(z-w)^{a-b-m+j},\qquad
    D_j=(-1)^{m-h}\frac{(a+h-b)_j}{j!}(b+h-a-j)_{m-h}.
\]
Moving the two rising factorials one step gives
\begin{equation}\label{eq:trimoment}
 \begin{aligned}
   (j+1)(b+m-a-j-1)D_{j+1}
       &=(a+h-b+j)(b+h-a-j-1)D_j\\
       &=\big(X_h-(a-b+j)(a-b+j+1)\big)D_j .
 \end{aligned}
\end{equation}
No division by $D_j$ is involved. For $j<R$ the left multiplier is positive since $m>n+R$. Hence $D_j$ is $D_0$ times a polynomial in $X_h$ of degree $j$ for $j\le R$.

The coefficient of $y^{-2a-s}$ uses only $j\le s$. After $\partial_w^{m-b}$ and evaluation at $w=0,z=1$ it is a linear combination of $D_0,\ldots,D_s$ with coefficients independent of $h$. The multiplier of $D_s$ is $(b+m-a-s)_{m-b}>0$. At $s=0$ this gives exactly \eqref{eq:trizero}. This triangular change proves the claim. It also shows that all these scalars vanish if $C_h=0$, since then $D_0=0$ and the recurrence forces $D_1,\ldots,D_R$ to vanish.

By varying $s$ we therefore have every polynomial in $X_h$ through degree $R$ as a multiplier of $C_h$. The coefficient at the marked slot costs at most $a+R$ pairs on its edge. Independently, $R+1$ pairs on the unmarked edge allow every polynomial in $k_h$ through degree $R$. Hence we can multiply $C_h$ by each $X_h^i k_h^j$ with $0\le i,j\le R$, and by linearity by the indicator from \cref{lem:binplane} divided by the prescribed nonzero value of $C_h$. This fixes the edge in the entire contraction, with the other endpoint still free to use its own expansion. Remove the edge from the forest and repeat. At vertices never needed for a leaf, take $s=0$ and divide by \eqref{eq:trizero}. Finally undo the known norm factors on the edges. There are at most $\lfloor 3l/2\rfloor$ edges, each costing at most $n+R$ pairs.
\end{proof}

\begin{theorem}\label{thm:rootgenus}
Let $V,W$ be self-contragredient VOAs of CFT type. Suppose $V$ is strongly generated through weight $n\ge2$ and $\dim V_{\le n}\le D$. No growth or generation hypothesis is imposed on $W$. For integers
\begin{equation}\label{eq:rootgenus}
             m\ge n,\qquad g\ge 3 b_n(m)D^3\,9^{D^2},
\end{equation}
equality of \eqref{eq:diagonalhandle} implies equality of the dimensions through $n$. After identifying the graded spaces through $n$ by any grading-preserving isometry fixing the vacuum, every $G_n$-invariant polynomial takes the same value on $y_n(V)$ and $y_n(W)$. In particular one may take $g=O_{n,D}(\sqrt m)$.
\end{theorem}

\begin{proof}
The full collision detects the trivial VOA since $T^{m-2}\omega\ne0$ for every other one. Assume both VOAs are nontrivial, so $D\ge n$. Write $s=\lceil\sqrt m\rceil$. We first show how to read the dimensions successively from closed chains. At each step we discard the weights already read. This lets us estimate all remaining contributions using only the growth bound on $V$.

\emph{The bound on $V_m$.}
Order negative strings in the generators, using the commutator to lower total letter weight as in \cref{lem:negativewords}. There are at most $D$ letters of each positive degree, counting mode indices. Thus $\dim V_m$ is bounded by the coefficient of $q^m$ in $\prod_{j\ge1}(1-q^j)^{-D}$. At $q=e^{-x}$ the logarithm of this product is at most $D\sum_{j\ge1}1/(j^2x)$. Taking $x=\sqrt{D/m}$ gives $\dim V_m\le\exp(3\sqrt{Dm})$.

\emph{One dimension at a time.}
Put $d_i=\dim Q_i$ in either VOA. Closing the chains of \cref{lem:handlepower} gives the same moments $\sum_{i=1}^m d_i k_i^j$ for $1\le j\le g$. Suppose $d_i$ agree for $i<h$, starting with $h=1$. Subtract those terms and divide the $j$th moment by $k_h^j$. We now know the common numbers
\[
     \sum_{i=h}^m d_i r_i^j,\qquad
     r_i=k_i/k_h,\qquad r_h=1,\quad 0<r_i<1\ (i>h) .
\]
In particular the common first moment bounds the contribution from the unknown multiplicities of $W$. It is at most $\dim V_m$, since $\sum_{i=1}^m\dim Q_i(V)=\dim V_m$.

We cancel the next $s$ nodes and damp the rest by a power. Take
\[
 P_h(X)=X^J\prod_{j=1}^{\min(s,m-h)}
                  \frac{X-r_{h+j}}{1-r_{h+j}},\qquad
 J=3\lceil\sqrt{Dm}\rceil+2s+2 .
\]
The degree is at most $J+s\le g$ by \eqref{eq:rootgenus}, since $b_n(m)\ge s$ and $D\ge2$. The constant term vanishes. Hence $\sum_{i=h}^m d_i P_h(r_i)$ is common to the two VOAs. It starts with $d_h$.

For $1\le j\le m-h$ we have
\[
 r_{h+j}=\prod_{v=h}^{h+j-1}\frac{m-v}{m+v}
       \le\exp\!\left(-\frac{j(2h+j-1)}m\right)\le e^{-j^2/m}.
\]
Thus any surviving node with $i>h$ has $r_i\le e^{-1}$. At such a node the absolute value of the product following $X^J$ is at most
\[
    \prod_{j=1}^s\frac{r_{h+j}}{1-r_{h+j}}
       \le\prod_{j=1}^s\frac m{j^2}
       =\frac{m^s}{(s!)^2}\le e^{2s}.
\]
Here we used $e^x-1\ge x$ and $s!\ge(s/e)^s$. Retaining one factor $r_i$ for the common first moment, we get
\[
 \left|\sum_{i=h}^m d_iP_h(r_i)-d_h\right|
          \le e^{2s-J+1}\dim V_m\le e^{-1}<1/2 .
\]
Hence both integers $d_h$ equal the nearest integer to the same number. Induction through $h=n$ and the orthogonal decomposition give equality of the dimensions through $n$.

\emph{Contractions.}
The tuple of triples has ambient dimension at most $D^3$. By \cref{lem:degree} with $Q=3$ we need only contractions of degree at most $2D^3\,9^{D^2}$. Apply \cref{prop:handlegraph}.
\end{proof}

\subsection{Reconstruction in the unitary case}

\begin{theorem}\label{thm:unitrec}
Let $V,W$ be simple unitary VOAs. If $Z_{V,g}=Z_{W,g}$ for every genus $g$, then $V$ and $W$ are unitarily isomorphic. No finite generation or rationality is required.

If both are strongly generated through weight $n\ge2$ and $\max\{\dim V_{\le n},\dim W_{\le n}\}\le D$, equality of the single rational function \eqref{eq:diagonalhandle} suffices for any integers
\[
                        m\ge n,\qquad g\ge 3b_n(m)D^3\,9^{D^2}.
\]
\end{theorem}

\begin{proof}
By \cite[Section 12.1]{CC}, simplicity gives CFT type, and the PCT involution $\theta$ has fixed real form on which the normalized invariant bilinear form is real positive definite. Indeed this form is $(\theta\cdot\mid\cdot)$ for the invariant scalar product $(\cdot\mid\cdot)$. Use real orthonormal bases. The triples are real since $\theta$ is an antilinear automorphism.

For any fixed $n$ the two tuples thus belong to the same real tensor space by \cref{lem:triplepartition}. Real orthogonal invariant polynomials separate the orbits of the product of the real orthogonal groups. Indeed on two disjoint compact orbits one can approximate a separating function by polynomials and average over the group. Every such invariant extends to a complex orthogonal invariant by Zariski density. Hence the tuples are in the same real orbit by \cref{lem:triplepartition}.

In the compact product of the real orthogonal groups in all weights, matching the triples through weight $n$ defines a nonempty closed set. These sets are nested, so compactness gives a single compatible family of isometries. It matches all modes by nondegeneracy, and the conformal vectors by \cref{lem:triplepartition}. Its complexification preserves the scalar products.

For the finite assertion apply \cref{thm:rootgenus} and the same separation of compact orbits to obtain a real isometry matching the triples through weight $n$. It also matches the conformal vectors by \cref{lem:triplepartition}.

The real isometry through $n$ extends uniquely by \cref{prop:generalrecon}. It intertwines the PCT involutions by generation, and hence is unitary.
\end{proof}

\subsection{Reconstruction with hypotheses on just one algebra}\label{sec:orbrec}

The comparison with the Heisenberg VOA in \cref{thm:counterpart} shows that unitarity of just one member does not suffice. We now assume that one member is strongly rational and give sufficient conditions on this member alone. The second member need only be self-contragredient and of CFT type.

\begin{theorem}\label{thm:wgtrec}
Let $V$ be strongly rational and let $W$ be any self-contragredient VOA of CFT type. Suppose at least one of the following holds.
\begin{enumerate}
\item $V$ is unitary.
\item $V$ has at most three inequivalent simple modules.
\item $\operatorname{Rep}(V)$ satisfies \eqref{eq:listproduct} with the hypotheses of \cref{thm:fiblist}.
\item $V$ admits a graded vertex algebra embedding in a strongly rational holomorphic VOA and satisfies the finite test \eqref{eq:filterall} below. This includes every positive $V$ admitting such an embedding.
\item $V$ satisfies \eqref{eq:filterall} and \eqref{eq:momentrule} and embeds as a graded vertex subalgebra of a strongly rational $H$ satisfying \textup{(1)}, \textup{(2)} or \textup{(3)}.
\item $c_{\rm eff}(V)-c_{\rm Sug}(V)<1$, where $c_{\rm Sug}$ is the central charge of the currents in \cref{cor:closedcurrent}.
\item No weight $j\ge2$ with $(R_V)_j\ne0$ admits a nonzero $\Aut(V)$-invariant subspace of primary vectors orthogonal to $C_2(V)$ on which all pairwise products $x_m y$ with $m\ge-1$ vanish.
\end{enumerate}
If $Z_{V,g}=Z_{W,g}$ for every genus $g$, then $W\simeq V$. In fact there exist positive integers $m_0,a$ depending only on $V$ such that equality of \eqref{eq:diagonalhandle} at any $m\ge m_0$ and $g\ge a\sqrt m$ suffices.

In \textup{(1)}--\textup{(3)}, \textup{(6)} and \textup{(7)} we can compute uniform $m_0,a$ from an upper bound on $\dim R_V$. In \textup{(4)} we can compute the same constants if we are also given an upper bound on the ambient central charge. In \textup{(5)} it suffices to bound both $\dim R_V$ and $\dim R_H$. In \textup{(3)} one can instead use the numerical bounds of \cref{thm:fiblist}, in particular upper bounds on $c(V)$ and the rank. In \textup{(2)} a rational upper bound on $c(V)$ alone suffices.
\end{theorem}

Equal invariants give intersecting orbit closures. We need two more steps. First we project the intersection into the orbit of $V$, using \eqref{eq:truncclosed} below. Then we exclude the possibility that this orbit lies on the boundary of the orbit of $W$, by comparing the dimensions of their stabilizers (\cref{prop:oneclosed}). No closedness assumption on $W$ is needed.

The rest of the proof concerns $V$ alone. For \textup{(1)} the first paragraph of the proof of \cref{lem:closedstart} gives the required closedness. One can go directly from there to \cref{prop:oneclosed}. For the other cases we show that a failure of closedness gives a filtration with an extra derivation on the associated graded (\cref{prop:realfilter}). We rule it out inside $V$ for \textup{(6)} and \textup{(7)}, and by extending it to the ambient algebra for \textup{(4)} and \textup{(5)}. The two finite tests control actions on simple modules and separation of the vacuum, respectively. Cases \textup{(2)} and \textup{(3)} use both arguments. We collect the uniform bounds at the end.

\subsubsection{Orbit closures and traces}

By \cref{lem:triplepartition}, the issue over $\C$ is to distinguish an orbit from its boundary. We use the following condition on a self-contragredient VOA $V$ of CFT type, writing $\pi_n$ for restriction to weights through $n$ and using Zariski closure.
\begin{equation}\label{eq:truncclosed}
 \text{For every } n\ge2\text{ there is } l\ge n\text{ such that }
          \pi_n\big(\overline{G_l y_l(V)}\big)=G_n y_n(V).
\end{equation}
One can equally use limits of sequences since complex algebraic group orbits are locally closed and dense for the classical topology in their Zariski closures. The condition at $n$ implies it at every smaller cutoff. Allowing $l$ to exceed $n$ lets us recover the conformal vector from traces in higher weights.

\begin{lemma}\label[lemma]{lem:closedstart}
Simple unitary VOAs and strongly rational holomorphic VOAs satisfy \eqref{eq:truncclosed}. For a strongly rational VOA $V$ we can equivalently test \eqref{eq:truncclosed} using $x_n(V)=(y_n(V),\omega)$ in place of $y_n(V)$. For either tuple it suffices to require the equality for one pair $l\ge n\ge2$ such that $V_{\le n}$ strongly generates $V$.
\end{lemma}

\begin{proof}
For a simple unitary VOA use the real bases in \cref{thm:unitrec}. The real tuple minimizes the Hermitian norm on its complex orthogonal orbit. Indeed its squared norm is its bilinear square, whose absolute value is a lower bound on the squared norm everywhere on the orbit. The orbit is closed by the Kempf--Ness theorem \cite[Theorem 1.1(i)]{BLGIT}. Here the complex orthogonal groups have their usual polar decompositions, which act by unitary and positive Hermitian operators on the tensor spaces. One can include a copy of each defining representation with vector zero to make the action faithful.

\emph{Adjoining the conformal vector.}
For strongly rational $V$ we recover $\omega$ linearly from the triples. Use \eqref{eq:weightsplit} for $u\in V_2$. The trace of $(L(1)u)_0$ on $V$ vanishes by skew adjunction. The two terms on the right satisfy the two transformations in \cref{lem:separateE} with weights two and zero respectively, by the trace argument following that lemma. Applying that lemma with the $E_2$ terms set to zero shows that the spans of the weight-two and weight-zero terms intersect trivially.

Here and in the vacuum test below we use the following consequence of \cref{lem:orders}. Given systems on $\SL$ of integral weights $j\ge k$ with $k\le0$, multiply each by $1,\tau,\ldots,\tau^{j-k}$. The resulting span is stable under the weight-$k$ slash action by the binomial formula. If its dimension is at most $m$ and all orders are at least $-c_{\rm eff}/24$, any nonzero member has order at most
\begin{equation}\label{eq:mixedweightcut}
                  m(m-1)/12+(m-1)c_{\rm eff}/24 .
\end{equation}
Indeed complete it to a basis of size $p$ and use \eqref{eq:cusporders} with $p(k+p-1)\le m(m-1)$.

For each fixed $u$ take the $r=r(V)$ characters and the $r$ traces of $u'$, with $k=0$ and $m=4r$. Since $c\le c_{\rm eff}$, the coefficients of $Z_V(u,\tau)$ through $q^{l-c/24}$ determine the series if
\begin{equation}\label{eq:filterlev}
              l\ge\left\lfloor
                \frac{4r(4r-1)}{12}+\frac{4r c_{\rm eff}}{24}
                     \right\rfloor .
\end{equation}
This works on the entire image of $V_2$, since the trace is linear in $u$. Projecting onto the character as in \cref{lem:omega} expresses $(u,\omega)$ as a fixed linear combination of $\tr_{V_j}u_1$, $j\le l$. These are contractions of triples. Thus for $l\ge2$ satisfying \eqref{eq:filterlev} the $x_l$-orbit is the graph of an equivariant linear map over the $y_l$-orbit. The same holds for their closures.

\emph{Convergence on the generators suffices.}
Write $z$ for either tuple $x$ or $y$. Suppose the equality in \eqref{eq:truncclosed} holds for $z$ at one pair $l\ge n$ as in the statement. For $t\ge l$ take a convergent sequence $g_j z_t(V)$ with $g_j\in G_t$. Through weight $n$ the limit is in $G_n z_n(V)$, so by a fixed change of basis we may take it to be $z_n(V)$.

We may arrange that the restrictions $g_{j,\le n}$ tend to the identity. Indeed the orbit map $G_n\to G_n z_n(V)$ has a local analytic section at $z_n(V)$ taking this point to the identity, by the constant rank theorem on the locally closed orbit. Thus for large $j$ there are $h_j\to1$ with
\[
             h_j z_n(V)=g_{j,\le n}z_n(V).
\]
The stabilizer element $h_j^{-1}g_{j,\le n}$ extends to an automorphism of $V$ by \cref{lem:triplepartition,prop:generalrecon}. Multiply $g_j$ on the right by its inverse through weight $t$. This leaves the given sequence of tuples unchanged and makes $g_{j,\le n}=h_j$.

For $v=a^1_{-p_1}\cdots a^d_{-p_d}\vac$ of weight at most $t$, with $a^i\in V_{\le n}$ homogeneous and $p_i>0$, we have
\begin{equation}\label{eq:wordlimit}
 g_j v=(g_j a^1)^{(j)}_{-p_1}\cdots(g_j a^d)^{(j)}_{-p_d}\vac ,
\end{equation}
where the superscript denotes the transported products. Every intermediate weight is at most $t$. The triples give the products by raising the last index, so the entire right side converges. These words span by strong generation. Hence $g_j$ converges on $V_{\le t}$ and the limit is still orthogonal.

Thus $G_t z_t(V)$ is closed for every $t\ge l$. For $t$ also satisfying \eqref{eq:filterlev} the graph description gives closedness for the other tuple. Projecting from arbitrarily high weights proves \eqref{eq:truncclosed} at every cutoff.

For a strongly rational holomorphic VOA, the orbit of $x_N$ is closed for the strong generating cutoff $N$ of \cref{sec:moduli} by the proof of \cref{thm:finite}. This gives the required pair. The trivial VOA is immediate.
\end{proof}

\subsubsection{Excluding a boundary orbit}

\begin{proposition}\label[proposition]{prop:oneclosed}
Let $V$ be strongly rational and satisfy \eqref{eq:truncclosed}. Choose $D\ge\dim R_V$, $B\ge2$ bounding the weights of $R_V$ and integers $l\ge n\ge\max(2B,H_D)$ as in \eqref{eq:truncclosed}. Put $d=\dim V_{\le l}$. If $W$ is any self-contragredient VOA of CFT type, equality of the single function \eqref{eq:diagonalhandle} for $V,W$ at any
\[
                        m\ge l,\qquad g\ge 3b_l(m)d^3\,9^{d^2}
\]
implies $W\simeq V$.
\end{proposition}

\begin{proof}
By \cref{thm:rootgenus} the dimensions through $l$ agree and so do all invariant values on $y_l$.

Thus the two orbit closures meet \cite[Chapter 1]{GIT}. Projecting a common point and using \eqref{eq:truncclosed} just for $V$ gives
\[
                        y_n(V)\in\overline{G_n y_n(W)} .
\]

We show that the point cannot be on the boundary. In a tuple through weight $n$ consider the linear map
\[
       V_1\longrightarrow\bigoplus_{j=1}^n\End(V_j),\qquad
       u\longmapsto (u_0|_{V_j})_{j=1}^n .
\]
Its entries are among the triples. Its rank at $V$ is $\dim V_1$ by \cref{lem:injectzero}, since a derivation vanishing through a generating weight is zero. If the rank at $W$ were smaller, every minor of size $\dim V_1$ would vanish on its orbit and hence at $y_n(V)$, a contradiction. Thus the ranks agree. All these zero modes at $W$ are infinitesimal stabilizers of $y_n(W)$, since they are graded skew-adjoint derivations. On the other hand the stabilizer of $y_n(V)$ is precisely $\Aut(V)$ by \cref{lem:triplepartition,prop:generalrecon}. Its dimension is $\dim V_1$ by \cite[Theorem 1.1]{Han}. Consequently
\[
              \dim G_n y_n(W)\le\dim G_n y_n(V).
\]
Every boundary orbit has strictly smaller dimension, so the two orbits coincide.

By \cref{lem:triplepartition}, the matching triples identify the forms, conformal vectors and products through $n$. Since $n\ge\max(2B,H_D)$, \cref{cor:fulltrunc} gives the isomorphism.
\end{proof}

\emph{The unitary case.} In case \textup{(1)} of \cref{thm:wgtrec} we can take $l=n$ in \cref{prop:oneclosed}. Thus $m_0=n$ and $a=3(n+1)d^3\,9^{d^2}$ suffice since $b_n(m)\le(n+1)\sqrt m$. Among the two algebras only $V$ is assumed unitary.

\subsubsection{A filtration commuting with the automorphisms}

We now turn to the other cases. A nonclosed orbit in a fixed truncation gives an operator whose eigenvalues filter the products. The difficulty is to obtain a nonzero operator in the limit over all truncations. We normalize by the largest ratio of an eigenvalue to its conformal weight. The extreme negative eigenspace at a weight attaining this ratio is contained in $C_2(V)^\perp\simeq R_V^*$, so a single finite set of weights detects every normalized operator. The same observation gives the test in \cref{prop:extreme}.

\begin{proposition}\label[proposition]{prop:realfilter}
Let $V$ be strongly rational. If \eqref{eq:truncclosed} fails, there is a nonzero endomorphism $D$ preserving weights, semisimple with real eigenvalues in each weight, skew for the invariant bilinear form and commuting with $\Aut(V)$. It vanishes on $V_0\oplus V_1$. With $F_b$ the sum of the eigenspaces of eigenvalue at most $b$ one has
\begin{equation}\label{eq:realfilter}
         \omega\in F_0,\qquad (F_b)_m F_{b'}\subseteq F_{b+b'}
                        \quad(m\in\Z).
\end{equation}
The associated graded VOA $V^\circ$ is simple of CFT type, has the same nondegenerate form, graded dimensions and partition functions as $V$, and has at least $\dim V_1+1$ independent derivations annihilating its conformal vector. In particular it is not regular.
\end{proposition}

\begin{proof}
\emph{One finite cutoff.}
Choose $B\ge2$ bounding the weights of $R_V$. Then $V_{\le B}$ strongly generates $V$, so $H=\Aut(V)$ acts faithfully there. It is reductive by \cref{cor:autreg}. Take a Zariski dense maximal compact subgroup $K$ of $H$. In each weight choose orthonormal bases for the symmetric form in which $K$ acts by real orthogonal matrices. Indeed relative to a $K$-invariant Hermitian metric the symmetric form is represented by an invertible antilinear map. Its square is positive definite, and dividing by the positive square root of this square gives a commuting conjugation. In an orthonormal eigenbasis of the square on the real form, a positive rescaling gives the required bases.

Fix $l\ge B$ for which the $G_l$-orbit of $x_l(V)$ is not closed. Under the hypothesis of the proposition this holds for every $l\ge B$ by \cref{lem:closedstart}. The same holds for the orbit under the centralizer of $K$ in $G_l$. To see this, if that orbit were closed take a point of least Hermitian norm on it, using the tensor norms of the chosen bases. It is fixed by $K$. The derivative of the squared norm along any Hermitian element of $\operatorname{Lie}G_l$ there equals its derivative along the average under $K$, hence vanishes. Convexity along these exponentials and polar decomposition give a minimum on the full orbit, contrary to \cite[Theorem 1.1(i)]{BLGIT}.

By \cite[Theorem 1.1(ii)]{BLGIT} there is a Hermitian $D_l$ in the Lie algebra of this centralizer for which $\exp(tD_l)x_l(V)$ tends to a point outside the orbit as $t\to+\infty$. The centralizer is closed under Hermitian adjoint, has the restricted polar decomposition and finitely many components. As in \cref{lem:closedstart} one may include the defining spaces with zero coordinates. The existence of the limit means exactly \eqref{eq:realfilter} through $l$, by taking input and output eigenvectors.

Subtract a Hermitian element of the Lie algebra of the center of $H$, making $D_l$ perpendicular to all such elements in the trace inner product through $B$. This is possible by faithfulness there. The subtracted element commutes with $D_l$ and its exponential stabilizes $x_l(V)$, so this change leaves the curve unchanged. In particular $D_l$ is still nonzero.

The spectrum is symmetric in each weight by skew adjunction for the bilinear form. It is zero on $V_1$. Indeed if $v\in V_1$ has negative eigenvalue then $v_0$ strictly lowers the filtration and commutes with $D_l$ since $v_0\in\operatorname{Lie}H$. Thus $v_0$ vanishes through $l$, hence everywhere by generation, so $v=0$ by \cref{lem:injectzero}.

\emph{A normalization visible through $B$.}
Rescale $D_l$ by a positive scalar so that
\begin{equation}\label{eq:slopenorm}
 \max_{1\le j\le l}\frac{\|D_l|_{V_j}\|}{j}=1,\qquad
                 X_j=\ker\big((D_l+j\,\id)|_{V_j}\big) .
\end{equation}
Here the norm is the Hermitian operator norm. By symmetry some $X_j$ with $j\ge2$ is nonzero. We claim
\begin{equation}\label{eq:slopeextreme}
                  X_j\subseteq P_j\cap C_2(V)^\perp ,
\end{equation}
where $P_j$ is the Virasoro primary space. Indeed $a_{-2}b$ of weight $j$ has input weights summing to $j-1$, so it lies in $F_{j-1}$, orthogonal to $X_j$. Also $L(p)X_j\subseteq F_{-j}\cap V_{j-p}=0$ for $p>0$, since $\omega\in F_0$. Thus $X_j=0$ for $j>B$ and the maximum in \eqref{eq:slopenorm} is attained through $B$.

\emph{Passing to all weights.}
The bound $\|D_l|_{V_j}\|\le j$ gives a subsequence converging in each weight to a Hermitian $D$ by a diagonal argument. The maximum through $B$ remains one. The inequalities \eqref{eq:realfilter} persist. Indeed spectral projections onto small intervals about distinct limiting eigenvalues converge, and blocks with strictly positive output eigenvalue minus input sum vanish for all sufficiently large indices.

In the same graded spaces take the limits of the products and conformal vector under $\exp(tD)$. This keeps precisely the blocks with equality of eigenvalues in \eqref{eq:realfilter}. All VOA and form identities pass to the limit, being finite in each coefficient by the common grading. This gives $V^\circ$ with the stated form and hence simplicity. The partition functions agree coefficientwise by contraction. The Lie algebra of $H$ acts by derivations annihilating the conformal vector of $V^\circ$ since the changes commute with $H$. The filtration degree gives the additional derivation $D$ on $V^\circ$ because only the blocks with additive degree survive, and the limiting conformal vector has degree zero. It is independent since a Hermitian element of $\operatorname{Lie}H$ commuting with $H$ belongs to the central space removed above. Finally $\dim\operatorname{Lie}H=\dim V_1$ by \cite[Theorem 1.1]{Han}. The same theorem precludes regularity of $V^\circ$.
\end{proof}

\subsubsection{A finite test using products of primary vectors}

The following test uses quadratic equations on the original VOA. It can be applied even if its category is unknown.

\begin{proposition}\label[proposition]{prop:extreme}
Let $V$ be strongly rational and let $B\ge2$ bound the weights of $R_V$. If \eqref{eq:truncclosed} fails there is some $2\le j\le B$ with a nonzero $\Aut(V)$-invariant subspace
\begin{equation}\label{eq:zerosquare}
      X\subseteq P_j\cap C_2(V)^\perp,\qquad
      x_m y=0\quad (x,y\in X,\ m\ge-1).
\end{equation}
In particular it suffices for \eqref{eq:truncclosed} to have no nonzero solution of
\begin{equation}\label{eq:singularsquare}
       x\in P_j\cap C_2(V)^\perp,\qquad
                     x_{2i-1}x=0\quad(0\le i\le j)
\end{equation}
at any such weight. If there is no such nonzero invariant subspace $X$ at any $2\le j\le B$, then $G_l x_l(V)$ is closed for every $l\ge2B$. The same holds for $G_l y_l(V)$ if also \eqref{eq:filterlev} holds.

\end{proposition}

\begin{proof}
Suppose $G_l x_l(V)$ is not closed for some $l\ge2B$. Use the finite construction \eqref{eq:slopenorm}--\eqref{eq:slopeextreme} for this $l$. Take the largest $j$ with $X_j\ne0$. Then $2\le j\le B$ and $X_j$ is $\Aut(V)$-invariant. For $x,y\in X_j$ and $m\ge-1$,
\[
                  x_m y\in F_{-2j}\cap V_{2j-m-1}=0.
\]
Indeed the output weight is at most $2j\le l$. Below $2j$ the degree $-2j$ lies strictly below the spectrum, and at $2j$ the intersection is $X_{2j}=0$ by maximality.

This proves the closedness assertion for $x_l(V)$ by contraposition. If \eqref{eq:truncclosed} fails, \cref{lem:closedstart} allows any such $l$, giving \eqref{eq:zerosquare}. Taking $x=y$ gives the test \eqref{eq:singularsquare}. For a single $x$ the omitted even modes also vanish by skew symmetry, starting with the highest possible mode and descending.

The assertion for $y_l$ follows from the graph description in \cref{lem:closedstart}.
\end{proof}

Both tests are finite over a number field as in \cref{thm:arithmetic}. The equations of \eqref{eq:singularsquare} are homogeneous of degrees one and two and require products only through weight $2B$. For \eqref{eq:zerosquare} use independent lists of vectors of all possible lengths and require that their span be invariant under the algebraic group computed in \cref{thm:barerecover}. Quantifier elimination tests these conditions. It suffices in either test to consider $j$ with $(R_V)_j\ne0$.

There is a second restriction on a filtration existing in all weights. For the $D$ of \cref{prop:realfilter} let $b>0$ bound its absolute eigenvalues through $B$. Then every eigenvalue $\lambda$ in $V_k$ satisfies
\begin{equation}\label{eq:realgrowth}
                     |\lambda|\le b(\sqrt{8k+1}-1)/2 .
\end{equation}
Indeed \cref{lem:gaps} spans $V$ by words on the vacuum with distinct negative modes of representatives of weights at most $B$. A word of length $p$ has weight at least $p(p+1)/2$ and belongs to $F_{pb}$. Apply symmetry of the spectrum. In particular for $x$ in a negative eigenspace of $D$ each mode $x_m$ acts locally nilpotently on $V$. Each iteration lowers the filtration degree by a fixed positive number and increases the weight at most linearly. This holds for the original products before taking the associated graded.

In $V^\circ$ let $h(a)$ be the least weight at eigenvalue $a$. For two eigenvalues $a,b'$ both $a+b'$ and $a-b'$ occur and
\[
          h(a+b')+h(a-b')\le2h(a)+2h(b').
\]
Indeed, choose vectors of the two least weights and dual vectors of opposite eigenvalues. These vectors are quasi-primary since $L(1)$ preserves degree on $V^\circ$ and lowers weight. The sphere four-point function pairing each vector with its dual through the vacuum at one is therefore nonzero by \eqref{eq:Kcollision} for positive weights and by creation at weight zero. More explicitly, place the vectors of degrees $b',-b',a,-a$ at $1,z,0,\infty$, respectively. At zero the intermediate degree is $a-b'$, and at infinity it is $a+b'$ by \eqref{eq:modulefour}. Apply the scalar order estimate \eqref{eq:riemann}, valid here by rationality of vacuum matrix coefficients of vertex operators. As $h(0)=0$, consecutive differences now give
\[
                \frac{m^2a^2}{2b^2}\le h(ma)\le m^2 h(a)
                        \qquad(m\in\Z).
\]
The lower bound is \eqref{eq:realgrowth}.

\subsubsection{Fixed points, products and currents}

\emph{Keeping track of a subalgebra.}
We give a common argument for tensor factors and for \cref{prop:recdescent}. Suppose $H$ is strongly rational and satisfies \eqref{eq:truncclosed}, and $A\subseteq H$ is a strongly rational graded vertex subalgebra. Take $n$ large enough for both strong generating bounds and the closedness in the proof of \cref{lem:closedstart} for $H$. Let $P$ be orthogonal projection onto $A_{\le n}$. Keep the pair
\[
                            (y_n(H),P).
\]
Its orbit under $G_n$ for $H$ is closed. Indeed the first coordinate has closed orbit by the choice of $n$. Its stabilizer is $\Aut(H)$ by \cref{lem:triplepartition,prop:generalrecon}, and the orbit of $P$ under this stabilizer is closed by \cref{prop:projorbit}. To see why this suffices, in a convergent sequence of translates move the first coordinate of the limit back to $y_n(H)$. Using the local section in \cref{lem:closedstart}, further changes tending to the identity make the first coordinates constant. The second coordinates now belong to the stabilizer orbit.

Thus if isometries preserving $A_{\le n}$ give convergent triples on $H_{\le n}$, the limiting triples on $A_{\le n}$ are isometric to the original ones. Indeed the second coordinate stays equal to $P$, so an isometry realizing the limit of the pair must preserve its image.

\begin{theorem}\label{thm:closedup}
For strongly rational VOAs the following assertions hold.
\begin{enumerate}
\item If $V^G$ satisfies \eqref{eq:truncclosed} for a finite group of automorphisms $G$ of $V$, so does $V$. This includes extensions graded by a finite abelian group with the given fixed-point algebra as neutral component.
\item A tensor product satisfies \eqref{eq:truncclosed} if and only if both factors do.
\item Suppose a strongly rational conformal subalgebra of $V$ is generated as a vertex algebra by $V_1$ and $\omega$. Then $V$ satisfies \eqref{eq:truncclosed}.
\end{enumerate}
\end{theorem}

\begin{proof}
Suppose first the condition fails for $V$ and use \cref{prop:realfilter}. It suffices to find a strongly rational conformal subalgebra in $V^\circ$, since then \cref{prop:interregular} would give regularity of $V^\circ$.

In \textup{(1)} the isometries $\exp(tD)$ preserve $V^G$. Its restriction of the form is nondegenerate by averaging. This algebra is strongly rational by \cite[Theorem 1.1]{SY}. Its limit is isomorphic to itself. Indeed \eqref{eq:truncclosed} gives an isometry matching the triples through a strong generating bound, and \cref{lem:triplepartition,prop:generalrecon} give the isomorphism by equality of graded dimensions. The limit is conformal in $V^\circ$. In \textup{(3)} the indicated subalgebra lies in $F_0$, so projection to the zero eigenspace gives a conformal homomorphism into $V^\circ$, injective by simplicity.

For \textup{(2)} suppose $V=A\otimes B$ and both factors satisfy the condition. Put $e=\omega_A\otimes\vac$. To prove $e\in F_0$ it suffices to pair it with any negative eigenvector $x$ of $D$ in $V_2$. In the orthogonal decomposition
\[
           V_2=A_2\oplus B_2\oplus(A_1\otimes B_1)
\]
the last summand lies in $F_0$, being spanned by products of currents. Thus $x=a+b$ in the first two summands. Now $x_1$ strictly lowers the filtration and is nilpotent in each weight. On the invariant subspace $A_j\otimes\vac$ it acts as $a_1$. Hence $\tr_{A_j}a_1=0$ for every $j$, giving $(x,e)=(a,\omega_A)=0$ by the trace formula in \cref{lem:closedstart}.

Thus $e$ and $\omega-e$ lie in $F_0$. Their grading operators preserve the filtration. The joint eigenspaces give an orthogonal decomposition with nondegenerate summands, and their orthogonal projections preserve the filtration by polynomial interpolation in each weight. The corresponding subspaces in the associated graded therefore have the same dimensions and nondegenerate forms. In particular each tensor factor has an associated graded subalgebra, obtained by intersecting with the filtration. Its triples through any weight are in the orbit closure of the original ones. Indeed on each factor the induced filtration is self-dual, since the projections preserve it and are self-adjoint. Choose a splitting pairing only opposite degrees by taking dual bases on the successive isotropic spaces and their duals and an orthogonal basis in the middle. Scaling the splitting by the exponentials of its degrees realizes the associated graded by isometries.

By \eqref{eq:truncclosed} each resulting factor is therefore isomorphic to the original one, as in \textup{(1)}. They commute in $V^\circ$ and their conformal vectors add to its conformal vector. Thus their tensor product embeds by simplicity. This gives the contradiction.

Conversely let $H=A\otimes B$ satisfy \eqref{eq:truncclosed}. At a sufficiently large cutoff $n$ take any sequence of isometries $g_j$ with $g_j y_n(A)$ convergent. Then $g_j\otimes1$ gives convergent triples through $n$ on $H$, since on homogeneous simple tensors the triples are products of triples of the two factors. These isometries preserve $A_{\le n}\otimes\vac$. By the argument preceding the theorem the limit on $A$ is in the original orbit. Hence $A$ satisfies \eqref{eq:truncclosed} by \cref{lem:closedstart}, and likewise for $B$.
\end{proof}

\begin{corollary}\label[corollary]{cor:closedcurrent}
For strongly rational $V$ write $V_1=\mathfrak z\oplus\bigoplus_i\mathfrak g_i$ with center $\mathfrak z$ and simple ideals $\mathfrak g_i$ at levels $k_i$. Write $h_i^\vee$ for their dual Coxeter numbers. Put
\[
       c_{\rm Sug}(V)=\dim\mathfrak z+
                  \sum_i\frac{k_i\dim\mathfrak g_i}{k_i+h_i^\vee} .
\]
Then \eqref{eq:truncclosed} holds if $c_{\rm eff}(V)-c_{\rm Sug}(V)<1$.

More generally, it holds if it holds for the commutant of a Cartan Heisenberg algebra in $V$. In particular the problem of proving \eqref{eq:truncclosed} for all strongly rational VOAs reduces to those with zero weight-one space.
\end{corollary}

\begin{proof}
For a Cartan subalgebra $\mathfrak h$ of $V_1$ take the associated positive definite even lattice $L$ of \cite[Propositions 2.14 and 2.16]{MR}. Its lattice VOA and the strongly rational Heisenberg commutant form a mutual commutant pair. The commutant has zero weight-one space. Indeed a current in it centralizes $\mathfrak h$ and is perpendicular to it, hence zero. The extension is graded by a subgroup of $L^*/L$ with this tensor product as neutral component. The lattice VOA is unitary, so \cref{lem:closedstart,thm:closedup} give the reduction.

For the numerical assertion use just the central part of the lattice. The roots of $V_1$ are charges in $L^*$ by the same decomposition, and their common kernel in $\mathfrak h$ is $\mathfrak z$. Thus $L_0=L\cap\mathfrak z$ has rank $\dim\mathfrak z$. Write $C=\operatorname{Com}_V(V_{L_0})$, taking the vacuum algebra for a lattice of rank zero. This coset is strongly rational by \cref{thm:solvcoset} since the lattice category is pointed. Its weight-one space is $\bigoplus_i\mathfrak g_i$. Indeed the Heisenberg energy of the central directions is nonnegative, and its kernel is exactly the vacuum multiplicity space for $V_{L_0}$. The zero modes of the central currents vanish on $V_1$, and precisely those perpendicular to $\mathfrak z$ are killed by the positive central modes. The $V_{L_0}$-labels give a grading by $L_0^*/L_0$ with neutral component $V_{L_0}\otimes C$. Consequently
\[
                     c_{\rm eff}(C)=c_{\rm eff}(V)-\dim\mathfrak z
\]
by \cref{prop:interregular}.

The currents of $C$ generate $U=\bigotimes_i L_{k_i}(\mathfrak g_i)$ by \cite[Theorem 3.1]{DMInt}, taking the vacuum algebra for the empty product. Since $c_{\rm eff}(C)-c(U)<1$, the Virasoro vector $\omega_C-\omega_U$ generates a simple Virasoro minimal model by \cref{thm:smallcoset}, possibly trivial. Hence the subalgebra generated by $C_1$ and $\omega_C$ is the tensor product of $U$ and this minimal model. Apply \cref{thm:closedup}\textup{(3)} and then \textup{(2)} and \textup{(1)} to the lattice grading.
\end{proof}

\begin{corollary}\label[corollary]{cor:fewgenerators}
Let $V$ be strongly rational and generated as a vertex algebra through weight $N\ge2$. For $1\le j\le N$ let $U_j$ be the weight-$j$ space of the subalgebra generated by $V_{\le j-1}$. Assume $U_j$ is nondegenerate and $U_j^\perp\subseteq V_j$ is multiplicity free under $\Aut(V)$, with each irreducible summand admitting a nondegenerate invariant symmetric form. Then \eqref{eq:truncclosed} holds. In particular it suffices to have $\operatorname{codim}_{V_j}U_j\le1$ with $U_j$ nondegenerate for each $j$. This includes the strongly rational Virasoro vacuum VOAs and strongly rational VOAs generated through weight three with
\[
                         V_1=0,\qquad \dim V_2=1,\qquad \dim V_3\le2 .
\]
\end{corollary}

\begin{proof}
Suppose $D$ is as in \cref{prop:realfilter} and vanishes in weights below $j$. Then $U_j\subseteq F_0$ and projection to the zero eigenspace embeds $U_j$ isometrically by nondegeneracy. This is an $\Aut(V)$-map. Thus the sum of all nonzero eigenspaces in $V_j$ embeds as a representation into $U_j^\perp$, by complete reducibility. But a nonzero pair of opposite eigenvalues would give two mutually dual summands there, impossible under the hypotheses. This proves the induction. Now $V=F_0$ by generation, contradicting skew symmetry and $D\ne0$. In the last example $T\omega$ spans a nondegenerate line since its square is $4(\omega,\omega)$.
\end{proof}

It suffices to verify the representation condition for any reductive subgroup of $\Aut(V)$. The same proof applies because $D$ commutes with this subgroup and all the spaces used in the proof are stable under it. For a specified VOA over a number field as in \cref{thm:arithmetic}, one can search for a cutoff as in \eqref{eq:truncclosed} directly, as below.

\subsubsection{The two tests for descent}\label{sec:zerofilter}

Let $A\subseteq H$ be a graded inclusion of strongly rational VOAs. Our aim in \cref{prop:recdescent} is to extend a filtration as in \cref{prop:realfilter} from $A$ to $H$. For positive $A$ the two tests below are automatic. In particular case \textup{(4)} of \cref{thm:wgtrec} then applies whenever the reverse ribbon category has a strongly rational realization, or the inverse Witt class has a positive strongly rational realization (\cref{cor:recwitt}).

\emph{Traces on simple modules.}
Put $r=r(A)$ and let $\rho$ be the modular representation on the complete one-point functions of $A$. Require
\begin{equation}\label{eq:momentrule}
 \begin{gathered}
     \text{for each }0\ne b\in\Z_{\ge0}^{\,r}
          \text{ supported on labels of one twist,}\\
     (\rho(\gamma)b)_0\ne0\quad\text{for some }\gamma\in\SL .
 \end{gathered}
\end{equation}
This is automatic if the vacuum row of $S$ or a Galois conjugate of it has all entries of one strict sign. In particular it holds for a strongly rational graded subalgebra of a strongly rational holomorphic VOA by \cref{cor:unitarycoset}. It is decidable from $S,T$. Take a basis of the span of the vacuum rows under $\rho$ by closing under the two generators. Expand the resulting homogeneous equations over $\Q$ in a number field basis and test each twist class separately for a nonnegative rational solution supported there with entries summing to one. Such a solution exists precisely when \eqref{eq:momentrule} fails, by clearing denominators in one direction and normalizing in the other.

\emph{Separating the vacuum.}
We must also be able to select the vacuum in a collision. Even for $H$ holomorphic, \eqref{eq:cosmin} with $U=A$ gives $h_{\min}(A)=0$. This bound alone does not exclude weight-zero states in nonvacuum $A$-modules. We give a test that allows for such states.

Write $i$ for a simple label, $M^i$ for its module, $\theta_i=e^{2\pi i h_i}$ and $\sigma_{kp}=S_{kp}S_{00}/(S_{k0}S_{0p})$. Put
\[
       Z=\{p\ne0:h_p\le0\},\qquad
       Z_k=\{p\in Z:h_p\in\Z,\ N_{k^\vee k}^p>0\}.
\]
Start with the set $E$ of labels $p\in Z$ for which some $d$ satisfies
\begin{equation}\label{eq:twistdetect}
             \theta_i\ne\theta_d\theta_p\quad
                        \text{whenever }N_{dp}^i>0 .
\end{equation}
At each stage call $k$ available if $Z_k\subseteq E$ or if its character satisfies
\begin{equation}\label{eq:traceseparate}
 \chi_k\notin\operatorname{span}\Big\{
    \tr_{M^k} o_I(w)q^{L(0)-c/24}:
     p\in Z_k,\ w\in M^p_0,\ I\in\mathcal I_{pk}^k\Big\}.
\end{equation}
Here $o_I(w)$ preserves weight. For every available $k$, add to $E$ each $p\in Z$ with $\sigma_{kp}\ne1$. Recompute availability and repeat until $E$ stops changing. There are at most $|Z|$ strict enlargements. Our condition is
\begin{equation}\label{eq:filterall}
                           E=Z .
\end{equation}
Positive VOAs satisfy it with $Z$ empty. Even without the trace test, if each $Z_k$ is empty, invertibility of $S$ gives \eqref{eq:filterall}.

\begin{lemma}\label[lemma]{lem:traceseparate}
On the list of \cref{thm:arithmetic} the test \eqref{eq:traceseparate} is decidable. When it holds, the pairs giving \eqref{eq:unittensor} with label $k^\vee$ in place of $k$ can be chosen as finite sums of dual bases with fixed coefficients and coordinate changes involving only $L(0),L(1)$.
\end{lemma}

\begin{proof}
Choose an integer $b\ge-h_{\min}$. In the geometrically modified traces use the homogeneous components of $\mathcal U(1)^{-1}w$, of integral weights $-b\le j\le0$, for a basis of the indicated $w$. For a fixed component the traces on all labels form a system of weight $j$ of dimension at most $\sum_i N_{pi}^i$ by \cite[Theorem 7.3]{HTor}. Include the characters in weight zero. Use \eqref{eq:mixedweightcut} with $k=-b$, counting each system $j+b+1$ times in $m$. Apply this to the difference between $\chi_k$ and an arbitrary linear combination of the traces in \eqref{eq:traceseparate}. As these traces are sums of the indicated components, membership in the span is decided by finitely many coefficients, computable by \cref{thm:arithmetic}.

For the pairs take dual bases $u_\alpha\in M^k_t$, $\lambda_\alpha\in M^{k^\vee}_t$ for the pairing with the dual module in the first slot. Use
\[
         e^{\pi i t}\sum_\alpha
              e^{L(1)}u_\alpha\otimes e^{-L(1)}\lambda_\alpha .
\]
In fact for a weight-zero test vector $w\in M^p$ and $I\in\mathcal I_{pk}^k$, \eqref{eq:rotatetest} gives
\[
       \tr_{M^k_t}o_I(w)=
          e^{\pi i t}\sum_\alpha
          \big((\mathcal R I)(e^{L(1)}u_\alpha,1)e^{-L(1)}\lambda_\alpha,w\big)_{p^\vee}.
\]
As $I$ varies, $\mathcal RI$ runs over the product space for $k,k^\vee$ with output $p^\vee$. The vacuum test on the left gives $\dim M^k_t$. Thus \eqref{eq:traceseparate} lets us take a finite linear combination over $t$ annihilating every other weight-zero output and retaining a nonzero vacuum coefficient. Rescale it to one.
\end{proof}

\subsubsection{Extending the filtration to simple modules}

Suppose $A$ fails \eqref{eq:truncclosed} and satisfies the two tests \eqref{eq:momentrule} and \eqref{eq:filterall}. Fix the filtration $F$ of \cref{prop:realfilter} on $A$. Call the eigenvalue of $D$ the \emph{degree}, keeping \emph{weight} for the eigenvalue of $L(0)$. All filtrations below are increasing and split in each weight. Write $F_{<d}=\bigcup_{e<d} F_e$. We first arrange
\begin{equation}\label{eq:modfiltered}
             (F_d A)_m F_e M^i\subseteq F_{d+e} M^i ,
             \qquad (F_e M^i)^\perp=F_{<-e}M^{i^\vee}
\end{equation}
for all simple modules, using the pairings of \eqref{eq:pairingio} and taking $M^0=A$.

\begin{lemma}\label[lemma]{lem:tracebounded}
A word in modes of homogeneous eigenvectors in $A$ whose degrees sum to a negative number has trace zero on every simple module in each weight it preserves.
\end{lemma}

\begin{proof}
Fix the weight $s$ and denote the word on $M^j_s$ by $B_j$, using the zero space for a missing weight. We will show that every $B_j$ is nilpotent. For each $h\ge1$, \cref{lem:moderange} writes its $h$th power on all these spaces as the same sum of zero modes. The states obtained belong to $F_{<0}A$ by \eqref{eq:realfilter}. So do their bracket weight components, since $L[0]$ preserves the filtration and its spectral projections on any finite truncation are polynomials in it.

Each component has identically zero vacuum trace, since its zero mode strictly lowers the filtration on $A$. Modular transformation and extraction at $q^{s-c(A)/24}$ therefore give
\begin{equation}\label{eq:mixedmoments}
                   \sum_j\rho(\gamma)_{0j}\tr B_j^h=0
                 \qquad(\gamma\in\SL,\ h\ge1).
\end{equation}
Group the distinct nonzero eigenvalues across the $B_j$. The Vandermonde determinant gives \eqref{eq:mixedmoments} with $\tr B_j^h$ replaced by the multiplicity of each such eigenvalue. All contributing labels have twist $e^{2\pi i s}$. By \eqref{eq:momentrule} there are no such eigenvalues.
\end{proof}

\begin{lemma}\label[lemma]{lem:liftmodule}
There are filtrations satisfying \eqref{eq:modfiltered}. For any such filtrations the associated graded modules are simple and pairwise inequivalent over $A^\circ$. The map in \eqref{eq:uniformdensity} for them is surjective on each truncation for some finite input cutoff.
\end{lemma}

\begin{proof}
\emph{Construction.}
In each nonvacuum simple module choose a nonzero homogeneous $v$ of weight $h$. In weight $s$ let $E_d^i$ be spanned by $Wv$ for words of total degree at most $d$, including the empty word. This exhausts the module by simplicity. To see the lower bound choose finitely many reverse words spanning $\operatorname{Hom}(M^i_s,M^i_h)$ by \eqref{eq:uniformdensity} for the original modules. If $d$ is below the negative of the largest degree of these reverse words, each such word composed with $W$ has trace zero by \cref{lem:tracebounded}. Nondegeneracy of the matrix trace pairing gives $W=0$ on $M^i_h$. Replace $E_d^i$ by $\bigcap_{e>d}E_e^i$ so that all jumps are attained. The action still respects the filtration.

For the next step take these filtrations on all nonvacuum labels, without imposing any relation between dual labels. The dual filtration $\widehat E_d^i=(E_{<-d}^{i^\vee})^\perp$ also satisfies the mode inclusion in \eqref{eq:modfiltered}, by contragredience since $L(1)$ and $L(0)$ preserve $F$ on $A$. Average the two filtrations by putting
\[
              F_dM^i=\sum_{p+q\le2d} E_p^i\cap\widehat E_q^i .
\]
A mode of degree $b$ shifts both indices by at most $b$. In a basis adapted to both flags a vector of jumps $(p,q)$ now has degree $(p+q)/2$. Such a basis is obtained by splitting the intersections successively modulo the two smaller intersections. The dual basis has jumps $(-q,-p)$ for the two flags on the dual module, proving \eqref{eq:modfiltered}, including for self-dual labels. Choose splittings pairing only opposite degrees. In a self-dual space extend a basis adapted to the negative flag to hyperbolic pairs and take the orthogonal remainder in degree zero. This works for both symmetric and alternating pairings.

\emph{Selecting the vacuum without increasing degree.}
The module identities and the formulas for opposite and vacuum operators pass to the associated graded, since all Virasoro modes preserve the filtration. In particular the vacuum operators are filtered by contragredience. We will use continuation only in the original theory.

In a disk fusing through a label $p$, we can eliminate the labels of $E$ while acting identically on the unit channel. Every auxiliary pair can be expanded into homogeneous tensors of total degree at most zero. We insert each pair in the vacuum channel and at the end take its weight-zero coefficient, separately for each pair of input weights as in \cref{sec:loopdensity}. For \eqref{eq:twistdetect} insert a pair through the unit as in \eqref{eq:extraprobe} and average the motion of label $d$ around the disk over a full twist period. By balancing the eigenvalues are $\theta_i/(\theta_d\theta_p)$. Under \eqref{eq:twistdetect} each averages to zero. On the unit the motion is trivial. Collide the pair using dual lowest vectors of opposite degrees with vacuum coefficient one.

For $k$ passing \eqref{eq:traceseparate} use the pairs of \cref{lem:traceseparate}. Their degree bound follows from duality and the Virasoro actions. The motion and collision of \cref{sec:loopdensity} multiply the $p$-channel by $\sigma_{kp}$, choosing the direction for the given order of the pair. If $Z_k\subseteq E$, use dual lowest vectors and apply the eliminations already constructed to a smaller disk containing the pair alone after the motion. These leave just the unit at weight zero, giving the same multiplier. To eliminate $p$ with $\sigma_{kp}\ne1$, subtract $\sigma_{kp}$ times the original expression and divide by $1-\sigma_{kp}$. This kills the $p$-channel and acts as one on the unit since $\sigma_{k0}=1$.

Here is why successive eliminations work even if an earlier auxiliary collision has a nonvacuum output on a surviving channel. Keep the original disk fixed. In the basis fusing its contents first, every motion outside it acts on the label $p$ as a whole and leaves the inside channel unchanged. An unwanted auxiliary output stays outside the disk. Thus a later operation killing $p$ kills this term as well, and a channel once killed cannot reappear. On the unit channel all the motions about the disk are trivial, and every auxiliary pair returns to the vacuum with coefficient one. For the recursive test on a pair, use its own disk disjoint from the original one. Only labels in $Z_k$ besides the unit could contribute at weight zero in that disk, and the earlier operations kill each of them. The recursion terminates since it uses strictly earlier stages. This proves the selection by \eqref{eq:filterall}.

\emph{Density.}
Suppose a nonzero tensor in \eqref{eq:vacprod} for the associated graded has zero image at every output weight. Take it of one total degree $d$ and lift it using the splittings. The original sum in each output weight now lies in $F_{<d}A$. Thus the function \eqref{eq:singlevac} vanishes identically whenever the degrees of $a',v$ sum to at most $-d$. Indeed every coefficient at zero pairs vectors of strictly negative total degree. The same argument allows any finite number of extra pairs on the outside, initially contracted through the unit. Their vacuum products have filtration degree at most zero by duality, so their modes do not increase the total degree. Hence it holds after the motions and collisions just described.

Take the largest first weight $s_*$ in the tensor and a nonzero component there, with label $i$, second weight $t_*$ and degrees $b,d-b$. As in \cref{lem:densitytwo}\textup{(2)}, fuse the states at $1,z$. Retain the unit and eliminate all other labels with $h_p\le0$. In the coefficient of $(1-z)^{-\wt a'-s_*}$ a term of first weight $s$ needs intermediate weight $s-s_*-\ell$ for some Taylor order $\ell\ge0$. This is nonpositive since $s\le s_*$. Only the vacuum contributes, with first weight $s_*$. Choose $a'=L(1)^j a_0$ with $a_0$ of weight $s_*$ and degree $-b$, and $v$ of weight $t_*$ and degree $b-d$. This is allowed since $L(1)$ preserves the filtration. After summing over $j$ as in \eqref{eq:pairinverse}, pairing with $a_0,v$ selects precisely the degrees $b,d-b$ by duality of the splittings. All such pairings vanish, a contradiction.

The source of \eqref{eq:vacprod} at fixed $a$ is finite dimensional. Its decreasing sequence of kernels for increasing output cutoffs has zero intersection, hence reaches zero at a finite cutoff. Transposition by \eqref{eq:rotatetest} on the associated graded gives the asserted surjectivity. Thus any submodule containing a vector also contains each simple-label summand on which it has a nonzero component, by applying modes and weight projections. This proves simplicity and inequivalence.
\end{proof}

\subsubsection{Extending the filtration to intertwining operators}

The origin of the degree on each nonvacuum module is still free. We show that a shift on each module makes \emph{all} the products filtered.

\begin{lemma}\label[lemma]{lem:liftio}
After shifting the degrees in \cref{lem:liftmodule} by real constants $\gamma_i$ with $\gamma_0=0$ and $\gamma_{i^\vee}=-\gamma_i$, one has, for every $I\in\mathcal I_{ji}^k$ and every weight $t$,
\[
                     I_t(F_bM^j,F_aM^i)\subseteq F_{a+b}M^k .
\]
\end{lemma}

\begin{proof}
Keep the original degrees for now. A choice of two input vectors and a dual output vector gives a coefficient functional on a fusion space. Assign to this choice the number
\begin{equation}\label{eq:entrydegree}
       u=\text{sum of the two input degrees}-\text{output degree},
\end{equation}
using homogeneous bases of the split spaces. Equivalently $u$ is the sum of the three degrees if we include the dual output vector. We seek a basis of operators for which each operator has a least $u$ among its nonzero coefficients and the parts of least $u$ are linearly independent. The two vacuum contractions in \cref{lem:pairedvac} give precisely this.

\emph{The two contractions.}
Use $B=\mathcal I_{ji}^k$ and $C=\mathcal I_{j^\vee k}^i$. Write $T\in B\otimes C$ for the block of the vacuum iterate expanded at zero, and $S\in B^*\otimes C^*$ for the vacuum coefficient on the return to $1$. By \cref{lem:pairedvac}, $T$ gives the identity matrix in paired bases and $S$ takes the trace up to a nonzero factor on this block. Rescale $S$ by that factor's reciprocal. Then the maps $B^*\to C$ and $C\to B^*$ given by $T,S$ are inverse. For coefficient functionals $b,c$ on $B,C$ of numbers $u,v$ we claim
\begin{equation}\label{eq:entryduality}
 \begin{aligned}
        T(b,c)&=0\quad\text{if }u+v<0,\\
        S&\in\operatorname{span}\{b\otimes c:u+v\le0\}.
 \end{aligned}
\end{equation}

For the first assertion expand \eqref{eq:crossvac} at zero. Every sum
\begin{equation}\label{eq:pairedio}
      \sum_{k,\alpha}
          \big(v',J_\alpha^k(a',1)I_{\alpha,t}^k(x,a)\big)
\end{equation}
vanishes if the four external degrees sum to a negative number. Indeed the iterate at $1$ vanishes coefficientwise by \eqref{eq:modfiltered}. We may insert on the intermediate spaces a mode $w_m$ of degree at most $d$, provided the external sum plus $d$ is negative. To see this use
\[
 w_m I_t(x,a)=I_{t'}(x,w_m a)+
              \sum_{l\ge0}\binom ml I_{t'}(w_l x,a),
 \qquad t'=t+\wt w-m-1 ,
\]
and apply the same vanishing at $t'$.

In particular we can insert a single matrix unit of degree $d$ from weight $t$ to $t'$ on one label and zero on the other labels. Indeed \cref{lem:liftmodule} realizes its degree-$d$ part on the associated graded by modes with inputs of degree $d$. On the original modules these modes give the desired matrix unit plus blocks with strictly smaller output degree minus input degree. Subtract these errors in descending order of that difference by the same procedure. There are finitely many degrees on these blocks. Taking the matrix unit from the output of $b$ to the intermediate input of $c$ gives $T(b,c)$, with external sum plus $d$ equal to $u+v$.

For the second assertion start with products $JI$ at zero. Choose dual lowest vectors of opposite degrees for each external pair. At $1$ use the vacuum selection in \cref{lem:liftmodule} on the disk about $1,z$, then take its weight-zero coefficient. This gives $S$ up to a common nonzero scalar. Include the auxiliary pairs from the start on the outside, contracted through the unit. Each initial coefficient is a sum of products $b\otimes c$ with $u+v\le0$. Indeed the two intermediate degrees cancel, and the auxiliary pairs act on the outer slots by filtered operations of total degree at most zero. The same span contains the continued coefficient. Indeed any element of $B\otimes C$ killed by all initial coefficients gives the zero function. It stays zero after continuation and coefficient extraction. This proves \eqref{eq:entryduality}.

\emph{Choosing the leading coefficients.}
Write $S=\sum_h s_h b_h\otimes c_h$ as in \eqref{eq:entryduality}, with $u_h+v_h\le0$. Applying $T$ and its inverse to any coefficient $b$ of number $u$ gives
\begin{equation}\label{eq:rowexpansion}
            b=\sum_h s_h T(b,c_h)b_h,\qquad
            T(b,c_h)\ne0\ \Longrightarrow\ u_h\le -v_h\le u .
\end{equation}
Hence for any real $u$ the rows $b_h$ with $u_h\le u$ span all coefficient functionals of number at most $u$. The list of rows is finite and independent of the cutoff. Read the list in increasing order of $u_h$, retaining a row whenever it is independent of its predecessors. This gives a basis $b_\alpha$ of $B^*$ since all coefficient functionals together separate operators.

Let $I_\alpha$ be dual to $b_\alpha$. Every coefficient on $I_\alpha$ with $u<u_\alpha$ vanishes. Keeping just $u=u_\alpha$ gives independent operators, since the chosen rows still give the identity matrix. We call $u_\alpha$ the degree drop of $I_\alpha$. It may have either sign. These leading parts are intertwining operators for the associated graded, by taking the terms of that drop in Jacobi and translation. On unit, opposite and vacuum operators the drop is zero by \eqref{eq:modfiltered} and the vacuum and duality identities. We keep the prescribed bases there.

\emph{Removing the drops.}
Assign to each product or iterate channel the sum of its two drops. A channel vanishes if the sum of the four external degrees is smaller than this number. At equality its expansion consists of the two leading operators. The resulting formal channels are independent by \cref{lem:pointspan}\textup{(1)}, since the graded modules are simple and pairwise inequivalent by \cref{lem:liftmodule}.

Consequently in expressing a product channel in iterates no strictly smaller drop can occur. Otherwise choose the smallest drop $v$ occurring with nonzero coefficient among the iterates and test on external vectors of total degree $v$. The product vanishes identically, so its continuation gives a relation on the leading iterates. These leading iterates vanish on all other degrees, contradicting independence. This uses continuation only for the original operators. The reverse change works in the same way, and \eqref{eq:skewio} gives the assertion for exchange and its inverse.

The equal-drop blocks therefore give invertible fusing and exchange matrices. They satisfy all the category identities. Indeed replace each operator $I_\alpha$ by $e^{t u_\alpha}I_\alpha$ and let $t\to+\infty$. In the change from drop $u$ to drop $v$ the multiplier is $e^{t(u-v)}$. The unit and duality maps stay fixed. Thus we have a braided fusion category whose matrices are preserved by the entire one-parameter group of these rescalings.

By the stabilizer calculation in \cref{thm:algcat}, the identity component of this stabilizer consists of the changes from scalars on simple objects. Taking Lie algebras and real parts gives
\[
                u_\alpha=\gamma_k-\gamma_j-\gamma_i
                \qquad(I_\alpha\in\mathcal I_{ji}^k\text{ in our basis}).
\]
The unit and vacuum drops give $\gamma_0=0$ and $\gamma_{i^\vee}=-\gamma_i$. Adding $\gamma_i$ to the degrees on $M^i$ now replaces every number \eqref{eq:entrydegree} on $I_\alpha$ by $u-u_\alpha\ge0$, as required.
\end{proof}

\subsubsection{Descent to graded subalgebras}

\begin{proposition}\label[proposition]{prop:recdescent}
Let $H$ be strongly rational and satisfy \eqref{eq:truncclosed}. Let $A\subseteq H$ be a strongly rational graded vertex subalgebra satisfying \eqref{eq:momentrule} and \eqref{eq:filterall}, in particular any positive strongly rational graded vertex subalgebra. Then $A$ satisfies \eqref{eq:truncclosed}.
\end{proposition}

\begin{proof}
If \eqref{eq:truncclosed} fails for $A$, take $D$ from \cref{prop:realfilter} and extend the degrees as in \cref{lem:liftmodule,lem:liftio}. In the decomposition
\[
                       H=\bigoplus_i M^i\otimes L_i
\]
give each multiplicity space degree zero. The grading operator $\widetilde D$ so obtained on $H$ is skew for its form. Indeed semi-conformality (\cref{prop:semiconf}) makes the form contragredient for $A$, hence on dual labels it factors as the chosen module pairing times a pairing on the multiplicity spaces. On $A$ the operator is $D$.

By \eqref{eq:cosio} and \cref{lem:liftio} all products of $H$ respect the filtration. Thus the isometries $e^{t\widetilde D}$ preserve $A$ and give convergent triples on $H$ at every cutoff as $t\to+\infty$. By the argument preceding \cref{thm:closedup}, the limiting triples on $A$ are isometric to the original ones through any sufficiently large weight. But these are the triples of $A^\circ$, which has the same graded dimensions as $A$. Hence \cref{lem:triplepartition,prop:generalrecon} give $A^\circ\simeq A$, contradicting \cref{prop:realfilter}.
\end{proof}

\subsubsection{Witt classes and tensor factors}

\begin{corollary}\label[corollary]{cor:recwitt}
Let $V$ be positive strongly rational. Each of the following conditions implies \textup{(4)} of \cref{thm:wgtrec}.
\begin{enumerate}
\item $\operatorname{Rep}(V)^{\rm rev}$ has a strongly rational realization.
\item There is a positive strongly rational $U$ such that $\operatorname{Rep}(V)\boxtimes\operatorname{Rep}(U)$ has trivial Witt class in the ribbon sense of \cite[Definition 2.11]{MRII}.
\end{enumerate}
In particular \textup{(2)} holds if the Witt class of $\operatorname{Rep}(V)$ has finite order.
\end{corollary}

\begin{proof}
In \textup{(1)} apply the gluing argument of \cref{thm:reverse}. In \textup{(2)} the product category has a Lagrangian algebra with trivial twist by \cite[Propositions 2.12 and 2.14]{MRII}. It gives a strongly rational extension of $V\otimes U$ by \cite[Proposition 2.19]{MRII}. Its category of local modules is trivial, so the extension is holomorphic. For finite order $d$ take $U=V^{\otimes(d-1)}$, using the trivial VOA at $d=1$.
\end{proof}

\begin{lemma}\label[lemma]{lem:negproduct}
If $A$ is strongly rational and satisfies \eqref{eq:truncclosed}, so does its tensor product with any finite collection of factors from \eqref{eq:negativefour} or simple Virasoro minimal models. The same holds for the extensions \eqref{eq:fibcode} and \eqref{eq:seventhext} with this $A$.
\end{lemma}

\begin{proof}
Use \cref{cor:fewgenerators} for the individual factors. In the last row of \eqref{eq:negativefour} only one weight-four primary is needed besides the conformal vector, with nondegenerate form on the Virasoro subalgebra. Apply \cref{thm:closedup} to the product and then to the grading by the code or by the group of order two. The grading is given by the simple current fusion rules.
\end{proof}

\begin{proof}[\hypertarget{proof-wgtrec}{Proof} of \cref{thm:wgtrec}]
We verify \eqref{eq:truncclosed} and apply \cref{prop:oneclosed}. For \textup{(1)} use \cref{lem:closedstart}. For \textup{(4)} use the same lemma in the ambient algebra and descend by \cref{prop:recdescent}. The vacuum row is strictly positive by \cref{cor:unitarycoset}.

\emph{The classes in \textup{(2)} and \textup{(3)}.}
If $\operatorname{Rep}(V)$ is weakly group-theoretical, then $V$ is positive by \cref{prop:weakint}. By \cref{prop:wgtcover,lem:eight} we have
\[
                  V^{\otimes2}=P^F,\qquad P^{\otimes8}=H^L
\]
up to isomorphism, with $P$ positive strongly rational and $H$ strongly rational holomorphic. Thus $V$ embeds in $H$ by graded inclusions. For the other positive cases of \cref{thm:fiblist}, apply \cref{thm:fibsplit,thm:seventhsplit}. For a product of two pseudo-unitary Fibonacci factors apply \cref{thm:fibsplit} twice, keeping the second factor in the complement at the first step. The final ambient VOA has weakly group-theoretical category, so we get \textup{(4)} by composing graded embeddings. In the negative cases of \cref{thm:fibpower,thm:seventhsplit} the positive factor $A$ belongs to one of the cases just treated. Thus \cref{lem:negproduct} applies. This proves \textup{(3)}. It includes \textup{(2)} by the lists of fusion rules in \cref{sec:ranktwo,sec:threebounds}. Now \textup{(5)} follows from \cref{prop:recdescent}. Case \textup{(6)} is \cref{cor:closedcurrent}. Case \textup{(7)} follows from \cref{prop:extreme}.

\emph{Computing the bounds.}
For $\dim R_V\le D$ use the list of \cref{thm:arithmetic} and put $n=\max(4,2B_D,H_D)$. For \textup{(1)} take $l=n$, using the maximum of $\dim V_{\le n}$ on the entire list. No test for unitarity is needed. For \textup{(2)} test the rank. For \textup{(3)} use the tests of \cref{thm:wgt,thm:fiblist}. With the alternative inputs use the lists in those theorems or \cref{thm:rankthree}. Compute the $C_2$-dimensions by \cref{lem:spread} and use a common upper bound $D$. For \textup{(4)} with an ambient charge bound list the strongly rational holomorphic targets by \cref{thm:arithmetic}. Use \cref{lem:traceseparate} to check \eqref{eq:filterall}. Test for graded embeddings of each member passing the test by the equations in the proof of \cref{thm:extlist}, omitting the conformal vector condition.

For \textup{(5)} list the possible ambient VOAs using the bound on $\dim R_H$. Include all members satisfying \textup{(2)} or \textup{(3)} and all with closed orbit of $y_N(H)$ for $N\ge2$ the strong generating bound from that list. The last test includes every unitary member, and suffices by \cref{lem:closedstart}. Orbit closedness is decidable by elimination as below. Test both finite conditions for $V$ and graded embeddings into these targets.

For \textup{(6)} compute the center and the simple ideals of the reductive Lie algebra of currents by its bracket and the levels by the current pairings. Equivalently compare with the finitely many reductive Lie algebras of that dimension in standard bases by the isomorphism equations, using $x_1 y=-(x,y)\vac=k_i\langle x,y\rangle_i\vac$ on each simple ideal, where the normalized form $\langle\, ,\,\rangle_i$ gives long roots squared length two. Thus the strict inequality is decidable. For \textup{(7)} use the subspace test after \cref{prop:extreme}, taking $l$ to be the larger of $n$ and the bound in \eqref{eq:filterlev}.

For each selected member of \textup{(2)}--\textup{(6)} test \eqref{eq:truncclosed} at $n$ for $l=n,n+1,\ldots$ until it holds. The tuples in orthonormal bases are computable over the algebraic numbers. Elimination from the graph of the orbit map gives the orbit closure. Inclusion of its projection in the orbit through $n$ is a first-order condition over the algebraically closed field. The reverse inclusion is automatic. Termination follows from what we have proved. This search also works for any specified member of the arithmetic list known to satisfy \eqref{eq:truncclosed}, without an embedding as input. Using $b_l(m)\le(l+1)\sqrt m$ and taking maxima of $l$ and $3(l+1)(\dim V_{\le l})^3\,9^{(\dim V_{\le l})^2}$ in \cref{prop:oneclosed} gives the two integers, with defaults $2,1$ for an empty list.
\end{proof}

\begin{corollary}\label[corollary]{cor:manyfactors}
Let $V$ be strongly rational with a braided equivalence
\[
       \operatorname{Rep}(V)\simeq
           \mathcal B\boxtimes\mathcal U\boxtimes\mathcal W ,
\]
where $\mathcal B$ is a product of any number of copies of $\mathcal F_-,\mathcal F_+$, possibly empty, or a single factor with the Fibonacci rules or \eqref{eq:seventhfusion}, $\mathcal W$ is weakly group-theoretical and $\mathcal U$ is unitary up to braided equivalence with no nontrivial invertible objects. Suppose there is a positive strongly rational $Z$ such that $\mathcal U\boxtimes\operatorname{Rep}(Z)$ has finite Witt order, using the positive ribbon structure on $\mathcal U$. Then $V$ satisfies \eqref{eq:truncclosed}. In particular, for $m,g$ as in \cref{prop:oneclosed}, the single function \eqref{eq:diagonalhandle} distinguishes $V$ among all self-contragredient VOAs of CFT type.

One may take for $\mathcal U$ any finite product of the categories on the even labels of $L_k(\mathfrak{sl}_2)$ at odd positive levels, each with either braiding.
\end{corollary}

\begin{proof}
For $\mathcal B$ trivial put $H=V$. Otherwise use \cref{thm:fibpower,thm:fibsplit,thm:seventhsplit}. In each case we have a positive strongly rational VOA $H$ or $A$ with category $\mathcal U\boxtimes\mathcal W'$ and $\mathcal W'$ weakly group-theoretical. This uses \cref{lem:unitaryfactor} in the trivial case. Tensor this VOA with $Z$. Its category has finite Witt order since the class of $\mathcal W'$ has order dividing sixteen by the core calculation of \cref{prop:wgtcover}. The positive ribbon structures agree by \cref{rem:reverse}. Thus $H$ or $A$ embeds in a strongly rational holomorphic VOA by \cref{cor:recwitt}. For $H$ compose the embeddings and use \cref{prop:recdescent}. For $A$ use \cref{prop:recdescent,lem:negproduct}.

For each indicated even subcategory take the full reverse affine category, realized by \cite[Theorem 5.7]{DLRW}, or the original affine VOA if the braiding on the even labels was reversed. Their product with the even subcategory has pointed Witt class, since the remaining factor of the full category is generated by the label $k$. Tensoring these realizations gives the required $Z$.
\end{proof}

\subsection{Lower bounds for the genus and the handle weights}

The genus in \cref{thm:effective} must grow with the central charge. Moreover the handle weight cannot be replaced by a sublinear function of $c$, even if one uses all genera. We prove these assertions simultaneously. The examples are lattice VOAs. Recall that their partition functions are related to the Siegel theta series by \cite[Theorem 7.4]{CC}. We will compare the contributions to the partition functions directly, retaining the individual handle weights.

\begin{theorem}\label{thm:manyhandles}
For all sufficiently large integers $r$ and all integers $1\le k\le\sqrt r/10$, there are at least
\[
                           2^{r^2/(200k^2)}
\]
pairwise nonisomorphic strongly rational holomorphic lattice VOAs of charge $c=8r$ with the following property. For each $g\ge1$ and each list of nonnegative integer weights $m_1,\ldots,m_g$, their rational functions
\[
                      [q_1^{m_1}\cdots q_g^{m_g}]Z_{V,g}
\]
agree whenever at most $k$ of the $m_i$ are at least
\begin{equation}\label{eq:heavy}
                         \frac r2-\frac{r}{\sqrt{10k}} .
\end{equation}
Their lattices have identical Siegel theta series through degree $k$.
\end{theorem}

In particular, taking $k=\lfloor\sqrt r/10\rfloor$, any coefficient distinguishing two members of the family must have more than $k$ handles of weights at least $c/16-O(c^{3/4})$.

\begin{proof}
We will use $r$ copies of $D_8$. In the construction of the overlattices one can interchange the two spinor cosets independently in each copy. The key point is to arrange that such interchanges identify the parts of any two lattices needed for a given list of $k$ vectors, even though no isometry identifies the full lattices.

\smallskip
\noindent\emph{Choice of points.}
Set $d=\lfloor r/(5k)\rfloor-1$ and work over $\mathbb F_2$. Let $U$ be the space of affine linear functions on $\mathbb F_2^d$. Choose $r$ distinct points $x_1,\ldots,x_r$ with the following properties.
\begin{enumerate}
\item Each nonzero $u\in U$ takes the value one at least $r/2-r/\sqrt{10k}$ times.
\item If a function $\sum_{j=1}^k u_j v_j$ with $u_j,v_j\in U$ vanishes on the chosen points, it vanishes identically.
\end{enumerate}

To see existence, choose the points independently and uniformly. The probability of a repetition is at most $\binom r2 2^{-d}$. For a nonconstant affine linear function the number of ones is binomial with parameters $r,1/2$. The probability of failure of (1) is at most
\[
             2^{d+1}\exp(-r/(5k)).
\]
Indeed the moment generating function of a centered bit is $\cosh(t/2)\le e^{t^2/8}$, giving the one-sided bound $e^{-2a^2/r}$ for deviation $a$ by taking $t=4a/r$. A nonzero function of degree at most two is nonzero on at least one quarter of the space. In its multilinear polynomial take a monomial of highest degree and fix all variables outside that monomial. The restricted polynomial still has the chosen term. Hence the failure probability in (2) is at most
\[
                2^{2k(d+1)}(3/4)^r\le (2^{2/5}3/4)^r .
\]
All three bounds tend to zero uniformly in the given range of $k$. Identify $U$ with its image in $\mathbb F_2^r$ by evaluation. In particular the points affinely span $\mathbb F_2^d$.

\smallskip
\noindent\emph{The lattices.}
Let $A$ run through all linear functionals on the space of polynomial functions of degree at most two on $\mathbb F_2^d$. The dimension of this space is $1+d+\binom d2$ by the multilinear basis. Write $s,v$ for the classes of $(1/2,\ldots,1/2)$ and $(1,0,\ldots,0)$ in $D_8^*/D_8$. A class $u s+t v$ in the discriminant group of $D_8^r$ is specified by two binary vectors $u,t$ of length $r$. Its squared norm divided by two, modulo one, is
\[
                      \tfrac12\,t\cdot(\vac+u)\pmod1 ,
\]
where $\vac$ here denotes the constant one vector. Take the overlattice $L_A$ obtained by adjoining the subgroup
\begin{equation}\label{eq:glueA}
     u\in U,\qquad t\cdot w=A(uw)\quad\text{for every } w\in U .
\end{equation}
The product $uw$ in this formula is a function on $\mathbb F_2^d$. The subgroup is isotropic since $u(1+u)=0$. It has order $2^r$ since for each $u$ the solutions for $t$ form a coset of $U^\perp$ for the binary dot product. Thus $L_A$ is even unimodular. Distinct $A$ give distinct subgroups, since the products $uw$ span the functions of degree at most two.

Both spinor cosets $s,s+v$ have minimum squared norm two. Thus for $u\ne0$ every vector in the corresponding cosets has half its squared norm at least \eqref{eq:heavy}. For $u=0$ one has $t\in U^\perp$. Every such nonzero $t$ has weight at least four, since $U$ contains the constants and separates the chosen points. As $v$ has minimum squared norm one, the roots of $L_A$ are exactly the roots in $D_8^r$ for $r$ large.

\smallskip
\noindent\emph{Counting isometry classes.}
Any isometry permutes these $r$ root systems. Within each $D_8$ it fixes the class $v$ of minimum squared norm one and may interchange $s,s+v$. Such an interchange is realized by a coordinate sign change. The permutation of the factors must preserve $U$ by \eqref{eq:glueA}. It therefore acts on the points by an affine transformation. Indeed the permuted coordinate functions restrict to affine functions on the points, and the inverse permutation gives the inverse map since the points affinely span. Images of an affine basis determine the map, so there are at most $r^{d+1}$ permutations. Hence the number of isometry classes is at least
\[
       2^{1+d+\binom d2-r}\,r^{-d-1}\ \ge\ 2^{r^2/(200k^2)}
\]
for $r$ sufficiently large. For the last inequality use $d\ge r/(5k)-2$, $r\le r^2/(100k^2)$ and $(d+1)\log_2 r=o(r^2/k^2)$ uniformly. The associated lattice VOAs are strongly rational and holomorphic, and nonisometric lattices give nonisomorphic VOAs \cite[Example 2.4 and the discussion preceding Proposition 3.4]{MR}.

\smallskip
\noindent\emph{Comparison on small subspaces.}
For a subspace $W\subset U$ of dimension at most $k$, restrict \eqref{eq:glueA} to $u\in W$ and denote the resulting lattice by $L_A(W)$. Condition (2) says that evaluation on the points is injective on the span of the products $uw$, $u\in W$, $w\in U$. Indeed any sum of these products can be grouped into at most $k$ terms using a basis of $W$. A functional on this span therefore defines a functional on its evaluation image, which extends to $\mathbb F_2^r$. Therefore for any $A,A'$ there are bits $b_i$ such that
\[
               (A'-A)(uw)=\sum_{i=1}^r b_i u(x_i)w(x_i)
                    \qquad(u\in W,\ w\in U).
\]
Interchanging the two spinor classes in the $i$-th factor for $b_i=1$ changes $t_i$ to $t_i+b_i u(x_i)$. This gives an isometry $L_A(W)\to L_{A'}(W)$ preserving the label $u$ of each coset of $L_A(0)=L_{A'}(0)$. For ordered lists of at most $k$ lattice vectors, group the lists by their labels and use their span as $W$. This preserves every Gram matrix, proving the assertion on Siegel theta series.

Finally decompose $V_{L_A}$ by the same labels $u$. The summands are mutually orthogonal, since momenta in the invariant form pair only with their negatives and $-u=u$. Thus in each $\Omega_{m_i}$ the two insertions have the same label. A nonzero label requires $m_i$ at least \eqref{eq:heavy}. Under the hypothesis of the theorem the labels in any term therefore span some $W$ of dimension at most $k$. With the labels fixed, the contribution is computed inside $V_{L_A(W)}$, using its normalized form. The isometry just constructed induces an isomorphism to $V_{L_{A'}(W)}$ respecting those labels. Here one can use the lattice construction \cite[Section 3]{Dong}, since the two cocycles transported to the same free abelian group have the same commutator and their quotient gives a split abelian extension. Thus the contributions agree for each list of labels. Summing proves the theorem.
\end{proof}


\technicalappendix

\proofgroup{Appendices}
\section{A finite test for prescribed singular products}\label{app:ope}

The algorithm of \cref{sec:arithmetic} needs a certificate that a finite list of singular products can be realized by a simple VOA. A test of Jacobi on a freely generated algebra would be inconvenient here. Relations among the normally ordered products of the generators must be allowed. We give a finite test using rational functions on the sphere.

For the approach by non-linear conformal algebras see De Sole and Kac \cite[Theorem 3.9 and Remark 6.13]{DSK}. For universal vertex algebras with prescribed $C_1$-relations and calculation of their Zhu algebras see Ding, Jiang and Zhang \cite[Sections 2--5]{DJZ}. We ask for a nonzero simple realization with a distinguished conformal vector. The criterion below bounds the total weight of generator insertions that one has to test and computes the relations in the simple quotient in each weight.

\subsection{Input and criterion}

Take a finite set $\mathcal S$ of letters with weights $h_a\in[1,N]\cap\tfrac12\Z$ for an integer $N\ge2$, including a letter $\omega$ of weight two. Include the vacuum $\vac$ of weight zero separately. Formal words are made by taking arbitrary products $A_m B$, $m\in\Z$, starting from these letters and the vacuum. We distinguish two numbers for such a word. The weight is given by
\[
 h_{A_m B}=h_A+h_B-m-1 .
\]
The sum of the weights of the letters, with repetitions and ignoring the mode indices, is denoted by $l(A)$ for a word $A$. Write $TA=A_{-2}\vac$. A negative word is a string of negative modes of letters on the vacuum, with the empty string allowed. For a negative word $A$ we have $l(A)\le h_A$.

Fix $c\in\C$. For each ordered pair of letters $a,b\in\mathcal S$ prescribe
\[
 a_j b=P_j(a,b)\qquad(j\ge0),
\]
where $P_j(a,b)$ is a linear combination of negative words of weight $h_a+h_b-j-1$. In particular it is zero for $j\ge h_a+h_b$. We require
\begin{equation}\label{eq:stress}
 P_0(\omega,a)=Ta,\qquad P_1(\omega,a)=h_a a,\qquad
 P_2(\omega,a)=0
\end{equation}
and $P_3(\omega,\omega)=(c/2)\vac$. For $a\ne\omega$ we allow arbitrary $P_j(\omega,a)$ for $j\ge3$ subject to the weight convention. Letters in expressions for states may be read as $a_{-1}\vac$.

A realization here is a simple vertex algebra with a Virasoro vector $\omega$ of charge $c$, translation $\omega_0$ and grading $\omega_1$ in $\tfrac12\Z_{\ge0}$ with finite-dimensional pieces and vacuum line in weight zero. We require ordinary locality without signs, integral mode indices, and generation by the specified states in their given weights with the prescribed singular products. For integral letter weights this is exactly a simple VOA of CFT type. We allow half-integral weights for the auxiliary grading in \cref{sec:twogradings}.

\begin{theorem}\label{thm:finitecheck}
For the input just described there is a finite system of polynomial tests over $\Q$ in the prescribed coefficients and $c$ for the existence of a realization. The tests use sphere functions of lists of letters of total weight at most $6N-2$. If the tests hold, the realization is unique up to an isomorphism respecting the generators and is strongly generated by them. For algebraic input one can compute bases and all mode products in any specified weights over the field of the input. For integral letter weights one can also compute the normalized invariant form.
\end{theorem}

A realization allows linear relations among the letters themselves. For example prescribed independence can be checked separately by computing the relations in those weights.

We describe the tests. Let $\Phi$ be a rational function of the positions of a list of insertions, linear in the states. In writing such functions we usually suppress the positions. Set $\Phi(\varnothing)=1$ and omit any vacuum insertion. For a composite insertion use the rule
\begin{equation}\label{eq:insert}
 \Phi((A_m B)(z),\ldots)=[x^{-m-1}]\Phi(A(z+x),B(z),\ldots).
\end{equation}
The notation $A(z)$ specifies a position. The Laurent expansion is at $x=0$ with the other positions generic. For a nested word, first perform the coefficient extractions for its innermost mode products. Coefficients for disjoint pairs commute since all other differences of positions are units at the two generic collisions. For a list of letters $a_1,\ldots,a_s$ with $s>0$ define recursively
\begin{equation}\label{eq:spherealgorithm}
 \Phi(a_1,\ldots,a_s)=
  \sum_{i=2}^s\sum_{j\ge0}
    \frac{\Phi(a_2,\ldots,P_j(a_1,a_i),\ldots,a_s)}
         {(z_1-z_i)^{j+1}} .
\end{equation}
The displayed insertion replaces $a_i$ at $z_i$. In this recursion expand each word in place, keeping the order of its letters. Every numerator uses functions on lists of strictly smaller total letter weight. Thus the rule is well defined even before any tests. All functions have poles only at collisions, are translation invariant and are homogeneous of degree minus the sum of the input weights, by the two formulas. In particular the function is zero for nonintegral total weight, since its degree as a nonzero rational function would be integral.

For lists of total letter weight at most $6N-2$, test symmetry under simultaneous permutation of letters and positions, and the bounds
\begin{equation}\label{eq:letterdecay}
             \Phi=O(z_i^{-2h_{a_i}})\qquad(z_i\to\infty)
\end{equation}
in each position separately. These are finite polynomial tests. After clearing the position denominators, which are independent of the input coefficients, the bounds just set certain leading coefficients to zero. By symmetry we can put either letter first in \eqref{eq:spherealgorithm}. Thus for any ordered pair $a,b$ the coefficient of $(z_a-z_b)^{-j-1}$, $j\ge0$, is given by inserting $P_j(a,b)$ at $z_b$. We call this the prescribed polar part.

\emph{Necessity.}
In a realization take the vacuum matrix coefficients. They are expansions of symmetric rational functions. Indeed multiplying by the pairwise differences to powers $\lfloor h_a+h_b\rfloor$ permits every ordering by locality and the weight bounds. Putting each position innermost excludes negative powers there by creation, so homogeneity gives a polynomial. Associativity gives the prescribed polar parts.

All letters are quasi-primary by \eqref{eq:stress}. The negative strings span by \cref{lem:negativewords}\textup{(2)}, so the weight-one space is spanned by weight-one letters. Hence $L(1)V_1=0$. Commuting $L(1)$ through the fields gives
\begin{equation}\label{eq:mobius}
      \sum_i(z_i^2\partial_{z_i}+2h_{a_i}z_i)\Phi=0 .
\end{equation}
For a nonzero function whose highest power at infinity in $z_i$ is $m$, the coefficient of $z_i^{m+1}$ forces $m=-2h_{a_i}$. This proves \eqref{eq:letterdecay}. Partial fractions now give \eqref{eq:spherealgorithm}, so the calculated functions are the vacuum coefficients.

\subsection{Detection by bounded total weight}

We will propagate symmetry and the bounds \eqref{eq:letterdecay} together. For an outside letter these bounds persist after forming composite insertions elsewhere by \eqref{eq:insert}. Indeed expansion at infinity in the outside position commutes with the internal coefficient extractions, since after removing the leading powers the factors involving the outside position are units at the internal collisions.

\begin{lemma}\label[lemma]{lem:detection}
Let $R$ be a linear combination of words of one weight $d$, possibly negative, with $l(A)\le L$ for its summands $A$. Let $e\in\tfrac12\Z_{\ge0}$. Suppose symmetry and \eqref{eq:letterdecay} hold for lists of letters of total weight at most $L+e$. If $\Phi(R,\ldots)=0$ for all lists of outside letters of total weight at most $\min(d,e)$, it vanishes for every list of outside letters of total weight at most $e$. For $d<0$ no initial vanishing is required.
\end{lemma}

\begin{proof}
Induct on the total weight $b$ of the outside letters, in steps of $1/2$, starting with $b=0$. It remains to treat $b>d$. Every polar part on a diagonal between outside letters vanishes. In fact, the prescribed polar part replaces the two letters by negative words of strictly smaller total letter weight. The required coefficients therefore vanish by induction, also after forming $R$ at its separate position.

Place $R$ at zero. The only possible finite poles are now at the individual positions $z_i=0$, so the function is a Laurent polynomial. Its degree is $-d-b$. Each exponent is at most $-2h_{a_i}$ by the estimate at infinity, so its degree would be at most $-2b$ if nonzero. This contradicts $b>d$. The same argument with no outside letters is just homogeneity.
\end{proof}

\subsection{The three-letter collision}

Here is the residue rule used also in \ref{app:truncated}. For a rational function $H(x,y)$ with possible poles near the origin only on $x=0$, $y=0$ and $x=y$, we have
\begin{equation}\label{eq:localresrule}
 \Res_x\Res_y H-\Res_y\Res_x H
       =\Res_y\Res_{t}H(y+t,y).
\end{equation}
Take the innermost residue first, with the other variable fixed. Indeed moving the $x$-circle from inside the $y$-circle to outside it adds the pole at $x=y$. The argument works coefficientwise for vector-valued functions by clearing the three pole factors.

In both appendices we know the polar parts for collisions involving the first letter $a$. We want the coefficients for two other letters $b,u$. With $a,b,u$ at $z+x,z+y,z$ and the outside insertions suppressed, write $F^a$ for the function calculated with $a$ first. Write $F$ for the functions on smaller lists. Assume that the polar parts for $a$ with $u$ and with $b$ are given by inserting $P_j(a,u)$ and $P_j(a,b)$, respectively, in these smaller functions.

For $p,s\ge0$ put
\begin{equation}\label{eq:trirel}
 R_{p,s}=a_p P_s(b,u)-b_s P_p(a,u)
             -\sum_{j=0}^p\binom pj P_j(a,b)_{p+s-j}u .
\end{equation}
The outer products are formal words. Allow also $s=-1$ when a value $P_{-1}(b,u)$ for the constant term is supplied, as in \ref{app:truncated}. Then
\begin{equation}\label{eq:collisionerror}
 [x^{-p-1}]\Big(F(a(z+x),P_s(b,u)(z),\ldots)
             -[y^{-s-1}]F^a\Big)
       =F(R_{p,s}(z),\ldots).
\end{equation}
Indeed the first expression in parentheses gives the first term of \eqref{eq:trirel}. For the second use \eqref{eq:localresrule} on $x^p y^s F^a$. Taking the $x$-residue first at $0$ gives $b_s P_p(a,u)$. At $x=y$ expand $(y+t)^p$ to get the binomial sum. This uses no prescription for the collision of $b,u$. When that collision is also prescribed, the left side is zero. Conversely, vanishing of the insertions on the right for all $p\ge0$ settles the entire polar part at $x=0$.

\subsection{Propagation of the tests}

Induct on total letter weight $B$, in steps of $1/2$, starting above $6N-2$.

\emph{The collision identity at the new weight.}
Write $D=h_a+h_b+h_u$. Here $p,s\ge0$. Every summand of $R_{p,s}$ uses letters of total weight at most $D-1$, and the word has weight $d=D-p-s-2$. For $d\ge0$ and outside letters of total weight at most $d$, the original triple and the outside letters have total weight at most $D+d\le6N-2$. Thus the tests give the prescribed collision of $b,u$, so the insertion of $R_{p,s}$ vanishes by \eqref{eq:collisionerror}. Apply \cref{lem:detection} with $L=D-1$, $e=B-D$. This gives vanishing against all outside lists of total weight at most $B-D$, also when $d<0$. Only smaller lists were needed.

\emph{Collisions away from the first letter.}
Compute $\Phi_a$ by \eqref{eq:spherealgorithm} with $a$ first. It is independent of the order of the remaining letters by induction. For two of these letters $b,u$ use the positions above. Compare, for $s\ge0$,
\[
 [y^{-s-1}]\Phi_a
 \qquad\text{and}\qquad
 \Phi(a(z+x),P_s(b,u)(z),\ldots)
\]
as rational functions of $x$. Both vanish at infinity, the first by partial fractions and the second by \eqref{eq:letterdecay} on smaller lists. The polar parts at the other outside letters agree by disjoint fusions on smaller lists. At $x=0$ the polar parts agree by \eqref{eq:collisionerror} and the vanishing just proved. Thus the two functions agree.

\emph{Symmetry.}
Compare $\Phi_a$ and $\Phi_b$ with two different first letters. All their polar parts agree except possibly at $z_a=z_b$. Indeed for a collision involving just one of $a,b$, take that letter first in the ordered pair. The recursion bounds the remaining pole in each function by $\lfloor h_a+h_b\rfloor$. Thus
\[
                  (z_a-z_b)^{\lfloor h_a+h_b\rfloor}
                         (\Phi_a-\Phi_b)
\]
is a polynomial. Its degree is negative since $B>2N$. Hence it vanishes. This proves symmetry and gives every ordered polar part by the recursion.

\emph{Decay.}
Fix a position $z_a$ and take a coefficient of $z_a^{-j}$ at infinity with $j<2h_a$. Its only possible poles are collisions of the other letters. At each of those collisions the polar parts vanish by \eqref{eq:letterdecay} on the smaller lists obtained by fusion. Thus the coefficient is a polynomial of degree $j-B<0$, so it is zero. This completes the induction.

\subsection{Construction of the simple VOA}

Assume the tests hold. Form the vector space of words modulo the words, or linear combinations of words, giving zero insertion against every list of outside letters. Use homogeneous relations. Relations in different weights separate by homogeneity. By \eqref{eq:insert} a zero insertion remains zero against arbitrary outside words, so all mode products are well defined on this quotient. By \cref{lem:detection} negative weights vanish, since for each word and each outside list the lemma applies with the corresponding bounds. In weight zero the value with no outside letters suffices, so this weight is the line spanned by $\vac$, which has value one. Lower truncation follows from the grading.

Vacuum, creation and translation follow from omission of a vacuum and Taylor expansion at a generic position. In particular $\Phi((TA)(z),\ldots)=\partial_z\Phi(A(z),\ldots)$ gives the translation operator. For the component Jacobi identity take words $A,B,C$ at $z+x,z+y,z$ and any outside letters. Multiply their function by $x^m y^n(x-y)^r$ for integers $m,n,r$. Apply \eqref{eq:localresrule}. With the three expansions of \eqref{eq:insert} it gives

\begin{align*}
 \sum_{i\ge0}\binom mi(A_{r+i}B)_{m+n-i} C
 =\sum_{i\ge0}(-1)^i\binom ri
   \big(A_{m+r-i}(B_{n+i}C)-(-1)^r B_{n+r-i}(A_{m+i}C)\big)
\end{align*}
against all outside letters, hence in the quotient. Each sum is finite by lower truncation. This proves the vertex algebra axioms.

The prescribed polar parts give the required products on the generators. Thus \eqref{eq:stress} yields the Virasoro relations at $c$ by the commutator formula. Also $\omega_0=T$ and $\omega_1$ is the grading operator on the whole space by their commutators with the generating modes and their actions on the vacuum. By \cref{lem:negativewords}\textup{(2)}, negative words span the quotient. There are only finitely many negative words in each weight. This gives the required grading with finite-dimensional pieces.

To prove simplicity, take a nonzero ideal. It is graded since it is stable under $\omega_1$. A nonzero homogeneous class in it has a nonzero insertion against some list of letters by the definition of the quotient. Expand the letters successively towards this class, starting with the innermost in a chosen order. Some coefficient is nonzero and is the value of a product of modes of the letters on the class with no outside letters. By homogeneity this is a nonzero multiple of the vacuum in weight zero. Thus every nonzero ideal contains the vacuum. In any simple realization the common kernel of all outside evaluations is an ideal by \eqref{eq:insert} and does not contain the vacuum. Thus its word relations are exactly the zero insertions. This proves uniqueness.

Finally, for words of weight $d\ge0$ the relations are computable by testing lists of total weight at most $d$ by \cref{lem:detection}, taking $e$ arbitrary. For a finite list of words these are finite linear systems after clearing denominators. Use a basis among the negative words, then the same tests for the coordinates of any mode product in this basis. For integral letter weights, $L(1)V_1=0$ gives the normalized invariant form by \cite[Theorem 3.1]{LiForm}, and \eqref{eq:contract} computes it. This proves \cref{thm:finitecheck}.

\section{A finite test for truncated modules}\label{app:truncated}

We give the test used in \cref{sec:arithmetic}. In this appendix a module is a $\Z_{\ge0}$-graded weak module, with modes acting in their prescribed degrees. The grading need not be given by $L(0)$. A truncation at $N$ records the spaces of levels $0,\ldots,N$ and the maps of the generating modes between them. We want to test whether these data occur in an actual module.

Let $V$ be a nontrivial simple $C_2$-cofinite VOA of CFT type. Fix a homogeneous set $X$ containing $\omega$ such that $\{\vac\}\cup X$ represents a basis of $R_V$. Take $B\ge2$ bounding the weights $h_a$ of the letters $a\in X$. Assume we have a finite presentation on these generators with homogeneous relations of weights in $[0,2B]$ and total letter weights at most $2B$. Such data are available by \cref{prop:presentation}. Indeed take $D=\dim R_V$, $B\ge B_D$ as in \eqref{eq:BD} and representatives with $L(1)X\subseteq\C\vac$ as in the construction of $P_N$. Then $H_D\le2B$, so the cutoff in \eqref{eq:actualcut} is $2B$. The proof below uses the presentation and the bound $B$ but does not otherwise require quasi-primarity.

\begin{theorem}\label{thm:modtest}
Fix $V,X,B$ as above and an integer $N\ge0$. Given vector spaces $T_0,\ldots,T_N$ and maps
\[
       A^a_{kl}:T_l\longrightarrow T_k
             \qquad(a\in X,\ 0\le k,l\le N),
\]
there are finite polynomial tests for the existence of a module $M$ with $M(l)=T_l$ for $0\le l\le N$ and
\begin{equation}\label{eq:truncmode}
              a_{h_a+l-k-1}|_{T_l}=A^a_{kl}.
\end{equation}
Each test is an identity between finite linear combinations of compositions of the given maps and identity maps. Thus no bases or dimension bounds on the $T_l$ are needed to state the tests. They use rational functions on lists of letters of total weight at most
\[
                           B(2N+4B+6)
\]
for the presentation specified above. The coefficients in the tests can be calculated using the presentation and products of $V$ in finitely many weights. For data passing the tests there is a module generated by the given spaces in which every nonzero graded submodule meets their sum nontrivially. Among modules with these two properties it is unique up to an isomorphism fixing the given spaces. When the $T_l$ are finite-dimensional, over a number field containing the input coefficients one can compute bases and mode maps of this module in any specified levels.
\end{theorem}

\subsection{The rational functions to test}

We order lists of letters by the pair
\[
        \left(\sum_i h_{a_i},\,\#\{i\}\right)
\]
in lexicographic order, counting repetitions. For a word in the sense of \ref{app:ope} use the list of its letters, omitting the vacuum. Thus the first entry is $l(A)$ for a word $A$ and does not count mode indices. We use the term \emph{smaller list} with respect to this ordering.

For each $a,b\in X$ choose expressions $P_j(a,b)$ for $a_j b$ in words, for $j\ge-1$. Every summand is to have weight $h_a+h_b-j-1$ and a smaller list than $a,b$. For $j\ge0$ take negative strings as before, with $P_j=0$ for $j\ge h_a+h_b$. For $j=-1$ first take the representative modulo $C_2(V)$, a linear combination of single letters. The difference is a sum of $u_{-2}v$ with $\wt u+\wt v=h_a+h_b-1$. Expressing $u,v$ by negative strings gives the required strict decrease. This use of the entire basis of $R_V$ will give a zero at each collision between two outside letters in \cref{lem:moddetect}.

For a list with positions $z_i$, let $F_{kl}$ be a rational function with values in $\operatorname{Hom}(T_l,T_k)$. The intended function is the matrix of the product of fields, acting on $T_l$ with output projected to $T_k$. We specify the recursion below. The empty list has $F_{ll}=1_{T_l}$ and $F_{kl}=0$ for $k\ne l$. Omit the vacuum and form composite insertions by \eqref{eq:insert} with $F_{kl}$ in place of $\Phi$. Use also the normalization
\[
                 G_{kl}=\left(\prod_i z_i^{h_i}\right) F_{kl},
\]
where $h_i$ is the weight of the word inserted at $z_i$. In composite insertions we first use \eqref{eq:insert} on the unnormalized function, then normalize. All rational functions have poles only at zero, infinity and the diagonals. Disjoint insertions commute as in \ref{app:ope}.

For every list of letters we want three conditions.
\begin{enumerate}
 \item The functions are symmetric under simultaneous permutation of letters and positions.
 \item For any ordered pair $a,b$ at $w+x,w$, respectively,
 \begin{equation}\label{eq:moddiag}
  [x^{-j-1}]F_{kl}(a(w+x),b(w),\ldots)
       =F_{kl}(P_j(a,b)(w),\ldots)\qquad(j\ge-1).
 \end{equation}
 \item For a letter $a$ at $z$ the powers in $G_{kl}$ are at least $-l$ at zero and at most $k$ at infinity. For $0\le t\le N$ we have
 \begin{align}
  [z^{t-l}]_0 G_{kl}(a(z),\ldots)&=G_{kt}(\ldots)A^a_{tl},\notag\\
  [z^{k-t}]_\infty G_{kl}(a(z),\ldots)&=A^a_{kt}G_{tl}(\ldots).
       \label{eq:modends}
 \end{align}
\end{enumerate}

These conditions are necessary. In a module, locality makes the differently ordered products expansions of a common rational function between fixed grades. Indeed multiply by $\prod_{i<j}(z_i-z_j)^{h_i+h_j}$ so that the factors can be permuted. Putting any specified field innermost bounds its powers below, and putting it outermost bounds them above, giving a Laurent polynomial. Associativity gives \eqref{eq:moddiag}, including the constant term. Equations \eqref{eq:modends} follow by taking the innermost or outermost mode.

There is at most one choice of the functions. Distinguish a first letter $a$ at $z$ and write $I$ for the remaining list with letters $a_i$ at $z_i$. In formulas with $I$ we retain the indicated positions. Define
\begin{align}
 G^a_{kl}(z,I)
 &=\sum_{t=0}^{l} z^{t-l}G_{kt}(I)A^a_{tl}
     +\sum_{t=0}^{k-1} z^{k-t} A^a_{kt}G_{tl}(I)\notag\\
 &\quad+\sum_{i\in I}\sum_{r\ge1}
       \left(\left(\frac{z-z_i}{z_i}\right)^{-r}-(-1)^r\right)
               C_{i,r},\label{eq:modrec}\\
 C_{i,r}
 &=\sum_{j\ge r-1}\binom{h_a}{j+1-r}
       G_{kl}\big(P_j(a,a_i)(z_i),I\setminus\{i\}\big).\notag
\end{align}
The superscript in $G^a$ specifies the distinguished letter. The coefficient of $(z-z_i)^{-r}$ is $z_i^r C_{i,r}$, as required by \eqref{eq:moddiag} after expanding $z^{h_a}$ at $z_i$. The subtraction of $(-1)^r$ makes the double sum in \eqref{eq:modrec} vanish at $z=0$. This sum is bounded at infinity. Thus the formula gives precisely the polar parts for $a$ first and the part of \eqref{eq:modends} with exponents $-l,\ldots,0$ at zero and $1,\ldots,k$ at infinity. These conditions together with the two bounds on powers give uniqueness by partial fractions. The sums are finite and use only smaller lists. One obtains $F^a$ by removing the normalizing factors. In particular $G^a$ is homogeneous of degree $k-l$ under simultaneous scaling, by induction.

Put $L=2N+4B+6$. Compute the functions by \eqref{eq:modrec}, using the first letter of each ordered list, and test conditions (1)--(3) for total letter weight at most $BL$. Once symmetry is known we can put either letter of a pair first in \eqref{eq:modrec}. This gives all the polar parts in \eqref{eq:moddiag}, leaving only its constant term to test for each ordered pair. The following additional tests are needed for the defining relations of $V$. For each relation $R$ of nonnegative weight, require
\begin{equation}\label{eq:modrels}
          F_{kl}(R(w),I)=0
      \quad\text{for all outside lists $I$ of length at most }2N+3B+1.
\end{equation}
The total letter weight here is at most $2B+B(2N+3B+1)\le BL$, including the insertion of $R$. They are polynomial after clearing the position denominators, which do not depend on the unknown maps.

\subsection{Bounds for simultaneous collisions}

We prove the two estimates used to propagate the tests. In their statements, conditions on smaller lists are imposed on \emph{all} lists smaller in the above ordering. By a bound for a rational function at a collision we mean a bound with the other positions generic.

\begin{lemma}\label[lemma]{lem:modcluster}
Suppose the diagonal polar parts and the two bounds on powers in (3) hold for a list, as do the equations in \eqref{eq:modends} for exponents $\le0$ at zero and $>0$ at infinity. Assume (1)--(3) on all smaller lists.
\begin{enumerate}
\item If a set of letters of weights $h_i$, $i\in J$, is placed at $w+\epsilon x_i$, with $w\ne0$ generic, the order of $F_{kl}$ at $\epsilon=0$ is at least $-\sum_{i\in J}h_i$.
\item Placing the same letters at $\epsilon x_i$, the powers of $\epsilon$ in $G_{kl}$ are at least $-l$ at zero and at most $k$ at infinity.
\end{enumerate}
The same assertions hold with homogeneous words in place of letters when the underlying lists satisfy these hypotheses.
\end{lemma}

\begin{proof}
Induct on the list. For a nonempty moving set $J$ distinguish a letter $a$ in it. The hypotheses give \eqref{eq:modrec} with this letter first by uniqueness of partial fractions. Each term uses a smaller list. We may thus use both bounds for the composite insertions on the right.

\emph{Collision away from the endpoints.}
The normalizing monomials are units at $w$. Removing $a$ in either of the first two sums improves the bound by $h_a$. In the last sum only $i\in J$ can give a pole in the kernel, of order at most $r$. In $C_{i,r}$ the two letters of weights $h_a,h_i$ have been replaced by a word of weight
\[
                 h_a+h_i-j-1\ \le\ h_a+h_i-r .
\]
This drop of at least $r$ offsets the pole. When $i\notin J$ the insertion is outside the moving set and the kernel is bounded. This proves \textup{(1)}.

\emph{Scaling to an endpoint.}
The diagonal kernels in \eqref{eq:modrec} are bounded at both endpoints, whether or not $z_i$ moves with $z$. For the first two sums the exponents given by induction, including the displayed power of $z$, are
\[
\begin{array}{c|cc}
 &\text{lower bound at zero}&\text{upper bound at infinity}\\ \hline
 z^{t-l}G_{kt},\ t\le l &(t-l)-t=-l &(t-l)+k\le k\\
 z^{k-t}G_{tl},\ t<k &(k-t)-l\ge-l &(k-t)+t=k .
\end{array}
\]
This gives \textup{(2)}.

\emph{Passing to words.}
At the same induction step first apply the bounds to the underlying letters. In \textup{(1)} scale the internal differences by $\epsilon$. Extracting the term of index $m$ in \eqref{eq:insert} then restores a factor $\epsilon^{m+1}$, exactly the change from $h_A+h_C$ to the weight of $A_m C$. In \textup{(2)} use relative coordinates. The normalized insertion of $A_m C$ at $z$ is the coefficient of $u^{-m-1}$ for the normalized insertions at $z(1+u),z$ after multiplication by $(1+u)^{-h_A}$. This extraction is independent of the scale. Both calculations commute with the scale expansion. Indeed after factoring out the scale from internal differences, their poles depend only on the relative positions, and factors involving other groups are units at each internal collision for generic positions. Iterating proves the word assertions.
\end{proof}

\begin{lemma}\label[lemma]{lem:moddetect}
Let $R$ be a linear combination of homogeneous words of weight $d$. Suppose (1)--(3) are valid on all underlying lists for inserting $R$ and an outside list $I$, for every $I$ in an initial segment of the ordering, and on all smaller lists. If $d<0$, the insertion is zero. For $d\ge0$ to prove vanishing throughout the segment it suffices to check vanishing for the lists $I$ in that segment of length at most $2N+d+B+1$.
\end{lemma}

\begin{proof}
For $d<0$ use \cref{lem:modcluster}(1) on $R$ at $w$ alone. Indeed the function with $R$ at $w+\epsilon x$ has positive order in $\epsilon$ for generic $w$.

For $d\ge0$ induct on the outside list. At each collision between two outside letters all polar coefficients and the constant coefficient in the unnormalized function vanish. By \eqref{eq:moddiag} they insert $P_j$ with $j\ge-1$, so the new outside lists are strictly smaller. The extractions for $R$ and the pair commute. Thus the normalized function is regular and zero on all these diagonals.

Fix an outside letter $a$ at $z$. Besides zero and infinity its only possible pole is at $w$, of order at most $d+h_a$ by \cref{lem:modcluster}(1). At $w\ne0$ normalization does not change this bound. Multiply the normalized function by $z^l(z-w)^{d+h_a}$. By (3) it is a polynomial in $z$ of degree at most $k+l+d+h_a$. This polynomial vanishes at the positions of all the other outside letters. For a longer list than in the statement these are more than its degree, as required.
\end{proof}

\subsection{Propagation in the presence of two module vectors}

Assume (1)--(3) have passed the finite tests. Fix a list of total weight greater than $BL$ and assume the conditions for all smaller lists. We prove them for this list. First distinguish $a$ at $z$. For any other position $z_i$, the bounds on powers in (3) hold in $G^a$. Indeed, in \eqref{eq:modrec} the kernels on the last line are bounded at zero and infinity in $z_i$. For the term fused at $z_i$ use \cref{lem:modcluster}(2) on the smaller list giving $C_{i,r}$. For the other terms use the bounds on the smaller lists. In the first sum the initial level is $t\le l$ and in the second the final level is $t<k$, which give the required bounds.

We next verify \eqref{eq:moddiag} for a pair $b,u$ not containing $a$. Write $z=w+x$, and put $b,u$ at $w+y,w$. Compare
\begin{equation}\label{eq:modcompare}
 [y^{-s-1}] F^a_{kl}(a(w+x),b(w+y),u(w),\ldots)
 \quad\text{and}\quad
 F_{kl}(a(w+x),P_s(b,u)(w),\ldots)
\end{equation}
for $s\ge-1$. The second uses smaller lists, also for $s=-1$. Consider these functions in $z$ and multiply both by $z^{h_a}$. They have the same coefficients of nonpositive powers at zero and positive powers at infinity. Indeed, taking these coefficients for $a$ commutes with the collision away from the endpoints. The first two sums of \eqref{eq:modrec} then give the equality by \eqref{eq:moddiag} on the remaining letters. The polar parts at each remaining outside letter agree by the disjoint collisions on smaller lists.

At $x=0$ use \eqref{eq:collisionerror} on the unnormalized functions, now with $w$ as the collision point. The polar parts for $a$ are prescribed by \eqref{eq:modrec}. Thus for each $p\ge0$ we need only
\begin{equation}\label{eq:modjac}
             F_{kl}(R_{p,s}(w),I)=0 ,
\end{equation}
where $I$ is the list outside the triple and $R_{p,s}$ is given by \eqref{eq:trirel}. Every summand uses a smaller list than $a,b,u$. This is where we need the choice of $P_{-1}$ even when the total letter weight stays the same.

The weight of $R_{p,s}$ is $d=h_a+h_b+h_u-p-s-2\le3B-1$. Apply \cref{lem:moddetect} through the list $I$, since adjoining any summand of $R_{p,s}$ still gives a smaller list than the one under consideration. For $d<0$ we are done. Otherwise the longest outside list needed has
\[
                     2N+d+B+1\le2N+4B
\]
letters. Including the original triple gives at most $2N+4B+3\le L$ letters of total weight at most $BL$, so the tests already give the prescribed collision of $b,u$, including its constant term. Equation \eqref{eq:collisionerror} now gives \eqref{eq:modjac} on all the required short lists. This completes the comparison at $x=0$, and partial fractions prove \eqref{eq:modcompare}.

To compare $G^a$ and $G^b$ for two choices of first letter, use the position $z_i$ of a third letter. All diagonal polar parts in that variable agree. For the collisions with $a$ and $b$ take that letter first in the ordered pair, and use the prescribed polar part in one function and \eqref{eq:modcompare} in the other. At every other letter the difference is regular and vanishes, by the constant term of \eqref{eq:modcompare}. Thus the difference is a Laurent polynomial in $z_i$ with powers in $[-l,k]$ and with at least the length of the list minus three distinct zeros. Since each weight is at most $B$, the length is greater than $L$. There are therefore more than $k+l$ zeros, so the difference is zero. Permutations of the other letters were already allowed by induction on the right of \eqref{eq:modrec}. This proves symmetry and, by choosing a third letter first, all of \eqref{eq:moddiag}.

It remains to recover the coefficients in \eqref{eq:modends} omitted from the recursion. We may now use \cref{lem:modcluster}\textup{(2)} for the whole list. In either equation the difference between the two sides is regular and zero on every diagonal between remaining letters, by \eqref{eq:moddiag} through the constant term and the induction hypothesis after fusion.

For the equation at zero put $r=t-l>0$. In a remaining variable $w$ the difference is a Laurent polynomial with exponents in $[-t,k]$. For the lower bound write $z=xw$ and scale $w$ to zero. The order is at least $-l$, and extracting $[x^r]$ contributes $w^r$ times the desired $z$-coefficient. Thus the latter has order at least $-l-r=-t$. The two expansions commute, since the internal diagonal gives a power of $x-1$ after removing a power of $w$ and the other diagonal factors are units. The upper bound at infinity is unchanged. For the equation at infinity use the same substitution with $r=k-t\le0$, expanding at $x=\infty$ and scaling $w$ to infinity. This gives $[-l,k-r]=[-l,t]$. In either case the width is at most $2N$, less than the number of zeros at the other remaining letters. Thus both differences vanish, completing the induction.

\subsection{The reconstructed module}

\begin{proof}[Completion of the proof of \cref{thm:modtest}]
If all $T_l$ vanish take the zero module. Otherwise the construction has two steps. We first show that the functions accept states of $V$ as insertions. We then use the functions to decide when two strings of modes on $\bigoplus_l T_l$ represent the same vector. Only the final computation of a basis will need the $T_l$ to be finite dimensional.

\emph{Inserting states of $V$.}
Divide the space of formal words by the homogeneous combinations whose insertions into every $F_{kl}$ vanish against arbitrary outside letters. Disjoint extractions show that they also vanish against outside words, so all products are well defined on the quotient. This is a vertex algebra by the construction in \ref{app:ope}. Indeed \cref{lem:moddetect} kills negative weights, omission of the vacuum gives creation and translation, and \eqref{eq:localresrule} at three colliding positions gives Jacobi. The vacuum is nonzero by the empty functions.

By \eqref{eq:modrels} and \cref{lem:moddetect} all defining relations of $V$ vanish. The presentation therefore gives a homomorphism from $V$ onto this vertex algebra. All insertions now depend only on the states in $V$.

\emph{Evaluating strings.}
Freely apply strings of modes of homogeneous states of $V$ to the $T_l$, with multilinearity. A string on $T_l$ has level $l$ plus the sum of its mode degrees. Its evaluation in $T_k$ is the coefficient of $\prod_i z_i^{-m_i-1}$ in $F_{kl}$ applied to the starting vector, for mode indices $m_i$ in the order of the string, with the outermost variable largest. By homogeneity only level $k$ contributes. Use the quotient rule
\[
   u=0\quad\Longleftrightarrow\quad
   \text{every further string on $u$ evaluates to zero in every $T_k$.}
\]
Here the further string may be empty. The subspace divided out is graded and stable under all modes by construction.

A string of negative level represents zero. In any evaluation scale its positions to zero together, keeping the further positions fixed. Its normalized coefficient would have degree less than $-l$, impossible by \cref{lem:modcluster}\textup{(2)}. Indeed expanding the inverse differences as geometric series first in the common scale and then in the relative positions gives the ordered expansion. This proves lower truncation.

To check module Jacobi insert two fields at $x,y$ between the original string and the further string. Take the prescribed coefficients in the other positions, from the largest inwards for the outer group and from the smallest outwards for the inner group. Each extraction then involves only finite sums and leaves possible denominator factors $x,y,x-y$. Apply \eqref{eq:localresrule} after multiplying by $x^m y^n(x-y)^r$. The two orders of the fields give the two products, and \eqref{eq:insert} at $x=y$ gives the iterate. Thus Jacobi holds in every evaluation. The vacuum acts as the identity, so we have a graded weak module.

The $T_l$ inject by empty evaluation. The first line of \eqref{eq:modends} at the innermost letter in any evaluation gives \eqref{eq:truncmode} when both levels are in $0,\ldots,N$. These spaces exhaust the indicated levels by \cref{lem:pathwords}\textup{(1)}, since every string starting and ending in this range is a sum of paths staying there.

By the quotient rule every nonzero graded submodule meets the indicated levels. Conversely, in any module with this property generated by the given spaces, \eqref{eq:modrec} forces all evaluations. A nonzero homogeneous vector generates a submodule meeting the truncation and so has a nonzero evaluation after further modes. This gives exactly the same quotient, proving uniqueness.

\emph{One matrix for level $s$.}
Now suppose the $T_l$ are finite dimensional and fix their bases. For $s\ge0$ form a block matrix
\[
              E_s=\big(\operatorname{ev}_{T_k}(Q P v)\big)_{Q,(P,v)} .
\]
A column is a string $P$ of positive-degree modes of letters on a basis vector $v\in T_l$, ending at $s$. A row block is a string $Q$ of negative-degree modes of letters, starting at $s$ and stopping as soon as it reaches a level $k\in[0,N]$. Allow the empty string in either role when the starting level already equals the required output level. The total increase is at most $s$ and the total decrease at most $s$. Both lists are finite since a letter and a degree determine the mode.

The columns span level $s$ by \cref{lem:pathwords}\textup{(1)}. In an ordered string the lowering and level-preserving modes act first, within the given truncation. The row blocks separate this level by the same ordering. Indeed any further string ending in the truncation can first be ordered, and in each surviving term the lowering modes must reach the truncation before any raising mode acts. Thus the relations among the proposed vectors are exactly $\ker E_s$. Independent columns give a basis. For any mode product compute the same row evaluations at its output level and solve in that basis. The entries and the linear algebra use only the field of the input.
\end{proof}


\section{Vanishing for the elliptic residue presentation}\label{sec:nodevanishing}

In \cite[Theorem 14.2]{VEH1} the nodal specialization of the elliptic complex is related to the first Hochschild homology of Zhu's algebra under the hypothesis of classical freeness. For nontrivial regular VOAs of CFT type we use translation and scaling to exclude the vacuum module and its integral shifts from the simple summands at the zero branch. This rules out a residue eigenvalue only if all labels with that lowest weight have been excluded. In particular we obtain vanishing at the node and on every smooth fiber for holomorphic and lattice VOAs. A restriction on the residues of a graded connection gives further cases of vanishing on smooth curves. The base change result in \cref{prop:smoothfree} applies to every $C_2$-cofinite VOA of CFT type with a finitely generated weak module at the fixed point. For regular VOAs of CFT type we compute the cokernel in every smooth or nodal fiber by tracing intertwining operators. The main finiteness proof does not use this appendix.

\subsection{The image of the residue map and inner derivations}\label{sec:inner}

We use the notation of \cref{sec:traces}. To specialize a functional defined on the image of $d_1$ we first split this image. The argument works for arbitrary regular VOAs of CFT type.

\begin{lemma}\label[lemma]{lem:splitimage}
Let $V$ be any regular VOA of CFT type and $M$ a finitely generated weak module. Write $A_*=A_{(E_4-1,E_6-1)}$ and put $d_M=\sum_i\dim\mathcal I_{Mi}^i$. There are $b_1,\ldots,b_{d_M}\in M$ such that over $A_*$,
\begin{equation}\label{eq:d1image}
             A_*\otimes M=\bigoplus_{j=1}^{d_M}A_* b_j\oplus\im d_1 .
\end{equation}
Both $\im d_1$ and the cokernel are free. In particular the kernel of $d_1$ commutes with arbitrary base change from $A_*$. For $M=V$ one has $d_V=d$, the number of simple modules, and one can take $b_1=\vac$.
\end{lemma}

\begin{proof}
By complete reducibility $M$ is a finite direct sum of simples, so take it simple. Write $D_i=M^i(0)$ for the top level. As the nodal kernels are $\C+J$, the dual of the nodal cokernel is the subspace of $\cR_{0,0}(M)$ annihilating $a\{1\}M$ for all $a\in V$. On the summand with labels $i,j$ of \eqref{eq:regular}, use \eqref{eq:Qtranspose} with $F=w^{\wt a-1}$. The condition on $D_i\otimes D_j^*=\operatorname{Hom}(D_j,D_i)$ is precisely to intertwine the zero modes. These give the full action of $A(V)\simeq\bigoplus_i\End D_i$ by \cite[Section 2.2]{Zhu}. Hence only $i=j$ contributes, with the identity on $D_i$. The resulting functionals are the traces on the tops of the intertwining operators of types $\binom{M^i}{M\,M^i}$.

Each trace lifts to $R=\C[[q]]$. For such an operator $\mathcal Y$ let $o_{\mathcal Y}(b)$ preserve the level, that is, take the coefficient of $z^{-\wt b}$ in $\mathcal Y(b,z)$ for homogeneous $b$. Use
\[
         \sum_{k\ge0}q^k\,\tr_{M^i(k)}o_{\mathcal Y}(b).
\]
This kills $\im d_1$ by the proof of \eqref{eq:qward}. In \eqref{eq:han} use the intertwining Jacobi identity and replace $A_{-j}(b)$ by the coefficient of $z^{j-\wt b}$ in $\mathcal Y(b,z)$. The level differences are integral even for nonintegral $\wt b$, so the same cyclicity and truncation argument applies.

Choose the $b_j$ to give a basis of the nodal cokernel. For $M=V$ the vacuum survives every top trace. The cokernel is finite by \cref{prop:finiteA}, so these elements generate locally by Nakayama's lemma. Their matrix against the lifted traces of bases of the $\mathcal I_{Mi}^i$ is invertible over $R$ by its constant term. Since $A_*\hookrightarrow R$, this proves independence over $A_*$. Completing the $b_j$ to a vector space basis of $M$ and projecting along their span in \eqref{eq:d1image} gives a free basis of the image. The surjection onto the image therefore splits as well.
\end{proof}

The next proof of the inner derivation theorem in the self-contragredient case uses the extraction in \cref{lem:extract}, following \cite[Section 3]{Han}. To recover the implementing vector we project to the vacuum label by \eqref{eq:ptrans}.

\begin{proposition}[Han {\cite[Theorem 1.1]{Han}}, self-contragredient case]\label[proposition]{prop:han}
For a strongly rational VOA $V$, every derivation $D_0$ of $V$ satisfying $D_0\omega=0$ equals $v_0$ for some $v\in V_1$.
\end{proposition}

\begin{proof}
The derivation commutes with the Virasoro operators. By \eqref{eq:traceder} and cyclicity,
\[
       \tau_q\big(D_0\,o(a\{f\}b)\big)=U_q(D_0a,f,b).
\]

Thus on $\im d_1$ the functional $\tau_q(D_0\,o(\cdot))$ has values in the domain of $\mathfrak e$. Extract there and extend by zero on the first summand of \eqref{eq:d1image}. This factors through specialization to give $\lambda\in V^*$ with
\begin{equation}\label{eq:hanlambda}
 \lambda(a\{f\}b)=U(D_0 a,f,b)
                       \qquad(f\in\C+J).
\end{equation}

For $f\in J$ this is the hypothesis of \cref{cor:loglift}\textup{(2)} with $M=W=V$, $p=\lambda$ and $r=s=0$. It gives $D_0=v_0$ with $v\in V_1$.
\end{proof}

\begin{corollary}\label[corollary]{cor:allinner}
Let $V$ be a nontrivial strongly rational VOA. Every linear map $\delta:V\to V$ satisfying \eqref{eq:sderV} is $v_0$ for some $v\in V$, without any assumption on its degree.
\end{corollary}

\begin{proof}
The section $a\mapsto a+\e\delta a$ into the trivial extension preserves the singular products. By \cref{lem:section} it is a homomorphism. Thus $\delta$ and all its components $\delta_d$ shifting weights by $d$ are vertex algebra derivations. For $d\ne0$ use \cref{lem:zeromode}(2). Only finitely many such components contribute, since $-d\,\delta_d=(\delta_d\omega)_1$. For $d=0$ we get $(\delta_0\omega)_0=(\delta_0\omega)_1=0$, so $\delta_0\omega=0$ by \cref{lem:zeromode}(1) and \cref{prop:han} applies.
\end{proof}

\subsection{A logarithmic connection}

For the connection we use $B=V$ and allow any VOA $V$ of CFT type and weak $V$-module $M$ at the fixed point. We take $e=\omega$, so $e[0]=S$. We keep $e$ unshifted by a multiple of the vacuum. This fixes the scalar in the connection and thus the origin for its eigenvalues.

Let $\theta=q\,d/dq$ at fixed logarithmic coordinates. For chains with $p=0,1,2$ moving points at $x_1,\ldots,x_p$ and one fixed point at $0$ use the operation
\begin{equation}\label{eq:conn}
 \nabla=\theta-\omega\{k\}_{\rm fixed}
     +\sum_{i=1}^p\left(
       \partial_{x_i}\circ k(x_i)
       -\sum_{j\ge1}(\partial^{(j)}k)(x_i)e[j]^{(i)}
     \right).
\end{equation}
Here $k$ is as in \eqref{eq:k}, the derivative in the composition acts on the product with the kernel, and the superscript $(i)$ indicates the state at the $i$-th point. This is the logarithmic-coordinate version of the connection on elliptic residues, cf.\ \cite[(5.41)--(5.42)]{VEH2}. We verify its properties on the quotient before passing to cycles.

\begin{lemma}\label[lemma]{lem:conn}
Over the polynomial ring $A[E_2]$ of quasimodular forms, formula \eqref{eq:conn} defines connections for $\theta$ on $\cC(V;M)$ and $A\otimes M$ after scalar extension, commuting with $d_1$. They give connections over $R=\C[[q]]$ by Fourier expansion and induce linear operators $\nabla_*$ on the corresponding fibers at $q=0$.
\end{lemma}

\begin{proof}
First use the kernels in $\cF_p$ prior to base change. For each elliptic kernel $F$ the combination $\theta F+\sum_i k(x_i)\partial_{x_i}F$ is elliptic. Indeed differentiating the periodicity under $x_i\mapsto x_i+2\pi i\tau$ produces an extra $-\partial_{x_i}F$ in the transform of $\theta F$. This cancels the change in $k$ by $1$. All the positive derivatives of $k$ are elliptic. The resulting kernels have poles only at the original divisors of the presentation. Their iterated Laurent coefficients there and at the origin are in $A[E_2]$ by \eqref{eq:k}--\eqref{eq:KP} and the Ramanujan identities. The partial fraction test of \eqref{eq:kernelparts} therefore applies over $A[E_2]$ in both one and two variables. This proves that \eqref{eq:conn} is defined on one-variable chains by the free basis $1,P_l$ and the Leibniz rule, and that the images of two-variable kernels give permitted relations.

For the commutations, first use $\theta$ minus the sum of the actions of $e$ with kernel $k$ at all inputs, as in \cref{lem:chainact}, temporarily allowing nonelliptic coefficients. This operation commutes with the three fusion residues of \eqref{eq:d2} and with $d_1$, by the same local commutator formula. It commutes with $D_i=S^{(i)}+\partial_{x_i}$ by the translation formula. Here the letter $D_i$ denotes a differential operator only in this proof. To obtain \eqref{eq:conn}, add $\sum_i D_i\circ k(x_i)$, using $e[0]=S$.

In a collision of a moving point with the fixed point the correction at the moving point gives a total derivative inside the residue. The spectator corrections pass through unchanged. In the collision of $x$ with $y$ put $z=x-y$. The $x$-correction again gives a total $z$-derivative. For the $y$-correction the derivative at fixed $x$ is $\partial_y-\partial_z$ in the new variables. Integration by parts moves the second term onto $Y[a,z]$, giving $Y[Sa,z]$. Together with the term acting by $S$ on the second state this gives $S$ on the fused state. The remaining derivative is precisely the correction at the surviving point. Thus the full operation commutes with $d_1,d_2$. Finally $[\nabla,D_i]=-D_i\circ k'(x_i)$, and $k'$ is elliptic. This proves preservation of the translation relations. The Leibniz rule and $\theta(q)=q$ give the last assertion.
\end{proof}

For the vacuum insertion, compare \cite[Corollary 4.3 and Theorem 5.3]{SYZell} on projectivity away from the discriminant in the quasi-lisse case and support of torsion at the origin in the rational $C_2$-cofinite case. For conformal blocks with a charge parameter see \cite[Theorem 1.1]{AvELell}. For ordinary modules over admissible simple affine VOAs, \cite[Theorem A]{ALell} gives vector bundles of coinvariants on the compactified genus-one moduli spaces with any positive number of markings. Here we work over the Weierstrass base with one module and also consider the kernel on the quotient by the two-variable and translation relations.

\begin{proposition}\label[proposition]{prop:smoothfree}
Let $V$ be a $C_2$-cofinite VOA of CFT type and let $M$ be a finitely generated weak $V$-module. Over $A[\Delta^{-1}]$, $\Delta=(E_4^3-E_6^2)/1728$, the kernel and cokernel of
\[
                 d_1:\cC(V;M)\longrightarrow A\otimes M
\]
are finite graded free modules. Both commute with arbitrary base change on this open set. In particular the two dimensions in every smooth elliptic fiber are their respective generic ranks. If $V$ is regular, the dimension of the cokernel is $\sum_i\dim\mathcal I_{Mi}^i$ in every smooth or nodal fiber.

More generally, under the assumptions of \cref{prop:poissoncusp} with $\dim\operatorname{HP}_0(R_V,R_M)<\infty$, the cokernel is finite graded free over $A[\Delta^{-1}]$. Both kernel and cokernel commute with arbitrary base change there. We make no finiteness assertion for the kernel under this weaker hypothesis.
\end{proposition}

\begin{proof}
Take either finite graded module over $A$ in \cref{prop:finiteA}, or just the cokernel in \cref{prop:poissoncusp}. Scalar extension to $A[E_2]$ is flat. On the extended module apply \eqref{eq:conn} to sections over $A$ and set $E_2=0$ in the result. By the Ramanujan identities we obtain a connection for
\[
             -\tfrac13 E_6\partial_{E_4}
                     -\tfrac12 E_4^2\partial_{E_6}.
\]
The grading gives one for $4E_4\partial_{E_4}+6E_6\partial_{E_6}$. Their determinant is $2(E_4^3-E_6^2)$, so after inverting $\Delta$ we have connections for both partial derivatives.

In a finite presentation with matrix $P$ over this localization, each partial derivative satisfies $\partial P=UP+PW$ for some matrices $U,W$. Indeed lift the connection to the free module on the generators. It preserves the relations, which gives the formula column by column. The ideal generated by minors of any fixed size is therefore stable under both derivatives. Every nonzero such ideal contains a nonzero polynomial and then, by repeated differentiation, a nonzero constant. Thus the matrix has locally constant rank and the module is locally free.

For graded freeness take the double dual over $A$ of the original finite graded module. This agrees with it after inverting $\Delta$ by local freeness. Call it $D$. Dualizing a finite free presentation of the dual writes $D$ as the kernel of a map between graded free modules. Hence $D/E_4D$ embeds in a free $\C[E_6]$-module, since the image of that map is $E_4$-torsion-free. Lift a homogeneous basis of $D/A_+D$. These lifts generate by induction in degree. They are independent modulo $E_4$ since one can cancel any common power of $E_6$ in a relation there and then reduce modulo $E_6$. The same argument with $E_4$ gives independence over $A$. Finally, over $A[\Delta^{-1}]$ the cokernel of $d_1$ being projective, the image is a direct summand of the free target. The surjection onto the image therefore splits as well, proving base change.

For regular $V$ the rank of the cokernel follows from \cref{lem:splitimage}. All nonzero points of $\Delta=0$ are obtained from $(1,1)$ by scaling with weights $4,6$, so the nodal assertion follows by the grading.
\end{proof}

For now $V$ is regular of CFT type and the fixed module $M$ is as in \cref{lem:splitimage}.

At the node put
\[
 g(w)=-k_*(\log w)=\phi(w)-\tfrac12=\tfrac12-(1-\phi(w)),
 \qquad \partial=w\partial_w.
\]
On a chain with one moving input we have
\begin{equation}\label{eq:resconn}
 \nabla_*(a,f,b)=
        (a,f,\omega\{g\}b)
       +\sum_{j\ge1}(e[j]a,f\,\partial^{(j)}g,b)
       -(a,\partial(gf),b).
\end{equation}
This is $\mathsf L_g(e)$ of \eqref{eq:action1} minus the translation expression \eqref{eq:partial} with kernel $gf$. That expression need not separately be a relation on the full presentation, since $gf$ need not be a kernel there. It is a relation on the restricted chains with $f\in J_r$.

\subsection{Restriction to the two branches}

We first show that restriction loses no class. This will allow us to use the weak modules of \cref{prop:weak} without keeping track of the orders at which a functional is defined.

\begin{lemma}\label[lemma]{lem:jetinject}
Let $V$ be regular of CFT type, with $B=V$ and $M$ a finitely generated weak module. Every transition map on the $\mathcal E_{r,s}$ is injective. So is restriction
\[
            \cH_{\rm node}(V;M)^*\longrightarrow\mathcal E_{0,0}.
\]
\end{lemma}

\begin{proof}
By additivity take $M$ simple. Write $D_i=M^i(0)$ and use the notation of \cref{lem:regular}. A functional $\ell$ vanishing on kernels in $J_{r,s}$ satisfies
\begin{equation}\label{eq:jetregular}
          \ell(a,f,\cdot)\in\cR_{r,s}(M)
\end{equation}
for each allowed $f$. Indeed in \eqref{eq:d2} use $f(w)p(v)$ with $p\in J_{r,s}$. The last two terms vanish under $\ell$ since the logarithmic derivatives of $f$ are regular at both ends.

\emph{Removing one Taylor coefficient.}
It suffices to consider a transition increasing one of the two orders by one. If the new class vanishes, subtract an exact functional so that $\ell$ vanishes on the new kernels $J_{r,s}$. For an increase at zero put $j=r$, and for one at infinity put $j=-s$. Let $[f]_j$ denote the coefficient of $w^j$ at the chosen end. Thus on the old kernels
\[
                       \ell(a,f,b)=[f]_j\,P(a,b).
\]
Fix a rational function $g$, regular off $1$, equal to $1$ through order $|j|$ at the chosen end and vanishing to order at least $r+s+1$ at the other. Interpolate in $\phi$ as in \cref{prop:weak}. For every old kernel $h$ use
\[
                         F(w,v)=v^j g(v)h(w/v)
\]
in \eqref{eq:d2}. In $w$ and jointly it has the old orders. In $v$ alone it vanishes to order at least $r+s+1$ at both ends, so the second residue drops out. In the first residue the coefficient of $w^j$ cancels $v^j$. In the diagonal term use the constant coefficient $1$ of $g$ at the chosen end. This gives
\begin{equation}\label{eq:jetstep}
              P(a\{h\}u,\cdot)=[h]_j\,P(a,\cdot)\,u\{g\}.
\end{equation}

Taking $h\in J_{r,s}$ gives $P(\cdot,b)\in\cR_{r,s}(V)$. By translation $P(Sa,b)=-jP(a,b)$. In \eqref{eq:regular} with $M=V$ the only pair of levels $k,l$ with $k-l=j$ is $(r,0)$ or $(0,s)$, respectively. Thus $P(a,\cdot)$ depends linearly on the tuple of matrices $A_j(a):M^i(k)\to M^i(l)$, one per label $i$. These matrices can be prescribed independently on all labels by the observation after \cref{lem:regular}.

Take $[h]_j=1$. By \eqref{eq:Qtranspose} and the chosen expansion of $g$, the two matrix tuples transform as follows.
\[
\begin{array}{c|cc}
  &0&\infty\\ \hline
 A_j(a\{h\}u)&-o(u)A_j(a)&A_j(a)o(u)\\
 P(a\{h\}u,\cdot)&-o(u)P(a,\cdot)&P(a,\cdot)o(u)
\end{array}
\]
For the first row use $h$ on levels $(r,0)$ or $(0,s)$. For the second use \eqref{eq:jetregular} and \eqref{eq:jetstep}.

By the same surjectivity we can choose $o(u)$ to be the identity on all tops and zero on the positive levels through $|j|$. The table then shows that the chosen factor of $P(a,\cdot)$ has level zero. Varying the top matrices freely shows that the map from $A_j(a)$ to $P(a,\cdot)$ is linear over $\bigoplus_i\End D_i$ on the indicated side. On one block a left-linear map from $\operatorname{Hom}(X,D_i)$ to $\operatorname{Hom}(Y,D_i)$ is composition on the right by a map $Y\to X$, and likewise with left and right exchanged. Taking the other levels and intertwining spaces in \eqref{eq:regular} as multiplicities, we obtain
\[
           P(a,\cdot)=-A_r(a)p\quad\text{or}\quad
           P(a,\cdot)=p A_{-s}(a)
                      \qquad\text{for some }p\in\cR_{r,s}(M).
\]
The sign in the first case is absorbed in $p$. Thus $\ell=p\,d_1$ by \eqref{eq:Qtranspose} on the old kernels.

\emph{The constant term.}
For a functional on the full presentation restricting to zero in $\mathcal E_{0,0}$, subtract an exact functional so that it vanishes on $J$. By \eqref{eq:jetregular},
\[
       \Psi(a)=\ell(a,1,\cdot)\in\cR_{0,0}(M)
              =\bigoplus_{i,k}\mathcal I_{Mi}^k\otimes\operatorname{Hom}(D_k,D_i).
\]
This is an $A(V)$-bimodule by matrix multiplication. We get the Leibniz rule directly from \eqref{eq:d2} with the nodal kernel
\[
         Z+\tfrac12=\phi(w/v)-\phi(w)+\phi(v).
\]
Taking the constant at zero in the remaining variable leaves, in order, $\phi(v)$, $1-\phi(w)$ and $\phi(w/v)$. Indeed these are the limits at $w=0$, $v=0$ and $v=0$ with $w/v$ fixed, respectively. By \eqref{eq:Qtranspose}, precomposition by $u\{\phi\}$ is right multiplication by $[u]$ and by $a\{1-\phi\}$ is minus left multiplication by $[a]$. The diagonal gives Zhu's product $a*u=a\{\phi\}u$. Hence
\[
                 \Psi(a*u)=\Psi(a)[u]+[a]\Psi(u).
\]
Also $\Psi(Sa)=0$ by translation and $[Sa]=0$. Thus $\Psi$ vanishes on $(Sa)*u=a\circ u$, where the equality follows from $-w\phi'(w)=\gamma(w)$. This proves that $\Psi$ descends to a derivation on $A(V)$. It is inner since $A(V)$ is a direct sum of matrix algebras. Explicitly for the separability element $\sum_l x_l\otimes y_l$, given on each block of size $n$ by $n^{-1}\sum_{a,b}E_{ab}\otimes E_{ba}$, take $p=-\sum_l x_l\Psi(y_l)$. Then $\Psi(a)=pa-ap$ by the two identities $\sum_l x_ly_l=1$ and $\sum_l ax_l\otimes y_l=\sum_l x_l\otimes y_la$. Thus $\ell=p\,d_1$ also in this case.
\end{proof}

\subsection{The eigenvalues at the node}

\begin{proposition}\label[proposition]{prop:resspec}
Let $V$ be regular of CFT type and $M$ a finitely generated weak module. Restriction embeds
\[
                \cH_{\rm node}(V;M)^*\ \lhook\joinrel\longrightarrow\
                           \mathcal E^{\rm node}.
\]
The image lies on the top levels of the simple summands at both branches, and the actions of $a^{\rm left}_{m-1}$ and $R_{m-1}(a)$ agree on the image for $a\in V_m$. The transpose of $\nabla_*$ corresponds to $L(0)$ at zero. Thus $\nabla_*$ is semisimple with eigenvalues among $h_0,\ldots,h_{d-1}$.
\end{proposition}

\begin{proof}
By \cref{lem:jetinject} all restrictions are injective, so we may pass directly from orders $(0,0)$ to the limit over both orders. The source is finite-dimensional by \cref{prop:finiteA,lem:splitimage}. In the first branch all modes of negative degree kill the image by \eqref{eq:branchnode} and \cref{lem:chainact}. By regularity the common kernel of these modes is the sum of the top levels, as proved in \cref{lem:regular} for $r=0$. At infinity use \eqref{eq:rightleft}. Each term of a mode of negative degree there uses a right mode of positive degree, again acting by zero. By \eqref{eq:actexact} with kernel $1$, the two actions with exponent zero in \eqref{eq:branchnode} agree.

On the restricted chains \eqref{eq:resconn} acts modulo translation by $\tfrac12\mathsf L_1(\omega)-\mathsf L_{1-\phi}(\omega)$. The transpose of the first term acts by zero on restrictions from the full presentation by \eqref{eq:actexact}. The second with its sign acts by $L(0)$, since $1-\phi=1+O(w)$ at zero and vanishes at infinity. This gives the assertions about the residue.
\end{proof}


\subsection{Excluding the vacuum and its shifts}

For a regular VOA $V$ of CFT type put
\[
  \mathcal J_{\rm sh}(V)=\{i\mid M^i\simeq V^{(u)}
     \text{ for some }u\in V_1\text{ with }u_0
        \text{ semisimple and integral on }V\}.
\]
Here $N^{(u)}$ has fields $Y_N(\Delta(u,z)a,z)$ as in the proof of \cref{prop:regreduction}. We include $u=0$. We shall allow $L(1)u\ne0$.

\begin{theorem}\label{lem:restrictedexact}
Let $V$ be a nontrivial regular VOA of CFT type and $M$ a finitely generated weak module at the fixed point. As a module at zero, $\mathcal E^{\rm node}$ has no simple summand with label in $\mathcal J_{\rm sh}(V)$. In particular the spectrum of $\nabla_*$ on $\cH_{\rm node}(V;M)$ is contained in
\[
                        \{h_i\mid i\notin\mathcal J_{\rm sh}(V)\}.
\]
\end{theorem}

\begin{proof}
By regularity and additivity we may take $M$ simple. If a shifted vacuum occurs at zero, we undo its shift and choose a class on the vacuum line. We then make this class covariant under translation and scaling. Subtracting the two identities isolates the grading operator $H^{\prime}_M$ at the fixed point, which will force exactness after increasing the order at infinity.

First we check that undoing the shift preserves the orders defining the restricted chains, even when $u_0$ has unbounded eigenvalues.

\emph{Changing the grading.}
Write $u_1u=\kappa\vac$ and $L(1)u=\eta\vac$. Then $u_0u=0$ by skew symmetry. The formula of Li \cite[(2.4)]{LiPseudo} gives
\[
 \Delta(u,w)Y(a,z)=Y(\Delta(u,w+z)a,z)\Delta(u,w),\qquad
 \Delta(u,w)\omega=\omega+w^{-1}u+
                         \tfrac12(\kappa+\eta)w^{-2}\vac.
\]
Here the identities are expanded in nonnegative powers of $z$ in the coefficients of the transformed state. For the first formula use the mode commutator with
$u_0\log w+\sum_{j\ge1}(-1)^{j-1}u_jw^{-j}/j$.
Its action on the state in the field is the same expression at $w+z$, by Taylor expansion of $\log w$. Exponentiation is valid since these nonnegative modes commute, the positive ones lower weight, and $u_0$ has integral spectrum. The second identity follows from $u_1\omega=u$, $u_2\omega=-\eta\vac$. Inserting the first formula in the Jacobi identity gives the weak module $N^{(u)}$, with inverse change given by $-u$. In particular simplicity is preserved. These calculations also apply to right modules by the opposite Jacobi identity.

Put
\[
     \omega'=\omega+Tu,\quad H'=H-u_0,\quad
     S'=T+H',\quad D=\Delta(u,1).
\]
On $V$ and $M$ the grading by $H'$ is bounded below and semisimple, since it is the ordinary grading of the simple module twisted by $-u$, up to a constant. It is integral on $V$ and real on $M$. Indeed the additive constant is real by applying the same observation to $\vac$ in $V^{(-u)}$. The zero and first modes of $\omega'$ are $T,H'$. For the bracket fields associated to $H'$,
\begin{equation}\label{eq:flowgrad}
 D Y'[a,x]b=Y[Da,x]Db,\qquad
 \Delta(u,w)w^{H'}=w^H D.
\end{equation}
Indeed the second equality follows by moving the positive modes past the grading operator, and the first follows by taking $z=e^x-1$, $w=1$ in the field identity. Here $D$ on $M$ is the exponential of the positive modes alone. Thus applying $D$ at every input identifies the presentations without changing any multiplicative kernel. It intertwines the actions \eqref{eq:action1}. By the second identity in \eqref{eq:flowgrad}, in ordinary modes the new actions at the branches are the old ones twisted by $u$.

\emph{Choice of a class.}
Suppose a copy of $V^{(-u)}$ occurs at zero. After the change it is a vacuum copy. In the new presentation we can choose a nonzero class $\ell$ with
\begin{equation}\label{eq:flowXE}
          \ell L_X=0,\qquad \ell L_E=h\ell
\end{equation}
for some $h$, where $X=\omega'(1)$ and $E=\omega'(w)$ in ordinary coordinates. Indeed the space of vacuum vectors at zero is stable under all the original modes at infinity. By regularity and \eqref{eq:rightleft} it contains a nonzero vector on a simple top there. On the left, $X,E$ act by zero on vacuum vectors. On the right, $D\omega'=\omega+Su-(\kappa-\eta)\vac/2$. Thus the multiplicative kernel $w^{-1}$ gives only right modes raising weight on the original module, which kill the dual top. The constant kernel acts there by a scalar, since the term $Su$ contributes zero. This proves \eqref{eq:flowXE} by \eqref{eq:branchnode}. Use the same letter $\ell$ for a representative. The two displayed equalities hold modulo exact functionals. Choose primitives on restricted chains so that
\begin{equation}\label{eq:flowprimitives}
      \ell L_X=d\lambda,\qquad
      \ell L_E=h\ell+d\Lambda_E .
\end{equation}
Choose common orders $r,s$ large enough for these identities on restricted chains and keep $s$ fixed.

\emph{The coefficient module.}
In the notation of \cref{lem:regular} keep $s$ fixed and let $r$ range over all sufficiently large orders. As in \cref{sec:nodal-der}, $\ker d$ consists of the $p\in M^*$ for which $p\,d_1$ vanishes at some such order. Identify it with
\[
 U=\bigoplus_{i,j}\mathcal I_{Mi}^j\otimes (M^i)^{(u)}
                     \otimes\bigoplus_{l=0}^s M^j(l)^* .
\]
The map $Q$ is \eqref{eq:Qdef} with $D$ applied to the fixed input. This follows from \eqref{eq:flowgrad} and \eqref{eq:regular} before the change of grading. For $a$ of $H'$-weight $m$ take $\alpha=a(F)$ with $F$ regular off $1$ in the affine line and $F(w)=O(w^{m-2-s})$ at infinity. \Cref{eq:Qtranspose,eq:flowgrad} give
\[
    -Q_v\alpha=Q_{a\langle F\rangle v},\qquad
    -Q_v T_M=Q_{T_*v},\qquad T_*=T_U+N .
\]
In the first equality the infinity term vanishes by the bound on the unchanged multiplicative kernel. In the second, $T_U$ is Virasoro translation on the twisted first factors and $N$ acts on the dual factors by minus the right contribution for $X$. This lowers their original level by one. In particular $N$ is nilpotent and commutes with the $V$-action.

\emph{Translation.}
Apply \cref{lem:lambdaextension,prop:transgress} with $B=V$ and $\mathfrak p=Q^{-1}$. To clarify the range of this application, the lifts there use just the first equation in \eqref{eq:flowprimitives}, the product relation \eqref{eq:d2}, the current identities and the bounds on the kernels. Increase $r$ so that $m+r\ge0$ for every $H'$-weight of $V$. This makes the starting order in \eqref{eq:liftstep} nonnegative. In \eqref{eq:KXbr}--\eqref{eq:modecancel} replace the output translation $T_W$ by $T_*$, with opposite field $e^{zT_*}Y_U(a,-z)v$. The two identities for $Q$ just proved are exactly the required transposition rules. Thus the resulting map $\delta:V\to U$ preserves the singular products as a derivation with this translation. Its graph in the split extension by $U$ is a homomorphism by \cref{lem:section}, applied with the original conformal vector of $V$. By \cref{thm:reglift} the derivation is inner. The proof of that theorem in \ref{sec:coeff} is independent of this appendix. Changing $\lambda$ by the negative of the corresponding $Q_v$ therefore gives
\begin{equation}\label{eq:Xcov}
             \Lambda_\alpha T_M=\lambda\alpha+\Lambda_{\alpha'} .
\end{equation}
The lifts still agree with $\ell$ on symbols of a common sufficiently high order at zero.

\emph{Scaling.}
Write $S'_M=T_M+H'_M$. For $E=\omega'(w)$ use the representative
\begin{equation}\label{eq:XE}
              [E,\alpha]=a\big((m-1)F-wF'\big)
\end{equation}
given by \eqref{eq:currentbr} and \eqref{eq:transrel} on sufficiently restricted chains and by the commutator formula on $M$. With the separate primitive in \eqref{eq:flowprimitives} form
\begin{align}
 Z&=\Lambda_E T_M-\lambda S'_M+(h-1)\lambda,\label{eq:ZX}\\
 A(\alpha)&=\Lambda_E\alpha-\Lambda_\alpha S'_M
                -\Lambda_{[E,\alpha]}+h\Lambda_\alpha .\label{eq:KE}
\end{align}
By \eqref{eq:flowprimitives}, $A$ vanishes on symbols of sufficiently high level. Substituting \eqref{eq:Xcov} gives
\begin{equation}\label{eq:KET}
            Z\alpha-A(\alpha)T_M+A(\alpha')=0 .
\end{equation}
Indeed $\alpha T_M=T_M\alpha+\alpha'$, $S'_M T_M=T_M(S'_M+1)$ and $[E,\alpha]'=[E,\alpha']-\alpha'$. Taking $\alpha$ one level higher shows $Z\in\ker d$. Write $Z=Q_z$.

Now \eqref{eq:KET} is precisely the lifting equation \eqref{eq:normalizedlift} for the zero functional, with primitive $Z$, lift $A$ and every $P_a=0$. The zero primitive gives the same $P_a$. By the change of primitive in \cref{prop:transgress} we have
\[
                 \Res_x e^{xT_*}Y_U(a,-x)z=0\qquad(a\in V).
\]
By the \hyperlink{proof-shiftker}{translation formula} after \cref{prop:vacext}, write $z=T_*v+v_0$ with $T_Uv_0=0$.

Add $Q_v$ to $\Lambda_E$. Since $Q_vT_M=-Q_{T_*v}$, this replaces $Z$ in \eqref{eq:ZX} by $Q_{v_0}$. Now $Z\alpha=0$ for all allowed $\alpha$, since $a_i v_0=0$ for $i\ge0$ and $F$ is regular at zero. Uniqueness in \cref{lem:lambdaextension}, this time with zero primitive, gives $A=0$.

\emph{Exactness at the fixed point.}
Subtract \eqref{eq:Xcov} from the scaling identity \eqref{eq:KE}. For $F=(w-1)^l$, $l\le m-2-s$, and $b$ of $H'_M$-weight $j$, the result is
\[
       (j+m-1-l-h)\Lambda_{a,F}(b)=(\Lambda_E-\lambda)(a_l b).
\]
Define $p$ on the weight-$d$ space by $(\Lambda_E-\lambda)/(d-h)$ for $d\ne h$ and by zero at $d=h$. Increase the order at infinity from $s$ to $s'$ so that $j+s'+1>\Re h$ for every $j$. Now every allowed $F$ is a sum of the indicated powers with $l\le m-2-s'$, so $j+m-1-l> \Re h$. Hence $\Lambda_\alpha=p\alpha$ on all these symbols. Restriction gives $\ell=p\,d_1$, a contradiction. This proves the assertion on summands. The spectral assertion follows from \cref{prop:resspec}.
\end{proof}

\subsection{The node and the smooth fibers}

\begin{proposition}\label[proposition]{prop:nodevanish}
Let $V$ be regular of CFT type and suppose that all simple modules are of the form $V^{(u)}$ for $u\in V_1$ with semisimple integral zero mode on $V$. For every finitely generated weak $V$-module $M$ at the fixed point, the first homology of the residue presentation vanishes at the node and on every smooth elliptic curve. The dimension of the cokernel is $\sum_i\dim\mathcal I_{Mi}^i$ throughout. These conclusions hold in particular for holomorphic VOAs and for positive definite even lattice VOAs, including their Heisenberg shifts of CFT type.

For strongly rational holomorphic $V$ and $M=V$ we have an isomorphism
\begin{equation}\label{eq:d1iso}
 d_1:\cC(V)\otimes_A A_* \ \xrightarrow{\ \sim\ }\
      \ker(\varphi_q:A_*\otimes V\longrightarrow A_*) .
\end{equation}

\end{proposition}

\begin{proof}
We first dispose of $V=\C\vac$ at the node, where it suffices to take $M=V$ by additivity. For $f\in\C+J$ use $Z(x,y)f(y)$ with all states the vacuum. At $x=0$ and $x=y$ the last two terms cancel, so the first term, the coefficient of $y^{-1}$ in $Z(x,y)f(y)$, vanishes in the quotient. Taking $f=1$ kills the constant chain, and taking $f=P_2(y)$ kills $P_2(x)$ modulo constants by the expansion of $K(x-y)$. Translation kills all $P_j$ for $j>2$. This calculation also works in the smooth fibers and over $A_*$.

For nontrivial $V$ the nodal assertion follows from \cref{lem:restrictedexact}. In either case the finite kernel over $A_*$ reduces to zero by \cref{prop:finiteA,lem:splitimage}, so vanishes by Nakayama's lemma. Thus its generic rank is zero. Now use \cref{prop:smoothfree} for smooth fibers and the cokernel. In the case of \eqref{eq:d1iso} the image follows from \cref{lem:splitimage}, since we may take $b_1=\vac$, $\varphi_q(\vac)=1$ and $\varphi_q$ takes values in $A_*$ by \eqref{eq:eta}.

The lattice case is raised in \cite[Remark 12.7]{Zuevsky} in connection with a criterion involving Koszul homology. Here we treat the genus-one residue presentation directly. For a lattice $L$, take $u$ in the dual lattice $L^*$, viewed as a Heisenberg state. The operator $\Delta(u,w)$ adds $(x,u)$ to every Heisenberg zero mode $x_0$, so the twisted simple module has momenta $L+u$. These exhaust the simple modules, also after a shift by $T\xi$ with $\xi\in L^*$ preserving CFT type \cite[Theorems 3.1 and 4.1]{DMShift}.
\end{proof}
\subsection{A restriction on the smooth fibers}

For a regular VOA of CFT type and central charge $c$ put
\[
             \Xi=\{12h_i-c/2\mid i\notin\mathcal J_{\rm sh}(V)\}.
\]
Only the distinct values are counted. The shift by $c/2$ will come from the unshifted conformal vector in \eqref{eq:conn}.

\begin{theorem}\label{thm:smoothspec}
Let $V$ be a regular VOA of CFT type, $M$ a simple module of lowest weight $h_M$, and $|\Xi|\le2$. If the first homology of the residue presentation with fixed input $M$ is nonzero at any smooth elliptic curve, then either $\Xi-h_M$ contains an integer or it contains two distinct numbers whose sum is an even integer.

\end{theorem}

\begin{proof}
For $\Xi=\varnothing$ use \cref{prop:nodevanish}. Put $L=\cH(V;M)$ over $A$, and take the finite graded free module $D=L^{**}$ as in \cref{prop:smoothfree}. It is nonzero under the hypothesis. At the maximal ideal of the node, $D$ agrees with $L$ modulo torsion. In fact a finite torsion-free module over $A$ agrees with its double dual in codimension one, by freeness over discrete valuation rings. For a graded module the remaining finite set of points must be fixed by scaling, hence is contained in the origin. By \cref{lem:splitimage} the fiber of $L$ at the node is $\cH_{\rm node}(V;M)$.

We describe the connection on $D$. Let $G$ multiply a homogeneous vector by its total degree. On $L$ the operator
\begin{equation}\label{eq:homconn}
         \mathcal D=\nabla-\tfrac{c}{24}-\tfrac{E_2}{12}G
\end{equation}
takes values over $A$ and increases degree by two. Here \eqref{eq:conn} is applied before scalar extension to $R$. Indeed, for a kernel $f$ of weight $l$, the coefficient of $x^j$ has weight $l+j$. The Ramanujan identities give the $E_2$-term of $\theta f$ as $E_2(l+x\partial_x)f/12$. In $\partial_x(k f)$ the corresponding term is $-E_2(1+x\partial_x)f/12$. The two state actions contribute $E_2/12$ times the sum of the bracket weights, since $e[1]=L[0]$. In the remaining terms replace $\omega$ by the bracket conformal vector $\omega-(c/24)\vac$. Only the fixed residue sees the difference, contributing $c/24$ since $K$ begins with $-x^{-1}$. All terms left have degree increased by two, by homogeneity of the coefficients of $K$. This proves the claim on chains and hence on $L$.

The operator $\mathcal D$ is a connection for $-(E_6/3)\partial_{E_4}-(E_4^2/2)\partial_{E_6}$. It passes to the double dual by the Leibniz rule on pairings, with the same degree increase. Since $12\mathcal D+G$ acts on scalars by a vector field vanishing at $(1,1)$, it induces an endomorphism $N$ of the nodal fiber of $D$. The natural map $L\to D$ respects both operators and is surjective at this point. Thus $N$ is a quotient of $12\nabla_*-c/2$. By \cref{prop:resspec,lem:restrictedexact} it is semisimple with spectrum in $\Xi$.

In a homogeneous basis of $D$, denote the generator degrees by $w$. They lie in $h_M+\Z$ by the grading in \cref{prop:finiteA} and graded duality. The matrix of $N$ has diagonal blocks $w\,\id$. Every other block from degree $w$ to degree $v$ is the value at $(1,1)$ of a matrix of forms of weight $w+2-v$. In particular the only possible increase is by two and the block from $w$ to itself receives no contribution from $\mathcal D$, since $A_2=0$. If there is no increasing block the matrix is triangular, giving an eigenvalue in $h_M+\Z$. Otherwise let $B\ne0$ be a block from $w$ to $w+2$. For a single possible eigenvalue semisimplicity would make $N$ scalar. For $\Xi=\{\alpha,\beta\}$ take the same block of $(N-\alpha)(N-\beta)=0$. The only two-step paths from $w$ to $w+2$ use one diagonal block, since all other changes in degree are at most $-2$ or equal to $2$. Thus the block equation is
\[
                        (2w+2-\alpha-\beta)B=0 .
\]
This proves the assertion.
\end{proof}

\begin{corollary}\label[corollary]{cor:smallvanish}
Suppose $V$ is strongly rational with at most two simple modules, or with three simple modules and nonpointed fusion rules. On every smooth elliptic curve the first homology of the residue presentation with fixed input $V$ vanishes. The dimension of the cokernel of $d_1$ is the number of simple modules.
\end{corollary}

\begin{proof}
The cokernel assertion follows in every rank from \cref{lem:splitimage,prop:smoothfree}. For vanishing it remains to check two and three labels. In both cases under consideration all labels are self-dual. Thus $S^2=1$ and $(ST)^3=1$ for the matrices on one-point functions, giving $(\det T)^6=1$. In particular
\[
                     \sum_i(12h_i-c/2)\in 2\Z .
\]

With two labels write $h$ for the nonvacuum lowest weight. Then $12h-c/2\equiv6h\bmod\Z$, which is nonintegral since the twist has order four or five by \cref{sec:ranktwo}.

For three nonpointed labels the possibilities are Ising and \eqref{eq:seventhfusion}, by the list used in \cref{sec:threebounds}. In the latter case $h$ has order seven modulo $\Z$ and $k\equiv-2h\bmod\Z$ by \cref{lem:threeorders} and nondegeneracy. In the Ising case let $h$ belong to the nontrivial invertible object and $k$ to the remaining one. Double braiding of the two is $e^{-2\pi i h}$, of square one and nontrivial by nondegeneracy, so $h\equiv1/2\bmod\Z$. The determinant of the three loops with all four external labels the noninvertible one gives $3h-8k\in\Z$, as in the proof of \cref{lem:threeorders}. Thus $16k$ is odd.

Put $\alpha=12h-c/2$, $\beta=12k-c/2$. The determinant condition gives
\[
 3\alpha\equiv24h-12k,\qquad
 3\beta\equiv24k-12h,\qquad
 3(\alpha+\beta)\equiv12(h+k)\pmod{\Z}.
\]
In both cases all three right sides are nonintegral. Apply \cref{thm:smoothspec} with $M=V$. Removing any labels in $\mathcal J_{\rm sh}(V)$ only shortens the list.
\end{proof}

This argument concerns the smooth fibers. The passage to $L^{**}$ discards possible torsion at the node.


\section{Derivations and square-zero extensions with module coefficients}\label{sec:coeff}

For \cref{thm:rankintro} it sufficed to split a graded extension by the adjoint module, as proved in \cref{sec:finish}. The proof along curves in \cref{thm:cosfinite} uses the same input. For the smoothness assertion of \cref{thm:family} we need lifting into another algebra, and for the orbit counts of \cref{thm:embedding,thm:varysource} we need innerness of derivations. We therefore treat extensions and derivations with arbitrary module coefficients and allow translation to differ from the Virasoro translation.

The change to the proof of \cref{thm:split} is concentrated in the trace calculation. We will integrate over one period and transform this integral by modular inversion. This replaces extraction of the Eisenstein coefficient. We prove convergence on the submodule $K$ in \eqref{eq:KPcoef}, transform the trace there and only then extend the resulting formal series, after clearing a common denominator. This order avoids any convergence assumption on a trace involving an unknown derivation or extension.

\subsection{Statements and reduction to the conformal grading}

For a weak module $W$ over a VOA $V$ let $H_W=L_W(0)$ and $T_W=L_W(-1)$. First use the opposite intertwining operator $Y^{\rm op}$ of \cref{sec:vacext}. By a derivation into $W$ we mean a linear map satisfying
\begin{equation}\label{eq:moduleder}
 D(Y(a,z)b)=Y_W(a,z)Db+Y^{\rm op}(Da,z)b .
\end{equation}
In particular $D\vac=0$, and applying the identity to $b=\vac$ gives $DT=T_WD$. More generally, for any endomorphism $T_*$ of the vector space $W$ with $[T_*,Y_W(a,z)]=\partial_zY_W(a,z)$, use $e^{zT_*}Y_W(b,-z)Da$ as the second term of \eqref{eq:moduleder}. These are the operations induced on the kernel of any square-zero extension, by skew symmetry. A compatible $\Z$-grading means that $a_j$ has degree $\wt a-j-1$ and $T_*$ has degree one.

\begin{theorem}\label{thm:coeff}
Let $V$ be a strongly rational VOA.
\begin{enumerate}
\item For every weak $V$-module $W$, every derivation \eqref{eq:moduleder}, with the Virasoro translation and without a grading condition, is
\[
                    Da=u^{\rm op}_0 a\qquad(a\in V)
\]
for some $u\in W$. The kernel of $u\mapsto u^{\rm op}_0$ is $T_W W$ plus the span of the images of $\vac$ under module maps $V\to W$.
\item For every weak $V$-module $W$ and any translation $T_*$ as above, every derivation is of the form
\[
                Da=\Res_z e^{zT_*}Y_W(a,-z)u,\qquad u\in W .
\]
For a degree-preserving derivation with a compatible $\Z$-grading, one can take $u$ of degree one.
\item Every square-zero extension of $V$ as a vertex algebra splits. A graded extension admits a graded section, even for a $\Z$-grading unbounded below. In particular $H^2_{1/2}(V,W)=0$ in Huang's cohomology for every grading-restricted $\Z$-graded module with the prescribed compatible translation $T_*$.
\end{enumerate}
\end{theorem}

For grading-restricted coefficients with Virasoro translation, part (1) gives $H^1(V,W)=Z^1(V,W)$ in the notation of Qi \cite[Definitions 2.1 and 2.7]{Qi}, by \cite[Theorem 1.1]{HuangCoh}. For a degree-preserving derivation one takes the component of $u$ of assigned degree one. Qi proves this for $\mathbb N$-graded modules for positive integral simple affine VOAs, Virasoro minimal models and positive definite lattice VOAs, and for conformally graded modules of lowest weight at least $-3$ over Virasoro minimal models \cite[Theorems 6.1 and 6.2]{Qi}. The question for derivations of arbitrary degree is raised in \cite[Section 1]{Qi}. Our right action in (1) is the opposite of the given module action. The conjecture of Huang and Qi \cite[Conjecture 5.7]{HQ} concerns arbitrary bimodules for meromorphic open-string vertex algebras.

We first treat a single irreducible $W$. The case $V=\C\vac$ is immediate. The kernel assertion in (1) follows from \cref{eq:vacext,eq:vactrans} and regularity. The zeroth mode of every state in $W$ gives a derivation by the Jacobi identity in the split extension $V\oplus W$.

If $D$ shifts conformal weights by $d$, \eqref{eq:moduleder} gives
\[
       (D\omega)^{\rm op}_0=0,\qquad
       (D\omega)^{\rm op}_1=DH-H_W D=-dD .
\]
For $d\ne0$ write $D\omega=T_Wu+v$ with $v$ an image of the vacuum. Then $D=u^{\rm op}_0/d$. This works also for nonintegral $d$. It remains to consider the conformal grading and $d=0$, which requires $W$ to have integral weights if $D\ne0$. Every derivation is a sum of its homogeneous components, each satisfying the derivation identity. For each nonzero shift the second displayed identity recovers the component of $D$ from the corresponding component of $D\omega$. Thus only finitely many shifts occur. For arbitrary weak modules, regularity and finite generation of $V$ reduce (1) to simple coefficients. Indeed the images of a finite set of generators belong to a finite sum of simple summands, and then so does the image of every word by \eqref{eq:moduleder}.

For the extension problem we first treat a graded square-zero extension
\[
           0\longrightarrow W\xrightarrow{\iota}B
                     \xrightarrow{\pi} V\longrightarrow 0
\]
with $W$ simple of integral conformal weights and with its conformal grading. The translation on the ideal is $T_W$ since the difference commutes with $H_W$ and has degree one. Assume for this reduction that \textup{(1)} has been proved. For any lift $e$ of $\omega$ in degree two, $T_B-e_0$ induces a derivation into $W$ as in \cref{lem:zeromode}\textup{(3)}. By \textup{(1)}, adding to $e$ the degree-two component of an implementing vector gives $e_0=T_B$. Now $e_1-H_B$ is a derivation by the commutator formula and induces a derivation $V\to W$, since it kills $W$. By \textup{(1)} the latter is $u^{\rm op}_0$ with $u\in W_1$. Replacing $e$ by $e+T_B\iota u$ gives
\begin{equation}\label{eq:coeflift}
                e_0=T_B,\qquad e_1=H_B .
\end{equation}

We will prove (1) in the remaining degree and then prove splitting with \eqref{eq:coeflift}, using the same trace argument. We return to the passage to general $T_*$ and general ideals at the end. In the rest of the argument with a simple module put $M=W'$ and let $h\in\Z$ be the common lowest weight of $M,W$. Neither module is required to have nonnegative weights.

\subsection{The residue spaces with a fixed module insertion}

For a derivation take $B=V$, $\pi=\id$ and $e=\omega$. For the splitting problem take $B,e$ as in \eqref{eq:coeflift}. In the second problem the products with the ideal are given by \eqref{eq:coeffop}.

The grading of the elliptic presentation by bracket weights is still available. In fact $e[0]=T_B+H_B$ and $e[1]$ is $H_B$ plus terms of strictly negative degree, as follows by changing variables in the residues. It is diagonalizable, by lifting each ordinary homogeneous vector to an eigenvector through successively lower degrees. The process stops at the lower bound. The commutator formula with $e[1]$ gives the grading identity, since $e[0]$ gives bracket translation. This grading restricts to the usual bracket grading on $W$ and induces it on $V$. On $M$ use the bracket grading of the module. All the one- and two-variable relations are homogeneous with the conventions of \cref{prop:finiteA}.

By \cref{prop:finiteA}, $\cC(V;M)$ is the sum of a graded free and a finite graded $A$-module, and the cokernel of its $d_1$ is finite. The nodal actions for $\cC(B;M)$ are those of \cref{prop:weak}(2).

Use $\mathcal I$ and $\mathfrak p$ from \eqref{eq:ptrans} for these $M,W$ and $\mathcal B(u,z)b=e^{zT}\mathcal I(b,-z)u$ as in \cref{cor:loglift}. All powers are integral.

\subsection{A trace on a graded submodule}

The two arguments use the pairs $K\subset P$ of graded $A$-modules given by
\begin{equation}\label{eq:KPcoef}
\begin{array}{c|c|c}
 &P&K\\ \hline
 \text{derivation}& A\otimes M&\im d_1\\
 \text{extension}&\cC(B;M)&\ker\big(\cC(B;M)\to\cC(V;M)\big).
\end{array}
\end{equation}
In the second row $K$ is generated by the chains with moving input $\iota u$, since the relations lift. In the first row $D$ preserves ordinary conformal weights. For $u\in W$, $b\in M$ define
\begin{align}
 \Phi(u,b;w,\tau)&=
 \tr_V\!\left(\mathcal I(b,1)Y^{\rm op}(w^{H_W}u,w)
                           q^{H-c/24}\right),\label{eq:phicoef}\\
 \mathcal T(u,f,b;\tau)&=
       \operatorname{CT}_{w} f(\log w,\tau)\Phi(u,b;w,\tau),
                  \qquad |q|<|w|<1 .\label{eq:tcoef}
\end{align}
We use $\operatorname{CT}$ for the constant Laurent coefficient. The same kernel $f$ is written as a function of $w$ when no confusion is possible.

\begin{lemma}\label[lemma]{lem:tracecoef}
There are $A$-linear maps from $K$ to the holomorphic functions on $\HH$ given by
\begin{align*}
   a\{f\}b&\longmapsto \mathcal T(Da,f,b;\tau)
                   &&\text{in the derivation problem},\\
   (\iota u,f,b)&\longmapsto \mathcal T(u,f,b;\tau)
                   &&\text{in the extension problem}.
\end{align*}
\end{lemma}

\begin{proof}
Formally in $q$ both maps are restrictions of linear maps on $P$, by \cref{lem:mixtrace}. Multiply the normalized traces there by $\tr_V q^{H-c/24}$. For the first row use $b\mapsto\tr_V(I_b(1)Dq^{H-c/24})$ and \eqref{eq:traceder}. For the second use \eqref{eq:Tq} and the identity for $\Sigma_{\iota u}$ following it.

The trace in \eqref{eq:phicoef} converges absolutely and locally normally in the ordered domain by \cite[Theorems 4.1 and 7.2]{HTor}, as in \cref{lem:toruschannels}. To use that theorem one applies $\mathcal U(1)^{-1}$ to both input states in the geometrically modified trace. The constant term is the integral with measure $dw/(2\pi i w)$ on any circle in the annulus. Its Fourier expansion agrees with the formal calculation, by absolute convergence on the circle, including that of the kernel expansion. Thus all relations on $K$ hold analytically. No convergence of the original traces on $P$ has been used.
\end{proof}

\subsection{Transforming the integral}

In this subsection take $\tau=i t$ with $t\to+\infty$, $q=e^{2\pi i\tau}>0$, and write $\tau'=-1/\tau$, $q'=e^{2\pi i\tau'}$. For a homogeneous element of $K$ of degree $k$ let its transformed value be
\begin{equation}\label{eq:transformed}
               q^{c/24}\tau^{-k}
      \ \text{ times its value in \cref{lem:tracecoef} at }\tau' .
\end{equation}
Extend by addition over degrees. Since the coefficients from $A$ transform with their weights, this is $A$-linear for the Fourier expansion at $\tau$ on the target. We will compute the coefficients of the transformed values in powers of $q$ and $\tau$ by integrating over one period.

We give the transformation in terms of spherical matrix coefficients. Let $z=\log w$, and put
\[
       \mathcal B[u,z]b=\mathcal B(e^{zH_W}u,e^z-1)b .
\]
At a collision consider the functions
\begin{equation}\label{eq:Gi}
 G_i(u,b;w,q)=
       \tr_{M^i}\!\left(Y_{M^i}(\mathcal B[u,z]b,1)\,q^{H_{M^i}}\right).
\end{equation}
The right side is taken first as the expansion at $z=0$, then continued from $w=1$ through the lower half-plane to the negative axis. We use the same path convention for the spherical coefficient with endpoints $v\in M^i$ and $\lambda\in(M^i)'$,
\begin{equation}\label{eq:Gend}
 G_i(u,b;w;v,\lambda)=
    \langle\lambda,Y_{M^i}(\mathcal B[u,z]b,1)v\rangle .
\end{equation}
At weight $\sigma$ of $M^i$ write $G_{i,\sigma}$ for the sum of \eqref{eq:Gend} over dual bases at this weight, with the inputs and variable understood.

\begin{lemma}\label[lemma]{lem:verticalcoef}
For a generator as in \cref{lem:tracecoef}, its value under \eqref{eq:transformed} is
\begin{equation}\label{eq:verticalcoef}
 \sum_i S_{0i}
  \int_{-q^{-1/2}}^{-q^{1/2}}
        f(w,q)G_i(u,b;w,q)\,\frac{dw}{2\pi i w},
\end{equation}
where $S_{0i}$ denotes the vacuum row of the modular matrix. In the extension problem the moving input is $\iota u$. In the derivation problem take
\begin{equation}\label{eq:Dtau}
 u=D_\tau a=\tau^{L_W[0]}D\tau^{-L[0]}a
       =\sum_{p\ge0}\tau^{-p}u_p,\qquad \sum_p u_p=Da .
\end{equation}
The sum is finite for each $a$. Write $h_*=h_{\min}(V)$ and choose an integer $d_0>0$ such that $d_0 h_i\in\Z$ for every simple module $M^i$. The transformed values have convergent expansions for small $q>0$ belonging to
\[
                  q^{h_*}\C[\tau,\tau^{-1}][[q^{1/d_0}]] .
\]
For each element of $K$ the powers of $\tau$ range over one finite set, independent of the exponent of $q$. In particular \eqref{eq:transformed} gives an $A$-linear map on $K$ to this formal series module over $R=\C[[q]]$.

For $f_0\in J_{N-1,N-1}$ take $f=\cP f_0$. Here we first transform the map on $K$ and then extend scalars to $\C\{q\}$. Thus the coefficients of $\cP f_0$ in $1,P_2,P_3,\ldots$ multiply the transformed integrals at $\tau$. We need no modular transformation law for these coefficients. For $\sigma\in d_0^{-1}\Z$ with $\sigma<h_*+N$, the coefficient of $q^\sigma$ in \eqref{eq:verticalcoef} is
\begin{equation}\label{eq:Gtail}
        \sum_i S_{0i}\int_{-\infty}^0
                  f_0(w)G_{i,\sigma}(u,b;w)\,\frac{dw}{2\pi i w}.
\end{equation}
Here $G_{i,\sigma}(u,b;w)$ denotes the sum over dual bases above. In the derivation case the coefficient still uses $u=D_\tau a$.
\end{lemma}

\begin{proof}
We first justify the collision expansions and their continuations. By the fusing isomorphism for intertwining operators used in \cref{sec:fusion}, the iterate in \eqref{eq:Gend} can be written on $|w|<1$ along the chosen continuation as a finite linear combination of matrix coefficients
\begin{equation}\label{eq:channelcoef}
         \langle\lambda,\mathcal Y(b,1)\mathcal Z(w^{H_W}u,w)v\rangle ,
\end{equation}
with intermediate simple modules and outer module $M^i$. The intertwiners and coefficients are independent of the states. There is a corresponding expression in reversed order on $|w|>1$. The same identities inside the traces hold by genus-one associativity and commutativity \cite[Theorems 4.1--4.3 and 7.2]{HTor}. More explicitly, on the $|w|>1$ side use the inverse fusing map on the iterate with moving input first and take inputs $\mathcal U(1)^{-1}u,\mathcal U(1)^{-1}b$ in the geometrically modified trace. Under the change of variables in \cite[(1.5) and Proposition 1.4]{HTor} the state at the fixed point is
\[
 \mathcal U(1)\mathcal B\big(\mathcal U(1)^{-1}u,z/(2\pi i)\big)
              \mathcal U(1)^{-1}b=\mathcal B[u,z]b .
\]
This identity applies coefficient by coefficient. In particular one can use genus-one associativity first on each product in the finite inverse fusing formula and then sum, recovering this specific iterate. This gives convergence of the collision expansion near $w=1$ and equality with the trace of the product there. Crossing to $|w|<1$ uses commutativity. One may take the collision neighborhood small for each $\tau$ and then continue within the two ordered annuli, keeping $q$ fixed. This fixes the branches for the integral.

For the vacuum outer module the product in \eqref{eq:phicoef} has exactly the iterate in \eqref{eq:Gi}. Indeed on a state $a\in V$, write $u'=w^{H_W}u$. By translation, the intertwiner Jacobi identity and skew symmetry the successive expansions are
\begin{align*}
 \mathcal I(b,1)e^{wT_W}Y_W(a,-w)u'
 &= e^{wT}\mathcal I(b,1-w)Y_W(a,-w)u'\\
 &= e^{wT}Y_V(a,-w)\mathcal I(b,1-w)u'\\
 &= Y_V(\mathcal I(b,1-w)u',w)a
  = Y_V(\mathcal B[u,z]b,1)a .
\end{align*}
These are identities after continuation of matrix coefficients. There is no branch factor here, since the intertwiners with vacuum outer module in this calculation have integral powers.

Take $u,b$ of bracket weights $j,l$. The coefficient of $z^n$ in $\mathcal B[u,z]b$ has bracket weight $j+l+n$, by the bracket $L[0]$ commutator formula for the intertwiner. That formula follows from the ordinary intertwiner Jacobi identity by the same substitution as for the bracket module, with $L[-1]=T+H$ on each space. Apply Zhu's transformation law to the coefficients at the collision with $z'=z/\tau$. Each power $(z')^n$ cancels the corresponding $\tau^n$ in the transformation. This gives
\begin{equation}\label{eq:Sres}
 q^{c/24}\tau^{-j-l}
  \Phi(u,b;e^{z/\tau},\tau')=\sum_i S_{0i}G_i(u,b;e^z,q).
\end{equation}
It holds first near the collision, hence upon continuation. For $D$ one decomposes $Da$ in bracket weights. Because $D$ preserves the ordinary grading, it preserves its increasing filtration, which equals the bracket weight filtration. This proves \eqref{eq:Dtau}, accounting for a possible failure of $D$ to preserve bracket weights.

For a kernel of weight $k_f$,
$\tau^{-k_f} f(z/\tau,\tau')=f(z,\tau)$ by the elliptic transformation of $P_l$ and the modularity of the coefficients. In \eqref{eq:tcoef} at $\tau'$ take the circle
\[
 z'=-\pi/t+2\pi i x,\qquad -1/2\le x\le1/2 .
\]
Then $z=\tau z'=-\pi i-2\pi t x$ and $w=e^z$ traverses the segment in \eqref{eq:verticalcoef}. Continue \eqref{eq:Sres} first down the imaginary $z$-axis from the collision to $-\pi i$ and then along this line in both directions. On the primed side the radial path and the circle stay in the ordered annulus. In the chain degree the term $-1$ accounts for $dz=\tau\,dz'$. This proves \eqref{eq:verticalcoef}.

\emph{Separating a fixed interval from the ends.}
Keep $u,b$ fixed, write $x=-w>0$ and put
\[
          H(x,q)=f(-x,q)\sum_i S_{0i}G_i(u,b;-x,q).
\]
We have $H(qx,q)=H(x,q)$ along this ray. Indeed $z\mapsto z+2\pi i\tau$ adds $2\pi i$ to $z/\tau$ in \eqref{eq:Sres}. The ordered vacuum trace at $\tau'$ has integral powers, and $f$ is periodic. We use periodicity only for the sum over $i$.

For $0<\epsilon<1/2$ and $0<q<\epsilon^2$, write the period as
\[
    \frac1{2\pi i}\left(\int_{1/\epsilon}^{\epsilon}
                  +\int_\epsilon^{q/\epsilon}\right)H(x,q)\,\frac{dx}{x}.
\]
The direction is decreasing since $x=-w$. The sum is independent of $\epsilon$. We will first take a coefficient in $q$ and only then let $\epsilon$ tend to zero.

On the fixed interval the Laurent coefficients of $G_i$ on the root cover in $q$ are the continued coefficients $G_{i,\sigma}$, with lower bound $h_*$. Indeed the ordered expansion gives trivial monodromy on the cover near $x=\epsilon$, hence along the interval for all small $|q|$. Apply Cauchy's formula as in \cref{prop:modulespan}. The kernel has only nonnegative powers of $q$.

On the other interval $x,q/x\le\epsilon$. By \eqref{eq:channelcoef} and \eqref{eq:qst} we have a convergent sum of monomials $x^\alpha(q/x)^\beta$ with $\alpha,\beta\in d_0^{-1}\Z$ and $\alpha,\beta\ge h_*$. The kernel contributes only nonnegative powers of each variable by \eqref{eq:k}--\eqref{eq:KP}. Substitution of $q/x$ for $x$ interchanges $\alpha,\beta$ without changing the integral. With $\mu=\min(\alpha,\beta)$ and $d=|\alpha-\beta|$ this gives
\begin{equation}\label{eq:annularint}
 \int_\epsilon^{q/\epsilon} x^\alpha(q/x)^\beta\,\frac{dx}{x}
    =q^\mu\begin{cases}
          ((q/\epsilon)^d-\epsilon^d)/d & d>0,\\
          2\pi i\tau-2\log\epsilon & d=0 .
         \end{cases}
\end{equation}
For $q\le\epsilon^2$ the two off-diagonal endpoint terms are each bounded in absolute value by $d_0 q^\mu\epsilon^d$ because $d\ge 1/d_0$. Since $\mu\ge h_*$, this is at most $d_0(q/\epsilon^2)^{h_*}\epsilon^{\alpha+\beta}$. Thus absolute convergence at $(\epsilon,\epsilon)$ controls both sums, and the diagonal contributes only the displayed common logarithmic factor. This proves the asserted expansion, also for the finite Laurent combinations in \eqref{eq:Dtau}. It is unique since a nonzero leading Laurent polynomial in $\tau$ cannot decay exponentially. Hence $A$-linearity passes to the formal series and each coefficient is independent of $\epsilon$.

\emph{Why the second interval disappears at low orders.}
Take $f=\cP f_0$ and fix $\sigma<h_*+N$. Write $y=q/x$. In the two-variable expansion of $\cP f_0(-x)$ each monomial has degree at least $N$ in at least one of $x,y$. Indeed in \eqref{eq:periodize} the arguments, up to sign, are
\[
   q^i x=x^{i+1}y^i\quad(i\ge0),\qquad
   (q^{-l}x)^{-1}=x^{l-1}y^l\quad(l\ge1)
\]
when we expand at zero and at infinity, respectively. Both expansions of $f_0$ start in order at least $N$. Thus every term of $H$ on the second interval satisfies
\[
            \max(\alpha,\beta)=\mu+d\ge h_*+N>\sigma .
\]
In \eqref{eq:annularint} only $\mu=\sigma$ and $d>0$ can contribute at $q^\sigma$. In particular no logarithm occurs there. Each contribution has the factor $-\epsilon^d/d$, so their sum tends to zero by absolute convergence at any fixed sufficiently small $\epsilon_0>0$.

On the fixed interval only $f_0$ contributes to $[q^\sigma]$ by \cref{lem:periodize}. The ordered expansions in \eqref{eq:Gend} with endpoint weights $\sigma_0,\sigma_\infty$ give the bounds
\begin{equation}\label{eq:sphorders}
 O(|w|^{h_*-\sigma_0})\quad(w\to0),\qquad
 O(|w|^{\sigma_\infty-h_*})\quad(w\to-\infty),
\end{equation}
since $h_*$ bounds the intermediate weights below. With both weights equal to $\sigma$, multiplication by $f_0$ gives order at least $h_*+N-\sigma>0$ at both ends. The fixed-interval coefficient therefore tends to the absolutely convergent integral \eqref{eq:Gtail}. This proves the formula, also for $u=D_\tau a$ by linearity.
\end{proof}

\subsection{Specialization and projection of the endpoints}

For endpoints as in \eqref{eq:Gend}, define, on kernels $f$ vanishing to sufficiently high orders at zero and infinity,
\begin{equation}\label{eq:Ecoef}
 E_i(u,f,b;v,\lambda)=\int_{-\infty}^0
                 f(w)G_i(u,b;w;v,\lambda)\,\frac{dw}{2\pi i w}.
\end{equation}
By \eqref{eq:sphorders} the orders needed for convergence depend only on the endpoint weights. For $\sigma\in d_0^{-1}\Z$ write $E^{[\sigma]}$ for the sum in \eqref{eq:Gtail}, with fixed $u,b$ and kernel $f_0=f$.

\begin{lemma}\label[lemma]{lem:integspec}
For each $\sigma\in d_0^{-1}\Z$ there are orders $r,s$ independent of the input states with the following properties in the respective problems.
\begin{enumerate}
 \item For a derivation there is a linear functional $p$ on $M$ with
       $p(a\{f\}b)=E^{[\sigma]}(Da,f,b)$ for $f\in J_{r,s}$.
 \item For an extension there is a functional $\ell$ on the restricted nodal presentation for $B;M$ at $(r,s)$ with
       $\ell(\iota u,f,b)=E^{[\sigma]}(u,f,b)$.
\end{enumerate}
\end{lemma}

\begin{proof}
First evaluate the Laurent polynomials in $\tau$ in \cref{lem:verticalcoef} at $1$, keeping $q$ formal. This is $A$-linear because elements of $A$ already act by their Fourier expansions. By \eqref{eq:Dtau} this replaces $D_\tau a$ by $Da$ in \eqref{eq:Gtail}. No analytic trace is evaluated at $\tau=1$.

For both pairs in \eqref{eq:KPcoef}, \cref{prop:finiteA} gives the decomposition of $P/K$ required by \cref{lem:denominator}. Apply \eqref{eq:deep} with $L=q^{h_*}\C[[q^{1/d_0}]]$. This extends $q^n$ times the series with a single $n$ for all coefficients.

Choose $N\ge1$ with $h_*+N>\sigma+n$ and set $r=s=N-1$. The coefficient of $q^{\sigma+n}$ in the extended map vanishes on $q^N P_R$ because all exponents there are at least $h_*+N$. On $K$ it is the coefficient of $q^\sigma$ before multiplication by $q^n$. For a derivation restrict it to $M$. For an extension pull it back by \cref{lem:periodize}.

By compatibility with $d_1$ modulo $q^N$, both prescribed values are computed on the image of $K\otimes_A R$ with kernel $\cP f$. Now \eqref{eq:Gtail} gives exactly $E^{[\sigma]}$.
\end{proof}

We use $\sigma=0$ in what follows.

For the final projection we use Ward identities for the spherical coefficients. They have a term at each of the two endpoints. In the following formulas $g$ is rational with possible poles only at $0,1,\infty$, $\partial=w\partial_w$, and all orders required of $f$ may depend on $g$ and on the finitely many endpoints under discussion, uniformly in the moving and fixed inputs. Suppress $i,v,\lambda$ on $E_i$ when they are unchanged.

\begin{lemma}\label[lemma]{lem:wardcoef}
For $d\in V_m$, $u\in W$, $b\in M$, put $F=w^{m-1}g$. On sufficiently restricted kernels one has
\begin{align}
 &\sum_{j\ge0} E_i(d[j]u,f\partial^{(j)}g,b)+E_i(u,f,d\{g\}b)\notag\\
 &\hspace{5mm}=
 E_i(u,f,b;v,\lambda d\langle F\rangle_\infty)
       -E_i(u,f,b;d\langle F\rangle v,\lambda).
                                                        \label{eq:wardcoef}
\end{align}
For fixed $u,g$ and sufficiently restricted chains $(a,f,b)$ with $a\in V$, the expression
\begin{equation}\label{eq:exactcoef}
       \sum_{j\ge0}E_i(u^{\rm op}[j]a,f\partial^{(j)}g,b)
\end{equation}
factors through $a\{f\}b$. Here $u^{\rm op}[j]$ are the bracket modes of the opposite field.
\end{lemma}

\begin{proof}
Before integration insert a $V$-field of $d$ at a variable point $\zeta$ with kernel $\zeta^{m-1}g(\zeta)\,d\zeta$. Its residues at $w,1$ act by the two terms on the left of \eqref{eq:wardcoef}, before multiplication by $f$. The residues at the endpoints give the right side with the indicated signs. Indeed in \eqref{eq:channelcoef} the field crosses the two intertwiners by their Jacobi identities, with integer powers in $\zeta$. Equivalently apply the residue commutator formula to the two successive products, expanding the kernel on an intermediate circle. The two intermediate terms cancel. This identity continues in $w$ along the chosen path. Multiplying by $f$ and integrating proves \eqref{eq:wardcoef}.

For \eqref{eq:exactcoef} write $G(u,b)=G_i(u,b;w;v,\lambda)$ and $S_W=T_W+H_W$. We move one formal translation from the field to the kernel. Bracket skew symmetry gives
\[
         Y^{\rm op}[u,z]a=e^{zS_W}Y_W[a,-z]u .
\]
Also $G(S_Wu,b)=\partial G(u,b)$ by \eqref{eq:channelcoef}. Thus before integrating against $dw/(2\pi i w)$, the sum in \eqref{eq:exactcoef} is
\[
   \Res_z f(w)g(e^z w)\,e^{z\partial}G(Y_W[a,-z]u,b).
\]
Under the integral the transpose of $e^{z\partial}$ is $e^{-z\partial}$. This is integration by parts coefficientwise. The residue uses only finitely many derivatives, and by \eqref{eq:sphorders} all boundary terms vanish once the orders of $f$ are sufficiently high. These orders are independent of the states $a,b$, since logarithmic derivatives preserve the kernel orders and the exponents in \eqref{eq:sphorders} depend only on the endpoints.

The new kernel is $f(e^{-z}w)g(w)$. Changing $z$ to $-z$ in the residue contributes a minus sign, giving
\begin{equation}\label{eq:bypartscoef}
    -\int_{-\infty}^0 g(w)\sum_{k\ge0}
                   (\partial^{(k)}f)(w)G(a[k]u,b)\,\frac{dw}{2\pi i w}.
\end{equation}

Apply the unintegrated residue identity just proved, with $d=a$ and kernel $f$ in place of $g$. The terms at zero and infinity are zero by the endpoint levels for sufficiently high orders of $f$. Thus \eqref{eq:bypartscoef} equals
\[
      \int_{-\infty}^0 g(w)\,G(u,a\{f\}b)\,\frac{dw}{2\pi i w}.
\]
This last integral converges on the span of the given products by its pointwise equality with the integrand in \eqref{eq:bypartscoef}. It defines a single functional there, which we can extend to $M$. This proves the factorization.
\end{proof}

Put
\begin{equation}\label{eq:logB}
  U_W(u,f,b)=\vac^*\Res_{w=1}(\log w) f(w)
                   \mathcal B(w^{H_W}u,w-1)b\,\frac{dw}{w}.
\end{equation}

\begin{proposition}\label[proposition]{prop:coefpres}
At some common orders $(r,s)$ in the respective problems one can arrange
\begin{align}
 p(a\{f\}b)&=U_W(Da,f,b),\label{eq:coefpresD}\\
 \ell(\iota u,f,b)&=U_W(u,f,b).\label{eq:coefpresB}
\end{align}
In the second problem $\ell$ kills the restricted relations and $\ell\,\mathsf L_{w^{-1}}(e)$ is exact on sufficiently restricted chains, with $s$ then fixed.
\end{proposition}

\begin{proof}
We apply the projection argument of \cref{lem:vacproj} to the two endpoint vectors. Put $Z=\bigoplus_i M^i\otimes(M^i)'$ and extend \eqref{eq:Ecoef} linearly in $z=v\otimes\lambda\in Z$, denoting the integral by $E_z$. The two actions on $Z$ are on its first and second factors, respectively. At weight zero take
\[
             z_*=\sum_i S_{0i}\sum_j v_{ij}\otimes\lambda_{ij}
\]
using dual bases of the weight-zero spaces, including those in nonvacuum modules. Thus $E_{z_*}=E^{[0]}$ in the notation of \cref{lem:integspec}.

For a derivation consider the subspace of $z\in Z$ for which $E_z(Da,f,b)$ is exact on sufficiently restricted chains. It contains $z_*$. Precompose with $\mathsf L_g(d)$ for $d\in V$. The result is exact by \cref{lem:chainact}. Since $D$ preserves weights, we have
\[
       D(d[j]a)=d[j]Da+(Dd)^{\rm op}[j]a .
\]
The first term and the action at the fixed point give the endpoint terms of \eqref{eq:wardcoef}. The other term gives an exact functional by \eqref{eq:exactcoef}. Thus the endpoint terms alone are exact.

For an extension take the subspace of pairs $([\ell],z)$ such that $\ell(\iota u,f,b)=E_z(u,f,b)$ on sufficiently restricted chains. This condition is independent of the representative of $[\ell]$, since $d_1(\iota u,f,b)=0$. The subspace contains the pair from \cref{lem:integspec} at $z_*$. Precomposing with $\mathsf L_g(d)$ gives precisely the endpoint terms for $\pi d$ by \eqref{eq:coeffop} and \eqref{eq:wardcoef}. Moreover $\ell\,\mathsf L_g(\iota u)$ is exact by \eqref{eq:exactcoef}, since $\iota u$ acts trivially on the fixed input. Thus on the first components of such pairs the actions factor through $V$.

Both subspaces are therefore stable under the two actions. Indeed choose the kernels in \eqref{eq:branchnode} to match the finitely many endpoint levels as well as the orders for any representatives. With the indicated signs, \eqref{eq:wardcoef} gives a mode on the first factor or a right mode on the second, converted by \eqref{eq:rightleft} to the contragredient action.

At each endpoint first project to the $V$-isotypic summand and then to weight zero there, as in \cref{lem:vacproj}. In the extension problem take these projections on the subspace of pairs itself. Both actions there factor through $V$, and the two coordinate maps intertwine the actions on their images. By naturality both conditions persist, and $z_*$ becomes $S_{00}\vac\otimes\vac^*$. In the extension problem the negative transpose of $\mathsf L_{w^{-1}}(e)$ now kills the class, being the difference of $L(-1)$ at zero and $L(1)$ at infinity. Thus it is exact after increasing the orders.

The surviving integral in either problem has endpoints $\vac,\vac^*$ and multiplier $S_{00}\ne0$. Its integrand before multiplication by the kernel and measure is the rational function $\vac^*\mathcal B(w^{H_W}u,w-1)b$. For each homogeneous pair it is a constant times $w^{\wt u}(w-1)^{-\wt u-\wt b}$. For deep $f$ the integral along the negative axis is $U_W(u,f,b)/(2\pi i)$ by integrating with $\log w$ around the slit plane. Indeed the upper edge runs from $-\infty$ to $0$ and the jump of the logarithm is $2\pi i$. For $r,s\ge\max(0,-h)$ the rational factor $f(w)w^{\wt u}(w-1)^{-\wt u-\wt b}$ has orders at least $r+1+\wt u$ at zero and $s+1+\wt b$ at infinity. Both are positive, so even with the logarithm neither circular arc contributes in the limit. Rescale by $2\pi i/S_{00}$. This gives \eqref{eq:coefpresD} and \eqref{eq:coefpresB}.
\end{proof}

\subsection{Recovering the derivation and splitting a simple ideal}

In \cref{prop:coefpres} enlarge $r,s$ to at least $\max(0,-h)$. For $u\in W_m$, \eqref{eq:logB} is $\mathcal L(u,w^{m-1}f)(b)$. In the first problem \eqref{eq:coefpresD} therefore gives the hypothesis of \cref{cor:loglift}\textup{(2)}. We get $Da=v^{\rm op}_0a$ with $v\in W_1$, completing part~\textup{(1)} of \cref{thm:coeff}.

We may now use the reduction to \eqref{eq:coeflift} in the extension problem. By \eqref{eq:coefpresB} and \cref{cor:loglift}\textup{(1)}, the map $\delta:B\to W$ of \cref{prop:transgress} satisfies $\delta\iota=\id$. Both this identity and \eqref{eq:singular} are preserved by taking its degree-preserving component. For this component define $s(\pi a)=a-\iota\delta a$. Then $s$ is a graded section with image $\ker\delta$, closed under nonnegative products by \eqref{eq:singular}. Hence $s$ preserves these products. Apply \cref{lem:section}\textup{(2)} to the ideal $\iota W$ to obtain the splitting.

\subsection{Changing the translation and removing the grading}\label{sec:changeT}

For both remaining assertions we compare the given translation $T_*$ on $W$ with $T_W$ by
\[
                  N=T_*-T_W .
\]
This is a $V$-module map. On both $W/NW$ and $\ker N$ the two translations agree. Using these two modules in succession avoids any nilpotence condition on $N$.

\emph{Derivations.}
For $u\in W$ put $d_u(a)=\Res_z e^{zT_*}Y_W(a,-z)u$. This is a derivation for $T_*$, by the zeroth-mode commutator in the split extension $V\oplus W$.
Indeed start with the split vertex algebra in the proof of \cref{prop:vacext}. Only its opposite field on $V$ changes,
\[
                 Y_*(u,z)b=e^{zN}Y^{\rm op}(u,z)b.
\]
The extra factor commutes with every module field, so it multiplies both sides of mixed locality by the same series. Products with two inputs in $W$ still vanish. Creation and translation hold with $T\oplus T_*$ by the product rule, giving the vertex algebra by the locality criterion.

Given a derivation $D:V\to W$, apply part~\textup{(1)} modulo $NW$. Lift an implementing vector and subtract its derivation. Now $D(V)\subseteq NW$. Applying the derivation identity to $\omega_0a$ and using $DT=T_*D$ gives
\[
                   ND=d_{D\omega}.
\]
Write $D\omega=Nu$. Since $N$ commutes with the fields and with $T_*$, we have $d_{Nu}=Nd_u$. Thus $D-d_u$ takes values in $\ker N$, where part~\textup{(1)} applies again. This proves the ungraded assertion of \textup{(2)}. For a derivation of degree zero take the component of the implementing vector of degree one.

\emph{A subextension with Virasoro translation.}
Let $E\to V$ be any square-zero extension with kernel $W$ and $T_*=T_E|_W$. Choose a lift $e$ of $\omega$. The derivation $D=T_E-e_0$ has image in $W$ and restricts to $N$ on $W$. Modulo $NW$ it induces a derivation $V\to W/NW$. By part~\textup{(1)}, adding to $e$ a lift in $W$ of an implementing vector makes $D(E)\subseteq NW$. Since $D(W)=NW$, we obtain a subextension
\begin{equation}\label{eq:kertranslation}
                0\longrightarrow\ker N\longrightarrow
                   \ker D\longrightarrow V\longrightarrow0 .
\end{equation}
Indeed $\ker D$ is a vertex subalgebra, and from any lift we can subtract an element of $W$ with the same image under $D$. On the new kernel the translation is the Virasoro translation.

Replace the extension by this one, retaining the notation $E,W$. For a fresh lift $e$ of $\omega$, $T_E-e_0$ now kills $W$. Part~\textup{(1)} therefore allows us to arrange $e_0=T_E$ on $E$. Set $H=e_1$. The commutator formula gives
\begin{equation}\label{eq:gradeE}
                [H,a_j]=(Ha)_j-(j+1)a_j.
\end{equation}
The operator $H$ is locally finite, being diagonalizable on the kernel and the quotient. Indeed a polynomial in $H$ sends any given vector into the kernel, where a further polynomial kills it. By \eqref{eq:gradeE} the product at index $j$ of generalized eigenvectors of eigenvalues $k,l$ lies in the generalized eigenspace of eigenvalue $k+l-j-1$, by the binomial formula. Thus the sum of the integral generalized eigenspaces is a graded vertex subalgebra, still surjecting onto $V$. Its kernel has the conformal grading, since $H|_W=H_W$.

\emph{Only finitely many summands need correction.}
By regularity write the new kernel as $W=\bigoplus_{i\in I}W^i$ with each $W^i$ simple. Every submodule of $W$ is a graded ideal of $E$, since the grading and translation on $W$ are $L_W(0)$ and $L_W(-1)$ and the right action is given by skew symmetry.

Choose homogeneous lifts of the generators in the finite presentation of \cref{prop:presentation}. The errors in its finitely many relations are vectors in $W$, so only a finite set $F\subseteq I$ of coordinates occurs. For each $i$ consider
\[
                    E_i=E\Big/\bigoplus_{j\ne i} W^j .
\]
For $i\notin F$ the chosen lifts already satisfy the relations in $E_i$. For $i\in F$ use a graded section into $E_i$ from the simple-ideal case. The difference between its value on a generator and the old lift in $E_i$ belongs to $W^i\subset E$. Add all these finitely many corrections to the lift of each generator in $E$. Each correction changes just its own coordinate, so every relation now holds in every $E_i$. Its error in $W$ is therefore zero. The presentation gives the required graded section.

\emph{A prescribed grading.}
For a graded square-zero extension take the degree-preserving component of any section. It remains a section of vertex algebras. On homogeneous inputs every component of a different degree lies in the ideal, so two such components have zero product. For $a,b$ of degrees $k,l$ the degree $k+l-j-1$ part of $s(a)_j s(b)$ pairs components of opposite degree shifts. The only surviving pair has both shifts zero. This also preserves the vacuum. No lower bound on this grading is needed. The cohomology conclusion follows from the normalized cocycle argument in \cref{cor:cohom}. This completes the proof of \cref{thm:coeff}.

\subsection{Lifting through a nil ideal}\label{sec:nil}

We use the definition of a nilpotent element of a vertex algebra in \cite[Section 5.2 and Proposition 5.1]{DAnRoot}. An ideal $I$ of $B$ is \emph{nil} if for each $a\in I$ some $n$ satisfies
\begin{equation}\label{eq:nil}
        Y_B(a,z_1)\cdots Y_B(a,z_{n-1})a=0 .
\end{equation}
The identity means vanishing of every coefficient, with $n$ allowed to depend on $a$. For comparison, nilpotence of $I$ means $I^n=0$ for one $n$, using all modes in the products of ideals as in \cite[Section 3, before Theorem 3.8]{DMLocal}.

\begin{theorem}\label{thm:ungraded}
Let $V$ be a strongly rational VOA, $B$ a vertex algebra and $I$ a nil ideal of $B$. Every vertex algebra homomorphism $V\to B/I$ lifts to $B$. For any two lifts $s,t$ there is $u\in I$ with
\[
                          t=\exp(u_0)s,
\]
where $u_0$ is nilpotent on $B$. If $B$ is $\Z$-graded, $I$ is graded and the map preserves degrees, a graded lift exists. For graded lifts we may take $u\in I\cap B_1$.
\end{theorem}

\begin{proof}
\emph{Finitely many nilpotent elements.}
For translation-stable subspaces put $PQ=\operatorname{span}\{a_j b\mid a\in P,\ b\in Q,\ j\in\Z\}$. This product preserves translation stability and is commutative by skew symmetry. Formula \eqref{eq:singlemode} gives $P(QR)\subseteq(PQ)R$. Applying this inclusion cyclically and using commutativity gives equality. In particular $B(\C[T]a)$ is the ideal generated by $a$. Since $BB=B$, its $n$th power is $B\big((\C[T]a)^n\big)$, which vanishes under \eqref{eq:nil}. Indeed modes of translates are scalar multiples of modes of $a$, and any translations on the last input can be commuted to the left. A finite sum of nilpotent ideals is nilpotent by expanding a sufficiently high power. Thus each finite subset of $I$ lies in a nilpotent ideal of $B$ contained in $I$. For a finite homogeneous subset this ideal is graded.

\emph{Reduction to a nilpotent ideal.}
Use the same finite presentation as in \cref{sec:changeT}, now lifting its generators to $B$. The finitely many errors in the relations belong to some nilpotent ideal $J\subseteq I$. The lifts therefore give a homomorphism $V\to B/J$. This uses the vanishing of all higher singular products deduced from the finite relations in \cref{prop:presentation}, even in an ungraded target. In the conjugacy problem choose such a $J$ containing the differences on the generators, so the two maps agree modulo $J$. In the graded case choose homogeneous lifts and use homogeneous components of the relations. These too hold in $V$, and we may take $J$ graded.

\emph{Successive square-zero quotients.}
At each step pull $B/J^{k+1}\to B/J^k$ back over the given map from $V$, starting with $k=1$. This gives a square-zero extension by $J^k/J^{k+1}$, so \cref{thm:coeff}\textup{(3)} gives the next lift.

For conjugacy, suppose $\exp(u_0)s$ agrees with $t$ modulo $J^k$, starting with $u=0$. Their difference $t-\exp(u_0)s$ modulo $J^{k+1}$ is a derivation into $J^k/J^{k+1}$. Indeed products of two differences vanish, and skew symmetry gives the right action with the translation of the quotient. By \cref{thm:coeff}\textup{(2)} this derivation is implemented by a state lifted to $v\in J^k$. Replacing $u$ by $u+v$ gives agreement modulo $J^{k+1}$. In fact every term containing $v_0$ and at least one more factor in the exponential has image in $J^{k+1}$. The exponentials are finite automorphisms since each zeroth mode from $J$ is a derivation sending $J^l$ into $J^{l+1}$, with $J^0=B$. In the graded case every correction can be taken in degree one. This proves the theorem.
\end{proof}

This proof uses only finite presentation, splitting of square-zero extensions and innerness for arbitrary compatible translations. We use the same implication below for regular VOAs of CFT type.

\subsection{Lifting across the order-two extension}\label{sec:relative}

The preceding argument used self-contragredience to prove lifting for a strongly rational VOA. We now transfer lifting to the original vertex algebra of \cref{prop:regreduction}. The main point is that a module section for the fixed-point algebra need not commute with the translation of a square-zero extension.

\begin{theorem}\label{thm:reglift}
Let $V$ be a regular VOA of CFT type, $B$ any vertex algebra and $I$ a nil ideal of $B$ in the sense of \eqref{eq:nil}. Every homomorphism of vertex algebras $V\to B/I$ lifts to $B$, and any two lifts are conjugate by a single $\exp(u_0)$ with $u\in I$. For graded data one can choose a graded lift and conjugate graded lifts with $u\in I\cap B_1$. Moreover, for every weak $V$-module $W$ and every translation $T_*$ on it with $[T_*,Y_W(v,z)]=\partial_zY_W(v,z)$, every derivation with this translation is of the form
\begin{equation}\label{eq:reginner}
                  v\longmapsto \Res_z e^{zT_*}Y_W(v,-z)w
                    \qquad(w\in W).
\end{equation}
For a degree-preserving derivation between compatibly $\Z$-graded spaces, with $T_*$ of degree one, one may take $w$ of degree one.
\end{theorem}

\begin{proof}
Use $U,\Omega$ from \eqref{eq:correction}. Only the underlying vertex algebras matter for ungraded lifting. When $U=V$ the ungraded statements follow from \cref{thm:coeff,thm:ungraded}. Suppose $V=U\oplus J$ as in \cref{prop:regreduction}. We use $T_W=L_W(-1)=\Omega_0|_W$ and $N=T_*-T_W$, a $V$-module endomorphism.

\emph{An intertwining operator with two inputs from $J$.}
Let $Z$ be any weak $U$-module. If a field $F(j,z)k$ on $J\times J$ with values in $Z((z))$ satisfies the intertwining operator Jacobi and derivative identities for $U$, there is a unique $U$-module map $g:U\to Z$ such that
\begin{equation}\label{eq:relfactor}
                F(j,z)k=g\big(Y_V(j,z)k\big).
\end{equation}
Indeed, project onto the simple summands of $Z$ using regularity of $U$. Since $J\boxtimes J=U$, only copies of $U$ can contribute and each projection is a scalar multiple of the given product. Fix one nonzero coefficient of this product on some pair. Its image in the direct sum has finite support, so only finitely many scalar multiples are nonzero. The coefficients of $Y_V(J,z)J$ span $U$, since their span is a nonzero $U$-submodule by the commutator formula.

\emph{Derivations vanishing on $U$.}
Let $\delta:V\to W$ be a derivation for $T_*$. On $U$ the result for strongly rational VOAs in \cref{thm:coeff}\textup{(2)} gives a vector $w$ as in \eqref{eq:reginner}. The same residue defines a derivation on all of $V$ by the split extension in \cref{sec:changeT}. Subtract it, so that $\delta|_U=0$. The restriction $f=\delta|_J$ is $U$-linear. It commutes with $T$ both for $T_W$, by $U$-linearity, and for $T_*$, by the derivation identity on the vacuum. Thus $Nf=0$.

Apply \eqref{eq:relfactor} to $F(j,z)k=Y_W(j,z)f(k)$. The identities follow from the module identities and $f$ being $U$-linear. All coefficients lie in $\ker N$. Since $\delta$ kills $U$, skew symmetry gives
\[
 \begin{aligned}
   0&=Y_W(j,z)f(k)+e^{zT_*}Y_W(k,-z)f(j)\\
    &=g\big(Y_V(j,z)k\big)+g\big(e^{zT}Y_V(k,-z)j\big)
      =2g\big(Y_V(j,z)k\big).
 \end{aligned}
\]
Here $g$ intertwines $T$ and $T_W$, and $T_*=T_W$ on $\ker N$. Hence $Y_W(J,z)f(J)=0$. Weak associativity now shows that all coefficients of $Y_V(J,z)J$ act by zero on $f(J)$, including their linear combination $\vac$. Thus $f=0$.

\emph{A section commuting with translation.}
Consider a square-zero extension $\pi:E\to V$ with kernel $W$. Use \cref{thm:ungraded} to lift the inclusion of $U$ and identify $U$ with that lift. The algebra $E$ is a weak $U$-module. The operator
\[
                        D=T_E-\Omega_0
\]
is a derivation into $W$ vanishing on $U$. Its restriction to $W$ is $N$ for $T_*=T_E|_W$. In particular $NW$ is a $V$-submodule and is stable under $T_*$. Modulo $NW$ the derivation descends to $V\to W/NW$, with the Virasoro translation on this quotient. It vanishes by the preceding paragraph. Therefore $D(E)\subseteq NW$.

Use \eqref{eq:kertranslation} for this $D$. We may work inside $\ker D$, which contains the chosen lift $i:U\hookrightarrow E$ and still surjects onto $V$. Here $T_E=\Omega_0$, so every $U$-module map to $\ker D$ commutes with translation. In particular regularity of $U$ gives such a lift $s:J\to\ker D$.

\emph{Correcting the product on $J\times J$.}
By \eqref{eq:relfactor} we have
\[
                Y_E(sj,z)sk=g\big(Y_V(j,z)k\big)
\]
for a $U$-module map $g:U\to\ker D$ with $\pi g$ the inclusion of $U$ in $V$. The derivative identity here uses $T_Es=sT$. Thus $c=g(\vac)-\vac_E$ lies in $W$ and $T_E c=0$.

In any vertex algebra $E$ a vector killed by translation has constant field $C=c_{-1}$. Locality and the iterate formula give
\begin{equation}\label{eq:constantfield}
             Y_E(Ca,z)=C\,Y_E(a,z)=Y_E(a,z)C .
\end{equation}
Here $C^2=0$ since $W$ is square-zero. Also $g(a)=i(a)_{-1}g(\vac)=(1+C)i(a)$. Replace $s$ by $(1-\tfrac12 C)s$. This preserves $U$-linearity and translation, and the product of two lifted vectors of $J$ is now correct because
\[
                       (1-\tfrac12 C)^2(1+C)=1 .
\]
The mixed products follow from $U$-linearity and skew symmetry. Together with $i$ this gives a vertex algebra section.

\emph{Gradings and successive lifts.}
Take degree-preserving components of sections and degree-one components of implementing vectors as in \cref{sec:changeT}. The argument uses only the given grading and the square-zero condition. Now use finite presentation by \cref{prop:presentation} and the proof of \cref{thm:ungraded} to pass to nil ideals.
\end{proof}

\begin{corollary}\label[corollary]{cor:singder}
Let $V$ be a nontrivial simple VOA of CFT type, $W$ a weak $V$-module and $T_*$ any endomorphism of the vector space $W$ with $[T_*,Y_W(a,z)]=\partial_zY_W(a,z)$. If a linear map $D:V\to W$ satisfies
\[
 D(a_j b)=a_j Db+\Res_z z^j e^{zT_*}Y_W(b,-z)Da
                         \qquad(a,b\in V,\ j\ge0),
\]
it satisfies the same identity for every $j\in\Z$, and $DT=T_*D$. If $V$ is regular, $D$ is given by \eqref{eq:reginner}.
\end{corollary}

\begin{proof}
Use the split vertex algebra $V\oplus W$, with $W$ square-zero and $Y(u,z)b=e^{zT_*}Y_W(b,-z)u$ for $u\in W$, $b\in V$. The locality verification in \cref{sec:changeT} applies without regularity. The section $a\mapsto a+Da$ preserves the singular products, so \cref{lem:section} applies. The last assertion follows from \cref{thm:reglift}.
\end{proof}

For grading-restricted $\Z$-graded coefficients and a compatible translation of degree one, this gives $H^2_{1/2}(V,W)=0$ also for regular VOAs of CFT type. Indeed \cref{thm:reglift} splits the graded square-zero extension associated to a normalized cocycle. The comparison of the two sections in the proof of \cref{cor:cohom} applies unchanged.

\subsection{Sections and the kernel of translation}\label{sec:artin}

Let $(A,\mathfrak m)$ be a commutative local $\C$-algebra with residue field $\C$. A lift of $V$ is a vertex algebra $B$ over $A$ with a specified identification $B/\mathfrak m B\simeq V$. We impose no grading or flatness condition unless stated. A section means a $\C$-linear vertex algebra section of the resulting reduction map. A lift is \emph{trivial} if it admits an $A$-linear vertex algebra isomorphism to $V\otimes_\C A$ inducing the specified identification. Write $Z_T(B)=\ker T_B$ and $I=\operatorname{Ann}_A B$. The ideal $I$ is also the annihilator of $\vac_B$, since $(\vac_B)_{-1}$ is the identity.

\begin{proposition}\label[proposition]{prop:constantbase}
Let $V$ be a regular VOA of CFT type and let $B$ be a lift with a section $s$. No condition on $\mathfrak m$ is required.
\begin{enumerate}
\item If $B$ is projective over $A$, the scalar extension of $s$ is an isomorphism $V\otimes_\C A\to B$.
\item If $\bigcap_{n\ge1}\mathfrak m^nB=0$, the space $C=Z_T(B)$ is a commutative $A$-algebra under the $(-1)$-product, $C/\mathfrak m C=\C$, and
\begin{equation}\label{eq:constantbase}
 V\otimes_\C C\xrightarrow{\ \sim\ }B,\qquad
                    a\otimes c\longmapsto c_{-1}s(a)
\end{equation}
is an isomorphism of vertex algebras over $A$, using zero translation on $C$. In particular $s$ induces an isomorphism $V\otimes_\C(A/I)\simeq B$ exactly when $C=A\vac_B$. This equality holds if $A$ is complete and separated.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Image of a section.}
View $B$ as a weak $V$-module through $s$. Write $L$ for the $A$-span of $s(V)$. Regularity and Schur's lemma give the evaluation isomorphism
\[
 B=\bigoplus_i M^i\otimes_\C E_i,\qquad
 E_i=\operatorname{Hom}_V(M^i,B),\qquad M^0=V .
\]
This is $A$-linear because the scalars commute with all modes. Under evaluation $L$ is simply $V\otimes_\C As$. A scalar kills $s$ precisely when it kills $\vac_B$, so
\begin{equation}\label{eq:sectionspan}
       L\simeq V\otimes_\C(A/I),\qquad
       B=L+\mathfrak m B=L+\mathfrak m^nB\quad(n\ge1).
\end{equation}
The last equalities follow from reduction and iteration. Reduction of the direct sum also gives $E_i=\mathfrak m E_i$ for $i\ne0$ and $E_0/\mathfrak m E_0=\C\bar s$ with $\bar s\ne0$.

\emph{Projective case.}
The summand $E_0$ of $B$ is projective, so embed it as a summand of a free module. Some coordinate of $s$ is a unit. Projection onto that coordinate, followed by rescaling, splits off $As\simeq A$. Thus $L$ splits off in $B$, and $P=B/L$ is projective with $P=\mathfrak m P$.

Such a $P$ is zero even in infinite rank. The matrix of a projection from a free module onto $P$ has entries in $\mathfrak m$. A fixed vector has finite support, and on those indices the identity minus the corresponding finite submatrix is invertible. This proves \textup{(1)}.

\emph{Separated case.}
Each $E_i$ is separated, so $E_i=\mathfrak m E_i$ forces $E_i=0$ for $i\ne0$. The $A$-linear operator $T_B-s(\omega)_0$ kills $L$, hence maps $B$ into every $\mathfrak m^n B$ by \eqref{eq:sectionspan}. Thus it vanishes. Evaluation at the vacuum now identifies $E_0$ with $C$ by \eqref{eq:vactrans}.

For $c\in C$ its field is constant and satisfies \eqref{eq:constantfield}. Skew symmetry gives commutativity on $C$. These identities prove both the algebra assertion and multiplicativity of the evaluation map \eqref{eq:constantbase}. The criterion follows from $I=\operatorname{Ann}_A\vac_B$.

Finally, for $c\in C$ choose $a_1\in A$ with $c-a_1\vac_B\in\mathfrak m C$. Given $a_n$ with error in $\mathfrak m^n C$, use $C=A\vac_B+\mathfrak m C$ to correct it by an element of $\mathfrak m^n$ to order $n+1$. If $A$ is complete and separated the limit represents $c$ because $C$ is separated.
\end{proof}

If $\mathfrak m$ is nil, meaning that each of its elements is nilpotent, $\mathfrak m B$ is a nil ideal of the vertex algebra. Indeed every finite list of scalars from $\mathfrak m$ generates a nilpotent ideal. A section thus exists by \cref{thm:reglift}. In this case $B\mapsto Z_T(B)$ gives a bijection from isomorphism classes of separated lifts to isomorphism classes of separated commutative $A$-algebras $C$ with $C/\mathfrak m C=\C$. The inverse is $C\mapsto V\otimes_\C C$ by \eqref{eq:constantbase} and $\ker T_V=\C\vac$. These operations preserve and reflect flatness, since $V\otimes_\C C$ is a nonempty direct sum of copies of $C$ as an $A$-module.

\subsection{Local base rings and compatible trivializations}

Recall that $\mathfrak m$ is \emph{$T$-nilpotent} if for every sequence $a_1,a_2,\ldots$ in $\mathfrak m$ some initial product $a_1\cdots a_j$ vanishes. The letter $T$ in this ring-theoretic term is unrelated to translation. A nilpotent ideal is $T$-nilpotent, and a $T$-nilpotent ideal is nil by taking constant sequences.

\begin{corollary}\label[corollary]{cor:ungraded}
Let $V$ be a regular VOA of CFT type and $(A,\mathfrak m)$ a commutative local $\C$-algebra with residue field $\C$ and nil maximal ideal. Suppose that $B$ is a lift of $V$ and at least one of the following holds.
\begin{enumerate}
\item The ideal $\mathfrak m$ is $T$-nilpotent.
\item The algebra $B$ is finitely generated as a vertex algebra over $A$.
\item The module $B$ is projective over $A$.
\end{enumerate}
Then there is an $A$-linear vertex algebra isomorphism inducing the prescribed identification
\begin{equation}\label{eq:basequot}
                    B\simeq V\otimes_\C (A/I),\qquad I=\operatorname{Ann}_A B .
\end{equation}
In particular faithfulness, flatness and freeness over $A$ are equivalent and each implies triviality. For a sequence of such lifts with $A_{j+1}\twoheadrightarrow A_j$ and $B_{j+1}\otimes_{A_{j+1}}A_j\simeq B_j$ respecting the special fibers, the isomorphisms can be chosen to commute with these reductions. For graded data the isomorphisms can be taken graded. They then preserve any conformal vectors lifting $\omega$ and inducing the given gradings.
\end{corollary}

\begin{proof}
Choose a section $s$ by \cref{thm:reglift}. By \eqref{eq:sectionspan} it suffices to show that the quotient $Q=B/L$ is zero. We know $Q=\mathfrak m Q$. Case~\textup{(3)} was proved in \cref{prop:constantbase}.

In case~\textup{(1)}, a nonzero $q_0\in Q$ would give a sequence with $a_1\cdots a_jq_j\ne0$ for every $j$. Indeed expand $q_{j-1}$ as a finite sum of terms $a q$ with $a\in\mathfrak m$ and keep one term that survives multiplication by $a_1\cdots a_{j-1}$. This contradicts $T$-nilpotence.

In case~\textup{(2)}, choose a finite generating set for $B$ as a vertex algebra. Writing each generator in $L+\mathfrak m B$ uses only finitely many scalars in $\mathfrak m$. They generate a nilpotent ideal $J$. Now $L+JB$ is a vertex subalgebra containing the generators, hence equals $B$. Thus $Q=JQ=0$.

Formula \eqref{eq:basequot} gives freeness when $I=0$. Conversely a flat lift is faithful. For $0\ne b\in A$, flatness embeds $(b)\otimes_A B=B/\operatorname{Ann}_A(b)B$ into $B$ with image $bB$. The source surjects onto $V$ since $\operatorname{Ann}_A(b)\subseteq\mathfrak m$.

For $A_{j+1}\twoheadrightarrow A_j$ and $B_{j+1}\otimes_{A_{j+1}}A_j\simeq B_j$, the kernel of $B_{j+1}\to B_j$ is generated by a nil ideal of scalars. Lift the chosen section at stage $j$ by \cref{thm:reglift}. The maps \eqref{eq:sectionspan} at successive stages now commute with reduction by construction.

Use graded lifts throughout when a grading is given. In the trivialization over $A/I$, the difference of two lifting conformal vectors has weight two and modes $0,1$ zero, since both give translation and the grading. This forces every coefficient of the difference to be zero. Indeed for $v\in V_2$ with $v_0=0$, regularity and \cref{prop:vacext} give $v=Tu$ for $u\in V_1$. If also $v_1=-u_0=0$, the same argument in weight one gives $u\in TV_0=0$. This proves the last assertion.
\end{proof}

For example, over $A=\duals$ the algebra $V$ with $\e$ acting by zero has the required special fiber but is not free. Here $I=(\e)$, so the quotient in \eqref{eq:basequot} is necessary.

\subsection{Which local rings suffice for flat lifts?}\label{sec:perfect}

\begin{theorem}\label{thm:perfect}
Fix a regular VOA $V$ of CFT type and a commutative local $\C$-algebra $(A,\mathfrak m)$ with residue field $\C$. The following are equivalent.
\begin{enumerate}
\item Every flat lift of $V$ over $A$ is trivial by an isomorphism inducing the prescribed identification.
\item Every faithful lift of $V$ over $A$ is trivial in the same sense.
\item The ideal $\mathfrak m$ is $T$-nilpotent.
\end{enumerate}
\end{theorem}

\begin{proof}
Under \textup{(3)} use \cref{cor:ungraded}. If \textup{(3)} fails, take a sequence $(a_i)$ with all initial products nonzero and put
\[
                 D=\varinjlim(A\xrightarrow{a_1}A
                          \xrightarrow{a_2}A\xrightarrow{a_3}\cdots).
\]
This is flat as a filtered colimit of free modules. The initial unit survives, yet $D=\mathfrak m D$. Give $A\oplus D$ the commutative algebra structure with $D^2=0$. Then $B=V\otimes_\C(A\oplus D)$ is a faithfully flat lift of $V$. It cannot be trivial since $Z_T(B)$ strictly contains the $A$-span of the vacuum.
\end{proof}

The counterexample over $\C[[t]]$ uses $a_i=t$ throughout. It becomes trivial modulo every power of $t$ and is not separated. Here is a separated example over a ring with nil maximal ideal.

\begin{example}\label[example]{ex:separated}
Put
\[
 A=\C[x_1,x_2,\ldots]/(x_i^2\mid i\ge1),\quad
 \mathfrak m=(x_1,x_2,\ldots),\qquad
 C=\varinjlim_i A[t_i],\quad t_i\longmapsto x_i(1+t_{i+1}).
\]
The ideal $\mathfrak m$ is nil but $x_1\cdots x_j\ne0$ for every $j$. The algebra $C$ is flat as a filtered colimit of polynomial rings, and $C/\mathfrak m C=\C$, so it is faithfully flat. Map $C$ to the $\mathfrak m$-adic completion $\widehat A$ by
\[
                 t_i\longmapsto\sum_{j\ge i} x_i x_{i+1}\cdots x_j .
\]
This map is injective. Indeed take a representative and pass to stage $l+1$ with $l$ at least the original index and every variable index occurring in its coefficients. The result is $a+b t_{l+1}$ with $a,b$ involving only $x_1,\ldots,x_l$, since the first substitution kills the higher powers. The square-free monomials with no index beyond $l$ recover $a$ in the image. Those whose only further index is $l+1$ recover $b$. This proves injectivity, hence separation since $\mathfrak m^n C$ maps to zero modulo $\mathfrak m^n$. The image of $t_1$ is not in $A$.

For any regular $V$ of CFT type the lift $V\otimes_\C C$ is therefore separated and faithfully flat, but its kernel of translation strictly contains $A\vac$. All reductions modulo $\mathfrak m^n$ are trivial by \cref{cor:ungraded}.
\end{example}

\begin{proposition}\label[proposition]{prop:complete}
Let $(A,\mathfrak m)$ be a commutative local $\C$-algebra with residue field $\C$. Suppose $B$ is a vertex algebra over $A$ whose special fiber is a nontrivial simple VOA $V$ of CFT type. Use the ordinary lower truncation axiom, so $u_p v=0$ in $B$ for all sufficiently large $p$ for each $u,v\in B$. Then $B$ is complete and separated for its $\mathfrak m$-adic topology if and only if $\mathfrak m^n B=0$ for some $n$.

In particular when $V$ is also regular, every such complete separated $B$ has the form \eqref{eq:basequot}. A complete separated flat lift exists precisely when $\mathfrak m$ is nilpotent.
\end{proposition}

\begin{proof}
For necessity choose a nonzero homogeneous $b\in V$ of positive weight. By simplicity and \eqref{eq:singlemode}, some homogeneous $a$ has $a_p b=\vac$, necessarily with $p=\wt a+\wt b-1\ge0$. Lift $a,b$ to $u,v\in B$. By truncation the closed submodules
\[
       K_j=\{v\in B\mid u_p v=0\text{ for every }p\ge j\},
                  \qquad j=1,2,\ldots ,
\]
cover $B$. The modes are continuous by $A$-linearity. The $\mathfrak m$-adic topology is completely metrizable by the hypotheses. By the Baire category theorem some $K_j$ has nonempty interior, so $\mathfrak m^n B\subseteq K_j$ for some $n$. Put $J=\mathfrak m^n B$. Since $J$ is stable under translation, the identity $[u_k,T_B]=k u_{k-1}$ gives $u_k J=0$ for every $k\ge0$ by descent. In particular $x=u_p v$ is killed by $\mathfrak m^n$, so $x_{-1}J=0$. But $x$ lifts the vacuum, whence
\[
                 J=(\vac_B-x)_{-1}J\subseteq\mathfrak m J .
\]
Separation gives $J=0$. The converse is immediate. In the regular case apply \cref{cor:ungraded} over $A/\mathfrak m^n$. A flat lift is faithfully flat since its special fiber is nonzero, so $\mathfrak m^n=0$ in that case. Conversely $V\otimes A$ works when $\mathfrak m$ is nilpotent.
\end{proof}

Let $V$ be nontrivial and regular of CFT type. Consider lifts $B_n$ over $A_n=\C[t]/(t^n)$ with compatible identifications $B_{n+1}/t^nB_{n+1}\simeq B_n$ respecting the special fibers. By \cref{cor:ungraded} we have compatible isomorphisms
\[
 B_n\simeq V\otimes_\C\C[t]/(t^{d_n}),\qquad
 1\le d_n\le n,\qquad d_n=\min(n,d_{n+1}).
\]
Indeed the annihilator in $A_n$ is $(t^{d_n})$, and reducing the algebra at stage $n+1$ gives the last equality. If $d_n<n$ at some stage, all later $d_j$ equal $d_n$ and the system stabilizes.

If the lifts are flat, then $d_n=n$ for every $n$. The inverse limit is then $V[[t]]$ as a module with continuous mode products. These products satisfy lower truncation modulo each $t^n$. To see why no common cutoff need exist, take $a_p b=\vac$ as in the proof. Since $a_j b=0$ for $j>p$, commuting $a_{p+k}$ past powers of $T$ gives
\[
            a_{p+k}e^{tT}b\equiv\binom{p+k}{k}t^k\vac
                          \pmod{t^{k+1}V[[t]]}\qquad(k\ge0).
\]
Thus the single pair $a,e^{tT}b$ has nonzero products at arbitrarily large indices in the inverse limit.

\begin{proof}[\hypertarget{proof-rigidityintro}{Proof} of \cref{thm:rigidityintro}]
Parts~\textup{(1)} and~\textup{(2)} follow from \cref{cor:ungraded}, using the graded assertion with $I=0$ for the first part. Part~\textup{(3)} is \cref{thm:perfect}. For the strongly rational case of part~\textup{(1)} the independent proof in \cref{thm:split} already suffices for the finiteness argument.
\end{proof}

\subsection{Low-degree cohomology}

For clarity we record the consequences for two cohomology theories without grading conditions. The first uses all derivations in degree one. The second divides by inner derivations.

\begin{corollary}\label[corollary]{cor:chiralcoh}
Let $V$ be regular of CFT type, $W$ a weak $V$-module and $T_*$ any translation on $W$ satisfying $[T_*,Y_W(a,z)]=\partial_zY_W(a,z)$. Set
\[
 N=T_*-T_W,\qquad U=\{\varphi(\vac)\mid\varphi\in\operatorname{Hom}_V(V,W)\},
\]
where the module maps in this formula concern the weak module structure alone. For the cohomology of \cite[Section 3]{Liberati} one has
\[
 H^1(V,W)\simeq W/(T_*W+U),\qquad H^2(V,W)=0 .
\]
For the chiral cohomology of \cite[Section 4.3]{BDSK} one has
\[
 H^0_{\rm ch}(V,W)\simeq U/NU,\qquad
 H^1_{\rm ch}(V,W)=H^2_{\rm ch}(V,W)=0.
\]
In both formulas the module translation is $T_*$.
\end{corollary}

\begin{proof}
\Cref{thm:reglift} shows that every derivation is given by
\[
             a\longmapsto \Res_z e^{zT_*}Y_W(a,-z)u .
\]
Here $N$ commutes with the action of $V$ and $U=\ker T_W$ by \eqref{eq:vactrans}. Thus the kernel in $u$ is $T_*W+U$ by the \hyperlink{proof-shiftker}{translation formula} after \cref{prop:vacext}. Also $U\cap T_*W=NU$. Indeed the projection onto the weight-zero part of the $V$-isotypic summand has image $U$, commutes with $N$ and kills $T_W W$.

This gives the first cohomology in \cite{Liberati}. For the second use the square-zero extension constructed from a cocycle in \cite[Theorem 4.2, (4.1)]{Liberati}. A section from \cref{thm:reglift} preserves the vacuum and commutes with translation, so its difference from the vector space section is a one-cochain whose coboundary is the cocycle up to sign.

For chiral cohomology use \cite[Proposition 4.4]{BDSK}. The displayed derivations are precisely the inner ones of \cite[(4.17)]{BDSK}, by expanding the opposite field. Thus the Casimirs are $(T_*W+U)/T_*W$, and the first cohomology is zero. In degree two the extensions are allowed to be non-unital and are split as $\C[T]$-modules. Choose a translation-invariant lift $e$ of the vacuum in such an extension. Its field is a constant operator $P=e_{-1}$. This operator acts as the identity on the ideal and quotient, so $(P-1)^2=0$. The iterate formula gives $Y(e_{-1}e,z)=P^2$. Therefore $2e-e_{-1}e$ is killed by translation and has field $2P-P^2=1$. Skew symmetry gives creation, so this is a vacuum. Apply \cref{thm:reglift} to obtain a splitting as vertex algebras. This proves the last vanishing.
\end{proof}

\section{The numerical cutoff for the \texorpdfstring{$C_2$}{C2}-algebra}\label{app:sharpsteps}

The doubling argument \eqref{eq:jumpdouble} suffices for a finite test. Here we prove the smaller cutoff of \eqref{eq:BD}. The argument concerns the weights of basis vectors even if the $C_2$-algebra is infinite dimensional.

\begin{proposition}\label[proposition]{prop:sharpsteps}
Let $V$ be a VOA of CFT type. List the weights of a homogeneous basis of $R_V$ in nondecreasing order with multiplicities, starting at $r_1=0$. Then $r_j\le4(1.565)^j$ for each index in the list.
\end{proposition}

We first count the weights at which products with one input of bounded weight can miss a vector. Elsewhere we use the orders of a rational function to constrain the last three weights. Two identities for modes then rule out long runs of nearly maximal growth. We keep the numerical induction until the end.

\subsection{Weights missed by products with a small input}

Fix a positive integer $k$ and a nonzero $\lambda\in (R_V)_k^*$. Regard $\lambda$ as a functional on $V$ by pullback to $V_k$ and extension by zero in every other weight. For a product of output weight $k$ with input weights $s,t<k$, define its excess by
\[
                         n=s+t-k .
\]
The mode index is $n-1$. Say that $\lambda$ detects the pair $s,t$ if it is nonzero on some such product. Necessarily $n\ge0$, and the inputs can be exchanged up to sign since $\lambda$ kills translates.

For an integer $b\ge2$, call a positive weight $k$ exceptional if $(R_V)_k$ has a nonzero dual vector $\lambda$ satisfying
\begin{equation}\label{eq:weightjump}
        \lambda(a_p v)=0\qquad
          (\wt a\le b,\quad\wt v<k,\quad\wt a_pv=k).
\end{equation}
We first bound their number and then study consecutive nonexceptional weights.

\begin{lemma}\label[lemma]{lem:jumpcount}
Let $D\ge2$ be an integer and let $d=\dim(R_V)_{\le2D}\le D$ for a VOA $V$ of CFT type. With $b=2D-2$, at most $d-1$ positive weights are exceptional in the sense of \eqref{eq:weightjump}.
\end{lemma}

\begin{proof}
Write $o(a)=a_{\wt a-1}$ on homogeneous states and extend by linearity. Let $E$ be $V_{\le 2D}$ modulo the span of the circle products $a\circ u$ with $\wt a+\wt u+1\le2D$. Then $\dim E\le d$, since their highest terms are $a_{-2}u$. For each exceptional weight $k$ take $\lambda$ as in \eqref{eq:weightjump} and $w\in V_k$ with $\lambda(w)=1$. Use also $k=0$ with the vacuum and its coefficient functional. The functionals
\[
                         a\longmapsto\lambda(o(a)w)
\]
descend to $E$. When $a$ or $u$ is the vacuum this follows from $\vac\circ u=0$ and $o(Ta+(\wt a)a)=0$. Otherwise both weights are at most $2D-2$. Take $p=\wt a$, $q=\wt u$ and $n=-2$ in the untwisted identity \eqref{eq:logborch}. Its right side is $o(a\circ u)$ and every term on the left ends with a positive-degree mode acting from below $k$. Thus \eqref{eq:weightjump} applies, or the lower weight is negative for $k=0$.

With $n=-1$ and $q=\wt u-1$ instead, the right side is $o(a*u)$ and the sole term which can survive on the left is $o(a)o(u)$. For $a=\omega$, $o(\omega)$ acts by $k$ on $V_k$. Iterating shows that the displayed functional has value $k^j$ on the $j$th left multiplication of $\vac$ by $\omega$ in Zhu's product, for $0\le j\le D$. These states have weights at most $2j$, so the inputs to each multiplication have weights at most $2D-2$. Any $d+1$ distinct values of $k$, including zero, would give a nonsingular Vandermonde matrix of size $d+1$ on $E$. This proves the assertion.
\end{proof}

\subsection{A bound on the total order at infinity}

We use a restriction on all the inputs to a product of modes at once. For the fixed $k,\lambda$ and each weight $0<s<k$ put
\[
 \rho(s)=\min\big(\{s\}\cup
     \{s+t-k\mid t<k,\ \lambda\text{ detects }s,t\}\big).
\]
Thus $\lambda(a_{i-1}v)=0$ for $\wt a=s$ and $i<\rho(s)$, since then $\wt v=k-s+i<k$ for a contribution in weight $k$.

\begin{lemma}\label[lemma]{lem:manyorders}
Let $V$ be a VOA of CFT type, $k>0$ and $0\ne\lambda\in(R_V)_k^*$. If $\lambda$ is nonzero on a word of modes on the vacuum with letter weights $0<s_i<k$, then
\begin{equation}\label{eq:manyorders}
                     2\Big(\sum_i s_i-k\Big)\ge\sum_i\rho(s_i).
\end{equation}
If $\lambda$ detects a pair, one may apply this estimate after expanding each input into negative strings in homogeneous representatives of $R_V$. The total letter weight does not increase, and drops by at least one if either input belongs to $C_2(V)$.
\end{lemma}

\begin{proof}
Use the nonzero rational function
\[
         f=\lambda\big(Y(a^1,z_1)\cdots Y(a^l,z_l)\vac\big).
\]
It is homogeneous of degree $k-\sum_i s_i$ and translation invariant since $\lambda T=0$. Its only possible poles are on the diagonals, by locality and creation. Put each input first in turn. By the definition of $\rho(s_i)$ the order at $z_i=\infty$ is at least $\rho(s_i)$. This bound persists when the other coordinates vary near any distinct finite values. Indeed, after clearing the diagonal poles the bound is a degree bound on the numerator in $z_i$.

To count all these orders in one variable, choose distinct $u_i$ with $f(u_1,\ldots,u_l)\ne0$ and put
\[
                  F(t)=f\big((t-u_1)^{-1},\ldots,(t-u_l)^{-1}\big).
\]
The arguments never collide at a finite $t$. At $u_i$ only the $i$th argument goes to infinity, so $F$ has order at least $\rho(s_i)\ge0$ there. Thus $F$ is a polynomial. Subtract $1/t$ from every argument and use homogeneity to get
\[
 F(t)=t^{2(\sum_i s_i-k)}
       f\left(\frac{u_1}{1-u_1/t},\ldots,\frac{u_l}{1-u_l/t}\right).
\]
Its degree is exactly $2(\sum_i s_i-k)$. Counting the zeros at the $u_i$ proves \eqref{eq:manyorders}.

To expand the inputs, subtract representatives in each weight and write the remainder as a sum of $d_{-2}e$. The two weights sum to one less than the original weight. Expand $d,e$ in negative strings by \cref{lem:negativewords}\textup{(1)}. The iterate identity and the ordering in the proof of that lemma express $d_{-2}e$ in negative strings of total letter weight at most $\wt d+\wt e$. Now expand the modes of both original inputs by \eqref{eq:iterate} on the given vectors, omitting vacuum letters. At least one word survives. We can retain the two groups of letters coming from the original inputs, even if the modes are interleaved.
\end{proof}

\subsection{Constraints on neighboring weights}

Use the list $r_i$ of \cref{prop:sharpsteps}. Fix $b\ge2$. Take $j\ge4$ and put
\[
                k=r_j,\quad m=r_{j-1},\quad\ell=r_{j-2},\quad q=r_{j-3}.
\]
We consider the inequalities
\begin{equation}\label{eq:largerstep}
           \max(m+b,2\ell+b,m+q)<k\le2m .
\end{equation}

\begin{lemma}\label[lemma]{lem:weightjump}
Suppose \eqref{eq:largerstep} holds and $k$ is nonexceptional. Then
\[
               0\le D_j=m+\ell-k<b,\qquad m>\ell+b .
\]
Every detected pair has excess at least $D_j$, and the mode of index $D_j-1$ induces a surjection
\[
                   (R_V)_m\otimes(R_V)_\ell\longrightarrow(R_V)_k.
\]
If $m\le2\ell$, we also have
\begin{equation}\label{eq:reversejump}
                    D_{j-1}=\ell+q-m>D_j.
\end{equation}
\end{lemma}

\begin{proof}
Fix $\lambda\ne0$ as above. We will use the same count with $L=m$ and $L=\ell$. For $b<L\le m$ let $p$ be the least excess of a detected pair with one input of weight below $L$. Nonexceptionality gives a detected pair with one input of weight at most $b$ and the other of weight at most $k-1$. Thus $p$ exists and $0\le p<b$. Expand such a pair of excess $p$ as in \cref{lem:manyorders}, obtaining letters of weights $s_i$ in $R_V$. Put $t=\sum_i s_i-k\le p$. Call the letters of weight at least $L$ high. They all come from the other input, so their total weight $H$ is less than $k$.

\emph{If the expansion lowers the excess.}
Suppose $t<p$ and $k>H+b$. By \eqref{eq:manyorders},
\[
        \sum_i\rho(s_i)\le2t<2p,\qquad
        k\le t+\sum_i\big(s_i-\rho(s_i)\big).
\]
For $s<L$ we have $\rho(s)\ge\min(s,p)$. Thus there is at most one letter of weight $r$ in $[p,L)$, and all smaller letters contribute zero to the last sum. There must be such a letter, since otherwise $k\le t+H<H+b$. Its contribution is at most $r-p$, so
\begin{equation}\label{eq:singlelowletter}
             k< r+\sum_{s_i\ge L}\big(s_i-\rho(s_i)\big).
\end{equation}

\emph{First take $L=m$.}
There is at most one high letter since $H<k\le2m$. Thus $k>H+b$. If $t<p$, then \eqref{eq:singlelowletter} and $k>m+q$ force a high letter of weight $m$ and $r=\ell$. Hence $k<m+\ell$ and $m>\ell+b$ by \eqref{eq:largerstep}. Now $\rho(m)\ge p$ too. Indeed a partner below $m$ gives excess at least $p$, and one of weight at least $m$ gives at least $2m-k>m-\ell>b$. The two letters would contribute at least $2p$, a contradiction.

Thus no detected pair attaining $p$ can have an input in $C_2(V)$, since that would give $t<p$. Both input weights therefore occur in $R_V$. Only $m,\ell$ are possible by \eqref{eq:largerstep}, so $p=D_j$ for every $\lambda$. In particular $k\le m+\ell$ and $m>\ell+b$. A pair with both weights at least $m$ has larger excess. The mode at excess $D_j$ on weights $m,\ell$ consequently descends on both inputs, and every nonzero functional on the target detects its image. This gives the surjection.

\emph{Now take $L=\ell$ when $m\le2\ell$.}
Here $\ell>b$ since $m+b<k\le m+\ell$. One input of a pair attaining the new $p$ belongs to $C_2(V)$, since otherwise their weights would sum to at most $m+q<k$. Thus $t<p$. High letters have weights $m$ or $\ell$, with $H<k\le m+\ell$, so $H\le2\ell$. Indeed a letter of weight $m$ must occur alone among the high letters, and $3\ell\ge m+\ell$ rules out three letters of weight $\ell$. Again $k>H+b$. In \eqref{eq:singlelowletter} we have $r\le q$, forcing $H>m$. Hence the high letters are two copies of weight $\ell$. Each contributes at least $D_j$ to the sum of the $\rho(s_i)$. It follows that
\[
        k<q+2\ell-2D_j,\qquad
        D_{j-1}+D_j=q+2\ell-k>2D_j,
\]
as required.
\end{proof}

\subsection{Excluding three consecutive steps}

\begin{lemma}\label[lemma]{lem:reversejump}
Three consecutive indices cannot all satisfy \eqref{eq:largerstep} with nonexceptional weights.
\end{lemma}

\begin{proof}
Suppose they do, at $a,a+1,a+2$. Applying \eqref{eq:reversejump} twice gives
\[
                         D_a>D_{a+1}>D_{a+2}\ge0 .
\]
For $j=a,a+1$ the weight $k=r_j$ has multiplicity one and $(R_V)_{k+1}=(R_V)_{k+2}=0$. The weight $r_{a-1}$ also has multiplicity one, since $r_a$ is nonexceptional and \cref{lem:weightjump} gives $r_{a-1}>r_{a-2}+b$. For $j=a-1,a,a+1$ choose $0\ne\lambda_j\in(R_V)_{r_j}^*$. As $u_0$ preserves $C_2(V)$, we can write $\lambda_j u_0=\alpha_j(u)\lambda_j$ for $u\in V_1$. Write $\lambda=\lambda_j$ when working at weight $r_j$. 

For $j=a,a+1$ use $k,m,\ell,q$ as in \cref{lem:weightjump}. Then $\lambda$ kills $x_{-1}y$ on positive-weight inputs. Indeed the product descends to $R_V$, and two positive weights below $k$ cannot sum to $k$ since $2\ell<k<\ell+m<2m$ and every weight of $R_V$ strictly below $\ell$ is at most $q$, with $m+q<k$. If $D_j\ge2$, it also kills $x_0y$ on inputs of weights below $k$, since that product has excess one.

On $V_{k+1}$ we have
\begin{equation}\label{eq:jumpcharge}
                \lambda u_1=\frac{\alpha_j(u)}{2k}\lambda L(1).
\end{equation}
Both sides agree on translates by the commutators with $T$. Both kill $x_{-2}y$ on positive inputs, since the only terms outside $C_2(V)$ in commuting to the right are $(u_0x)_{-1}y$ and $2(\wt x)x_{-1}y$, respectively. This proves \eqref{eq:jumpcharge} since $(R_V)_{k+1}=0$.

Take a detected product $x_{D_j-1}y$ with $x$ of weight $m$ and $y$ of weight $\ell$. Apply \eqref{eq:jumpcharge} to $x_{D_j-2}y$. Terms lowering either input by one have smaller excess and vanish by \cref{lem:weightjump}. The terms left use $u_0x$ and $(2m-D_j)x$, respectively. Since $(R_V)_m$ is a line, $u_0$ acts on it by $\alpha_{j-1}(u)$. The product factors through the two quotient spaces, so dividing by $\lambda(x_{D_j-1}y)\ne0$ gives
\[
                      \alpha_{j-1}=\frac{2m-D_j}{2k}\alpha_j .
\]
For $j=a+1$ exchanging the inputs also gives $\alpha_{j-2}=(2\ell-D_j)\alpha_j/(2k)$. We can now read off $\alpha_a=0$. Indeed set $m=r_a$ and $\ell=r_{a-1}$. The two expressions for $\alpha_{a-1}$ are
\[
   \alpha_{a-1}=\frac{2\ell-D_a}{2m}\,\alpha_a
               =\frac{2\ell-D_{a+1}}{2m-D_{a+1}}\,\alpha_a .
\]
Since $0<D_{a+1}<D_a<b<\ell$, the second fraction has larger numerator and smaller denominator, all positive. Subtraction therefore gives $\alpha_a=0$.

\emph{The Virasoro relation.}
Return to $j=a$, so $k=r_a$, $m=r_{a-1}$ and $\ell=r_{a-2}$. We now have $\alpha_a=0$ and $D_a\ge2$. By \eqref{eq:jumpcharge}, $\lambda u_1=0$. Take $v\in V_1$ and $w\in V_k$ with $\lambda(w)=1$. Writing $u_1v=\eta\vac$ gives
\[
       0=\lambda u_1(v_{-1}w)=\alpha_a(u_0v)+\eta=\eta ,
\]
since $\lambda(v_{-1}u_1w)=0$.

We next show that $\lambda u_2=0$ on $V_{k+2}$. It suffices to check translates and $x_{-2}y$ with both weights positive. Use $[u_2,T]=2u_1$ and
\[
         [u_2,x_{-2}]=(u_0x)_0+2(u_1x)_{-1}+(u_2x)_{-2}.
\]
For the first term when one input has weight one use $\alpha_a=0$ and skew symmetry. The middle term has no scalar contribution since $u_1V_1=0$. Now $[u_2,L(-2)]=2u_0-(L(1)u)_{-1}$. The left side on $w$ pairs to zero with $\lambda$. Indeed $\lambda u_2=0$ on $V_{k+2}$ and $\lambda(\omega_{-1}u_2w)=0$ by the vanishing on products of positive weights. On the right $\lambda u_0w=\alpha_a(u)=0$ and $\lambda(w)=1$. Hence $L(1)u=0$.

It remains to compare $\lambda L(2)$ and $\lambda L(1)^2$ on $V_{k+2}$. On $V_{k+1}$ the Virasoro relations give
\[
         \lambda L(2)T=3\lambda L(1),\qquad
         \lambda L(1)^2T=(4k+2)\lambda L(1).
\]
On $x_{-2}y$ with both inputs of positive weight the two functionals vanish. Indeed a commutation past $x_{-2}$ leaves, modulo $C_2(V)$, only products of indices $-1,0$ after the indicated operators have acted. Weight-one inputs cause no exception now that $\alpha_a=0$ and $L(1)V_1=0$. Since $(R_V)_{k+2}=0$, this proves $\lambda L(2)=3\lambda L(1)^2/(4k+2)$. Apply this identity to $x_{D_a-3}y$ with the detected inputs used for \eqref{eq:jumpcharge}. Again terms lowering either input have smaller excess and vanish. Putting $p=2m-D_a$ we obtain
\[
            0=3m-D_a-\frac{3(p+1)p}{4k+2}
              =\frac{D_a}2+\frac{3p(2k-p)}{4k+2}>0 ,
\]
a contradiction.
\end{proof}

\subsection{Counting the possible steps}

\begin{proof}[Proof of \cref{prop:sharpsteps}]
If $\dim(R_V)_{\le 2d}>d$ for every $d\ge1$, then $r_{d+1}\le2d$ and we are done. Otherwise take the least $d$ with $\dim(R_V)_{\le2d}\le d$. We may assume $V$ nontrivial, so $d\ge2$ by $r_2\le2$. There are exactly $d$ basis vectors through $2d-2$ and still only $d$ through $2d$. Put $b=2d-2$. We already have $r_j\le 2(j-1)$ for $j\le d$. In the rest of the proof we consider only indices for which the basis vector exists.

We first isolate what we need from the preceding lemmas. For $j\ge d+2$, call the step at $j$ large if
\begin{equation}\label{eq:fastjump}
       r_j>\max(8,\,2H_{j-1},\,r_{j-1}+b,\,2r_{j-2}+b,\,r_{j-1}+r_{j-3}).
\end{equation}
Then \eqref{eq:jumpdouble} gives $r_j\le2r_{j-1}$ and $r_{j-1}>\max(4,H_{j-1})$, so $r_{j-1}\le2r_{j-2}$. Thus \eqref{eq:largerstep} holds. There are two possibilities.
\begin{enumerate}
\item The weight $r_j$ is exceptional. We charge a factor of two for this step. By \cref{lem:jumpcount} there are at most $d-1$ such steps, since their weights are strictly increasing.
\item The weight is nonexceptional. By \cref{lem:weightjump} we have $r_i\le r_{i-1}+r_{i-2}$ for both $i=j-1,j$. Also
\[
         r_{j-2}+b<r_{j-1}\le r_{j-2}+r_{j-3}.
\]
Thus $r_{j-3}>b$ and $j\ge d+4$. By \cref{lem:reversejump} a run of such steps has length at most two.
\end{enumerate}

Use a comparison sequence that doubles at the exceptional large steps and otherwise grows by $\beta=1.565$. Put
\[
        P_d=4\beta^d(\beta/2)^{d-1},\qquad
        P_j/P_{j-1}=\begin{cases}
           2 &\text{in case \textup{(1)}},\\
           \beta &\text{otherwise}
        \end{cases}\quad(j>d).
\]
Since the first ratio occurs at most $d-1$ times, $P_j\le4\beta^j$. Set $P_{d-1}=P_d/\beta$. For $j\ge d$ we have
\[
       b\le\tfrac7{12} P_d,\qquad
       P_j\ge Q_j=\frac8\beta\,(\beta^2/2)^j\ge(j+2)^2/4.
\]
Indeed $P_d=Q_d$ and $\beta>\beta^2/2$. By consecutive ratios $Q_i/(2i-2)$ for $i\ge2$ is least at $i=6$ and $Q_i/(i+2)^2$ is least at $i=8$. Substitution at those two indices suffices.

\emph{A shift to absorb the additive term.}
We prove $s_j:=r_j+2b/3\le P_j$ for $j\ge d$. The shift leaves just $b/3$ in the implication
\[
       r_j\le2r_{j-2}+b\quad\Longrightarrow\quad
       s_j\le2s_{j-2}+b/3\le 2.2P_{j-2}
\]
under the induction hypothesis, since $b/3\le(7/36)P_d$.

We have $s_d\le5b/3<P_d$. By \eqref{eq:BD} we have $H_i\le(i+1)^2/8$ (check $i=1,2$ separately). Thus $H_d\le P_d/2$. Since $b\ge2$, \eqref{eq:jumpdouble} gives
\[
       s_{d+1}\le\max\{2b,H_d\}+2b/3\le(14/9)P_d<P_{d+1}.
\]
For $j\ge d+2$ we have $\max(8,2H_{j-1})\le P_{j-1}$ since $Q_3>8$. Also $r_{d-1}\le b\le P_{d-1}$. Hence if the step is not large, the five bounds in \eqref{eq:fastjump} and induction give
\[
 \frac{s_j}{P_j}\le
 \frac{\max(P_{j-1}+P_{j-3},\,2.2P_{j-2})}{P_j}
 \le\max\big(\beta^{-1}+\beta^{-3},\,2.2\beta^{-2}\big)<0.9 .
\]
Here $b\le P_{d-1}$ absorbs the additive term in $r_j\le r_{j-1}+b$. The margin below one allows two consecutive steps of the form $r_i\le r_{i-1}+r_{i-2}$.

\emph{Large steps.}
In case \textup{(1)}, $s_j\le2s_{j-1}\le P_j$. Suppose a run in case \textup{(2)} starts just after $j$, so $j\ge d+3$. Then $s_j\le0.9P_j$ even when $j$ was in case \textup{(1)}, since the first step at $j+1$ in case \textup{(2)} also bounds the preceding step. Thus $s_j\le s_{j-1}+s_{j-2}\le(1+1/\beta)P_j/2$ when $P_j=2P_{j-1}$. For the first step of the run and, if present, the second, the same Fibonacci inequality gives
\[
   s_{j+1}/P_j\le0.9+1/\beta<\beta,\qquad
   s_{j+2}/P_j\le1.8+1/\beta<\beta^2 .
\]
This completes the induction.
\end{proof}

\subsection{An alternative input to the doubling argument}

\begin{remark}\label[remark]{rem:alternative}
For the finite test of \cref{lem:spread} with cutoff $2^D$, one can avoid pseudo-traces and \eqref{eq:poltr}. The dimension bound, regular singularity and rationality argument in \cref{lem:poltr} use only the one-point functions of \cite{DLM}.

Let $D=\dim R_V$ for the $C_2$-cofinite VOA of \cref{lem:poltr} and let $m\le D$ be the dimension of the space of these one-point functions. To bound the exponents, consider any one of them. By \cite[Theorem 6.5]{DLM}, or by the system in \cref{lem:poltr}, the expansions are finite sums of $q^\lambda$ times power series in $q$ with polynomial dependence on $\log q$. Group exponents modulo $\Z$ on all the lifts together. In any nonzero group take the least exponent $\lambda$ and at this exponent the highest power of $\log q$ occurring on any lift. Its coefficient is a nonzero linear functional $\alpha$ on $V$. It vanishes on $O(V)$, the span of the circle products in Zhu's algebra. Indeed, with the normalizations of \cite[(5.1)--(5.2)]{DLM}, the two constant kernels in (C3) are $1$ and
\[
 x^{-2}-\sum_{j\ge2}\frac{(2j-1)B_{2j}}{(2j)!}x^{2j-2}
       =\frac{e^x}{(e^x-1)^2}+\frac1{12}.
\]
The second residue is $a\circ b+a[0]b/12$ by \eqref{eq:ordinaryres}. The first relation kills the extra term. This is the form of \cite[Lemma 9.2(c)]{DLM} needed here. Condition (C4) gives
\[
        \lambda\,\alpha(v)=
             \alpha\big((\omega-(c/24)\vac)*v\big).
\]
Indeed the constant kernel for the derivative in (C4) is $1/(e^x-1)+1/2$ acting on $Y[\omega-(c/24)\vac,x]v$. Changing variables $z=e^x-1$ gives the indicated Zhu product minus $\omega[0]v/2$, which $\alpha$ kills by (C3). Differentiating the logarithm lowers its degree. Thus $\lambda+c/24$ is an eigenvalue of multiplication by $[\omega]$ on $A(V)$. This algebra is finite-dimensional, since the highest term of $a\circ b$ is $a_{-2}b$. On the factors of a composition series of the regular module the central element acts by lowest weights, by Zhu's correspondence \cite[Section 2.2]{Zhu}. In particular $\lambda\ge h_{\min}-c/24$.

This proves the same Wronskian inequality and nonnegativity of $c-24h_{\min}$ using just these one-point functions. In the above $m$-dimensional representation, the identity is a linear combination of $\tht^j$ for $1\le j\le m$ by Cayley--Hamilton. Since $\sh^2$ acts identically in weight zero, each ordinary character $\chi$ is a linear combination of $\chi|_0\sh\tht^j\sh$. Take $\chi$ of weight $h_{\min}$. The imaginary part of $\sh\tht^j\sh(iY)$ is $y=Y/(1+j^2Y^2)$. By the triangle inequality and \eqref{eq:twprod},
\[
 \log|\chi(\sh\tht^j\sh(iY))|
 \le \log\chi(iy)
 \le O(1)+(D-1)\sum_{k\ge1}\log(1+e^{-2\pi y k})
 \le O(1)+\frac{(D-1)\pi}{24y}
\]
as $Y\to\infty$. We used $1+(D-1)x\le(1+x)^{D-1}$ and integration of the decreasing summand. Comparing the leading exponential of $\chi(iY)$ gives $c-24h_{\min}\le m^2(D-1)/2$. For the finite tests one may thus replace $5D(D-1)/48$ by $D(D-1)(4+D^2)/48$. Even this last bound is at most $2^D$, by inspection through $D=7$ and successive ratios thereafter. Thus the doubling argument \eqref{eq:jumpdouble} still gives a test through $2^D$. For the improved bound \eqref{eq:BD} we use \cref{prop:hd} as stated.
\end{remark}

\section*{Declarations}
\addcontentsline{toc}{section}{Declarations}

\noindent\textbf{Funding.} This research received no funding.

\medskip
\noindent\textbf{Competing interests.} The author declares no competing interests.

\medskip
\noindent\textbf{Use of generative AI.} The author used ChatGPT Astra6.3 to assist with mathematical arguments, computations, literature searches, and the preparation and revision of the manuscript. For the second version, OpenAI Codex assisted with new arguments, source checks, computations and editing. The author has not yet been able to understand this paper.

\renewcommand{\bibpreamble}{%
\noindent For works listed with an arXiv identifier, references to numbered statements, equations and pages use the version indicated here.\par\smallskip}


\begin{thebibliography}{999}
\addcontentsline{toc}{section}{References}
\raggedright
\bibitem{ABD}
T. Abe, G. Buhl, C. Dong, Rationality, regularity, and $C_2$-cofiniteness, Trans. Amer. Math. Soc. 356 (2004) 3391--3402, \arx{math/0204021v1}.

\bibitem{AK}
D. Addabbo, C.A. Keller, Modularity of vertex operator algebra correlators with zero modes, J. Algebra 692 (2026) 27--69, \arx{2411.08008v2}.

\bibitem{ALell}
V. Alekseev, J. Liu, Strong identities and vector bundles of genus-one coinvariants for admissible affine vertex algebras, \arx{2612.18123v1}.

\bibitem{AMM}
M. Ampagouni, G. Mason, M.H. Mertens, Balanced root systems and a Schellekens-type list for holomorphic vertex operator algebras of central charge $32$, \arx{2602.12312v3}.

\bibitem{AKquasi}
T. Arakawa, K. Kawasetsu, Quasi-lisse vertex algebras and modular linear differential equations, \arx{1610.05865v4}.

\bibitem{AvELell}
T. Arakawa, J. van Ekeren, H. Li, Modular invariance of characters of quasi-lisse vertex algebras, \arx{2605.29921v1}.

\bibitem{BDKM}
J. Bajpai, S. Das, K.S. Kedlaya, J. Mello, On the classification of small cyclotomic integers, \arx{2609.05853v3}.

\bibitem{BakTw}
B. Bakalov, Twisted logarithmic modules of vertex algebras, \arx{1504.06381v1}.

\bibitem{BDSK}
B. Bakalov, A. De Sole, V.G. Kac, Computation of cohomology of vertex algebras, Jpn. J. Math. 16 (2021) 81--154, \arx{2002.03612v2}.

\bibitem{BRL}
P. Benito, J. Rold\'an-L\'opez, Equivalent constructions of nilpotent quadratic Lie algebras, \arx{2203.16305v1}.

\bibitem{BLGIT}
C. B\"ohm, R.A. Lafuente, Real geometric invariant theory, \arx{1701.00643v3}.

\bibitem{BCPT}
J. Berean-Dutcher, C. C\'ordova, J. Parra-Martinez, R. Tuddenham, Computing $F$-symbols from modular data, \arx{2611.24753v1}.

\bibitem{BNRW}
P. Bruillard, S.-H. Ng, E.C. Rowell, Z. Wang, Rank-finiteness for modular categories, J. Amer. Math. Soc. 29 (2016) 857--881, \arx{1310.7050v3}.

\bibitem{BN}
D. Butson, S. Nair, On the deformation theory of chiral quantizations, \arx{2606.27341v1}.

\bibitem{CM}
S. Carnahan, M. Miyamoto, Regularity of fixed-point vertex operator subalgebras, \arx{1603.05645v4}.

\bibitem{CC}
S. Carpi, G. Codogni, Vertex operator algebras, partition functions and Teichm\"uller modular forms, \arx{2605.26972v1}.

\bibitem{Cassels}
J.W.S. Cassels, On a conjecture of R.M. Robinson about sums of roots of unity, J. Reine Angew. Math. 238 (1969) 112--131.

\bibitem{CGGH}
S. Carpi, T. Gaudio, L. Giorgetti, R. Hillier, Haploid algebras in $C^*$-tensor categories and the Schellekens list, Comm. Math. Phys. 402 (2023) 169--212, \arx{2211.12790v3}.

\bibitem{CL}
Y. Chu, Z. Lin, The varieties of Heisenberg vertex operator algebras, Sci. China Math. 60 (2017) 379--400, \arx{1508.02963v3}.

\bibitem{CSZ}
K. Coulembier, M. Stroi\'nski, T. Zorman, Simple algebras and exact module categories, \arx{2501.06629v3}.

\bibitem{CKL}
T. Creutzig, S. Kanade, A.R. Linshaw, Simple current extensions beyond semi-simplicity, Commun. Contemp. Math. 22 (2020) 1950001, \arx{1511.08754v1}.

\bibitem{DAnRoot}
A. D'Andrea, G. Marchei, A root space decomposition for finite vertex algebras, \arx{1112.2969v2}.

\bibitem{DB}
A. Davydov, T. Booker, Commutative algebras in Fibonacci categories, \arx{1103.3537v1}.

\bibitem{CMSY}
T. Creutzig, R. McRae, K. Shimizu, H. Yadav, Commutative algebras in Grothendieck--Verdier categories, rigidity, and vertex operator algebras, \arx{2409.14618v2}.

\bibitem{CKM}
T. Creutzig, S. Kanade, R. McRae, Tensor categories for vertex operator superalgebra extensions, Mem. Amer. Math. Soc. 295 (2024), no. 1472, \arx{1705.05017v2}.

\bibitem{DMMV}
R. Dijkgraaf, J. Maldacena, G. Moore and E. Verlinde, A black hole Farey tail, \arx{hep-th/0005003v3}.

\bibitem{DMNO}
A. Davydov, M. M\"uger, D. Nikshych, V. Ostrik, The Witt group of non-degenerate braided fusion categories, J. Reine Angew. Math. 677 (2013) 135--177, \arx{1009.2117v2}.

\bibitem{DNO}
A. Davydov, D. Nikshych, V. Ostrik, On the structure of the Witt group of braided fusion categories, Selecta Math. (N.S.) 19 (2013) 237--269, \arx{1109.5558v1}.

\bibitem{DSK}
A. De Sole, V.G. Kac, Freely generated vertex algebras and non-linear Lie conformal algebras, Comm. Math. Phys. 254 (2005) 659--694, \arx{math-ph/0312042v3}.

\bibitem{Derksen}
H. Derksen, Polynomial bounds for rings of invariants, Proc. Amer. Math. Soc. 129 (2001) 955--963, \href{https://doi.org/10.1090/S0002-9939-00-05698-7}{doi:10.1090/S0002-9939-00-05698-7}.

\bibitem{DerM}
H. Derksen, V. Makam, An exponential lower bound for the degrees of invariants of cubic forms and tensor actions, Adv. Math. 368 (2020) 107136, \arx{1902.10773v1}.

\bibitem{DJZ}
L. Ding, W. Jiang, W. Zhang, Zhu's algebra of a $C_1$-cofinite vertex algebra, \arx{1508.06351v1}.

\bibitem{Dong}
C. Dong, Introduction to vertex operator algebras I, \arx{q-alg/9504017v1}.

\bibitem{DGL}
C. Dong, R.L. Griess, Jr., C.H. Lam, Uniqueness results for the moonshine vertex operator algebra, Amer. J. Math. 129 (2007) 583--609, \arx{math/0506321v1}.

\bibitem{DJrat}
C. Dong, C. Jiang, Bimodules and $g$-rationality of vertex operator algebras, Trans. Amer. Math. Soc. 360 (2008) 4235--4262, \arx{math/0607758v1}.

\bibitem{DJJR}
C. Dong, Z. Jiang, N. Jing, L. Ren, Uniqueness of the Moonshine vertex operator algebra, \arx{2612.27814v1}.

\bibitem{DJX}
C. Dong, X. Jiao, F. Xu, Quantum dimensions and quantum Galois theory, \arx{1201.2738v1}.

\bibitem{DLMReg}
C. Dong, H. Li, G. Mason, Regularity of rational vertex operator algebras, \arx{q-alg/9508018v1}.

\bibitem{DLMAn}
C. Dong, H. Li, G. Mason, Vertex operator algebras and associative algebras, J. Algebra 206 (1998) 67--96, \arx{q-alg/9612010v2}.

\bibitem{DLM}
C. Dong, H. Li, G. Mason, Modular-invariance of trace functions in orbifold theory and generalized Moonshine, Comm. Math. Phys. 214 (2000) 1--56, \arx{q-alg/9703016v2}.

\bibitem{DLRW}
C. Dong, B. Li, L. Ren, Y. Wang, Reverse module categories of vertex operator algebras, \arx{2610.26907v2}.

\bibitem{DLN}
C. Dong, X. Lin, S.-H. Ng, Congruence property in conformal field theory, Algebra Number Theory 9 (2015) 2121--2166, \arx{1201.6644v7}.

\bibitem{DMG}
C. Dong, G. Mason, On quantum Galois theory, Duke Math. J. 86 (1997) 305--321, \arx{hep-th/9412037v1}.

\bibitem{DMC}
C. Dong, G. Mason, Quantum Galois theory for compact Lie groups, J. Algebra 214 (1999) 92--102, \arx{math/9804103v1}.

\bibitem{DMRank}
C. Dong, G. Mason, Rational vertex operator algebras and the effective central charge, Int. Math. Res. Not. 2004 (2004) 2989--3008, \arx{math/0201318v1}.

\bibitem{DMSmall}
C. Dong, G. Mason, Holomorphic vertex operator algebras of small central charge, Pacific J. Math. 213 (2004) 253--266, \arx{math/0203005v1}.

\bibitem{DMLocal}
C. Dong, G. Mason, Local and semilocal vertex operator algebras, \arx{math/0409410v1}.

\bibitem{DMInt}
C. Dong, G. Mason, Integrability of $C_2$-cofinite vertex operator algebras, Int. Math. Res. Not. 2006 (2006) 80468, \arx{math/0601569v1}.

\bibitem{DMShift}
C. Dong, G. Mason, Shifted vertex operator algebras, Math. Proc. Cambridge Philos. Soc. 141 (2006) 67--80, \arx{math/0411526v1}.

\bibitem{DRXCos}
C. Dong, L. Ren, F. Xu, Coset constructions and Kac--Wakimoto hypothesis, \arx{2404.00778v1}.

\bibitem{DSW}
C. Dong, K. Sun, H. Wang, Holomorphic integer-graded vertex operator superalgebras are purely even, \arx{2611.12417v1}.

\bibitem{DZ}
C. Dong, W. Zhang, Rational vertex operator algebras are finitely generated, J. Algebra 320 (2008) 2610--2614, \arx{0806.2346v1}.

\bibitem{DGNO}
V. Drinfeld, S. Gelaki, D. Nikshych, V. Ostrik, On braided fusion categories I, \arx{0906.0620v2}.

\bibitem{EZ}
M. Eichler, D. Zagier, The Theory of Jacobi Forms, Progress in Mathematics, vol. 55, Birkh\"auser, Boston, 1985.

\bibitem{VEH1}
J. van Ekeren, R. Heluani, Chiral homology of elliptic curves and the Zhu algebra, Comm. Math. Phys. 386 (2021) 495--550, \arx{1804.00017v4}.

\bibitem{VEH2}
J. van Ekeren, R. Heluani, The first chiral homology group, Comm. Math. Phys. 405 (2024) 194, \arx{2103.06322v1}.

\bibitem{EMS}
J. van Ekeren, S. M\"oller, N.R. Scheithauer, Construction and classification of holomorphic vertex operator algebras, J. Reine Angew. Math. 759 (2020) 61--99, \arx{1507.08142v3}.

\bibitem{EGNO}
P. Etingof, S. Gelaki, D. Nikshych, V. Ostrik, Tensor Categories, Mathematical Surveys and Monographs, vol. 205, American Mathematical Society, Providence, RI, 2015.

\bibitem{ENO1}
P. Etingof, D. Nikshych, V. Ostrik, On fusion categories, Ann. of Math. (2) 162 (2005) 581--642, \arx{math/0203060v11}.

\bibitem{ENO}
P. Etingof, D. Nikshych, V. Ostrik, Weakly group-theoretical and solvable fusion categories, \arx{0809.3031v2}.

\bibitem{EP}
P. Etingof, D. Penneys, Rigidity of non-negligible objects of moderate growth in braided categories, Forum Math. Pi 14 (2026) e7, \arx{2412.17681v3}.

\bibitem{ESpoisson}
P. Etingof, T. Schedler, Poisson traces and $D$-modules on Poisson varieties, with an appendix by I. Losev, \arx{0908.3868v4}.

\bibitem{FSug}
J.M. Figueroa-O'Farrill, S. Stanciu, Nonsemisimple Sugawara constructions, \arx{hep-th/9402035v1}.

\bibitem{FM}
C. Franc, G. Mason, Character vectors of strongly regular vertex operator algebras, SIGMA 18 (2022) 085, \arx{2111.04616v3}.

\bibitem{FZ}
I. Frenkel, Y. Zhu, Vertex operator algebras associated to representations of affine and Virasoro algebras, Duke Math. J. 66 (1992) 123--168.

\bibitem{GG}
M.R. Gaberdiel, T. Gannon, Zhu's algebra, the $C_2$ algebra, and twisted modules, Contemp. Math. 497 (2009) 65--78, \arx{0811.3892v1}.

\bibitem{GN}
M.R. Gaberdiel, A. Neitzke, Rationality, quasirationality and finite $W$-algebras, Comm. Math. Phys. 238 (2003) 305--331, \arx{hep-th/0009235v2}.

\bibitem{GalUni}
C. Galindo, On braided and ribbon unitary fusion categories, \arx{1209.2022v3}.

\bibitem{FLoc}
C. Galindo, E.C. Rowell, Y. Ruan, A proof of the localization conjecture for braided fusion categories, \arx{2611.27972v2}.

\bibitem{Gannon}
T. Gannon, Comments on nonunitary conformal field theories, Nuclear Phys. B 670 (2003) 335--358, \arx{hep-th/0305070v1}.

\bibitem{GKvac}
M. Gorelik, V. Kac, On simplicity of vacuum modules, \arx{math-ph/0606002v2}.

\bibitem{GNik}
J. Green, D. Nikshych, On the braid group representations coming from weakly group-theoretical fusion categories, \arx{1911.02633v1}.

\bibitem{Gr}
J. Greenough, Galois extensions of \'etale algebras in braided fusion categories, \arx{2612.18585v2}.

\bibitem{GJ}
Y. Gu, W. Jiang, Fusion traces, twisted Verlinde formula and holomorphic extensions for vertex operator algebras, \arx{2612.36349v1}.

\bibitem{GuiII}
B. Gui, Unitarity of the modular tensor categories associated to unitary vertex operator algebras, II, \arx{1712.04931v6}.

\bibitem{HT}
T. Hagge, M. Titsworth, Geometric invariants for fusion categories, \arx{1509.03275v1}.

\bibitem{Han}
J. Han, Inner derivations and automorphism groups of vertex operator algebras, \arx{2611.28814v1}.

\bibitem{HS}
J. Han, Y. Shen, Twisted regularity and cofiniteness for vertex operator algebras, \arx{2612.38418v1}.

\bibitem{HMT}
A. Hanaki, M. Miyamoto, D. Tambara, Quantum Galois theory for finite groups, Duke Math. J. 97 (1999) 541--544, \arx{q-alg/9709041v2}.

\bibitem{Hoh}
G. H\"ohn, Genera of vertex operator algebras and three-dimensional topological quantum field theories, in Vertex Operator Algebras in Mathematics and Physics, Fields Inst. Commun., vol. 39, American Mathematical Society, Providence, RI, 2003, pp. 89--107, \arx{math/0209333v2}.

\bibitem{HA}
Y.-Z. Huang, Associative algebras and the representation theory of grading-restricted vertex algebras, Commun. Contemp. Math. 26 (2024) 2350036, \arx{2009.00262v4}.

\bibitem{HIO}
Y.-Z. Huang, Associative algebras and intertwining operators, Comm. Math. Phys. 396 (2022) 1--44, \arx{2111.06943v2}.

\bibitem{HDiff}
Y.-Z. Huang, Differential equations and intertwining operators, Commun. Contemp. Math. 7 (2005) 375--400, \arx{math/0206206v3}.

\bibitem{HTor}
Y.-Z. Huang, Differential equations, duality and modular invariance, Commun. Contemp. Math. 7 (2005) 649--706, \arx{math/0303049v4}.

\bibitem{HProj}
Y.-Z. Huang, Cofiniteness conditions, projective covers and the logarithmic tensor product theory, J. Pure Appl. Algebra 213 (2009) 458--475, \arx{0712.4109v1}.

\bibitem{HLog}
Y.-Z. Huang, Modular invariance of (logarithmic) intertwining operators, Comm. Math. Phys. 405 (2024) 131, \arx{2305.15152v3}.

\bibitem{HVer}
Y.-Z. Huang, Vertex operator algebras and the Verlinde conjecture, Commun. Contemp. Math. 10 (2008) 103--154, \arx{math/0406291v3}.

\bibitem{HRig}
Y.-Z. Huang, Rigidity and modularity of vertex tensor categories, Commun. Contemp. Math. 10 (2008) 871--911, \arx{math/0502533v2}.

\bibitem{HuangTheory}
Y.-Z. Huang, A cohomology theory of grading-restricted vertex algebras, Comm. Math. Phys. 327 (2014) 279--307, \arx{1006.2516v3}.

\bibitem{HuangCoh}
Y.-Z. Huang, First and second cohomologies of grading-restricted vertex algebras, Comm. Math. Phys. 327 (2014) 261--278, \arx{1008.2351v2}.

\bibitem{HuangAdd}
Y.-Z. Huang, \href{https://sites.math.rutgers.edu/~yzhuang/rci/math/papers/2nd-coh-addentum.pdf}{Author's supplement} to the proof of Theorem 1.4 in \cite{HuangCoh}.

\bibitem{Huang}
Y.-Z. Huang, Some open problems in mathematical two-dimensional conformal field theory, Contemp. Math. 695 (2017) 123--138, \arx{1606.04493v2}.

\bibitem{HKL}
Y.-Z. Huang, A. Kirillov, Jr., J. Lepowsky, Braided tensor categories and extensions of vertex operator algebras, Comm. Math. Phys. 337 (2015) 1143--1159, \arx{1406.3420v1}.

\bibitem{HL2}
Y.-Z. Huang, J. Lepowsky, A theory of tensor products for module categories for a vertex operator algebra, II, Selecta Math. (N.S.) 1 (1995) 757--786, \arx{hep-th/9309159v2}.

\bibitem{HQ}
Y.-Z. Huang, F. Qi, The first cohomology, derivations and the reductivity of a (meromorphic open-string) vertex algebra, Trans. Amer. Math. Soc. 373 (2020) 7817--7868, \arx{1804.07423v3}.

\bibitem{KW}
V.G. Kac, M. Wakimoto, Modular and conformal invariance constraints in representation theory of affine algebras, Adv. Math. 70 (1988) 156--236.

\bibitem{KatzP}
N.M. Katz, $p$-adic properties of modular schemes and modular forms, in: Modular Functions of One Variable III, Lecture Notes in Math. 350, Springer, Berlin, 1973, 69--190.

\bibitem{KMZ}
C.A. Keller, G. Mathys, I.G. Zadeh, Bootstrapping chiral CFTs at genus two, Adv. Theor. Math. Phys. 22 (2018) 1447--1487, \arx{1705.05862v1}.

\bibitem{KiO}
A. Kirillov, Jr., V. Ostrik, On a $q$-analog of the McKay correspondence and the ADE classification of $\widehat{\mathfrak{sl}}_2$ conformal field theories, \arx{math/0101219v3}.

\bibitem{Kling}
A. Kling, Comparison of integral structures on the space of modular forms of full level $N$, \arx{2310.18869v1}.

\bibitem{KMWeak}
M. Krauel and G. Mason, Vertex operator algebras and weak Jacobi forms, \arx{1103.0994v1}.

\bibitem{KMJac}
M. Krauel and G. Mason, Jacobi trace functions in the theory of vertex operator algebras, \arx{1309.5720v3}.

\bibitem{LL}
J. Lepowsky, H. Li, Introduction to Vertex Operator Algebras and Their Representations, Progress in Mathematics, vol. 227, Birkh\"auser, Boston, 2004.

\bibitem{HuSad}
Y.-Z. Huang, C. Sadowski, Weight-one elements of vertex operator algebras and automorphisms of categories of generalized twisted modules, \arx{2211.05334v1}.

\bibitem{LiDim}
B. Li, Dimension bounds for modular fusion categories, \arx{2612.33047v1}.

\bibitem{LevQ}
H. Li, Quasi-lisse vertex (super)algebras, \arx{2308.04993v2}.

\bibitem{LiForm}
H. Li, Symmetric invariant bilinear forms on vertex operator algebras, J. Pure Appl. Algebra 96 (1994) 279--297.

\bibitem{LiSC}
H. Li, The theory of physical superselection sectors in terms of vertex operator algebra language, \arx{q-alg/9504026v1}.

\bibitem{LiFusion}
H. Li, Determining fusion rules by $A(V)$-modules and bimodules, J. Algebra 212 (1999) 515--556.

\bibitem{LiReg}
H. Li, Regular representations of vertex operator algebras, Commun. Contemp. Math. 4 (2002) 639--683, \arx{math/9908108v1}.

\bibitem{LiND}
H. Li, Simple vertex operator algebras are nondegenerate, J. Algebra 267 (2003) 199--211, \arx{math/0204309v1}.

\bibitem{LiFil}
H. Li, Abelianizing vertex algebras, Comm. Math. Phys. 259 (2005) 391--411, \arx{math/0409140v1}.

\bibitem{LiPseudo}
H. Li, Twisted modules and pseudo-endomorphisms, Algebra Colloq. 19 (2012) 219--236, \arx{1004.0864v1}.

\bibitem{LiBim}
H. Li, Regular representations and $A_n(V)$-$A_m(V)$ bimodules, J. Pure Appl. Algebra 227 (2023) 107347, \arx{2205.05481v1}.

\bibitem{Liberati}
J.I. Liberati, Cohomology of vertex algebras, J. Algebra 472 (2017) 259--272, \arx{1603.07958v1}.

\bibitem{LQ}
A.R. Linshaw, F. Qi, Deformation rigidity of some simple affine VOAs, \arx{2601.12017v2}.

\bibitem{NoethZ}
J. Liu, Noetherianity of twisted Zhu algebra and bimodules, \arx{2103.08090v3}.

\bibitem{Liu}
J. Liu, Rational vertex operator algebras with $C_1$-cofinite modules, \arx{2612.33254v1}.

\bibitem{Loxton}
J.H. Loxton, On the maximum modulus of cyclotomic integers, Acta Arith. 22 (1972) 69--85.

\bibitem{Mann}
H.B. Mann, On linear relations between roots of unity, Mathematika 12 (1965) 107--117.

\bibitem{MasLat}
G. Mason, Lattice subalgebras of strongly regular vertex operator algebras, \arx{1110.0544v1}.

\bibitem{Matsuo}
A. Matsuo, Norton's trace formulae for the Griess algebra of a vertex operator algebra with larger symmetry, Comm. Math. Phys. 224 (2001) 565--591, \arx{math/0007169v1}.

\bibitem{Mnt}
A. Matsuo, K. Nagatomo, A. Tsuchiya, Quasi-finite algebras graded by Hamiltonian and vertex operator algebras, \arx{math/0505071v1}.

\bibitem{McMirror}
R. McRae, A general mirror equivalence theorem for coset vertex operator algebras, \arx{2107.06577v3}.

\bibitem{McCross}
R. McRae, Twisted modules and $G$-equivariantization in logarithmic conformal field theory, \arx{1910.13226v2}.

\bibitem{McOrb}
R. McRae, On the tensor structure of modules for compact orbifold vertex operator algebras, \arx{1810.00747v5}.

\bibitem{McTensor}
R. McRae, Deligne tensor products of categories of modules for vertex operator algebras, \arx{2304.14023v1}.

\bibitem{McR}
R. McRae, On rationality for $C_2$-cofinite vertex operator algebras, Camb. J. Math. 14 (2026) 1--115, \arx{2108.01898v3}.

\bibitem{McRP}
R. McRae, Rigidity for pivotal braided $r$-categories of moderate growth and applications to vertex operator algebras, \arx{2611.17732v1}.

\bibitem{Miy}
M. Miyamoto, Modular invariance of vertex operator algebras satisfying $C_2$-cofiniteness, Duke Math. J. 122 (2004) 51--91, \arx{math/0209101v2}.

\bibitem{MoPos}
S. M\"oller, Orbifold vertex operator algebras and the positivity condition, \arx{1803.03702v1}.

\bibitem{MR}
S. M\"oller, B.C. Rayhaun, Equivalence relations on vertex operator algebras, I. Genus, \arx{2408.07117v1}.

\bibitem{MRII}
S. M\"oller, B.C. Rayhaun, Equivalence relations on vertex operator algebras, II. Witt equivalence and orbifolds, \arx{2410.18166v3}.

\bibitem{Mori}
Y. Moriwaki, On classification of conformal vectors in vertex operator algebra and the vertex algebra automorphism group, \arx{1810.04899v1}.

\bibitem{MM}
S. Mukhi, G. Muralidhara, Universal RCFT correlators from the holomorphic bootstrap, J. High Energy Phys. 2018 (2018), no.~2, 028, \arx{1708.06772v2}.

\bibitem{GIT}
D. Mumford, J. Fogarty, F. Kirwan, Geometric Invariant Theory, third ed., Ergebnisse der Mathematik und ihrer Grenzgebiete (2), vol. 34, Springer, Berlin, 1994.

\bibitem{NarSes}
M.S. Narasimhan, C.S. Seshadri, Stable and unitary vector bundles on a compact Riemann surface, Ann. of Math. (2) 82 (1965) 540--567.

\bibitem{Nat}
S. Natale, The core of a weakly group-theoretical braided fusion category, \arx{1704.03523v1}.

\bibitem{Nitsure}
N. Nitsure, The Narasimhan--Seshadri theorem revisited, \arx{2509.24617v1}.

\bibitem{Ostr3}
V. Ostrik, Pre-modular categories of rank 3, Mosc. Math. J. 8 (2008) 111--118, \arx{math/0503564v2}.

\bibitem{Qi}
F. Qi, First cohomologies of affine, Virasoro and lattice vertex operator algebras, Lett. Math. Phys. 112 (2022) 56, \arx{2108.06566v2}.

\bibitem{SGAone}
M. Raynaud, G\'eom\'etrie alg\'ebrique et g\'eom\'etrie analytique, Expos\'e XII in A. Grothendieck (dir.), Rev\^etements \'etales et groupe fondamental (SGA 1), Lecture Notes in Math., vol. 224, Springer, 1971, \arx{math/0206203v2}.

\bibitem{SYZell}
P. Shan, W. Yan, Y. Zhu, Elliptic coinvariants of quasi-lisse vertex operator algebras, \arx{2611.36266v1}.

\bibitem{Shen}
Y. Shen, $C_2$-cofiniteness of vertex operator algebras and their twisted modules, \arx{2612.34624v2}.

\bibitem{Stacks}
The Stacks Project Authors, The Stacks Project, \href{https://stacks.math.columbia.edu/tag/00IP}{Tag 00IP}, \href{https://stacks.math.columbia.edu/tag/02H6}{Tag 02H6}, \href{https://stacks.math.columbia.edu/tag/04GG}{Tag 04GG} and \href{https://stacks.math.columbia.edu/tag/055U}{Tag 055U}.

\bibitem{SY}
J. Sun, R. Yang, Regularity of vertex operator algebras and their fixed-point subalgebras, \arx{2612.16197v1}.

\bibitem{Tan}
D. Tan, $C_n$-cofinite twisted modules for $C_2$-cofinite vertex operator algebras, \arx{2510.26657v2}.

\bibitem{TW}
J.E. Tener, Z. Wang, On classification of extremal non-holomorphic conformal field theories, J. Phys. A 50 (2017) 115204, \arx{1611.04071v2}.

\bibitem{WY}
H. Wang, J. Yang, Equivalence between rationality and modular invariance under $C_2$-cofiniteness, \arx{2610.36565v1}.

\bibitem{Weyl}
H. Weyl, The Classical Groups. Their Invariants and Representations, second ed., Princeton University Press, Princeton, NJ, 1946.

\bibitem{XKW}
F. Xu, On a conjecture of Kac--Wakimoto, \arx{math/9904098v2}.

\bibitem{Yam}
H. Yamauchi, Modularity on vertex operator algebras arising from semisimple primary vectors, Internat. J. Math. 15 (2004) 87--109, \arx{math/0209026v4}.

\bibitem{Zag}
D. Zagier, Elliptic modular forms and their applications, in J.H. Bruinier, G. van der Geer, G. Harder, D. Zagier, The 1-2-3 of Modular Forms, Universitext, Springer, Berlin, 2008, pp. 1--103.

\bibitem{TwistedReg}
Y. Zhu, Twisted regular representations and bimodules in vertex operator algebra theory, \arx{2505.16464v1}.

\bibitem{Zhu}
Y. Zhu, Modular invariance of characters of vertex operator algebras, J. Amer. Math. Soc. 9 (1996) 237--302.

\bibitem{Zuevsky}
A. Zuevsky, The first chiral homology group in higher genus, \arx{2607.24719v2}.
\end{thebibliography}
\end{document}